\pdfoutput=1

\documentclass[oneside,openany]{report}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage{amsthm,mathtools,enumitem}
\usepackage{graphicx,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric,decorations.pathreplacing}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage{authblk}
\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{finite simple groups, Cayley graphs, diameter, centralizers, local models}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{titlepage}
    \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
    \centering
    \null\vspace*{.075\textheight}
    {\color{Accent}\large\scshape Working manuscript\par}
    \vspace{20pt}
    {\color{Ink}\fontsize{25}{31}\selectfont\bfseries\@title\par}
    \vspace{21pt}
    {\color{Accent}\rule{4em}{.6pt}\par}
    \vspace{19pt}
    {\renewcommand{\Authfont}{\Large}\@author\par}
    \vspace{20pt}
    {\large\@date\par}
    \vfill
      \begin{minipage}{.85\textwidth}
        \centering{\large\bfseries\color{Ink}\abstractname\par}
        \medskip
        \begin{minipage}{\linewidth}
          Let $G$ be a nonabelian finite simple group and let $S$ be any generating set of $G$.
            We prove that the undirected Cayley diameter satisfies
            \begin{equation*}
              \log\Delta(G,S)\Le C(\log X)^{3/2},\qquad X=\lceil\log|G|\rceil,
            \end{equation*}
            with an absolute constant $C$.
            Using the polynomial diameter bound for alternating groups, we reduce to classical groups and use rank bounds on successive subquotients to construct an element of small displacement and small projective support in a putative counterexample.
          \space

          \medskip
          {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
        \end{minipage}
      \end{minipage}
      \vfill
    \@thanks
  \end{titlepage}
  \setcounter{footnote}{0}%
}
\makeatother

\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=1]{hyperref}
\hypersetup{pdftitle={A Quasipolynomial Diameter Bound for Finite Simple Groups},
  pdfauthor={Xuda Ye},
  pdfsubject={Diameter bounds for arbitrary generating sets},
  pdfkeywords={\PaperKeywords},pdfdisplaydoctitle=true}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\newtheorem{mainproposition}{Proposition}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[chapter]

\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{definition}[lemma]{Definition}

\setlist[enumerate]{leftmargin=1.9em,label=\textup{(\arabic*)},itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[1]
\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\D}{\mathrm{d}}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\renewcommand{\Authfont}{\large}

\makeatletter

\newlength{\OutlineIndent}
\newcommand{\NextContentsPage}{%
    \newpage
    \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
    \vspace{7pt}\hrule\vspace{4pt}
  }
\renewcommand{\l@part}[2]{%
  \par\addvspace{10pt}\noindent
  {\color{Ink}\large\bfseries\@tempdima=\OutlineIndent #1\hfill #2\par}\nobreak\vskip 2pt}
\renewcommand{\l@chapter}[2]{%
  \begingroup
    \parindent=0pt\leftskip=2em\@tempdima=\dimexpr\OutlineIndent-2em\relax
    \normalsize\baselineskip=13.5pt\relax #1\hfill #2\par
  \endgroup}
\renewcommand{\tableofcontents}{%
  \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
  \vspace{7pt}\hrule\vspace{4pt}
  \@starttoc{toc}}
\makeatother
\RequirePackage{multicol}
\RequirePackage{longtable}
\tcolorboxenvironment{definition}{
  enhanced,breakable,lines before break=16,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false
}
\AddToHook{env/lemma/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/mainproposition/before}{\par\Needspace{14\baselineskip}}
\AddToHook{env/maintheorem/before}{\par\Needspace{7\baselineskip}}
\hypersetup{linkcolor=Accent,urlcolor=Accent,citecolor=Accent}
\renewcommand{\sectionmark}[1]{}
\makeatletter
\renewcommand{\chaptermark}[1]{\markboth{\@chapapp~\thechapter\quad #1}{}}
\renewcommand{\part}[1]{%
  \clearpage\refstepcounter{part}%
  \addcontentsline{toc}{part}{\protect\numberline{Part \thepart}#1}%
  \pagestyle{fancy}}
\renewcommand{\l@chapter}[2]{%
  \par\addvspace{14pt}\noindent
  {\large\bfseries\color{Ink}\@tempdima=2.6em #1\hfill #2\par}%
  \nobreak\vskip 5pt}
\renewcommand{\l@section}[2]{%
  \@dottedtocline{1}{3.1em}{3.1em}{#1}{#2}\nobreak\vskip 5pt}
\renewcommand{\@makechapterhead}[1]{%
  \begingroup
  \parindent\z@\raggedright
  {\large\scshape\color{Accent}\@chapapp\space\thechapter}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{10pt}%
  {\color{Ink}\LARGE\bfseries #1\strut\par}%
  \vspace{8pt}\hrule\vspace{18pt}%
  \endgroup}
\renewcommand{\@makeschapterhead}[1]{%
  \noindent{\color{Ink}\Huge\bfseries #1}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{7pt}\hrule\vspace{13pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother
\tikzset{
  bd arrow/.style={-{Stealth[length=4.5pt,width=4.5pt]},draw=Accent,line width=.8pt},
  bd edge/.style={draw=Ink,line width=.72pt,line cap=round},
  bd point/.style={circle,minimum size=5.5pt,inner sep=0pt,draw=Ink,fill=white,line width=.75pt},
  bd root/.style={diamond,inner sep=0pt,minimum size=9pt,draw=Ink,fill=Accent},
  bd rule/.style={draw=Rule,line width=.55pt},
  bd label/.style={font=\small,text=Ink}
}

\title{A Quasipolynomial Diameter Bound\\for Finite Simple Groups}
\author{Xuda Ye\thanks{\href{mailto:ye481@purdue.edu}{\texttt{ye481@purdue.edu}}}}
\affil{Department of Mathematics, Purdue University, West Lafayette, IN 47907, USA}
\date{28 December 2026}

\begin{document}
\hypersetup{pageanchor=false}
\maketitle
\pagenumbering{roman}
\hypersetup{pageanchor=true}
  \pagestyle{fancy}
  \begingroup
    \linespread{1.065}\selectfont
    \chapter*{Preface}
    \addcontentsline{toc}{part}{Preface}
    \markboth{Preface}{}

    How many row operations does it take to build a matrix? Over the field with two elements, there are $(8-1)(8-2)(8-4)=168$ invertible matrices of size three. Starting with the identity, we can reach any of them by adding one row to another. With all six additions available, the maximum distance is six.

    Now allow only the addition of row two to row one and a cyclic rotation of the rows in either direction. The same matrices are still within reach. Conjugating the addition by rotations gives the three additions around a directed triangle. Commutators give the three reverse additions. The largest distance from the identity has doubled.

    \begin{center}
      % Count each matrix on its first appearance in the two word balls.
      % In the ordered basis take (I + E_12) and the cycle (123), or all I + E_ij.
      \begin{tikzpicture}[x=30pt,y=1.42pt,font=\small,text=Ink]
        \foreach \x in {0,...,12} {
          \draw[Rule!50,line width=.3pt] (\x,-1) -- (\x,66);
          \node[below] at (\x,-2) {\x};
        }
        \draw[Ink,line width=.55pt] (-.55,0) -- (12.55,0);
        \foreach \x/\h in {0/1,1/6,2/24,3/51,4/60,5/24,6/2} {
          \fill[Accent] (\x-.35,0) rectangle (\x-.04,\h);
          \node[above,inner sep=1.4pt,font=\scriptsize,text=Accent] at (\x-.195,\h) {\h};
        }
        \foreach \x/\h in {0/1,1/3,2/4,3/6,4/8,5/12,6/16,7/22,8/22,9/25,10/26,11/21,12/2} {
          \fill[Copper] (\x+.04,0) rectangle (\x+.35,\h);
          \node[above,inner sep=1.4pt,font=\scriptsize,text=Copper] at (\x+.195,\h) {\h};
        }
        \node[anchor=west] at (6.5,60) {\textcolor{Accent}{\rule{.8em}{.8em}}\enspace All row additions};
        \node[anchor=west] at (6.5,48) {\textcolor{Copper}{\rule{.8em}{.8em}}\enspace One addition and rotations};
        \node at (6,-18) {Word length};
      \end{tikzpicture}
    \end{center}

    \noindent
    Each bar counts matrices reached for the first time at the indicated length. To reproduce the counts, start with the identity. At each step apply every allowed operation to the matrices in the preceding layer and discard all matrices seen earlier. Count each new matrix once. The counts for each generating set sum to $168$.

    The group is $\mathrm{PSL}_3(2)$. Babai asks for a bound valid for all generating sets of every nonabelian finite simple group. A short description of one generating set tells us little about the distances for another.

    \medskip
    \noindent\textbf{\color{Ink}Reading the proof.}
    Theorem~\ref{thm:uniform} gives a bound for arbitrary generators. To see how the choice of generators enters the proof, start with displacement in Chapter~\ref{sec:preliminaries} and the comparison in Chapter~\ref{ch:comparison}. The latter selects a group together with a generating set.

    For the linear algebra behind the argument, consider the example at the start of Section~\ref{sec:proposed}. Chapters~\ref{ch:flags} and~\ref{ch:lifting} explain how to control the rank on a space from information on a flag. Chapter~\ref{ch:diameter} uses this control to construct an element of small support. Appendix~\ref{app:exponent} collects the estimates on lengths and ranks.
    \clearpage
  \endgroup
  \pagestyle{plain}
  \setcounter{tocdepth}{1}
\begingroup
  \hypersetup{linkcolor=black}
  \pdfbookmark[-1]{Contents}{contents}
  \tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}
\linespread{1.065}\selectfont

\part{Word length and local models}\label{part:models}
\chapter{Diameter and generating sets}\label{sec:introduction}
Gaussian elimination reduces any invertible $n\times n$ matrix over the field of two elements to the identity in $O(n^2)$ row additions. A swap takes three additions, and at most $n-1$ additions clear a column once the pivot is in place. Each addition amounts to multiplication by an elementary matrix. How long a product is needed for an arbitrary generating set?

For $n\Ge3$ the invertible matrices over this field form the simple group $\mathrm{PSL}_n(2)$. Its order is $\prod_{j=0}^{n-1}(2^n-2^j)$, whose logarithm is asymptotic to $n^2\log 2$. Babai's conjecture would give a polynomial bound in $n$ for every choice of generators.

\section{The main theorem}\label{sec:bounds}
Let $S$ generate a finite group $G$. The undirected Cayley diameter $\Delta(G,S)$ is the least integer $m$ such that every element of $G$ is a product of at most $m$ letters from $S\cup S^{-1}$. Write $\Delta(G)$ for the maximum over all generating sets. Babai's conjecture \citep{BabaiSeress} asks whether $\Delta(G)$ is bounded by a fixed power of $\log |G|$ for all nonabelian finite simple groups $G$.

All logarithms are natural unless a base is indicated. For the alternating groups we use the theorem of Thomas and Eberhard \citep{ThomasEberhard}.

\begin{mainproposition}[Thomas and Eberhard]\label{prop:alternating}
For some absolute constant $c$, $\Delta(A_n)\Le n^c$ for all $n\Ge5$.
\end{mainproposition}

\begin{maintheorem}\label{thm:uniform}
Let $G$ be a nonabelian finite simple group and $S$ any set generating $G$. For $X=\lceil\log |G|\rceil$,
\[
  \Delta(G,S)\Le X^{O((\log X)^{1/2})}.
\]
Equivalently, there is an absolute constant $C$ such that
\begin{equation}\label{eq:target}
  \log\Delta(G,S)\Le C(\log X)^{3/2}.
\end{equation}
\end{maintheorem}

Replacing the exponent $3/2$ in the second inequality by $1$ gives $\Delta(G,S)\Le X^C$, the bound conjectured by Babai. For example, for $\mathrm{PSL}_n(2)$ we have $\log X=2\log n+O(1)$. Theorem~\ref{thm:uniform} bounds the number of letters needed to express any matrix in any generators and their inverses by $n^{O(\sqrt{\log n})}$.

We use the classification of finite simple groups \citep{Wilson}. Proposition~\ref{prop:alternating} enters both for $G$ itself and for alternating sections of subgroups. The proof of Theorem~\ref{thm:uniform} ends in
\hyperref[proof:uniform]{Section~\ref*{sec:pp-34-4}}.

\begin{table}[!htb]
  \centering
  \begingroup
  \small
  \setlength{\tabcolsep}{4pt}
  \renewcommand{\arraystretch}{1.42}
  \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
  \toprule
  \textbf{Groups} & \textbf{Diameter bound} & \textbf{Source}\\
  \midrule
  Lie type of bounded rank & $X^{O(1)}$ & Pyber and Szab\'o \citep{PyberSzabo}\\
  Alternating & $X^{O(1)}$ & Proposition~\ref{prop:alternating}\\
  \midrule
  All & $\exp(O(X^{2511/7511}))$ & Eberhard \citep{EberhardGrowth}\\
  All & $X^{O((\log X)^{1/2})}$ & Theorem~\ref{thm:uniform}\\
  All & $X^{O(1)}$ & Babai's conjecture\\
  \bottomrule
  \end{tabular*}
  \endgroup
  \space
  \caption{Bounds and conjecture for the undirected diameter over arbitrary generating sets. Here $X=\lceil\log|G|\rceil$. The constant in the first exponent may depend on the bound on the rank.}
  \label{tab:comparison}
\end{table}

\section{Comparison with earlier bounds}\label{sec:earlier}
Babai, Kantor and Lubotzky \citep[Theorem 1.1]{BKL} found for each nonabelian finite simple group $G$ a set of at most seven generators giving diameter $O(\log |G|)$. Liebeck and Shalev \citep[Theorem 1.1]{LiebeckShalev} gave a bound of order $\log |G|/\log |S|$ for conjugation-invariant generating sets $S$. In bounded Lie rank the product theorem of Pyber and Szab\'o \citep[Theorems 2 and 4]{PyberSzabo} gives a polynomial bound in $X$ for all generating sets.

For $A_n$, Helfgott and Seress \citep{HelfgottSeress} obtained $\exp(O((\log n)^4\log\log n))$. Eberhard's formalization of an argument of Thomas \citep{ThomasEberhard} gives $O(n^{18})$. Buci\'c, He and Ku\v{c}er\'ak \citep[Theorem 1]{BHK} also state a polynomial bound. In the note to version~2 they say that they have yet to check the new arguments in detail. We use Eberhard's formalization. The alternating row in Table~\ref{tab:comparison} follows from $|A_n|=n!/2$.

Write $B_r$ for the ball of radius $r$ about the identity in the word metric. For arbitrary nonabelian finite simple groups, Eberhard \citep{EberhardGrowth} gives
\[
 \log\frac{|B_R|}{|B_r|}\gg \bigl(\log(R/r)\bigr)^{7511/2511}
 \qquad (1\Le r,\ 2r<R\Le\Delta(G,S)).
\]
Take $r=1$ and $R=\Delta(G,S)>2$. Since $B_R=G$, this gives $\log\Delta(G,S)\ll X^{2511/7511}$. The case of diameter at most two is immediate. We use a weaker numerical version of the diameter estimate \citep{Eberhard} for small quotients. Our argument for Theorem~\ref{thm:uniform} concerns the diameter alone.

\section{Displacement and the choice of generators}\label{sec:strategy}
Suppose that the diameter is large compared with $\log |G|$. Among unit vectors orthogonal to the constants in the regular representation, choose one minimizing the largest displacement by a generator. This displacement is at most $200X/\Delta(G,S)$. Rescale the vector so that the largest displacement by a generator is one. The displacement of any element is then at most its word length. A ball for displacement may contain elements whose word length we cannot control.

Following Eberhard \citep{Eberhard}, we use a symmetric walk and a spectral projection to approximate multiplication on a ball by unitary matrices. The construction uses the short series of commutators of Eberhard and Manners and draws on Gupta's work on growth gaps \citep{Gupta}. The dimension of the model depends on the volume of a larger ball. We can limit this volume by choosing the group and its generators together.

To see the point of this choice, enlarge the generating set to a ball of radius $r\Ge1$ for the rescaled vector. The original unit vector still witnesses a small displacement, with a loss of at most a factor $r$. We maximize the inverse of the least possible generator displacement after dividing by a weight. The weight decreases as the generating set grows. Thus a large increase in volume would improve the maximum. A second term in the weight allows us to pass to simple sections of smaller natural dimension.

The classification, Proposition~\ref{prop:alternating} and the bounded rank theorem leave a classical group. The projective support of an element is the least codimension of an eigenspace of a lift over the algebraic closure. A local model on a large ball separates nonidentity elements from scalars in normalized trace. We seek a nonidentity element in a smaller ball violating the resulting lower bound on support.

\section{Rank on a flag and rank on the whole space}\label{sec:proposed}
On the sum of two copies of an $m$-dimensional space, consider the matrix
\[
  \begin{pmatrix} I & I \\ 0 & I \end{pmatrix}.
\]
It acts trivially on the first summand and the quotient by it. Its difference from the identity has rank $m$. Knowing all ranks on the layers of an invariant flag can still leave a large error on the whole space.

We restrict to subgroups and pass to subquotients to reduce the ranks we have to consider. At a change of spaces we start the return with an element of a specified perfect subgroup. If its rank on the new spaces and its displacement are small, we can replace it by an element of small rank on the old spaces. The replacement preserves nontriviality modulo the soluble radical and increases the displacement by a controlled amount. Figure~\ref{fig:return} shows where we use these replacements.

\begin{figure}[!htb]
  \centering
  % The arrows in the lower row run from the last level back to the parent.
  \begin{tikzpicture}[x=1pt,y=1pt,font=\small,text=Ink,
    level/.style={align=center,minimum height=39pt,text width=111pt,inner xsep=5pt,
      inner ysep=3pt,fill=Accent!7,draw=Accent!48,line width=.5pt},
    back/.style={level,fill=Copper!5,draw=Copper!45},
    link/.style={-{Stealth[length=5pt,width=5pt]},line width=.85pt}]
    \node[level] (p) at (0,0) {Original group\\natural module};
    \node[level] (m) at (159,0) {Selected factors\\reduced rank bound};
    \node[level] (t) at (318,0) {Final level\\commutator};
    \node[back] (z) at (0,-84) {Nonidentity word\\in the original group};
    \node[back] (v) at (159,-84) {Word lifted through\\the invariant flags};
    \node[back] (u) at (318,-84) {Nonidentity image\\modulo the radical};
    \draw[link,Accent] (p) -- (m);
    \draw[link,Accent] (m) -- (t);
    \draw[link,Copper] (t) -- (u);
    \draw[link,Copper] (u) -- (v);
    \draw[link,Copper] (v) -- (z);
    \node[anchor=west,text=Accent,font=\small\itshape] at (-62,-35) {Forward \quad Control radius and volume.};
    \node[anchor=west,text=Copper,font=\small\itshape] at (-62,-50) {Return \quad Control support and preserve nontriviality.};
  \end{tikzpicture}
  \space
  \caption{The groups and representations in the descent. The lower arrows indicate the order of the changes of word on the return.}
  \label{fig:return}
\end{figure}

At a fixed level we measure the ranks of differences under conjugation on a family of spaces. The rank bound stays fixed while we restrict to subgroups. We form such a subgroup from short conjugates of differences of lifts and generators of the kernel. For certain restrictions we record the rank of an element centralizing the new perfect subgroup. A bound on the sum of these ranks limits how often they can exceed a fixed threshold.

We test the volume at two radii. If either test fails, we enlarge the radius. If both pass, we seek a restriction or a reduction of the rank bound. When growth is slow, we select a simple factor and work on its orbit. A moment estimate in a unitary model forces a large intersection with a centralizer. If this intersection has a large soluble part, we extract commuting elements and test their products in a model on a smaller ball. The estimates on the two balls, together with a second estimate for matrix coefficients, rule out the centralizer bounds that would hold if no restriction or rank reduction were possible.

At the last level we take a commutator. We can now retrace the changes of spaces and control the displacement throughout in the original representation. The resulting nonidentity element has support below the lower bound. It is essential here to bound the radii required by every initial segment of the construction, since each test is valid only up to a specified radius.

Chapters~\ref{ch:initial-orbit} and~\ref{ch:growth} obtain the initial volume at polynomial radius independently of the choice of extremal pair. Chapter~\ref{ch:diameter} combines this estimate with the rank bounds. The two terms in the logarithm of the weight, for dimension and relative size, are each $O((\log X)^{3/2})$ in the notation of Theorem~\ref{thm:uniform}. Appendix~\ref{app:exponent} gives the numerical estimates.
\chapter{Word length and displacement}\label{sec:preliminaries}

If each generator moves a vector by at most one, word length bounds displacement. Conversely, slow growth at one scale gives a vector for which small displacement implies a bound on word length.

\section{Word balls and local unitary models}\label{sec:11}
Groups are finite unless specified otherwise. We allow equality in $N\triangleleft H$. We write $1$ for the group identity and $I$ for the identity operator. We use $x^g=gxg^{-1}$ and $[x,y]=xyx^{-1}y^{-1}$.

\leavevmode\phantomsection\label{def:11-diameter}%
For a generating set $S$ of $G$, let $|g|_S$ be the length of a shortest word for $g$ over $S\cup S^{-1}$. The empty word has length zero. Thus for real $s\Ge0$ the word balls and diameters are
\[
 B_s=B_s(G,S)=\{g:|g|_S\Le s\},\quad
 \Delta(G,S)=\max_{g\in G}|g|_S,\quad
 \Delta(G)=\max_{\langle S\rangle=G}\Delta(G,S).
\]
A walk from $x$ to $y$ in the undirected Cayley graph reads a word for $x^{-1}y$, and conversely. Hence $\Delta(G,S)$ is the graph diameter. We may replace $S$ by $\{1\}\cup S\cup S^{-1}$ without changing the word balls. We do so whenever we optimize over the size of a generating set.

The set product $A^s$ uses $\lfloor s\rfloor$ factors for real $s\Ge0$, with $A^0=\{1\}$. Thus $B_s=S^s$ when $1\in S=S^{-1}$. In statements about tuples, $A^j$ denotes the Cartesian power.

\leavevmode\phantomsection\label{def:11-scale}%
For a nonempty finite set $A$ put $h(A)=\log|A|$. Unless we specify a local volume bound, $X$ is an integer upper bound on $\log|G|$. We keep this bound on passing to a subgroup, quotient or section. When we use a generating set as an alphabet it is symmetric and contains $1$.

All asymptotic statements refer to sequences with $X\to\infty$. The symbol $\ll$ allows a positive constant factor. Constants are absolute unless a dependence is specified. A uniform $o$ estimate over a family means that the supremum of the absolute error divided by the stated scale tends to zero.

\leavevmode\phantomsection\label{def:11-balls}%
A system $(V_s)_{s>0}$ of balls in $G$ consists of symmetric subsets containing $1$ with
\[
V_s\subseteq V_t\quad(s\Le t),\qquad V_s V_t\subseteq V_{s+t}.
\]
There is no generation requirement. In particular, a word of length $m\Ge 1$ on a subset of $V_s$ belongs to $V_{ms}$. We write $C_G(x)=\{g\in G:gx=xg\}$ for the centralizer of $x$.

\leavevmode\phantomsection\label{def:11-norms}%
On complex Hilbert spaces the inner product is linear in its second argument. For matrices we use the ordinary trace $\operatorname{tr}$, the operator norm $\norm{\cdot}$ and the unnormalized Hilbert--Schmidt norm
\[
\norm{A}_2^2=\operatorname{tr}(A^*A),\qquad
       \langle A,B\rangle=\operatorname{tr}(A^*B).
\]
The adjoint is written $A^*$. Matrix inequalities between self-adjoint matrices use positive semidefinite order. All spaces supporting a matrix model are finite dimensional.

\begin{definition}\label{def:11-model}
Let $\Omega=\Omega^{-1}\subseteq G$ contain $1$. A local unitary model of dimension $d\Ge1$ and error at most $\epsilon$ on $\Omega$ is a map $\pi:\Omega\to\mathrm U(d)$ with
\[
\pi(1)=I,\qquad \pi(x^{-1})=\pi(x)^*,\qquad
 \norm{\pi(xy)-\pi(x)\pi(y)}\Le\epsilon
                     \quad(x,y,xy\in\Omega).
\]
Separation from the identity or from the scalar matrices is a separate hypothesis. If $g_1,\ldots,g_j$ and all their initial products belong to the domain, the corresponding product error is at most $(j-1)\epsilon$ for $j\Ge1$, by induction using unitarity.
\end{definition}

\begin{definition}\label{def:11-coefficient}
A state is a positive semidefinite matrix $\rho$ of trace one. On the domain of a model put
\[
f_\rho(x)=\operatorname{tr}(\rho\pi(x)),\qquad
    T(C)=\min_{\rho}\ \max_{x\in C\setminus\{1\}}|f_\rho(x)|
                      \quad(C\subseteq\Omega),
\]
taking an empty maximum to be zero. The minimum exists by compactness. For any factorization $\rho=\gamma\gamma^*$, including rectangular $\gamma$, this coefficient equals $\langle\gamma,\pi(x)\gamma\rangle$ and $\norm{\gamma}_2=1$.
\end{definition}

A bound on the size of a single ball can replace a bound on the order of a group in two elementary generation arguments.

\begin{lemma}\label{lem:1-1-short-closure}
Let $(V_t)$ be increasing balls in $G$. Fix an integer $L\Ge1$ and real $r,t>0$.
\begin{enumerate}
  \item If $h(V_{Lt})<L\log2$, every $A\subseteq V_t$ has a subset of fewer than $L$ elements generating $\langle A\rangle$.
  \item Suppose $1\in B=B^{-1}\subseteq V_r$, $H=\langle B\rangle$ and $A\subseteq H\cap V_t$. If $h(V_{L(t+2Lr)})<L\log2$, the conjugates $a^g$ with $a\in A$ and $g\in B^L$ generate the normal closure of $A$ in $H$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose elements of $A$ successively outside the subgroup generated by their predecessors. If we can make $L$ choices, all $2^L$ products
\[
 a_1^{e_1}\cdots a_L^{e_L},\qquad e_i\in\{0,1\},
\]
are distinct. In an equality, cancel the common suffix. This expresses the last differing element as a product of earlier elements and their inverses. All products lie in $V_{Lt}$, proving the first assertion.

For the second put $H_i=\langle a^g:a\in A,\ g\in B^i\rangle$. If $H_i=H_{i+1}$, conjugation by each element of $B$ preserves $H_i$, so $H_i$ is the required normal closure. Otherwise strict growth at every step up to $L$ gives a conjugate in $H_i\setminus H_{i-1}$ of radius at most $t+2Lr$ for each $1\Le i\Le L$. The preceding argument puts $2^L$ distinct products in $V_{L(t+2Lr)}$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:11-normal-generation}
Let $G$ have a symmetric generating set $S$ containing $1$, with $\log|G|\Le X$. For any subset $E\subseteq G$, the conjugates $gEg^{-1}$ with $|g|_S\Le\lceil2X\rceil$ together generate the normal closure of $E$. If $G$ is nonabelian simple and $x,y\ne1$, there is such a $g$ with $[x,gyg^{-1}]\ne1$.
\end{lemma}

\begin{proof}
For a nontrivial group apply part~2 of Lemma~\ref{lem:1-1-short-closure} with every ball equal to $G$, $B=S$ and $L=\lceil2X\rceil$. Indeed $\log|G|\Le X<L\log2$. The trivial group is immediate. In the simple case the normal closure of $y$ is $G$, so any element centralizing all the indicated conjugates belongs to the trivial center.
\end{proof}

The unitary polar factor corrects a compression at quadratic cost in the failure of invariance.

\begin{lemma}\label{lem:1-1-polar}
Let $\pi$ be a local unitary model of error $\epsilon$ on $\Omega$ and $E$ a nonzero orthogonal projection with
\[
 \norm{E\pi(x)-\pi(x)E}\Le\eta<1\qquad (x\in\Omega).
\]
On the range of $E$ let $T_x=E\pi(x)E$. The unitary polar factors $\sigma(x)$ of $T_x$ form a local unitary model of error at most $\epsilon+4\eta^2$, with $\norm{\sigma(x)-T_x}\Le\eta^2$.
\end{lemma}
\begin{proof}
Both off-diagonal blocks of $\pi(x)$ have norm at most $\eta$. For $x,y,xy\in\Omega$,
\[
 \begin{aligned}
 0\preceq I-T_x^*T_x&=E\pi(x)^*(I-E)\pi(x)E\preceq\eta^2 I,\\
 \norm{T_{xy}-T_xT_y}&\Le\epsilon+\norm{E\pi(x)(I-E)\pi(y)E}\Le\epsilon+\eta^2.
 \end{aligned}
\]
The singular values of $T_x$ lie in $[\sqrt{1-\eta^2},1]$. Thus $T_x$ is invertible and differs from its polar factor by at most $1-\sqrt{1-\eta^2}\Le\eta^2$. Uniqueness preserves the identity and inversion. Replacing the three contractions by their polar factors adds at most $3\eta^2$ to the second bound.
\end{proof}

\section{Displacement and diameter}\label{sec:12}
In the regular representation we use counting measure.

\begin{definition}\label{def:12-displacement}
For a real orthogonal representation $U$ of $G$ and a vector $v$ let
\[
\ell(g)=\norm{(U_g-I)v},\qquad V_s=\{g\in G:\ell(g)\Le s\}.
\]
Unitarity gives $\ell(g^{-1})=\ell(g)$ and $\ell(gh)\Le\ell(g)+\ell(h)$, so these sets form increasing balls. A nonidentity element may have displacement zero.
\end{definition}

\begin{definition}\label{def:12-inverse-gap}
For a nontrivial finite group $G$ use the real left regular representation $(U_g f)(x)=f(g^{-1}x)$ on the orthogonal complement of the constants. For a symmetric generating set $S$ containing $1$ put
\[
D_0(S)^{-1}=\min_{\norm{w}=1}\max_{s\in S}\norm{(U_s-I)w}.
\]
Compactness gives a minimum, and an invariant unit vector in this space is impossible. The minimum is therefore positive.
\end{definition}

We first choose the vector using only the size of a word ball. The support of the function before subtracting its mean will also let us recover a bound on word length.

\begin{lemma}\label{lem:1-2-cutoff}
Let $S$ generate $G$ and let $L,b\Ge1$ be integers with $2Lb<\Delta(G,S)$ and $h(B_{Lb})<L\log2$. There is a unit vector $w$ orthogonal to the constants such that
\[
 \max_{s\in S}\norm{(U_s-I)w}\Le3/b,\qquad
 \norm{(U_g-I)w}<1\ \Longrightarrow\ |g|_S\Le2Lb.
\]
\end{lemma}
\begin{proof}
Some $0\Le j<L$ satisfies $|B_{(j+1)b}|\Le2|B_{jb}|$, or the size would more than double at each step. Put
\[
 f(g)=\min\{b,\max\{0,(j+1)b-|g|_S\}\},\qquad
 w=(f-\bar f)/\norm{f-\bar f},
\]
where $\bar f$ is the constant mean. The support of $f$ is disjoint from its left translate by any element longer than $2Lb$. Such an element exists, so the support has at most half the points of $G$. Cauchy--Schwarz gives
\[
 \norm{f-\bar f}^2=\norm{f}^2-|G|\bar f^2\Ge\tfrac12\norm{f}^2\Ge b^2|B_{jb}|/2.
\]
A letter changes $f$ by at most one at each point. The union of the two supports has size at most $4|B_{jb}|$, giving the first bound since $\sqrt8<3$. A disjoint translate changes $f$ by $\sqrt2\norm{f}$ in norm. Subtracting the mean leaves this difference unchanged and $\norm{f-\bar f}\Le\norm{f}$, proving the implication.
\end{proof}

\begin{lemma}\label{lem:12-comparison}
Let $G$ be nontrivial and let $S=S^{-1}$ contain $1$ and generate $G$. For $X\Ge\max(1,\log|G|)$,
\begin{equation}\label{eq:diameter-comparison}
 \sqrt 2 D_0(S)\Le\Delta(G,S)\Le 200X D_0(S).
\end{equation}
\end{lemma}
\begin{proof}
Write $\Delta=\Delta(G,S)$. For any unit vector in the representation the mean of its translates vanishes. Its mean squared displacement is therefore $2$. Each displacement is at most $\Delta$ times the largest generator displacement. Taking a minimizing vector proves the lower bound.

Since $D_0(S)^{-1}\Le2$, the upper bound holds if $\Delta\Le100X$. Otherwise set $b=\lfloor\Delta/(20X)\rfloor$ and $L=\lceil2X\rceil$, so
\[
 2Lb\Le6Xb<\Delta,\qquad h(B_{Lb})\Le X<L\log2.
\]
Lemma~\ref{lem:1-2-cutoff} gives $D_0(S)^{-1}\Le3/b$. Now $b\Ge\Delta/(25X)$, as required.
\end{proof}

\section{Support and representation degrees}\label{sec:13}
For a classical simple group $P$ take the natural cover $\widetilde P$ of type $\mathrm{SL}$, $\mathrm{SU}$, $\mathrm{Sp}$ or $\Omega$ on its natural module of dimension $a$ over the full scalar field. In even characteristic use the symplectic realization for odd-dimensional orthogonal groups. We only need sufficiently large $a$. The natural action of the cover is irreducible, the kernel of $\widetilde P\to P$ consists of scalars and $a^2\ll\log|P|$ \citep[Chapters 1 and 3]{Wilson}.

\begin{definition}\label{def:13-support}
For $x\in P$ with lift $Y$, define its \emph{support} by
\[
 p(x)=\min_{\lambda}\operatorname{rank}(Y-\lambda I),
\]
where $\lambda$ ranges over the algebraic closure of the scalar field. We say $x$ has \emph{large support} if $p(x)>\delta a$, where $\delta=2^{-32}$.
\end{definition}

Support is independent of the lift and invariant under conjugation and inversion. It vanishes exactly at $1$. The rank inequality for products gives $p(xy)\Le p(x)+p(y)$ by using the product of the two minimizing scalars. If $p(x)<a/2$, the eigenspace of dimension greater than $a/2$ is unique. The Frobenius of the full scalar field fixes its eigenvalue. Rescaling $Y$ over the scalar field therefore gives $\operatorname{rank}(Y-I)=p(x)$. The rescaled matrix represents the same projective map, though it may lie outside the cover.

\begin{lemma}\label{lem:13-degree}
Let $T$ be a nonabelian finite simple group other than an alternating group. If $T$ admits a nontrivial complex representation of degree $n$, then $\log |T|\ll \log^2(2n)$. In particular there is an absolute $C_*>1$ such that
\[
n\Le X^{10}\ \Longrightarrow\ \log |T|\Le C_* (\log X)^2.
\]
\end{lemma}

\begin{proof}
By the classification \citep[Chapters 1 and 3]{Wilson} it suffices to consider groups of Lie type and a finite list. In Lie rank $r$ and field parameter $q$ the order formulas give $\log|T|\ll r^2\log q$. The Landazuri--Seitz bound as stated by Nikolov and Pyber \citep[p.~1064]{NikolovPyber} gives $r\log q\ll \log(2n)$. This proves the estimate since $q\Ge2$. Absorb the finite list in the constant.
\end{proof}

\begin{lemma}\label{lem:13-simultaneous}
Let $P$ be a classical simple group of sufficiently large natural dimension $a$ with any generators. For any list $x_1,\ldots,x_k$ of nonidentity elements of $P$ and $z\ne1$, a word $g$ of length at most $a^{4k}$ satisfies
\[
[x_i,gzg^{-1}]\ne1
           \quad\text{for at least } k/3\text{ indices }i.
\]
\end{lemma}

\begin{proof}
For each $i$ put $C_P(x_i)$ in a maximal subgroup. The action on its cosets is faithful and primitive, with nonalternating simple socle $P$. For a uniform $g$, the probability of $gzg^{-1}$ belonging to that subgroup is the fixed point ratio of $z$, at most $4/7$ by Burness \citep[Corollary~2.4]{Burness}. Thus some conjugator succeeds on a set $J$ of at least $k/3$ indices.

Choose lifts $Y_i,Z$ of $x_i,z$. At a conjugate $Z'$ of $Z$, success means the matrices $Y_i Z'$ and $Z'Y_i$ are not proportional. For each $i\in J$ fix a two-row minor of these vectorized columns which is nonzero at the chosen conjugate. Their product is a linear functional of $(Z')^{\otimes 2|J|}$. Conjugation on endomorphisms factors through $P$. Starting at $Z^{\otimes 2|J|}$, the spans of the orbit under words of length at most $j$ stabilize within $a^{4|J|}$ steps, the ambient dimension. Equality at consecutive steps implies invariance under all letters. If the functional vanished on all these words, it would vanish on the entire orbit, contrary to the choice of the minors.
\end{proof}
\chapter{Local unitary models on a word ball}\label{sec:models}
Suppose we know the size of one word ball, with no bound on the order of the ambient group. We seek a low-dimensional subspace of the regular representation which the generators almost preserve and on which their compressions distinguish nonidentity letters from scalar operators.

We use the short commutators and nearly invariant projections of Eberhard's local approximation argument \citep{Eberhard}. For related local actions in growth estimates see Gupta \citep{Gupta}. If no projection separates the letters, a random walk forces a drop in energy. After each drop we adjoin a letter and its inverse to an auxiliary alphabet. Lemma~\ref{lem:1-2-cutoff} will keep these letters short in the original metric.

\section{Separating projections}\label{sec:21}
\leavevmode\phantomsection\label{hyp:21-window}%
Let $P\ne1$ be a finite group generated by $S=S^{-1}\ni1$. In this chapter $X$ is a local integer parameter tending to infinity. For a fixed integer $C_{\mathrm{amp}}\Ge1000$ set
\begin{equation}\label{eq:3-window}
 Q=X^{C_{\mathrm{amp}}},\qquad u=\log Q,\qquad
 h=\log|S^{Q^{3000}}|\Le X.
\end{equation}
Assume that every nontrivial normal subgroup of $P$ has trivial centralizer and contains a point outside $S^{Q^{3000}}$. In particular this ball is proper. We will use $X^b\Le Q^{b/1000}$ for each $b\Ge0$.

Let $U$ be the left regular representation on the orthogonal complement $\mathcal H$ of the constants in $\mathbb R^P$ with counting measure. Put $L_w(g)=\norm{(U_g-I)w}$. For operators use the additive commutator $[A,B]_{\mathrm{add}}=AB-BA$.

\begin{lemma}\label{lem:2-1-initial}
There is a unit vector $v_0$ in $\mathcal H$ such that
\[
 \max_{s\in S}L_{v_0}(s)\Le3Q^{-1900},\qquad
 L_{v_0}(g)<1\ \Longrightarrow\ |g|_S\Le Q^{1902}.
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:1-2-cutoff} with $L=2X$ and $b=Q^{1900}$. Indeed $2Lb<Q^{1902}<\Delta(P,S)$ and $\log|S^{Lb}|\Le X<L\log2$ by \eqref{eq:3-window} and the normal subgroup hypothesis.
\end{proof}

\begin{definition}\label{def:21-alphabet}
An initial alphabet $\mathcal A_0$ is a symmetric subset of $S$ containing $1$ with $|\mathcal A_0|\Le20X$ and $S\subseteq\mathcal A_0^{4X}$. Subsequent alphabets $\mathcal A_q$, $1\Le q\Le X$, successively adjoin a letter and its inverse, each of $S$-length at most $Q^{1902}$. These are lists with multiplicities. We denote the current alphabet by $\mathcal A$, so $|\mathcal A|\Le22X$.

We shall use a center $v$ that may change with the alphabet. Write
\begin{equation}\label{eq:3-cocycle}
 \beta_z(g)=(U_g-I)(v+z),\qquad \beta=\beta_0,\qquad
 \beta_z(gg')=\beta_z(g)+U_g\beta_z(g').
\end{equation}
In particular each $L_w$ is subadditive on products and unchanged by inversion.

\end{definition}

\begin{lemma}\label{lem:21-covering}
There exists an initial alphabet. For any such alphabet and $1\ne x\in S^{Q^{2000}}$, the elements $x^g$ for $g\in\mathcal A_0^{2X}$ generate its normal closure. For each $y\ne1$ at least one of them fails to commute with $y$.
\end{lemma}
\begin{proof}
Start with $C=\{1\}$ and $j=1$. While some $y\in S$ lies outside $C^{2j}$, the sets $C^j,C^jy$ are disjoint. Adjoin $y,y^{-1}$ to $C$ and increment $j$. The new power contains both sets. At $j=2X$ we would have $|S^{2X}|\Ge2^{2X-1}>e^X$, so the process stops earlier. Thus $|C|\Le4X$ and $S\subseteq C^{4X}$, which in particular shows that $C$ generates.

For any initial alphabet apply part~2 of Lemma~\ref{lem:1-1-short-closure} to $B=\mathcal A_0$, $A=\{x\}$ and $V_s=S^{\lfloor s\rfloor}$. With $L=2X$, $r=1$ and $t=Q^{2000}$ the required log size is at most $X<L\log2$, since $L(t+2Lr)<Q^{3000}$. The centralizer condition in Section~\ref{hyp:21-window} gives the final assertion.
\end{proof}

\begin{definition}\label{def:21-projections}
Fix an integer $10^5\Le r\Le X^2$. An admissible projection is a nonzero real orthogonal projection $E$ on $\mathcal H$ satisfying
\[
 \operatorname{rank}E<r,\qquad
 \max_{g\in S}\norm{[E,U_g]_{\mathrm{add}}}\Le Q^{-6}.
\]
Call it separating if on the complexification we have
\[
 \norm{E(U_x-\lambda I)E}>10^{-4}
             \quad (1\ne x\in S,\ |\lambda|=1).
\]
All norms of real operators are unchanged by complexification.
\end{definition}

\leavevmode\phantomsection\label{hyp:21-failure}%
For a contradiction assume that separation fails at the following rank. Fix an initial alphabet and take
\begin{equation}\label{eq:3-rank}
 r=\max\{10^5,\lceil2\cdot10^5 h/u\rceil\}\Le X^2.
\end{equation}
We allow the possibility that there are no admissible projections.

\leavevmode\phantomsection\label{def:21-depth}%
Set $I_0=\lceil\sqrt u\rceil$. At stage $q$, a segment starts at $x_0\ne1$ and consists of
\[
 x_{i+1}=[x_i,x_i^{h_i}]\ne1,\qquad
 h_i\in\mathcal A_0^{2X},\qquad 0\Le i<I_0.
\]
At each later stage the two added letters are the preceding endpoint $x_{I_0}$ and its inverse, and this endpoint is the next $x_0$. A stage may thus be started whenever the endpoint has $S$-length at most $Q^{1902}$.

\begin{lemma}\label{lem:21-witnesses}
One can choose the first $x_0$ of $\mathcal A_0$-length at most $X^6$, and form a segment whenever the stage can be started. In the current alphabet all elements of the current and preceding segments have length at most $Q^2$. For each admissible projection $E$ which also satisfies
\[
 \max_{g\in\mathcal A}\norm{[E,U_g]_{\mathrm{add}}}\Le Q^{-6},
\]
one has $\norm{(U_{x_i}-I)E}\Le2Q^{-1}$ throughout the current segment.
\end{lemma}
\begin{proof}
In constructing the first term use the initial alphabet. For each admissible $E$, a word of length at most $Q^2$ has commutator norm with $E$ at most $Q^{-4}$ by telescoping.

\emph{Choosing a list.} Start with no entries. Add an admissible $E_j$ if some $w_j$ of length at most $Q^2$ satisfies
\[
 \norm{(U_{w_j}-I)E_k}\Le Q^{-2}\quad(k<j),
     \qquad \norm{(U_{w_j}-I)E_j}>Q^{-1}.
\]
The list has fewer than $\lceil2X\rceil$ entries. Form all products of the first $\lceil2X\rceil$ witnesses taken or omitted in increasing order. Cancel a common prefix of two different choices. At the first differing index $j$, the displacement on $E_j$ exceeds $Q^{-1}$. The suffixes together change the comparison by at most $2\lceil2X\rceil Q^{-2}$, using
\[
 \norm{(U_{ab}-I)E}\Le\norm{(U_a-I)E}+\norm{(U_b-I)E}.
\]
All products would be distinct inside $S^{2XQ^2}$, contradicting $2^{2X}>e^X$. At termination, a word of length at most $Q^2$ moving each listed projection by at most $Q^{-2}$ moves every admissible projection by at most $Q^{-1}$.

\emph{Improving one witness.} By failure of separation, each listed projection $E$ has a nonidentity witness $x\in S$ whose compression is within $10^{-4}$ of a unit scalar. Its length is at most $\lceil4X\rceil$. For two nonidentity inputs of $S$-length at most $Q^{2000}$, Lemma~\ref{lem:21-covering} lets us conjugate the second by an element of length at most $\lceil2X\rceil$ so that the commutator is nonidentity.

For each admissible $E$ put $a(g)=\min_{|\lambda|=1}\norm{(U_g-\lambda I)E}$. For words of length at most $Q^2$,
\[
 a(x^g)\Le a(x)+2Q^{-4},\qquad
 \norm{(U_{[x,y]}-I)E}\Le2a(x)a(y)+O(Q^{-4}).
\]
The first inequality moves $E$ past $U_g^*$. For the second use $U_{[x,y]}-I=(U_xU_y-U_yU_x)U_x^*U_y^*$. Move $E$ past the last two factors and subtract a minimizing scalar from each operator in the additive commutator. Inserting $E$ between the factors in either product costs at most $2Q^{-4}$ as the off-diagonal norms are at most $Q^{-4}$.

The witness for $E$ has $a(x)\Le2\cdot10^{-4}$ by the same off-diagonal bound. Repeated commutation with a short conjugate thus gives full displacement at most $Q^{-3}$ in $O(\log u)$ steps. Indeed, with $b_0=2\cdot10^{-4}$ and $b_j$ the displacement after $j\Ge1$ steps, induction gives
\[
 b_{j+1}\Le2b_j^2+C Q^{-4},\qquad
 b_j\Le (3b_0)^{2^j}/3+2C Q^{-4},
\]
for an absolute $C$ and large $X$.

\emph{Combining the witnesses.} Use a balanced binary tree on the resulting elements. At each merge take a nonidentity commutator with a short conjugate of the second input. Since $a(g)\Le2$, displacement at most $b$ on either input gives output displacement at most $4b+O(Q^{-4})$ on the same projection.

The depth is at most $\lceil\log_2\lceil2X\rceil\rceil$, so the root $x_0$ has displacement at most $Q^{-2}$ on all listed projections. If there are none, use any nonidentity letter of the initial alphabet.

Each improvement or merge takes an input length bound $a$ to at most $4a+8X$. With $O(\log u)$ improvements this gives length $X^{1+o(1)}$ before the tree, and $O(X^2)$ times this after the tree. Hence the root has length at most $X^6$. The stopping rule gives $\norm{(U_{x_0}-I)E}\Le Q^{-1}$ there for every admissible projection.

At any stage the starting term has current length at most $X^6$. Form the segment using Lemma~\ref{lem:21-covering}. Intermediate lengths are at most $4^{I_0}(X^6+4X)<Q^2$, so their $S$-lengths are at most $Q^{1904}$, justifying each conjugation. All earlier alphabets remain in the current one. Thus for $E$ as in the statement we have the commutator bound $Q^{-4}$ on every word used in any of these segment recursions. Starting at the first root, the same quadratic estimate preserves $2Q^{-1}$ at each step, including the transitions between stages.
\end{proof}

\section{Two consecutive commutators}\label{sec:22}
Suppose separation fails as in Section~\ref{hyp:21-failure}. Consider one segment from Lemma~\ref{lem:21-witnesses}. If the final energy is comparable with the initial energy up to a fixed power of $Q$, we can find adjacent terms whose displacements can be tested with the same pair of probability laws.

\leavevmode\phantomsection\label{def:22-geometric}%
Write $\sigma$ for the probability law on the group obtained by taking a uniform position in the current alphabet $\mathcal A$. For $a>1$, define
\begin{equation}\label{eq:3-geometric}
 \nu_a=\sum_{j\Ge0}a^{-1}(1-a^{-1})^j\sigma^{*j},
 \qquad n=Q^{200},\qquad \nu=\nu_{2n}.
\end{equation}
Here $\sigma^{*0}$ is the point mass at $1$, and $\rho*\tau$ is the law of $gh$ for independent $g\sim\rho$ and $h\sim\tau$. The walk with endpoint law $\nu_a$ has a random number of steps, of mean $a-1$, independent of its letters. Every $\nu_a$ is symmetric and has full support.

\begin{lemma}\label{lem:22-walk-bounds}
For $1<b<a$ one has
\[
 \nu_b*\nu_a\Le(1-b/a)^{-1}\nu_a.
\]
If $|h|_{\mathcal A}\Le\lceil2X\rceil$, then $\nu(h)\Ge e^{-X^2}$ and $\nu*\delta_h\Le e^{X^2}\nu$.
\end{lemma}
\begin{proof}
In the convolution, the coefficient of $\sigma^{*j}$ divided by its coefficient in $\nu_a$ is
\[
 \frac1b\sum_{k=0}^j\biggl(\frac{1-1/b}{1-1/a}\biggr)^k
        \Le\frac{a-1}{a-b}.
\]
For a single letter $s$, the recursion $\nu=\delta_1/(2n)+(1-1/(2n))\nu*\sigma$ bounds $\nu*\delta_s$ by $|\mathcal A|(1-1/(2n))^{-1}\nu$. For a prescribed word of length $j\Le\lceil2X\rceil$ its walk probability is at least
\[
 (2n)^{-1}(1-1/(2n))^j|\mathcal A|^{-j}.
\]
The negative logarithm is $O(u+X\log X)=o(X^2)$. The translation bound follows by iteration of the single-letter bound.
\end{proof}

\begin{lemma}\label{lem:2-2-mean-square}
Write $\mathcal E(w)=\mathbb E_{s\sim\sigma}L_w(s)^2$. For $a>1$,
\[
 \mathbb E_{d\sim\nu_a}L_w(d)^2\Le(a-1)\mathcal E(w).
\]
\end{lemma}
\begin{proof}
The operator $P_\sigma=\mathbb E_\sigma U_s$ is a self-adjoint contraction. At length $j$ the expectation is $2\langle w,(I-P_\sigma^j)w\rangle$. Apply $1-t^j\Le j(1-t)$ on $[-1,1]$ and average over $j$.
\end{proof}

\leavevmode\phantomsection\label{def:22-energies}%
At stage $0\Le q\Le X$, put
\[
 b_q^+=X^{700}-4qX^{600},\qquad b_q^-=b_q^+-X^{600},
 \qquad a_*=nX^{500}.
\]
Use the current segment $x_0,\ldots,x_{I_0}$ with center $v=v_q$. For $b_q^-\Le b\Le b_q^+$, $0\Le c\Le2X^{-100}$ and $Q^{-1/100}\Le\lambda\Le1$, let $\mathcal P_b$ consist of the probability measures bounded pointwise by $e^b\nu$. Set
\begin{equation}\label{eq:3-energies}
 \begin{aligned}
 A_j(b,z)&=\max_{\rho\in\mathcal P_b}
                  \mathbb E_{g\sim\rho}\norm{\beta_z(x_j^g)}^2,\\
 F_j(b,c)&=\min_{\norm{z}\Le c} A_j(b,z),\\
 G_i(b,c,\lambda)&=\min_{\norm{z}\Le c}
      \bigl(A_i(b,z)+\lambda A_{i-1}(b,z)\bigr)
                         \qquad(1\Le i\Le I_0).
 \end{aligned}
\end{equation}
These extrema exist by compactness and continuity. The maximum over the probability polytope is a maximum of finitely many convex quadratic functions of $z$.

\begin{definition}\label{def:2-2-entry}
Take $v_0$ from Lemma~\ref{lem:2-1-initial}. The entry estimates at stage $q$ are
\begin{equation}\label{eq:3-entry}
 \norm{v_q-v_0}\Le X^{-90},\qquad
 d_q:=\sqrt{a_*\,\mathcal E(v_q)}\Le(1+10q)X^{-100},\qquad
 B_q:=A_0(b_q^+,0)\Le Q^{-3200}.
\end{equation}
A drop means $F_{I_0}(b_q^-,2X^{-100})<Q^{-1000}B_q$.
\end{definition}

\begin{lemma}\label{lem:22-range}
The entry estimates hold at stage zero. At any stage where they hold, for all allowed parameters,
\[
 e^{-3X}\Le F_j(b,c),\qquad
 F_i(b,c)\Le G_i(b,c,\lambda)
    \Le17 F_{i-1}(b+X^2,c)\quad(b+X^2\Le b_q^+).
\]
For $b+(I_0+1)X^2\Le b_q^+$ the upper bound on all these minima is $17^{I_0+1} B_q\Le Q^{-3100}$.
\end{lemma}
\begin{proof}
At stage zero Lemma~\ref{lem:2-1-initial} gives $d_0\Le3Q^{-1800}X^{250}<X^{-100}$. For any $\rho\in\mathcal P_{b_0^+}$ multiply path probabilities by $\rho(g)/\nu(g)$ at the endpoint. The event that the path has more than $nX^{705}$ steps then has probability at most $\exp(b_0^+-X^{705}/2)\Le e^{-X^{704}}$. Otherwise $x_0^g$ has $S$-length at most $2nX^{705}+Q^2\Le Q^{201}$. Thus $B_0\Le9Q^{-3398}+4e^{-X^{704}}\Le Q^{-3200}$.

For the lower bound, the short conjugates of $x_j$ in Lemma~\ref{lem:21-covering} generate its normal closure since $|x_j|_S\Le Q^{1904}$. Together with inverses and $1$, they have a product of length at most $\lceil e^X\rceil+1$ outside $S^{Q^{3000}}$. Otherwise their balls keep growing by at least one point per step, exceeding $e^X$, or have filled a normal subgroup contained in that ball. Both are impossible.

The product has displacement at least one at $v_0$, hence at least $1/2$ at $v_q+z$. By subadditivity some short conjugate has displacement at least $e^{-X}/4$, and the point mass at its conjugator is allowed by Lemma~\ref{lem:22-walk-bounds}. This gives the lower bound, including for the first energy at $q=X$.

For the upper comparison use $x_i^g=[x_{i-1}^g,x_{i-1}^{gh_{i-1}}]$ and
\[
 \norm{\beta_z([p,p'])}\Le2(\norm{\beta_z(p)}+\norm{\beta_z(p')}).
\]
Right translation by $h_{i-1}$ sends $\mathcal P_b$ into $\mathcal P_{b+X^2}$ by Lemma~\ref{lem:22-walk-bounds}. Thus $A_i(b,z)\Le16A_{i-1}(b+X^2,z)$. Adding the term with coefficient $\lambda$ and minimizing proves the comparison. Iterating before minimization and testing at zero gives the asserted upper bound, since $I_0=o(u)$.
\end{proof}

\leavevmode\phantomsection\label{def:22-parameters}%
Work at a stage satisfying the entry estimates. Take $N=X^4$ and grid points
\[
 b(j)=b_q^-+jX^3,\qquad c(j)=2X^{-100}-j\delta,\qquad
 \delta=X^{-106},\qquad 0\Le j\Le N+1.
\]
Thus $b(j)+(I_0+1)X^2\Le b_q^+$ and $c(j)\Ge X^{-100}$. Fix $1\Le i\Le I_0$, $0\Le j<N$ and $Q^{-1/100}\Le\lambda\Le1$. Write
\[
 b=b(j),\quad c=c(j),\quad b'=b+X^3,\quad
 G=G_i(b,c,\lambda),\quad G'=G_i(b',c-\delta,\lambda).
\]
A selection is successful if
\begin{equation}\label{eq:3-selection}
 G'=(1+o(1))G,\qquad
  \lambda A_{i-1}(b',z')=o(G'),
\end{equation}
for every minimizer $z'$ in the definition of $G'$.

\begin{lemma}\label{lem:22-selection}
If a stage satisfying the entry estimates has no drop, there is a successful selection. The errors tend to zero uniformly over such stages.
\end{lemma}
\begin{proof}
Choose $i$ uniformly from $1,\ldots,I_0$, $j$ uniformly from $0,\ldots,N-1$ and $\lambda$ uniformly from the first $\lfloor u/100\rfloor$ terms of $1,1/2,1/4,\ldots$, independently. Thus $\lambda/2\Ge Q^{-1/100}$. Passing to $b',c-\delta$ advances one grid step. Both changes increase the minimum weakly, so telescoping and Lemma~\ref{lem:22-range} give
\[
 0\Le\mathbb E\log(G'/G)\ll X/N=o(1).
\]
At any minimizer $z'$ for $G'$, halving $\lambda$ saves at least $\lambda A_{i-1}(b',z')/2$. With $G''=G_i(b',c-\delta,\lambda/2)$ we get
\[
 \frac{\lambda A_{i-1}(b',z')}{2G'}\Le1-G''/G'\Le\log(G'/G'').
\]
At fixed $i,j$ the logarithm telescopes in $\lambda$. Put $F_i[j]=F_i(b(j),c(j))$. By Lemma~\ref{lem:22-range}, the average is at most
\[
 \frac{\log 17+\log F_{i-1}[j+2]-\log F_i[j+1]}
    {\lfloor u/100\rfloor}.
\]
Indeed $b(j+2)\Ge b'+X^2$ and $c(j+2)\Le c-\delta$. Replacing $j+2$ by $j+1$ in the numerator costs $O(X/N)$ on averaging over $j$. The remaining differences telescope in $i$. Now $F_0[j+1]\Le B_q$ and $F_{I_0}[j+1]\Ge F_{I_0}[0]\Ge Q^{-1000} B_q$ by the absence of a drop. Thus
\[
 \mathbb E\log(G'/G'')\Le
   \frac{\log17+O(X/N)+1000u/I_0}{\lfloor u/100\rfloor}=o(1).
\]
Take a triple with the sum of the nonnegative logs at most its mean. It works for all minimizers.
\end{proof}

\begin{lemma}\label{lem:22-uniform-laws}
For a successful selection there are $\rho_+,\rho_-\in\mathcal P_b$ such that for every $\norm{z}\Le c$,
\[
 \mathbb E_{\rho_+}\norm{\beta_z(x_i^g)}^2
    +\lambda\mathbb E_{\rho_-}\norm{\beta_z(x_{i-1}^g)}^2\Ge G.
\]
\end{lemma}
\begin{proof}
Index the vertices of $\mathcal P_b\times\mathcal P_b$ by $j$ and let $f_j(z)$ be the displayed left side at vertex $j$. We have $\min_z\max_j f_j(z)=G$. The set of all vectors $(f_j(z))_j$ for feasible $z$, enlarged by the nonnegative orthant, is convex by componentwise convexity. It is closed by compactness of the feasible ball. It is disjoint from the open convex box where all coordinates are less than $G$.

Orient a separating hyperplane toward the enlarged set. Its normal has nonnegative entries since the set is closed under addition of the nonnegative orthant. Normalize its entries to sum to one. The supremum on the open box is $G$, so this convex combination of the vertex functions is at least $G$ throughout the ball. Combine the corresponding vertex laws with the same coefficients.
\end{proof}

\section{A symmetric walk with small drift}\label{sec:23}
Within a stage with the entry estimates and no drop, keep a successful selection from Lemma~\ref{lem:22-selection} and a pair of laws from Lemma~\ref{lem:22-uniform-laws}. Fix a minimizer $z'$ for $G'$. We construct one probability measure and one translated vector that work at all subsequent walk lengths.

\leavevmode\phantomsection\label{def:23-paths}%
With $b,i$ as in the successful selection \eqref{eq:3-selection}, set $x=x_{i-1}$ and $\tau_\pm=\nu_n*\rho_\pm$. Let $\mathcal L$ list the laws $\tau_+$ and $\tau_+*\delta_{h_{i-1}}$, counting both even if equal. For each $\tau$ in the list define the path measure $\mathbb P_\tau$ as follows. Start with the geometric walk for $\nu=\nu_{2n}$, with length $J$ and independent letters $s_j$ of law $\sigma$, and use left increments
\[
 g_0=1,\qquad g_{j+1}=s_{j+1}g_j.
\]
Multiply each path probability by $\tau(g_J)/\nu(g_J)$. The endpoint now has law $\tau$. Write $\mathbb P_{\mathrm{old}}$ for the original measure. Define
\begin{equation}\label{eq:3-occupation}
 \omega_\tau=\frac1{nX^{705}}\mathbb E_\tau\sum_{j=0}^J\delta_{g_j}
           +\biggl(1-\frac{\mathbb E_\tau(J+1)}{nX^{705}}\biggr)\nu.
\end{equation}
Expectations of path variables with subscript $\tau$ are taken under $\mathbb P_\tau$.

\begin{lemma}\label{lem:23-occupation}
The path density is at most $2e^{b+X^2}$, and
\[
 D_{\mathrm{KL}}(\mathbb P_\tau\Vert\mathbb P_{\mathrm{old}})\Le b+2X^2,\qquad
 \mathbb E_\tau(J+1)\Le nX^{705}.
\]
The measure $\omega_\tau$ is a probability bounded by $5e^{b+X^2}\nu$. Here the relative entropy of $p$ with respect to $q$ is $\sum p\log(p/q)$ on the support of $p$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:22-walk-bounds}, $\tau_\pm\Le2 e^b\nu$ and right translation by $h_{i-1}$ costs at most $e^{X^2}$. This proves the density and entropy estimates. Under the original measure $\Pr(J\Ge j)\Le e^{-j/(2n)}$. Sum the tails under the changed measure up to $\lceil n X^{702}\rceil$ using one, and thereafter using $2e^{b+X^2-j/(2n)}$. This gives the stated mean bound since $b\Le X^{700}$. In particular $\mathbb P_\tau(J>nX^{705})\Le e^{-X^{704}}$.

Under the original measure, the expected occupation measure is
\[
 \sum_{j\Ge0}(1-1/(2n))^j\sigma^{*j}=2n\nu.
\]
Using the path density bound and adding the remaining mass shows that $\omega_\tau$ has the asserted properties.
\end{proof}

\leavevmode\phantomsection\label{def:23-step-law}%
For a law $\rho$ let $L_j(\rho)$ denote the law of $x_j^g$ or its inverse, equally likely after sampling $g\sim\rho$. Put
\begin{equation}\label{eq:3-steps}
 \begin{aligned}
 \alpha&=Q^{-1/20},\qquad Z=1+\lambda+4\alpha,\\
 Z\mu&=L_i(\tau_+)+\lambda L_{i-1}(\tau_-)
      +\alpha\sum_{\tau\in\mathcal L}
          \bigl(L_{i-1}(\tau)+L_{i-1}(\nu_n*\omega_\tau)\bigr),\\
 A(z)&=\mathbb E_{y\sim\mu}\norm{\beta_z(y)}^2.
 \end{aligned}
\end{equation}
Call the first term of $Z\mu$ the principal term. In expectations divide each coefficient by $Z$.

\begin{lemma}\label{lem:23-domination}
Each law of a conjugating parameter in $\mu$ is bounded by $10e^{b+X^2}\nu$ and hence belongs to $\mathcal P_{b'}$. For $1<a<n$, independent $d\sim\nu_a$ and $y\sim\mu$ satisfy
\[
 \operatorname{Law}(dyd^{-1})\Le(1-a/n)^{-1}\mu.
\]
\end{lemma}
\begin{proof}
The bounds on the occupation measure \eqref{eq:3-occupation} in Lemma~\ref{lem:23-occupation} and the inequality $\nu_n*\nu\Le2\nu$ give the density assertion, since $b'-b=X^3$. Each parameter law has the form $\nu_n*\rho$ for a probability $\rho$, including the right translate $\tau_+*\delta_{h_{i-1}}$. Conjugating by $d$ inserts an extra left factor $\nu_a$, which is absorbed using $\nu_a*\nu_n\Le(1-a/n)^{-1}\nu_n$ from Lemma~\ref{lem:22-walk-bounds}. Inversion commutes with conjugation.
\end{proof}

\begin{lemma}\label{lem:23-translated-minimum}
Put $c_0=c-\delta/2$. Then
\[
 (1-o(1))G\Le Z\min_{\norm{z}\Le c_0}A(z)
                 \Le ZA(z')\Le(1+o(1))G.
\]
\end{lemma}
\begin{proof}
At $z'$ the first two terms together contribute at most $G'$ to $ZA(z')$ by Lemma~\ref{lem:23-domination}. Each of the remaining four terms contributes at most $\alpha G'/\lambda$. Since $\alpha/\lambda\Le Q^{-0.04}$, the upper bound follows from the successful comparison.

For the lower bound keep only the first two terms in \eqref{eq:3-steps}. Use the same $d\sim\nu_n$ for their left convolution. Conditional on $d$, orthogonality reduces the two energies at $v+z$ to the energies for $\rho_+,\rho_-$ at $U_d^*(v+z)$. Inverting a group element does not change its displacement norm. By Lemma~\ref{lem:2-2-mean-square} and the entry bounds \eqref{eq:3-entry},
\[
 \mathbb E_d\norm{\beta(d)}^2\Le n\mathcal E(v)\Le X^{-500}=o(\delta^2).
\]
So except with probability $o(1)$,
\[
 \norm{U_d^*(v+z)-v}\Le\norm{z}+\norm{\beta(d)}\Le c_0+\delta/2=c.
\]
Thus Lemma~\ref{lem:22-uniform-laws} gives the bound $G$ conditionally on each such $d$. The excluded paths have probability $o(1)$, and all energies are nonnegative.
\end{proof}

\leavevmode\phantomsection\label{def:23-center}%
Let $z$ minimize $A$ on $\norm{z}\Le c_0$, with $c_0=c-\delta/2$. Write
\begin{equation}\label{eq:3-center}
 w=v+z,\qquad b_y=(U_y-I)w,\qquad
 F=A(z),\qquad B=\mathbb E_\mu(U_y-I)^*(U_y-I).
\end{equation}

\begin{lemma}\label{lem:23-drift}
There is a number $t\Ge0$ satisfying
\[
 \begin{gathered}
      Bw=-tz,\qquad t\Le X^{206}F,\qquad G/3\Le F\Le2G,\\
      \norm{\mathbb E_\mu b_y}\Le Q^{-700}\sqrt F,\qquad
      \mathbb E_\mu\norm{(U_y-I)(z'-z)}^2=o(F).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
To compare $F$ and $G$, use Lemma~\ref{lem:23-translated-minimum} and $1\Le Z\Le2+o(1)$. The gradient at $z$ is $2Bw$. Minimizing on the ball gives $Bw=-tz$ with $t\Ge0$, taking $t=0$ in the interior. Expansion gives
\[
 o(F)=A(z')-A(z)=2t\langle z,z-z'\rangle+
                  \mathbb E_\mu\norm{(U_y-I)(z'-z)}^2.
\]
If $t>0$, then $\norm{z}=c_0$ and $\norm{z'}\Le c_0-\delta/2$, so the first term is at least $tc_0\delta$. This proves both the bound on $t$ and the mean square comparison since $c_0\Ge X^{-100}$ and $\delta=X^{-106}$. By symmetry $B=2(I-\mathbb E_\mu U_y)$, whence $\mathbb E_\mu b_y=tz/2$. By Lemma~\ref{lem:22-range},
\[
 \frac{\norm{\mathbb E_\mu b_y}}{\sqrt F}
   \ll X^{106}\sqrt F
   \ll X^{106}Q^{-1550}\Le Q^{-700}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:23-tails}
The terms other than the principal term contribute $o(F)$ to the energy. In addition,
\[
 \mathbb E_\mu\norm{b_y}^2\mathbf1_{\{\norm{b_y}>10\sqrt F\}}
               =o(F).
\]
Under the principal term any events of probability $o(1)$ contribute $o(F)$ to its energy.
\end{lemma}
\begin{proof}
At $z'$ the secondary terms together contribute at most
\[
 Z^{-1}\bigl(o(G')+4\alpha G'/\lambda\bigr)=o(F),
\]
by the successful selection and Lemma~\ref{lem:23-domination}. Changing the center costs $o(F)$ in mean square by Lemma~\ref{lem:23-drift}. The triangle inequality in $L^2$ proves the first assertion.

Let $E_0=\{g:\norm{\beta_{z'}(x_i^g)}^2>2G'\}$. Since $\tau_+\Le2 e^b\nu$, a probability $\tau_+(E_0)\Ge2e^{b-b'}$ would place the conditional law in $\mathcal P_{b'}$. This would contradict $A_i(b',z')\Le G'$. Hence the exception has probability at most $2e^{-X^3}$, and its energy is at most $32e^{-X^3}=o(F)$. Indeed $\log(1/F)\Le3X+\log3$ by Lemmas~\ref{lem:22-range} and~\ref{lem:23-drift}, while $\norm{v+z'}\Le2$.

The principal displacement at $z'$ outside this exception is at most $\sqrt{2G'}\Le3\sqrt F$, also for the inverse. Its energy on any event of vanishing probability is $o(F)$. The same holds at $z$ by the mean square comparison. A displacement larger than $10\sqrt F$ at $z$ outside the exception requires a change larger than $7\sqrt F$, an event of probability $o(1)$ by Markov's inequality. Adding the secondary energy gives the claimed tail bound.
\end{proof}

\section{Two averages of the second moment}\label{sec:24}
Use the symmetric law \eqref{eq:3-steps} and the center in \eqref{eq:3-center}. We smooth the second moment in two ways. One average uses the steps of the walk. The other gives uniform control on the auxiliary alphabet. A quadratic minimization lets us compare them.

\leavevmode\phantomsection\label{def:24-averages}%
Use the real Hilbert space of operators on $\mathcal H$, with inner product $\operatorname{tr}(A^*B)$. Write $\norm{A}_1$ for the sum of the singular values. For $Q^{20}\Le l\Le Q^{30}$ put
\[
 \begin{aligned}
 C&=\mathbb E_\mu b_y b_y^*,\qquad
 \mathcal T_g(A)=U_g A U_g^*,\qquad
 \Phi=\mathbb E_\mu\mathcal T_y,\qquad \Phi_\sigma=\mathbb E_\sigma\mathcal T_s,\\
 V^{(0)}&=(I+(l-1)(I-\Phi))^{-1} C,\qquad
 a=n X^{-100},\qquad V^{(1)}=\mathbb E_{d\sim\nu_a}\mathcal T_d V^{(0)}.
 \end{aligned}
\]
Both averaging maps are self-adjoint contractions by symmetry. In particular
\begin{equation}\label{eq:3-resolvents}
 V^{(0)}=\frac1l\sum_{j\Ge0}(1-1/l)^j\Phi^j(C),\qquad
 V^{(1)}=(I+(a-1)(I-\Phi_\sigma))^{-1} V^{(0)}.
\end{equation}
Both operators are positive semidefinite of trace $F$.

\begin{lemma}\label{lem:24-rotated-moment}
For $d\sim\nu_a$,
\[
 \norm{\mathbb E_d\mathcal T_d C-C}_1\ll X^{-50}F.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:23-domination}, symmetry of $\nu_a$ and $a/n=X^{-100}$,
\[
 \mathbb E_d\langle U_dw,B U_dw\rangle
      =\mathbb E_{d,y}\norm{(U_{d^{-1}yd}-I)w}^2
      \Le(1-a/n)^{-1} F.
\]
Write $q_d=U_dw-w$. Expand the left side using $Bw=-tz$ from Lemma~\ref{lem:23-drift} to obtain
\[
 \mathbb E_d\langle q_d,Bq_d\rangle
       \Le O(X^{-100})F+2t\mathbb E_d\langle z,q_d\rangle.
\]
Use $\norm{z+q_d}=\norm{U_dw-v}\Le\norm{z}+\norm{\beta(d)}$ and expand squares. This gives
\[
 2\langle z,q_d\rangle
      \Le 2\norm{z}\norm{\beta(d)}+\norm{\beta(d)}^2.
\]
The bounds in \eqref{eq:3-entry} and Lemma~\ref{lem:2-2-mean-square} give $\mathbb E_d\norm{\beta(d)}^2\Le a\mathcal E(v)\Le X^{-600}$. Thus the last term in the energy bound is at most
\[
 O(X^{206}F)(X^{-100}X^{-300}+X^{-600})=o(X^{-100})F.
\]
Now $U_db_y-b_{dyd^{-1}}=U_d(U_y-I)(w-U_d^*w)$. Averaging its squared norm over independent $d,y$ gives $O(X^{-100})F$ by symmetry and the preceding energy bound. Since
\[
 \norm{pp^*-qq^*}_1\Le(\norm{p}+\norm{q})\norm{p-q},
\]
Cauchy--Schwarz shows that $C'=\mathbb E_{d,y}b_{dyd^{-1}}b_{dyd^{-1}}^*$ is within $O(X^{-50})F$ in trace norm of $\mathbb E_d\mathcal T_d C$. Its trace is thus $F+O(X^{-50})F$. Also $C'\preceq(1-a/n)^{-1}C$ by Lemma~\ref{lem:23-domination}. The trace norm of their positive difference equals the trace difference, giving $\norm{C'-C}_1\ll X^{-50}F$. The triangle inequality finishes the proof.
\end{proof}

\begin{lemma}\label{lem:24-smoothing}
The two averages satisfy
\[
 \begin{aligned}
       \norm{V^{(1)}-V^{(0)}}_2&\ll X^{-25}F,\\
    \mathbb E_{\sigma}\norm{[U_s,V^{(1)}]_{\mathrm{add}}}_2^2&\ll F^2/a,\\
    \mathbb E_\mu\norm{[U_y,V^{(1)}]_{\mathrm{add}}}_2^2&\ll F^2/l.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For any operator $T$ the mean square commutator under $\mu$ is $2\langle T,(I-\Phi)T\rangle$. The quadratic functional
\[
 \mathcal J(T)=\norm{T}_2^2+
          \frac{l-1}{2}\mathbb E_\mu\norm{[U_y,T]_{\mathrm{add}}}_2^2
                         -2\langle C,T\rangle,
\]
has minimum at $V^{(0)}$, by its defining equation. Subtracting the minimum gives the sum of the first two terms evaluated at $T-V^{(0)}$. In particular this difference is at least $\norm{T-V^{(0)}}_2^2$. Pairing the defining equation with $V^{(0)}$ and using $\norm{C}_2,\norm{V^{(0)}}_2\Le F$ gives
\[
 \mathbb E_\mu\norm{[U_y,V^{(0)}]_{\mathrm{add}}}_2^2
                \Le 2F^2/(l-1).
\]
Evaluate $\mathcal J$ on $\mathcal T_d V^{(0)}$ and average under $\nu_a$. The first term is unchanged. Conjugating the commutator back replaces $y$ by $d^{-1}yd$. By Lemma~\ref{lem:23-domination} the second term increases by at most $O(a/n)F^2$, including the factor $(l-1)/2$. In the linear term transfer the rotation to $C$ by symmetry. By Lemma~\ref{lem:24-rotated-moment} the change in absolute value is at most $O(X^{-50})F^2$. Consequently
\[
 \mathbb E_d\norm{\mathcal T_d V^{(0)}-V^{(0)}}_2^2\ll X^{-50}F^2.
\]
Jensen's inequality gives the first claim. Pairing the resolvent equation for $V^{(1)}$ with $V^{(1)}$ gives the second, as before. For the third, apply Jensen to the average defining $V^{(1)}$ and use the same conjugation bound on the mean square commutator of $V^{(0)}$. This introduces no factor $l$ in the linear term.
\end{proof}

\leavevmode\phantomsection\label{def:24-spectral-cut}%
Choose $t_0\in[2F/r,3F/r]$ at distance at least $FX^{-6}$ from the spectrum of $V^{(1)}$. This is possible because any eigenvalue within $FX^{-6}$ of that interval is at least $F/r$, so there are at most $r$ such eigenvalues by the trace bound. The forbidden intervals have total length at most $2rFX^{-6}<F/r$. Set
\begin{equation}\label{eq:3-cut}
 E=\mathbf1_{(t_0,\infty)}(V^{(1)}),\qquad
 E_0=\mathbf1_{(t_0,\infty)}(V^{(0)}),\qquad
 \varepsilon_E=X^{60}Q^{-100}.
\end{equation}

\begin{lemma}\label{lem:24-projection-bounds}
The cut satisfies
\[
 \begin{gathered}
       \operatorname{rank}E_0=\operatorname{rank}E<r,\qquad
       \norm{E_0-E}_2\ll X^{-19},\\
       \max_{s\in\mathcal A}\norm{[U_s,E]_{\mathrm{add}}}_2\Le \varepsilon_E,\qquad
       \mathbb E_\mu\norm{[U_y,E]_{\mathrm{add}}}_2^2\ll X^{12}/l.
 \end{gathered}
\]
If $E$ is nonzero it is admissible, and it meets the additional current-alphabet condition of Lemma~\ref{lem:21-witnesses}.
\end{lemma}
\begin{proof}
The trace bound gives $\operatorname{rank}E\Le r/2$. In an eigenbasis of $V^{(1)}$, a nonzero entry of $[U,E]_{\mathrm{add}}$ has absolute value at most $X^6/F$ times the corresponding absolute entry of $[U,V^{(1)}]_{\mathrm{add}}$. This is the inverse gap estimate across $t_0$. Use Lemma~\ref{lem:24-smoothing} and take the square root of the sum over at most $22X$ letters to bound the maximum by $O(X^{56.5}Q^{-100})\Le \varepsilon_E$. The same comparison for $\mu$ gives its stated estimate. Each point of $S$ has length at most $\lceil4X\rceil$ in the alphabet, hence operator commutator norm at most $\lceil4X\rceil \varepsilon_E<Q^{-6}$.

The operator norm difference between the two averages is at most $O(X^{-25})F<FX^{-6}/2$. For self-adjoint matrices their ordered eigenvalues differ by at most that amount, by the variational characterization of eigenvalues. Thus the ranks agree.

For an eigenvector $p$ of $V^{(0)}$ and an eigenvector $q$ of $V^{(1)}$, the corresponding entry of the difference of averages is their eigenvalue difference times $\langle p,q\rangle$. The corresponding entry of $E_0-E$ is zero on the same side of $t_0$ and has modulus $|\langle p,q\rangle|$ across the cut. Dividing by the gap and summing squares gives the claimed Hilbert--Schmidt estimate.
\end{proof}

\section{Projections along random paths}\label{sec:25}
Fix $l$ and the projections in \eqref{eq:3-cut}. We must control the commutator of the projection with each of the two inputs to $x_i$. The paths from Section~\ref{def:23-paths} end at the required conjugators. We estimate the error along a path and use the entropy of the path in both directions to pass to its endpoint.

\leavevmode\phantomsection\label{def:25-angle}%
For $x=x_{i-1}$ and $g\in P$ put
\[
 E_g=U_g^* E U_g,\qquad
 b(g)=\norm{[E_g,U_x]_{\mathrm{add}}}_2,\qquad
 f(g)=\operatorname{tr}(E_gU_x).
\]
The scalar $b(g)$ measures the failure of $E_g$ to commute with $U_x$. The trace is real.

\begin{lemma}\label{lem:25-path-angle}
For either law $\tau$ in $\mathcal L$,
\[
 \mathbb E_{\omega_\tau} b(g)^2\Le Q^{-7}.
\]
\end{lemma}
\begin{proof}
The term $L_{i-1}(\nu_n*\omega_\tau)$ occurs in $\mu$ with coefficient $\alpha/Z$. Inversion preserves the commutator norm with an orthogonal operator. Conjugation by $U_g$ turns $[E_g,U_x]_{\mathrm{add}}$ into $[E,U_{x^g}]_{\mathrm{add}}$. By Lemma~\ref{lem:24-projection-bounds},
\[
 \mathbb E_{\nu_n*\omega_\tau} b(g)^2
             \ll X^{12}/(\alpha l).
\]
Set $a_1=Q^{188}$. Comparing each geometric coefficient gives $\nu_{a_1}\Le(n/a_1)\nu_n=Q^{12}\nu_n$.

For fixed $g$ and independent $d\sim\nu_{a_1}$,
\[
 \mathbb E_d\norm{E_{dg}-E_g}_2^2=\mathbb E_d\norm{E_d-E}_2^2
            \Le a_1\mathbb E_\sigma\norm{E_s-E}_2^2\Le a_1 \varepsilon_E^2.
\]
Indeed, the equality follows by conjugating back by $U_g$. At a fixed length $j$ the mean square on the right before bounding equals $2\langle E,(I-\Phi_\sigma^j)E\rangle$. Apply $1-t^j\Le j(1-t)$ on $[-1,1]$ and average the length. Now $|b(dg)-b(g)|\Le2\norm{E_{dg}-E_g}_2$, whence
\[
 \mathbb E_{\omega_\tau} b(g)^2
    \ll Q^{12} X^{12}/(\alpha l)+a_1 \varepsilon_E^2
    \ll X^{12}Q^{-7.95}+X^{120}Q^{-12}=o(Q^{-7}).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:25-trace-change}
For $s\in\mathcal A$,
\[
 |\Delta_s f(g)|\Le2\varepsilon_E b(g)+2\varepsilon_E^2,\qquad
 \Delta_s f(g)=f(sg)-f(g).
\]
\end{lemma}
\begin{proof}
Put $L=E_{sg}-E_g$. By Lemma~\ref{lem:24-projection-bounds}, $\norm{L}_2\Le \varepsilon_E$. In the decomposition relative to $E_g$, the upper diagonal block of $L$ is negative semidefinite and the lower one positive semidefinite. Their trace norms sum to
\[
 \operatorname{tr}E_g+\operatorname{tr}E_{sg}
              -2\operatorname{tr}(E_gE_{sg})=\norm{L}_2^2.
\]
Each off-diagonal block of $L$ has Hilbert--Schmidt norm at most $\varepsilon_E$. The corresponding off-diagonal blocks of $U_x$ have Hilbert--Schmidt norms at most $b(g)$. Apply Cauchy--Schwarz to the two cross terms of $\operatorname{tr}(L U_x)$ and the operator norm bound on its diagonal terms.
\end{proof}

\begin{lemma}\label{lem:25-endpoint}
For either $\tau$ in $\mathcal L$,
\[
 |\mathbb E_\tau f(g_J)-f(1)|\Le Q^{-1}.
\]
\end{lemma}
\begin{proof}
For every $k$ with $\mathbb P_\tau(J=k)>0$ let $D_k$ be the relative entropy of the path conditional on $J=k$ with respect to $k$ independent steps of law $\sigma$. We first consider such a $k\Le nX^{705}$. Write $p_j$ for the law of $g_j$ and $q_j$ for the joint law of $(g_j,s_{j+1})$ at this fixed length. Put $q_j^\leftarrow(g,s)=q_j(sg,s^{-1})$. Its first marginal is $p_{j+1}$.

Expanding the logarithm of a conditional path density gives the sum over steps of the expected relative entropies of the next letters given their full past. Replacing each full past by $g_j$ can only decrease that sum, by convexity of $x\log x$. Thus
\[
 \sum_{j<k}D_{\mathrm{KL}}(q_j\Vert p_j\otimes\sigma)\Le D_k.
\]
Symmetry of $\sigma$ and the bijection $(g,s)\mapsto(sg,s^{-1})$ preserve the edge entropy and expected log letter probability. The reverse sum with $p_{j+1}$ in place of $p_j$ exceeds the forward sum by $H(p_k)-H(p_0)\Le X$, where $H(p)=-\sum_g p(g)\log p(g)$. This follows by cancellation of successive marginal entropies. The bound on $H(p_k)$ uses the bound on the $S$-length of each letter in Definition~\ref{def:21-alphabet}.

The endpoint has $S$-length at most $nX^{705}Q^{1902}\Le Q^{2103}$, so its support has size at most $e^X$. Also $\mathbb E_\tau D_J\Le b+2X^2$ by Lemma~\ref{lem:23-occupation}, since averaging the conditional relative entropies omits only the nonnegative relative entropy of the length.

We pair distributions with functions by summation. Reversing an edge changes the sign of $\Delta_s f(g)$. Subtract the forward and reverse product laws and telescope their difference. This yields
\[
 \begin{aligned}
 2(\mathbb E_{p_k}f-f(1))
   &=\sum_{j<k}\langle q_j-q_j^\leftarrow,\Delta f\rangle\\
   &=\sum_{j<k}\langle q_j-p_j\otimes\sigma,\Delta f\rangle
      -\sum_{j<k}\langle q_j^\leftarrow-p_{j+1}\otimes\sigma,\Delta f\rangle\\
   &\hspace{1em}+\langle(p_0-p_k)\otimes\sigma,\Delta f\rangle.
 \end{aligned}
\]
The endpoint term is $O(\varepsilon_E\sqrt r+\varepsilon_E^2)$ by Lemma~\ref{lem:25-trace-change} and $b(g)\Le2\sqrt r$.

For any two laws $p,q$ and real function $T$ we have
\[
 |\langle p-q,T\rangle|\Le
        \sqrt{2D_{\mathrm{KL}}(p\Vert q)}
         \sqrt{\mathbb E_p T^2+\mathbb E_q T^2}.
\]
To see this, split $p-q=(\sqrt p-\sqrt q)(\sqrt p+\sqrt q)$ pointwise and apply Cauchy--Schwarz. The sum of squared differences of square roots is at most the relative entropy, by $-\log x\Ge 2(1-\sqrt x)$ applied to $x=q/p$.

Apply the inequality to both sums. Each squared increment is bounded by $8\varepsilon_E^2(b(g)^2+\varepsilon_E^2)$ at its starting point. Both orientations and both product laws therefore use only the marginal laws at times $0,\ldots,k$. Sum by Cauchy--Schwarz over steps and the retained lengths, using their full path probabilities without renormalizing. The averaged conditional entropy can only decrease on this restriction. The occupation measure bounds the averaged total by a constant times $\varepsilon_E^2 n X^{705}(\mathbb E_{\omega_\tau}b(g)^2+\varepsilon_E^2)$. For discarded lengths use $|f|\Le r$ and the tail in Lemma~\ref{lem:23-occupation}. Consequently
\[
 \begin{aligned}
 |\mathbb E_\tau f(g_J)-f(1)|
   &\ll \varepsilon_E\sqrt r+\varepsilon_E^2+
       r e^{-X^{704}}+\sqrt{(b+2X^2+X)n X^{705}}\,\varepsilon_E
                      \sqrt{\mathbb E_{\omega_\tau} b(g)^2+\varepsilon_E^2}\\
   &\ll \varepsilon_E\sqrt r+\varepsilon_E^2+r e^{-X^{704}}+X^{762.5} Q^{-3.5}\Le Q^{-1},
 \end{aligned}
\]
using Lemma~\ref{lem:25-path-angle} and $\sqrt n\,\varepsilon_E=X^{60}$, $b\Le X^{700}$ and $X^{762.5}\Le Q^{.7625}$.
\end{proof}

\begin{lemma}\label{lem:25-spectral-mass}
For each $Q^{20}\Le l\Le Q^{30}$,
\[
 \operatorname{tr}(E_0 V^{(0)})=o(F),\qquad
        \norm{(I-E_0)V^{(0)}(I-E_0)}\Le 3F/r.
\]
\end{lemma}
\begin{proof}
The projection $E$ is either zero or admissible by Lemma~\ref{lem:24-projection-bounds}. By Lemma~\ref{lem:21-witnesses} the norm of $(U_x-I)E$ is at most $2Q^{-1}$. Thus for either endpoint law,
\[
 \begin{aligned}
   \mathbb E_{g\sim\tau}\norm{(U_{x^g}-I)E}_2^2
       &=2(\operatorname{rank}E-\mathbb E_{g\sim\tau} f(g))\\
       &\Le4rQ^{-2}+2Q^{-1}\Le3Q^{-1},
 \end{aligned}
\]
where we used Lemma~\ref{lem:25-endpoint}. For $g\sim\tau_+$ put $p=x^g$ and $q=x^{gh_{i-1}}$. Except on an event of probability $O(Q^{-1/2})$, both $\norm{(U_p-I)E}$ and $\norm{(U_q-I)E}$ are at most $Q^{-1/4}$.

The principal commutator is $x_i^g=[p,q]$. Expanding the cocycle and using $b_{p^{-1}}=-U_p^*b_p$ gives
\[
 b_{[p,q]}=(I-U_{pqp^{-1}})b_p+
                      (U_p-U_{[p,q]})b_q.
\]
On the good event each coefficient after left multiplication by $E$ has norm at most $10 Q^{-1/4}$. Indeed take adjoints and telescope the displacement of $E$ along the at most five factors. The inverse commutator interchanges $p,q$. The two input energies together average at most $ZF/\alpha$ since the law includes both input terms with coefficient $\alpha/Z$ and inversion preserves norms. Hence the projected energy on this event is $O(Q^{-1/2}F/\alpha)=o(F)$.

By Lemma~\ref{lem:23-tails} the discarded events and the secondary terms contribute $o(F)$. Hence $\operatorname{tr}(EC)=o(F)$. By Lemma~\ref{lem:24-projection-bounds}, $\norm{E_0-E}=o(1)$. Since $\operatorname{tr}C=F$, also $\operatorname{tr}(E_0C)=o(F)$.

Finally $E_0$ takes the largest eigenvalues of $V^{(0)}$ for its rank. The trace against any orthogonal conjugate of $V^{(0)}$ is no larger, as is seen in the eigenbasis by summing weights in $[0,1]$ of total mass $\operatorname{rank}E_0$. The resolvent equation gives
\[
 \operatorname{tr}(E_0C)
  =\operatorname{tr}(E_0V^{(0)})
     +(l-1)\operatorname{tr}\bigl(E_0(V^{(0)}-\Phi(V^{(0)}))\bigr)
  \Ge\operatorname{tr}(E_0V^{(0)}).
\]
The complementary operator norm is at most the cut $t_0\Le3F/r$.
\end{proof}

\section{Radial concentration}\label{sec:26}
A bound on every directional second moment will control the probability of hitting a small ball. The principal directions may rotate at every step.

\begin{lemma}\label{lem:26-radial}
Let $Y_j$, $0\Le j\Le M$, be a martingale in a finite-dimensional real Hilbert space with increments $\xi_j$. Write $\mathbb E_{j-1}$ for expectation conditional on the past. Suppose $p\Ge128$, $B_0\Ge1$, and almost surely
\[
 \norm{\xi_j}\Le B_0,\qquad \mathbb E_{j-1}\norm{\xi_j}^2=1,\qquad
               \norm{\mathbb E_{j-1}\xi_j\xi_j^*}\Le 1/p.
\]
For $a=p/256$ and $s_0\Ge2^{16}p^2 B_0^2$, every fixed vector $q$ and radius $R_0\Ge0$ satisfy
\[
 \Pr(\norm{Y_M-q}\Le R_0)
     \Le \biggl(\frac{s_0}{s_0+M}\biggr)^a
              (1+R_0^2/s_0)^{2a}.
\]
\end{lemma}
\begin{proof}
Put $F_s(y)=s^a(s+\norm{y}^2)^{-2a}$ for $s\Ge s_0$. At one step set $y=Y_{j-1}-q$ and write
\[
 D_s=s+\norm{y}^2,\qquad
 z=\frac{2\langle y,\xi_j\rangle+\norm{\xi_j}^2}{D_s}.
\]
Then $|z|\Le B_0/\sqrt s+B_0^2/s\Le1/(128p)$ by $2\sqrt s\norm{y}\Le D_s$. On this interval
\[
 (1+z)^{-2a}\Le 1-2az+8a^2z^2,
\]
since half the absolute second derivative is at most $a(2a+1)(1-1/(128p))^{-2a-2}\Le8a^2$. The conditional mean of $z$ is $1/D_s$, and
\[
 \mathbb E_{j-1}z^2
  \Le \frac{8\norm{y}^2/p+2B_0^2}{D_s^2}
  \Le \frac{2}{ps}+\frac{2B_0^2}{s^2}.
\]
Here $\mathbb E_{j-1}\norm{\xi_j}^4\Le B_0^2$ and $D_s^2\Ge4s\norm{y}^2$. Consequently
\[
 \frac{\mathbb E_{j-1}F_s(y+\xi_j)}{F_s(y)}
 \Le 1-\frac{2a}{D_s}+\frac as\biggl(\frac{16a}p+\frac{16aB_0^2}s\biggr)
 \Le 1-\frac{2a}{D_s}+\frac{a}{2s}.
\]
On the other hand,
\[
 \log\frac{F_{s+1}(y)}{F_s(y)}
   =a\log(1+1/s)-2a\log(1+1/D_s)
   \Ge \frac{a}{2s}-\frac{2a}{D_s}.
\]
Since $e^x\Ge1+x$, this proves $\mathbb E_{j-1}F_s(Y_j-q)\Le F_{s+1}(Y_{j-1}-q)$. Start with $s_0$ at the last step and increase $s$ by one for each preceding step. The resulting expectation is at most $(s_0+M)^{-a}$. On the target ball the function $F_{s_0}$ is at least $s_0^{-a}(1+R_0^2/s_0)^{-2a}$. Division proves the bound.
\end{proof}

\leavevmode\phantomsection\label{def:26-segment}%
In the stage admitting a successful selection retain the same $\mu,z$ for all $Q^{20}\Le l\Le Q^{30}$. For $y\sim\mu$ center the truncated displacement by setting
\[
 b'_y=b_y\mathbf1_{\{\norm{b_y}\Le10\sqrt F\}},\qquad
                   c_y=b'_y-\mathbb E_\mu b'_y.
\]
Take independent steps $y_j$ of law $\mu$ with $Y_0=1$ and $Y_j=y_1\cdots y_j$. Use the first $N=\lfloor l\rfloor$ steps and write
\begin{equation}\label{eq:3-segment}
 \begin{aligned}
 W&=\sum_{j=1}^N U_{Y_{j-1}}c_{y_j},\\
 W'&=(I-E_0)W\mathbf1_{\{\norm{W}\Le X\sqrt{l F}\}},\\
 W''&=W'-\mathbb E W',\qquad s^2=\mathbb E\norm{W''}^2.
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:26-moments}
The centered truncation satisfies
\[
 \mathbb E\norm{W''-W}^2=o(lF),\qquad
 (1-o(1))lF\Le s^2\Le lF,\qquad
 \norm{\mathbb E W''(W'')^*}\Le 9lF/r.
\]
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:23-tails} and~\ref{lem:23-drift}, truncation and centering give
\[
 \begin{gathered}
 \norm{c_y}\Le20\sqrt F,\qquad
 \mathbb E\norm{c_y}^2=(1-o(1))F,\qquad
 \mathbb E c_yc_y^*\preceq C,\\
 \mathbb E\norm{(b_y-\mathbb E b_y)-c_y}^2=o(F).
 \end{gathered}
\]
The summands of $W$ are martingale differences, so $\mathbb E\norm{W}^2=(1-o(1))lF\Le lF$. Furthermore,
\[
 \mathbb E WW^*\preceq\sum_{j=0}^{N-1}\Phi^j(C)\preceq3lV^{(0)}.
\]
Indeed $(1-1/l)^j\Ge e^{-1}$ for $j\Le l-1$ in the geometric expansion in \eqref{eq:3-resolvents}.

For the fourth moment let $p$ be the sum before step $j$ and $q$ the next increment. In the expansion of $\norm{p+q}^4$ the linear term has conditional mean zero. The remaining terms besides $\norm{p}^4$ are bounded in absolute value by a constant times $\norm{p}^2\norm{q}^2+\norm{q}^4$. As $\mathbb E\norm{p}^2\Le(j-1)F$ and $\norm{q}\Le20\sqrt F$, summing gives $\mathbb E\norm{W}^4\ll l^2F^2$.

The tail above $X\sqrt{lF}$ costs $O(lF/X^2)$ in mean square. The projection costs at most $3l\operatorname{tr}(E_0V^{(0)})=o(lF)$ by Lemma~\ref{lem:25-spectral-mass}. Centering only decreases the error since $\mathbb E W=0$. This proves the first estimate and the bounds on $s^2$. Finally
\[
 \mathbb E W''(W'')^*\preceq 3l(I-E_0)V^{(0)}(I-E_0).
\]
Use the complementary bound in Lemma~\ref{lem:25-spectral-mass}.
\end{proof}

\begin{lemma}\label{lem:26-separated}
Put $M=X^{10}$ and $R_l=\sqrt{M l F}$. For each $Q^{20}\Le l\Le Q^{30}$ there is a set $\mathcal D_l$ of at least $e^{r/2000}$ group elements satisfying
\[
 \begin{gathered}
   |g|_{\mathcal A}\Le M l Q^{205},\qquad
   \norm{\beta_z(g)}\Le100R_l\qquad(g\in\mathcal D_l),\\
   \norm{\beta_z(g)-\beta_z(h)}\Ge10^{-3}R_l
                      \qquad(g,h\in\mathcal D_l,\ g\ne h).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Take $M$ independent copies of the segment in \eqref{eq:3-segment}. Let $H_0=1$, let $H_j$ be the product of the first $j$ segment endpoints $Y_N$, and form
\[
 Z_l=\sum_{j=1}^M U_{H_{j-1}} W_j''.
\]
After division by $s$, the summands are martingale differences with conditional second moment one. Their norms are at most $4X$ and their conditional second moment operators have norm at most $9lF/(rs^2)\Le16/r$ by Lemma~\ref{lem:26-moments}. Apply Lemma~\ref{lem:26-radial} with $p=r/16$, $B_0=4X$, $s_0=M/16$ and $R_0=0.01R_l/s$. The hypotheses hold since $10^5\Le r\Le X^2$ and $p^2 B_0^2=O(X^6)$. We have $R_0^2/s_0\Le0.0032$, so for every fixed $q$,
\[
 \Pr(\norm{Z_l-q}\Le0.01R_l)
   \Le\exp\bigl(-r(\log17-2\log(1.0032))/4096\bigr)\Le e^{-r/1600}.
\]
Replacing $W''$ by $W$ costs $o(R_l)$ in root mean square. The rotated errors are martingale differences, and their second moments add by Lemma~\ref{lem:26-moments}. The same argument at the level of individual steps replaces $c_y$ by $b_y-\mathbb E b_y$ with total mean square error $M l\cdot o(F)$. Finally the drift contributes at most
\[
 M l Q^{-700}\sqrt F=o(R_l),
\]
by Lemma~\ref{lem:23-drift}. The cocycle identity \eqref{eq:3-cocycle} identifies the resulting sum with $\beta_z(H_M)$.

Every conjugating law is dominated by $10e^{b+X^2}\nu$ by Lemma~\ref{lem:23-domination}. By the geometric tail in \eqref{eq:3-geometric} and $b\Le X^{700}$, with probability $1-o(1)$ every conjugator can be written with at most $nX^{705}$ letters. Indeed the union bound costs only $M l$ times $10\exp(b+X^2-X^{705}/2)$. Hence each step has length at most $2nX^{705}+Q^2\Le Q^{205}$ by Lemma~\ref{lem:21-witnesses}.

Since $\mathbb E\norm{Z_l}^2=Ms^2\Le R_l^2$, Markov's inequality and the error bounds give, with probability at least $1/2$,
\[
 \begin{gathered}
    |H_M|_{\mathcal A}\Le M l Q^{205},\qquad
    \norm{\beta_z(H_M)}\Le100R_l,\qquad
    \norm{\beta_z(H_M)-Z_l}\Le10^{-3}R_l.
 \end{gathered}
\]
Take a maximal $10^{-3}R_l$-separated subset of these actual displacements and choose one group representative for each point. Every sample in the joint event has $Z_l$ within $0.01R_l$ of some selected point, by maximality and the triangle inequality. Thus there are at least $e^{r/1600}/2\Ge e^{r/2000}$ representatives.
\end{proof}

\begin{lemma}\label{lem:26-volume}
Under failure of separation, at any stage satisfying the entry bounds \eqref{eq:3-entry} one has
\[
 F_{I_0}(b_q^-,2X^{-100})<Q^{-1000}B_q.
\]
\end{lemma}
\begin{proof}
Otherwise Lemma~\ref{lem:22-selection} gives a successful selection for this stage, with the pair of laws from Lemma~\ref{lem:22-uniform-laws}. Use Lemma~\ref{lem:26-separated} at every $l=10^{16j}Q^{20}$ with integer $j\Ge0$ and $l\Le Q^{30}$. There are $\lfloor10u/(16\log10)\rfloor+1$ scales. The same center and energy work at all scales, so successive $R_l$ have ratio $10^8$.

Multiply one representative per scale in decreasing order of $l$. If two choices first differ at scale $l$, cancel the common prefix. The displacement vectors at this scale differ by at least $10^{-3}R_l$. Appending the two suffixes changes the comparison by at most
\[
 200R_l\sum_{j\Ge1}10^{-8j}
         =200R_l/(10^8-1)<10^{-3}R_l,
\]
using the cocycle identity. Thus the group products are distinct. Each product has alphabet length $O(uX^{10} Q^{235})<Q^{250}$, hence $S$-length at most $Q^{2152}$. Each scale contributes at least $r/2000$ to the logarithm of the count. This gives
\[
 h\Ge\frac r{2000}\,\frac{10u}{16\log10}
      >10^{-5} r u\Ge2h,
\]
contrary to the choice of rank in \eqref{eq:3-rank}.
\end{proof}

\section{A change of alphabet and compression to a model}\label{sec:27}
After each drop we start a new segment on a larger alphabet. To compare the new walk with the old one we keep the positions of the added letters. Two positions may represent the same group element.

\begin{definition}\label{def:2-7-reset}
At stage $0\Le q<X$ suppose \eqref{eq:3-entry} holds. Write
\[
 x=x_{I_0},\qquad F_*=F_{I_0}(b_q^-,2X^{-100})<Q^{-1000}B_q,
\]
where the inequality follows from Lemma~\ref{lem:26-volume}. Take $w_*=v_q+z_*$ at a minimizer for $F_*$. Append $x,x^{-1}$ to the current list, keeping both as new positions even if the values have occurred before, and take $x$ as the next starting term.

Use the \emph{old} alphabet for the average
\[
 \begin{aligned}
   v_{q+1}
      &=\mathbb E_{d\sim\nu_{a_*}}U_d w_*
        =R w_*,\\
   R&=(I+(a_*-1)(I-P_\sigma))^{-1},\qquad
         P_\sigma=\mathbb E_\sigma U_s.
 \end{aligned}
\]
The equation for the resolvent follows by the geometric sum. Denote the new geometric laws by $\nu'_a$ and the old ones by $\nu_a$.
\end{definition}

\begin{lemma}\label{lem:2-7-prefix}
The appended letters have $S$-length at most $Q^{1902}$, and the new entry energy satisfies
\[
 B_{q+1}\Le Q^{410}F_*<Q^{-590}B_q.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:22-walk-bounds}, the unit point mass is allowed in the maximum defining $F_*$ at $w_*$. Thus
\[
 L_{v_0}(x)\Le \sqrt{F_*}+2\norm{w_*-v_q}+2\norm{v_q-v_0}<1.
\]
This proves the length assertion by Lemma~\ref{lem:2-1-initial}. In particular the next segment is allowed by Lemma~\ref{lem:21-witnesses}.

For any probability law $\rho\Le e^{b_{q+1}^+}\nu'_{2n}$, take the new geometric path with right increments, multiplying its probabilities by $\rho(G)/\nu'_{2n}(G)$ at the endpoint $G$. Let $k$ denote its length and $\bar G_j$ its prefix of length $j$ with all steps removed that were drawn from the two new slots. In order, move these new letters to the left, obtaining
\[
 G=\Bigl(\prod_{j\,:\,\text{step }j+1\text{ uses a new slot}}
                  (x^{\bar G_j})^{\pm1}\Bigr)\bar G_k.
\]
It follows that $x^G$ is a product of at most $2k+1$ terms. Each prefix index $j$ contributes at most two factors of the form $(x^{\bar G_j})^{\pm1}$, even if different prefixes give the same conjugate. Subadditivity, Cauchy--Schwarz and Jensen's inequality give
\[
 \begin{aligned}
 L_{v_{q+1}}(x^G)^2
    &\Le 2(2k+1)\sum_{j=0}^k L_{v_{q+1}}(x^{\bar G_j})^2,\\
 L_{v_{q+1}}(x^{\bar G_j})^2
    &\Le\mathbb E_{d\sim\nu_{a_*}} L_{w_*}(x^{d^{-1}\bar G_j})^2.
 \end{aligned}
\]
Here $d$ is independent. Discard $k>N_*=nX^{705}$ at cost at most $16e^{-X^{704}}$ for the original left side, using $\norm{v_{q+1}}\Le\norm{w_*}\Le2$ and the geometric tail with density $e^{b_{q+1}^+}$. In each inner average discard lengths $l>nX^{510}$ of $d$ at cost at most $16e^{-X^9}$ since $a_*=nX^{500}$.

Fix $j$ and a retained $l$. Work first \emph{before reweighting}, keeping the event $k\Ge j$. Write $\theta=1-1/(2n)$. On this event, the number of old slots in the first $j$ steps is binomial. Given this number $s\Le j$, the law of $d^{-1}\bar G_j$ is $\sigma^{*(s+l)}$ by symmetry and independence. Including the event probability gives
\[
 \theta^j\sigma^{*(s+l)}
    \Le 2n\theta^{j-s-l}\nu_{2n}
    \Le 2n\theta^{-l}\nu_{2n}
    \Le e^{X^{511}}\nu_{2n},
\]
pointwise, using $-\log\theta\Le1/n$. Mixing over $s$ and retained $l$ preserves this inequality. Restricting to $k\Le N_*$ can only reduce this subprobability. Reweighting costs at most $e^{b_{q+1}^+}$, and $b_{q+1}^++X^{511}\Le b_q^-$. The remaining measure can therefore be filled to a probability under $e^{b_q^-}\nu_{2n}$, adding a suitable fraction of the available mass. The retained contribution of each prefix is at most $F_*$.

Consequently
\[
 \mathbb E_\rho L_{v_{q+1}}(x^G)^2
   \Le 2(2N_*+1)(N_*+1)(F_*+16e^{-X^9})+16e^{-X^{704}}
   \Le Q^{410} F_*.
\]
We used $N_*\Le Q^{201}$ and $F_*\Ge e^{-3X}$ by Lemma~\ref{lem:22-range}. Taking the maximum over $\rho$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:2-7-iteration}
For sufficiently large $X$ failure of separation is impossible.
\end{lemma}
\begin{proof}
In the old alphabet $\mathcal E(w)=2\langle w,(I-P_\sigma)w\rangle$. By the spectral theorem,
\[
 \sqrt{a_*\mathcal E(Rw)}
      \Le\min\{\sqrt{a_*\mathcal E(w)},2\norm{w}\},\qquad
 \norm{(R-I)w}\Le\sqrt{a_*\mathcal E(w)}.
\]
For the first bound use $\sqrt{2a_*t}/(1+(a_*-1)t)\Le2$ on $[0,2]$ and $a_*\Ge2$. The second follows from Lemma~\ref{lem:2-2-mean-square} and Jensen's inequality. Applied to $v_q$ and $w_*-v_q$ these estimates give
\[
 \sqrt{a_* \mathcal E(v_{q+1})}\Le d_q+4X^{-100},\qquad
 \norm{v_{q+1}-v_q}\Le d_q+2X^{-100}.
\]
Lemma~\ref{lem:2-7-prefix} applied with the energy in \eqref{eq:3-energies} gives $B_{q+1}\Le Q^{-3200}$. Using the unit point mass in the new alphabet gives $L_{v_{q+1}}(x)^2\Le B_{q+1}$. Averaging over the enlarged alphabet now yields
\[
 d_{q+1}\Le d_q+4X^{-100}+\sqrt{a_*}\,Q^{-1600}
                   \Le d_q+10X^{-100}.
\]
Summing the center increments through any prefix of at most $X$ stages costs $O(X^{-98})<X^{-90}$. This proves by induction the entry estimates up to $q=X$, starting at Lemma~\ref{lem:22-range}. Each step uses Lemma~\ref{lem:26-volume} with uniform errors. But $B_X\Le Q^{-590X} B_0<e^{-3X}$, contradicting the lower bound in Lemma~\ref{lem:22-range}.
\end{proof}

\begin{proposition}\label{prop:27-local-model}
Fix an integer $C_{\mathrm{amp}}\Ge1000$. For every sufficiently large integer $X$ take $Q=X^{C_{\mathrm{amp}}}$. Let $P$ be a finite group generated by $S=S^{-1}\ni1$ with $h=\log|S^{Q^{3000}}|\Le X$. Suppose every nontrivial normal subgroup has trivial centralizer in $P$ and is not contained in $S^{Q^{3000}}$. Then there is a local unitary model $\pi$ on $S$ of error at most $Q^{-9}$ satisfying
\[
 d\Le10^5+1+\frac{2\cdot10^5 h}{\log Q},\qquad
 \min_{|\lambda|=1}\norm{\pi(x)-\lambda I}
           \Ge5\cdot10^{-5}\qquad(1\ne x\in S).
\]
\end{proposition}
\begin{proof}
For $P=1$ take the one-dimensional identity model. Otherwise take an initial alphabet by Lemma~\ref{lem:21-covering}. At the rank in \eqref{eq:3-rank}, Lemma~\ref{lem:2-7-iteration} gives a separating admissible projection. Apply Lemma~\ref{lem:1-1-polar} to the complexified exact representation on $S$ with $\eta=Q^{-6}$. The resulting model has error at most $4Q^{-12}\Le Q^{-9}$. Compression before taking polar factors has distance greater than $10^{-4}$ from every unit scalar at each nonidentity element by Definition~\ref{def:21-projections}. The loss is at most $Q^{-12}$. The dimension is less than $r$, as required.
\end{proof}
\chapter{Support in classical groups}\label{sec:support}
Let $x$ be an element of small projective support. Choose a scalar multiple $Y$ of a lift with $\operatorname{rank}(Y-I)=p(x)$. We use short random words to move the image and row space of $Y-I$ and estimate the dimensions of intersections. The same distribution of words will serve two purposes. It lets us increase support by taking products of conjugates, and it bounds the number of elements of small support in a word ball.

\section{Intersections after a short conjugation}\label{sec:31}
\leavevmode\phantomsection\label{hyp:31-natural}%
Let $P$ be a classical simple group of sufficiently large natural dimension $a$ with natural module $V$ over the cover's scalar field. Use the support $p$ and $\delta=2^{-32}$ of Definition~\ref{def:13-support}. Fix a symmetric generating set containing $1$ and use word balls $B_s$. Put
\[
H(s)=\log|B_s|,\qquad t_0=40(2a^2+1)a^2.
\]
A word acts on subspaces by any lift to the cover, since scalars preserve every subspace. For comparison, if $U$ and $W$ are coordinate subspaces and $g$ permutes the coordinates uniformly, each basis vector of $U$ lands in $W$ with probability $\dim W/a$. The expected dimension of the intersection is then $\dim U\dim W/a$. We need a bound of this order for arbitrary subspaces using the given generators.

\begin{lemma}\label{lem:31-walk}
There is a distribution of words $g$ of length at most $t_0$ for which
\[
\mathbb E\dim(gU\cap W)\Le 2\dim U\dim W/a,
\]
for all subspaces $U,W$ of $V$. The same law works for the inverse action, the dual and its inverse.
\end{lemma}

\begin{proof}
Choose a lift for every letter. From these matrices select a basis of their linear span. Adjoin the inverses and the identity, giving a symmetric list of size $m\Le2a^2+1$. A subspace invariant under the list is invariant under all the lifts and hence under the natural cover. Thus the list acts irreducibly. Take independent uniform steps from the list.

For a fixed $U$ of dimension $d>0$, let $g_j$ be the product after $j$ steps and put
\[
f_j(W)=\mathbb E\dim(g_jU\cap W),\qquad
 M_j(c)=\max_W \big(f_j(W)-c\dim W\big).
\]
The dimension formula and the inclusion $(g_jU\cap A)+(g_jU\cap B)\subseteq g_jU\cap(A+B)$ give
\begin{equation}\label{eq:intersection}
 f_j(A+B)+f_j(A\cap B)\Ge f_j(A)+f_j(B).
\end{equation}
This also holds with $c\dim W$ subtracted. Averaging $f_j(t^{-1}W)$ over one letter $t$ gives $f_{j+1}(W)$. Thus $M_j(c)$ is nonincreasing in $j$ and nonnegative.

As a function of $c$, $M_j(c)$ is the maximum of $a+1$ lines of distinct integer slopes, one per dimension. Consider the $2a+1$ grid points
\[
c_i=d/a+id/(2a^2)\quad(0\Le i\Le2a),
            \qquad \eta=d/(6a^2).
\]
At least $a+1$ of them are farther than $\eta$ from every breakpoint since there are at most $a$ breakpoints and the spacing is $3\eta$. At any such $c_i$, all subspaces within strictly less than $\eta$ of the maximum have the same dimension. Indeed the top line persists to distance $\eta$ on both sides, and the other slopes differ by at least one.

Suppose $M_{j+1}(2d/a)>0$. For any grid point $c_i$ away from the breakpoints of $M_j$, choose $W$ attaining $M_{j+1}(c_i)$. It is nonzero and proper, since the value there is positive. If
\[
M_j(c_i)-M_{j+1}(c_i)<\eta/(3m),
\]
every $t^{-1}W$, including $W$, is within $\eta/3$ of the maximum at step $j$. By irreducibility some $t^{-1}W$ differs from $W$. By \eqref{eq:intersection} their sum is within $2\eta/3$ of the maximum yet has larger dimension. This contradicts the choice of the grid point.

Until the desired maximum vanishes, the sum over the grid drops by at least $(a+1)d/(18ma^2)$ per step. It starts at most $(2a+1)d$, so $40ma^2$ steps suffice. The case $d=0$ is immediate. Take $t_0$ steps for every $U$. Annihilators show that the dual list also acts irreducibly. Inversion preserves the walk law.
\end{proof}

\begin{lemma}\label{lem:31-amplify}
If $B_1$ contains a nonidentity element of support at most $\delta a$, some $x\in B_{a(1+2t_0)}$ has $\delta a<p(x)\Le2\delta a$.
\end{lemma}

\begin{proof}
Take a rescaled lift $Y$ of the given element with $r=\operatorname{rank}(Y-I)\Le\delta a$. Start at $D=I$. Write $U_D,W_D$ for the image and row space of $D-I$, and similarly for other matrices. Whenever $R=\operatorname{rank}(D-I)\Le\delta a$, multiply $D$ by $Z=gYg^{-1}$. Then
\[
\operatorname{rank}(DZ-I)\Ge
 R+r-\dim(U_D\cap U_Z)-\dim(W_D\cap W_Z).
\]
The map $v\mapsto((D-I)v,(Z-I)v)$ has rank $R+r-\dim(W_D\cap W_Z)$. On its image $(u,w)\mapsto u+Dw$ has nullity at most $\dim(U_D\cap DU_Z)=\dim(U_D\cap U_Z)$ since $D$ preserves $U_D$.

By Lemma~\ref{lem:31-walk} the expected total loss is at most $4Rr/a<r$. Some word therefore increases the rank strictly. The new rank is at most $R+r\Le2\delta a<a/2$, so it still equals the projective support. Stop at the first crossing of $\delta a$, after at most $a$ multiplications.
\end{proof}

\section{Recovering edge labels from vertex products}\label{sec:32}
A cubic graph with $n$ edges has only $2n/3$ vertices. We label edges by group elements and record a product at each vertex. We choose the conjugators and a common set of marked edges so that, on a large class of inputs, the products determine every unmarked label.

\leavevmode\phantomsection\label{def:32-observations}%
Put $\varepsilon=2^{-16}$ and $b=\lceil20\log(2a)\rceil$. Let $A\subseteq B_s$ be nonempty with $p(y)\Le\varepsilon a$ for all $y\in A$. Take a finite simple cubic graph of girth greater than $2b+4$. To construct one, consider the words of length at most $2b+4$ in three involutions with no adjacent repetitions. Let each letter interchange endpoints of the corresponding tree edges and fix unmatched vertices. Each nonempty reduced word up to this length moves the empty word. The Cayley graph of the resulting finite permutation group on these three generators works.

At each vertex $v$ order the three incident edges. Independently for each incidence $(v,e)$ take a lift $G_{v,e}$ of a word $g_{v,e}$ from Lemma~\ref{lem:31-walk}. For an input $(y_e)\in A^{E}$, with $E$ the edge set, let $Y_e$ denote the lift rescaled so $\operatorname{rank}(Y_e-I)=p(y_e)$. Record at each vertex the ordered product
\[
z_v=\prod_{e\ni v}g_{v,e}y_e g_{v,e}^{-1}\in B_{3s+6t_0}.
\]
At a fixed vertex we suppress $v$ from the subscripts. Write $L_e=G_eY_eG_e^{-1}$. Let $A_e$ be the product of the preceding $L$'s followed by $G_e$, and $B_e$ the product of $G_e^{-1}$ followed by the subsequent $L$'s. Thus $A_eY_eB_e$ is the lifted product at this vertex.
\begin{figure}[!htb]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,baseline=(v.center)]
    \node[bd point,fill=Ink] (v) at (3.5,0) {};
    \node[bd label,below=3pt] at (v) {$v$};
    \node[bd point] (f) at (1.75,.72) {};
    \node[bd point] (h) at (1.75,-.72) {};
    \foreach \u/\y/\t in {f/1.14/a,f/.30/b,h/-.30/c,h/-1.14/d}{
      \node[bd point] (\t) at (.12,\y) {};
      \draw[bd arrow,draw=Accent!70] (\t)--(\u);
    }
    \draw[bd arrow] (f)--node[bd label,above=1pt] {$f$} (v);
    \draw[bd arrow] (h)--node[bd label,below=1pt] {$h$} (v);
    \node[bd point] (w) at (5.15,0) {};
    \draw[bd arrow,draw=Copper] (v)--node[bd label,above=2pt,text=Copper] {$e$} (w);
    \draw[bd rule] (5.95,-1.05)--(5.95,1.05);
    \node[text=Ink] at (9.58,.76) {$L_f L_e L_h$};
    \node[fill=Accent!8,minimum width=1.8cm,minimum height=21pt,text=Ink] (prefix) at (8.02,-.08) {$L_f G_e$};
    \node[fill=Copper!9,minimum width=1.08cm,minimum height=21pt,text=Copper] (centre) at (9.58,-.08) {$Y_e$};
    \node[fill=Accent!8,minimum width=1.8cm,minimum height=21pt,text=Ink] (suffix) at (11.14,-.08) {$G_e^{-1} L_h$};
    \foreach \u/\p in {prefix/A,suffix/B}{
      \draw[decorate,decoration={brace,mirror,amplitude=3pt},draw=Accent]
        ([yshift=-2pt]\u.south west)--([yshift=-2pt]\u.south east)
        node[midway,bd label,below=5pt,text=Accent] {$\p_e$};
    }
  \end{tikzpicture}
  \space
  \caption{The tree at $v$ and the factorization of the vertex product for the order $f,e,h$.}
  \label{fig:vertex}
\end{figure}

\leavevmode\phantomsection\label{def:32-flags}%
As in Figure~\ref{fig:vertex}, orient $e$ out of $v$ and the two other edges into $v$. For each incoming edge $f$ we use a linear map $T_{ef}$ on columns and one on rows. The constraints $C_e$ on these spaces are
\[
\begin{array}{c|c|c|c}
 &\text{space}& C_e & T_{ef}(u)\\ \hline
 \text{column}&V&\operatorname{im}(Y_e-I)& A_e^{-1}A_f u\\
 \text{row}&V^*&\operatorname{row}(Y_e-I)&u B_f B_e^{-1}
\end{array}.
\]
For depth $l\Ge0$ let $M_e(l,j)$ be the whole space for $j\Le0$ and zero for $j>l$. For $l\Ge1$ define
\begin{equation}\label{eq:flags}
 N_e(l,j)=\sum_{f}T_{ef} M_f(l-1,j),\qquad
 M_e(l,j)=N_e(l,j)+(C_e\cap N_e(l,j-1))\qquad(1\Le j\Le l).
\end{equation}
Sum over the two incoming edges. Each $M_f$ uses incidences at the far end of $f$. We set $N_e(l,0)$ to the whole space. Inductively the spaces decrease with $j$ and the recursion respects the endpoint conventions.

\begin{lemma}\label{lem:32-recovery}
Fix an oriented edge $e$. If the first input's column flag and the second's row flag vanish at $(b,\lceil b/2\rceil)$, equal vertex products imply equal labels at $e$.
\end{lemma}

\begin{proof}
Use primes for the second input. The matrix products at a vertex agree since they are proportional and both differ from $I$ by rank at most $3\varepsilon a<a/2$. Put $D_e=Y_e-Y'_e$. Telescoping the product and subtracting $I$ from both lifts give
\begin{equation}\label{eq:telescoping}
\sum_{e\ni v} A_eD_e B'_e=0,\qquad
 D_e\in C_e^{\mathrm{col}}\otimes V^*+V\otimes (C_e^{\mathrm{row}})'.
\end{equation}
For every oriented edge $e$, without any vanishing assumption, we claim
\[
D_e\in\sum_{i+j\Ge l}M_e^{\mathrm{col}}(l,i)\otimes
                               (M_e^{\mathrm{row}})'(l,j)
                       \qquad(0\Le l\Le b),
\]
using nonnegative indices. The depth zero case is immediate. Solve \eqref{eq:telescoping} for $D_e$ and use the assertion for the two incoming edges at depth $l-1$. This gives the same inclusion with $N$ in place of $M$ and $i+j\Ge l-1$.

On each side take a basis adapted simultaneously to the $N$ flag and its constraint. Starting from the smallest space, first extend the basis of its intersection with the constraint, then complete the basis at that level. In the resulting tensor basis each nonzero term has total flag index at least $l-1$, and at least one factor belongs to its constraint. By \eqref{eq:flags}, passing from $N$ to $M$ raises that factor's available index by one without lowering the other. This proves the claim. At depth $b$ one of the two indices must reach $\lceil b/2\rceil$, so $D_e=0$.
\end{proof}

\begin{lemma}\label{lem:32-decay}
Fix the entire input. For each oriented edge the probability that either flag at $(b,\lceil b/2\rceil)$ is nonzero is at most $1/1000$.
\end{lemma}

\begin{proof}
Up to depth $b$ the recursion explores a tree by the girth bound. Condition on the two incoming subtrees, which determine the incoming flags and leave all three incidence variables at the current vertex independent with their original laws.

For one column level let $D_f,D_h$ be the two incoming spaces, of dimensions $r,t$. Write $N_e$ for their transported sum. We show
\[
\mathbb E\dim(C_e\cap N_e)\Le p_0(r+t),
                  \qquad p_0=3\sqrt{\varepsilon}.
\]
If $e$ comes last or first in the vertex order, then $N_e$ has the form $G_e^{-1}D$ or $Y_eG_e^{-1}D$ respectively, where $D$ depends only on the other two incidences and has dimension at most $r+t$. Since $Y_e$ preserves $C_e$, Lemma~\ref{lem:31-walk} gives a bound $2\varepsilon(r+t)$.

For the order $f,e,h$ of Figure~\ref{fig:vertex}, we have
\[
N_e=U+Y_e W,\qquad U=G_e^{-1}G_fY_f^{-1}D_f,\quad W=G_e^{-1}G_hD_h.
\]
Modulo $C_e$ this has the same image as $U+W$. Since $\dim N_e\Le r+t=\dim(U+W)+\dim(U\cap W)$, we obtain
\[
\dim(C_e\cap N_e)\Le\dim(C_e\cap(U+W))+\dim(U\cap W).
\]
For the first term condition on $G_f,G_h$ and average over $G_e$. For the second cancel $G_e^{-1}$ and average over $G_f$ with $G_h$ fixed. The expected sum is at most $2\varepsilon(r+t)+2rt/a$. If $r+t\Le\sqrt\varepsilon a$, then $2rt/a\Le(r+t)\sqrt\varepsilon/2$. Otherwise $\dim C_e\Le\varepsilon a<\sqrt\varepsilon(r+t)$. Both cases give the asserted estimate.

For rows transpose and reverse the order, replacing $Y_e,G_e$ by $Y_e^{\mathsf T},G_e^{-\mathsf T}$. The new prefix matrix is $B_e^{\mathsf T}$, and the dual walk has the same estimate. Thus the maximum $d_{l,j}$ of the expected dimensions of $M_e(l,j)$ over edges and sides satisfies
\[
 d_{l,j}\Le 2d_{l-1,j}+2p_0 d_{l-1,j-1}\qquad(1\Le j\Le l),\qquad
 d_{l,j}\Le a 2^l\binom lj p_0^j\qquad(0\Le j\Le l),
\]
by induction. The probability in the statement is at most $2a(4\sqrt{p_0})^b<1/1000$ since $4\sqrt{p_0}<1/2$.
\end{proof}

\begin{proposition}\label{prop:32-count}
Let $A\subseteq B_s$ be nonempty and suppose $p(y)\Le 2^{-16}a$ for every $y\in A$. Then
\[
 \log |A|\Le\tfrac34 H(3s+6t_0)+2.
\]
\end{proposition}

\begin{proof}
Orient the $n$ edges. For each input mark an edge if either terminal flag survives. By Lemma~\ref{lem:32-decay} the expected number of marks is at most $n/1000$ for each input. Averaging over inputs and applying Markov's inequality, fix the conjugators so that at least half the inputs have at most $n/10$ marks. Some common set of marks occurs for at least $|A|^n/2^{n+1}$ such inputs.

Here the $2n/3$ vertex products determine all unmarked labels by Lemma~\ref{lem:32-recovery}. Hence
\[
|A|^n/2^{n+1}\Le |B_{3s+6t_0}|^{2n/3}|A|^{n/10}.
\]
Taking logarithms gives
\[
 \frac9{10}\log|A|\Le\frac23 H(3s+6t_0)+(1+1/n)\log2.
\]
The result follows since $(2/3)/(9/10)<3/4$ and $2\log2<9/5$.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Short lifts and simple factors}\label{part:preliminary}
\chapter{Quotients with soluble kernel}\label{sec:sections}
Let a subgroup map onto a product of nonabelian simple groups with soluble kernel. Suppose every element of the product has a lift in a small ball. We bound the least degree of a nontrivial complex representation of each factor in terms of the dimension of a local model. The model can detect a factor by a permutation of subspaces, by an action on a finite abelian group, or by a representation of a central cover.

All radii here refer to the given increasing balls. A product of $j$ elements of $V_s$ belongs to $V_{js}$ for $j\Ge1$. Membership in $V_{js}$ alone need not give a word of length $j$ in a chosen alphabet in $V_s$.

\section{Short lifts and derived subgroups}\label{sec:41}
We distinguish two sets of hypotheses. Constructing the matrix blocks requires a model on a ball. When we lift a simple section we also use a bound on the order of the group.

\leavevmode\phantomsection\label{hyp:4-1-matrix-data}%
Let $(V_t)$ be increasing balls in a finite group $G$. No order bound is required. Fix $\delta_0>0$ and take $X$ sufficiently large in terms of $\delta_0$, with
\[
 s\Ge1,\qquad R\Ge s X^{300},\qquad 1\Le d\Le X^3.
\]
Let $\pi$ be a local unitary model of dimension $d$ and error at most $X^{-1000}$ on $V_R$. Assume
\begin{equation}\label{eq:5-separation}
 \norm{\pi(x)-I}\Ge\delta_0\qquad(1\ne x\in V_R).
\end{equation}

\leavevmode\phantomsection\label{hyp:41-local-data}%
For lifting sections assume in addition that $\delta_0=10^{-5}$ and $\log|G|\Le X$. In the two lemmas on derived subgroups and centralizers we give the local hypotheses separately.

\begin{definition}\label{def:41-section}
Suppose $J\Le G$ and $q:J\to P$ is a surjective homomorphism with soluble kernel. We say that $P$ has lifts in $V_s$ when $q(J\cap V_s)=P$. A set of lifts can be enlarged by its inverses and the identity. We allow more than one lift per element. We will consider
\[
 P=\prod_{i\in I}T_i,
\]
with each $T_i$ a finite nonabelian simple group. An empty product denotes the trivial group. A coordinate subgroup is the product of a subset of these factors, with all other coordinates trivial.
\end{definition}

\begin{lemma}\label{lem:41-derived-words}
Let $S=S^{-1}$ contain $1$ and generate a finite group $A$. Put $L=\lceil2Z\rceil$ and $\ell=\lceil4\log_2 Z\rceil$ for $Z\Ge1$. Consider either of the following bounds.
\begin{enumerate}
\item $\log|A|\Le Z$ and $j\Ge0$.
\item $Z$ sufficiently large, $h(S^{\lfloor Z^{12}\rfloor})\Le Z$ and $0\Le j\Le\ell$.
\end{enumerate}
In either case the derived group $A^{(j)}$ has generators of $S$-length at most
\[
 4^j+\frac{2L}{3}(4^j-1).
\]
The expressions are built recursively from the letters by taking commutators of the previous expressions and conjugating by words in $S$. In case~1, if $A$ is soluble and $Z$ sufficiently large, $A^{(\ell)}=1$.
\end{lemma}
\begin{proof}
Start with the letters of $S$. Pairwise commutators of the current generators normally generate the next derived group in $A$. Their normal closure lies in that derived group by normality, and modulo the closure the current generators commute.

If the current length is at most $r$, apply part~2 of Lemma~\ref{lem:1-1-short-closure} to the word balls in $S$ and these commutators, of length at most $4r$. In case~1 all balls have log size at most $Z<L\log2$. In case~2 the proposed bound up to step $\ell$ is $O(Z^9)$ since $4^\ell\Le4Z^8$. Thus at each inductive step $L(4r+2L)\Le Z^{12}$, so the same volume test holds. The conjugators have length at most $L$. Starting at $1$, the recurrence $r\mapsto4r+2L$ gives the stated bound.

For the last assertion use the derived length estimate of Glasby recorded in \citep[p.~9]{EMST}. For a nontrivial soluble group the derived length is less than $3\log_2\log_2|A|+9$, at most $\ell$ for large $Z$. The trivial group satisfies the assertion directly.
\end{proof}

\begin{lemma}\label{lem:41-central-layers}
Take increasing balls $V_t$ in a finite group $G$ and $s\Ge1$. Let $J\Le G$ be generated by a symmetric set $S\subseteq V_s$ containing $1$. Let $U\triangleleft J$ be soluble, allowing $U=J$. Write $\operatorname{dl}$ for derived length. For sufficiently large $X$ assume
\begin{equation}\label{eq:5-derived-length}
 h(V_{sX^{50}})\Le X,\qquad
 \operatorname{dl}U\Le\ell=\lceil4\log_2 X\rceil.
\end{equation}
If $\log|G|\Le X$, the volume bound is automatic and the derived length bound follows from Lemma~\ref{lem:41-derived-words} with $Z=X$. There is a subgroup $D\Le U$, normal in $J$, such that, with $J_*=C_J(D)$,
\begin{equation}\label{eq:5-centralizer}
 \begin{gathered}
   D'\Le Z(D),\qquad D=\langle \mathcal D\rangle,\qquad
   1\in \mathcal D=\mathcal D^{-1}\subseteq D\cap V_{sX^{40}},\\
   J_*\cap U\cap V_{sX^{30}}\subseteq Z(J_*).
 \end{gathered}
\end{equation}
One can take $|\mathcal D|\Le5X$.
\end{lemma}
\begin{proof}
Set $J_1=J$. Given $J_j\triangleleft J$, take the normal closure $W_j$ in $J$ of $J_j\cap U\cap V_{sX^{30}}$. This lies inside $J_j\cap U$. If $W_j\Le Z(J_j)$, stop and put $J_*=J_j$. Otherwise let $D_j$ be the last term of the derived series of $W_j$ that is not contained in $Z(J_j)$. Such a term exists by solubility. Then
\[
 D_j\triangleleft J,\qquad D_j'\Le Z(J_j)\cap D_j,\qquad
 J_{j+1}=J_j\cap C_J(D_j)\triangleleft J,\qquad J_{j+1}<J_j.
\]
The proper inclusions allow at most $\log_2|J|$ steps. Later $D_i$ commute with earlier $D_j$. Hence $D=\prod_jD_j$ is normal, lies in $U$, and satisfies $D'\Le Z(D)$. The final $J_*$ is its centralizer in $J$, with the asserted inclusion by the stopping condition. If the procedure stops immediately, take $D=1$.

Put $L=\lceil2X\rceil$. By Lemma~\ref{lem:1-1-short-closure}, $W_j$ has symmetric generators containing $1$ of radius at most $s(X^{30}+2L)$ since even $L$ times this radius is below $sX^{50}$. Words of length $X^{12}$ in these generators also have radius below $sX^{50}$. The depth used in $W_j$ is at most $\ell$ since $W_j\Le U$. Thus case~2 of Lemma~\ref{lem:41-derived-words} gives generators of $D_j$ of radius $O(sX^{39})\Le sX^{40}$. This bound starts afresh at each step.

From the union of these generators take fewer than $L$ generating $D$ by part~1 of Lemma~\ref{lem:1-1-short-closure}, since $LsX^{40}\Le sX^{50}$. Adding inverses and the identity gives the asserted $\mathcal D$.
\end{proof}

\begin{lemma}\label{lem:41-coordinate-kernels}
Every normal subgroup of $P$ is a coordinate subgroup. In particular, the quotient by a normal subgroup identifies with the complementary product.
\end{lemma}
\begin{proof}
If a normal subgroup $N$ projects nontrivially to $T_i$, choose $x\in N$ with nonidentity $i$-th coordinate. Since the center of $T_i$ is trivial, a commutator of $x$ with an element of $T_i$ is nontrivial. It lies in $N\cap T_i$, a normal subgroup of $T_i$. Thus $T_i\Le N$. Applying this to all nontrivial projections gives the assertion.
\end{proof}

\section{Spectral blocks and commutator phases}\label{sec:42}
A commuting family in the group gives a family of nearly commuting unitaries. We first fix one basis in which all of them are nearly diagonal. By grouping the basis vectors into blocks we can then recover an exact permutation from each of a number of approximate products.

\begin{lemma}\label{lem:42-diagonal-approximation}
Let $A$ be a pairwise commuting set in a group and let a $d$-dimensional local unitary model on a domain containing $A\cup A^2$ have error at most $\delta$. For sufficiently small $0<\delta<1$ with $d\Le\delta^{-.04}$ there is one orthonormal basis and diagonal unitaries $E(x)$ with
\[
 \norm{\pi(x)-E(x)}\Le\delta^{.35}\qquad(x\in A).
\]
For $d\Le D^4$ and model error at most $D^{-100}$ this gives error at most $D^{-25}$ for sufficiently large $D$.
\end{lemma}
\begin{proof}
The original additive commutators have norm at most $2\delta$, since both orders approximate the same product. Starting with the full space, split blocks orthogonally, keeping a family of unitaries on each block. Write $t=\delta^{.35}/2$. If some current unitary $W$ on a block has distance greater than $t$ from every unit scalar, join eigenvalues at distance at most $t/d$. This graph is disconnected. Otherwise every eigenvalue would be within $t$ of the first by a path of at most $d-1$ edges.

Split off one component. If the current additive commutators have norm at most $4\delta$, each entry of any unitary across this split in an eigenbasis of $W$ has modulus at most $4d\delta/t$. Thus the two off-diagonal blocks have norms at most $b=4d^2\delta/t\Le8\delta^{.57}$. Each diagonal compression has singular values in $[\sqrt{1-b^2},1]$, so replacing it by its unitary polar factor costs at most $b^2$. The omitted products cost at most $2b^2$ in the commutator, and the two polar replacements cost at most $4b^2$ more.

There are fewer than $d$ splits. Since $6db^2=O(\delta^{1.10})$, the bound $4\delta$ holds throughout by induction. Each split changes a given matrix by at most $b+b^2$, as the off-diagonal blocks have orthogonal domains and ranges. At termination approximate the unitaries on each remaining block by scalars within $t$. In any adapted orthonormal basis the total cost is at most $d(b+b^2)+t\Le\delta^{.35}$.
\end{proof}

For the rest of this section and the next, take the local matrix hypotheses of Section~\ref{hyp:4-1-matrix-data}, including \eqref{eq:5-separation}. No bound on $|G|$ is required. If the elements of $A\subseteq V_{sX^{150}}$ commute pairwise, then $A\cup A^2\subseteq V_R$. Taking $\delta=X^{-1000}$ in Lemma~\ref{lem:42-diagonal-approximation} gives simultaneous diagonal approximations
\begin{equation}\label{eq:5-diagonal}
 \norm{\pi(a)-\lambda(a)}\Le X^{-340}\qquad(a\in A).
\end{equation}

\leavevmode\phantomsection\label{def:42-block-data}%
Let $D\triangleleft J\Le G$ satisfy $D'\Le C=Z(D)$. Then $C$ is normal in $J$. A partition $\mathcal P$ of an orthonormal basis gives mutually orthogonal subspaces, called blocks. Write $n_E=\dim E$ for $E\in\mathcal P$. We say a unitary permutes the blocks if it maps each block onto a block. For a dimension-preserving permutation $\sigma$ of the blocks put
\[
m(\sigma)=\sum_{E:\sigma E\ne E} n_E.
\]

\begin{lemma}\label{lem:42-block-action}
There is a partition $\mathcal P$ and for each $y\in J\cap V_{sX^{90}}$ a unitary $U(y)$ permuting the blocks, with $\norm{\pi(y)-U(y)}\Le X^{-80}$. Write $\sigma(y)$ for the induced permutation. The permutations multiply exactly when both inputs and their product are in this domain. If $y$ centralizes $C$, then $\sigma(y)=1$.

For every $a\in C\cap V_{sX^{110}}$, the matrix $\pi(a)$ is within $X^{-75}$ of a unitary acting by a scalar on each block. If $\sigma(y)\ne1$, there is an $a\in C\cap V_{2sX^{110}}$ with this same approximation and
\begin{equation}\label{eq:5-moved}
1\ne[y,a]\in V_{sX^{120}},\qquad
\norm{\pi([y,a])-I}_2^2\Le4m(\sigma(y))+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:42-diagonal-approximation} to $C\cap V_{sX^{120}}$. For integers $0\Le k\Le\lceil X^6\rceil$ put
\[
r_k=s(X^{110}+kX^{100}),\qquad
\tau_k=X^{-200}-kX^{-230}.
\]
Join two basis indices if the corresponding entries of $\lambda(a)$ differ by at most $\tau_k$ for every $a\in C\cap V_{r_k}$. The partition into connected components refines as $k$ increases. At most $d-1$ refinements are strict. Choose $k$ for which the partitions at $k$ and $k+1$ coincide and use this partition for $\mathcal P$. For each $a\in C\cap V_{r_k}$, entries in a component differ by at most $d\tau_k$. By \eqref{eq:5-diagonal} this gives the asserted scalar approximation throughout $C\cap V_{r_k}$.

Retain the entries of $\pi(y)$ of modulus at least $X^{-90}$. Unitarity and $d\Le X^3$ ensure that every row and column has a retained entry. For $a\in C\cap V_{r_k}$ put $a'=y^{-1}ay$. Since $r_{k+1}-r_k>2sX^{90}$, we have $a'\in C\cap V_{r_{k+1}}$. From $ay=ya'$ we get
\[
\norm{\lambda(a)\pi(y)-\pi(y)\lambda(a')}\Le3X^{-340}.
\]
In particular, at a retained entry in row $p$ and column $u$,
\begin{equation}\label{eq:5-retained}
|\lambda(a)_{pp}-\lambda(a')_{uu}|\Le3X^{-250}.
\end{equation}
If two column indices are equal or adjacent at $k+1$, any two rows with retained entries in these columns are equal or adjacent at $k$, since $6X^{-250}<\tau_k-\tau_{k+1}$. Following paths along the columns shows that the retained entries from any one block all land in a single block. Every target block is reached, giving a permutation. If $y$ centralizes $C$, then $a'=a$, so the two indices of every retained entry lie in the same block.

Deleting all entries outside this block pattern costs at most $dX^{-90}$ in operator norm. The resulting operator is invertible, so paired blocks have equal dimension. Its singular values differ from one by at most $dX^{-90}$. Taking the unitary polar factor therefore gives $U(y)$ with the required error. Two unitaries inducing different block permutations have distance at least one, as their values on some unit vector lie in orthogonal blocks. Hence local multiplication of $\pi$ gives exact multiplication of the permutations.

Suppose a block moves. Choose a retained entry linking different blocks. Its indices are not adjacent at $k$, so some $a\in C\cap V_{r_k}$ separates their diagonal entries by more than $\tau_k$. If $a$ commuted with $y$, this would contradict \eqref{eq:5-retained} with $a'=a$.

Let $Z_a$ denote the approximating block scalar unitary. The commutator $[U(y),Z_a]$ is the identity on every fixed block and is within $O(X^{-75})$ of $\pi([y,a])$ in operator norm. Each moved block contributes at most four times its dimension to the squared Hilbert--Schmidt displacement of $[U(y),Z_a]$. Replacing this unitary by $\pi([y,a])$ changes the squared displacement by $O(dX^{-75})=o(1)$. This proves \eqref{eq:5-moved}, since $r_k\Le2sX^{110}$ and $2r_k+2sX^{90}<sX^{120}$.
\end{proof}

\leavevmode\phantomsection\label{def:42-phase}%
If $\sigma(u)=1$, write $U_E(u)=U(u)|_E$. Consider pairs satisfying
\begin{equation}\label{eq:5-phase-domain}
u,v\in J\cap V_{sX^{80}},\qquad \sigma(u)=\sigma(v)=1,\qquad [u,v]\in C.
\end{equation}
For each block $E$ we seek an $n_E$-th root of unity $\chi_E(u,v)$ with
\begin{equation}\label{eq:5-phase}
\norm{[U_E(u),U_E(v)]-\chi_E(u,v)I_E}\Le X^{-70}.
\end{equation}

\begin{lemma}\label{lem:42-phase-rules}
The phases $\chi_E(u,v)$ exist uniquely. They multiply separately in each variable and are inverted by interchanging the inputs. Simultaneous conjugation by any $y\in J\cap V_{sX^{80}}$ fixing every block preserves them. These rules apply whenever all pairs involved satisfy \eqref{eq:5-phase-domain}.

The inputs commute if and only if every phase is one. Moreover, every $u\in J\cap V_{sX^{80}}$ fixing the blocks centralizes $C\cap V_{sX^{80}}$.
\end{lemma}

\begin{proof}
Since $[u,v]\in C\cap V_{4sX^{80}}$, Lemma~\ref{lem:42-block-action} puts $\pi([u,v])$ within $X^{-75}$ of a block scalar unitary. It is also within $O(X^{-80})$ of $[U(u),U(v)]$. On each block we can therefore choose the arguments of the eigenvalues of the matrix commutator within $O(X^{-75})$ of a common argument. Their sum is a multiple of $2\pi$ since the determinant is one. Exponentiating $i$ times their mean gives the desired root. Distinct $n_E$-th roots are separated by at least $2/n_E$ if $n_E>1$.

For multiplication in the first input use
\[
[AB,F]=A[B,F]A^{-1}[A,F].
\]
Replace the two commutators on the right by their phases. For a product $uv$ of block-fixing elements, $U_E(uv)$ differs from $U_E(u)U_E(v)$ by $O(X^{-80})$ whenever all three terms are defined. Thus the phase on the left and the product of the two phases on the right differ by $O(X^{-70})$ and must agree. Since $[B,A]=[A,B]^{-1}$, interchanging the inputs inverts the phase and gives multiplication in the second input. Simultaneous conjugation within a block fixes scalar matrices, so the same comparison gives conjugation invariance. All intermediate products have radius at most a fixed multiple of $sX^{80}$, inside the block action domain.

If all phases are one, then $\norm{\pi([u,v])-I}=O(X^{-70})$, forcing $[u,v]=1$ by \eqref{eq:5-separation}. Conversely, if $[u,v]=1$, the matrix commutator is within $O(X^{-80})$ of $I$, so the unique phase on each block is one. Finally, for $v\in C\cap V_{sX^{80}}$ and $u$ as in the last assertion, the scalar approximation to $\pi(v)$ commutes with $U(u)$. Again \eqref{eq:5-separation} gives $[u,v]=1$.
\end{proof}

\begin{lemma}\label{lem:42-column-bound}
Fix a block $E$ and a finite set $\mathcal T$. As $u$ ranges over the elements for which $(u,a)$ satisfies \eqref{eq:5-phase-domain} for every $a\in\mathcal T$, there are at most $2n_E^2$ distinct columns $(\chi_E(u,a))_{a\in\mathcal T}$.
\end{lemma}

\begin{proof}
If $\mathcal T$ is empty there is just one column. Otherwise take one representative per column. For distinct columns represented by $u,v$, choose a distinguishing test $a$. By \eqref{eq:5-phase}, conjugation by $U_E(a)$ sends the two representative unitaries within $X^{-70}$ of their scalar multiples by the respective inverse phases. Conjugation preserves their normalized inner product. The error in this inner product is at most $2X^{-70}$, so division by the distance between the phases gives
\[
\frac{1}{n_E}|\langle U_E(u),U_E(v)\rangle|\Le n_E X^{-70}\Le X^{-30}.
\]
Indeed each operator norm error of $X^{-70}$ gives a Hilbert--Schmidt error of at most $\sqrt{n_E}X^{-70}$.

For $z$ representatives the Gram matrix of the normalized matrices $U_E(u)/\sqrt{n_E}$ has diagonal one, rank at most $n_E^2$ and squared Hilbert--Schmidt norm at most $z+z^2X^{-60}$. Cauchy--Schwarz on its eigenvalues gives $z^2\Le n_E^2(z+z^2X^{-60})$. Since $n_E\Le X^3$, this proves the claim.
\end{proof}

\section{A finite action on columns}\label{sec:43}
An element fixing every block may still act by conjugation on $D$. To detect this action modulo $C$, we test elements of $D$ against short conjugates of its generators. Since $D'\Le C$ and $D$ centralizes $C$, the phases are defined for all the resulting pairs.

\leavevmode\phantomsection\label{def:43-test-domain}%
Let $\mathcal D$ be a symmetric generating set for $D$ in $V_{sX^{40}}$ containing $1$. Put
\begin{equation}\label{eq:5-tests}
\begin{aligned}
    \mathcal W&=\{y\in J\cap V_{sX^{50}}:\sigma(y)=1\},\\
    \mathcal A_j&=\{wcw^{-1}:c\in\mathcal D,\ w\in\mathcal W^j\},
                       \qquad 0\Le j\Le\lceil X^5\rceil.
\end{aligned}
\end{equation}
Here $\mathcal W^0=\{1\}$. The increasing symmetric sets $\mathcal A_j$ lie in $D\cap V_{sX^{56}}$ by normality and the bound on $j$.

\begin{lemma}\label{lem:43-column-action}
One can choose a single $\mathcal A=\mathcal A_j$ so that on each block $E$ the finite abelian group
\begin{equation}\label{eq:5-columns}
F_E=\langle v_E(c):c\in\mathcal A\rangle,\qquad
v_E(c)=(\chi_E(c,a))_{a\in\mathcal A},
\end{equation}
has order at most $2n_E^2$ and admits the following local action. Use the formula for $v_E(c)$ for all $c\in D\cap V_{sX^{70}}$, without requiring all these columns to lie in $F_E$. There are maps
\[
\theta_E:\mathcal W\longrightarrow\operatorname{Aut}(F_E),\qquad
\theta=(\theta_E)_E:\mathcal W\longrightarrow
                        \Lambda=\prod_E\operatorname{Aut}(F_E),
\]
that multiply exactly for $y,z,yz\in\mathcal W$ and satisfy
\begin{equation}\label{eq:5-column-action}
\theta_E(y)v_E(c)=v_E(ycy^{-1})\qquad(y\in\mathcal W,\ c\in\mathcal A).
\end{equation}
In particular $\log|\operatorname{Aut}(F_E)|\ll\log^2(2n_E)$ and $\log|\Lambda|\ll d$.
\end{lemma}

\begin{proof}
For a fixed block write $v_j(c)$ for the column tested on $\mathcal A_j$ and $F_j$ for the group generated by $v_j(c)$ for $c\in\mathcal A_j$, with coordinatewise multiplication. It is a subgroup of a product of groups of $n_E$-th roots of unity. If $|F_j|>2n_E^2$, its ball of radius $2n_E^2$ in these generators would contain at least $2n_E^2+1$ elements, since the ball grows at each step until it fills $F_j$. By Lemma~\ref{lem:42-phase-rules}, every such product of columns is the column of a product in $D$. All prefixes lie in $V_{sX^{63}}$, since $2n_E^2sX^{56}<sX^{63}$. This contradicts Lemma~\ref{lem:42-column-bound}.

Restriction of $F_{j+1}$ to the coordinates in $\mathcal A_j$ has image containing $F_j$, because every old generator is still available. Thus $|F_j|$ divides $|F_{j+1}|$. On each block at most $O(\log(2n_E))$ transitions increase the order. In all there are $O(d\log X)$ exceptional positions. Since $d\Le X^3$, we can choose $j<\lceil X^5\rceil$ with equality of orders on every block. Restriction then identifies $F_{j+1}$ with $F_j$.

Set $\mathcal A=\mathcal A_j$ and $F_E=F_j$. Extend a column uniquely to $F_{j+1}$. For $y\in\mathcal W$ read the entries at $y^{-1}ay$ as $a$ runs through $\mathcal A_j$. These conjugates belong to $\mathcal A_{j+1}$ by \eqref{eq:5-tests}. This rule is multiplicative on columns. The extension of $v_j(c)$ for $c\in\mathcal A_j$ is $v_{j+1}(c)$, so simultaneous conjugation gives $v_j(ycy^{-1})$. This lies in $F_j$ since $ycy^{-1}\in\mathcal A_{j+1}$. Thus the rule defines an endomorphism with \eqref{eq:5-column-action}.

For $y,z,yz\in\mathcal W$, the result of applying $z$ to $v_j(c)$ extends uniquely to $v_{j+1}(zcz^{-1})$. Reading the entries for $y$ now gives $v_j(yzcz^{-1}y^{-1})$ by the same conjugation rule. This is exactly the result for $yz$ on the generator. The identity acts trivially and $\mathcal W$ is symmetric, so these maps are automorphisms.

A group of order $f$ has a generating set of at most $\log_2 f$ elements, since each new generator at least doubles the order of the subgroup generated. Thus its automorphism group has order at most $f^{\log_2 f}$. Summing $\log^2(2n_E)\ll n_E$ gives the bound for $\Lambda$.
\end{proof}

\begin{lemma}\label{lem:43-phase-witness}
For $y\in\mathcal W$ the following assertions hold.
\begin{enumerate}
\item If $\theta(y)=1$, then $[y,c]\in C$ for every $c\in\mathcal D$. All these commutators commute with every member of $\mathcal W$.
\item If $\theta(y)\ne1$, there exists $w\in V_{sX^{70}}\setminus\{1\}$ such that
\begin{equation}\label{eq:5-active}
\norm{\pi(w)-I}_2^2\Le4\sum_{E:\theta_E(y)\ne1}n_E+o(1).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $c,a\in\mathcal A$ the $a$-coordinate of \eqref{eq:5-column-action} gives
\[
\chi_E([y,c],a)=\chi_E(ycy^{-1},a)\chi_E(c,a)^{-1}
               =\frac{(\theta_E(y)v_E(c))_a}{v_E(c)_a}.
\]
All intermediate products lie in $V_{sX^{70}}$. If $\theta(y)=1$, then $[y,c]\in D$ has trivial phases against $\mathcal D\subseteq\mathcal A$ on every block. By Lemma~\ref{lem:42-phase-rules} it commutes with the generators of $D$, hence lies in $C$. The same lemma gives the required commutation with $\mathcal W$.

Otherwise some $\theta_E(y)$ changes a generating column in \eqref{eq:5-columns}. Choose $c,a\in\mathcal A$ so that the displayed ratio differs from one on this block. Then $w=[[y,c],a]\ne1$ by Lemma~\ref{lem:42-phase-rules}. On every block with $\theta_E(y)=1$, the same $c,a$ give ratio one. By \eqref{eq:5-phase} and local multiplication, $\pi(w)$ is within $O(X^{-70})$ of the direct sum of the rounded commutator phases times the block identities. This operator is the identity on the blocks with $\theta_E(y)=1$. On all other blocks the phase is at distance at most two from one, and $dX^{-70}=o(1)$. This proves the second assertion.
\end{proof}

\section{The order of a soluble permutation group}\label{sec:44}
We record an order estimate for the soluble groups that occur in permutation actions. Here the degree alone controls the logarithm of the order.

\begin{lemma}\label{lem:44-soluble-permutations}
A soluble permutation group on $n\Ge1$ points has order at most $\exp(4(n-1))$.
\end{lemma}
\begin{proof}
Induct on $n$, starting with the trivial case $n=1$. For an intransitive action, the group embeds in the product of its orbit actions, so the induction bounds multiply to at most the required bound. In the transitive imprimitive case use a system of $b>1$ blocks of size $a>1$. The block action and its kernel have orders at most $\exp(4(b-1))$ and $\exp(4b(a-1))$, respectively.

In the remaining primitive case choose a minimal nontrivial normal subgroup $N$. It is abelian by solubility and minimality, and is elementary abelian by considering the subgroup killed by a prime dividing its order. Its orbits form a system of blocks. Since the permutation group is faithful and primitive, $N$ is transitive. A point stabilizer in a transitive abelian group fixes all points, so $N$ acts regularly.

The original point stabilizer acts faithfully by conjugation on $N$, because an element centralizing $N$ and fixing one point fixes every point. Writing $n=p^k=|N|$, the order is at most $n p^{k^2}$. Its logarithm is at most $\log n+(\log n)^2/\log 2\Le4(n-1)$, using $(\log n)^2\Le n-1$ for $n\Ge1$.
\end{proof}

\section{Lifts through two finite actions}\label{sec:45}
In this section and the next we assume the lifting hypotheses of Section~\ref{hyp:41-local-data}, including $\log|G|\Le X$ and $\delta_0=10^{-5}$ in \eqref{eq:5-separation}. The actions on blocks and columns are defined only for short words. Choose one representative of each element of $P$. We show that the images of the resulting Schreier generators normally generate a soluble subgroup. The action modulo this subgroup gives a homomorphism from $P$.

\begin{lemma}\label{lem:45-local-quotient}
Let $q:J\to P$ be as in Definition~\ref{def:41-section}. Let $S\subseteq J$ be symmetric, contain $1$, and satisfy $q(S)=P$. Suppose a map
\[
\psi:S^{X^{40}}\to\Lambda,\qquad \log|\Lambda|\Le X^{10},
\]
to a finite group preserves each product whose factors and value lie in its domain. Put $L=\langle\psi(S)\rangle$ and take $\ell$ from \eqref{eq:5-derived-length}. There are a normal subgroup $N$ of $L$ with $N^{(\ell)}=1$ and a surjection $\beta:P\to L/N$ satisfying
\begin{equation}\label{eq:5-quotient}
\beta(q(a))=\psi(a)N\qquad(a\in S).
\end{equation}
For every subgroup $B\Le P$ in which each element is a commutator of two elements of $B$, there are symmetric lifts of all of $B$, including $1$, in $S^{X^{10}}$. Their images under $\psi$ lie in the $\ell$-th derived subgroup of the preimage of $\beta(B)$ in $L$. In particular one can lift $\ker\beta$ with trivial $\psi$-image.
\end{lemma}

\begin{proof}
Exact local multiplication forces $\psi(1)=1$ and preserves inverses. Choose $w_t\in S$ with $q(w_t)=t$ and $w_1=1$. In $L$ let $N$ be the normal closure of the images under $\psi$ of the words
\begin{equation}\label{eq:5-relators}
w_t a w_{tq(a)}^{-1}\qquad(t\in P,\ a\in S).
\end{equation}
They have length at most three, so $\psi(w_t)\psi(a)N=\psi(w_{tq(a)})N$. Taking $a=w_u$ shows that $\beta(t)=\psi(w_t)N$ defines a homomorphism. Taking $t=1$ proves \eqref{eq:5-quotient}, hence surjectivity.

Apply Lemma~\ref{lem:11-normal-generation} in $L$ with size bound $X^{10}$. The images of the words in \eqref{eq:5-relators} and their conjugates by at most $\lceil2X^{10}\rceil$ letters from $\psi(S)$ generate $N$. Include their inverses and $1$. The corresponding words in $S$ have length $O(X^{10})$ and values in $\ker q$. Apply Lemma~\ref{lem:41-derived-words} to $N$ with $Z=X^{10}$. After $\ell$ rounds the words in the original alphabet have length
\[
O(X^{10}4^\ell X^{10})=O(X^{28}).
\]
All prefixes lie in the domain of $\psi$. Before applying $\psi$, the words at round $j$ belong to $(\ker q)^{(j)}$, since the conjugators are products of the chosen generators with values in $\ker q$. At $j=\ell$ this derived group is trivial by Lemma~\ref{lem:41-derived-words} for the soluble kernel of log order at most $X$. Thus $N^{(\ell)}=1$.

Start with $S\cap q^{-1}(B)$ and replace the current letters by all pairwise commutators for $\ell$ rounds. The sets remain symmetric, contain $1$ and map onto $B$. Their final length is at most $4^\ell<X^{10}$. By \eqref{eq:5-quotient} the initial images under $\psi$ lie in the preimage of $\beta(B)$. Exact local multiplication puts the final images in its $\ell$-th derived subgroup.

By Lemma~\ref{lem:41-coordinate-kernels}, $\ker\beta$ is a coordinate product. Every element of a finite nonabelian simple group is a commutator \citep[Propositions 1.19 and 1.21]{NikolovSegal}. Applying this in each coordinate, we may take $B=\ker\beta$. Its lifts obtained above map into $N^{(\ell)}=1$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:45-unitary-correction}
If $M\Le G$ lies inside $V_R$, there is a faithful representation $\omega:M\to\mathrm U(d)$ with $\norm{\omega(g)-\pi(g)}\ll X^{-1000}$ for all $g\in M$.
\end{lemma}

\begin{proof}
Use normalized counting measure on $M$ and let $L_g f(t)=f(g^{-1}t)$ on the space of $\mathbb C^d$-valued functions on $M$. The map $(Av)(t)=\pi(t)^*v$ defines an isometry. Since $g^{-1},t,g^{-1}t\in M$, multiplicativity with error $\epsilon=X^{-1000}$ gives
\[
\norm{L_g A-A\pi(g)}\Le\epsilon,\qquad
       \norm{L_g AA^*L_g^*-AA^*}\Le2\epsilon.
\]
The average of the conjugate projections commutes with all $L_g$ and is within $2\epsilon$ of $AA^*$. By the variational principle its eigenvalues lie within $2\epsilon$ of zero or one, with exactly $d$ near one. Its spectral projection $\Pi$ above $1/2$ is therefore within $4\epsilon$ of $AA^*$.

Put $B=\Pi A(A^*\Pi A)^{-1/2}$. Since $\norm{A^*\Pi A-I}\Le4\epsilon$, this is an isometry onto the image of $\Pi$ with $\norm{A-B}=O(\epsilon)$. The image is $L_g$-invariant for every $g$, so $\omega(g)=B^*L_gB$ is a unitary representation. The estimate for $L_gA-A\pi(g)$ gives the claimed approximation. Faithfulness follows from \eqref{eq:5-separation}.
\end{proof}

\begin{lemma}\label{lem:45-central-cover}
Suppose $q:J\to P$ has central kernel and a symmetric set $Y\subseteq J\cap V_{4sX^{20}}$ maps onto $P$. For each $i$ put $E_i=q^{-1}(T_i)$ and $M_i=E_i'$. Then the $M_i$ are commuting quasisimple groups, with $M_i/Z(M_i)\simeq T_i$. Their product $M$ is contained in $V_{sX^{23}}$ and has a faithful $d$-dimensional unitary representation approximating $\pi$ as in Lemma~\ref{lem:45-unitary-correction}.
\end{lemma}

\begin{proof}
Since $T_i$ is perfect, $q(M_i)=T_i$ and $E_i=M_i\ker q$. Centrality then gives $M_i=E_i'=M_i'$. Its center is its intersection with the kernel since $T_i$ is centerless. For $i\ne j$, the commutators of $E_i$ and $E_j$ lie in the central kernel. For fixed $y\in E_j$, $x\mapsto[x,y]$ on $E_i$ is thus a homomorphism to the kernel, vanishing on $M_i$.

Every element of a finite quasisimple group is a product of at most two commutators \citep[Propositions 1.19 and 1.21]{NikolovSegal}. Replace each input by a member of $Y$ with the same projection. This multiplies each input by a central element and leaves the commutator unchanged. Hence $M_i\subseteq V_{32sX^{20}}$. Since $\log|P|\Le X$ and each factor has order at least three, there are at most $X$ factors. This gives the asserted radius for their product, to which we apply Lemma~\ref{lem:45-unitary-correction}.
\end{proof}

\begin{lemma}\label{lem:45-three-actions}
Suppose $q:J\to P$ has soluble kernel and $P$ has lifts in $V_s$. The factors split into three coordinate products. For each of the first two there is a finite group $L$ with a normal subgroup $N$ such that $L/N$ is that product and $N^{(\ell)}=1$, with $\ell$ as in \eqref{eq:5-derived-length}. After restricting $J$ to the subgroup generated by symmetric lifts in $V_s$, the two actions use the same $D$ and the same blocks.
\begin{enumerate}
\item In the first case $L$ is a subgroup of the dimension-preserving permutation group of the blocks of Lemma~\ref{lem:42-block-action}. Each element of $L/N$ has a lift $y\in J\cap V_s$ whose permutation $\sigma(y)$ represents it.
\item In the second case $L\Le\prod_E\operatorname{Aut}(F_E)$ for the groups of Lemma~\ref{lem:43-column-action}. Each element of $L/N$ has a lift $y\in\mathcal W\cap V_{sX^{10}}$ whose column action $\theta(y)$ represents it.
\item The third product has a central cover $M\subseteq V_{sX^{23}}$ as in Lemma~\ref{lem:45-central-cover}, with commuting quasisimple groups and a faithful unitary representation approximating $\pi$.
\end{enumerate}
In either of the first two cases suppose $B\Le L/N$ and every element of $B$ is a commutator in $B$. One can choose lifts of all of $B$ in $V_{sX^{20}}$ whose actions lie in the $\ell$-th derived subgroup of the preimage of $B$ in $L$. In the second case these lifts still belong to $\mathcal W$.
\end{lemma}

\begin{proof}
\noindent\textup{(1)}\enspace Take symmetric lifts $S\subseteq J\cap V_s$ containing $1$ and replace $J$ by $\langle S\rangle$. The restriction of $q$ is still onto and its kernel $U$ is soluble. Use Lemma~\ref{lem:41-central-layers} for $J,U$ to obtain $D=\langle\mathcal D\rangle$ and put $C=Z(D)$. Construct the blocks for this $D$. The permutation map $\sigma$ multiplies exactly on $S^{X^{40}}$, and its target has log order at most $d\log(2d)\Le X^{10}$.

Apply Lemma~\ref{lem:45-local-quotient} with $\psi=\sigma$. By Lemma~\ref{lem:41-coordinate-kernels}, $\ker\beta$ is a coordinate product. Its complement is the first product, identified by $\beta$ with $L/N$. The letters of $S$ above this complement give the required lifts by \eqref{eq:5-quotient}. Viewing $B$ as a subgroup of the complement gives the additional assertion for $B$ by the same lifting lemma. We use this identification also for the column action. The remaining product $\ker\beta$ has symmetric lifts $S_1\subseteq S^{X^{10}}$ containing $1$ and fixing every block.

\noindent\textup{(2)}\enspace Every word of length at most $X^{40}$ in $S_1$ has radius at most $sX^{50}$. All its prefixes fix the blocks by exact multiplication of the permutations. Thus $S_1^{X^{40}}\subseteq\mathcal W$. The map $\theta$ multiplies exactly there and its target has log order $O(d)\Le X^{10}$ by Lemma~\ref{lem:43-column-action}. Restrict $q$ to the preimage of the remaining product and apply Lemma~\ref{lem:45-local-quotient} with alphabet $S_1$ and $\psi=\theta$. As before, the complementary coordinates give the second product. Its lifts for $B$ have length at most $X^{10}$ in $S_1$, hence radius at most $sX^{20}$. The remaining product has symmetric lifts
\[
S_2\subseteq S_1^{X^{10}}\subseteq\mathcal W\cap V_{sX^{20}},
\]
containing $1$ and acting trivially on all column groups.

\noindent\textup{(3)}\enspace For $y\in S_2$ and $c\in \mathcal D$, the commutator $[y,c]$ commutes with every element of $S_2$ by part~1 of Lemma~\ref{lem:43-phase-witness}, and belongs to $C$. For fixed $c$, induction on word length using $[yz,c]=y[z,c]y^{-1}[y,c]$ shows that $y\mapsto[y,c]$ is a homomorphism on $\langle S_2\rangle$ with values in the abelian group $C\cap C_J(\langle S_2\rangle)$. Thus each commutator of two letters centralizes every generator of $D$, giving
\[
Y=\{[y,z]:y,z\in S_2\}\subseteq C_J(D)\cap V_{4sX^{20}}.
\]
The set $Y$ is symmetric, contains $1$, and maps onto the remaining product by \citep[Propositions 1.19 and 1.21]{NikolovSegal}.
Use one letter $w_t\in Y$ above each element $t$ of this product, with $w_1=1$. The kernel of $q$ on $\langle Y\rangle$ is generated by the words in \eqref{eq:5-relators} with $a\in Y$. Indeed, in a word of trivial image, insert $w_t^{-1}w_t$ after each prefix of image $t$. The resulting generators lie in $C_J(D)\cap U$ and have radius at most $12sX^{20}<sX^{30}$. By \eqref{eq:5-centralizer} they are central in $C_J(D)$, hence in $\langle Y\rangle$. Lemma~\ref{lem:45-central-cover} now applies to this restriction of $q$.
\end{proof}

\section{Simple quotients}\label{sec:46}
\begin{lemma}\label{lem:46-permutation-quotient}
If a subgroup of the symmetric group on $n$ points maps onto a nontrivial finite group $T$, then $T$ has a nontrivial permutation representation on at most $n$ points.
\end{lemma}

\begin{proof}
Among subgroups mapping onto $T$, choose $H$ of least order. Take a point moved by $H$. Its stabilizer in $H$ is proper, so its image is a proper subgroup of $T$. The index of that image is at most the size of the point orbit, hence at most $n$. The coset action gives the claim.
\end{proof}

\begin{proposition}\label{prop:46-simple-section}
Let $J\Le G$ map onto a nonabelian simple group $T$ with soluble kernel and with lifts in $V_s$. Then $T$ has a nontrivial complex representation of degree at most $2d^2$. If $T$ is not isomorphic to an alternating group, then
\[
\log|T|\ll\log^2(2d),\qquad \log|T|\Le C_* (\log X)^2,
\]
with $C_*$ as in Lemma~\ref{lem:13-degree}. This applies to each factor of a product with such lifts and soluble kernel.
\end{proposition}

\begin{proof}
For a product, restrict the homomorphism to the preimage of the given factor. Each element of this factor still has a lift in $V_s$, and the kernel is unchanged. Apply Lemma~\ref{lem:45-three-actions} to the single simple quotient.

For the block action there are at most $d$ points. For the column action the target embeds into the symmetric group on the disjoint union of the groups $F_E$, whose size by Lemma~\ref{lem:43-column-action} is at most
\[
\sum_E2n_E^2\Le2d^2.
\]
In either case Lemma~\ref{lem:46-permutation-quotient} gives a nontrivial action of $T$ by complex permutation matrices.

In the remaining case the quasisimple cover has a faithful complex representation of degree $d$. In an irreducible summand with nontrivial action, the center acts by scalars, by Schur's lemma. The action on the endomorphisms by conjugation factors through $T$. It is nontrivial since a perfect group cannot act nontrivially through scalars. Its degree is at most $d^2$. The order estimates follow from Lemma~\ref{lem:13-degree} since $2d^2\Le X^{10}$.
\end{proof}
\chapter{Moments of matrix coefficients}\label{sec:moments}
Consider independent samples from a set of unit vectors. When the two moment roots of the inner product are close in relative terms, a pair of opposite caps captures a prescribed amount of probability. In a unitary representation the inner product of two translates of the same vector depends only on the difference of the translating elements. We therefore also need to count differences that belong to a conjugacy class.

\section{Two even moments and a spherical cap}\label{sec:51}
The spaces in this section are finite dimensional. For a scalar random variable $Z$ we write $\norm{Z}_{L^p}=(\mathbb E|Z|^p)^{1/p}$. We begin with a tensor estimate uniform over all finite dimensions.

\leavevmode\phantomsection\label{def:51-slot-projection}%
Let $E$ be a complex Hilbert space and $m$ a positive integer. For a unit vector $w\in E$ put $P_w=ww^*$. Fix $0<\delta<1$. In $E^{\otimes m}$ let $\Pi_w$ be the sum of all tensor products of $m$ factors $P_w$ or $I-P_w$ with at most $\delta m$ occurrences of $I-P_w$. This is an orthogonal projection since the summands have mutually orthogonal ranges.

On two copies of $E^{\otimes m}$ let $S_i$ swap slot $i$. The commuting orthogonal projections $(I+S_i)/2$ have product
\[
\mathcal S=\prod_{i=1}^m \frac{I+S_i}{2}.
\]

\begin{lemma}\label{lem:51-symmetric-tensor}
For fixed $0<\delta<1$ and $b>0$, there is no sequence of symmetric unit tensors $\psi\in E^{\otimes m}$, with $m\to\infty$ and possibly varying $E$, satisfying both
\[
\norm{\mathcal S(\psi\otimes\psi)}^2\Ge e^{-o(m)},
\qquad
\sup_{\norm{w}=1}\norm{\Pi_w\psi}^2\Le e^{-bm}.
\]
\end{lemma}

\begin{proof}
Let $g_1,\ldots,g_m$ be independent standard complex Gaussian vectors in $E$, each with law $\nu$. In orthonormal coordinates the entries are independent with density $\pi^{-1}e^{-|z|^2}$ on $\mathbb C$, so their squared moduli are exponential of mean one. Contract $\psi$ against $g_1,\ldots,g_i$ in its first $i$ slots. Write $Q_i$ for the squared norm of the result and $\psi_i$ for its normalization to norm one. Thus $Q_0=1$ and $\psi_0=\psi$. If $Q_i=0$, take any symmetric unit tensor for $\psi_i$, since all further contractions vanish.

For $0\Le i<m$ define the positive semidefinite matrix $D_i$ by
$\langle\psi_i,(A\otimes I)\psi_i\rangle=\operatorname{tr}(D_i A)$ for all matrices $A$ on the next slot. Its trace is one. With $\mathcal F_i$ the information in the first $i$ samples, we have
\[
Q_{i+1}=Q_i g_{i+1}^*D_i g_{i+1}.
\]
Conditionally on $\mathcal F_i$, the last factor is a convex combination of independent mean-one exponentials, with weights the eigenvalues of $D_i$. Thus $(Q_i)$ is a nonnegative martingale. The conditional variance of the factor is $\operatorname{tr}D_i^2$, and by convexity its conditional third moment is at most six. Hence
\begin{equation}\label{eq:6-contractions}
\mathbb E(Q_{i+1}^2\mid\mathcal F_i)=Q_i^2(1+\operatorname{tr}D_i^2),
\qquad \mathbb E Q_i^3\Le 6^i.
\end{equation}
Set $a_i=2^{-i}\mathbb E Q_i^2$. These numbers are nonincreasing from one since $\operatorname{tr}D_i^2\Le1$. For a Gaussian vector $g$, $\mathbb E(gg^*)^{\otimes 2}$ equals $I+S$ with $S$ the swap. Its entry at row $(p,q)$ and column $(s,t)$ is $\delta_{ps}\delta_{qt}+\delta_{pt}\delta_{qs}$ by independence, circular symmetry and the fourth absolute moment two. Applying this in each slot gives
\[
a_m=\langle\psi\otimes\psi,\mathcal S(\psi\otimes\psi)\rangle
       =\norm{\mathcal S(\psi\otimes\psi)}^2.
\]

Suppose both estimates hold. Put $j=\lceil\sqrt{m(1-\log a_m)}\rceil$. Then $j=o(m)$ and $-\log a_m=o(j)$. Since $\sum_{i<j}\log(a_i/a_{i+1})\Le-\log a_m$, some $r<j$ satisfies $a_{r+1}/a_r=1-o(1)$. By \eqref{eq:6-contractions},
\[
 \frac{\mathbb E[Q_r^2(1-\operatorname{tr}D_r^2)]}{\mathbb E Q_r^2}
 =2(1-a_{r+1}/a_r)=o(1).
\]
Hence $E_r=\{\operatorname{tr}D_r^2\Ge1-\delta/8\}$ has probability $1-o(1)$ under the density $Q_r^2/\mathbb E Q_r^2$ relative to $\nu^{\otimes r}$.

We need this event under the law $\mathbb P$ of density $Q_m$ relative to $\nu^{\otimes m}$. Its first $r$ coordinates have density $Q_r$ by the martingale property. Cauchy--Schwarz and the cubic bound in \eqref{eq:6-contractions} give
\[
\mathbb P(E_r)=\mathbb E Q_r\mathbf1_{E_r}
\Ge\frac{(\mathbb E Q_r^2\mathbf1_{E_r})^2}{\mathbb E Q_r^3}
\Ge (1-o(1))(2/3)^r a_r^2\Ge e^{-o(m)}.
\]

Put $n=m-r$ and, for any unit $w$, let
\[
T_w=\frac{1}{n}\sum_{i=r+1}^m \mathbf1_{\{|\langle w,g_i\rangle|^2\Ge1\}},
\qquad b_0=(2-\delta/4)/e.
\]
On $E_r$ choose $w$ on the top eigenline of $D_r$. Its eigenvalue is at least $\operatorname{tr}D_r^2\Ge1-\delta/8$, so this line is unique. The tests depend only on its projection, a measurable function of $D_r$. Off $E_r$ use any fixed direction. The single-slot integral for passing the test is
\[
\mathbb E\,gg^*\mathbf1_{\{|\langle w,g\rangle|^2\Ge1\}}=(I+P_w)/e.
\]
Indeed the diagonal entry on $w$ is $\int_1^\infty x e^{-x}\,\D x=2/e$, the other diagonal entries are $1/e$, and the off-diagonal entries vanish. Under $\mathbb P$, condition on the first $r$ samples. Since the prefix has density $Q_r$, the event $Q_r=0$ has $\mathbb P$-probability zero. The conditional density of the remaining samples relative to $\nu^{\otimes n}$ is
\[
 Q_m/Q_r=|\langle g_{r+1}\otimes\cdots\otimes g_m,\psi_r\rangle|^2.
\]
Integrating all but one slot contributes an identity operator in each integrated slot. Since $\psi_r$ is symmetric, each indicator in $T_w$ has conditional mean $(1+w^*D_rw)/e$. On $E_r$ this exceeds $b_0$ by at least $\delta/(8e)$. As $0\Le T_w\Le1$, we obtain
\begin{equation}\label{eq:51-adaptive-test}
\mathbb P\{T_{w(g_1,\ldots,g_r)}\Ge b_0\}
       \Ge \frac{\delta}{8e}\mathbb P(E_r)\Ge e^{-o(m)}.
\end{equation}

Let $\mathbb P_{\mathrm{tail}}$ denote the law of the last $n$ coordinates under $\mathbb P$. For fixed $w$, the integral matrices for success and failure are $(I+P_w)/e$ and $I-(I+P_w)/e$. Both are diagonal on $\mathbb Cw\oplus w^\perp$. Expand their tensor product for each sequence of outcomes, putting $I$ on the first $r$ slots. This gives a sampling rule. Choose a pattern of the two subspaces in all $m$ slots with probability the squared norm of the corresponding projection of $\psi$. Given the pattern, the last $n$ tests are independent with success probabilities $2/e$ on $\mathbb Cw$ and $1/e$ on $w^\perp$.

If fewer than $\delta n/2$ of the last $n$ slots lie in $w^\perp$, the total number of such slots is at most $r+\delta n/2\Le\delta m$ for large $m$. These patterns have combined probability at most $\norm{\Pi_w\psi}^2$. For every remaining pattern the conditional mean of $T_w$ is at most $(2-\delta/2)/e$, so reaching $b_0$ requires an upward deviation of at least $\delta/(4e)$.

For a centered Bernoulli variable the logarithm of the moment generating function has value and derivative zero at zero. Its second derivative is a Bernoulli variance under exponential weighting, hence at most $1/4$. Multiply the resulting bounds $e^{s^2/8}$ and apply the exponential Markov inequality at $s=\delta/e$ to the sum. For some $b_1>0$ depending only on $b,\delta$, we obtain
\[
\sup_w\mathbb P_{\mathrm{tail}}\{T_w\Ge b_0\}\Le e^{-bm}+\exp(-2n(\delta/(4e))^2)
       \Le e^{-b_1m}.
\]

To compare fixed $w$ with the choice from the first $r$ samples, condition in reverse order. Contract $\psi$ against the last $n$ samples. The squared norm of the result is the density of $\mathbb P_{\mathrm{tail}}$ relative to $\nu^{\otimes n}$. After normalization we have a unit tensor in the first $r$ slots for almost every tail under $\mathbb P_{\mathrm{tail}}$. The squared absolute contraction of this tensor against $g_1,\ldots,g_r$ is the conditional density of these samples relative to $\nu^{\otimes r}$. Iterating \eqref{eq:6-contractions} bounds the integral of its square by $2^r$.

Hence the full density of $\mathbb P$ relative to $\nu^{\otimes r}\otimes\mathbb P_{\mathrm{tail}}$ has $L^2$ norm at most $2^{r/2}$. Under this product law the chosen direction is independent of the tail. Cauchy--Schwarz therefore bounds the probability in \eqref{eq:51-adaptive-test} by $2^{r/2}e^{-b_1m/2}$. Since $r=o(m)$ this is a contradiction.
\end{proof}

\begin{lemma}\label{lem:51-two-moments}
For every $0<\eta<1/10$ there are constants $c_\eta>0$ and $m_\eta$ with the following property. Let $v,v'$ be independent samples from the same distribution on a real unit sphere, let $Z=\langle v,v'\rangle$, and let $m\Ge m_\eta$ be even. If $0<t\Le1$ and
\[
\norm{Z}_{L^{2m}}\Le t,\qquad \norm{Z}_{L^m}\Ge(1-c_\eta)t,
\]
there is a real unit vector $w$ such that
\[
\Pr\{|\langle w,v\rangle|^2>(1-\eta)t\}>e^{-m}.
\]
\end{lemma}

\begin{proof}
Suppose the lemma fails for some $\eta$. Taking $c_\eta$ tending to zero and $m_\eta$ tending to infinity gives a sequence of counterexamples with $\norm{Z}_{L^m}\Ge (1-o(1))t$. For every real unit direction the event in the conclusion has probability at most $e^{-m}$. In the complexification of the real space put
\[
p=\mathbb E Z^m=\norm{\mathbb E v^{\otimes m}}^2\Ge t^m e^{-o(m)},\qquad
\psi=p^{-1/2}\mathbb E v^{\otimes m},\qquad \Psi=\mathbb E v^{\otimes 2m}.
\]
The symmetric tensor $\Psi$ is fixed by \hyperref[def:51-slot-projection]{the projection $\mathcal S$}. Since $\psi$ has real coordinates,
\[
\langle\psi\otimes\psi,\Psi\rangle
     =\mathbb E\langle\psi,v^{\otimes m}\rangle^2
     \Ge \big(\mathbb E\langle\psi,v^{\otimes m}\rangle\big)^2=p.
\]
By Cauchy--Schwarz, $\norm{\mathcal S(\psi\otimes\psi)}^2\Ge p^2/\norm{\Psi}^2\Ge e^{-o(m)}$, using $\norm{\Psi}^2=\mathbb E Z^{2m}\Le t^{2m}$.

Put $\delta=\eta/10$. For any complex unit vector $w$ write $B=(I+P_w)/2$ and $F=\{|\langle w,v\rangle|^2>(1-\eta)t\}$. The squared absolute projection is a weighted average of the squared real projections on the normalized nonzero parts of $w$, real and imaginary. The weights are the squared norms of those parts. Hence $\Pr(F)\Le2e^{-m}$.

On the range of $\Pi_w$ at most $\delta m$ factors of $B^{\otimes m}$ contribute an eigenvalue $1/2$, the others contributing one. Thus $\Pi_w\preceq 2^{\delta m}B^{\otimes m}$. Let $F'$ be the analogous event for $v'$. Outside $F\cup F'$, $\langle v,P_wv'\rangle$ has modulus at most $(1-\eta)t$. The triangle inequality in $L^m$ and $\norm{Z}_{L^m}\Le t$ give
\[
\begin{aligned}
\norm{\Pi_w\mathbb E\mathbf1_{F^c}v^{\otimes m}}^2
    &\Le 2^{\delta m}\mathbb E\mathbf1_{F^c}\mathbf1_{(F')^c}|\langle v,Bv'\rangle|^m\\
    &\Le 2^{\delta m}\Bigl\|(|Z|+(1-\eta)t)/2\Bigr\|_{L^m}^m\\
    &\Le 2^{\delta m}(1-\eta/2)^m t^m
     \Le e^{-2\eta m/5}t^m.
\end{aligned}
\]
For the part on $F$, Cauchy--Schwarz gives
\[
\norm{\mathbb E\mathbf1_F v^{\otimes m}}^2
\Le \big(\Pr(F)\Pr(F')\big)^{1/2}\norm{Z}_{L^{2m}}^m\Le 2e^{-m}t^m.
\]
Projection only decreases this norm. Adding the two norm bounds and dividing by $\sqrt p$ gives $\sup_w\norm{\Pi_w\psi}^2\Le e^{-\eta m/4}$ for large $m$. This contradicts Lemma~\ref{lem:51-symmetric-tensor}.
\end{proof}

\section{Conjugate differences of two samples}\label{sec:52}
Let $U,U'$ be independent and uniform on a finite set $A$. Translating both samples on the right by $k$ conjugates their difference $U^{-1}U'$ by $k^{-1}$. We will choose a set of possible differences before specifying which conjugators are allowed. Only the translating element $k$ will depend on this last choice.

\leavevmode\phantomsection\label{def:52-kernel}%
For nonempty finite subsets $A,B,D$ of a group $G$ write
\[
F=A B^{-1} A^{-1},\qquad J=B^{-1}D,\qquad
M=|F|/|B|,\qquad M'=|J|/|D|.
\]
Define
\begin{equation}\label{eq:6-kernel}
p(y)=|A\cap Ay^{-1}|/|A|,\qquad
N(a,a')=\frac{M}{|A|}\sum_{g\in B}p(g^{-1}a^{-1}a'g)
\qquad (a,a'\in A).
\end{equation}
Let $\mathcal X$ consist of all $a^{-1}a'$ with $a\ne a'$ and $N(a,a')\Ge 1/2$.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:52-three-sets}
Assume $|C_G(x)\cap BB^{-1}|\Le e^\Gamma$ for $1\ne x\in A^{-1}A$, with $C_G(x)$ the centralizer of $x$.
\begin{enumerate}
\item The kernel $N$ is entrywise nonnegative and real symmetric, with
\[
N-\mathbf1\mathbf1^\top\succeq 0,\qquad
N(a,a)=|F|/|A|,\qquad N(a,a')\Le M e^\Gamma\quad (a\ne a').
\]
\item For every $x\in\mathcal X$ and nonempty $E\subseteq D$, there is a $k\in J$ such that independent uniform $Y,Y'$ on $Ak$ satisfy
\[
\Pr\big\{Y^{-1}Y'\in\{g^{-1}xg:g\in E\}\big\}\Ge\frac{|E|}{2|D|MM'e^\Gamma}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\noindent\textup{(1)}\enspace For independent uniform $U,U'$ on $A$, counting pairs with $U'=Uy$ gives $p(y)=|A|\Pr(U^{-1}U'=y)$. Thus $p(1)=1$, $p(y)=p(y^{-1})$ and $\sum_y p(y)=|A|$. In real $\ell^2(G)$ let $v_s=|A|^{-1/2}\mathbf1_{As^{-1}}$. Multiplying the intersection by $s$ on the right gives
\[
\langle v_s,v_t\rangle=|A\cap At^{-1}s|/|A|=p(s^{-1}t).
\]
For fixed $g\in B$ the vectors $v_{ag}$ are supported in $F$. Their projections on the unit vector $|F|^{-1/2}\mathbf1_F$ have coefficient $\sqrt{|A|/|F|}$. Removing these projections leaves a positive semidefinite Gram matrix. Sum over $g$ and multiply by $M/|A|$. The removed Gram matrix becomes $\mathbf1\mathbf1^\top$, and the original diagonal is $M|B|/|A|$.

If $g^{-1}xg=(g')^{-1}xg'$ for $g,g'\in B$, then $gg'^{-1}\in C_G(x)\cap BB^{-1}$. Fixing one $g'$ in each fiber shows that for $x\ne1$ in $A^{-1}A$ every conjugate occurs at most $e^\Gamma$ times. Thus $\sum_{g\in B}p(g^{-1}xg)\Le e^\Gamma |A|$. This proves the off-diagonal bound.

\noindent\textup{(2)}\enspace For $x\in\mathcal X$ the last sum is at least $|A|/(2M)$ by \eqref{eq:6-kernel}. Group the pairs $(g,h)\in B\times E$ by $k=g^{-1}h$. Then
\[
\sum_{k\in J}\sum_{\substack{g\in B\\ gk\in E}}p(g^{-1}xg)
   =|E|\sum_{g\in B}p(g^{-1}xg)\Ge |E||A|/(2M).
\]
Choose $k$ with inner sum at least $|E||A|/(2M M'|D|)$. Keeping one term for each distinct value $y=g^{-1}xg$ costs a factor of at most $e^\Gamma$. Each retained value satisfies $k^{-1}yk=(gk)^{-1}x(gk)$ with $gk\in E$. For $Y=Uk$ and $Y'=U'k$ the probability of $Y^{-1}Y'=k^{-1}yk$ is $p(y)/|A|$. Summing over these values proves the claim.
\end{proof}
\chapter{Short words in simple sections}\label{sec:diameter}
We separate the simple factors for which arbitrary generating sets already give polynomial word length. This includes factors of small order even when their Lie ranks grow. For the other factors we will use short words in the socle to separate one coordinate from the rest.

\section{Polynomial bounds for small factors}\label{sec:61}
\phantomsection\label{proof:alternating}
\begin{proof}[Proof of Proposition~\ref{prop:alternating}]
The formalized theorem of Thomas and Eberhard \citep{ThomasEberhard} gives an absolute constant $C_0$ such that each element of $A_n$ is a word of length at most $C_0 n^{18}$ in any given generators and their inverses. Thus, for $n\Ge5$,
\[
 \Delta(A_n)\Le C_0 n^{18}\Le n^c,\qquad c=18+\frac{\log(1+C_0)}{\log 5}.
\]
\end{proof}

The threshold for the order of a simple factor is suggested by Lemma~\ref{lem:13-degree}. Below this threshold the general diameter estimate suffices.

\begin{definition}\label{def:61-large}
At the ambient bound $X$, call a nonabelian simple group $T$ \emph{large} if it is classical, is not isomorphic to an alternating group, has sufficiently large natural dimension and satisfies
\[
 \log|T|>C_* (\log X)^2.
\]
The constant $C_*$ is as in Lemma~\ref{lem:13-degree} and may be increased. We take fixed cutoffs for $C_*$ and the natural dimension large enough for the classical group estimates. We also take the dimension cutoff larger than one plus the matrix degrees needed to realize the exceptional families as sections of linear groups in defining characteristic. These degrees are bounded absolutely by the constructions of Wilson \citep[Chapter~4]{Wilson}. All other nonabelian simple groups are called \emph{small}.
\end{definition}

\begin{lemma}\label{lem:6-1-power}
For any nonabelian finite simple group $T$,
\[
 \log\Delta(T)\ll(\log|T|)^{.35}.
\]
\end{lemma}
\begin{proof}
Apply the absolute diameter theorem of Eberhard \citep{Eberhard} to a symmetric generating set. Its bound on the log diameter of the Cayley graph is
\[
 \biggl(\frac{\log |T|}{c}\biggr)^{1/\eta},\qquad
 c>0,\quad \eta=1+\frac{3000000}{1578000}.
\]
The constant is absolute and $1/\eta=1578000/4578000<.35$. Take the maximum over generating sets.
\end{proof}

\begin{lemma}\label{lem:61-small}
There is an absolute integer $C_{\mathrm{soc}}\Ge10^4$ such that for every sufficiently large $X$ the following groups have diameter at most $X^{C_{\mathrm{soc}}/100}$ for arbitrary generating sets.
\begin{enumerate}
\item Products of small simple factors of total log order at most $X$.
\item Transitive permutation groups of degree at most $X$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace A factor of log order $b\Le C_*(\log X)^2$ has log diameter $O((\log X)^{.70})$ by Lemma~\ref{lem:6-1-power}. Beyond this threshold a small factor is alternating, of bounded Lie rank or in a finite list by the classification \citep[Chapters 1 and 3]{Wilson}. The alternating degree is $O(X)$, so Proposition~\ref{prop:alternating} applies. In bounded Lie rank use the theorem of Pyber and Szab\'o \citep[Theorem~2]{PyberSzabo}. Thus every small factor has diameter at most a fixed power of $X$.

For $j$ factors of rank at most $r$, Dona's direct product bound, as stated by Eberhard, Maini, Sabatini and Tracey \citep[Theorem~5.5]{EMST}, multiplies the maximum diameter by at most $O(j^3r)$. We use the alternating degree, the untwisted Lie rank and rank one for sporadic groups. Both $j$ and $r$ are $O(X)$, and the empty product is trivial.

\noindent\textup{(2)}\enspace For transitive groups of degree $m\Ge2$, the authors \citep[Corollary~1.5]{EMST} give diameter $O(m^{32+7\theta})$, where
\[
 \theta=\max\biggl(\{1\}\cup
 \Bigl\{\frac{\log\Delta(T)}{\log\mu(T)}:T\text{ a nonabelian composition factor}\Bigr\}\biggr).
\]
Here $\mu(T)$ is the least faithful permutation degree. For $T=A_j$ the order inequality $j!/2>(j-1)!$ gives $\mu(T)=j$. The ratio is bounded by Proposition~\ref{prop:alternating}. Otherwise apply Lemma~\ref{lem:13-degree} to the permutation representation and then Lemma~\ref{lem:6-1-power} to get
\[
 \log|T|\ll\log^2\mu(T),\qquad \log\Delta(T)\ll(\log\mu(T))^{.70}.
\]
This bounds $\theta$ absolutely. Include degree one and take $C_{\mathrm{soc}}$ large enough for both assertions.
\end{proof}

\section{Short words in the socle}\label{sec:63}
\leavevmode\phantomsection\label{def:63-socle}%
We need to control the image of a short word in several simple factors at once. Let $\Gamma$ be a group with $\log|\Gamma|\Le X$ and let $Y$ be a symmetric generating set containing $1$. Length in this section means $Y$-length. For the largest soluble normal subgroup $\mathcal R$ write
\[
q:\Gamma\to Z=\Gamma/\mathcal R,\qquad
             A=\operatorname{Soc}(Z)=\prod_{i=1}^l T_i.
\]
The socle is generated by the minimal nontrivial normal subgroups. These are products of isomorphic simple groups since they are finite and characteristically simple. They are nonabelian here, and distinct ones commute and intersect trivially. Thus the factors $T_i$ are nonabelian simple, $l\Le X$, and conjugation by $Z$ permutes them. We have $C_Z(A)=1$ since otherwise it would contain a minimal normal subgroup, impossible as $A$ is centerless. An empty product is allowed.

For $z\in A$ we use \emph{support} in the direct product sense, the set of indices of its nonidentity coordinates. Call an index small or large according to its factor.

\begin{lemma}\label{lem:63-schreier}
If a quotient has diameter $m$ with respect to the image of a generating set, then the kernel has generators of length at most $2m+1$ in the original letters.
\end{lemma}

\begin{proof}
Choose representatives of length at most $m$, using $1$ for the identity coset. For each representative $r$ and letter $y$ take $ryr'^{-1}$, with $r'$ representing the coset of $ry$. Along any kernel word, the representatives of successive prefixes cancel and leave the given word.
\end{proof}

\leavevmode\phantomsection\label{hyp:63-range}%
For the rest of this section take $Q\Ge X^{10000}$ such that the diameters of both families in Lemma~\ref{lem:61-small} are at most $Q^{1/100}$. Thus $Q=X^{C_0}$ works for every fixed $C_0\Ge C_{\mathrm{soc}}$. This applies also when we use a temporary upper bound $X$ for the log order.

\begin{lemma}\label{lem:63-base}
There is a symmetric $\mathcal C\subseteq q^{-1}(A)$ containing $1$, of $Y$-length at most $Q^{1/10}$ per element, such that $q(\mathcal C)$ generates $A$.
\end{lemma}

\begin{proof}
If $A=1$ take $\mathcal C=\{1\}$. Otherwise take the kernel of the action of $\Gamma$ on each orbit of factors. Each kernel has image containing $A$. The permutation group is transitive of degree at most $X$, so by Lemma~\ref{lem:63-schreier} the kernel has generators of length at most $3Q^{1/100}$.

Combine the kernels in a balanced binary tree by replacing two normal subgroups $N_1,N_2$ with $[N_1,N_2]$. This is contained in their intersection and its image still contains $[A,A]=A$. It is the normal closure in $\Gamma$ of the pairwise commutators of the two generating sets, since the two subgroups commute after killing these commutators. By Lemma~\ref{lem:11-normal-generation} each level changes the length bound $t$ to at most $4t+2\lceil2X\rceil$. There are at most $\lceil\log_2 X\rceil$ levels.

The root image contains $A$ and fixes each factor setwise. Modulo $A$ it embeds in $\prod_i\operatorname{Out}(T_i)$ since $C_Z(A)=1$. The outer groups have derived length at most three \citep[Proposition~1.18]{NikolovSegal}. Since $A$ is perfect, the third derived group of the root image is exactly $A$. Apply the same commutator construction three times at the root. The final length is $O(X^2(Q^{1/100}+X))\Le Q^{1/10}$.
\end{proof}

\leavevmode\phantomsection\label{def:63-coordinates}%
Use $\mathcal C$ from Lemma~\ref{lem:63-base}. Let $\Gamma_i$ be the subgroup of $\Gamma$ acting on $T_i$ by inner automorphisms. The acting element of $T_i$ is unique, giving a homomorphism $\chi_i:\Gamma_i\to T_i$. On $q^{-1}(A)$ this is just coordinate $i$ of $q$. Put
\begin{equation}\label{eq:7-inner}
\mathcal A_i=\{g\in\Gamma_i:|g|_Y\Le Q\},\qquad
 S_i=\chi_i(\mathcal A_i),\qquad h_i=\log|S_i|.
\end{equation}
Each $\mathcal A_i$ contains $\mathcal C$, so $S_i$ generates $T_i$. If $i$ is large then $h_i\Ge \log X$. Indeed $S_i$ contains the ball of radius $\lfloor Q^{1/2}\rfloor$ in the image of $\mathcal C$. This ball either covers $T_i$ or contains a geodesic of that length.

Let $M$ be the union of the $\Gamma$-orbits meeting the support of some $q(g)\in A$ with $|g|_Y\Le Q^{1/4}$ and only small indices in its support.

\begin{lemma}\label{lem:63-visible}
Every element of $\prod_{i\in M}T_i$ has a lift of length at most $Q$ in its preimage under $q$.
\end{lemma}

\begin{proof}
The images of the words defining $M$ normally generate that product in $Z$. Indeed the normal closure stays inside it, and commutators with individual factors give a nontrivial intersection with each factor in the original supports. Those intersections are normal, and conjugation gives the rest of each orbit. By Lemma~\ref{lem:11-normal-generation} generators of the product lift with length at most $Q^{1/4}+2\lceil2X\rceil$. The product has diameter at most $Q^{1/100}$, giving the result.
\end{proof}

\begin{lemma}\label{lem:63-records}
Let $I$ be any set of large indices. Either
\[
\log|Y|\ll \log|\mathcal R\cap B_2(\Gamma,Y)|
       +\log(|M|!)+\sum_{j\in M}\log|T_j|+\sum_{i\in I}h_i,
\]
or some $x$ of length at most $Q^{1/4}$ has $q(x)\in A$, trivial on $I$ and nontrivial at some large index.
\end{lemma}

\begin{proof}
For each $y\in Y$ and $i\in I$ record the destination of $T_i$ and the induced isomorphism modulo inner automorphisms. There are at most $X$ destinations and, by Kohl's bound on outer automorphisms \citep[Theorem~1]{Kohl}, at most $O(X)$ isomorphisms modulo inner automorphisms for each destination. In each common class choose $y_0$ and record $\chi_i(y_0^{-1}y)\in S_i$. This determines the full isomorphism from each such $T_i$ at total logarithmic cost $O(\sum_{i\in I}h_i)$.

On the invariant set $M$ record the permutation and full isomorphisms. The logarithm of the number of possibilities is at most $\log(|M|!)+O(\sum_{j\in M}\log |T_j|)$, again by the outer automorphism bound. Each fiber of $q$ in $Y$ has size at most $|\mathcal R\cap B_2(\Gamma,Y)|$ by translation.

If the first alternative fails, two elements $y_1,y_2$ with the same records have distinct images under $q$. Then $z=y_1^{-1}y_2$ centralizes the factors in $I\cup M$ and $q(z)\ne1$. Since $C_Z(A)=1$, some $c\in\mathcal C$ has $q([z,c])\ne1$. This commutator lies over $A$, has length at most $4+2Q^{1/10}\Le Q^{1/4}$ and vanishes on $I\cup M$ in the quotient. If it had only small support indices they would lie in $M$ by definition. This gives the second alternative.
\end{proof}

\begin{lemma}\label{lem:63-remove}
Suppose $|x|_Y\Le Q^{1/4}$ and $q(x)\in A$ has support $J$ containing $i$. If $J_0\subseteq J\setminus\{i\}$ and $\Delta(T_j,S_j)\Le m$ for $j\in J_0$, with $m\Ge1$, a word of length $O(QmX^3)$ has image in $A$ nontrivial at $i$ with support in $J\setminus J_0$.
\end{lemma}

\begin{proof}
Fix $j\in J_0$. The kernel of $\chi_j$ on $\langle\mathcal A_j\rangle$ maps under $q$ onto a subgroup containing $T_i$, since $q(\mathcal C)$ generates $A$. By Lemma~\ref{lem:63-schreier} that kernel has generators of $Y$-length at most $Q(2m+1)$. Some generator $k$ fails to centralize $T_i$ in the quotient. This includes the possibility that $k$ moves $T_i$ to another factor.

Some $c\in\mathcal C$ gives a commutator $w_j=[k,c]$ whose image in $A$ is nontrivial at $i$. Indeed the two homomorphisms on $A$ given by
\[
a\mapsto\operatorname{pr}_i(q(k)a q(k)^{-1}),
                   \qquad a\mapsto\operatorname{pr}_i(a),
\]
differ on $T_i$ and thus on some element of $q(\mathcal C)$. At $j$ the commutator has trivial coordinate because $k\in\ker\chi_j$. Its length is at most $8Qm$.

Combine $x$ and all the $w_j$ by a balanced binary tree. For two inputs $v,w$ with nontrivial coordinate $i$, use $[v,gwg^{-1}]$ where $g$ has $\mathcal C$-length at most $\lceil2X\rceil$ and preserves nontriviality at $i$ by Lemma~\ref{lem:11-normal-generation} applied in $T_i$. Conjugation by $g$ fixes all coordinates setwise. Hence the support of each output lies in the intersection of the input supports.

There are at most $X$ leaves. Each level replaces a length bound $t$ by at most $4t+4Q^{1/10}\lceil2X\rceil$, so the root has length $O(QmX^3)$ and the required support. If $J_0$ is empty use $x$ itself.
\end{proof}

\begin{lemma}\label{lem:63-isolate}
Suppose $|x|_Y\Le Q^{1/4}$, $q(x)\in A$ has nonempty support $J$, and $i\in J$. For the generating sets in \eqref{eq:7-inner}, every element of $T_i$ has a lift in $q^{-1}(T_i)$ of length at most
\[
Q^2 m,\qquad m=\max_{j\in J}\Delta(T_j,S_j).
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:63-remove} with $J_0=J\setminus\{i\}$ to lift a nonidentity element of $T_i$ alone in length $O(QmX^3)$. Each conjugate in $T_i$ lifts within the same bound, since conjugation uses at most $m$ letters from $\mathcal A_i$. Those letters normalize $T_i$ in the quotient. By Dona's bound for a nontrivial conjugacy class, as quoted by Eberhard, Maini, Sabatini and Tracey \citep[proof of Theorem~5.5, p.~19]{EMST}, every element of $T_i$ is a product of at most $100r$ elements of this class and its inverse, where $r$ is the rank of $T_i$. Here $r=O(X)$ since $\log|T_i|\Le X$. The length bound follows from $X^4=o(Q)$.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Trace gaps and centralizers}\label{part:commuting}
\chapter{Trace estimates and centralizer chains}\label{sec:traces}
In a unitary model, separation in operator norm can be confined to a single direction. To count successive centralizers we need a loss in the normalized trace, independent of the dimension. We obtain this loss by restricting the model to a suitable spectral subspace. The trace estimate will also allow us to distinguish elements in a quotient by a centralizer.

\section{Averages of conjugates}\label{sec:71}
We use the operator norm and the \hyperref[def:11-norms]{unnormalized Hilbert--Schmidt norm}. Conjugation of matrices is exact. When a conjugating matrix is a product of model matrices, we keep track of a group word for that product.

\leavevmode\phantomsection\label{hyp:71-averaging}%
Let $X$ be a sufficiently large integer and $(V_t)$ increasing balls in a finite group $G$. Fix $s\Ge1$ and put
\begin{equation}\label{eq:trace-window}
 \begin{gathered}
     k=10^{12},\qquad \eta=1/k,\qquad J=10^{90},\\
     l=\lceil s X^{4k+10}\rceil,\qquad R\Ge sX^{10k}.
 \end{gathered}
\end{equation}
Assume $\log|V_R|\Le X$. Let $\pi$ be a local unitary model on $V_R$ of dimension $d\Le X^3$ and error at most $X^{-1000}$.

\begin{lemma}\label{lem:71-short-average}
There is an integer $v$ with $l\Le v\Le lX^{1500}$ with the following property. Define a map by
\[
 \mathcal M(B)=\frac1{|V_v|}
         \sum_{g\in V_v}\pi(g)B\pi(g)^*.
\]
This map is positive, preserves the trace and satisfies
\[
 \norm{\pi(u)\mathcal M(B)-\mathcal M(B)\pi(u)}
                 \Le 4X^{-1000}\norm{B}
              \qquad (u\in V_l).
\]
It is a contraction in both matrix norms.
\end{lemma}
\begin{proof}
Put $L=\lfloor X^{1500}\rfloor$. Since $(L+1)l\Le R$, if each ratio $|V_{(i+1)l}|/|V_{il}|$ for $1\Le i\Le L$ exceeded $1+X^{-1000}$,
\[
 \log|V_R|\Ge\log|V_{(L+1)l}|>
       L\log(1+X^{-1000})\Ge \tfrac12 L X^{-1000}>X.
\]
Take $v=il$ for a ratio at most $1+X^{-1000}$. For $u\in V_l$ the sets $uV_v$ and $V_v$ have the same size, and their union is contained in $V_{v+l}$. Their symmetric difference has size at most $2X^{-1000}|V_v|$. Also $v+l\Le R$.

In $\pi(u)\mathcal M(B)\pi(u)^*$ replace $\pi(u)\pi(g)$ by $\pi(ug)$. The two factors on either side of $B$ cost at most $2X^{-1000}\norm{B}$ in total. The symmetric difference costs at most the same amount when we return to the average on $V_v$. Multiplying on the right by $\pi(u)$ gives the estimate. Each summand is a positive trace preserving isometry in both norms, so its average has the asserted properties.
\end{proof}

\begin{lemma}\label{lem:71-interleaved-average}
Fix $v$ and $\mathcal M$ as in Lemma~\ref{lem:71-short-average}. Let $W$ be a unitary matrix, $0\preceq B\preceq4I$ and $r=\operatorname{tr}B$. There is a finite distribution of products $L$ of at most $J$ factors $\pi(g)$ with $g\in V_v$ and at most $J$ factors $W$, for which
\[
 \begin{gathered}
 M=\mathbb E\, LBL^*,\qquad 0\preceq M\preceq4I,\qquad
     \operatorname{tr}M=r,\\
 \max_{u\in V_l}\norm{\pi(u)M-M\pi(u)}\Le16 X^{-1000},\qquad
             \norm{MW-WM}_2^2\Le16r/J.
 \end{gathered}
\]
If $W=\pi(w)$ with $w\in V_t$ and $J(v+t)\Le R$, each product has a corresponding $g_L\in V_{J(v+t)}$ satisfying $\norm{L-\pi(g_L)}\Le2J X^{-1000}$.
\end{lemma}
\begin{proof}
Set $M_0=\mathcal M(B)$ and
\[
 M_{j+1}=\mathcal M\bigl((M_j+WM_jW^*)/2\bigr)
                   \qquad(0\Le j<J).
\]
The trace and positive order bounds hold at every step. The commutator estimate on $V_l$ follows from Lemma~\ref{lem:71-short-average} applied to the argument of the outermost average. The parallelogram identity and Hilbert--Schmidt contraction give
\[
 \begin{aligned}
  \norm{M_{j+1}}_2^2
    &\Le \tfrac12(\norm{M_j}_2^2+\norm{WM_jW^*}_2^2)
                           -\tfrac14\norm{M_j-WM_jW^*}_2^2\\
    &= \norm{M_j}_2^2-\tfrac14\norm{M_j W-WM_j}_2^2.
 \end{aligned}
\]
Since $\norm{M_0}_2^2\Le4r$, one of $M_0,\ldots,M_{J-1}$ has the required bound. Expanding that average gives products with one initial short factor and at most $J-1$ further pairs, each consisting of a short factor and an optional $W$. Multiplying the corresponding group elements in the same order gives $g_L$. All partial products belong to $V_{J(v+t)}$, so the error follows from the product estimate in Definition~\ref{def:11-model}.
\end{proof}

\begin{lemma}\label{lem:71-spectral-block}
Let $W$ be unitary, $0\preceq M\preceq4I$ and $r=\operatorname{tr} M$. Suppose
\[
 \max_{g\in V_l}\norm{\pi(g)M-M\pi(g)}\Le16X^{-1000},\qquad
                 \norm{MW-WM}_2^2\Le16r/J.
\]
There is a spectral projection $P$ of $M$ such that, with $F=I-P$,
\[
 \begin{gathered}
    \operatorname{rank}P\Le r/\eta,\qquad FMF\preceq2\eta F,\\
    \norm{PW-WP}_2^2\Le10^{-20}r,\qquad
         \max_{g\in V_l}\norm{\pi(g)P-P\pi(g)}\Le X^{-980}.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
In an eigenbasis of $M$ write $\alpha_i$ for the eigenvalues and $P_u$ for the projection onto those greater than $u$. For $\eta\Le u\Le2\eta$ the rank and complementary spectrum bounds hold. The squared difference of the diagonal entries of $P_u$ at $i,j$ integrates to at most $|\alpha_i-\alpha_j|$, and vanishes if both eigenvalues are below $\eta$. Thus
\[
 \begin{aligned}
  \int_{\eta}^{2\eta}\norm{P_u W-WP_u}_2^2\,\D u
    &\Le\sum_{\max(\alpha_i,\alpha_j)\Ge\eta}
                 |W_{ij}|^2|\alpha_i-\alpha_j|\\
    &\Le\Bigl(\sum_{\max(\alpha_i,\alpha_j)\Ge\eta}|W_{ij}|^2\Bigr)^{1/2}
            \Bigl(\sum_{i,j}|W_{ij}|^2(\alpha_i-\alpha_j)^2\Bigr)^{1/2}\\
    &\Le\sqrt{2r/\eta}\,\norm{MW-WM}_2
     \Le 4r\sqrt{2/(\eta J)}.
 \end{aligned}
\]
At most $r/\eta$ eigenvalues are at least $\eta$. The corresponding rows and columns of $W$ each have squared norm one, which bounds the first factor. Exclude points at distance less than $X^{-10}$ from the spectrum. This removes length at most $2dX^{-10}=o(\eta)$, so a remaining point satisfies
\[
 \norm{P_u W-WP_u}_2^2\Le 8r\sqrt{2/(\eta^3 J)}
                                \Le10^{-20}r.
\]
For this cut, two eigenvalues on opposite sides are separated by at least $X^{-10}$. Every entry of $\pi(g)$ joining the two sides is thus bounded by $16X^{-990}$, by dividing the corresponding entry of its commutator with $M$ by the eigenvalue difference. These entries, up to signs, are the only possibly nonzero entries of $\pi(g)P_u-P_u\pi(g)$. Its operator norm is at most $16dX^{-990}\Le X^{-980}$. Take $P=P_u$.
\end{proof}

\section{A trace gap on a subspace}\label{sec:72}
Test a spectral subspace for a trace gap. If the test fails, we can halve a squared Hilbert--Schmidt displacement while controlling the increase in radius.

\begin{definition}\label{def:72-gap-definition}
A local unitary model $\sigma$ of dimension $p$ on $\Omega$ has trace gap $\gamma>0$ if
\[
 p^{-1}\operatorname{Re}\operatorname{tr}\sigma(x)
              \Le1-\gamma\qquad(1\ne x\in\Omega).
\]
We call the bound with $p^{-1}|\operatorname{tr}\sigma(x)|$ in place of the real part an absolute trace gap.
\end{definition}

\leavevmode\phantomsection\label{hyp:7-2-tests}%
Keep the model and the parameters of \eqref{eq:trace-window}, with $\log|V_R|\Le X$ and $d\Le X^3$. Assume $V_s\ne\{1\}$ and
\begin{equation}\label{eq:trace-letter}
 \min_{|\lambda|=1}\norm{\pi(w)-\lambda I}
          \Ge 5\cdot10^{-5}\qquad(1\ne w\in V_R).
\end{equation}
For any $x_1,\ldots,x_k,z\in V_R\setminus\{1\}$, allowing repetitions, require that some $g\in V_{X^{4k}}$ satisfy $[x_i,z^g]\ne1$ for at least $k/24$ indices. Only this local requirement is made on the group action.

\begin{lemma}\label{lem:72-failed-cut}
Let $v$ be as in Lemma~\ref{lem:71-short-average}. Take $1\ne w\in V_t$, with $t\Ge1$ and $20J(t+v)\Le R$. Set
\[
 W=\pi(w),\qquad D=W-I,\qquad r=\norm{D}_2^2.
\]
Then $r\Ge10^{-12}$. Suppose that $P$ is an orthogonal projection with
\[
 p=\operatorname{rank}P\Le r/\eta,\qquad
 \norm{PW-WP}_2^2\Le10^{-20}r,\qquad
 \max_{g\in V_l}\norm{\pi(g)P-P\pi(g)}\Le X^{-980}.
\]
If $p=0$ or some $1\ne y_0\in V_s$ has $|\operatorname{tr}(P\pi(y_0))|>(1-10^{-36})p$, some $1\ne z\in V_{2t+2l}$ satisfies, for all $h\in V_l$,
\[
 \begin{gathered}
     U=\pi(h)(\pi(z)-I)\pi(h)^*,\qquad
     \norm{U}\Le2,\qquad \norm{U}_2^2\Le4r+X^{-900},\\
                 \norm{UP}_2^2=\norm{PU}_2^2\Le10^{-14} r.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
The lower bound on $r$ follows from \eqref{eq:trace-letter} and the inequality $\norm{D}_2\Ge\norm{D}$. When $p=0$ take any nonidentity $y_0\in V_s$. In either case there is $|\alpha|=1$ with
\[
 \begin{aligned}
     \norm{(\pi(y_0)-\alpha I)P}_2^2
       &=2p-2|\operatorname{tr}(P\pi(y_0))|\\
       &\Le10^{-35}p\Le10^{-23}r.
 \end{aligned}
\]
Indeed, expansion of the square gives the first equality on choosing the phase of the trace, with any phase allowed for trace zero. Apply the simultaneous commutator test to $k$ copies of $w$ and to $y_0$. This gives $g\in V_{X^{4k}}$ such that $y=y_0^g$ does not commute with $w$. We have $y\in V_l$ since $s+2X^{4k}\Le l$. Put $V=\overline\alpha\,\pi(y)$. Moving $P$ past $\pi(g)^*$ and using the product error gives
\[
 \norm{(V-I)P}_2\Le 10^{-23/2}\sqrt r+
         2\sqrt d\,\bigl(X^{-980}+X^{-1000}\bigr)
                       \Le 10^{-11}\sqrt r.
\]
Take $z=[w,y]$ and set $Z=\pi(z)-I$. The scalar multiplying $\pi(y)$ cancels in the commutator. Hence
\[
 \begin{aligned}
      Z&=(DV-VD)W^*V^*+E\\
       &=W(V-I)W^*V^*+(V^*-I)+E,\qquad
                       \norm{E}\Le3X^{-1000}.
 \end{aligned}
\]
The first line yields $\norm{Z}_2\Le2\sqrt r+3\sqrt d X^{-1000}$. Since $r\Le4d$ and $d\Le X^3$, squaring gives $\norm{Z}_2^2\Le4r+X^{-900}$.

In the second line multiply by $P$ on the right. Replacing $V^*P$ by $P$ costs at most $2\norm{(V-I)P}_2$, since $V^*-I=-V^*(V-I)$. Moving $P$ through $W^*$ costs at most $2\norm{PW-WP}_2$. The two terms still involving $V-I$ or $V^*-I$ each cost at most $\norm{(V-I)P}_2$. Consequently
\[
 \norm{ZP}_2\Le 2\norm{PW-WP}_2+4\norm{(V-I)P}_2+
                             3\sqrt d\,X^{-1000}.
\]
For $h\in V_l$, moving $P$ through $\pi(h)^*$ costs at most $2\sqrt d X^{-980}$ more. The resulting bound is less than $10^{-7}\sqrt r$. The matrix $U$ is normal, so $\norm{PU}_2^2=\operatorname{tr}(P UU^*)=\operatorname{tr}(P U^*U)=\norm{UP}_2^2$. Unitary conjugation preserves both norms, and $\norm{Z}\Le2$.
\end{proof}

\begin{lemma}\label{lem:72-displacement-step}
Take $v$ from Lemma~\ref{lem:71-short-average}. Let $1\ne w\in V_t$ with $t\Ge1$ and $20J(t+v)\Le R$. Write $r=\norm{\pi(w)-I}_2^2$. At least one of the following holds.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item There is a nonzero orthogonal projection $P$ of rank $p\Le r/\eta$ with
\[
 \max_{u\in V_l}\norm{\pi(u)P-P\pi(u)}\Le X^{-980},
   \qquad |\operatorname{tr}(P\pi(y))|\Le(1-10^{-36})p
                                    \quad(1\ne y\in V_s).
\]
\item There exists $1\ne w'\in V_{20J(t+v)}$ with $\norm{\pi(w')-I}_2^2\Le r/2$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Selecting conjugates.} Put $W=\pi(w)$ and $D=W-I$. Apply Lemma~\ref{lem:71-interleaved-average} with $B=DD^*$ and then Lemma~\ref{lem:71-spectral-block} to $M=\mathbb E\,LBL^*$. Write $F=I-P$. If the first conclusion fails, Lemma~\ref{lem:72-failed-cut} applies to this $P$ and gives $z\ne1$. We have $r\Ge10^{-12}$.

Take independent copies $L_1,\ldots,L_k$ of $L$ with corresponding group elements $g_i$. Set
\[
 D_i=L_i D L_i^*,\qquad B_i=F D_iD_i^* F,\qquad
                     S=\sum_{i=1}^k B_i.
\]
Each $D_i$ is normal. The $B_i$ are positive, with $\norm{B_i}\Le4$, $\operatorname{tr}B_i\Le r$ and $\mathbb E B_i=FMF\preceq2\eta I$. In particular $\operatorname{tr}(B_i^2)\Le4r$. For $i\ne j$, independence gives
\[
 \mathbb E\operatorname{tr}(B_i B_j)
    =\operatorname{tr}\bigl((\mathbb E B_i)(\mathbb E B_j)\bigr)
    \Le2\eta r.
\]
Thus $\mathbb E\operatorname{tr} S^2\Le 4kr+2\eta k(k-1)r\Le6kr$. Fix a realization with $\norm{S}_2^2\Le6kr$.

\noindent\emph{One conjugator and two estimates.} Apply the simultaneous commutator test to $w^{g_1},\ldots,w^{g_k}$ and $z$. Their radii are at most $t+2J(t+v)$ and $2t+2l$, both at most $R$. There is $h\in V_{X^{4k}}\subseteq V_l$ such that at least $k/24$ of the commutators $[w^{g_i},z^h]$ are nonidentity. Write $U=\pi(h)(\pi(z)-I)\pi(h)^*$. For the first sum below split $U=FU+PU$ in each $D_i U$. For the second split $U=UF+UP$ in each $U D_i$. Normality gives $F D_i^*D_i F=B_i$ as well. Hence
\[
 \begin{aligned}
   \sum_i\norm{D_iU}_2^2
    &\Le2\operatorname{tr}(UU^* S)+8k\norm{PU}_2^2
      \Le20\sqrt{k}\,r+8\cdot10^{-14}kr,\\
   \sum_i\norm{UD_i}_2^2
    &\Le2\operatorname{tr}(U^*U S)+8k\norm{UP}_2^2
      \Le20\sqrt{k}\,r+8\cdot10^{-14}kr.
 \end{aligned}
\]
Indeed, the trace terms without the factor two are bounded by $\norm{S}_2\norm{U}\norm{U}_2\Le\sqrt{6kr}\cdot 2\sqrt{4r+X^{-900}}<10\sqrt k\,r$. The bounds on $PU$ and $UP$ hold for the chosen $h$ by Lemma~\ref{lem:72-failed-cut}. Therefore
\[
 \sum_i\norm{D_iU-UD_i}_2^2
       \Le(80/\sqrt k+32\cdot10^{-14})kr<10^{-4}kr.
\]
Some $i$ with $[w^{g_i},z^h]\ne1$ has $\norm{D_iU-UD_i}_2^2\Le24\cdot10^{-4}r$.

\noindent\emph{Returning to the group.} Take $w'=[w^{g_i},z^h]$. All its partial products, including those in the expressions for $g_i$ and $z$, belong to the model domain. Indeed the sum of the individual radius bounds is at most
\[
 2\bigl(t+2J(t+v)\bigr)+2(2t+4l)\Le20J(t+v).
\]
The two matrices $D_i+I$ and $U+I$ are unitary. Their additive commutator is $D_iU-UD_i$. Multiplying it on the right by their two adjoints in order gives their multiplicative commutator minus $I$. Replacing each $L_i$ in that product by $\pi(g_i)$ costs at most $2J X^{-1000}$ per occurrence. The product rule costs at most $12X^{-1000}$ more for the word on $g_i,w,h,z$ and their inverses. Thus
\[
 \norm{\pi(w')-I}_2
  \Le\sqrt{24\cdot10^{-4}r}+(8J+12)\sqrt d\,X^{-1000}
  \Le\sqrt{r/2},
\]
using $r\Ge10^{-12}$. This proves the second conclusion.
\end{proof}

\begin{proposition}\label{prop:72-trace-gap}
Under the hypotheses of Section~\ref{hyp:71-averaging}, with $V_s\ne\{1\}$, the separation \eqref{eq:trace-letter} and the simultaneous commutator test of Section~\ref{hyp:7-2-tests}, there is a local unitary model on $V_s$ of dimension at most $3d$, error at most $10X^{-1000}$ and absolute trace gap $10^{-36}/4$. It retains operator distance at least $5\cdot10^{-5}$ from every unit scalar at all nonidentity elements.
\end{proposition}
\begin{proof}
Start with any $1\ne x\in V_s$. Apply Lemma~\ref{lem:72-displacement-step} starting at $w=x$ and $t=s$. Whenever the projection is unavailable, pass to $w'$, halving the squared displacement.

Let $m=\lceil30\log(2X)\rceil$. The radius update $t'=20J(t+v)$ satisfies $t'+v\Le40J(t+v)$. The largest radius needed through $m$ steps is at most
\[
 (40J)^m(s+v)\Le X^{7000}(s+v)\Le s X^{5k}< R.
\]
Here $30\log(40J)<6400$ and $v\Le l X^{1500}\Le2sX^{4k+1510}$. If all $m$ steps halved the squared displacement, the final nonidentity element would have squared distance to $I$ at most $4d\,2^{-m}<10^{-10}$. This contradicts separation in operator norm. Thus a projection as asserted is returned.

The first alternative in Lemma~\ref{lem:72-displacement-step} therefore gives a projection $P$ of rank $1\Le p\Le d$. It commutes with $\pi(y)$ up to $X^{-980}$ for $y\in V_s$ and satisfies
\[
 |\operatorname{tr}(P\pi(y))|\Le(1-10^{-36})p
                          \qquad(1\ne y\in V_s).
\]
Apply Lemma~\ref{lem:1-1-polar} on $V_s$ with commutator bound $X^{-980}$. The model $\sigma$ has error at most $X^{-1000}+4X^{-1960}$ and absolute trace gap at least $10^{-36}-X^{-1960}\Ge10^{-36}/2$, since the normalized trace changes by at most the operator norm error.

Take the direct sum of $\pi$ restricted to $V_s$ and $\lceil d/p\rceil$ copies of $\sigma$. The first summand preserves scalar separation. The compressed summands occupy at least half the dimension, so the triangle inequality gives the absolute gap. The dimension is at most $3d$ and the product error at most the largest summand error.
\end{proof}

\section{Entropy and square roots of states}\label{sec:pp-1-4}
We will use entropy to find a state that changes little under a family of unitaries. Entropy is bounded by the logarithm of the dimension, so it cannot increase by a fixed amount at every averaging step. The estimate on square roots below converts a small increase into a Hilbert--Schmidt bound.

All probability spaces in this section are finite. For a vector $v$ on a finite-dimensional complex Hilbert space the operator $vv^*$ sends $w$ to $v\langle v,w\rangle$.

\begin{definition}\label{def:20-1-information}
For a finite random variable $Z$ with probabilities $p_z$ write $\mathsf H(Z)=-\sum_z p_z\log p_z$, using $0\log0=0$. Write $h_2(p)$ for the entropy of $(p,1-p)$. Conditional entropy is the mean of the conditional entropies over the conditioning variable. Mutual information is $\mathsf I(Z;D)=\mathsf H(D)-\mathsf H(D\mid Z)$. For a state $A$ and an operator $T$ put
\[
 S(A)=-\operatorname{tr}(A\log A),\qquad
 \norm{T}_1=\operatorname{tr}\sqrt{T^*T}.
\]
For a family of orthogonal projections $Q_i$ summing to the identity, measuring $A$ gives probabilities $\operatorname{tr}(Q_i A)$. If $A=\mathbb E vv^*$ for random unit vectors $v$, the probabilities are the averages of $\norm{Q_i v}^2$. For two laws $p,q$ on a common finite set put $\operatorname{TV}(p,q)=\tfrac12\sum_i|p_i-q_i|$.
\end{definition}

\begin{lemma}\label{lem:20-1-measurement}
Let $A_z$ be states on a space of dimension $n$, $B=\mathbb E_Z A_Z$, and let $D$ be obtained by measuring $A_Z$ with one fixed family of projections. Then
\[
 0\Le\mathsf I(Z;D)\Le S(B)-\mathbb E_Z S(A_Z)\Le\log n.
\]
The total variation distance between the measurements of any two states $A,B$ is at most $\tfrac12\norm{A-B}_1$.
\end{lemma}
\begin{proof}
First take positive definite $A,B$ and delete zero projections. Write $a_i=\operatorname{tr}(Q_i A)$, $b_i=\operatorname{tr}(Q_i B)$. On the Hilbert space of matrices let $\mathcal T(M)=BMA^{-1}$. Left and right multiplication commute, so $\mathcal T$ is positive definite. The map $V e_i=Q_i A^{1/2}/\sqrt{a_i}$ on the coordinate basis is an isometry, and cyclicity of trace gives
\[
 V^*\mathcal T V=\operatorname{diag}(b_i/a_i),
 \qquad V(\sqrt{a_i})_i=A^{1/2}.
\]
For $t\Ge0$ the upper left block of $(\mathcal T+tI)^{-1}$ in the splitting by the image of $V$ is the inverse of a Schur complement. It subtracts a positive semidefinite term from the upper left block of $\mathcal T+tI$. Hence
\[
 (V^*\mathcal T V+tI)^{-1}\Le V^*(\mathcal T+tI)^{-1}V.
\]
Subtract $(1+t)^{-1}I$ from both sides and integrate from zero to infinity. By spectral decomposition this gives $-\log(V^*\mathcal T V)\Le V^*(-\log\mathcal T)V$. Evaluation on $(\sqrt{a_i})_i$, using $(\log\mathcal T)M=(\log B)M-M\log A$, yields
\begin{equation}\label{eq:8-measurement}
 \sum_i a_i\log(a_i/b_i)\Le\operatorname{tr}A(\log A-\log B).
\end{equation}
Apply this with $A=A_z$ and average over $z$. The two sides become $\mathsf I(Z;D)$ and the entropy difference. The lower bound follows from convexity of $s\log s$ applied to the ratios $a_i/b_i$ with weights $b_i$. For singular states first mix each $A_z$ with the same positive proportion of $I/n$, then let the proportion decrease to zero. Entropies are continuous on finite arrays of probabilities and on states. The entropy of a state is the entropy of its spectrum, between zero and $\log n$.

The trace norm is dual to the operator norm by singular value decomposition. Choose signs so that $F=\sum_i\pm Q_i$ gives $\operatorname{tr}F(A-B)=\sum_i|\operatorname{tr}Q_i(A-B)|$. Since $\norm{F}\Le1$, this proves the variation estimate. In particular, for vectors of norm at most one,
\[
 \norm{uu^*-vv^*}_1\Le \norm{(u-v)u^*}_1+\norm{v(u-v)^*}_1
        \Le 2\norm{u-v}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:20-1-square-roots}
If $A,B$ are states and $M=(A+B)/2$, then
\[
 \norm{\sqrt A-\sqrt B}_2^2\Le 4\bigl(S(M)-(S(A)+S(B))/2\bigr).
\]
\end{lemma}
\begin{proof}
Take states $A,M$ with $\ker M\subseteq\ker A$. Let $u_j,w_k$ be orthonormal eigenbases of $A,M$ with eigenvalues $b_j,c_k$. We may omit terms with $c_k=0$. The scalar inequality $-\log x\Ge 2(1-\sqrt x)$ gives
\begin{equation}\label{eq:8-entropy-root}
 \operatorname{tr}A(\log A-\log M)
 =\sum_{b_j c_k>0} b_j|\langle u_j,w_k\rangle|^2\log(b_j/c_k)
 \Ge 2-2\operatorname{tr}(\sqrt A\sqrt M)
 =\norm{\sqrt A-\sqrt M}_2^2.
\end{equation}
Set $M=(A+B)/2$. Add the bound with $B$ in place of $A$ and use the squared triangle inequality via $\sqrt M$.
\end{proof}

\begin{definition}\label{def:20-1-truncation}
For $0<a\Le\theta/4$, set
\[
 \phi(x)=\int_a^\theta \frac{x}{x+s}\,\D s,\qquad
 \Phi(A)=\operatorname{tr}\phi(A),\qquad
 \mathcal D(A,B)=\operatorname{tr}\bigl(\phi(B)+\phi'(B)(A-B)-\phi(A)\bigr),
\]
for $x\Ge0$ and states $A,B$. The interval of integration is kept fixed when comparing different states.
\end{definition}

\begin{lemma}\label{lem:20-1-truncation}
One has $0\Le\Phi(A)\Le\log(\theta/a)$ and $\mathcal D(A,B)\Ge0$. If $B=\mathbb E_Z A_Z$, then $\mathbb E_Z\mathcal D(A_Z,B)=\Phi(B)-\mathbb E_Z\Phi(A_Z)$. For $P=\mathbf1_{(\theta/2,\infty)}(B)$ and every $F$ with $\norm{F}\Le1$ and $a\norm{F}_2^2\Le1$,
\[
 \big|\operatorname{tr}F\bigl(A-B-P(A-B)P\bigr)\big|\Le2\sqrt{54\mathcal D(A,B)}.
\]
If the dimension is at most $1/a$, the same bound holds for $\norm{A-B-P(A-B)P}_1$.
\end{lemma}
\begin{proof}
The integrand defining $\phi(x)$ is between $0$ and $x/s$, giving the stated range. Averaging cancels the linear term in $\mathcal D$. Write $b_j,c_k$ for the eigenvalues in orthonormal eigenbases $u_j,w_k$ of $A,B$. The scalar difference of the tangent at $c$ and the value at $b$ of $x/(x+s)$ equals $s(b-c)^2/((b+s)(c+s)^2)$. Expanding the trace in the two bases therefore gives
\[
 \mathcal D(A,B)=\sum_{j,k}|\langle u_j,w_k\rangle|^2(b_j-c_k)^2
                   \int_a^\theta \frac{s}{(b_j+s)(c_k+s)^2}\,\D s\Ge0.
\]
For $c_k\Le\theta/2$ the integration includes $[r,2r]$ with $r=\max(a,c_k)$. There $s\Ge r$, $b_j+s\Le 2(b_j+c_k+a)$ and $c_k+s\Le3r$. Thus the integral is at least $1/(18(b_j+c_k+a))$. Put $Q=I-P$, $T=A-B$. Using $\langle w_k,T u_j\rangle=(b_j-c_k)\langle w_k,u_j\rangle$ and Cauchy--Schwarz gives
\[
 |\operatorname{tr}FQT|^2
   \Le18\mathcal D(A,B)\sum_{j,k}(b_j+c_k+a)|\langle u_j,Fw_k\rangle|^2
   \Le54\mathcal D(A,B).
\]
By contractivity each eigenvalue sum is at most one. The constant term contributes at most $a\norm{F}_2^2\Le1$. As $T-PTP=QT+PTQ$, take adjoints and bound the other term similarly with $PF^*$. In dimension at most $1/a$ every contraction is allowed, so duality gives the trace norm bound.
\end{proof}

\section{Centralizers and quotients by centralizers}\label{sec:73}
In a strictly decreasing chain of intersections of centralizers, each step supplies a witness. The witness commutes with the earlier test elements and fails to commute with the current one. We turn any list of signs into a product of witnesses. A unitary model lets us recover each sign given its predecessors. We start with a dimension bound for this type of recovery.

The balls in this section need not generate the ambient group.

\begin{lemma}\label{lem:73-binary-tests}
In a complex space of dimension $D$, let $T_{b_{<i}}$ be a Hermitian contraction for each prefix $b_{<i}=(b_1,\ldots,b_{i-1})$ of a sign sequence of length $m$. Suppose that to every $b\in\{-1,1\}^m$ we can assign a unit vector $v_b$ satisfying
\[
 b_i\langle v_b,T_{b_{<i}}v_b\rangle\Ge\delta>0
                                    \qquad(1\Le i\Le m).
\]
Then $m\Le2\delta^{-2}\log D$.
\end{lemma}
\begin{proof}
First let $A$ be Hermitian and $T$ a Hermitian contraction. Write $F(t)=\operatorname{tr}\exp(A+tT)$ and $B=A+tT$. Differentiation gives
\[
 F'(t)=\operatorname{tr}(T e^B),\qquad
 F''(t)=\int_0^1\operatorname{tr}
                  \bigl(T e^{(1-u)B} T e^{uB}\bigr)\,\D u.
\]
For the first formula differentiate the power series and use cyclicity. For the second, differentiating $e^B$ gives the sum of all insertions of $T$ in its series. It equals $\int_0^1 e^{(1-u)B}T e^{uB}\,\D u$, since the coefficient of $B^a T B^b$ is $\int_0^1(1-u)^a u^b\,\D u/(a!b!)=1/(a+b+1)!$. The finite dimensional series converge absolutely and locally uniformly, including their derivatives.

In an eigenbasis of $B$ with eigenvalues $\beta_i$, convexity bounds the integrand by
\[
 \sum_{i,j}|T_{ij}|^2 e^{u\beta_i+(1-u)\beta_j}
    \Le\sum_{i,j}|T_{ij}|^2 \bigl(u e^{\beta_i}+(1-u)e^{\beta_j}\bigr)
    \Le F(t).
\]
The last inequality uses that each row and each column of a contraction has squared norm at most one. Thus $G(t)=(F(t)+F(-t))/2$ satisfies $G''\Le G$, $G(0)=F(0)$ and $G'(0)=0$. For $t\Ge0$,
\[
 G(t)=G(0)\cosh t+
     \int_0^t\sinh(t-s)(G''(s)-G(s))\,\D s
           \Le F(0)e^{t^2/2}.
\]
The identity follows by integration by parts twice, and $\cosh t\Le e^{t^2/2}$ follows termwise from $(2j)!\Ge 2^j j!$.

Now let the signs be independent and uniform, and put $S_i=\sum_{j=1}^i b_j T_{b_{<j}}$. Conditional on $b_{<i}$, use the preceding estimate with $A=\theta S_{i-1}$, $T=T_{b_{<i}}$ and $t=\theta>0$. Iteration from $S_0=0$ yields
\[
 \mathbb E\operatorname{tr}e^{\theta S_m}\Le D e^{m\theta^2/2}.
\]
Every realized $S_m$ has largest eigenvalue at least $\delta m$ by testing on $v_b$. Thus $e^{\theta\delta m}\Le D e^{m\theta^2/2}$. Take $\theta=\delta$ and take logarithms.
\end{proof}

\begin{lemma}\label{lem:73-short-chain}
Let a local unitary model $\pi$ on $V_R$ have dimension $d$, trace gap $0<\gamma<1$ and error at most $\omega$ with $100\omega\Le\gamma$. Suppose $u,v\Ge1$ and $m$ successive strict drops of
\[
 V_v\cap\bigcap_{j\Le i} C_G(x_j),
                  \qquad x_j\in V_u,
\]
are witnessed, starting at $V_v$. If $R\Ge 2u+4mv$, then
\[
 m\Le256\gamma^{-2}\log d.
\]
In particular, if $m_0=\lceil10^4\gamma^{-2}\log(2d)\rceil$ and $R\Ge10(u+m_0v)$, there are fewer than $m_0$ strict drops. This also holds when the candidate set $V_v$ is replaced by a subset.
\end{lemma}
\begin{proof}
Keep only the $m$ tests giving strict drops and renumber them. We can choose $y_i\in V_v$ with $[x_i,y_i]\ne1$ and $[x_j,y_i]=1$ for $j<i$. Deleting tests preserves these witnesses. The same selection works for strict drops inside any subset of $V_v$.

For a sign sequence $b$ put $e_i=(1+b_i)/2$ and define
\[
 w_b=y_m^{e_m}\cdots y_1^{e_1},\qquad
 v_b=d^{-1/2}\pi(w_b),\qquad
 a_i=y_{i-1}^{e_{i-1}}\cdots y_1^{e_1}.
\]
Here $a_1=1$. In the Hilbert--Schmidt space of dimension $d^2$, $v_b$ is a unit vector. The element $a_i$ is determined by $b_{<i}$. Since all $y_j$ for $j>i$ commute with $x_i$,
\[
 [x_i,w_b a_i^{-1}]=1\quad\Longleftrightarrow\quad b_i=-1.
\]
Define operators
\[
 L_i(A)=\tfrac12\bigl(\pi(x_i)A-A\pi(x_i)\bigr),\qquad
 R_i(A)=A\pi(a_i)^*,\qquad
 T_{b_{<i}}=R_i^*L_i^* L_i R_i-(\gamma/4) I.
\]
The first is contractive and the second is unitary. Hence $T_{b_{<i}}$ is a Hermitian contraction. Put $z=w_b a_i^{-1}$. Replacing $R_i v_b$ by $\pi(z)/\sqrt d$ costs at most $\omega$ in Hilbert--Schmidt norm. Multiplying the additive commutator on the right by $\pi(x_i)^*\pi(z)^*$ preserves its norm. In the resulting four-factor product the group commutator costs at most $3\omega/2$ after division by $2\sqrt d$. Every product used lies in $V_{2u+4mv}$. Both norms being compared are at most one. On squaring we obtain
\[
 \bigl|\norm{L_i R_i v_b}_2^2-
      \tfrac12\bigl(1-d^{-1}\operatorname{Re}\operatorname{tr}\pi([x_i,z])\bigr)
                  \bigr|\Le 5\omega.
\]
The subtracted expression equals zero for $b_i=-1$ and is at least $\gamma/2$ otherwise. Subtracting $\gamma/4$ from the quadratic form therefore gives signed margin at least $\gamma/8$. By Lemma~\ref{lem:73-binary-tests},
\[
 m\Le2(8/\gamma)^2\log(d^2)=256\gamma^{-2}\log d.
\]
Applying this to the first $m_0$ strict drops proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:7-3-orbit-tests}
In a finite group $G$ take $1\in S=S^{-1}$, sets $A,C\subseteq G$ and integers $m,L\Ge1$. Write $A^D=\{gag^{-1}:a\in A,\ g\in D\}$. Assume that intersecting $C$ successively with centralizers of elements of $A^{S^m}$ gives fewer than $m$ strict drops, in any order.

There is a list of fewer than $m$ elements of $A^{S^m}$ with the following property. If $y$ commutes with the list and $y^{S^L}\subseteq C$, then $y$ commutes with $A^{S^L}$. If in addition
\[
 h\bigl((\{1\}\cup A^{S^L})^L\bigr)<L\log2,
\]
the same list tests commutation with $A^{\langle S\rangle}$, even when $A$ is not contained in $\langle S\rangle$. The displayed condition holds in particular if $\log|G|<L\log2$.
\end{lemma}
\begin{proof}
Put $E_j=C\cap C_G(A^{S^j})$, with $C_G$ denoting the pointwise centralizer. The $m$ transitions from $E_0$ through $E_m$ cannot all be strict, since each strict transition would supply a new test and a witness passing all earlier tests. Choose $j<m$ with $E_j=E_{j+1}$. Test the members of $A^{S^j}$ one at a time on $C$, keeping only those causing a strict drop. This gives the required list for membership in $E_j$ within $C$.

If $z\in E_j$ and $s\in S$ with $z^s\in C$, then $z^s\in E_j$. Indeed $z\in E_{j+1}$ and $[z^s,a^g]=[z,a^{s^{-1}g}]^s$ for $a\in A$, $g\in S^j$. Thus each such $y$ passing the list satisfies $y^{S^L}\subseteq E_j$. Conjugating back proves the first assertion.

If the subgroups $\langle A^{S^i}\rangle$ strictly increase through all $L$ steps, choose at each step one new generator outside the preceding subgroup. As in Lemma~\ref{lem:1-1-short-closure}, taking or omitting each in turn gives $2^L$ distinct products in the displayed set. Thus under the extra condition two consecutive subgroups agree. The common subgroup is invariant under $S$ and contains the full orbit.
\end{proof}

\begin{lemma}\label{lem:7-3-radical-test}
Let $H=\langle A\rangle$, $1\in A=A^{-1}$ and $h(H)\Le X$. Put $K=\log X$ for sufficiently large $X$. Let $\beta$ be a homomorphism on $H$. Suppose for some integer $1\Le m=O(K)$ every $w\in A^{X^{12}}$ with $\beta(w)\ne1$ satisfies
\[
 \beta([w,w^a])\ne1\qquad\text{for some }a\in A^m.
\]
For $J\Le H$, let $z\in A^{X^2}$ lie in a soluble normal subgroup of $J$. If $z^g\in J$ for all $g\in A^{\lceil K^9\rceil}$, $\beta(z)=1$.
\end{lemma}
\begin{proof}
Put $d=\lceil4\log_2 X\rceil$, $r=dm$ and $U=\langle z^g:g\in A^r\rangle$. Write $R$ for the soluble normal subgroup. For each $g\in A^r$ we have $g^{-1}Ug\Le J$ since $2r\Le K^9$. Hence $z^g\in U\cap R^g$, a soluble normal subgroup of $U$. Their product is soluble by closure under extensions and contains all generators. Thus $U^{(d)}=1$ by Lemma~\ref{lem:41-derived-words}.

If $\beta(z)\ne1$, start at $w_0=z$ and take $w_{i+1}=[w_i,w_i^{a_i}]$ with $a_i\in A^m$ and nontrivial image. This works for $d$ steps since the length changes from $t$ to at most $4t+4m$, giving an upper bound $4^d(X^2+2m)<X^{12}$. Expanding the conjugations, each leaf of the depth $d$ commutator is a conjugate of $z$ by at most $dm$ letters. Thus $w_d\in U^{(d)}$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:21-1-quotient-chain}
Here $X$ is an integer tending to infinity. We impose no order bound on $T$. Take $K=\log X$, increasing balls $V_u$ in $T$, $H\Le T$ and $a\Ge1$. Let $N\triangleleft H$ be generated by $N\cap V_a$. Let a local unitary model $\pi$ on $V_{aX^2}$ have dimension $d\Le X^{10}$, error at most $X^{-50}$ and fixed trace gap $0<\gamma\Le1$.

In $H/C_H(N)$ every chain of successive intersections with point centralizers has fewer than $\lceil10^6\gamma^{-2}K\rceil$ strict drops, provided the tests and the witnesses of strict drops all lift to $H\cap V_a$. One may start with any subset of the quotient.
\end{lemma}
\begin{proof}
\emph{A weight on matrix space.} On the complex Hilbert--Schmidt space of $d$ by $d$ matrices put $R(x)M=\pi(x)M\pi(x)^*$ and $T_y M=\pi(y)M$. The conjugation model $R$ has error at most $2X^{-50}$. Take
\[
 \mathcal U=\{R(x):x\in H\cap V_a\}
            \cup\{T_y:y\in N\cap V_a\}.
\]
At each integer step $t\Ge1$ maximize $S(\rho)$ as in Definition~\ref{def:20-1-information}, taking $\rho$ in the convex hull of the rank-one operators $|b\rangle\langle b|$ for $b\in\mathcal U^t(I/\sqrt d)$. The maxima exist by compactness and increase weakly since $I\in\mathcal U$. They lie in $[0,2\log d]$ since a state has at most $d^2$ eigenvalues summing to one.

Choose $1\Le t<\lceil K^3\rceil$ with increase to the next step $O(K^{-2})$. Write $\rho$ for a maximizing state at $t$ and $B=\sqrt\rho$. For $U\in\mathcal U$ the midpoint of $\rho$ and $U\rho U^*$ is feasible at $t+1$. Hence Lemma~\ref{lem:20-1-square-roots} gives
\begin{equation}\label{eq:8-weight}
 \norm{B}_2=1,\qquad \norm{UB-BU}_2=O(K^{-1}).
\end{equation}
\noindent\emph{Detecting the kernel.} For $g\in H\cap V_{aX}$ we claim
\begin{equation}\label{eq:8-kernel}
 \norm{(R(g)-I)B}_2
     \begin{cases}
          =o(1) & g\in C_H(N),\\
          \Ge\sqrt\gamma/2 & g\notin C_H(N).
     \end{cases}.
\end{equation}
For any operator $F$, $\norm{FB}_2^2$ averages $\norm{Fb}_2^2$ over the convex combination for $\rho$. Each $b$ is exactly a unitary divided by $\sqrt d$, and within $2tX^{-50}$ of $\pi(n)/\sqrt d$ for some $n\in N\cap V_{2ta}$, by normality and local multiplication. If $g$ centralizes $N$, the latter vector changes by at most $2X^{-50}$ under $R(g)$, giving the first assertion. These computations use radius at most $(4t+4X+4)a<aX^2$.

Otherwise choose $y\in N\cap V_a$ not commuting with $g$. For every $b$,
\[
 \norm{(R(g)T_y-T_y R(g))b}_2
     =d^{-1/2}\norm{\pi(g)\pi(y)-\pi(y)\pi(g)}_2
     \Ge\sqrt{2\gamma}-3X^{-50},
\]
by comparison with $\pi([g,y])-I$ after right multiplication by $\pi(g)^*\pi(y)^*$. The lower bound holds with $B$ in place of $b$ by averaging. Replace $R(g)$ in the additive commutator by $R(g)-I$ and move $T_y$ past $B$ at cost $O(K^{-1})$. The upper bound $2\norm{(R(g)-I)B}_2+O(K^{-1})$ proves the claim.

\noindent\emph{Reading the witnesses.} Suppose there are $m=\lceil10^6\gamma^{-2}K\rceil$ strict drops. Lift the corresponding tests and removed witnesses to $x_i,y_i\in H\cap V_a$. Modulo $C_H(N)$ each $x_i$ commutes with the later witnesses but fails to commute with $y_i$. For signs $b_i$ put
\[
 e_i=(1+b_i)/2,\qquad
 w=y_m^{e_m}\cdots y_1^{e_1},\qquad
 p_i=y_{i-1}^{e_{i-1}}\cdots y_1^{e_1}.
\]
Then $c=[x_i,w p_i^{-1}]$ lies in $C_H(N)$ exactly when $b_i=-1$. Encode the signs by the unit vector $v=B R(w)$ in dimension $d^4$. Given the preceding signs use the contraction
\[
 Q(M)=\tfrac12\bigl(R(x_i)M R(p_i)^*-M R(p_i)^*R(x_i)\bigr).
\]
Use \eqref{eq:8-weight} to commute $R(x_i)$ past $B$ in $Q(v)$ and replace $R(w)R(p_i)^*$ by $R(z)$ for $z=w p_i^{-1}$. Right multiplication by $R(x_i)^* R(z)^*$ gives the modeled commutator minus the identity with left weight $B/2$. The total Hilbert--Schmidt error is $O(K^{-1}+X^{-50})$, with all products in $V_{(4m+2)a}\subseteq V_{aX}$. Normality of $R(c)-I$ gives
\[
 \norm{Q(v)}_2=\tfrac12\norm{B(R(c)-I)}_2+o(1)
            =\tfrac12\norm{(R(c)-I)B}_2+o(1).
\]
By \eqref{eq:8-kernel}, $Q^*Q-(\gamma/32)I$ is a Hermitian contraction with signed margin at least $\gamma/64$. By Lemma~\ref{lem:73-binary-tests},
\[
 m\Le2(64/\gamma)^2\log(d^4)
        \Le327680\gamma^{-2}K<m.
\]
This contradiction proves the assertion.
\end{proof}

\section{A model inside a displacement ball}\label{sec:74}
We now combine the local model on a word ball with the trace estimate. A displacement ball will ensure that all the products used in constructing the model miss at least one element of the group.

\leavevmode\phantomsection\label{def:74-word-data}%
For a nonabelian finite simple group $T$ let $J$ be a symmetric generating set containing $1$. Use the notation
\begin{equation}\label{eq:word-data}
 B_t=J^{\lfloor t\rfloor},\qquad D_J=D_0(J).
\end{equation}
In the real regular representation on the orthogonal complement of the constants take $v$ equal to $D_J$ times a minimizing unit vector for $D_J^{-1}$. Write $U$ for this representation and $V_t$ for its displacement balls at $v$. Thus $J\subseteq V_1$, $B_t\subseteq V_t$ and $\norm{v}=D_J$.

\begin{lemma}\label{lem:74-large-window}
Let $\log|T|\Le X$, with $T$ a classical simple group of sufficiently large natural dimension. Let $(A_t)$ be increasing balls in $T$ satisfying $J\subseteq A_1$ and $A_t\subseteq V_t$ for $t\Ge1$. For each fixed $E\Ge1000$ there is a fixed integer $B$ such that for all sufficiently large $X$ and any
\[
 1\Le R\Le D_J X^{-B},
\]
there is a local unitary model $\pi$ on $A_R$ with error at most $X^{-E}$ and
\[
 \begin{gathered}
        d\ll1+\frac{\log|A_{R X^B}|}{\log X},\qquad d\Le X^3,\\
        \min_{|\lambda|=1}\norm{\pi(x)-\lambda I}\Ge5\cdot10^{-5},
        \qquad d^{-1}|\operatorname{tr}\pi(x)|\Le1-10^{-36}/4
                                      \qquad (1\ne x\in A_R).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Put
\[
 a=\lceil E/1000\rceil+1,\qquad
 X'=X^a,\qquad b=10^{13}a,\qquad R'=RX^b.
\]
Take a sufficiently large fixed integer $c\Ge1000$ with $9c\Ge1000a$ in Proposition~\ref{prop:27-local-model}, and set $B=b+3000c$. The set $W=A_{R'}$ contains $J$ and generates $T$. By the ball axioms,
\[
 W^{X^{3000c}}\subseteq A_{RX^B}\subseteq V_{D_J}.
\]
With the normalization \eqref{eq:word-data} the mean of the squared displacements is $2D_J^2$ by the calculation in Lemma~\ref{lem:12-comparison}. Hence this product misses an element of $T$. The only nontrivial normal subgroup is $T$ itself, with trivial centralizer, and $\log |T|\Le X$. The local model theorem with parameter $X$ gives a model $\pi_0$ on $W$ with the asserted scalar separation, error at most $(X')^{-1000}$ and dimension
\[
 d_0\ll 1+\frac{\log |A_{RX^B}|}{\log X}
         \Le 1+\frac X{\log X}.
\]
We have $d_0\Le X^2$ for large $X$ and $\log|T|\Le X'$. The set $A_1$ generates $T$, hence $A_R$ is nontrivial.

By the order estimate in Section~\ref{sec:13} the natural dimension of $T$ is $O(\sqrt X)$, hence at most $X'$ for large $X$. By Lemma~\ref{lem:13-simultaneous}, for $k=10^{12}$ tests, one conjugator of $J$-length at most $(X')^{4k}$ succeeds on at least $k/3$ of them, allowing repetitions. It belongs to $A_{(X')^{4k}}$.

The volume and separation bounds just proved verify the remaining hypotheses of Section~\ref{hyp:7-2-tests}. Apply Proposition~\ref{prop:72-trace-gap} to $(A_t)$ with ambient parameter $X'$ and inner radius $R$. The required outer radius is $R(X')^{10^{13}}=R'$. The dimension is at most $3d_0\Le X^3$, so it satisfies the claimed volume bound as well. The error is at most $10(X')^{-1000}\Le X^{-E}$, and both kinds of separation hold.
\end{proof}
\chapter{Commuting elements in soluble subgroups}\label{sec:soluble}
Let $Y$ be a set of short elements generating a soluble group. We seek a large commuting set of short products of elements of $Y$ and their inverses. We bound the derived length of the group generated by the differences of a large subset of $Y$. The centralizer bounds then allow us to replace the test of centralizing a whole normal subgroup by tests on short words.

\section{A subset of small derived length}\label{sec:81}
We measure the cost of restricting $Y$ by the decrease in its log size.

For any group $J$ set $J^{(0)}=J$ and $J^{(a+1)}=[J^{(a)},J^{(a)}]$. For soluble $J$, $\operatorname{dl}(J)$ is the least $a$ with $J^{(a)}=1$.

\leavevmode\phantomsection\label{hyp:81-sample}%
In this section and the next two let $X\to\infty$, let $G$ be a finite group, and let $V_t$ be increasing balls in $G$. Fix $0<\gamma<1/4$ and take $s\Ge1$. On $V_{sX^{400}}$ suppose there is a local unitary model $\pi$ of dimension $d$ with error at most $X^{-1000}$ and trace gap $\gamma$, so that
\begin{equation}\label{eq:9-trace}
 \operatorname{Re}\operatorname{tr}\pi(g)\Le(1-\gamma)d
                   \qquad(1\ne g\in V_{sX^{400}}).
\end{equation}
Let $\varnothing\ne Y\subseteq V_s$ generate a soluble group $H_0$ and put $S_0=Y\cup Y^{-1}\cup\{1\}$. Assume either $\log|G|\Le X$ or the two local conditions
\[
 \log|V_{sX^{500}}|\Le X,\qquad \operatorname{dl}H_0=o(\log X).
\]
Take a parameter $k=k(X)$ satisfying
\begin{equation}\label{eq:9-sample}
 \begin{gathered}
         k\longrightarrow\infty,\qquad k\Le\log X,\qquad
             1\Le d\Le\min\{X^3,\exp(3k)\},\\
         b=\log|Y|\Ge k^5,\qquad L=\log\bigl(k^4(2+d/b)\bigr)=o(k).
 \end{gathered}
\end{equation}
Powers of symmetric sets containing $1$ denote words of at most the indicated integer length. Constants may depend on $\gamma$.

\begin{lemma}\label{lem:81-trace-blocks}
Under the sample assumption we may use the block action, phase rules and finite column actions at base radius $s$ or $2s$. The conclusion of Lemma~\ref{lem:41-central-layers} holds for $H_0$ and $U=H_0$ at base radius $s$. For any subgroup generated by symmetric letters containing $1$ of radius at most $sX^{40}$ and each $0\Le j\Le\lceil4\log_2 X\rceil$, we can generate its $j$th derived group by derived expressions of length $O(4^jX)$ in those letters.
\end{lemma}
\begin{proof}
For each nonidentity element in the domain, \eqref{eq:9-trace} gives
\[
 d\norm{\pi(g)-I}^2\Ge \norm{\pi(g)-I}_2^2
       =2d-2\operatorname{Re}\operatorname{tr}\pi(g)
       \Ge2\gamma d.
\]
Thus the hypotheses of Section~\ref{hyp:4-1-matrix-data} hold with $\delta_0=\sqrt{2\gamma}$ at both base radii, since $2sX^{300}\Le sX^{400}$. This gives Lemmas~\ref{lem:42-block-action},~\ref{lem:42-phase-rules},~\ref{lem:43-column-action} and~\ref{lem:43-phase-witness}.

In both cases of the sample assumption $h(V_{sX^{500}})\Le X$ and $\operatorname{dl}H_0\Le\lceil4\log_2 X\rceil$, using Lemma~\ref{lem:41-derived-words} in the global case. Hence Lemma~\ref{lem:41-central-layers} applies. For the last assertion use case~2 of the word bound, since words of length $X^{12}$ in the stated letters have radius at most $sX^{52}$.
\end{proof}

\begin{lemma}\label{lem:81-local-solubility}
Let $X$ be sufficiently large. Take a group $J$ generated by $Q=Q^{-1}\ni1$ with $J^{(\ell)}=1$, where $\ell=\lceil4\log_2 X\rceil$. There is no order bound on $J$. The derived length hypothesis holds in particular for a finite soluble group with $\log|J|\Le X$ by Lemma~\ref{lem:41-derived-words}, or if $\operatorname{dl}J=o(\log X)$.

Suppose $\phi:Q^{\lfloor X^{15}\rfloor}\to F$ preserves products whenever both inputs and the product are in its domain, and $\log|F|\Le X^6$. Then $\langle\phi(Q)\rangle$ has derived length at most $\ell$.
\end{lemma}
\begin{proof}
Local multiplication gives the identity and inverse rules. Apply Lemma~\ref{lem:41-derived-words} at size bound $X^6$ to the group generated by $\phi(Q)$. Its $\ell$-th derived group has generators of length
\[
 O(4^\ell X^6)=O(X^{14})<X^{15}.
\]
Each such commutator and conjugation expression on corresponding letters of $Q$ lies in $J^{(\ell)}$. All prefixes lie in the domain. Applying $\phi$ along them shows that the image is the identity.
\end{proof}

\begin{lemma}\label{lem:81-permutation-blocks}
Let $P$ be a soluble permutation group on $n\Ge1$ points.
\begin{enumerate}
\item The derived length of $P$ is $O(\log(2n))$.
\item For every integer $r\Ge2$ there is a subgroup $P_0$ with all orbits of size at most $r$ and
\[
 \log[P:P_0]\ll (n/r)\log^2(2n).
\]
\item On $m$ specified distinct points, $1\Le m\Le n$, the number of possible ordered lists of images is at most
\[
 \binom nm \exp(4m).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:44-soluble-permutations}, $\log |P|\Le4(n-1)$. The bound of Glasby in \citep[p.~9]{EMST}, also used in Lemma~\ref{lem:41-derived-words}, gives the result for nontrivial $P$. The trivial group has derived length zero.

If $r\Ge n$, take $P_0=P$. Otherwise form a rooted tree on each orbit, with points as leaves. At a node of size greater than one, its setwise stabilizer acts transitively on the node. Partition the node into a maximal proper system of blocks, allowing singletons. The induced action on the children is primitive. Transport each chosen partition to the other nodes in its orbit under $P$. This is well defined by invariance under the stabilizer. A child's stabilizer is transitive on the child, so the construction continues.

A primitive soluble group of degree $a>1$ has log order $O(\log^2(2a))$. Indeed the proof of Lemma~\ref{lem:44-soluble-permutations} embeds it in the affine group on a vector space of size $a$, giving order at most $a^{1+\log_2 a}$.

For every node of size greater than $r$, fix each child setwise. Let $P_0$ be the resulting subgroup. Every leaf lies in a set of size at most $r$ fixed setwise, so its orbit under $P_0$ has size at most $r$. To specify a left coset of $P_0$, record the images of these children, processing parents first. Given a parent's image, the choices on its children differ by the induced stabilizer action, giving log cost $O(\log^2(2n))$ per parent.

The number of such parents is at most $2n/r$. To count them, give each point of a node of size $a$ a charge of $1/a$. The sizes on the path from a leaf towards its root at least double at each step because all siblings have equal size. The total charge to a point from nodes larger than $r$ is at most $2/r$. This proves the index bound.

First choose the image set, with at most $\binom nm$ choices. Relative to one such choice of permutation, all remaining choices come from the restriction of the setwise stabilizer to the $m$ specified points. This image is soluble and has order at most $\exp(4m)$ by Lemma~\ref{lem:44-soluble-permutations}.
\end{proof}

\begin{lemma}\label{lem:81-derived-sample}
There is a subset $Y'\subseteq Y$ such that, for $S=(Y')^{-1}Y'$ and $H=\langle S\rangle$,
\[
 \log|S|\Ge\log|Y'|\Ge (1-O(k^{-2}))b,\qquad
                   \operatorname{dl}(H)\ll L.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:81-trace-blocks} at radius $s$. With $J=U=H_0$, Lemma~\ref{lem:41-central-layers} gives $D_0\triangleleft H_0$, with $D_0'\Le Z(D_0)$ and a generating set $1\in\mathcal D_0=\mathcal D_0^{-1}\subseteq V_{sX^{40}}$. Writing $J_*=C_{H_0}(D_0)$, we have
\begin{equation}\label{eq:9-central}
 J_*\cap V_{sX^{30}}\subseteq Z(J_*).
\end{equation}
Let $\sigma$ be the action on the blocks of $Z(D_0)$ supplied by Lemma~\ref{lem:42-block-action}. It is locally multiplicative on $H_0\cap V_{sX^{90}}$. The permutation group $P=\langle\sigma(S_0)\rangle$ is soluble by Lemma~\ref{lem:81-local-solubility}, since the target has log order at most $d\log d\Le X^6$ and $S_0^{\lfloor X^{20}\rfloor}$ lies in the domain.

Take $r=\lceil k^4(2+d/b)\rceil$, so $\log r=L+o(1)$ by \eqref{eq:9-sample}. By part~2 of Lemma~\ref{lem:81-permutation-blocks} take $P_0\Le P$ with orbits of size at most $r$. Let $Y'$ be a largest class in $Y$ with the same left coset $\sigma(y)P_0$. Since $\log(2d)=O(k)$,
\[
 \log[P:P_0]\ll \frac{d}{r}\log^2(2d)
              \ll \frac{dk^2}{k^4(2+d/b)}\ll b/k^2.
\]
This gives the bound on $\log|Y'|$. Left multiplication by the inverse of a fixed element of $Y'$ embeds $Y'$ into $S$. Local multiplication gives $\sigma(S)\subseteq P_0$.

The group $P_0$ embeds in the product of its orbit actions. By part~1 of Lemma~\ref{lem:81-permutation-blocks} its derived length $\ell_0$ is $O(\log(2r))=O(L)$. Choose symmetric generators $S_1$ containing $1$ for $H^{(\ell_0)}$ using Lemma~\ref{lem:81-trace-blocks} in the letters of $S$. Their lengths are $O(4^{\ell_0}X)$, and $\ell_0=o(\log X)$. As $S\subseteq V_{2s}$, all prefixes lie in $V_{sX^3}$. Thus these expressions evaluate in the block action as derived words in $P_0$, giving $\sigma(S_1)=1$.

Use $\mathcal W$ from Section~\ref{def:43-test-domain} for $H_0,D_0,\mathcal D_0$. Products of at most $\lfloor X^{20}\rfloor$ letters of $S_1$ lie in $V_{sX^{23}}$ and fix each block, so lie in $\mathcal W$. For each block $E$, Lemma~\ref{lem:43-column-action} gives a locally multiplicative map $\theta_E$ into a group with
\[
 \log|\operatorname{Aut}(F_E)|\ll\log^2(2d)\ll k^2.
\]
The group generated by $\theta_E(S_1)$ is soluble by Lemma~\ref{lem:81-local-solubility}. Glasby's bound in \citep[p.~9]{EMST} therefore gives a common upper bound $\ell_1=O(\log(2k))$ for the derived lengths of these groups.

Again use Lemma~\ref{lem:81-trace-blocks}, this time in $S_1$. Obtain symmetric generators $S_2$ containing $1$ for $H^{(\ell_0+\ell_1)}$ of $S_1$-length $O(4^{\ell_1}X)$. All prefixes lie in $V_{sX^6}$ and fix the blocks. Hence $\theta_E(S_2)=1$ for every $E$.

For each $c\in\mathcal D_0$, part~1 of Lemma~\ref{lem:43-phase-witness} gives
\[
 [u,c]\in Z(D_0)\cap C_{H_0}(S_2)
                 \qquad (u\in S_2).
\]
The identity $[uv,c]=u[v,c]u^{-1}[u,c]$ now shows by induction that $u\mapsto[u,c]$ is a homomorphism from $\langle S_2\rangle$ into this abelian subgroup. Its kernel contains the derived group. Varying $c$ gives $H^{(\ell_0+\ell_1+1)}\Le J_*$. Using Lemma~\ref{lem:81-trace-blocks} once more with $S_2$, this last group has generators in $V_{sX^9}$. By \eqref{eq:9-central} they all belong to $Z(J_*)$, so the group is abelian. This proves
\[
 \operatorname{dl}(H)\Le\ell_0+\ell_1+2=O(L).\qedhere
\]
\end{proof}

\section{Short tests for commutation}\label{sec:82}
Keep the hypotheses on $Y$ and $\pi$ from Section~\ref{hyp:81-sample}. We must test conjugates both in a normal subgroup and modulo its center. The quotient version of the centralizer bound handles the latter case. For subsets $A,B$ of a group write $A^B=\{gag^{-1}:a\in A,\ g\in B\}$. A commutation condition on two sets means the condition on every pair of their elements.

\begin{lemma}\label{lem:82-conjugate-tests}
Let $S\subseteq V_{2s}$ be symmetric and contain $1$, and let $H=\langle S\rangle$. Suppose $W\triangleleft H$ and $W=\langle W\cap V_{sX^4}\rangle$. Let $B$ be either $1$ or $Z(W)$. There is an integer $q\ll_\gamma k$ that works for every such choice and every pair
\[
 A\subseteq W\cap S^{\lfloor X\rfloor},
  \qquad z\in W\cap V_{sX^4}.
\]
If $[z,a]\in B$ for every $a\in A^{S^q}$, then $[z,a]\in B$ for every $a\in A^H$.
\end{lemma}
\begin{proof}
Put $u=sX^6$. As $W$ is normal in $H$, so is $B$. Test $A^{S^q}$ on $W\cap V_u$ after projection to $H/B$, where
\[
 X'=\lceil e^k\rceil\Le 2X,\qquad
 q=\lceil10^6\gamma^{-2}\log X'\rceil=O_\gamma(k).
\]
The tests in $A^{S^q}$ have radius at most $2s(\lfloor X\rfloor+2q)\Le u$. Every strict centralizer drop thus has both a test and a witness lifting to $W\cap V_u$.

\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item For $B=1$ use Lemma~\ref{lem:73-short-chain}. We have $2u+4qu<sX^{400}$ and $100X^{-1000}\Le\gamma$. Thus $q$ strict drops would imply $q\Le256\gamma^{-2}\log d$, impossible since $d\Le(X')^3$.
\item For $B=Z(W)$ use Lemma~\ref{lem:21-1-quotient-chain} with both subgroups equal to $W$, so the quotient is $W/C_W(W)=W/Z(W)$. The subgroup $W$ is generated by $W\cap V_u$. With $X'$ as the parameter of that lemma and $u$ as the radius, we have $u(X')^2\Le4sX^8$, $d\Le(X')^3$ and $X^{-1000}\Le(X')^{-50}$. The images of the tests and witnesses of strict drops would give the same strict drops in the quotient, so again there are fewer than $q$.
\end{itemize}
Take $L_0=\lceil2X\rceil$. All conjugates of $z$ by $S^{L_0}$ belong to $W\cap V_u$ since $sX^4+4sL_0\Le u$. For the extra condition in Lemma~\ref{lem:7-3-orbit-tests}, products of $L_0$ tests from $A^{S^{L_0}}$ with identities allowed lie in the ball of radius $2sL_0(X+2L_0)<sX^{500}$. Its log size is at most $X<L_0\log2$, and the image in $H/B$ is no larger. The lemma therefore gives commutation modulo $B$ with all of $A^H$.
\end{proof}

\begin{lemma}\label{lem:82-short-tests}
Let $S\subseteq V_{2s}$ be symmetric and contain $1$. Put $H=\langle S\rangle$ and assume $\operatorname{dl}(H)\Le l=o(\log X)$. There are an integer $1\Le p\Le\exp(O_\gamma(l+\log(2k)))$, a subgroup $D\triangleleft H$ and a set $T\subseteq D\cap S^p$ such that
\[
 \begin{gathered}
          D'\Le Z(D),\qquad
          C_H(T)\cap V_{sX^4}= C_H(D)\cap V_{sX^4},\\
           \text{the elements of }C_H(D)\cap S^8\text{ commute pairwise}.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Begin with $H_1=H$. At stage $i$ the subgroups $D_1,\ldots,D_{i-1}$ already chosen are normal in $H$, and
\[
 H_i=C_H(D_1\cdots D_{i-1})\triangleleft H.
\]
Let $A_0=H_i\cap S^8$ and $W=\langle A_0^H\rangle\Le H_i$. It is normal in $H$. Lemma~\ref{lem:1-1-short-closure} gives generators of radius $2s(8+2\lceil2X\rceil)\Le sX^4$. If $W$ is abelian, stop. Otherwise $A_0$ cannot lie in $Z(W)$, which is normal in $H$.

Take the common $q$ from Lemma~\ref{lem:82-conjugate-tests} and form
\[
 A_{j+1}=\{[x,y]:x\in A_j,\ y\in A_j^{S^q}\}.
\]
The normality of $W^{(j)}$ in $H$ gives $A_j\subseteq W^{(j)}$ by induction. The maximal length in $S$ starts at most $8$ and changes from $a$ to at most $4a+4q$. Thus it is bounded at stage $j$ by
\[
 8\cdot 4^j+\frac{4q}{3}(4^j-1).
\]
Choose the last $j$ with $A_j\not\subseteq Z(W)$. Such a $j$ exists and $j<\operatorname{dl}(W)\Le l$. The displayed bound plus $2q$ is at most $\exp(O_\gamma(l+\log(2k)))$ by the bound on $q$. This is $X^{o(1)}$ since $k\Le\log X$.

Each $x\in A_j$ commutes modulo $Z(W)$ with $A_j^{S^q}$. Apply Lemma~\ref{lem:82-conjugate-tests} to obtain the same property against $A_j^H$. Conjugating the first input as well gives
\[
 D_i=\langle A_j^H\rangle\triangleleft H,\qquad
 D_i'\Le D_i\cap Z(W)\Le Z(D_i).
\]
Let $T_i=A_j^{S^q}$. In Lemma~\ref{lem:82-conjugate-tests} now take the normal subgroup to be the whole of $H$ and take $B=1$. The generators $S$ lie in $V_{sX^4}$. Thus on $H\cap V_{sX^4}$, centralizing $T_i$ is equivalent to centralizing $D_i$.

Set $H_{i+1}=H_i\cap C_H(D_i)$. It is a proper subgroup of $H_i$ because $D_i$ contains an element outside $Z(W)$ and $W\Le H_i$. Also $D_i\Le W\Le H_i$, so it commutes with every earlier $D_j$.

Finiteness gives a stopping stage. Take $D$ to be the product of the chosen groups and $T$ the union of the corresponding tests, allowing $D=1$ and $T=\varnothing$. Pairwise commutation of the subgroups gives $D'\Le Z(D)$. Their centralizer tests give the equality on $V_{sX^4}$. At the stopping stage $H_i=C_H(D)$, and $H_i\cap S^8$ lies in the abelian group then denoted by $W$.

Each stage starts afresh with words in $S^8$. Hence one common integer $p\Le\exp(O_\gamma(l+\log(2k)))$ bounds the lengths of all the tests, independently of the number of stages.
\end{proof}

\section{Extracting a commuting set}\label{sec:83}
All matrix errors in the first lemma are in operator norm. We use multiplicative commutators $[u,v]=uvu^{-1}v^{-1}$ and normalize a Hilbert--Schmidt inner product on $n$-dimensional unitaries by dividing by $n$.

\begin{lemma}\label{lem:83-single-block}
Let $L_c,T_t,U_y$ be finite families of $n$-dimensional unitaries and $0<\eta n^6\Le10^{-6}$. If a multiplicative commutator is within $\eta$ of a unit scalar matrix, round that scalar to its nearest $n$-th root of unity. The rounded value is unique and differs from the scalar by at most $2\eta$.
\begin{enumerate}
\item Suppose for all $y,t$ the commutators $[U_y,T_t]$ admit such rounding. The rows of rounded values indexed by $y$ generate a group of order at most $2n^2$ under coordinatewise multiplication.
\item Suppose for all $y,c,t$ the commutators $[U_y L_c U_y^*,T_t]$ admit such rounding. The arrays of rounded values indexed by $y$, with entries indexed by $c,t$, take at most $\exp(O(\log^2(2n)))$ values.
\end{enumerate}
\end{lemma}
\begin{proof}
Lift all eigenvalue arguments of the commutator to within $2\eta$ of an argument of the scalar. Their sum is a multiple of $2\pi$ by the determinant. Exponentiating $i$ times their mean gives the desired root, unique since different roots are separated by at least $2/n$. The choice is thus independent of the approximating scalar.

\noindent\textup{(1)}\enspace \emph{Small row group.} If this group had order greater than $2n^2$, words of length at most $2n^2$ in the rows and their inverses would already give $z=2n^2+1$ distinct rows. Balls increase strictly until they fill the group. Realize these words by products of the corresponding $U_y$ and inverses. Conjugation by any $T_t$ sends each product to within $6n^2\eta$ of its multiple by the inverse row entry, by telescoping.

For any two different rows choose a coordinate where they differ. Invariance of the normalized Hilbert--Schmidt inner product under this conjugation bounds the absolute inner product by $12n^2\eta/(2/n)=6n^3\eta$. The Gram matrix has trace $z$, rank at most $n^2$ and squared Hilbert--Schmidt norm at most $z+z^2(6n^3\eta)^2$. Thus $z^2\Le n^2(z+z^2(6n^3\eta)^2)$, a contradiction.

\noindent\textup{(2)}\enspace \emph{Conjugated tests.} Consider the row groups from part~1 for the pairs of families
\[
 (L_c,\ U_y^*T_tU_y)_{c\mid(y,t)},\qquad
 (U_yL_cU_y^*,\ T_t)_{(y,c)\mid t}.
\]
Corresponding commutators are conjugate, so the rounded values agree. Reading just the coordinates with a given $y$ defines a homomorphism from the first row group to the second, taking the row of $c$ to the row of $(y,c)$. The images of these rows constitute the entire array for $y$. Both groups have order at most $2n^2$. Each new generator at least doubles the subgroup generated so far, so at most $\log_2(2n^2)$ generators suffice. Counting their possible images proves the bound.
\end{proof}

The subgroup generated by the differences supplied by Lemma~\ref{lem:81-derived-sample} has derived length $O(L)=o(\log X)$ by \eqref{eq:9-sample}. We keep a separate parameter $l$ for the derived length since the length of the words depends exponentially on it.

\begin{proposition}\label{prop:83-commuting-sample}
In the setting of Section~\ref{hyp:81-sample}, suppose $S\subseteq S_0^2$ is symmetric with $1\in S$, $\log|S|\Ge(1-o(1))b$ and $\operatorname{dl}H\Le l=o(\log X)$ for $H=\langle S\rangle$. Then some set $A$ of pairwise commuting elements satisfies
\[
 A\subseteq S_0^{\lceil\exp(C_\gamma(l+\log(2k)))\rceil},
  \qquad
 \log|A|\gg_\gamma \frac{b}{\log^2(2+d/b)}.
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:82-short-tests} to get $p,D,T$, and set $C=Z(D)$. If $T$ is empty, $S$ centralizes $D$ and is pairwise commuting by that lemma. In that case take $A=S$. Otherwise put
\[
 a=\max\{\log|B|:\varnothing\ne B\subseteq S^{100(p+1)},
                    \ B\text{ pairwise commuting}\}.
\]
We have $a\Ge\log2$ since $S$ contains the identity and a nonidentity element. In what follows $p\Le\exp(O_\gamma(l+\log(2k)))=X^{o(1)}$, so all words of length at most $100(p+1)$ in $S$ lie in $V_{sX^{20}}$.

\emph{Selecting blocks.} At base radius $2s$, use Lemmas~\ref{lem:81-trace-blocks} and~\ref{lem:42-block-action} for $H,D,C$. Denote the block permutation of $U(y)$ by $\sigma(y)$. For $z\in C\cap S^{100(p+1)}$, let $\lambda_E(z)$ be the unit scalars given by the approximation
\[
 \bigl\lVert \pi(z)-\bigoplus_{E\in\mathcal P}\lambda_E(z)I_E\bigr\rVert
             \Le X^{-75}.
\]
There are at most $\exp(a)$ such $z$ because $C$ is abelian. For each nonidentity $z$ in this set, the trace gap and the approximation give
\[
 \sum_{E\in\mathcal P}\frac{n_E}{d}|1-\lambda_E(z)|^2
            \Ge 2\gamma-O(X^{-75}).
\]
Draw a block $E$ with probabilities $n_E/d$. Since $|1-\lambda_E(z)|^2\Le4$, the probability that $|1-\lambda_E(z)|\Ge\sqrt{\gamma/2}$ is at least $\gamma/4$ for large $X$. With $\lceil4(a+1)/\gamma\rceil$ independent draws the probability of missing some nonidentity $z$ is at most $\exp(a)\exp(-(a+1))<1$.

Discard repetitions and order the chosen blocks. We obtain $\mathcal M\subseteq\mathcal P$ with $1\Le m=|\mathcal M|\Le d$ and $m\ll_\gamma a$. Each nonidentity $z$ under consideration is detected on some $E\in\mathcal M$. In particular, if $z,z'$ and $(z')^{-1}z$ all belong to $C\cap S^{100(p+1)}$, then
\[
 |\lambda_E(z)-\lambda_E(z')|\Le X^{-60}\quad(E\in\mathcal M)
                             \quad\Longrightarrow\quad z=z'.
\]
Indeed local multiplication and the block approximations would put every selected scalar for the difference within $X^{-60}+O(X^{-75})$ of $1$.

\emph{Recording preimages of blocks.} On $S$ first record
\[
 (\sigma(u)^{-1} E)_{E\in\mathcal M}.
\]
The group generated by $\sigma(S)$ is soluble by Lemma~\ref{lem:81-local-solubility}, applied in $H$ at base radius $2s$. Its permutation degree is at most $d$, so part~3 of Lemma~\ref{lem:81-permutation-blocks} bounds the logarithm of the number of records by $O(m\log(\mathrm e d/m))$, using $\binom dm\Le(\mathrm e d/m)^m$.

In any nonempty class $U_0$ choose $u_0\in U_0$ and put $U_1=U_0u_0^{-1}\subseteq S^2$. Each element of $U_1$ fixes every block in $\mathcal M$ because the preimages were recorded.

\emph{Recording conjugation on tests.} For $u\in U_1$ and $c,t\in T$, the commutator $[ucu^{-1},t]$ belongs to $C$ by normality and $D'\Le C$. Each $u$ fixes the selected blocks by construction, and $c,t$ fix every block since $D$ centralizes $C$. For any such letter $y$ and selected block $E$ put $U_E(y)=U(y)|_E$. The matrix
\[
 [U_E(u)U_E(c)U_E(u)^*,U_E(t)],
\]
differs from $\lambda_E([ucu^{-1},t])I_E$ by $O(X^{-75})$, by the block approximations and local multiplication along at most eight letters. All prefixes are in the domain. Record the rounded scalars for all $c,t$. Part~2 of Lemma~\ref{lem:83-single-block} with $\eta=X^{-70}$ gives log cost $O(\log^2(2n_E))$ since $n_E\Le X^3$.

In a nonempty class $W\subseteq U_1$ of this second record choose $v\in W$ and put $U_2=v^{-1}W\subseteq S^4$. For $u\in W$ and $c,t\in T$, both commutators
\[
 [ucu^{-1},t],\qquad [vcv^{-1},t],
\]
lie in $C$ and have $S$-length at most $4p+8$. Their scalars on each selected block differ by $O(X^{-70})$ by the record and the phase approximation. The product $[vcv^{-1},t]^{-1}[ucu^{-1},t]$ has length at most $8p+16$. The detection property therefore makes the two group commutators equal.

For fixed $t\in D$, the map $h\mapsto[h,t]$ on $D$ is a homomorphism into $C$ because $D'\Le C$. Thus $(vcv^{-1})^{-1}ucu^{-1}$ centralizes $T$. It lies in $D$ and has $S$-length at most $2p+8$, hence belongs to $V_{sX^4}$.

By Lemma~\ref{lem:82-short-tests} it centralizes $D$ and is in $C$. Conjugating by $v^{-1}$ gives $c^{-1}wcw^{-1}\in C$ for $w=v^{-1}u$. Since $C$ is normal in $H$, we have proved
\[
 [w,c]\in C\qquad(w\in U_2,\ c\in T).
\]
\emph{Recording the remaining phases.} For $w\in U_2$, $c\in T$ every selected block $E$ is preserved by both letters. As before $[U_E(w),U_E(c)]$ differs from $\lambda_E([w,c])I_E$ by $O(X^{-75})$. Record the rounded values for every $c$. Part~1 of Lemma~\ref{lem:83-single-block} bounds the number of rows by $2n_E^2$ on this block, even though $w$ may lie outside $D$.

For two members $w,w'$ of one class, the commutators $[w,c]$ and $[w',c]$ lie in $C$, and $[w,c]^{-1}[w',c]$ has length at most $4p+16$. Their selected scalars differ by $O(X^{-70})$, so detection makes them identical for every $c\in T$. This implies
\[
 (w')^{-1}w\in S^8\cap C_H(T)=S^8\cap C_H(D).
\]
Left multiplication by the inverse of a member of the class thus embeds it in a pairwise commuting set by Lemma~\ref{lem:82-short-tests}. The log size of this class is at most $a$.

\emph{Combining the estimates.} The translations within classes are injective. Each successive bound is uniform in the preceding class, so multiplying the record counts and the final class bound gives
\[
 \begin{aligned}
 (1-o(1))b
   &\Le\log|S|\\
   &\Le a+O\Bigl(m\log(\mathrm e d/m)
                       +\sum_{E\in\mathcal M}\log^2(2n_E)\Bigr)\\
   &\Le a+O\bigl(m\log^2(\mathrm e d/m)\bigr).
 \end{aligned}
\]
For the last step, $x\mapsto\log^2(\mathrm e x)$ is increasing and concave on $[1,\infty)$, and $\sum_{E\in\mathcal M}n_E\Le d$. The function $x\mapsto x\log^2(\mathrm e^2 d/x)$ is increasing on $(0,d]$. Using $m\Le\min(d,C_\gamma' a)$ for a fixed $C_\gamma'\Ge1$, substitute this upper bound for $m$ in the enlarged expression. If the minimum is $d$, it contributes $O_\gamma(a)$. Otherwise it contributes $O_\gamma(a\log^2(2+d/a))$. Thus
\[
 b\ll_\gamma a\log^2(2+d/a).
\]
If $a<b$, set $u=b/a>1$. As $2+d/a\Le u(2+d/b)$, we get
\[
 u\ll_\gamma\log^2(2+d/b)+\log^2 u.
\]
For sufficiently large $u$ the last term with its implicit constant is at most $u/2$. For bounded $u$ the first term suffices after increasing the constant. In either case, and also if $a\Ge b$, this gives $a\gg_\gamma b/\log^2(2+d/b)$.

Take $A$ attaining the maximum defining $a$. Its words in $S_0$ have length at most $200(p+1)$, which is at most $\exp(C_\gamma(l+\log(2k)))$ for a suitable constant.
\end{proof}

\section{Simple factors with short lifts}\label{sec:84}
A fixed trace gap forces each simple factor to use a positive fraction of the dimension. We count the orders of the factors sharing a block before we sum over the blocks.

\begin{lemma}\label{lem:84-visible-size}
Assume the lifting hypotheses of Section~\ref{hyp:41-local-data}, in particular operator separation on $V_R$ for $R\Ge sX^{300}$. Suppose the model has fixed trace gap $\gamma>0$ on $V_{sX^{200}}$, and a product $P=\prod_{i\in I}T_i$ of nonabelian simple groups has lifts in $V_s$ with soluble kernel. Put $l=\log(2d)$ and denote the indices of nonalternating factors by $I_0$. Then
\[
 \begin{aligned}
      |I|+\sum_{i\in I_0}\log|T_i|&\ll_\gamma l^2,\\
      \log|P|+\log(|I|!)&\ll_\gamma l^2\log(2+l).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Reduction.} In each alternating factor $A_m$ use the subgroup formed by $\lfloor m/5\rfloor$ copies of $A_5$ on disjoint supports. Restricting to the preimage gives the same kernel, and every element of the smaller product still has a lift in $V_s$. It suffices to bound the log order of this product by $O_\gamma(l^2)$. Indeed, this bounds both the number of factors and the sum of the original alternating degrees since $\lfloor m/5\rfloor\Ge m/10$. Now use $\log|A_m|\Le m\log m$ and $\log(|I|!)\Le |I|\log(2+|I|)$. The empty product satisfies the bounds directly.

In the reduced product, still indexed by $i$, every factor admitting a nontrivial complex representation of degree $b$ satisfies $\log|T_i|\ll\log^2(2b)$ by Lemma~\ref{lem:13-degree} or the fixed order of $A_5$.

\noindent\textup{(2)}\enspace \emph{Counting with weights.} Split this product using Lemma~\ref{lem:45-three-actions}. In each part we assign labels $E$ of weights $n_E\Ge1$ summing to $d$. A factor may have several labels and a label may be shared. We show that
\begin{equation}\label{eq:9-weights}
 \sum_{i\ \mathrm{at}\ E}\log |T_i|\ll\log^2(2n_E),
 \qquad w_i=\sum_{E\ \mathrm{at}\ i} n_E\gg\gamma d.
\end{equation}
As in the proof of Lemma~\ref{lem:81-trace-blocks}, the trace gap gives $\norm{\pi(y)-I}_2^2\Ge 2\gamma d$ for every $1\ne y\in V_{sX^{200}}$. In either of the first two parts with quotient $L/N$, take the derived lifts of Lemma~\ref{lem:45-three-actions} for a single factor $T_i$. This is possible by the commutator theorem in Nikolov and Segal \citep[Propositions 1.19 and 1.21]{NikolovSegal}. On any invariant component whose restricted quotient kills $T_i$ these lifts act trivially, since the restricted kernel has derived length at most $\lceil4\log_2 X\rceil$.

\noindent\textup{(3)}\enspace \emph{Block permutations.} For each orbit $E$ of $L$ on blocks take $n_E$ to be the sum of their dimensions. Write $L_E,N_E$ for the restricted permutation groups and assign $E$ to all factors surviving in $L_E/N_E$, a coordinate product by Lemma~\ref{lem:41-coordinate-kernels}. For a nonidentity element of $T_i$ the lift moves some blocks, all in assigned orbits. Lemma~\ref{lem:42-block-action} gives a nonidentity commutator in $V_{sX^{120}}$ of squared displacement at most $4w_i+o(1)$. This proves the weight bound.

Let the $N_E$-orbits have common size $a$ and number $v$, so $av\Le n_E$. The image of $L_E/N_E$ on these orbits is a transitive coordinate product. In this image take a transitive subproduct minimal by inclusion, and add its factors one at a time. At each step the orbit of a fixed point grows by an integer factor $b_j>1$. Indeed, the preceding product is normal and the new factor permutes the old orbits transitively inside the new one. If the orbit did not grow, the remaining commuting factors would achieve transitivity with this factor omitted.

Each factor used at step $j$ thus has a nontrivial permutation action of degree $b_j$. Their combined log order is $O(\sum_j\log^2 b_j)=O(\log^2 v)$. The remaining image factors centralize a transitive subgroup, so their product acts freely and has order at most $v$.

Let $W$ be the kernel in $L_E$ of the action on the $v$ orbits. On each $N_E$-orbit $D$ restriction gives a surjection $W/N_E\to W^D/N_E^D$, using superscripts for permutation images. The kernels are conjugate under $L_E/N_E$. They are coordinate subgroups of $W/N_E$ and hence normal in $L_E/N_E$, so they coincide. Their common preimage in $W$ embeds in the product of the soluble groups $N_E^D$. Its image in $W/N_E$ is therefore a soluble normal subgroup, hence trivial.

For $a>1$ apply Guralnick, Mar\'oti and Pyber \citep[Theorem~5.1]{GuralnickMarotiPyber} to the transitive normal subgroup $N_E^D$ of $W^D$. This gives $\log|W/N_E|\ll\log^2(2a)$, also valid for $a=1$ when $W=1$. Adding the image estimate proves the first bound at $E$.

\noindent\textup{(4)}\enspace \emph{Column actions.} Use the blocks themselves, weighted by their dimensions. Assign $E$ to the factors surviving in the quotient $L_E/N_E$ of the actions on the column group $F_E$. Since $|F_E|\Le2n_E^2$ by Lemma~\ref{lem:43-column-action}, the images of at most $\log_2 |F_E|$ generators determine an automorphism. Thus this quotient has log order $O(\log^2(2n_E))$. The derived lift again acts only on assigned blocks. For a lift of a nonidentity element, \eqref{eq:5-active} of Lemma~\ref{lem:43-phase-witness} gives a nonidentity witness in $V_{sX^{70}}$ of squared displacement at most $4w_i+o(1)$. This gives $2\gamma d\Le4w_i+o(1)$.

\noindent\textup{(5)}\enspace \emph{Central cover.} Pull the representation in Lemma~\ref{lem:45-central-cover} back to the external product of its quasisimple groups $M_i$. Take its irreducible summands $E$ with multiplicities and weights $n_E=\dim E$. Assign $E$ to $i$ if $M_i$ acts nontrivially there. For $1\ne y\in M_i$, Lemma~\ref{lem:45-unitary-correction} gives
\[
 4w_i\Ge\norm{\omega(y)-I}_2^2
            \Ge 2\gamma d-O(dX^{-1000}).
\]
Each summand is a tensor product of irreducibles. Indeed, the other groups preserve the isotypic spaces of the first, so only one type occurs. Its multiplicity space is simple for the others by Schur's lemma and irreducibility. Repeat on that space. Each nontrivial tensor factor for $M_i$ has dimension $m_i\Ge2$ by perfectness. Its endomorphism space gives a nontrivial representation of $T_i$ of degree $m_i^2$, since the center acts by scalars and a perfect group cannot act nontrivially by scalars alone. Thus the first bound at $E$ follows from $\sum_i\log^2 m_i\Le\log^2 n_E$.

Multiply the first bound of \eqref{eq:9-weights} by $n_E$, sum the three lists and use the second bound. This gives
\[
 \gamma d\sum_i\log|T_i|\ll\sum_E n_E\log^2(2n_E)
                         \Le 3d\log^2(2d).
\]
This proves the required estimate for the reduced product.
\end{proof}
\chapter{Ranks and information in a commuting set}\label{sec:commuting}
There are two useful ways to bound the size of a commuting set in a local model. If the matrix coefficients of its differences are small, diagonal approximation gives almost orthogonal vectors in a space of controlled dimension. If a uniformly chosen element can be recovered from observations, the mutual information bounds the logarithm of the number of possibilities up to a loss determined by the error probability. We give the estimates for these two arguments.

\section{The Gram matrix of a commuting set}\label{sec:91}
\begin{lemma}\label{lem:9-1-vectors}
Let $d\Ge1$ be an integer and $0\Le z\Le1/4$. Suppose $m\Ge1$ complex unit vectors span a space of dimension at most $d$ and their distinct pairs have inner products of absolute value at most $z$. Then
\[
 \log m\ll(1+dz^2)\log(2d).
\]
\end{lemma}
\begin{proof}
Take $l=\max(1,\lceil20dz^2\rceil)$ and put $N=\binom{d+l-1}{l}$. The Gram matrix of the $l$-fold tensor powers has rank at most $N$ since these tensors are symmetric. It has trace $m$ and squared Hilbert--Schmidt norm at most $m+m^2z^{2l}$. Cauchy--Schwarz on its eigenvalues and the binomial estimate give
\[
 \frac1m+z^{2l}\Ge\frac1N,\qquad
 N z^{2l}\Le\biggl(\frac{e(d+l)z^2}{l}\biggr)^l
            \Le(e/20+e/16)^l<1/2.
\]
Hence $m\Le2N$. Now $\log(2N)\ll l\log(2d)$, as claimed.
\end{proof}

\begin{corollary}\label{cor:91-gram}
Let $A$ be a nonempty pairwise commuting subset of a group. For sufficiently large $D$ take a local unitary model of dimension $d\Le D^4$ and error $\delta\Le D^{-100}$ on a domain containing $A\cup A^2\cup A^{-1}A$. If a state $\omega$ and $0\Le u\Le1/5$ satisfy
\[
 |\operatorname{tr}(\omega\pi(x^{-1}y))|\Le u
            \qquad(x,y\in A,\ x\ne y),
\]
then $\log |A|\ll(1+du^2)\log(2d)$.
\end{corollary}
\begin{proof}
Take diagonal approximations $D_x$ of error $D^{-25}$ from Lemma~\ref{lem:42-diagonal-approximation}. The matrices $D_x\omega^{1/2}$ are Hilbert--Schmidt unit vectors spanning a space of dimension at most $d$, since right multiplication is linear on the diagonal matrices. For distinct $x,y\in A$, cyclicity of the trace gives
\[
 \begin{aligned}
 |\langle D_x\omega^{1/2},D_y\omega^{1/2}\rangle|
 &=|\operatorname{tr}(\omega D_x^*D_y)|\\
 &\Le |\operatorname{tr}(\omega\pi(x^{-1}y))|+2D^{-25}+\delta.
 \end{aligned}
\]
Indeed $\norm{D_x^*D_y-\pi(x^{-1}y)}\Le 2D^{-25}+\delta$ and $\omega$ has trace norm one. Thus the modulus is at most $z=u+2D^{-25}+\delta\Le1/4$.

Apply Lemma~\ref{lem:9-1-vectors} and use $dz^2\ll du^2+1$ since $d\Le D^4$.
\end{proof}

\section{Information in noisy observations}\label{sec:93}
Keep the entropy convention of Definition~\ref{def:20-1-information}. We observe a finite hidden variable through a real vector with Gaussian noise. If the means are separated, a little noise hardly affects recovery. An upper bound on their mean squared distance from a fixed point then bounds the information available for recovery.

\leavevmode\phantomsection\label{def:93-information}%
For finite random variables $U,O,Z$, put
\[
 \mathsf I(U;O\mid Z)=\mathsf H(U\mid Z)-\mathsf H(U\mid O,Z),
\]
where we average conditional entropies over the conditioning variables. For constant $Z$ this is $\mathsf I(U;O)$.

More generally for observations with densities we use the conditional expectation, averaged over $Z$, of the log ratio of the joint conditional density to the product of the conditional marginals. Here densities use counting or Lebesgue measure as appropriate. This agrees with the preceding definition for finite $U$ by Bayes' rule. We use this ratio only for pairs admitting such densities, in particular nondegenerate Gaussian observations and their finite mixtures.

\begin{lemma}\label{lem:93-calculus}
Conditional mutual information is symmetric, nonnegative, vanishes under conditional independence, and obeys
\begin{equation}\label{eq:10-chain}
 \mathsf I(A;B,C\mid Z)=
 \mathsf I(A;B\mid Z)+\mathsf I(A;C\mid B,Z).
\end{equation}
For finite $U$ with at most $N$ values it lies between zero and $\mathsf H(U\mid Z)\Le\log N$ when one variable is $U$. If a function of $O,Z$ estimates $U$ with error probability $p$, then
\[
 \mathsf H(U\mid O,Z)\Le\log 2+p\log N.
\]
\end{lemma}
\begin{proof}
For densities $p_1,p_2$ the relative entropy $\int p_1\log(p_1/p_2)$ is nonnegative by $-\log t\Ge1-t$, with the value $+\infty$ allowed in the absence of absolute continuity. The negative part is integrable since $p_1\log(p_2/p_1)\Le p_2/\mathrm e$ wherever $p_1<p_2$. Applying this to the joint density and product of marginals gives nonnegativity. Symmetry and vanishing under independence follow directly. Factoring conditional densities proves the chain rule by addition of logarithms. The finite entropy upper bound follows by comparison to the uniform law.

For finite variables, factoring joint probabilities likewise gives the entropy chain rule
\[
 \mathsf H(U,V\mid Z)=\mathsf H(V\mid Z)+\mathsf H(U\mid V,Z).
\]
Adjoin the indicator of an incorrect estimate to $U$ and apply this rule conditional on $O,Z$. The indicator costs at most $\log2$ and only on error can further entropy remain, at most $\log N$ there.
\end{proof}

\begin{lemma}\label{lem:93-Gaussian}
Let a pair $(U,Y)$ of finite random variables determine a vector $a(U,Y)$ in a real Euclidean space. Observe $O=a(U,Y)+\lambda G$, with $G$ an independent standard Gaussian vector in the same space and $\lambda>0$. Any reference vector $b(Y)$ gives
\[
 \mathsf I(U;O\mid Y)\Le
          \frac{\mathbb E\norm{a(U,Y)-b(Y)}^2}{2\lambda^2}.
\]
Given $Y=y$, take as candidates the possible values of $U$ under this conditioning. If the means of distinct candidates are separated by distance at least $s>0$, the nearest mean estimate among at most $N$ candidates has error probability at most $N\exp(-s^2/(8\lambda^2))$.
\end{lemma}
\begin{proof}
For fixed $u,y$ the relative entropy from the conditional observation law to the Gaussian with mean $b(y)$ and covariance $\lambda^2 I$ is $\norm{a(u,y)-b(y)}^2/(2\lambda^2)$, by expanding the squares in the log densities. Write $p_{u,y}$ for the conditional density, $p_y$ for the density given $Y=y$ and $q_y$ for the Gaussian reference density. Then
\[
 \log\frac{p_{u,y}}{q_y}=\log\frac{p_{u,y}}{p_y}+\log\frac{p_y}{q_y}.
\] Averaging gives the claimed mutual information plus a nonnegative relative entropy by Lemma~\ref{lem:93-calculus}.

A competitor at distance $t$ can be at least as close as the true mean only if a standard real Gaussian along the difference is at least $t/(2\lambda)$. A standard real Gaussian $g$ satisfies $\mathbb E e^{ug}=e^{u^2/2}$ by completing the square. Markov's inequality gives $\Pr(g\Ge u)\Le e^{-u^2/2}$ for $u>0$. Sum the bound over competitors.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Ranks, support and moments}\label{part:ranks}
\chapter{Compression of small ranks}\label{sec:rank}
Suppose each element of a set acts by a matrix differing from the identity in rank at most $p$. For a product of $M$ conjugates, subadditivity bounds the rank after subtracting the identity by $Mp$. We seek a bound independent of this multiplier after taking differences from a large subset.

We will find subspaces $W\Le B\Le V$ for which the difference matrices minus the identity have small rank as maps from $B$ to $V/W$. The two end dimensions $\dim W$ and $\operatorname{codim}B$ will enter the estimate only once, however many factors occur. A short word may move both spaces, so we also bound the rank error in multiplication on the quotient.

\section{Slopes of a random subspace}\label{sec:101}
We work over an arbitrary field. The spaces are finite dimensional and all laws on subspaces have finite support. We need to control intersections with a test space that can be chosen after drawing a sample. A flag built from expected intersections gives an estimate uniform in that choice.

\leavevmode\phantomsection\label{def:101-distance}%
Write $A^\circ\Le V^*$ for the annihilator of $A\Le V$, and identify the double dual with $V$. For $A,B\Le V$ put
\[
 \delta(A,B)=\dim A+\dim B-2\dim(A\cap B).
\]

\begin{lemma}\label{lem:101-distance-rules}
The function $\delta$ is a metric preserved by invertible linear maps and passage to annihilators. For subspaces of $V$ we have
\[
 \delta(A+B,A'+B')\Le\delta(A,A')+\delta(B,B'),\qquad
 \dim(E\cap A)-\dim(E\cap B)\Le\dim A-\dim(A\cap B).
\]
\end{lemma}

\begin{proof}
The triangle inequality follows from
\[
 \dim(A\cap C)\Ge\dim(A\cap B\cap C)\Ge\dim(A\cap B)+\dim(B\cap C)-\dim B.
\]
The other metric properties and the two invariances follow from the dimension formula and $A^\circ\cap B^\circ=(A+B)^\circ$. Modulo $A'+B'$ the dimension of $A+B$ is at most the sum of the dimensions of $A$ modulo $A'$ and $B$ modulo $B'$. Add the inequality with primes interchanged. For the last bound map $E\cap A$ into $A/(A\cap B)$.
\end{proof}

\begin{definition}\label{def:101-slopes}
For finitely many $C_i\Le V$ with weights $c_i\Ge0$ put $f(E)=\sum_i c_i\dim(E\cap C_i)$. Starting at $V_0=0$, choose $V_j$ strictly containing $V_{j-1}$ to maximize
\[
 \frac{f(V_j)-f(V_{j-1})}{\dim V_j-\dim V_{j-1}}.
\]
Among maximizers take one of largest dimension. The dimensions in the choice take only finitely many values. Stop at $V$ and refine to a complete flag $\mathcal F=(F_i)_{0\Le i\Le n}$ with $\dim F_i=i$ and $n=\dim V$. Give each step from $V_{j-1}$ to $V_j$ weight equal to the corresponding maximum. We call $\mathcal F$ a slope flag and its weights $\lambda_i$ the slopes of $f$.

For any complete flag $\mathcal A=(A_i)$ with nonincreasing weights $u_i\Ge0$ write
\[
 J_{\mathcal A}(E)=\{i:\dim(E\cap A_i)>\dim(E\cap A_{i-1})\},\qquad
 \mathcal A[t]=A_{\#\{i:u_i\Ge t\}}.
\]
\end{definition}

\begin{lemma}\label{lem:101-slope-bound}
The slopes decrease weakly and lie in $[0,\sum_i c_i]$. For $E\Le V$,
\[
 f(E)\Le\sum_{i\in J_{\mathcal F}(E)}\lambda_i\Le\sum_{i=1}^{\dim E}\lambda_i,
\]
with equality at each $V_j$. For $t>0$, $W=\mathcal F[t]$ and $P_W:V\to V/W$ the quotient map, we have
\[
 \dim W\Le f(V)/t,\qquad \sum_i c_i\dim(D\cap P_W C_i)\Le t\dim D\qquad(D\Le V/W).
\]
\end{lemma}

\begin{proof}
An extension by one dimension raises each intersection dimension by at most one. Before refinement the slopes strictly decrease, since otherwise combining two successive intervals improves the first choice in slope or dimension.

We have $f(A)+f(B)\Le f(A+B)+f(A\cap B)$ by the inclusion $(A\cap C_i)+(B\cap C_i)\Le(A+B)\cap C_i$. Apply this to $E\cap V_j$ and $V_{j-1}$. For the slope $\lambda$ on this interval,
\[
 f(E\cap V_j)-f(E\cap V_{j-1})
 \Le f((E\cap V_j)+V_{j-1})-f(V_{j-1})
 \Le\lambda\big(\dim(E\cap V_j)-\dim(E\cap V_{j-1})\big).
\]
Sum over $j$ and use $|J_{\mathcal F}(E)|=\dim E$. At an endpoint the sum is exact by construction. In particular $\sum_i\lambda_i=f(V)$, giving the dimension bound. The space $W$ is an endpoint. Write $D=E/W$ with $E\Ge W$. Since $D\cap P_W C_i=P_W(E\cap C_i)$, the sum in the quotient is $f(E)-f(W)$. The bound for $E$ counts all the slopes on $W$, with remaining slopes at most $t$.
\end{proof}

\leavevmode\phantomsection\label{def:101-energy}%
For $f(E)=\mathbb E\dim(E\cap C)$ and a test flag $\mathcal A$ with weights in $[0,1]$, put
\[
 I(f)=\sum_i\lambda_i^2,\qquad T(f,\mathcal A)=2\int_0^1 f(\mathcal A[t])\,\D t-\sum_i u_i^2.
\]
The integrand is a step function. For a list of random subspaces, possibly on different spaces, we add the energies $I$ and the test values $T$.

\begin{lemma}\label{lem:101-energy-gap}
For a slope flag $\mathcal F$ we have $I(f)=T(f,\mathcal F)=\max_{\mathcal A}T(f,\mathcal A)$. Let $b_{\mathcal F}(t,\omega)$ count slopes in $[t-\omega,t+\omega]$, with multiplicity. For $0<t<1$ and $\omega>0$,
\[
 \delta(\mathcal F[t],\mathcal A[t])\Le b_{\mathcal F}(t,\omega)+\frac{I(f)-T(f,\mathcal A)}{\omega^2}.
\]
If each label in a finite set specifies a list of subspaces, the sum of their energies attains its minimum on any nonempty compact family of probability laws on the labels.
\end{lemma}

\begin{proof}
Integrating the endpoint equalities of Lemma~\ref{lem:101-slope-bound} gives the equality at $\mathcal F$. Choose a common basis for the two flags by taking in each $F_i\cap A_j$ a basis of a complement to
\[
 (F_{i-1}\cap A_j)+(F_i\cap A_{j-1}).
\]
The vectors with indices at most $i,j$ span $F_i\cap A_j$ by induction on $i+j$. Their number is its dimension, since the dimensions of the complements are mixed differences of $\dim(F_i\cap A_j)$ and telescope in both indices.

Write $v_a,u'_a$ for the weights of basis vector $a$ in the two flags. By Lemma~\ref{lem:101-slope-bound} and integration,
\[
 f(\mathcal A[t])\Le\sum_{a:u'_a\Ge t}v_a,\qquad I(f)-T(f,\mathcal A)\Ge\sum_a(v_a-u'_a)^2.
\]
A basis vector belonging to exactly one threshold space either has $|v_a-t|\Le\omega$ or contributes at least $\omega^2$ to the sum. This proves the bound. The maximum formula makes the energy independent of the choices and lower semicontinuous in the label probabilities, as each test value is continuous and affine.
\end{proof}

\begin{lemma}\label{lem:101-transport}
For two lists of random subspaces $C_i,C_i'$ of $V_i$ let $f_i,f_i'$ be their expected intersection functions. Write $\widetilde f_i$ for that of $g_i C_i$, where $g_i\in\mathrm{GL}(V_i)$. Suppose
\[
 \sum_i I((f_i+f_i')/2)\Ge\sum_i I(f_i)-d,\qquad
 \sum_i\sup_{E\Le V_i}|f_i'(E)-\widetilde f_i(E)|\Le e.
\]
For slope flags $\mathcal F_i$ of $f_i$, $0<t<1$ and $\omega>0$,
\[
 \sum_i\delta(\mathcal F_i[t],g_i\mathcal F_i[t])
 \Le2\sum_i b_{\mathcal F_i}(t,\omega)+\frac{2d+2e}{\omega^2}.
\]
\end{lemma}

\begin{proof}
Take slope flags $\mathcal A_i$ of the equal mixtures. Replacing $f_i'$ by $\widetilde f_i$ changes the total test value on the mixtures by at most $e$. The flags $g_i\mathcal F_i$ have the original slopes for the transformed laws. Hence
\[
 \sum_i\big(I(f_i)-T(f_i,\mathcal A_i)+I(\widetilde f_i)-T(\widetilde f_i,\mathcal A_i)\big)
 =2\sum_i\big(I(f_i)-T((f_i+\widetilde f_i)/2,\mathcal A_i)\big)\Le2d+2e.
\]
Compare both flags to $\mathcal A_i$ by Lemma~\ref{lem:101-energy-gap} and use the triangle inequality.
\end{proof}

\begin{lemma}\label{lem:101-uniform-intersections}
Let $C_1,\ldots,C_l$ be independent random subspaces of $V$, $l\Ge1$, with
\[
 \mathbb E\dim C_i\Le P,\qquad \mathbb E\dim(E\cap C_i)\Le\tfrac18\dim E\qquad(E\Le V).
\]
For $s>0$ the probability that some $E\Le V$ has $\dim E\Ge s$ and $\sum_{i=1}^l\dim(E\cap C_i)\Ge l\dim E/4$ is at most $64(P/s)e^{-l/25}$.
\end{lemma}

\begin{proof}
Put $f_j(E)=\sum_{i=1}^j\dim(E\cap C_i)$. Given the first $j$ samples, let $\mathcal F$ be its slope flag with slopes $\lambda_a=\lambda_a^{(j)}$. Put $b_a=\mathbf 1_{\{a\in J_{\mathcal F}(C_{j+1})\}}$. A jump for $E\cap C_{j+1}$ requires jumps for both spaces. Thus Lemma~\ref{lem:101-slope-bound} gives
\[
 f_{j+1}(E)\Le\sum_{a\in J_{\mathcal F}(E)}(\lambda_a+b_a).
\]
In decreasing order the partial sums of $\lambda_a+b_a$ dominate those of the new slopes. At each new endpoint this follows from the displayed inequality and endpoint equality. Between endpoints use concavity of the sorted partial sums and linearity of the new slope sums. The totals coincide.

Put $\Psi_j=\sum_a(2^{\lambda_a^{(j)}}-1)$. For decreasing $x_a\Ge0$ the sum $\sum_a(x_a-t)_+$ is the maximum of $\sum_{a\Le b}x_a-bt$ over all prefix lengths $b$, including zero. The partial sum comparison therefore applies to these sums and hence to exponential sums, since
\[
 2^x-1=x\log2+\int_0^\infty(x-t)_+(\log2)^2 2^t\,\D t.
\]
Consequently
\[
 \Psi_{j+1}\Le\Psi_j+\sum_a b_a(2^{\lambda_a}-1)+\dim C_{j+1}.
\]
The conditional expectation of $\sum_{a\Le b}b_a=\dim(F_b\cap C_{j+1})$ is at most $b/8$ by independence. Summation by parts with the decreasing weights $2^{\lambda_a}-1$ gives
\[
 \mathbb E\Psi_{j+1}\Le(9/8)\mathbb E\Psi_j+P,\qquad
 \mathbb E\Psi_l\Le8P\big((9/8)^l-1\big),
\]
as $\Psi_0=0$. If $E$ witnesses the event in the statement, the first $\dim E$ slopes average at least $l/4$. Convexity gives $\Psi_l\Ge s(2^{l/4}-1)$. Apply Markov's inequality and use $8/(1-2^{-1/4})<64$ and $(\log2)/4-\log(9/8)>1/25$.
\end{proof}

\section{Nearly invariant subspaces}\label{sec:102}
If $W\Le B$ are invariant, the action on $B/W$ is exact. We first measure how much each subspace moves. That measurement will also control the cost of replacing the middle blocks of the matrices by invertible operators.

\leavevmode\phantomsection\label{def:102-balls}%
For the rest of this chapter let $G$ be any group and let $S$ be a finite symmetric subset containing $1$. Put $B_s=S^{\lfloor s\rfloor}$ for $s\Ge0$, with $S^0=\{1\}$.

\leavevmode\phantomsection\label{def:102-rank-model}%
For $e\Ge0$ we say that matrices $D_g\in\mathrm{GL}(E)$ for $g\in B_U$ have rank error at most $e$ if $D_1=I$ and
\[
 \operatorname{rank}(D_{gh}-D_gD_h)\Le e\qquad(g,h,gh\in B_U).
\]

\leavevmode\phantomsection\label{def:102-rectangle}%
For $T\in\operatorname{End}(V)$ and $A,B\Le V$ write $\partial(T;A,B)=\operatorname{rank}(P_B T|_A)$, with $P_B:V\to V/B$. We need no inclusion between the spaces.

\begin{lemma}\label{lem:102-rectangle-rules}
For $T,T'\in\operatorname{End}(V)$ and $A,B,A',B'\Le V$,
\[
 \begin{aligned}
 |\partial(T;A,B)-\partial(T';A',B')|&\Le\operatorname{rank}(T-T')+\delta(A,A')+\delta(B,B'),\\
 \operatorname{rank} T&\Le\partial(T;A,B)+\operatorname{codim} A+\dim B.
 \end{aligned}
\]
If $T$ is invertible, $\delta(TA,A)=2\partial(T;A,A)$.
\end{lemma}

\begin{proof}
For fixed spaces use subadditivity of rank. Compare both ranks on the common domain $A\cap A'$ modulo $B+B'$. For the first pair this loses at most $\dim A-\dim(A\cap A')$ input dimensions and $\dim B'-\dim(B\cap B')$ output dimensions. Interchange primes for the second pair. Comparing with $V,0$ gives the second bound. The last identity follows from $\dim TA=\dim A$.
\end{proof}

We shall work on several successive quotients. To keep the rank errors small we adjust the subspaces in the original representation before each passage to a quotient.

\begin{lemma}\label{lem:102-improve-movement}
Let $\rho:G\to\mathrm{GL}(V)$ be a representation, $n=\dim V\Ge1$ and $R>0$. Let $W\Le B\Le V$ satisfy
\[
 \delta(\rho(g)W,W)+\delta(\rho(g)B,B)\Le a\qquad(g\in B_R).
\]
For every $0<b\Le n$ there are $W'\Le B'\Le V$ with
\[
 \delta(W',W)+\delta(B',B)\Le24a,\qquad
 \delta(\rho(g)W',W')+\delta(\rho(g)B',B')\Le b\quad\big(g\in B_{R(2+n/b)^{-104}}\big).
\]
\end{lemma}

\begin{proof}
First consider one space $A$ of dimension $p$ moving by at most $a$ on $B_R$. For $0\Le s\Le R$ minimize the energy of a law on $\{\rho(y)A:y\in B_s\}$, with minimum $I_s$ given by Lemma~\ref{lem:101-energy-gap}. Each law has slopes $\lambda_i\in[0,1]$ of sum $p$. Testing with weight one on $A$ and zero elsewhere gives
\[
 p-a\Le2\mathbb E\dim(A\cap\rho(y)A)-p\Le\sum_i\lambda_i^2\Le p,\qquad
 \sum_i\lambda_i(1-\lambda_i)\Le a.
\]
Put $N=2^{26}$ and $h=R/N$. The minima decrease weakly, so some interval $[s,s+h]$ of the partition satisfies $I_s-I_{s+h}\Le a/N$. Take a minimizing law at $s$ and a slope flag $\mathcal F$. For each $g\in B_h$ the equal mixture with its translate by $\rho(g)$ is admissible at $s+h$.

Put $\omega=2^{-10}$. At most $16a/3$ slopes lie in $[1/4,3/4]$. Averaging over $t\in[1/3,2/3]$ gives a single $t$ with $b_{\mathcal F}(t,\omega)\Le32\omega a$, since each slope contributes on a set of length at most $2\omega$. For $A'=\mathcal F[t]$, Lemma~\ref{lem:101-transport} with $d=a/N$ and $e=0$ gives
\[
 \delta(A',\rho(g)A')\Le64\omega a+2a/(N\omega^2)\Le a/2\qquad(g\in B_h).
\]
By endpoint equality in Lemma~\ref{lem:101-slope-bound},
\[
 \mathbb E\delta(A',\rho(y)A)=\sum_i|\mathbf 1_{\{\lambda_i\Ge t\}}-\lambda_i|
 \Le3\sum_i\lambda_i(1-\lambda_i)\Le3a,
\]
so $\delta(A',A)\Le4a$.

Apply this operation separately to $W,B$ starting at $a_0=\min(a,n)$, since $\delta$ never exceeds $n$. Stop when the bound is at most $b/3$. Each space changes by total distance at most $8a$. The number $l$ of halvings is zero for $a_0\Le b/3$ and otherwise $\lceil\log_2(3a_0/b)\rceil$. In particular
\[
 N^l\Le(6n/b)^{26}\Le(2+n/b)^{104}.
\]
Write $\widehat W,\widehat B$ for the results and set $W'=\widehat W$, $B'=\widehat B+\widehat W$. As $W+B=B$, Lemma~\ref{lem:101-distance-rules} bounds $\delta(B',B)$ by $16a$ and the movement of $B'$ on the smaller ball by $2b/3$.
\end{proof}

\begin{lemma}\label{lem:102-middle-model}
Let $\rho:G\to\mathrm{GL}(V)$ be a representation and $W\Le B\Le V$ with
\[
 \delta(\rho(g)W,W)+\delta(\rho(g)B,B)\Le b\qquad(g\in B_U).
\]
On $E=B/W$ there are matrices $D_g$ of rank error at most $3b$ for $g\in B_U$ satisfying
\[
 \big|\operatorname{rank}(D_g-I)-\partial(\rho(g)-I;B,W)\big|\Le b.
\]
For $A\Le F\Le E$ let $A^+,F^+$ be the full preimages in $B$. Then
\[
 \begin{gathered}
 \delta(\rho(g)A^+,A^+)\Le\delta(D_g A,A)+2b,\qquad
 \delta(\rho(g)F^+,F^+)\Le\delta(D_g F,F)+2b,\\
 \partial(\rho(g)-I;F^+,A^+)\Le\partial(D_g-I;F,A)+b.
 \end{gathered}
\]
\end{lemma}

\begin{proof}
Split $V=W\oplus E\oplus Q$ with $B=W\oplus E$. Delete the strictly lower blocks of $\rho(g)$. The part of the $W$ column outside $W$ has rank $\delta(\rho(g)W,W)/2$ and the block from $E$ to $Q$ has rank at most $\delta(\rho(g)B,B)/2$. Thus the resulting matrix differs from an invertible one by rank at most $b/2$ and has nullity at most $b/2$.

The middle block has no larger nullity. The preimage in $B$ of its kernel maps into $W$ and has dimension $\dim W$ plus that nullity. Map the kernel isomorphically onto a complement of the image, leaving the map on a complementary domain unchanged. Call the resulting invertible block $D_g$ and the full matrix $T_g$. Then $\operatorname{rank}(T_g-\rho(g))\Le b$, with no change at $1$. For $g,h,gh\in B_U$, comparison through $\rho(gh)$ and $\rho(g)T_h$ gives $\operatorname{rank}(T_{gh}-T_gT_h)\Le3b$. Take middle blocks.

Since $T_g$ preserves $W$ and $B$ and induces $D_g$ on $E$,
\[
 \begin{gathered}
 \partial(T_g-I;B,W)=\operatorname{rank}(D_g-I),\qquad
 \partial(T_g-I;F^+,A^+)=\partial(D_g-I;F,A),\\
 \partial(T_g;A^+,A^+)=\partial(D_g;A,A).
 \end{gathered}
\]
The last holds for $F$ too. Replace $T_g$ by $\rho(g)$ and apply Lemma~\ref{lem:102-rectangle-rules} to the invertible maps $\rho(g)$ and $D_g$.
\end{proof}

\section{Sampling products of conjugates}\label{sec:103}
We apply the intersection estimates of Section~\ref{sec:101} to the images and row spaces of matrices minus the identity. Sampling products of conjugates will provide a pair of subspaces that move little under short words.

\leavevmode\phantomsection\label{def:103-products}%
For $Y,A\subseteq G$ write $Y^A=\{gyg^{-1}:g\in A,\ y\in Y\}$. For an integer $q\Ge1$ put
\[
 \mathcal A_{q,R}=\big(\{1\}\cup Y^{B_R}\cup(Y^{-1})^{B_R}\big)^q.
\]
We count group elements, even when they give the same matrix. For a map of vector spaces its row space is the image of the dual map.

\begin{lemma}\label{lem:103-sample-law}
Let $D_g$ act on $E$ with rank error at most $e$ on $B_U$, and take $n\Ge\max(1,\dim E)$. Suppose $\varnothing\ne Y\subseteq B_{t/10}$, $t>0$ and $\operatorname{rank}(D_y-I)\Le p$ for $y\in Y$. For an integer $L\Ge1$ put
\[
 \begin{gathered}
 R_0=U/(10(L+1))\Ge4Lt,\qquad \omega=(Lt/R_0+e/n)^{1/3},\qquad P=(L+1)(p+6e),\\
 R(q)=R_0+(q-1)R_0/L,\qquad F_q=\log|\mathcal A_{q,R(q)}|\qquad(1\Le q\Le L+1).
 \end{gathered}
\]
There are $1\Le q\Le L$, a law $\mu$ on $\mathcal A_{q,R(q+1)}$ and $W,A\Le E$ satisfying
\[
 \begin{gathered}
 F_{q+1}-F_q\Le(\log|B_U|)/L,\qquad \max_y\mu(y)\Le \exp(-F_q),\\
 \operatorname{rank}(D_y-I)\Le P\quad(y\in\operatorname{supp}\mu),\qquad
 \dim W,\ \operatorname{codim} A\Le16P,\\
 \delta(D_g W,W)+\delta(D_g A,A)\Le140n\omega\qquad(g\in B_t).
 \end{gathered}
\]
For $y$ of law $\mu$ let $C_y=P_W\operatorname{im}(D_y-I)$ and $Z_y=\operatorname{row}(D_y-I)|_A$. Then
\[
 \mathbb E\dim(J\cap C_y)\Le\tfrac18\dim J,\qquad \mathbb E\dim(J'\cap Z_y)\Le\tfrac18\dim J'
 \qquad(J\Le E/W,\ J'\Le A^*).
\]
\end{lemma}

\begin{proof}
Each product of at most $L+1$ factors with conjugators in $B_{2R_0}$ has length at most $(L+1)(4R_0+t/10)\Le U/2$, as do its intermediate words. Since the sets defining $F_q$ are nested, summing their log size increments gives a $q$ as required. For $R(q)\Le R\Le R(q+1)$ we have $Y\mathcal A_{q,R}\subseteq\mathcal A_{q+1,R(q+1)}$.

Multiplication by $D_g^{-1}$ gives $\operatorname{rank}(D_{g^{-1}}-D_g^{-1})\Le e$. Two multiplications and an inversion give
\[
 \operatorname{rank}(D_{gyg^{-1}}-D_gD_yD_g^{-1})\Le3e,
\]
whenever the words used lie in $B_U$. Rank after subtracting the identity is invariant under inversion and conjugation and subadditive under products. A conjugated factor, allowing an inverse letter, thus costs at most $p+4e$. Joining $q$ factors costs at most $(q-1)e$ more, giving the bound $P$.

On $\mathcal A_{q,R}$ consider $C_y^0=\operatorname{im}(D_y-I)$ and $Z_y^0=\operatorname{row}(D_y-I)$. Minimize the sum of their energies over laws with masses at most $\exp(-F_q)$. The uniform law at $R(q)$ is feasible throughout. By Lemma~\ref{lem:101-energy-gap} a minimum $I_R$ exists. It decreases weakly with $R$ and lies in $[0,2n]$. Between $R(q)$ and $R(q+1)$ fit at least $R_0/(2Lt)$ intervals of length $t$ with disjoint interiors. Choose $[R,R+t]$ with
\[
 I_R-I_{R+t}\Le4nLt/R_0.
\]
Take a minimizing law $\mu$ at $R$, with slope flags $\mathcal F,\mathcal G$ for the two spaces.

For $g\in B_t$ conjugation injects the labels into $\mathcal A_{q,R+t}$. The equal mixture with the conjugated law is feasible there. The conjugation estimate applies since $U/2+2t\Le U$. For two matrices differing by rank at most $3e$, either image has dimension at most $3e$ modulo the other, and likewise for rows. By Lemma~\ref{lem:101-distance-rules} the intersection functions for the conjugated labels thus differ from those of $D_g C_y^0$ and $D_g^{-\mathsf T} Z_y^0$ by at most $3e$ each, uniformly in the test space. Here $D_g^{-\mathsf T}$ is the dual of the inverse.

Choose $\beta\in[1/16,1/8]$ with at most $64n\omega$ slopes of the two flags in $[\beta-\omega,\beta+\omega]$. This follows by averaging, since each of at most $2n$ slopes contributes on an interval of length at most $2\omega$. For $W=\mathcal F[\beta]$ and $A=\mathcal G[\beta]^\circ$, Lemma~\ref{lem:101-transport} and invariance under annihilators give
\[
 \delta(D_g W,W)+\delta(D_g A,A)\Le128n\omega+\frac{8nLt/R_0+12e}{\omega^2}\Le140n\omega.
\]
This $\beta$ is independent of $g$. Lemma~\ref{lem:101-slope-bound} bounds the two threshold dimensions by $16P$ and gives the intersection estimates on the quotients, as $\beta\Le1/8$. Restriction identifies $E^*/\mathcal G[\beta]$ with $A^*$.
\end{proof}

\begin{lemma}\label{lem:103-two-spaces}
Let $Q:A\to F$ be a sum $Q_1+Q_2+Q_3$ with $\operatorname{im}Q_1\Le C\Le F$, $\operatorname{row}Q_2\Le Z\Le A^*$ and $\operatorname{rank}Q_3\Le b$. Then
\[
 \operatorname{rank}Q\Le\dim(\operatorname{im}Q\cap C)+\dim(\operatorname{row}Q\cap Z)+b.
\]
\end{lemma}

\begin{proof}
Restriction to $Z^\circ$ discards precisely $\dim(\operatorname{row}Q\cap Z)$ row dimensions. On this space $Q_2$ vanishes, so the image modulo $C$ has dimension at most $b$. The part in $C$ lies in $\operatorname{im}Q\cap C$.
\end{proof}

\begin{lemma}\label{lem:103-sample-step}
In Lemma~\ref{lem:103-sample-law} suppose $j\Ge0$ is an integer, $u>0$, $\omega\Le1$ and $n\omega\Le u/10^4$. There are $W\Le F\Le E$ and $\varnothing\ne T\subseteq Y$ with $\dim W,\operatorname{codim}F\Le16P$ and
\[
 \begin{gathered}
 \delta(D_g W,W)+\delta(D_g F,F)\Le280n\omega\quad(g\in B_t),\qquad
 \partial(D_d-I;F,W)\Le u/4\quad(d\in T^{-1}T),\\
 \log|T|\Ge\log|Y|-2^{-j-4}-513\,\frac{j+1+\log(2+P/u)}{L}\log|B_U|.
 \end{gathered}
\]
\end{lemma}

\begin{proof}
Use $\mu,q,W,A$ from Lemma~\ref{lem:103-sample-law}. Take $l=\lceil512(j+1+\log(2+P/u))\rceil$ independent samples $y_i$. Call the tuple good if
\[
 \sum_{i=1}^l\dim(J\cap C_{y_i})\Le l\dim J/4\qquad(J\Le E/W,\ \dim J\Ge u/8),
\]
and the same holds in $A^*$ for $Z_{y_i}$. Applying Lemma~\ref{lem:101-uniform-intersections} to both spaces bounds the failure probability by
\[
 1024(P/u)\exp(-l/25)\Le 2^{-j-5},
\]
since $512/25>20$ and $x(2+x)^{-20}\Le1$ for $x\Ge0$. Each tuple has mass at most $\exp(-lF_q)$. Thus at least $(1-2^{-j-5})\exp(lF_q)$ tuples in the support are good.

For each $v\in Y$ and good tuple record $(vy_1,\ldots,vy_l)$. Every entry lies in $\mathcal A_{q+1,R(q+1)}$, giving at most $\exp(lF_{q+1})$ records. The record and $v$ determine the tuple. A largest fiber therefore supplies distinct $v$ forming a set $T$ with
\[
 \log|T|\Ge\log|Y|+\log(1-2^{-j-5})-l(F_{q+1}-F_q).
\]
Use $\log(1-z)\Ge-2z$ for $0\Le z\Le1/2$ and $l\Le513(j+1+\log(2+P/u))$.

For $v,v'\in T$ with tuples $(y_i),(y_i')$, put $d=(v')^{-1}v$. Then $dy_i=y_i'$ and $D_d$ differs from $D_{y_i'}D_{y_i}^{-1}$ by rank at most $e$. Indeed $d\in B_{t/5}$ and all entries lie in $B_{U/2}$. Put $Q=P_W(D_d-I)|_A$. In
\[
 D_{y_i'}D_{y_i}^{-1}-I=(D_{y_i'}-I)D_{y_i}^{-1}+(D_{y_i}^{-1}-I),
\]
the first term has image in $C_{y_i'}$ after projection and the second has rows in $Z_{y_i}$ after restriction, since $D_{y_i}^{-1}-I=-D_{y_i}^{-1}(D_{y_i}-I)$. Lemma~\ref{lem:103-two-spaces} gives
\[
 \operatorname{rank}Q\Le\dim(\operatorname{im}Q\cap C_{y_i'})+\dim(\operatorname{row}Q\cap Z_{y_i})+e.
\]
If the rank is at least $u/8$, averaging bounds it by half itself plus $e$ since both tuples are good. In all cases $\operatorname{rank}Q\Le u/8+2e$.

Take $F=A+W$. Lemma~\ref{lem:101-distance-rules} gives the movement bound. The extra domain $W$ contributes at most $\delta(D_dW,W)/2$ modulo $W$. Since $e\Le n\omega^3\Le n\omega$, we obtain $\partial(D_d-I;F,W)\Le u/8+2e+70n\omega\Le u/4$ simultaneously for all pairs.
\end{proof}

\section{Successive quotients}\label{sec:104}
The sampling argument changes the subspaces and the available radius at the same time. We choose the parameters so that the sum of the changes in the two end dimensions is small. Before each further restriction to a quotient we improve the movement bound back on the original space.

\leavevmode\phantomsection\label{def:104-schedule}%
For an integer $n\Ge1$ and a sufficiently large real $X'$ put $K=\log X'$. Suppose
\begin{equation}\label{eq:rank-parameters}
 nK^{-10}\Le p<r\Le n,\qquad p/r<10^{-12},\qquad \log M\Ge(\log K)^5,\qquad U\Ge vM^{20000},\qquad v\Ge1.
\end{equation}
Define the successive relative rank bounds by
\begin{equation}\label{eq:11-decrease}
 \tau=\frac r{100n},\qquad \varepsilon=M^{-3},\qquad z_0=\frac pn,\qquad a=\frac{z_0}{\tau},\qquad
 z_{j+1}=\max\{\varepsilon,z_j^2/\tau\}.
\end{equation}
Stop at the first $J$ with $z_J=\varepsilon$. Put $b_J=n\varepsilon^9$, $U_0=U$ and for $0\Le j<J$ take
\begin{equation}\label{eq:11-lengths}
 L_j=\biggl\lfloor\frac{\tau}{10^5(j+1)^2z_j}\biggr\rfloor,\qquad b_j=nz_{j+1}^9,\qquad
 t_j=U_j z_{j+1}^{12},\qquad U_{j+1}=t_j(2+n/b_{j+1})^{-104}.
\end{equation}

\begin{lemma}\label{lem:104-budget}
The iteration stops at $1\Le J<\infty$ and satisfies the following bounds.
\begin{enumerate}
\item For $j<J$ we have $z_j=\tau a^{2^j}$, $z_{j+1}<z_j$ and
\[
 2\Le\frac{\tau}{2\cdot10^5(j+1)^2z_j}\Le L_j\Le1/z_{j+1}.
\]
\item We have $U_J\Ge vM^4$. For $j<J$ we have $t_j\Ge20v$ and $U_j/(10(L_j+1))\Ge4L_j t_j$.
\item The dimension loss satisfies $\sum_{j<J}(48L_j z_j+21000z_{j+1}^3)\Le\tau$.
\item The counting coefficients satisfy
\[
 513\sum_{j<J}\frac{j+1+\log(2+3\tau/z_{j+1})}{L_j}
 \Le10^{11}\frac p r\log\biggl(\frac{\mathrm e r}{p}\biggr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} We have $a=100p/r<10^{-10}$, $\tau\Le1/100$ and $\varepsilon<K^{-10}\Le z_0<10^{-12}$. By \eqref{eq:11-decrease} each update before the last squares $z_j/\tau$, which gives the formula and finite stopping. The successive ratios of $(j+1)^2a^{2^j}$ are at most $4a$. Thus the floor in \eqref{eq:11-lengths} acts on a number at least $1/(10^5a)>10^5$, losing at most a factor of two. The upper bound follows from $z_j\Ge z_{j+1}$.

\noindent\textup{(2)} Put $A=\log M$. Since $z_{J-1}>\varepsilon$,
\[
 2^{J-1}\log(1/a)<\log(\tau/\varepsilon)\Le3A,\qquad J\Le1+\log_2(3A).
\]
Also $J\log(1/\tau)\Le A$ for large $X'$, as $\tau>K^{-10}$ and $\log K\Le A^{1/5}$. Thus
\[
 \sum_{j=0}^J\log(1/z_j)=J\log(1/\tau)+(2^J-1)\log(1/a)+3A\Le10A.
\]
In $b_1,\ldots,b_J$ the last scale $n\varepsilon^9$ occurs at most twice, all others at most once. Thus $2+x\Le3x$ for $x\Ge1$ gives
\[
 \sum_{j<J}\log(2+n/b_{j+1})\Le J\log3+9(10A+3A)\Le118A,\qquad
 \log(U/U_J)\Le120A+104\cdot118A<13000A.
\]
This leaves $t_j\Ge U_J\Ge vM^4\Ge20v$. Also $10L_j(L_j+1)t_j/U_j\Le20z_{j+1}^{10}<1/4$.

\noindent\textup{(3)} We have $\sum_{j<J} L_j z_j\Le2\tau/10^5$ by summing inverse squares. Also
\[
 \sum_{j<J}z_{j+1}^3\Le\tau^3\sum_{j\Ge0}a^{3\cdot2^j}\Le2\tau^3a^3.
\]
The total is at most $96\tau/10^5+42000\tau^3a^3\Le\tau$.

\noindent\textup{(4)} Even at the last step $z_{j+1}\Ge z_j^2/\tau$, so
\[
 j+1+\log(2+3\tau/z_{j+1})\Le j+1+\log5+2^{j+1}\log(1/a)\Le4\cdot2^j\log(\mathrm e/a).
\]
The successive ratios of $(j+1)^2 2^j a^{2^j}$ are at most $8a$, giving sum at most $2a$. Part~(1) now bounds the left side by $513\cdot2\cdot10^5\cdot4\cdot2a\log(\mathrm e/a)$. Substitute $a=100p/r$.
\end{proof}

\begin{lemma}\label{lem:104-terminal-flag}
Under \eqref{eq:rank-parameters} let $\rho:G\to\mathrm{GL}(V)$ be a representation of dimension $n$ and suppose $\varnothing\ne D\subseteq B_v$ with $\operatorname{rank}(\rho(y)-I)\Le p$ for $y\in D$. There are $h\in D'\subseteq D$ and $W\Le B\Le V$ with
\[
 \begin{gathered}
 \dim W,\ \operatorname{codim}B\Le\tau n,\qquad
 \delta(\rho(g)W,W)+\delta(\rho(g)B,B)\Le n\varepsilon^9\quad(g\in B_{U_J}),\\
 \partial(\rho(y)-I;B,W)\Le n\varepsilon\quad(y\in h^{-1}D').
 \end{gathered}
\]
Moreover,
\begin{equation}\label{eq:rank-loss}
 \log|D'|\Ge\log|D|-1-10^{11}\frac p r\log\biggl(\frac{\mathrm e r}{p}\biggr)\log|B_U|.
\end{equation}
\end{lemma}

\begin{proof}
Keep a nonempty $D_j\subseteq D$, a translate $Y_j=h_j^{-1}D_j$ and $W_j\Le B^{(j)}\Le V$ satisfying
\[
 \delta(\rho(g)W_j,W_j)+\delta(\rho(g)B^{(j)},B^{(j)})\Le b_j\quad(g\in B_{U_j}),\qquad
 \partial(\rho(y)-I;B^{(j)},W_j)\Le nz_j\quad(y\in Y_j).
\]
Start with $D_0=D$, $h_0=1$, $W_0=0$, $B^{(0)}=V$. For $j\Ge1$ take $h_j\in D_j$, so $Y_j\subseteq B_{2v}$ throughout. We shall increase the dimension of the first space and the codimension of the second each by at most $48L_j nz_j+21000nz_{j+1}^3$. Part~(3) of Lemma~\ref{lem:104-budget} then keeps both at most $\tau n$.

Fix $j<J$ and abbreviate $z=z_{j+1}$, $L=L_j$. On $E=B^{(j)}/W_j$ take matrices from Lemma~\ref{lem:102-middle-model} at radius $U_j$. The rank error is at most $e=3b_j$, and on $Y_j$ the rank after subtracting the identity is at most $nz_j+b_j$. Apply Lemma~\ref{lem:103-sample-step} with target $u=nz$, radii $U_j,t_j$ and length $L$. The radius conditions and $Y_j\subseteq B_{t_j/10}$ follow from part~(2) of Lemma~\ref{lem:104-budget}. We have
\[
 P=(L+1)(nz_j+19b_j)\Le3Lnz_j\Le3\tau n,\qquad
 \omega^3=10L(L+1)z^{12}+3z^9\Le20z^{10}+3z^9\Le23z^9,
\]
since $2\Le L\Le1/z$ and $b_j=nz^9\Le nz_jz^8$. Thus $\omega\Le3z^3$ and $n\omega\Le u/10^4$.

For the resulting $A\Le F\Le E$ and $\varnothing\ne T\subseteq Y_j$, take
\[
 D_{j+1}=h_jT\subseteq D_j,\qquad h_{j+1}\in D_{j+1},\qquad
 Y_{j+1}=h_{j+1}^{-1}D_{j+1}\subseteq T^{-1}T.
\]
By Lemma~\ref{lem:102-middle-model} the preimages $A^+,F^+$ in $B^{(j)}$ move by at most $280n\omega+4b_j\Le844nz^3$ in total on $B_{t_j}$. On $Y_{j+1}$ the rank from $F^+$ modulo $A^+$ is at most $nz/4+b_j$. Adjust the two spaces in $V$ by Lemma~\ref{lem:102-improve-movement} with target $b_{j+1}$. This gives $W_{j+1}\Le B^{(j+1)}$ with the required movement at $U_{j+1}$. The sum of the two distances from the preimages is at most $24\cdot844nz^3\Le21000nz^3$. Lemma~\ref{lem:102-rectangle-rules} bounds the new rank by
\[
 nz/4+b_j+21000nz^3\Le nz.
\]
The increases in the two end dimensions are each at most $16P+21000nz^3\Le48Lnz_j+21000nz^3$, as required. We need no nesting between successive adjusted flags.

Since $P\Le3\tau n$ and $U_j\Le U$, Lemma~\ref{lem:103-sample-step} gives
\[
 \log|D_j|-\log|D_{j+1}|\Le2^{-j-4}+513\,\frac{j+1+\log(2+3\tau/z_{j+1})}{L_j}\log|B_U|.
\]
Sum and use part~(4) of Lemma~\ref{lem:104-budget}. The additive terms sum to at most $1/8$. At $J$ take $D'=D_J$, $h=h_J$, $W=W_J$ and $B=B^{(J)}$, since $z_J=\varepsilon$ and $b_J=n\varepsilon^9$.
\end{proof}

\section{Products with independent conjugators}\label{sec:105}
The product estimate uses the middle quotient just once. On that quotient each new factor costs a rank bound for a difference and an error for multiplication. Only after forming the entire product do we add the two end dimensions.

\begin{lemma}\label{lem:105-products-on-flag}
Let $\rho:G\to\mathrm{GL}(V)$ be a representation, $W\Le B\Le V$, $\varnothing\ne Y\subseteq B_{2v}$, $v\Ge1$, $M\Ge3$ and $R\Ge vM^4$. Suppose
\[
 \delta(\rho(g)W,W)+\delta(\rho(g)B,B)\Le b\quad(g\in B_R),\qquad
 \partial(\rho(y)-I;B,W)\Le u\quad(y\in Y).
\]
For every product $x$ of at most $\lfloor M\rfloor$ factors $g(y')^{-1}yg^{-1}$ with $g\in B_M$ and $y,y'\in Y$,
\[
 \operatorname{rank}(\rho(x)-I)\Le\dim W+\operatorname{codim}B+b+M(2u+20b).
\]
\end{lemma}

\begin{proof}
The product and its intermediate words have length at most $M(2M+4v)\Le6vM^2\Le vM^4$. On $B/W$ take matrices from Lemma~\ref{lem:102-middle-model} with rank error at most $3b$. For $y\in Y$ we have $\operatorname{rank}(D_y-I)\Le u+b$. An inversion costs at most $3b$ in rank error, so $D_{(y')^{-1}y}$ differs from $D_{y'}^{-1}D_y$ by rank at most $6b$. The latter differs from the identity by rank at most $2(u+b)$. Conjugation costs at most another $9b$ for two multiplications and one inversion. Each factor thus contributes at most $2u+17b$, with at most $3b$ more per factor for multiplication. This gives $\operatorname{rank}(D_x-I)\Le M(2u+20b)$. Transfer back by Lemma~\ref{lem:102-middle-model} and restore the discarded dimensions by Lemma~\ref{lem:102-rectangle-rules}.
\end{proof}

\begin{lemma}\label{lem:105-rank-compression}
Let $\rho:G\to\mathrm{GL}(V)$ be a representation of dimension $n\Ge1$ over any field. Assume \eqref{eq:rank-parameters} with $X'\Ge n$. If $\varnothing\ne D\subseteq B_v$ and $\operatorname{rank}(\rho(y)-I)\Le p$ for $y\in D$, some nonempty $D'\subseteq D$ satisfies \eqref{eq:rank-loss} and
\[
 \operatorname{rank}(\rho(x)-I)\Le r\qquad\Bigl(x\in\bigl(((D')^{-1}D')^{B_M}\bigr)^{\lfloor M\rfloor}\Bigr).
\]
The conjugators can be chosen independently. The identity in $(D')^{-1}D'$ allows us to pad shorter products. We require neither irreducibility nor faithfulness.
\end{lemma}

\begin{proof}
Take $D',h,W,B$ from Lemma~\ref{lem:104-terminal-flag}. Then $Y=h^{-1}D'\subseteq B_{2v}$ and $Y^{-1}Y=(D')^{-1}D'$. Apply Lemma~\ref{lem:105-products-on-flag} at $U_J\Ge vM^4$ with $u=n\varepsilon$, $b=n\varepsilon^9$. The resulting rank is at most
\[
 2\tau n+nM^{-27}+2nM^{-2}+20nM^{-26}\Le r/50+23nM^{-2}\Le r,
\]
since $r\Ge nK^{-10}$ and $M^{-2}K^{10}=o(1)$. The two end dimensions enter only once.
\end{proof}
\chapter{Small support and simple sections}\label{sec:small-support}
How many elements of small support can a word ball contain? We first count elements that are separated in projective rank. A covering argument gives the count without separation, and a trace gap then gives a lower bound on the support of every nonidentity element in a smaller ball.

For later use we also make two comparisons with the natural action. Given a rank bound on products, we find a flag $W\Le U$ such that each generator minus the identity has small rank from $U$ to $V/W$. The space $W$ and the annihilator of $U$ are contained in sums of images and row spaces, respectively, of a short list of products minus the identity. A simple section of a subgroup, if large, has its own natural action. We compare its dimension with the dimensions of the subspaces on which the subgroup acts.

\section{Counting separated elements}\label{sec:111}
A product of independently conjugated letters can encode several letters at once. To recover the first place where two inputs differ, we compare the ranks of their suffix products. The uniform intersection bound controls the suffixes on both the natural and the dual space.

\leavevmode\phantomsection\label{hyp:111-single}%
Use the natural action and word balls of Section~\ref{sec:31}. Write $T$ for the simple group, $V$ for its natural module over the full scalar field and $N$ for the dimension. Write $p(x)$ for the \hyperref[def:13-support]{projective support}. Thus
\[
 B_s=S^{\lfloor s\rfloor},\qquad H(s)=\log |B_s|,
 \qquad t_0=40(2N^2+1)N^2,
\]
where $S$ is a symmetric generating set containing the identity. When $p(x)<N/2$, the normalized representative of $x$ is the unique scalar multiple $Y$ of a lift with $\operatorname{rank}(Y-I)=p(x)$. It exists over the scalar field because the unique eigenvalue of geometric multiplicity greater than $N/2$ is fixed by Frobenius.

\begin{lemma}\label{lem:111-rank-difference}
Let $A,B$ be two linear maps with common domain and codomain, both finite dimensional. Write $\operatorname{row}(A)$ for the image of the dual map. Then
\[
 \begin{aligned}
 \operatorname{rank}(A-B)\Ge{}&
    \operatorname{rank}A+\operatorname{rank}B\\
    &-\dim(\operatorname{im}A\cap\operatorname{im}B)
     -\dim(\operatorname{row}(A)\cap\operatorname{row}(B)).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
The map $v\mapsto(Av,Bv)$ has rank equal to the dimension of the sum of the row spaces. Subtraction of the two coordinates has kernel on this image contained in the diagonal copy of $\operatorname{im}A\cap\operatorname{im}B$. The dimension formula for the row spaces gives the result.
\end{proof}

\begin{lemma}\label{lem:111-separated-count}
Take $s\Ge1$, real $1\Le u\Le r$ and an integer $L\Ge2$ with $Lr\Le N/100$. Let $\varnothing\ne\mathcal A\subseteq B_s$ satisfy
\[
 p(x)\Le r\quad(x\in\mathcal A),\qquad
 p(y^{-1}x)\Ge u\quad(x,y\in\mathcal A,\ x\ne y).
\]
Then, with an absolute implicit constant,
\[
 \log|\mathcal A|\ll
   \frac{\log(2N/u)}{L}\,H(Ls+2Lt_0).
\]
\end{lemma}
\begin{proof}
Set $q=\lceil100\log(2N/u)\rceil$. Independently for $1\Le j\Le q$, $1\Le i\Le L$, take a word from Lemma~\ref{lem:31-walk}, and denote a lift by $G_{j,i}$. For an input $(x_1,\ldots,x_L)\in\mathcal A^L$ use the normalized representatives $X_i$. Record the projective classes of the $q$ products
\[
 P_j=\prod_{i=1}^L G_{j,i}X_i G_{j,i}^{-1},
\]
in increasing order of $i$. Each class belongs to $B_{Ls+2Lt_0}$. For invertible matrices $U,V'$ one has
$\operatorname{rank}(UV'-I)\Le\operatorname{rank}(U-I)+\operatorname{rank}(V'-I)$ by expanding $(U-I)V'+(V'-I)$. Hence every product, including each suffix, differs from $I$ by a matrix of rank at most $Lr$. Two products with the same projective class are equal as matrices, since they both have eigenvalue $1$ of geometric multiplicity greater than $N/2$.

For a fixed input and position $i$, let $B_{j,i}'$ be the suffix after position $i$ in $P_j$ and put
\[
 W_{j,i}=G_{j,i}^{-1}B_{j,i}'G_{j,i},\qquad
 C_{j,i}=\operatorname{im}(W_{j,i}-I),\qquad
 D_{j,i}=\operatorname{row}(W_{j,i}-I).
\]
Condition on all words at positions strictly beyond $i$. The suffixes are now fixed. For fixed $F\Le V$ and $F^*\Le V^*$ the walk estimate on both spaces gives
\[
 \begin{aligned}
 \mathbb E\dim(F\cap C_{j,i})&\Le (2Lr/N)\dim F\Le\dim F/50,\\
 \mathbb E\dim(F^*\cap D_{j,i})&\Le (2Lr/N)\dim F^*\Le\dim F^*/50.
 \end{aligned}
\]
Here columns transform by $G_{j,i}^{-1}$ and rows by right multiplication by $G_{j,i}$. On either side the subspaces are conditionally independent over $j$. Say the input is good when for every position $i$ both inequalities
\begin{equation}\label{eq:12-good}
 \sum_{j=1}^q\dim(F\cap C_{j,i})\Le q\dim F/4,\qquad
 \sum_{j=1}^q\dim(F^*\cap D_{j,i})\Le q\dim F^*/4,
\end{equation}
hold for all subspaces on the corresponding side of dimension at least $u$. Taking the full test spaces above gives conditional mean dimensions at most $N/50$. Apply Lemma~\ref{lem:101-uniform-intersections} conditionally with $P=N/50$ and threshold $u$, since $1/50<1/8$. Remove the conditioning and sum over the two sides and all positions. By $L\Le N/u$ and $q\Ge100\log(2N/u)$ the failure probability is at most
\[
 2L\cdot64\frac{N}{50u}\exp(-q/25)
    \Le\frac{128}{50}(N/u)^2(2N/u)^{-4}
    \Le\frac4{25}<\frac12.
\]
By averaging over all inputs, fix the words so that at least half the inputs are good.

Take two good inputs with the same records. If they differ, let $i$ be the first differing index and mark the second input with tildes. Cancel the common matrix prefix and undo the conjugation at $i$. This gives
\[
 X_iW_{j,i}=\widetilde X_i\widetilde W_{j,i},\qquad
 \widetilde W_{j,i}=A W_{j,i},\qquad A=\widetilde X_i^{-1}X_i.
\]
The matrix $A$ is fixed over $j$ and $a=\operatorname{rank}(A-I)\Ge u$. Apply Lemma~\ref{lem:111-rank-difference} to the sum
\[
 \widetilde W_{j,i}-I=(A-I)W_{j,i}+(W_{j,i}-I),
\]
negating the second summand in that lemma. The column intersection has dimension $\dim(\operatorname{im}(A-I)\cap C_{j,i})$. For the rows, right multiplication by $W_{j,i}^{-1}$ leaves $D_{j,i}$ invariant, since $W_{j,i}^{-1}$ commutes with $W_{j,i}-I$. The row intersection therefore has dimension $\dim(\operatorname{row}(A-I)\cap D_{j,i})$. Applying \eqref{eq:12-good} to the first tuple yields
\[
 \sum_j\operatorname{rank}(\widetilde W_{j,i}-I)
   \Ge \sum_j\operatorname{rank}(W_{j,i}-I)+qa/2.
\]
Reversing the inputs replaces $A$ by $A^{-1}$ and gives the reverse inequality with the same positive increment. Thus the records are injective on good inputs. Counting the records gives
\[
 L\log|\mathcal A|\Le\log 2+q H(Ls+2Lt_0).
\]
Since $H(Ls+2Lt_0)\Ge\log 2$, this proves the asserted bound.
\end{proof}

\section{Minimum support at two radii}\label{sec:112}
We count all elements of a given support bound by separating them successively at dyadic distances. A short list of conjugates detects every possible conjugating element in a smaller word ball. Comparing the two counts gives a minimum support bound.

\leavevmode\phantomsection\label{hyp:112-window}%
Keep the notation of Section~\ref{sec:111} and use the \hyperref[def:11-scale]{ambient scale} $X\Ge\log|T|$ with $X\to\infty$ and $N\Le X$. Write $K=\log X$. We first derive a counting estimate without any assumption on a unitary model.

\begin{lemma}\label{lem:112-dyadic-count}
Fix $\tau=1/1000$. Suppose $s\Ge t_0$ and
\[
 H(t)\Le (t/s)^\tau H(s)\qquad(s\Le t\Le 10N^2s).
\]
Then for $1\Le r\Le N$, writing $a=r/N$, we have
\[
 \log|\{x\in B_{3s}:p(x)\Le r\}|
         \ll a^{1-\tau}\log(\mathrm e/a)\,H(s).
\]
\end{lemma}
\begin{proof}
If $a>1/200$, the estimate follows by applying the growth bound at $3s$. Otherwise put
\[
 r_i=2^{-i}r,\qquad s_i=3\cdot2^i s,\qquad
 \mathcal C_i=\{x\in B_{s_i}:p(x)\Le r_i\}.
\]
Run through $i=0,1,\ldots$ until the first index with $r_i<1$, where $\mathcal C_i=\{1\}$. At each earlier index take a maximal subset $\mathcal A_i\subseteq\mathcal C_i$ with distinct points at projective distance greater than $r_i/2$, using distance $p(y^{-1}x)$. By maximality every $x\in\mathcal C_i$ has $y\in\mathcal A_i$ with $p(y^{-1}x)\Le r_i/2$. Since $y^{-1}x\in B_{2s_i}$, this gives
\[
 |\mathcal C_i|\Le|\mathcal A_i|\,|\mathcal C_{i+1}|.
\]
The separation is at least $u_i=\max(1,r_i/2)$. Take $L_i=\lfloor N/(100r_i)\rfloor\Ge2$. Then $L_i r_i\Le N/100$, $1/L_i\Le200r_i/N$ and the radius for Lemma~\ref{lem:111-separated-count} is bounded by
\[
 L_i(s_i+2t_0)\Le 5a^{-1}4^i s\Le 5N^2s.
\]
The last inequality uses $2^i\Le r$ and $r\Le N$. The counting lemma and the growth bound give
\[
 \begin{aligned}
        \log|\mathcal A_i|
          &\ll (r_i/N)\log(2N/u_i)(5a^{-1}4^i)^\tau H(s)\\
          &\ll a^{1-\tau} 2^{-(1-2\tau)i}
                       \bigl(\log(\mathrm e/a)+i\bigr)H(s).
 \end{aligned}
\]
Sum over the indices, using convergence of the geometric series and its first moment.
\end{proof}

Now suppose there is a \hyperref[def:11-model]{local unitary model} on $B_R$ of dimension $d\Le X^3$, error at most $X^{-1000}$ and \hyperref[def:72-gap-definition]{fixed trace gap} $0<\gamma<1$. Put $m=\log(2d)$. The gap is for the real part of the normalized trace.

\begin{lemma}\label{lem:112-support-test}
For $v\Ge1$, suppose either $R\Ge vX^{3010}$, or $R\Ge vX^{12}$ and $m=o(K)$. For every $1\ne x\in B_v$, set $a=p(x)/N$. Then
\[
 1\ll_\gamma m\,a^{999/1000}\log(\mathrm e/a).
\]
\end{lemma}
\begin{proof}
Put $s_0=v X^6$ and $\tau=1/1000$. In the first case maximize $H(z)z^{-\tau}$ over integers $z\Ge\lceil s_0\rceil$. A maximum exists because $H(z)\Le X$ and $H(\lceil s_0\rceil)\Ge\log 2$. Its location $s$ satisfies
\[
 s\Le \lceil s_0\rceil(X/\log 2)^{1/\tau}
                 \Le s_0 X^{2000}.
\]
In the second case maximize over $\lceil s_0\rceil\Le z\Le\lfloor s_0 X^5\rfloor$. Throughout this interval $2z\Le R$. For distinct $g,h\in B_z$, writing $\pi$ for the model, the trace gap gives
\[
 \norm{\pi(g)-\pi(h)}
  \Ge\norm{I-\pi(g^{-1}h)}-X^{-1000}
  \Ge \sqrt{2\gamma}-X^{-1000}.
\]
The second inequality follows by averaging the squared singular values of $I-\pi(g^{-1}h)$. In the real normed space of complex matrices, balls of radius $\sqrt{\gamma}/4$ about these unitaries are disjoint and lie in the ball of radius $1+\sqrt{\gamma}/4$ about zero. Volume comparison in dimension $2d^2$ gives $H(z)\ll_\gamma d^2$. Comparing the maximum with the first point gives $s\Le s_0\exp(O_\gamma(m))=s_0X^{o(1)}$.

In both cases $s\Ge t_0$ and $s X^4\Le R$ for all sufficiently large $X$. The maximization interval includes all integers between $s$ and $10N^2s$. Taking integer parts extends the resulting bound to real radii,
\[
 H(t)\Le(t/s)^\tau H(s)\qquad(s\Le t\Le10N^2s).
\]
All conjugates of $x$ by words of length at most $\lceil2X\rceil$ belong to $B_s$. They generate $T$ by Lemma~\ref{lem:11-normal-generation}. Their common centralizer is trivial. Starting with no tests, add a conjugate whenever it strictly decreases the intersection of the current centralizer with $B_{2s}$. Such a choice exists until the intersection is trivial.

At each strict decrease take a witness in $B_{2s}$ centralizing the previous tests but failing to centralize the new one. By Lemma~\ref{lem:73-short-chain} the process uses at most $O_\gamma(m)$ tests. Indeed both tests and witnesses have length at most $2s$, and the radius required for the forbidden chain is $O_\gamma((1+m)s)\Le sX^4$. The model error is $o(\gamma)$.

Call the chosen tests $x_1,\ldots,x_l$. The map
\[
 y\longmapsto (yx_i y^{-1})_{i=1}^l
           \qquad(y\in B_s),
\]
is injective because equal records put the quotient of the two inputs in their common centralizer in $B_{2s}$. Each entry belongs to $B_{3s}$ and has support $p(x)$. By Lemma~\ref{lem:112-dyadic-count},
\[
 H(s)\ll_\gamma m\,a^{1-\tau}\log(\mathrm e/a)\,H(s).
\]
Cancel $H(s)>0$ to obtain the claim.
\end{proof}

\begin{corollary}\label{cor:112-long-support}
Suppose $v\Ge1$ and $R\Ge vX^{4000}$. For all sufficiently large $X$,
\[
 p(x)\Ge N K^{-1.01}
           \qquad(1\ne x\in B_{vX^6}).
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:112-support-test} with the input radius $vX^6$. The required model radius is at most $vX^{3016}$. Now $m=O(K)$ and, at $a=K^{-1.01}$,
\[
 m\, a^{999/1000}\log(\mathrm e/a)
       \ll K^{1-1.01\cdot .999}\log K=o(1).
\]
The same estimate holds below this value of $a$ by monotonicity on $(0,1/2]$. This proves the bound.
\end{proof}

\section{A common flag from a short list of tests}\label{sec:113}
A rank bound on products gives one flag for the whole alphabet. We minimize a penalized rank at many nearby weights. Comparing the minima controls conjugation and left translation simultaneously.

\leavevmode\phantomsection\label{def:113-rectangle}%
For the moment let $V$ be of dimension $N$ over any field. As in Section~\ref{sec:102}, $P_W$ denotes the projection onto $V/W$. Order pairs $a=(W,U)$ of subspaces by inclusion in both coordinates, with no inclusion required between $W$ and $U$. Write $\wedge,\vee$ for coordinatewise intersection and sum. Put
\[
 c(a)=\dim W+\dim U,\qquad d(a,b)=c(a\vee b)-c(a\wedge b),\qquad
 r_a(g)=\partial(g-I;U,W).
\]
Since $d$ sums the distances in Section~\ref{sec:101}, it is invariant under $x(W,U)=(xW,xU)$ for $x\in\mathrm{GL}(V)$.

\leavevmode\phantomsection\label{def:113-weighted-rank}%
For an integer $M\Ge3$ and $1\Le j\Le M$ set $\beta_j=1/8+j/(16M)$ and $\beta'_j=1/8-j/(16M)$. For a finite law $\mu$ on $\mathrm{GL}(V)$ put
\begin{equation}\label{eq:12-penalty}
 F_j^\mu(a)=\mathbb E_\mu r_a(g)+\beta_j\dim W+\beta'_j\operatorname{codim}U,\qquad
 f_j(\mu)=\min_a F_j^\mu(a).
\end{equation}
The ranks on a finite list and the two dimensions take only finitely many patterns. Thus each minimum is attained, and on a fixed finite support $f_j$ is continuous as the minimum of finitely many linear functions.

\begin{lemma}\label{lem:113-stable-minima}
For each $j$ choose any minimizer $a_j$ of $F_j^\mu$ in \eqref{eq:12-penalty}. Then $a_{j+1}\Le a_j$ and for arbitrary pairs $b_j$, averaging uniformly in $j$,
\[
 \mathbb E_j d(a_j,b_j)\Le8N/M+32M\mathbb E_j\bigl(F_j^\mu(b_j)-f_j(\mu)\bigr).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:102-rectangle-rules}, $r_a(g)$ is $1$-Lipschitz in $a$. Also
\[
 r_a(g)=\dim U-\dim\bigl(U\cap(g-I)^{-1}W\bigr),
\]
where the inverse denotes a preimage. The subspace in parentheses takes intersections to intersections and sums to spaces containing the sums of the corresponding subspaces. Its dimension is supermodular. Thus $r_a(g)$ and $F_j^\mu$ are submodular.

Write $\Delta_j=F_j^\mu(b_j)-f_j(\mu)$. Since $F_j^\mu-F_{j-1}^\mu=(c-N)/(16M)$, for $j>1$ we have
\[
 \Delta_j\Ge F_j^\mu(b_j)-F_j^\mu(b_j\wedge a_{j-1})
 \Ge F_j^\mu(b_j\vee a_{j-1})-F_j^\mu(a_{j-1})
 \Ge\bigl(c(b_j\vee a_{j-1})-c(a_{j-1})\bigr)/(16M).
\]
Here we used submodularity and then minimality at $j-1$. For $j<M$ subtract the value at $b_j\vee a_{j+1}$ and use minimality at $j+1$ to get
\[
 \Delta_j\Ge F_j^\mu(b_j\wedge a_{j+1})-F_j^\mu(a_{j+1})
 \Ge\bigl(c(a_{j+1})-c(b_j\wedge a_{j+1})\bigr)/(16M).
\]
Taking $b_j=a_j$ gives nesting. For $1<j<M$ use $a_{j+1}\Le a_j\Le a_{j-1}$ to get
\[
 d(a_j,b_j)\Le c(a_{j-1})-c(a_{j+1})+32M\Delta_j.
\]
The differences of $c$ sum to at most $4N$, as do the endpoint distances. Divide by $M$.
\end{proof}

\begin{lemma}\label{lem:113-uniform-pair}
Take finite symmetric $\mathcal D\subseteq\mathrm{GL}(V)$ with $I\in\mathcal D$. For an integer $k\Ge10$ and $0\Le p\Le N$ assume
\begin{equation}\label{eq:probe-rank}
 \operatorname{rank}(g-I)\Le p\qquad(g\in\mathcal D^{k^{16}}).
\end{equation}
There are a law $\mu$ on $\mathcal D^{k^{16}}$ and a minimizer $a=(W,U)$ of one of the $F_j^\mu$ for $M=k^4$ such that
\[
 \dim W+\operatorname{codim}U\Le16p,\qquad r_a(x)+d(xa,a)\ll N/k^2\qquad(x\in\mathcal D).
\]
\end{lemma}
\begin{proof}
Put $f(\mu)=\mathbb E_j f_j(\mu)$. By compactness it has a maximum $v_l$ over laws on $\mathcal D^l$. These maxima increase weakly and lie in $[0,N]$ by comparison with $(0,V)$. Summing $v_{l+2}-v_l$ for $1\Le l\Le k^{16}-2$ gives at most $2N$. Fix $l$ with $v_{l+2}-v_l\Le4Nk^{-16}=\delta$. Take $\mu$ attaining $v_l$ and minimizers $a_j=(W_j,U_j)$ from Lemma~\ref{lem:113-stable-minima}. Comparison with $(0,V)$ gives $f_j(\mu)\Le p$, so $\dim W_j+\operatorname{codim}U_j\Le16p$ as each weight is at least $1/16$.

Fix $x\in\mathcal D$. For the law $\mu^x$ of $xgx^{-1}$ we have $F_j^{\mu^x}(b)=F_j^\mu(x^{-1}b)$. Take minimizers $b_j$ for the equal mixture of $\mu$ and $\mu^x$. Its support lies in $\mathcal D^{l+2}$, so
\[
 \mathbb E_j\bigl(F_j^\mu(b_j)-f_j(\mu)+F_j^\mu(x^{-1}b_j)-f_j(\mu)\bigr)\Le2\delta.
\]
Apply Lemma~\ref{lem:113-stable-minima} to $b_j$ and $x^{-1}b_j$. By the triangle inequality through $b_j$,
\[
 \mathbb E_j d(xa_j,a_j)\Le16N/M+64M\delta\ll Nk^{-4}.
\]

For left translation let $\nu$ be the law of $xg$, $\zeta=k^{-9}$ and $\omega=(1-\zeta)\mu+\zeta\nu$. Now choose $b_j$ minimizing $F_j^\omega$. As $|F_j^\omega-F_j^\mu|\Le\zeta N$, comparison at $a_j$ gives $F_j^\mu(b_j)-f_j(\mu)\Le2\zeta N$. Thus $\mathbb E_j d(a_j,b_j)\Le8N/M+64M\zeta N\ll Nk^{-4}$. Put $D_x(b)=\mathbb E_\mu(r_b(xg)-r_b(g))$. Then
\[
 \delta\Ge f(\omega)-f(\mu)=\mathbb E_j\bigl(F_j^\mu(b_j)-f_j(\mu)+\zeta D_x(b_j)\bigr)
 \Ge\zeta\mathbb E_j D_x(b_j).
\]
Since $D_x$ is $2$-Lipschitz, $\mathbb E_j D_x(a_j)\Le\delta/\zeta+O(Nk^{-4})\ll Nk^{-4}$.

At fixed $j$ write $(W,U)=a_j$ and let $M_g=P_W(g-I)|_U$ have image $C_g$ and row space $R_g$. For $E\Le V/W$ enlarge $W$ to the preimage of $E$. This decreases rank by $\dim(C_g\cap E)$ at cost $\beta_j\dim E$. For $F\Le U^*$ restrict $U$ to the common kernel of $F$, decreasing rank by $\dim(R_g\cap F)$ at cost $\beta'_j\dim F$. Minimality gives
\[
 \mathbb E_\mu\dim(C_g\cap E)\Le\beta_j\dim E,\qquad
 \mathbb E_\mu\dim(R_g\cap F)\Le\beta'_j\dim F.
\]
Use $E=C_{x^{-1}}$ and $F=R_{x^{-1}}$ in Lemma~\ref{lem:111-rank-difference}. As $\beta_j+\beta'_j=1/4$,
\[
 \mathbb E_\mu\operatorname{rank}(M_g-M_{x^{-1}})\Ge\mathbb E_\mu r_{a_j}(g)+\tfrac34 r_{a_j}(x^{-1}).
\]
Now $xg-I=x(g-x^{-1})$, so $r_{a_j}(xg)$ is the rank of $P_{x^{-1}W}(g-x^{-1})|_U$. Changing $x^{-1}W$ to $W$ costs at most $d(xa_j,a_j)$. Thus $D_x(a_j)\Ge\tfrac34 r_{a_j}(x^{-1})-d(xa_j,a_j)$. Averaging and using symmetry gives
\[
 \mathbb E_j\bigl(r_{a_j}(x)+d(xa_j,a_j)\bigr)\ll Nk^{-4}\qquad(x\in\mathcal D).
\]

Partition the $k^4$ indices into $k^2$ consecutive intervals of size $k^2$. By nesting, the distances between the endpoints sum to at most $2N$. Fix an interval of endpoint distance at most $2N/k^2$. Any two pairs in it have distance at most this much. For each $x$ the average on the interval is at most $k^2$ times the overall average by nonnegativity. Some index in it therefore gives a sum $O(N/k^2)$ for that $x$. Transfer to the first index of the interval. The rank changes by at most the distance and the movement by at most twice the distance. This gives a common index for all $x$.
\end{proof}

\begin{proposition}\label{prop:113-linear-probes}
Under \eqref{eq:probe-rank} with $\mathcal D,k,p$ as in Lemma~\ref{lem:113-uniform-pair}, there are $b\Le\lceil64\log(2k)\rceil$ matrices $g_i\in\mathcal D^{k^{16}}$ and $W'\Le U'\Le V$ with
\[
 \begin{gathered}
 \dim W'+\operatorname{codim}U'\Le16p,\qquad r_{(W',U')}(x)\ll N/k^2\quad(x\in\mathcal D),\\
 W'\Le\sum_i\operatorname{im}(g_i-I),\qquad (U')^\circ\Le\sum_i\operatorname{row}(g_i-I).
 \end{gathered}
\]
\end{proposition}
\begin{proof}
Take $\mu,j,a=(W,U)$ from Lemma~\ref{lem:113-uniform-pair}. Put $Z=U^\circ$ and for a sample $g$ set
\[
 E_g=W\cap\operatorname{im}(g-I),\qquad F_g=Z\cap\operatorname{row}(g-I).
\]
For $W_0\Le W$ replacing $W$ by $W_0$ raises rank by the dimension of $W\cap(g-I)U$ modulo $W_0$. This is at most $\dim((E_g+W_0)/W_0)$. The penalty decreases by $\beta_j\dim(W/W_0)$, so minimality gives
\[
 \mathbb E_\mu\dim((E_g+W_0)/W_0)\Ge\tfrac1{16}\dim(W/W_0).
\]
For $Z_0\Le Z$ put $L_g=\operatorname{row}(P_W(g-I))$. Enlarging $U$ to $Z_0^\circ$ raises rank by $\dim(L_g\cap Z)-\dim(L_g\cap Z_0)$, at most $\dim((F_g+Z_0)/Z_0)$. The penalty decreases by $\beta'_j\dim(Z/Z_0)$, giving
\[
 \mathbb E_\mu\dim((F_g+Z_0)/Z_0)\Ge\tfrac1{16}\dim(Z/Z_0).
\]
Start at $W_0=Z_0=0$ and add $E_g,F_g$ respectively at each step. Summing the estimates gives a common sample reducing the sum of codimensions by at least a sixteenth. After $b=\lceil64\log(2k)\rceil$ steps $W',Z'$ satisfy
\[
 \dim(W/W')+\dim(Z/Z')\Le2N(15/16)^b\Le N/k^2.
\]
Set $U'=(Z')^\circ+W'$. Both containments and the dimension bound follow. Replacing $W,U$ by $W',(Z')^\circ$ raises rank by at most $N/k^2$. On the additional domain $W'$,
\[
 \operatorname{rank}(P_{W'}(x-I)|_{W'})\Le\dim((xW+W)/W)+\dim(W/W')\Le d(xa,a)+\dim(W/W').
\]
Apply the simultaneous bounds of Lemma~\ref{lem:113-uniform-pair}.
\end{proof}

For $W\Le U$, small rank from $U$ to $V/W$ allows a low-rank change making $U/W$ fixed pointwise.

\begin{lemma}\label{lem:114-repair}
For $W\Le U\Le V$ and $x\in\mathrm{GL}(V)$ let $e=r_{(W,U)}(x)$. There is an invertible $x_0$ preserving $W,U$ and acting as the identity on $U/W$ with $\operatorname{rank}(x-x_0)\Le3e$.
\end{lemma}
\begin{proof}
Choose a direct sum decomposition adapted to the flag, with blocks $W$, a complement of $W$ in $U$, and a complement of $U$ in $V$. Replace the submatrix in the last two block rows and the first two block columns by the corresponding part of the identity. This changes $x$ by rank $e$. The resulting matrix is block upper triangular with identity middle block, and its rank deficiency is at most $e$.

The nullity of its first diagonal block is at most this deficiency, by restricting to $W$. The codimension of the image of the last diagonal block is also at most this deficiency, by projecting onto $V/U$. A square block of deficiency $a$ becomes invertible after a change of rank $a$, by mapping its kernel isomorphically onto a complement of its image while keeping a complement of the kernel unchanged. Fix both end blocks this way, at a further rank cost at most $2e$.
\end{proof}

\section{Projective representations of small degree}\label{sec:121}
We return to classical groups and the natural dimensions of Section~\ref{sec:13}. The standard field parameter is $q$ even when the natural scalar field has order $q^2$. All module arguments in positive characteristic take place over the algebraic closure of a finite field. We may increase the absolute cutoffs in the definition of a \hyperref[def:61-large]{large factor} once and for all. The uniform bounds in Lemma~\ref{lem:61-small} allow these fixed cutoffs.

\begin{lemma}\label{lem:121-projective-degree}
Let $T$ be a large factor at scale $X$, of natural dimension $m$ and defining characteristic $p$. Every nontrivial irreducible projective representation of degree $s\Le X$ over the algebraic closure of a finite field is in characteristic $p$ and has $s\Ge m$. If $s<m^2/100$, it is a natural module or its dual, up to a Frobenius twist and projective equivalence.
\end{lemma}
\begin{proof}
Put $a=\lfloor m/4\rfloor$. There is a copy of $\mathrm{SL}_a(q)$ inside $T$. Use a coordinate block in the linear case. In the other cases use $a$ hyperbolic pairs, acting on one side by the given matrix and on the opposite side by its inverse transpose. In the unitary case the entries are in the parameter field. The image in an orthogonal group lies in $\Omega$ by perfectness. The unused coordinates show that projectivization is injective.

Let $E$ be the group of first-row shears in this copy. In characteristic different from $p$, a faithful linear representation contains a nontrivial character of $E$ on restriction to $E$. The lower right $\mathrm{SL}_{a-1}(q)$ is transitive on its nontrivial characters, by the nondegenerate field trace pairing. Such a representation has degree at least $q^{a-1}-1$. The conjugation action on endomorphisms of a nontrivial projective representation is faithful and has degree $s^2$. By the order formulas \citep[Chapters 1 and 3]{Wilson},
\[
 \log |T|\ll m^2\log q\ll ((a-1)\log q)^2.
\]
The lower cutoff $\log|T|>C_*(\log X)^2$ with $C_*$ sufficiently large gives $q^{a-1}-1>X^2$. This proves the characteristic assertion.

In characteristic $p$, take a finite field $k$ containing the entries of matrix representatives of all projective images. Pull back $\mathrm{GL}_s(k)\to\mathrm{PGL}_s(k)$ along the action of $T$. This is a central extension of $T$. By the universal property we obtain a linear action of the universal central extension inducing the specified projective action. The kernel over the finite simply connected group is a central $p$-group by L\"ubeck \citep[Section~1]{Luebeck}. It acts by scalars, hence trivially since there is no scalar $p$-torsion.

Steinberg's theorems \citep[Theorems 2.2 and 2.3]{Luebeck} give a tensor product of Frobenius twists of simple modules of $p$-restricted highest weight. This covers the twisted unitary and even-dimensional orthogonal groups as well. In rank $l>11$, the nonzero restricted weights of degree below $l^2/3$ are given by L\"ubeck \citep[Theorem~5.1, Table~2 and Section~6.1]{Luebeck}. In his numbering the list is as follows.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Type & Highest weights & Degree\\
\midrule
$A_l$ & $\omega_1,\omega_l$ & $l+1$\\
$B_l$ in odd characteristic & $\omega_l$ & $2l+1$\\
$C_l$ & $\omega_l$ & $2l$\\
$D_l$ & $\omega_l$ & $2l$\\
\bottomrule
\end{tabular}
\end{center}

These are the natural module and, where needed, its dual. In even characteristic we use type $C_l$ for odd orthogonal groups. The table covers this range since its cutoff is at least $l^3/8$. For sufficiently large $l$, we have $m<m^2/100<l^2/3$. Every nontrivial tensor factor therefore has degree at least $m$. For $s<m^2/100$ there is exactly one nontrivial tensor factor and it occurs in the table.
\end{proof}

\begin{lemma}\label{lem:121-scalar-kernel}
Let $J$ be a finite perfect group with soluble normal subgroup $R$ and $J/R$ a direct product of large factors at scale $X$. Work over an algebraic closure of a finite field. On each simple $J$-module of dimension at most $X$, the action of $R$ is scalar. Each such module is a tensor product of simple modules for commuting perfect central extensions of the factors that act nontrivially.
\end{lemma}
\begin{proof}
Any action of $J$ on at most $X^2$ points is trivial. A nontrivial image is perfect and remains nontrivial modulo the image of $R$. It then surjects onto one large factor, by the normal subgroup structure of direct products of nonabelian simple groups. By Lemma~\ref{lem:46-permutation-quotient} the factor would have a nontrivial permutation action of degree at most $X^2$, hence a complex representation of this degree, contrary to Lemma~\ref{lem:13-degree}.

Write $R_0$ for the image of $R$ on a simple module of dimension $s\Le X$. Any characteristic abelian subgroup of $R_0$ is scalar. Its common eigenspaces span a nonzero invariant subspace, hence the whole module. They form a direct sum and $J$ cannot permute them nontrivially. This argument also applies when the characteristic divides the group order.

If $R_0$ is nonscalar, let $E$ be its last nonscalar derived subgroup. Both $Z(E)$ and $E'$ are scalar. Representatives of different cosets of $Z(E)$ in $E$ are common eigenvectors for conjugation by $E$ on the matrix algebra, with different eigencharacters. Indeed equal characters make their quotient central. These matrices are linearly independent, so $|E/Z(E)|\Le s^2$. Conjugation by $J$ acts trivially on this set. Consequently each element of $E$ commutes with $J$ up to scalars. The scalar discrepancy is a character of the perfect group $J$ and vanishes. Schur's lemma now contradicts the choice of $E$.

In the linear image of $J$ take the last, stable terms of the derived series of the inverse images of the surviving factors modulo scalars. They surject onto their factors. Pairwise commutators between distinct such groups are central, hence trivial by perfectness, and the product is the full image since the remaining quotient is abelian and perfect.

For the tensor product, choose a simple submodule for one perfect group. Its translates under the other groups are isomorphic simple modules. Their isotypic sum is invariant, hence the full module. Factoring off the chosen module leaves a simple multiplicity space for the remaining groups. Iterate.
\end{proof}

\Needspace{26\baselineskip}
\begin{lemma}\label{lem:121-central-dimension}
Let $P$ be a large factor at scale $X$ with $\log|P|\Le X$, of natural dimension $n$. If $\Gamma\Le C_P(x)$, each large simple factor $T$ of the socle of $\Gamma/\operatorname{Rad}\Gamma$ has natural dimension at most $n-p(x)$. Here $\operatorname{Rad}$ denotes the largest soluble normal subgroup.
\end{lemma}
\begin{proof}
Lift the preimage of $T$ to the natural cover of $P$ and take its stable derived subgroup $J$. It maps onto $T$ with soluble kernel. Since $J$ is perfect, its commutation up to scalars with a lift of $x$ implies actual commutation. Use the generalized eigenspaces of that lift and, on each, the kernels of successive powers after subtracting the eigenvalue. Each successive quotient embeds into the ordinary eigenspace by the previous power, so has dimension at most $n-p(x)$.

Refine to a composition series for $J$. Some simple constituent is nontrivial, since a perfect subgroup trivial on all constituents would be upper unitriangular, hence trivial. By Lemma~\ref{lem:121-scalar-kernel} it gives a projective representation of $T$, nontrivial by perfectness. As $n\Le X$ for large $X$, Lemma~\ref{lem:121-projective-degree} gives the result.
\end{proof}

\begin{lemma}\label{lem:12-1-section}
Let $U$ be a finite group with a faithful projective representation of degree $m\Le X$ over a finite field. If a large factor $T$ is a section of $U$, its defining characteristic is the characteristic of the field and its natural dimension is at most $m$.
\end{lemma}
\begin{proof}
Restrict a map from a subgroup onto $T$ to a minimal subgroup $J$ still mapping onto $T$. It is perfect, since its derived group still maps onto $T$. For each Sylow subgroup $B$ of the kernel $R$, conjugacy in $R$ gives $J=R N_J(B)$. Thus $N_J(B)$ still maps onto $T$ and equals $J$. So $R$ is nilpotent.

Take the inverse image of $J$ in the finite general linear group and then its stable derived subgroup. This is perfect, maps onto $T$ and has soluble kernel over $T$. Extend scalars to the algebraic closure. Some composition factor has nontrivial action, since otherwise this perfect matrix group would be unitriangular. On that constituent the kernel acts by scalars by Lemma~\ref{lem:121-scalar-kernel}, and perfectness excludes scalar action of the entire group. Apply Lemma~\ref{lem:121-projective-degree} to the resulting nontrivial irreducible projective representation of $T$.
\end{proof}
\chapter{Matrix coefficients and small centralizers}\label{sec:tests}
Suppose the volume changes little over a range of radii but every nonidentity element in the largest ball has a small centralizer there. An absolute trace gap on the nonidentity elements of $V_2$ then leads to a stronger estimate. We find a state whose matrix coefficients are exponentially small on the nonidentity elements of a smaller ball. For a suitably long range of radii this contradicts the dimension of the model.

We may measure multiplication error in normalized Hilbert--Schmidt norm. We must therefore keep the largest eigenvalue of the state within a constant factor of its value at the normalized identity.

\section{Conditional moments}\label{sec:131}
\leavevmode\phantomsection\label{hyp:131-screen}%
Let $V_s$ be increasing balls in a finite group $G$. Put $h=\log|V_1|$ and $L=W^6$ with $W\to\infty$. Suppose
\begin{equation}\label{eq:test-window}
 W^2=o(h),\qquad \log|V_L|=h+o(h),\qquad
 \max_{1\ne x\in V_L}\log|C_G(x)\cap V_L|\Le\Gamma=o(h/W).
\end{equation}
Let $\pi:V_L\to\mathrm U(d)$ satisfy $\pi(1)=I$ and $\pi(x^{-1})=\pi(x)^*$. For $x,y,xy\in V_L$ assume
\begin{equation}\label{eq:13-error}
 \norm{\pi(xy)-\pi(x)\pi(y)}_{\mathrm{av}}\Le\epsilon\Le e^{-100W},
 \qquad \norm{R}_{\mathrm{av}}=d^{-1/2}\norm{R}_2.
\end{equation}
In particular, a local unitary model as in Definition~\ref{def:11-model} with this error in operator norm suffices. All estimates are uniform for the indicated choices of vectors and probability measures.

\leavevmode\phantomsection\label{def:131-retained}%
Take $n=\lceil W^2\rceil$. Minimize $\log(|V_{b+2}|/|V_b|)$ over $b=1+2i$, $0\Le i<n$, and next minimize $\log(|V_{r+b}|/|V_r|)$ over $r=(1+i)b$, $0\Le i<n$. Put
\[
 A=V_1,\qquad B=V_b,\qquad D=V_r,\qquad C_s=V_{sr}.
\]
Use the kernel $N$ of \eqref{eq:6-kernel} for these sets and retain the associated tests $\mathcal X$. In particular $\mathcal X$ consists of the nonidentity differences $a^{-1}a'$ in $A^{-1}A$ with $N(a,a')\Ge1/2$. Put
\[
 j=2\biggl\lfloor\frac h{2000W}\biggr\rfloor.
\]
This even integer satisfies $j\sim h/(1000W)$ and $W=o(j)$. Every fixed $C_s$ lies in the domain eventually since $r=O(W^4)$.

For any positive integer $m$, equip the $d$ by $m$ matrices with the Hilbert--Schmidt inner product $\langle u,v\rangle=\operatorname{tr}(u^*v)$. The estimates are uniform in $m$, which may change after concatenation. For $\norm{v}_2=1$ put
\begin{equation}\label{eq:13-coeff}
 F_v(x)=\langle v,\pi(x)v\rangle,\qquad
 t(v)=\max_{x\in\mathcal X}|F_v(x)|,\qquad
 \beta(v)=d\norm{vv^*}=d\norm{v}^2.
\end{equation}
Here $\norm{v}$ denotes the operator norm and an empty maximum is zero. All three quantities depend only on the state $vv^*$. We call $\beta(v)$ its density relative to the normalized identity. We use a fixed upper bound for $\beta(v)$ whenever applying an estimate with an error. Indeed for any matrix $R$ and any contraction $H$ of size $d$,
\begin{equation}\label{eq:13-density}
 \norm{RHv}_2\Le\norm{R}_2\norm{Hv}\Le\sqrt{\beta(v)}\norm{R}_{\mathrm{av}}.
\end{equation}

\begin{lemma}\label{lem:131-test-probabilities}
We have
\[
 N\succeq\mathbf1\mathbf1^\top,\qquad
 0\Le N(a,a')\Le e^{o(h)},\qquad
 N(a,a')\Le e^{o(j)}\quad(a\ne a').
\]
For each $x\in\mathcal X$ and $E\subseteq D$ with $|E|\Ge e^{-4W}|D|$, some right translate $Ak\subseteq C_3$ has the following property. Independent uniform $Y,Y'$ on it satisfy
\[
 \Pr\{Y^{-1}Y'\in\{g^{-1}xg:g\in E\}\}\Ge e^{-o(j)}.
\]
\end{lemma}
\begin{proof}
Both telescoping sums of logarithmic increments are at most $\log|V_L|-h=o(h)$, as they end at $2n+1$ and $(n+1)b$. For the ratios of Section~\ref{sec:52} this gives $\log M,\log M'\Le o(h)/n=o(j)$. Also $BB^{-1}\subseteq V_{2b}\subseteq V_L$ and $\Gamma=o(j)$. Apply Lemma~\ref{lem:52-three-sets}. The diagonal $|AB^{-1}A^{-1}|/|A|$ is $e^{o(h)}$, the off-diagonal bound is $M e^\Gamma$, and the translate lies in $AB^{-1}D\subseteq C_3$. The probability is at least $e^{-4W}/(2MM'e^\Gamma)=e^{-o(j)}$.
\end{proof}

\begin{lemma}\label{lem:131-posterior}
Fix a unit matrix vector $v$ with bounded $\beta(v)$ and $\max(t(v),e^{-3W})\Le u\Le1$. Given an observation, let $U,U'$ be conditionally independent samples of the same conditional law on $A$. If their unconditional collision probability is at most $e^{-3h/4}$, then
\[
 \bigl\lVert \langle\pi(U)v,\pi(U')v\rangle\bigr\rVert _{L^j}\Le (1+o(1))u.
\]
\end{lemma}
\begin{proof}
Write $q$ for the conditional law. The matrix $R(a,a')=|\langle\pi(a)v,\pi(a')v\rangle|^j$ is a Gram matrix, by taking $j/2$ tensor copies of each vector and of its complex conjugate. By Lemma~\ref{lem:131-test-probabilities}, multiplying $N-\mathbf1\mathbf1^\top$ entrywise by $R$ gives a positive semidefinite matrix. Test against $q$ and average to get $\mathbb E R(U,U')\Le\mathbb E[N(U,U')R(U,U')]$. The diagonal entries cost at most $e^{-3h/4+o(h)}$. Among the others, entries with $N<1/2$ cost at most half the original expectation. The remaining entries use retained tests and one local multiplication applied to $v$. Thus
\[
 \tfrac12\mathbb E R(U,U')\Le
       e^{o(j)}(u+\sqrt{\beta(v)}\epsilon)^j+e^{-3h/4+o(h)}.
\]
The $j$-th root of the last term is $o(e^{-3W})$, and $\epsilon=o(u)$. This proves the claim.
\end{proof}

\begin{lemma}\label{lem:131-translated}
Use $v,u$ as in Lemma~\ref{lem:131-posterior}. Let $Y,Y'$ be independent with the same distribution in a fixed $C_a$ of maximum point mass at most $e^{-7h/8}$. For any $k$ in a fixed $C_p$,
\[
 \bigl\lVert \mathbb E\pi(Y)\pi(k)v\bigr\rVert _2^2
 \Le\bigl\lVert \langle \pi(Y)\pi(k)v,\pi(Y')\pi(k)v\rangle\bigr\rVert _{L^j}
 \Le(1+o(1))u.
\]
\end{lemma}
\begin{proof}
Take $U$ uniform on $A$, independent of $Y$, and observe $Z=YkU^{-1}$. Each joint atom of $(U,Z)$ has mass at most $e^{-h-7h/8}$. The expected maximum conditional mass of $U$ is the sum over $z$ of the largest joint mass at $z$. It is at most $|C_{a+p+1}|e^{-h-7h/8}\Le e^{-3h/4}$, which bounds the conditional pair's unconditional collision probability.

For $w=\pi(Y)\pi(k)v$ the $j$-th power of the middle expression is the squared Hilbert--Schmidt norm of the mean of $w^{\otimes j/2}\otimes\bar w^{\otimes j/2}$. Jensen's inequality bounds it by the mean squared norm of the conditional mean given $Z$. This is the $j$-th moment for a conditionally independent pair. Replace $w$ by $\pi(Z)\pi(U)v$ at norm cost at most $2\sqrt{\beta(v)}\epsilon$ by comparing both to $\pi(Yk)v$. For the pair the inner product changes by at most $4\sqrt{\beta(v)}\epsilon$, and the two copies of $\pi(Z)$ cancel. Apply the $L^j$ triangle inequality and Lemma~\ref{lem:131-posterior}. The first inequality follows by independence and the $L^1$ bound.
\end{proof}

\section{Averaging and mixtures of states}\label{sec:132}
We try to decrease $t(v)$ in \eqref{eq:13-coeff} by averaging conjugates of the state over $D$. If this fails, the two-moment estimate of Section~\ref{sec:51} gives a large set of translates with a large mean. We then mix the original state with one obtained by subtracting the corresponding component of $v$ and normalizing.

\leavevmode\phantomsection\label{def:132-averages}%
A subset $E\subseteq C_3$ is admissible if $|E|\Ge e^{h-j}/2$. Put
\[
 M_E=|E|^{-1}\sum_{y\in E}\pi(y),\qquad B_E=M_E^*M_E.
\]
Each $B_E$ is a positive contraction. For a unit matrix vector $v$ let $\mathsf T(v)$ be the horizontal concatenation of $\pi(g)v/\sqrt{|D|}$ over $g\in D$. The associated state is the average of unitary conjugates of $vv^*$, so $\beta(\mathsf T(v))\Le\beta(v)$.

Fix $0<c<1$. Put $\delta=c^2/10^8$, $\theta=\delta/100$. Take $0<\zeta<\theta$ with $3\zeta<c_\theta$ in Lemma~\ref{lem:51-two-moments} and set $\eta=\zeta/4$.

\begin{lemma}\label{lem:132-cap}
Suppose $e^{-2W}\Le t\Le1$ and $v$ is a unit matrix vector with bounded $\beta(v)$. If $t(v)\Le 10t/c$ and $t(\mathsf T(v))\Ge(1-\eta)t$, some admissible $E$ satisfies
\[
 \norm{M_E v}_2^2\Ge(1-2\theta)t.
\]
\end{lemma}
\begin{proof}
Fix an integer $J$ with $(1-\zeta)^{-J}>100/c$. Expanding a coefficient realizing $t(\mathsf T(v))$ gives $x\in\mathcal X$ with
\[
 \bigl|\mathbb E_{g\in D} F_v(g^{-1}xg)\bigr|
     \Ge (1-\eta)t-2\sqrt{\beta(v)}\epsilon\Ge(1-\zeta/3)t.
\]
Indeed $g,x,xg,g^{-1}xg$ belong to $C_4$ and the product error is applied to $v$. Since coefficients have modulus at most one, a fraction at least $\zeta t/6\Ge e^{-4W}$ of the $g$ have $|F_v(g^{-1}xg)|\Ge(1-\zeta/2)t$. By Lemma~\ref{lem:131-test-probabilities} and one more multiplication with error $o(t)$, on some translate $Ak\subseteq C_3$, independent uniform samples $Y,Y'$ give
\[
 Z=|\langle\pi(Y)v,\pi(Y')v\rangle|,\qquad
             \Pr\{Z\Ge (1-2\zeta/3)t\}\Ge e^{-o(j)}.
\]
Let $m_0=2\lfloor j/2^{J+1}\rfloor$. Then $m_0$ is of order $j$ and $2^J m_0\Le j$. Take $u=\max\{t(v),e^{-3W}\}$, so $u\Le1$ and $u\Le10t/c$. The probability bound and Lemma~\ref{lem:131-translated} with identity translation give
\[
 (1-\zeta)t\Le\norm{Z}_{L^{m_0}}\Le\norm{Z}_{L^{2^Jm_0}}\Le (1+o(1))10t/c.
\]
Hence at some $m=2^i m_0$, $0\Le i<J$, we have $\norm{Z}_{L^m}\Ge(1-\zeta)s$ with $s=\norm{Z}_{L^{2m}}$.

Multiply each sampled vector by an independent uniform complex phase and take the underlying real vectors. The $2m$-norm of their real inner product is at most $s$. Its $m$-th moment is $2^{-m}\binom{m}{m/2}\mathbb E Z^m$, by integrating a power of a cosine. The factor $2^{-m}\binom{m}{m/2}$ is at least $1/(m+1)$, so its $m$-norm is at least $(1-2\zeta)s$.

By Lemma~\ref{lem:51-two-moments} some real unit direction has squared projection greater than $(1-\theta)s$ with probability greater than $e^{-m}$. Fix a phase by averaging and keep the more frequent sign of the projection. The resulting subset has at least $e^{h-m}/2$ elements. Its average has squared norm at least $(1-\theta)s\Ge(1-2\theta)t$.
\end{proof}

\begin{lemma}\label{lem:132-agreement}
Let $\gamma$ be a unit matrix vector with bounded $\beta(\gamma)$ and $t=t(\gamma)\Ge e^{-2W}$. For admissible $E,F$ put $q_E=\norm{M_E\gamma}_2^2$ and similarly for $F$. Uniformly for $k\in V_2$,
\[
 \norm{M_E\pi(k)\gamma}_2^2\Le (1+o(1))t.
\]
If $2\theta\Le\lambda<1$ and $q_E,q_F\Ge (1-\lambda)t$, then
\[
 \norm{(B_E-B_F)\gamma}_2^2+
   (q_E-\norm{B_E\gamma}_2^2)+(q_F-\norm{B_F\gamma}_2^2)
       \Le14\lambda t.
\]
\end{lemma}
\begin{proof}
The first estimate is Lemma~\ref{lem:131-translated}, since $2e^{-h+j}\Le e^{-7h/8}$. For the second let $U,Y_1,Y_2$ be independent uniform samples on $A,E,F$ respectively. Observe $L_i=Y_i U^{-1}$ for $i=1,2$. The expected maximum conditional mass of $U$ is at most
\[
 \frac{|C_4|^2}{|A||E||F|}\Le 4e^{-h+2j+o(h)}\Le e^{-3h/4}.
\]
Indeed fixing $U$ and the two observations fixes the $Y_i$. By Lemma~\ref{lem:131-posterior} the conditional mean $\xi_0=\mathbb E(\pi(U)\gamma\mid L_1,L_2)$ satisfies $\mathbb E\norm{\xi_0}_2^2\Le(1+o(1))t$, by taking the inner product of two conditionally independent samples.

Write $E_1=E$, $E_2=F$ and $W_i=\pi(L_i)^*M_{E_i}\gamma$. These functions of the observations are independent given $U$. Since $L_i^{-1}=UY_i^{-1}$, replacing $\pi(L_i)^*$ by $\pi(U)\pi(Y_i)^*$ on $M_{E_i}\gamma$ costs at most $\sqrt{\beta(\gamma)}\epsilon$ by \eqref{eq:13-density}. Thus
\[
 \begin{aligned}
   \mathbb E\norm{W_i}_2^2&=q_{E_i},\\
   \mathbb E(W_i\mid U)&=\pi(U)B_{E_i}\gamma+O(\epsilon),\\
   \mathbb E\langle\xi_0,W_i\rangle
       &=\mathbb E\langle\pi(U)\gamma,W_i\rangle=q_{E_i}+O(\epsilon).
 \end{aligned}
\]
The vector error is in Hilbert--Schmidt norm. Consequently $\mathbb E\norm{W_i-\xi_0}_2^2\Le3\lambda t$ and $\mathbb E\norm{W_1-W_2}_2^2\Le12\lambda t$. Expand the latter squared distance using conditional independence. It equals $q_E+q_F-2\operatorname{Re}\langle B_E\gamma,B_F\gamma\rangle+O(\epsilon)$. Completing the square and using $\epsilon=o(\lambda t)$ proves the assertion. Each term on the left is nonnegative by positivity and contractivity.
\end{proof}

\begin{lemma}\label{lem:132-mixture}
For fixed $0<\alpha<1$, if $t(\gamma_0)\Le1-\alpha$ for some unit matrix vector with $\beta(\gamma_0)=1$, then for sufficiently large parameters there is a unit matrix vector $\gamma_*$ with
\[
 t(\gamma_*)<e^{-2W},\qquad \beta(\gamma_*)=O_\alpha(1).
\]
\end{lemma}
\begin{proof}
Take $c=\alpha^2/4$ in the choices at the beginning of this section and set $B_*=\exp(3\delta/(c\eta))$. All asymptotic estimates in this proof are taken uniformly up to density $B_*/c$. Consider a current vector $\gamma$ with $\beta(\gamma)\Le B_*$ and $e^{-2W}\Le t=t(\gamma)\Le1-\alpha$.

If $t(\mathsf T(\gamma))<(1-\eta)t$, take $\gamma'=\mathsf T(\gamma)$. Otherwise choose $E$ by Lemma~\ref{lem:132-cap} for $\gamma$ and write $B=B_E$. By Lemma~\ref{lem:132-agreement} at $k=1$ we have $q_E\Le(1+o(1))t$. Hence
\[
 b=\norm{(I-B)\gamma}_2^2
       \Ge (1-q_E)^2\Ge c,\qquad
              \xi=(I-B)\gamma/\sqrt b.
\]
For every admissible $F$ we have $\norm{M_F\xi}_2^2\Le2(q_F+\norm{B\gamma}_2^2)/b\Le 10t/c$. If $q_F\Ge(1-\lambda)t$ for $2\theta\Le\lambda<1$, write $I-B=(I-B_F)+(B_F-B)$. Use $B_F(I-B_F)^2\preceq B_F-B_F^2$ and Lemma~\ref{lem:132-agreement} to obtain
\begin{equation}\label{eq:13-residual}
 \norm{M_F\xi}_2^2\Le
   \frac2b\bigl(q_F-\norm{B_F\gamma}_2^2+\norm{(B_F-B)\gamma}_2^2\bigr)
                \Le 28\lambda t/c.
\end{equation}
Also $t(\xi)\Le10t/c$. Indeed for $x\in\mathcal X$, the cross term $|\langle B\gamma,\pi(x)\gamma\rangle|$ is at most $\sqrt{q_E}\norm{M_E\pi(x)\gamma}_2\Le(1+o(1))t$ by Lemma~\ref{lem:132-agreement}. The other cross term uses $x^{-1}\in V_2$. The term with $B\gamma$ on both sides is bounded by $q_E$. Expand $F_\xi(x)$ and divide by $b$.

Concatenate $\sqrt{1-\delta}\,\gamma$ and $\sqrt\delta\,\xi$ horizontally into a unit vector $y$. Then $t(y)\Le10t/c$. Since $0\preceq B\preceq I$, we have $\beta(\xi)\Le\beta(\gamma)/b$, hence $\beta(y)\Le B_*/c$. If $t(\mathsf T(y))\Ge(1-\eta)t$, by Lemma~\ref{lem:132-cap} some admissible $F$ gives
\[
 (1-\delta)q_F+\delta\norm{M_F\xi}_2^2\Ge(1-2\theta)t.
\]
Using $\norm{M_F\xi}_2^2\Le10t/c$ gives $q_F\Ge(1-\lambda)t$ with $\lambda=20\delta/c$. Since $2\theta\Le\lambda<1$, \eqref{eq:13-residual} gives $\norm{M_F\xi}_2^2<t/10$. Together with $q_F\Le(1+o(1))t$ this contradicts the lower bound, as $2\theta=\delta/50$.

Thus in this case take $\gamma'=\mathsf T(y)$. We have $1-b\Le2q_E\Le3t$, so both choices give
\begin{equation}\label{eq:13-step}
 \begin{aligned}
   t(\gamma')&<(1-\eta)t,\\
   \beta(\gamma')&\Le(1+3\delta t/c)\beta(\gamma).
 \end{aligned}
\end{equation}
Indeed in the second case the density ratio is at most $1-\delta+\delta/b$.

Starting with $\gamma_0$, the sum of the values of $t$ before all steps of any finite prefix is at most $1/\eta$. Multiplying the bounds in \eqref{eq:13-step} thus gives $\beta\Le\exp(3\delta/(c\eta))=B_*$ after each step. This proves inductively that every required step is available. Within $O_\alpha(W)$ steps the geometric decrease gives the assertion. Each step uses the same domain of group elements.
\end{proof}

\section{A trace gap and the size of a centralizer}\label{sec:133}
The tests in $\mathcal X$ need not include all nonidentity elements of $V_2$. To pass from a bound on the retained tests to one on the full ball we average once more, using the size of each conjugation fiber.

\begin{proposition}\label{prop:133-detection}
Assume \eqref{eq:test-window} and \eqref{eq:13-error} for the map in Section~\ref{sec:131}. For some fixed $0<\alpha<1$ assume
\[
 d^{-1}|\operatorname{tr}\pi(x)|\Le1-\alpha
                \quad(x\in V_2\setminus\{1\}).
\]
Then the following statements hold for sufficiently large parameters.
\begin{enumerate}
\item There is a state $\rho$ with $d\norm{\rho}=O_\alpha(1)$ such that $|\operatorname{tr}(\rho\pi(z))|\Le 2e^{-W}$ for all $z\in V_2\setminus\{1\}$.
\item The assumptions are impossible when $W=\log(2d)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(1)}\enspace Use $\gamma_0=I/\sqrt d$, so $\beta(\gamma_0)=1$ and $t(\gamma_0)\Le1-\alpha$. Choose $\gamma$ by Lemma~\ref{lem:132-mixture}, giving $\beta(\gamma)=O_\alpha(1)$ and $t(\gamma)<e^{-2W}$.

For $1\ne z\in V_2$ let $g$ be uniform on $V_1$ and put $Y=g^{-1}zg$. Its atoms have mass at most $e^{-h+\Gamma}\Le e^{-7h/8}$, since the fibers have size at most $|C_G(z)\cap V_2|$. As $Y\in V_4$, Lemma~\ref{lem:131-translated} with identity translation gives
\[
 \norm{(\mathbb E\pi(Y))\gamma}_2^2\Le(1+o(1))e^{-2W}.
\]
Use $\rho=\mathbb E_g\pi(g)\gamma\gamma^*\pi(g)^*$ for all $z$. By convexity $d\norm{\rho}\Le\beta(\gamma)$. The coefficient at $z$ differs from $\langle\gamma,(\mathbb E\pi(Y))\gamma\rangle$ by at most $2\sqrt{\beta(\gamma)}\epsilon$. Cauchy--Schwarz gives the claim.

\noindent\textup{(2)}\enspace Keep the same $\gamma$. For independent uniform $U,U'$ on $A$, the matrices $\pi(U)\gamma$ are unit vectors in a space of complex dimension at most $d^2$, since they belong to the image of $M\mapsto M\gamma$. The average rank-one projection has trace one, so the trace of its square is at least $1/d^2$. Therefore
\[
 d^{-1}\Le \norm{\langle\pi(U)\gamma,\pi(U')\gamma\rangle}_{L^2}
        \Le(1+o(1))e^{-2W},
\]
using Lemma~\ref{lem:131-posterior} with $u=e^{-2W}$ and no observation, since the collision probability is $e^{-h}$ and $j\Ge2$. This contradicts $e^W=2d$.
\end{proof}

The next observation concerns projections to the factors of a product. It allows an exceptional set $\mathcal N$ in the centralizer bound and uses no local unitary model.

\begin{lemma}\label{lem:133-projection}
Let $\Lambda\Le\prod_{i=1}^m T_i$ be a subgroup of a finite product and let $\mathcal V_s$ be increasing balls in $\Lambda$. Let $t\Ge1$, $s\Ge2t$, $v\Ge s+3t$ and assume
\[
 h_*=\log|\mathcal V_t|\to\infty,\qquad
 \log|\mathcal V_v|=(1+o(1))h_*,\qquad
  1\in\mathcal N\subseteq\mathcal V_v,\qquad
                 \log|\mathcal N|\Le h_*/4.
\]
Suppose $\log|C_\Lambda(z)\cap\mathcal V_{2t}|=o(h_*)$ uniformly for $z\in\mathcal V_s\setminus\mathcal N$. Some single coordinate $i$ satisfies
\[
 \ker\operatorname{pr}_i\cap\mathcal V_s\subseteq\mathcal N,
       \qquad \log|\operatorname{pr}_i\mathcal V_t|\Ge 3h_*/4.
\]
\end{lemma}
\begin{proof}
For a coordinate subset $I$ whose kernel meets $\mathcal V_s\setminus\mathcal N$, choose a point $z$ there. Conjugating it by $\mathcal V_t$ gives a subset of the same kernel of size at least $\exp(h_*-o(h_*))$. Multiply this subset on the left by representatives of the distinct projections of $\mathcal V_t$. The products for different projections are disjoint and lie in $\mathcal V_v$. Thus $\log|\operatorname{pr}_I\mathcal V_t|=o(h_*)$.

For every other subset $I$, each fiber on $\mathcal V_t$ translates into $\mathcal N$ since $2t\Le s$. Its projection therefore has log size at least $3h_*/4$. If every single coordinate were of the first kind, adding coordinates one at a time would increase the log size by at most $o(h_*)$ at each step, uniformly in the number of coordinates. It could never cross the gap between the two alternatives. The full projection has log size $h_*$, proving the result.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Short words in soluble groups}\label{part:short-words}
\chapter{Characters and translates}\label{ch:shifts}
Let a soluble group act on a finite abelian group. We seek to express a given element as a short sum of translates of a prescribed set. Failure gives a character whose values on these translates lie close to zero in $\mathbb R/\mathbb Z$. On a ball of translates we can lift its values to rationals while preserving short additive relations.

Translation on the lifted rows gives rational matrices. We will use integral polynomials in these matrices to isolate common eigenspaces. The estimates have to control the values of the polynomials on the rows, since the coefficients of the polynomials themselves may be large. We begin with two bounds for the permutation groups that will act on the abelian groups.

\section{Orders and exponents on orbits}\label{sec:pp-14-1}
Write $\exp G$ for the least common multiple of the element orders of a finite group $G$. In a transitive soluble action we need an estimate for $\exp G$ in terms of the degree. We first bound the order of a primitive group and then use a chain of block systems.

\begin{lemma}\label{lem:17-1-linear-order}
If $P\Le\operatorname{GL}_n(q)$ is soluble and irreducible over $\mathbb F_q$, $\log|P|\Le Cn\log q$ for an absolute $C$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Reduction to primitive groups.} Choose a direct sum decomposition into nonzero spaces permuted by $P$, maximizing the number $r$ of summands. Irreducibility gives transitivity. The stabilizer of one summand acts irreducibly on it, since a proper nonzero invariant subspace could be transported to all summands and their sum would contradict irreducibility. Its induced action is primitive as a linear group, since a further permuted direct sum decomposition could likewise be transported.

The permutation image on the summands has logarithmic order at most $4r$ by Lemma~\ref{lem:44-soluble-permutations}. The kernel embeds in the product of the $r$ induced linear groups. Thus it suffices to prove the assertion for primitive linear groups, adding $4r$ to the sum of those bounds only once.

\noindent\textup{(2)}\enspace \emph{The field of scalars.} Assume linear primitivity and put $V=\mathbb F_q^n$. Let $A$ be a maximal abelian normal subgroup under inclusion and put $C_0=C_P(A)$. No nontrivial normal $p$-subgroup can occur for $p=\operatorname{char}\mathbb F_q$. Such a subgroup has a nonzero fixed vector by counting orbits on $V\setminus\{0\}$, and the fixed space is $P$-invariant.

In particular $p\nmid |A|$. The restriction to $A$ is semisimple, since a projection onto an invariant subspace can be averaged over $A$. Its isotypic components are permuted by $P$, so there is just one. The image of $\mathbb F_q[A]$ on a simple module is a field, since this algebra is commutative. Thus its image on $V$ is the same field $F$ of order $q^e$ with $e\mid n$. Conjugation induces field automorphisms fixing $\mathbb F_q$, with kernel $C_0$. Hence
\[
 |P:C_0|\Le e,\qquad |A|\Le q^e-1,
 \qquad C_0\Le\operatorname{GL}_{n/e}(F).
\]
\noindent\textup{(3)}\enspace \emph{A subgroup of class at most two.} Construct $A\Le E\Le C_0$, normal in $P$, such that
\[
 E'\Le A=Z(E),\qquad C_{C_0}(E)=A.
\]
Start at $E=A$. If $C_{C_0}(E)>A$, choose a minimal nontrivial normal subgroup $B/A$ of $P/A$ in $C_{C_0}(E)/A$. It is abelian by solubility. Then $B$ centralizes $E$, and $B\cap E=A$. Replace $E$ by $EB$. The derived group remains in $A$ and the center remains equal to $A$, by maximality of $A$ among abelian normal subgroups. Each replacement strictly increases $E$, so the construction terminates.

\noindent\textup{(4)}\enspace \emph{Counting automorphisms.} Under conjugation by $E$ on $\operatorname{End}_F(V)$ each $x\in E$ is a simultaneous eigenvector with eigenvalue $[y,x]\in A\Le F^\times$ at $y$. Two such eigenvalue lists coincide only if the representatives differ by $Z(E)=A$. Representatives of different cosets are linearly independent. Indeed applying an operator minus one of its eigenvalues would shorten any minimal dependence involving two different eigenvalue lists. Thus $m=|E:A|\Le(n/e)^2$.

Conjugation embeds $C_0/A$ into the automorphisms of $E$ fixing $A$ pointwise. There are at most $m^{\log_2 m}$ possibilities for the action on $E/A$, since at most $\log_2 m$ elements generate this group. The kernel embeds into $\operatorname{Hom}(E/A,A)$ via $\alpha\mapsto(xA\mapsto\alpha(x)x^{-1})$. The images of the same generators are $m$th roots of unity in $F$, so there are at most $m^{\log_2 m}$ such homomorphisms. Consequently
\[
 \log |P|\Le\log e+e\log q+O(\log^2(2n))
           =O(n\log q).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:17-1-primitive-order}
A soluble primitive permutation group $G$ of degree $n$ has $|G|\Le n^C$ for an absolute $C$.
\end{lemma}
\begin{proof}
For $n=1$ the assertion is immediate. Otherwise a minimal nontrivial normal subgroup $V$ is elementary abelian, by solubility and minimality. Its orbits form an invariant partition. They cannot all be singletons by faithfulness, so $V$ is transitive. An abelian transitive permutation group acts regularly, since all point stabilizers coincide and the action is faithful.

Identify the points with $V$ by choosing a basepoint. The basepoint stabilizer acts faithfully on $V$ by conjugation and acts irreducibly over its prime field, since a proper nonzero invariant subspace would give a system of cosets contradicting primitivity. Now $|V|=n$, so Lemma~\ref{lem:17-1-linear-order} bounds the stabilizer's order by a fixed power of $n$.
\end{proof}

\begin{lemma}\label{lem:17-1-orbit-exponent}
Every transitive soluble permutation group $G$ of degree $n$ satisfies
\begin{equation}\label{eq:transitive-exponent}
 \exp G\Le n^C,\qquad
 \operatorname{dl}G\Le C\log n,
\end{equation}
for an absolute constant $C$, with derived length zero for the trivial group.
\end{lemma}
\begin{proof}
Choose a maximal chain of $G$-invariant partitions from one block to the singleton partition. At the $i$th step each parent block has the same number $r_i$ of children by transitivity, with $\prod_i r_i=n$. The stabilizer of a parent acts transitively and primitively on its children, since any intermediate partition preserved by that stabilizer could be transported to all parents. Denote the induced group by $D_i$. The actions at different parents are isomorphic.

Let $N_i$ be the kernel on the blocks after step $i$, starting with $N_0=G$. Then $N_{i-1}/N_i$ embeds in a direct product of copies of $D_i$. Its exponent divides $\exp D_i$ and its derived length is at most $\log_2|D_i|$ by solubility. In an extension the exponent divides the product of the two exponents, and the derived length is at most the sum of the two lengths. The result follows from $|D_i|\Le r_i^{O(1)}$ by Lemma~\ref{lem:17-1-primitive-order}.
\end{proof}

\section{Short sums and rational shifts}\label{sec:pp-14-2}
A small interval in the circle gives rational coordinates on a finite block of translates. The low rank of that block lets us shift its rows by invertible linear maps. We keep track of which identities can be read over the rationals and which hold only modulo one.

\begin{definition}\label{def:17-2-small-characters}
Write $\mathbb T=\mathbb R/\mathbb Z$ additively and $\norm{a}_{\mathbb T}$ for the distance to zero in this group. For an abelian group $M$ use $\widehat M=\operatorname{Hom}(M,\mathbb T)$. For a set $\mathcal B\subset M$ and $0<\rho<1/2$ put
\begin{equation}\label{eq:short-sum-characters}
 \Psi(\mathcal B,\rho)=\{\psi\in\widehat M:
                 \norm{\psi(b)}_{\mathbb T}\Le\rho\quad(b\in\mathcal B)\}.
\end{equation}
A signed sum from $\mathcal B$ allows repetitions and both signs. Its length counts the summands with multiplicity.
\end{definition}

\begin{lemma}\label{lem:17-2-short-sums}
Let $X$ be sufficiently large, let $M$ be finite abelian with $\log |M|\Le X$, and take $0<\rho<1/2$. If $\norm{\psi(y)}_{\mathbb T}<1/8$ for all $\psi\in\Psi(\mathcal B,\rho)$, then $y$ is a signed sum from $\mathcal B$ of length at most $X^5\rho^{-2}$.
\end{lemma}
\begin{proof}
Choose a maximal subset $B\subset\mathcal B$ with all subset sums distinct. Its size $m$ satisfies $2^m\Le |M|$, so $m\Le2X$. Each member of $\mathcal B$ is a sum of members of $B$ with coefficients in $\{0,1,-1\}$, by comparing two equal subset sums on adjoining that member. If $m=0$ then all characters are tested and $y=0$. Indeed a nonzero element has a character value at distance at least $1/3$ from zero, by decomposition into cyclic groups and taking a suitable character multiple.

For $m>0$ take a random step equal to zero with probability $1/2$ and otherwise equal to a uniform member of $B$ with independent uniform sign. The expectation of the exponential of $2\pi i\psi$ on this step is
\[
 \lambda_\psi=\frac12+\frac1{2m}\sum_{b\in B}\cos(2\pi\psi(b))\in[0,1].
\]
For each character outside \eqref{eq:short-sum-characters} some $b\in B$ satisfies $\norm{\psi(b)}_{\mathbb T}>\rho/m$. Consequently $\lambda_\psi\Le 1-c\rho^2/m^3$ for an absolute $c>0$. After $k=\lfloor X^5\rho^{-2}\rfloor$ independent steps the sum of $\lambda_\psi^k$ over those characters is at most $\exp(X-c'X^2)<1/2$, with an absolute $c'>0$.

Character orthogonality gives $|M|$ times the probability of ending at $y$ as $\sum_\psi\lambda_\psi^k\cos(2\pi\psi(y))$. This identity also follows by multiplying the finite geometric sums on the cyclic factors of $M$. The terms of the test set are nonnegative and include one from the trivial character. Hence the probability is positive.
\end{proof}

\leavevmode\phantomsection\label{hyp:17-2-shift-input}%
Let $X$ tend to infinity. To record words use the free group $\mathcal F$ on a finite alphabet, with length $|u|$ allowing inverse letters. Suppose it acts from the right by automorphisms on a finite abelian group $M$ with $\log|M|\Le X$. The action has finite image. Write $xu$ for the action, so $(xu)z=x(uz)$. A set $\mathcal X\subset M$ has translates generating $M$. Fix an integer $N\Ge\lfloor X^{20}\rfloor$, put $L=\lfloor N/X^3\rfloor$, and let $\mathcal P\subset\widehat M$ satisfy
\[
 \norm{\chi(xu)}_{\mathbb T}\Le\sigma
 \qquad (x\in\mathcal X,\ |u|\Le N,\ \chi\in\mathcal P),
 \qquad 0<\sigma\Le X^{-8}.
\]
Denote the lift to $[-\sigma,\sigma]$ by $\alpha(x,u,\chi)$. It is rational with denominator dividing $|M|$. For $P=\sum_u c_u[u]\in\mathbb Z[\mathcal F]$ write $xP=\sum_u c_u(xu)$. The support length of $P$ is the largest $|u|$ with $c_u\ne0$, taken to be zero for $P=0$. For a representation $T$ use $P(T)=\sum_u c_u T_u$.

\begin{lemma}\label{lem:17-2-shift-space}
Under these hypotheses there are an integer $r\Ge\lceil2X\rceil$ with $r+4L\Le N/2$, a rational row space $V$ of dimension at most $2X$, rows $v_x$ for $x\in\mathcal X$, and a rational representation $u\mapsto T_u$ on $V$ with the following properties.
\begin{enumerate}
\item The coordinates are indexed by $(z,\chi)$ with $|z|\Le r+4L$ and $\chi\in\mathcal P$. For $|u|,|z|\Le r+4L$ one has
\[
 (v_x T_u)_{z,\chi}=\alpha(x,uz,\chi),\qquad
 (v T_z)_{1,\chi}=v_{z,\chi}\quad(v\in V).
\]
The rows with $|u|\Le r$ span $V$ and the coordinates with $|z|\Le r$ separate its rows. If some $\chi\in\mathcal P$ is nontrivial then $V\ne0$.
\item For any $v\in\mathcal F$ of length at most $L$, equality to the identity on $M$ implies $T_v=I$. For $P$ of support length at most $2L$, $|a|\Le r+L$ and $|z|\Le r+4L$,
\begin{equation}\label{eq:shift-congruence}
 \chi(xaP[z])\equiv
        (v_xT_aP(T)T_z)_{1,\chi}\pmod 1.
\end{equation}
The coefficients of $P$ are unrestricted. If such a $P$ satisfies $P(T)=0$, then $\chi(yP)=0$ for every $y\in M$ and $\chi\in\mathcal P$.
\item In a single row basis one has $\norm{T_w}\Le\exp(O(X^2))$ for every $|w|\Le L$, in Euclidean operator norm.
\end{enumerate}
\end{lemma}
\begin{proof}
For each integer $j\Le N/2$ form the matrix
\[
 \bigl(\alpha(x,uz,\chi)\bigr)_{(x,u),(z,\chi)},
                \qquad |u|,|z|\Le j.
\]
Its rational rank is at most $2X$. Indeed choose a maximal subset of the $xu$ having distinct subset sums. As in Lemma~\ref{lem:17-2-short-sums}, every $xu$ is an integral combination of at most $2X$ selected elements with coefficients of absolute value at most one. After applying $z$ and then $\chi$, the discrepancy in the lifted equality is an integer bounded in absolute value by $(2X+1)\sigma<1$. Thus these are row relations over $\mathbb Q$.

The ranks are nondecreasing. Starting at $\lceil2X\rceil$, more than $2X$ disjoint successive steps of size $4L$ fit before $N/2$. Choose a step starting at $r$ with no rank increase. Let $V$ be the row space at $r+4L$, writing $v_{x,u}$ for a row and $v_x=v_{x,1}$. Equal ranks give both spanning and separation.

For a letter or its inverse $s$, the rule $v_{x,u}T_s=v_{x,us}$ for $|u|<r+4L$ respects all linear relations. At the separating coordinates $(z,\chi)$ the values on the right are those of $v_{x,u}$ at $(sz,\chi)$. The rule thus gives an operator, with inverse $T_{s^{-1}}$ as checked on the spanning rows. This defines a representation, and iteration from $v_x$ gives the first coordinate formula. For every row $v$ the identity $(vT_s)_{z,\chi}=v_{sz,\chi}$ holds whenever $|z|<r+4L$, by checking the spanning rows. Iterating this identity gives the second formula.

The subgroups generated by $xu$ up to any given radius stabilize by $\lceil2X\rceil$. Each strict increase at least doubles the order and the first equality gives an invariant subgroup. Hence these translates already generate $M$, proving the claim about nontrivial characters.

If $v$ acts trivially on $M$, the rows $v_{x,u}$ with $|u|\Le r$ are unchanged under $T_v$ by the coordinate formula. For the congruence, each $au$ with $c_u\ne0$ has length at most $r+3L$. Read the row at $(z,\chi)$ and sum the congruences with coefficients $c_u$. Finally, take $|a|\Le\lceil2X\rceil$ and $z=1$, using the generation just proved.

Use a basis among the rows with $|u|\Le r$ and choose the same number of separating columns giving an invertible minor. Multiplying the minor by $|M|$ gives integer entries of size at most $|M|$, and the same holds upon replacing any row by its translate under $T_w$. The original scaled determinant has absolute value at least one. By Cramer's rule the coordinates in this basis are bounded by $(2X|M|)^{2X}$. This implies the asserted operator norm bound.
\end{proof}

\section{Frequencies of bounded rational shifts}\label{sec:pp-14-3}
We use three facts about an invertible rational shift. A short monic relation bounds its algebraic degrees. Bounds for many consecutive powers then force all frequencies to be roots of unity. Finally, averaging on shorter intervals controls the coefficients of each polynomial multiplying a frequency.

\leavevmode\phantomsection\label{def:17-3-cyclotomic}%
For an integer $m\Ge1$ let $\Phi_m(T)$ be the monic polynomial whose roots are the complex primitive $m$th roots of unity, each taken once. Write $\varphi(m)$ for their number.

\begin{lemma}\label{lem:17-3-root-facts}
One has $T^m-1=\prod_{a\mid m}\Phi_a(T)$, and $\Phi_m$ is irreducible in $\mathbb Q[T]$ with integer coefficients and degree $\varphi(m)\Ge\sqrt{m/2}$. Over a field of prime characteristic $p$, every root of $\Phi_m$ has order equal to the prime-to-$p$ part of $m$.
\end{lemma}
\begin{proof}
The factorization follows by grouping the roots by order. Monic division by the factors with $a<m$ proves integrality by induction. For irreducibility, take an irreducible monic factor $f$ of $\Phi_m$ over $\mathbb Q$ and one of its roots $\zeta$. Its coefficients are integers by Gauss's lemma.

If $p\nmid m$ and $\zeta^p$ belonged to another irreducible factor $g$, then $f(T)$ would divide $g(T^p)$. Modulo $p$ this is $g(T)^p$. The reductions of $f$ and $g$ would have a common root, impossible since $T^m-1$ is separable there. Thus raising to any prime power with prime coprime to $m$ keeps a root of $f$ among its roots. Factoring positive integers coprime to $m$ proves $f=\Phi_m$.

The bound on the degree follows by multiplying the prime power values $\varphi(p^a)=p^{a-1}(p-1)$, each at least $\sqrt{p^a}$ apart from $p^a=2$. For the characteristic statement, separability and the factorization handle $p\nmid m$. If $m=p^a s$ with $a>0$ and $p\nmid s$, then
\[
 \Phi_m(T)\Phi_s(T^{p^{a-1}})=\Phi_s(T^{p^a}),
\]
by comparing complex roots. Reducing gives $\Phi_m(T)=\Phi_s(T)^{\varphi(p^a)}$ in characteristic $p$.
\end{proof}

\begin{lemma}\label{lem:17-3-root-gap}
For an irreducible monic integer polynomial of degree $d\Le D$, if the largest modulus $M$ of its roots exceeds one, then $\log M\gg D^{-4}$ for $D\Ge2$.
\end{lemma}
\begin{proof}
Choose a prime $5D^2<p\ll D^3$. For large $D$ such a prime occurs among the divisors of $\binom{2n}{n}$ for $n=\lceil D^3\rceil$. Indeed every prime contributes a power at most $2n$, since in the valuation formula each prime power up to $2n$ contributes at most one. If all primes were at most $5D^2$, the product would be at most $(2n)^{5D^2}<4^n/(2n+1)$, less than the central coefficient. Enlarging the absolute constant handles bounded $D$.

Write $f$ for the polynomial, $\alpha_i$ for its roots and $\beta_i=\alpha_i^p$. The $\beta_i$ are distinct. Otherwise the ratio of two different $\alpha_i$ would be a primitive $p$th root of degree $p-1$ by Lemma~\ref{lem:17-3-root-facts}, though their compositum has degree at most $D^2$. The monic polynomial with roots $\beta_i$ has integral coefficients by symmetry. If the two sets met then irreducibility and equal degrees would make them identical, contradicting $M^p>M$.

Since $f(T^p)\equiv f(T)^p\bmod p$, every $f(\beta_i)$ is $p$ times an algebraic integer. Their product is a nonzero integer divisible by $p^d$, by taking the norm from the field generated by one $\alpha_i$. The Vandermonde determinant for the union of the two root sets has modulus at least $p^d$. Its cross factors give this product in absolute value and each of the two internal determinants has nonzero integral square. The row norm bound for the same determinant gives
\[
 p^d\Le (2d)^d M^{4d^2p}.
\]
Taking logarithms proves the claim.
\end{proof}

\begin{lemma}\label{lem:17-3-finite-frequencies}
Suppose $X$ tends to infinity, $2\Le D\Le X^{1/1000}$, and $A$ is an invertible rational matrix annihilated by a monic integer polynomial of degree at most $D$. Assume the spectral radii of $A^j$ for $1\Le j\Le X^6$ are at most $\exp(O(X^2))$. All eigenvalues are roots of unity of orders at most $2D^2$. There are at most $D$ distinct eigenvalues, and each Jordan block has size at most $D$.
\end{lemma}
\begin{proof}
Each eigenvalue is an algebraic integer of degree at most $D$. Its conjugates all occur because the matrix is rational. A conjugate of modulus greater than one would, by Lemma~\ref{lem:17-3-root-gap}, give logarithmic spectral radius $\gg X^6D^{-4}$ at $j=\lfloor X^6\rfloor$, a contradiction. The monic polynomials formed by taking the same positive power of all the conjugates have integer coefficients bounded by $2^D$, so only finitely many such polynomials occur for the given $D$. The eigenvalue has only finitely many powers and is nonzero. Apply Lemma~\ref{lem:17-3-root-facts} to bound its order. The remaining assertions follow from the annihilating polynomial.
\end{proof}

\begin{lemma}\label{lem:17-3-coefficient-bound}
Let $2\Le D\Le X^{1/1000}$ with $X$ sufficiently large, and $H=\lfloor X^6\rfloor$. Suppose
\[
 f(i)=\sum_\zeta\zeta^i P_\zeta(i),
 \qquad |f(i)|\Le\delta\quad(0\Le i\Le H,\ i\in\mathbb Z),
\]
where at most $D$ distinct roots of unity occur, each of order at most $2D^2$, and each complex polynomial has degree less than $D$. Then
\begin{equation}\label{eq:frequency-coefficients}
 |[t^k]P_\zeta(t)|\Le3\delta X^{-5k}
 \qquad(k\Ge0).
\end{equation}
\end{lemma}
\begin{proof}
For any polynomial $P$ of degree less than $D$ use the supremum norm on $[0,H]$. Then $\norm{P'}_\infty\Le CD^3\norm{P}_\infty/H$. To see this, rescale to $[-1,1]$ and substitute $\cos\theta$ for the variable. Each cosine coefficient has modulus at most twice the supremum norm by integration. Differentiating in $\theta$ and dividing by $|\sin\theta|$ costs at most $j^2$ on $\cos(j\theta)$, since $|\sin(j\theta)|\Le j|\sin\theta|$. Summing and using continuity at the endpoints gives the derivative bound.

Put $M=\max_\zeta\norm{P_\zeta}_\infty$. At each integer $i$ in the range, choose $\lfloor X\rfloor$ consecutive integers in the range containing $i$. Average $\zeta^{-j}f(j)$ over them. Replacing each $P_\xi(j)$ by $P_\xi(i)$ costs $O(D^4 XM/H)$ by the derivative bound. Each different frequency has $|1-\xi/\zeta|\gg D^{-4}$ since the order of the ratio is at most $4D^4$. Thus the other terms in the average contribute $O(D^5 M/X)$ by a geometric sum. We obtain
\[
 |P_\zeta(i)|\Le\delta+O\bigl((D^4 X/H+D^5/X)M\bigr).
\]
Passing to real arguments costs another $O(D^3 M/H)$. All three coefficients of $M$ tend to zero. Thus $M\Le 2\delta$ for large $X$. Iterating the derivative bound with $CD^3/H<X^{-5}$ and evaluating at zero proves the claim.
\end{proof}

\begin{lemma}\label{lem:17-3-short-relation}
For all sufficiently large $R$, there exists a nonzero $f\in\mathbb Z[T]$ of degree less than $D=\lceil R^4\rceil$, with coefficients in $\{0,1,-1\}$ and leading coefficient one, divisible by every $T^a-1$ for $1\Le a\Le R$.
\end{lemma}
\begin{proof}
Consider the $2^D$ choices of coefficients zero or one in degrees zero through $D-1$. The remainder modulo $T^a-1$ has coefficients between zero and $D$. The list of remainders takes at most $(D+1)^{\sum_{a\Le R}a}<2^D$ values. Subtract two choices with the same list, choosing the sign to make the leading coefficient one.
\end{proof}

\begin{lemma}\label{lem:17-3-joint-witness}
Let a finite family of commuting invertible matrices on a nonzero complex vector space of dimension at most $2X$ be marked as generators, with word length allowing inverses. The group they generate may be infinite. For every word of length at most $X^5$ suppose its eigenvalues have order at most $2D^2$ and its Jordan blocks have size at most $D$, where $2\Le D\Le X^{1/1000}$ and $X$ is sufficiently large.

Decompose the space into simultaneous generalized eigenspaces. On one such space write the eigencharacter as $\chi$ and the action of $g$ as $\chi(g)\exp N_g$. Let $n$ be the order of $\chi$ and $h$ the least positive integer such that each product of $h$ of the $N_g$ is zero. Then $n\Le2D^2$, $h\Le D$, and a word $b$ of length at most $D^{10}$ satisfies
\[
 \operatorname{ord}\chi(b)=n,\qquad N_b^{h-1}\ne0.
\]
\end{lemma}
\begin{proof}
Decompose successively into generalized eigenspaces of each generator. All earlier spaces are preserved by each later generator. On a resulting space the scalar eigenvalues multiply, since the unipotent parts commute. Their logarithms are finite series in commuting nilpotents, and $N_{gu}=N_g+N_u$ by the exponential and logarithm identities. The nilpotents can be made simultaneously strictly upper triangular. Indeed their kernels have a common nonzero vector by intersecting successively in invariant spaces, and one can proceed in the quotient. In particular $h\Le2X$.

The order of the finite scalar image is the least common multiple of the orders of $\chi(s)$ over generators $s$. For each prime dividing it take a generator realizing the highest power of that prime, and raise it to the complementary part of its scalar order. This gives a product with scalar order $n$ of length at most $4D^4$, since there are at most $2D^2$ such primes and each exponent is at most $2D^2$. The word hypothesis gives $n\Le2D^2$.

Call this product $b_0$. If $h>1$, select generators $s_1,\ldots,s_{h-1}$, allowing repetitions, whose logarithms have nonzero product, using additivity of $N_g$. Introduce variables $a_i$ and consider the matrix polynomial
\[
 \Bigl(N_{b_0}+n\sum_{i=1}^{h-1}a_iN_{s_i}\Bigr)^{h-1}.
\]
It has a nonzero coefficient at $\prod_i a_i$, by commutativity and characteristic zero. Some choice $a_i\in\{0,\ldots,h-1\}$ makes the matrix nonzero, by interpolation one variable at a time. Take $b=b_0\prod_i s_i^{na_i}$, or just $b=b_0$ when $h=1$. Its length is at most $4D^4+n(h-1)^2<X^5$. On the chosen space its maximal Jordan size is $h$, since $\exp N_b-I$ equals $N_b$ times an invertible polynomial in $N_b$. Hence $h\Le D$, which in the same word estimate gives length at most $D^{10}$.
\end{proof}

\section{Integral polynomials on Jordan blocks}\label{sec:pp-14-4}
On a Jordan block of size $h$ with eigenvalue $\zeta$ we apply $(A-\zeta I)^{h-1}$. Its image is the eigenline of the block. For $h>1$ the operator has square zero. An integral polynomial extracting that power can have large coefficients. To estimate its value on a bounded sequence, we control the multiplier of the highest power directly.

\begin{lemma}\label{lem:17-4-integral-projection}
Let $D,n,h$ be integers with $D\Ge2$, $1\Le n\Le2D^2$ and $1\Le h\Le D$. Take nonnegative integers $k_a$ for $1\Le a\Le2D^2$, $a\ne n$, with $a k_a\Le nh$. There are a positive integer $c\Le D^{30h}$ and an integer polynomial $P$ of degree at most $10D^6$ such that
\begin{equation}\label{eq:integral-congruences}
 \begin{aligned}
  &\Phi_n(T)^{h-1}\prod_{a\ne n}\Phi_a(T)^{k_a}\mid P(T),\\
  &P(T)\equiv c(T-\zeta)^{h-1}\pmod{(T-\zeta)^h}
                     \quad(\zeta\text{ primitive of order }n).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Fix a primitive $\zeta$ of order $n$. We find a common integer multiple of the product
\[
 \Phi_n'(\zeta)^{h-1}
 \prod_{a\ne n}\Phi_a(\zeta)^{k_a},
\]
in the ring $\mathbb Z[\zeta]$. The derivative divides $n$ in this ring by differentiating $T^n-1=\prod_{a\mid n}\Phi_a(T)$ at $\zeta$.

If $a=np^j$ with $p$ prime and $j\Ge1$, then $\Phi_a(\zeta)$ divides $p$. Indeed $\Phi_a(T)$ divides the quotient of $T^{np^j}-1$ by $T^{np^{j-1}}-1$, which has value $p$ at $\zeta$. Here $k_a\Le h/p^j$. For $J=2D^2$, the total logarithm of the corresponding integer multiples is at most
\[
 h\sum_{p^j\Le J}\frac{\log p}{p^j}
    \Le\frac{2h}{J}\log(J!)\Le 2h\log J,
\]
using the factorial valuations and $\lfloor J/p^j\rfloor\Ge J/(2p^j)$.

If $n=ap^j$, then $\Phi_a(\zeta)$ divides $1-\xi$ with $\xi=\zeta^a$ of order $p^j$. The power $(1-\xi)^{\varphi(p^j)}$ divides the product of $1-\xi^i$ over the invertible residues $i$ modulo $p^j$, since $1-\xi$ divides each term. This product is $\Phi_{p^j}(1)=p$. As $k_a\Le p^j h\Le2h\varphi(p^j)$, we may take $p^{2h}$ for this factor. These logarithms sum to at most $2h\log n$.

Each remaining $\Phi_a(\zeta)$ is a unit. Otherwise take a maximal ideal containing it. The residue characteristic is prime since multiplication by the nonzero $\Phi_a(\zeta)$ on the finite rank free abelian group $\mathbb Z[\zeta]$ has nonzero determinant, which belongs to the ideal by the adjugate identity. In characteristic $p$, a common root of $\Phi_n$ and $\Phi_a$ forces equality of the prime-to-$p$ parts by Lemma~\ref{lem:17-3-root-facts}. Thus $a$ lies in one of the two earlier cases.

Combining the multiples gives $c$ with $\log c\Le 3h\log n+2h\log J\Le30h\log D$. Represent the quotient of $c$ by the displayed product as $Q(\zeta)$ with $Q\in\mathbb Z[T]$ of degree less than $\varphi(n)$, by monic division. Set
\[
 P(T)=Q(T)\Phi_n(T)^{h-1}
                 \prod_{a\ne n}\Phi_a(T)^{k_a}.
\]
This polynomial satisfies the required congruence at every primitive root by conjugacy from Lemma~\ref{lem:17-3-root-facts}. Its degree is at most $2D^2 nh+2D^2\Le10D^6$.
\end{proof}

\Needspace{20\baselineskip}
\begin{lemma}\label{lem:17-4-peak-estimate}
Let $2\Le D\Le X^{1/1000}$, with $X$ sufficiently large. Let a complex matrix $A$ have at most $D$ distinct eigenvalues, all roots of unity of orders at most $2D^2$, and Jordan sizes at most $D$.

Choose $n,h$ as in Lemma~\ref{lem:17-4-integral-projection}, and suppose the block sizes at order $n$ are at most $h$. Let a polynomial $P$ vanish on all generalized eigenspaces of other orders when applied to $A$, and satisfy the congruences in \eqref{eq:integral-congruences} at order $n$ with $1\Le c\Le D^{30h}$. If a row $v$ and column $w$ satisfy $|vA^iw|\Le\delta$ for integers $0\Le i\Le X^6$, then
\begin{equation}\label{eq:projected-coefficient}
 |vP(A)w|\Le3Dc(h-1)!\delta X^{-5(h-1)}
     \Le
      \begin{cases}
         D^{34}\delta & h=1,\\
         X^{-4(h-1)}\delta & h\Ge2
      \end{cases}.
\end{equation}
\end{lemma}
\begin{proof}
On the generalized eigenspace of $\zeta$, expand $(\zeta I+(A-\zeta I))^i$ by the binomial theorem. Its contribution to $vA^iw$ is $\zeta^i P_\zeta(i)$, where the polynomial degree is less than the largest block size there. Write $w_\zeta$ for the component of $w$ in this space. At order $n$ the coefficient of degree $h-1$ gives
\[
 v(A-\zeta I)^{h-1}w_\zeta
    =\zeta^{h-1}(h-1)![t^{h-1}]P_\zeta(t).
\]
Sum \eqref{eq:frequency-coefficients} over the at most $D$ retained eigenvalues. Use $(h-1)!\Le D^{h-1}$ and $D\Le X^{1/1000}$.
\end{proof}

\begin{lemma}\label{lem:17-4-joint-projection}
Take the commuting family and eigencharacters of Lemma~\ref{lem:17-3-joint-witness} with integer $D$. Suppose also that each word of length at most $X^5$ has at most $D$ distinct eigenvalues.

Choose a character $\chi$ maximizing $nh$, with $n$ its order and $h$ its joint nilpotence length. Use the word $b$ there for this character and let $A$ be its matrix. There is an integral polynomial $P$ of degree at most $10D^6$ as in Lemma~\ref{lem:17-4-peak-estimate} for $A,n,h$. The image of $P(A)$ has nonzero projection on the chosen space, is a sum of ordinary eigenlines for the joint action, and all the characters on it have order $n$.
\end{lemma}
\begin{proof}
For each order $a$ occurring for $A$ let $k_a$ be the largest Jordan size at that order, taking zero for missing orders. Each eigenvalue of order $a$ comes from a character of order divisible by $a$, whose joint nilpotence length is at least the corresponding block size. Thus $a k_a\Le nh$ and $k_n=h$, the latter by the choice of $b$. Apply Lemma~\ref{lem:17-4-integral-projection}.

A joint generalized eigenspace can survive only if its character order is a multiple of $n$ and its joint length is at least $h$, forcing equality in both bounds. There the polynomial acts as $c(A-\zeta I)^{h-1}$ for the corresponding eigenvalue $\zeta$. Its image is killed by all logarithms, since this expression has at least $h-1$ factors of $N_b$. It is nonzero on the chosen space.
\end{proof}
\chapter{Short representatives and derived length}\label{ch:phases}
Let a finite soluble permutation group act on a union of short orbits. Suppose that for each orbit the action on it and a second orbit surjects onto the product of the two actions, apart from a small fixed mass of second orbits. Assume also that each short nonidentity word moves a fixed mass of points or more. If the orbit sizes are at most $R$, we seek a bound for the derived length smaller than the elementary bound of order $\log R$.

We show that after $O(\sqrt{\log R})$ derived steps every element of the resulting subgroup has a short representative. The movement condition then applies to the whole subgroup and implies nilpotence. In its Sylow subgroups we use point stabilizers to bound the length of a nonzero iterated commutator.

\section{Invariance in one variable}\label{sec:pp-15-1}
We use the rational shifts of Chapter~\ref{ch:shifts} to make a family of additive maps invariant modulo a common subgroup. The modules carry right actions. An integral group ring element may have arbitrarily large coefficients. Its support length controls which rational identities can be read modulo one. For bounds on real values we use a second expression for the same action on a small subspace.

\leavevmode\phantomsection\label{hyp:17-6-target}%
Let $X\to\infty$, $K=\log X$, $W>0$, $R=e^W$, $\log K=o(W)$ and $W=o(K)$. Fix $C\Ge1$ and $0<\eta\Le1$. Let $\mathcal O$ be a set of at most $X^6$ indices with probability $\nu$.

The target is a finite abelian group $M$ with $\log|M|\Le X$, generators $\mathcal B$ and surjective homomorphisms $\pi_Q:M\to M_Q$ for $Q\in\mathcal O$, with $\exp M_Q\Le R^C$.

For any nonzero $y\in M$ which is a signed sum from $\mathcal B$ of length at most $X^{160}$ assume
\begin{equation}\label{eq:target-detection}
 \nu\{Q:\pi_Q(y)\ne0\}\Ge\eta.
\end{equation}
Define
\begin{equation}\label{eq:kernel-exponent}
 \begin{aligned}
      &\rho=X^{-40},\qquad
       \Psi=\Psi(\mathcal B,\rho),\qquad
       U=\bigcap_{\psi\in\Psi}\ker\psi,\\
      &b_p=\max\{a\Ge0:\nu\{Q:p^a\mid\exp M_Q\}\Ge\eta\},
         \qquad E=\prod_{p\ {\mathrm{prime}}} p^{b_p}.
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:17-6-target-kernel}
Any $y$ with $\norm{\psi(y)}_{\mathbb T}<1/8$ for all $\psi\in\Psi$ is a signed sum from $\mathcal B$ of length at most $X^{85}$. In particular this holds throughout $U$. Moreover
\begin{equation}\label{eq:kernel-intersection}
 \log E\Le CW/\eta,\qquad EU=0,\qquad U\cap EM=0.
\end{equation}
\end{lemma}
\begin{proof}
The short sum assertion is Lemma~\ref{lem:17-2-short-sums}. By \eqref{eq:kernel-exponent}, for each prime $p$ the mean valuation at $p$ of $\exp M_Q$ is at least $\eta b_p$. Summing with weights $\log p$ gives the bound on $E$. If $u\in U$ has order $p^a>1$, the nonzero element $p^{a-1}u$ belongs to $U$, so is detected on mass at least $\eta$. On each detecting index $p^a\mid\exp M_Q$, giving $a\Le b_p$. Taking the primary components gives $EU=0$.

If $U\cap EM$ were nonzero it would contain some $Ey$ of prime order $p$. Wherever $\pi_Q(Ey)\ne0$, the order of $\pi_Q(y)$ is divisible by $p^{b_p+1}$. These indices have mass less than $\eta$, contradicting detection.
\end{proof}

\leavevmode\phantomsection\label{hyp:17-6-variable}%
Let $F=\langle S\rangle$ be a finite soluble group with $1\in S=S^{-1}$, $\log|F|\Le X$ and $\operatorname{dl}F\Le CW$. Write $\mathcal F$ for the free group on letters marked by $S$, mapping onto $F$. Use the word and group ring notation of Section~\ref{sec:pp-14-2}.

Let $D$ be a finite abelian right $F$-module with $\log|D|\Le X$, generated by the translates of a set $\mathcal X$. It has surjective module maps $D\to D_Q$ with $B_Q$ the corresponding action image of $F$ on $D_Q$. Assume
\begin{equation}\label{eq:15-images}
 \log |D_Q|\Le R^C,\qquad
 \exp D_Q\Le R^C,\qquad \exp B_Q\Le R^C.
\end{equation}
For each $O$, the map $F\to B_O\times B_Q$ is onto except for $Q$ of total mass at most $\eta/8$.

Take a family $\mathcal L\subset\operatorname{Hom}(D,M)$ such that $\pi_Q\circ l$ factors through $D_Q$ for all $l\in\mathcal L$ and all $Q$. The maps $l$ need only be additive. Fix
\[
 N=\lfloor X^{80}\rfloor,\qquad
 \mathcal H=\{xa:x\in\mathcal X,\ a\in\mathcal F,\ |a|\Le N\}.
\]
Assume, with $\rho\Le\sigma\Le X^{-30}$, that
\begin{equation}\label{eq:15-characters}
 0<\max_{x\in\mathcal H,\ l\in\mathcal L,\ \psi\in\Psi}
              \norm{\psi(l(x))}_{\mathbb T}\Le\sigma.
\end{equation}

\begin{lemma}\label{lem:17-6-separate-character}
Use the parameters $X,R,W,C,\eta,\mathcal O,\nu$ fixed at the start of this section. Let a finite group $G$ be generated by a symmetric set $Y$ of size at most $10X$. For a fixed $C_1\Ge C$ suppose it acts on finite abelian groups $D_Q$ with $\log|D_Q|,\exp D_Q\Le R^{C_1}$. Write $G_Q$ for its action images. For each $O$, suppose $G\to G_O\times G_Q$ is onto except for $Q$ of mass at most $\eta/8$.

Let $G$ also act on a complex space $V_0$ of dimension at most $2X$. Suppose this image is abelian of exponent $1<n\Le R^{C_1}$ and contains a constituent character $\chi$ of order $n$.

There is an integral combination $B$ of words in $Y$ of length at most $X^9$ acting as zero on $D_Q$ except on mass at most $\eta/8$. Its action on $V_0$ is nonzero on the $\chi$-space and admits a second integral expression with sum of absolute coefficients at most $X^2$ and word lengths at most $X^2$.
\end{lemma}
\begin{proof}
\emph{A character of prime order.} Choose $q^a$ exactly dividing $n$, with $q$ prime and $a\Ge1$. Take $P$ a Sylow $q$-subgroup of $G$. Put
\[
 H=\langle z^{q^{a-1}}:z\in P\rangle,
       \qquad H_0=H\cap\ker\chi.
\]
The abelian image of $H$ on $V_0$ has exponent $q$ and $[H:H_0]=q$, since the Sylow image in a quotient is Sylow. Choose $u\in H\setminus H_0$. On a pair with joint surjectivity, $P$ surjects onto the product of its two action images. Passing to the power subgroups preserves this property. If $(H_0)_Q\ne H_Q$ then the map $H\to H_Q$ has kernel contained in $H_0$ by the prime index. Thus $\chi|_H$ factors through $H_Q$. Any two such indices fail joint surjectivity, so the total exceptional mass is at most $\eta/8$ by fixing one such index, if one exists.

\noindent\emph{Two averages with the same fixed space.} Write $e_0$ for the projection on the $H_0$-fixed vectors of $V_0$ along the other character spaces. In the integral group ring let
\[
 B_1=\Bigl(\sum_{x\in H_0}[x]\Bigr)([u]-[1]).
\]
On every remaining $D_Q$ this is zero by reindexing the sum in the image. On $V_0$ it acts as $|H_0| e_0(u-I)$. Put $k=\lceil\log_q(4X)\rceil$. The nontrivial $H_0$-characters occurring on $V_0$ have order $q$. For $k$ independent uniform elements $x_i\in H_0$, the probability that one of these characters is trivial on every $x_i$ is at most $2X q^{-k}\Le1/2$. Fix a choice avoiding this. Then
\begin{equation}\label{eq:15-average}
 B_2=\prod_{i=1}^k\Bigl(\sum_{j=0}^{q-1}[x_i^j]\Bigr)([u]-[1]),
\end{equation}
where the final difference occurs only once. On $V_0$ this acts as $q^k e_0(u-I)$.

Let $E_0$ be the least common multiple of the parts of the exponents of $D_Q$ coprime to $q$. The number $|H_0|$ is a power of $q$, so $\gcd(|H_0|,E_0 q^k)$ divides $q^k$. Choose integers $c_1,c_2$ with $c_1 |H_0|+c_2 E_0 q^k=q^k$ and set
\[
 b=\lceil C_1 W/\log q\rceil,\qquad
 B_*=q^b(c_1B_1+c_2E_0 B_2).
\]
The second term annihilates every $D_Q$ by its scalar factor. Thus $B_*$ vanishes away from the exceptional indices. On $V_0$ it agrees with $q^b B_2$ by \eqref{eq:15-average}, nonzero on the $\chi$-space. This latter expression has sum of absolute coefficients at most
\[
 2q^{b+k}\Le 8X q^2 R^{C_1}\Le 8X R^{3C_1}<X^2.
\]
In the abelian image, reducing generator powers gives each element a word of length at most $|Y|n<X^2$.

\noindent\emph{Simultaneous representation by short words.} Let $C_j$ be the additive subgroup generated by the joint images of all words in $Y$ of length at most $j$ in
\[
 \bigl(\bigoplus_Q\operatorname{End}(D_Q)\bigr)
                  \oplus\operatorname{End}_{\mathbb C}(V_0).
\]
The projection onto the last summand stabilizes by $j=\lfloor X^2\rfloor$. The first summand has logarithmic order at most $X^6 R^{2C_1}/\log 2\Le X^7$, since at most $\log_2|D_Q|$ generators suffice for each $D_Q$.

Once the last projection has stabilized, strict enlargement of $C_j$ strictly enlarges its intersection with the first summand, by subtracting a previous element with matching last projection. Equality $C_{j+1}=C_j$ makes the subgroup closed under right multiplication by $Y$, so all later groups are equal. Therefore by $j=\lfloor X^9\rfloor$ the group contains the joint image of $B_*$. Choose the corresponding linear combination $B$ of words. This preserves the two actions simultaneously and requires no bound on the coefficients in this last expression.
\end{proof}

\begin{lemma}\label{lem:17-6-local-relation}
For the target $M$ and module $D$ above, apply Lemma~\ref{lem:17-2-shift-space} to $D$, with $\mathcal P=\{\psi\circ l:\psi\in\Psi,\ l\in\mathcal L\}$, and use its $r,L,V,v_x,T$. The space $V$ is nonzero. The following assertions hold.
\begin{enumerate}
\item If a group ring element $P$ of support length at most $2L$ acts as zero on $D_Q$ except for $Q$ of mass less than $\eta$, and
\[
 |(v_xT_aP(T)T_z)_{1,\chi}|<1/8
 \quad(x\in\mathcal X,\ |a|,|z|\Le r,\ \chi\in\mathcal P),
\]
then $P(T)=0$.
\item Put $D_0=\lceil R^{4C}\rceil$. For every $|b|\Le X^{12}$ the matrix $T_b$ has at most $D_0$ distinct eigenvalues. Their orders are at most $2D_0^2$, and all Jordan sizes are at most $D_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Testing all columns.} The positive maximum in \eqref{eq:15-characters} gives a nontrivial character in $\mathcal P$, so the space is nonzero. For $x,a,z,l$ in these ranges put $y=l(xaP[z])$. The congruence \eqref{eq:shift-congruence} gives $\norm{\psi(y)}_{\mathbb T}<1/8$ for every $\psi\in\Psi$. By Lemma~\ref{lem:17-6-target-kernel} $y$ is a short sum, and its images in $M_Q$ vanish except on mass less than $\eta$ because $D\to D_Q$ is equivariant and $\pi_Q\circ l$ factors through $D_Q$. Thus \eqref{eq:target-detection} gives $y=0$.

Each entry in the displayed test is therefore an integer of absolute value less than $1/8$, hence zero. The rows $v_xT_a$ span $V$ and the indicated columns separate rows. This proves the first assertion.

\noindent\textup{(2)}\enspace \emph{An annihilator of every short shift.} Use Lemma~\ref{lem:17-3-short-relation} with parameter $R^C$ to obtain a monic polynomial $f$ of degree below $D_0$. It gives $f([b])=0$ on all $D_Q$ since the order of the image of $b$ on each $D_Q$ divides $\exp B_Q\Le R^C$. Its support length is at most $D_0 X^{12}<L$. For $|a|,|z|\Le r$ each term $v_xT_aT_b^i$ read at $(z,\chi)$ is bounded by $\sigma$ by the coordinate formula, and $D_0\sigma<1/8$. Thus part~1 gives $f(T_b)=0$.

All powers of $T_b$ up to $\lfloor X^6\rfloor$ have norm $\Le\exp(O(X^2))$ in the basis of Lemma~\ref{lem:17-2-shift-space}, because their word lengths are at most $X^{18}<L$. Since $D_0=X^{o(1)}$, Lemma~\ref{lem:17-3-finite-frequencies} proves part~2.
\end{proof}

\begin{lemma}\label{lem:17-6-one-variable}
For the target $M$, the module $D$ and the family $\mathcal L$ above, there is $P\in\mathbb Z[\mathcal F]$ of support length at most $N$ such that
\[
 \begin{aligned}
      0&<\max_{x\in\mathcal H,\ l\in\mathcal L,\ \psi\in\Psi}
                  \norm{\psi(l(xP))}_{\mathbb T}\Le\sigma,\\
      &l((xg-x)P)\in U
          \qquad(x\in D,\ g\in F,\ l\in\mathcal L).
 \end{aligned}
\]
The same bounds on the maximum hold with $\mathcal H$ replaced by $\mathcal X$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Words for the derived series.} Keep the rational representation and the notation of Lemma~\ref{lem:17-6-local-relation}. Regard the rational matrices also as acting on complex coordinate columns by left multiplication. A coordinate functional on rows, such as evaluation at $(1,\chi)$, is represented by a column.

Put $d=\operatorname{dl}F$. Start with $S_0$ the letters and their inverses. Inductively let $S_{i+1}$ consist of the conjugates of $[s,t]$ for $s,t\in S_i$ by words of length at most $\lceil4X\rceil$, together with their inverses. We use $[s,t]=sts^{-1}t^{-1}$.

The image of $S_i$ generates $F^{(i)}$. Indeed when a set generates a normal subgroup, the normal closure in $F$ of its pairwise commutators equals the derived group of that subgroup. Conjugating through length $\lceil4X\rceil$ suffices, since equality of two successive generated subgroups implies normality and there are at most $\log_2 |F|$ strict increases. The lengths of these words are $O(X4^i)<X^2$ for $i\Le d$.

Choose a symmetric $Y_i\subseteq S_i$ of size at most $10X$ that still generates $F^{(i)}$ in $F$ and whose common fixed subspace of columns equals that of $S_i$. At most $\log_2|F|$ choices suffice for generation and at most $\dim V\Le 2X$ for the fixed subspace, before adjoining inverses.

\noindent\textup{(2)}\enspace \emph{Induction on the columns.} Descend through $i=d-1,\ldots,0$. After $j=d-1-i$ steps we have a group ring element $P$ of support length at most $jX^{20}$ with
\begin{equation}\label{eq:15-nonzero}
 P(T)\ne0,\qquad (T_s-I)P(T)=0\quad(s\in S_{i+1}).
\end{equation}
Put $A_j=r+L-jX^{25}$. Maintain the estimate
\begin{equation}\label{eq:15-control}
 |(v_xT_aP(T)T_z)_{1,\lambda}|\Le\sigma
 \quad (x\in\mathcal X,\ |a|\Le A_j,\ |z|\Le r,\ \lambda\in\mathcal P).
\end{equation}
Initially $P=[1]$. Each member of $S_d$ is trivial in $F$ and has length below $L$, so Lemma~\ref{lem:17-2-shift-space} gives $T_s=I$ there. The bound in \eqref{eq:15-control} follows by reading $v_xT_a$ at the column $(z,\lambda)$. In particular one need not represent $az$ as a row index. At every stage $A_j>r+X^{30}$ since $L=\lfloor N/X^3\rfloor$ and $d=O(W)$.

Let $V_1$ be the span of the columns $T_uP(T)w$ for arbitrary columns $w$ and $|u|\Le\lceil2X\rceil$. This span is invariant under every $T_g$, since the spans obtained by increasing the word bound stabilize by the dimension bound. On $V_1$ the matrices from $S_i$ commute. Indeed $u^{-1}[s,t]u\in S_{i+1}$ for $s,t\in S_i$ and every $u$ in this range. Thus $T_{[s,t]}$ fixes each of the indicated columns.

\noindent\textup{(3)}\enspace \emph{Estimating a polynomial in a shift.} On $V_1$ the commuting family from $Y_i$ satisfies Lemma~\ref{lem:17-3-joint-witness} with $D_0$ in place of $D$. Every word in $Y_i$ of length at most $X^5$ has original length below $X^{12}$, so this follows from part~2 of Lemma~\ref{lem:17-6-local-relation}.

Choose a joint character $\chi$ maximizing the product of order $n$ and length $h$ there. Take the corresponding word $b$ and polynomial $p$ of Lemma~\ref{lem:17-4-joint-projection}. The original length of $b$ is at most $X^2D_0^{10}<X^4$. Write $V_0=p(T_b)V_1$. The $Y_i$ image on $V_0$ is abelian of exponent dividing $n$ and contains the character $\chi$.

Choose a word $u_0$ of length at most $\lceil2X\rceil$ and set
\[
 P'=p([b])[u_0]P.
\]
By the spanning property of $V_1$ we can choose $u_0$ so that some column of $P'(T)$ has nonzero component in the $\chi$-space. The support length of $P'$ is at most $(j+1)X^{20}$ since $\deg p\Le10D_0^6$.

For $|a|\Le A_j-X^{22}$, $|z|\Le r$, examine
\[
 (v_x T_a T_b^\ell T_{u_0}P(T)T_z)_{1,\lambda},
             \qquad 0\Le\ell\Le X^6.
\]
This has absolute value at most $\sigma$ by \eqref{eq:15-control}, since $|ab^\ell u_0|\Le A_j$. The column on the right of $T_b^\ell$ is in $V_1$. Applying \eqref{eq:projected-coefficient} of Lemma~\ref{lem:17-4-peak-estimate} on this space gives
\[
 |(v_x T_a P'(T)T_z)_{1,\lambda}|
    \Le
    \begin{cases}
       D_0^{34}\sigma & h=1,\\
       X^{-4(h-1)}\sigma & h\Ge2.
    \end{cases}.
\]
If $n=1$ and $h\Ge2$, then $V_0$ is pointwise fixed by $Y_i$, hence by $S_i$. The new element $P'$ satisfies the next induction conditions because $A_{j+1}\Le A_j-X^{22}$. If $n=h=1$, all joint characters on $V_1$ have order and length one by maximality. Then $Y_i$ already fixes $V_1$ pointwise and we keep $P$ unchanged. This retains $\sigma$ in \eqref{eq:15-control}.

\noindent\textup{(4)}\enspace \emph{Excluding nontrivial characters.} Suppose $n>1$. Form $G$ as the joint image of the group generated by $Y_i$ in its actions on all $D_Q$ and on $V_0$. Here and for group rings, products act from the right on $D_Q$ and by matrix multiplication on columns of $V_0$ from the left. Both conventions preserve the indicated order of the factors in the group ring.

This group is finite. Its projection to the finite actions is a quotient of $F^{(i)}$, and its action on $V_0$ is abelian of exponent dividing $n$ with finitely many generators. The action image on $D_Q$ is $B_Q^{(i)}$, and pairwise surjectivity for these images holds on every pair for which it holds for $F$, since derived groups commute with surjections and direct products. We may use Lemma~\ref{lem:17-6-separate-character} with $C_1=20C$, as $n\Le2D_0^2\Le R^{20C}$. In fact $\dim V_0\Le 2X$, and $\chi$ has order $n$, so the exponent on $V_0$ equals $n$.

Let $B$ be the resulting combination, lifting each word in $Y_i$ to $\mathcal F$. It has support length at most $X^{11}$. Its action on $V_0$ is nonzero on the $\chi$-space and preserves all character spaces. Thus $B(T)P'(T)\ne0$. Yet for every test with $|a|,|z|\Le r$,
\[
 |(v_xT_a B(T)P'(T)T_z)_{1,\lambda}|
               \Le X^2 D_0^{34}\sigma<1/8.
\]
Indeed $P'(T)T_z$ maps every column into $V_0$. There we can substitute the other expression for $B$ with sum of absolute coefficients at most $X^2$, each term of original length at most $X^4$. The estimate of step~3 applies to each term since $r+X^4\Le A_j-X^{22}$.

Now $BP'$ has support length less than $2L$ and acts as zero on $D_Q$ except for mass less than $\eta/2$. Part~1 of Lemma~\ref{lem:17-6-local-relation} forces $B(T)P'(T)=0$, a contradiction. This proves the induction step.

\noindent\textup{(5)}\enspace \emph{Reading the final coefficient.} At the end \eqref{eq:15-nonzero} gives $P(T)\ne0$ and $T_sP(T)=P(T)$ for every letter $s$, hence $T_aP(T)=P(T)$ for every word $a$. The same conclusion holds if $d=0$ by the initial conditions. The spanning and separation assertions give $x\in\mathcal X$, $|z_0|\Le r$, $\psi\in\Psi$, $l\in\mathcal L$ such that
\[
 0<|(v_xP(T)T_{z_0})_{1,\psi\circ l}|\Le\sigma.
\]
The upper bound holds for all $x,\psi,l$. Use $P[z_0]$ as the output, of support length at most $d X^{20}+r<N$. By \eqref{eq:shift-congruence} these values read the desired characters modulo one, so the strict lower bound survives.

For any generator $s$ and any $y\in D$, $l(y([s]-[1])P[z_0])$ belongs to $U$. Indeed it suffices by generation to use $y=xa$ with $|a|\Le\lceil2X\rceil$. The same congruence evaluates its characters in $\Psi$ using $(T_s-I)P(T)=0$. In both applications of \eqref{eq:shift-congruence}, keep $z_0$ as the final coordinate word. The middle operators $P$ and $([s]-[1])P$ have support length at most $2L$. Telescoping over letters now gives the assertion for any $g\in F$. In particular on all translates of a seed the character values agree with those on the seed itself.
\end{proof}

\section{Detecting a derived quotient}\label{sec:pp-15-2}
We descend from one abelian quotient of a derived group to a function of many variables on the original generating set. There is just one scalar multiplier at the top. Invariance in each variable lets every commutator substitution descend to an abelian quotient.

\begin{lemma}\label{lem:17-7-many-variables}
Keep $M,D$, the actions, the local images and the translates of Section~\ref{sec:pp-15-1}. In place of the family $\mathcal L$ and \eqref{eq:15-characters}, take a map $\tau:D^m\to M$, additive in each variable, with $m\Ge1$. Suppose each $\pi_Q\tau$ factors through $D_Q^m$. Assume
\[
 0<\max_{\mathbf x\in\mathcal H^m,\ \psi\in\Psi}
          \norm{\psi(\tau(\mathbf x))}_{\mathbb T}\Le\sigma,
          \qquad \rho\Le\sigma\Le X^{-30}.
\]
Take $c=E$, or take $c=1$ if the values are already in $EM$. There are integral group ring elements $P_1,\ldots,P_m$ of support length at most $N$ such that
\[
 T(x_1,\ldots,x_m)=c\,\tau(x_1P_1,\ldots,x_m P_m),
\]
takes values in $EM$ and is $F$-invariant in each variable separately. Each $\pi_Q T$ still factors through $D_Q^m$. The same strict lower and weak upper bounds for the maximum hold for $T$, with $c\sigma$ replacing $\sigma$.
\end{lemma}
\begin{proof}
Process the variables one at a time. In the current map fix all the other variables to arbitrary members of $\mathcal H$, obtaining a family of additive maps in the selected variable. Their projected maps factor through $D_Q$. Apply Lemma~\ref{lem:17-6-one-variable} to this family and precompose that variable by the resulting operator. Both the positive lower bound and the upper bound $\sigma$ persist for the new map on $\mathcal H^m$. The operators on $D$ induce operators on each $D_Q$ by equivariance.

Changing the selected input from $x$ to $xg$ now changes the output by an element of $U$. This holds for the other inputs in $\mathcal H$, hence for all inputs by additivity since $\mathcal H$ generates $D$. Indeed the translates generate and the generated subgroups stabilize by $\lceil2X\rceil$ steps because $\log |D|\Le X$. Thus later changes in other variables preserve the assertion for every processed variable.

Finally multiply by $c$. In the case $c=E$ this kills the errors by \eqref{eq:kernel-intersection}. In the other case the errors belong to $EM\cap U=0$ by the same identity. Since $\log E\Le CW/\eta=o(K)$, one has $E\sigma<1/2$. Thus at least one tested character value remains nonzero after multiplication, with all values bounded in distance by $c\sigma$.
\end{proof}

\leavevmode\phantomsection\label{def:17-7-primary-part}%
For an element $x$ of a finite group and a prime $p$, write $x_p$ for the component of $x$ in the Sylow $p$-subgroup of $\langle x\rangle$ in its direct product decomposition. Thus $x_p$ is a power of $x$ and maps to the corresponding part under any homomorphism.

\begin{lemma}\label{lem:15-2-prime-tree}
In a soluble transitive permutation group $P$ of degree $r$, put $p$-elements at the leaves of a complete binary tree of depth $j$. At each internal vertex take arbitrary conjugates of both child values in $P$, then the cyclic $p$-part of their commutator. A nonidentity root implies $j\log p\Le C_1\log r$ for an absolute $C_1$.
\end{lemma}
\begin{proof}
Use the maximal chain of partitions in Lemma~\ref{lem:17-1-orbit-exponent}. Write $r_i$ for the number of children of a parent at stage $i$ and $D_i$ for the corresponding primitive group. In each $D_i$ choose a normal series with elementary abelian factors, by repeatedly taking a minimal normal subgroup in the residual soluble quotient. Transport it to every parent. All choices of transport differ by a parent stabilizer, so the series is well defined there.

The successive action kernels of $P$ have sections in the products of these copies of $D_i$. Intersect each section with products of corresponding series terms and pull back. The series is normal in $P$ since conjugation permutes parents by the chosen transport. The number of layers of characteristic $p$ is at most
\[
 \sum_i v_p(|D_i|)\Le C_1\log r/\log p,
\]
by Lemma~\ref{lem:17-1-primitive-order} and $\prod_i r_i=r$. At any height all values are $p$-elements. They pass through a layer of different characteristic automatically. One further height passes through any abelian layer by normality, with the resulting $p$-parts still in the next subgroup. This proves the bound.
\end{proof}

\begin{lemma}\label{lem:17-7-detect-quotient}
Let $X$ tend to infinity and put $K=\log X$, $W>0$, $R=e^W$, $\log K=o(W)$ and $W=o(K)$. Let $F=\langle S\rangle$ be a finite soluble permutation group with $1\in S=S^{-1}$ and $\log|F|\Le X$, acting faithfully on a union of at most $X^6$ orbits of size at most $R$.

The orbits have a probability $\nu$. Use $F_Q$ for the action image on $Q$, with the same notation for subgroups. For a fixed $0<\eta\Le1$, suppose for each $O$ that $F\to F_O\times F_Q$ is onto except for $Q$ of mass at most $\eta/8$.

Write $F_i=F^{(i)}$. Let $C_1$ be the absolute constant of Lemma~\ref{lem:15-2-prime-tree}, and take an integer $0\Le j<\operatorname{dl}F$ with $j^2\log 2>C_1 W$. Suppose $L_0\triangleleft F$ with $F_{j+1}\Le L_0\Le F_j$ satisfies
\begin{equation}\label{eq:quotient-detection}
 x\in F_j\setminus L_0,\quad |x|_S\Le X^{245}
 \quad\Longrightarrow\quad
 \nu\{Q:x_Q\notin (L_0)_Q\}\Ge\eta.
\end{equation}
Then every element of $F_j/L_0$ has a representative of $S$-length at most $X^{240}$.
\end{lemma}
\begin{proof}
\emph{Local groups and seed sets.} By \eqref{eq:transitive-exponent} one has $\operatorname{dl}F\Le CW$ and $\exp F_Q\Le R^C$ with an absolute $C$, since $F$ embeds in the product of its orbit images. Increase $C$ to ensure $\log |F_Q|\Le R\log R\Le R^C$. Set
\[
 D_i=F_i/F_{i+1},\qquad D_{i,Q}=(F_i)_Q/(F_{i+1})_Q,
 \qquad M=F_j/L_0,\qquad M_Q=(F_j)_Q/(L_0)_Q.
\]
The right action on the $D_i$ sends $x$ to $a^{-1}xa$ under $a\in F$, hence is conjugation by $a^{-1}$ in the convention $x^a=axa^{-1}$. Each $D_i\to D_{i,Q}$ is equivariant. The bounds in \eqref{eq:15-images} hold by passage to sections, and joint surjectivity passes to the local action images.

For $q\Le R$ prime set $a_q=\lfloor\log R/\log q\rfloor$. Take $N=\lfloor X^{80}\rfloor$ and form sets in the actual group by
\begin{equation}\label{eq:15-seeds}
 \begin{aligned}
   Z_0&=S\cup\{s^{q^{a_q}}:s\in S,\ q\Le R\text{ prime}\},\\
   Z_i^*&=\{a^{-1}xa:x\in Z_i,\ |a|_S\Le N\},\\
   Z_{i+1}&=\{[x,y]:x,y\in Z_i^*\}.
 \end{aligned}
\end{equation}
Each $Z_i^*$ generates $F_i$. Indeed $Z_0$ generates $F$, and if $Z_i^*$ generates $F_i$, the normal closure of $Z_{i+1}$ in $F$ equals $F_{i+1}$. Length $N$ suffices for the conjugating elements by the successive doubling argument, since $N>\log_2 |F|$.

If the length bound for $Z_i^*$ is $l_i$, we may use $l_0=R+2N$ and $l_{i+1}=4l_i+2N$. Thus all these lengths are at most $X^{81}$ for $i\Le j$.

Denote the respective images of $Z_i,Z_i^*$ on $D_i$ by $\mathcal X_i,\mathcal H_i$. For the target $M$ take $\mathcal B$ to be the image of $Z_j^*$. It generates $M$. A signed sum of length $\Le X^{160}$ from it lifts to an element of $F_j$ of length at most $X^{241}$, so \eqref{eq:quotient-detection} gives \eqref{eq:target-detection}. Use the resulting $\Psi,U,E,\rho$.

\noindent\emph{Replacing one variable by a commutator.} If $\Psi$ has only the trivial character, each element of $M$ is a signed sum from $\mathcal B$ of length at most $X^{85}$ by Lemma~\ref{lem:17-6-target-kernel}. This gives length at most $X^{166}$. Otherwise a nontrivial character occurs in $\Psi$. The natural quotient $\tau_j:D_j\to M$ satisfies the hypothesis of Lemma~\ref{lem:17-7-many-variables} with one variable and $\sigma=\rho$, because $\mathcal B$ generates $M$. Use $c=E$ to obtain $T_j$.

Descend from $i=j$ to $i=0$. At stage $i$ we have
\[
 T_i:D_i^{m_i}\to EM,\qquad m_i=2^{j-i},
\]
additive and $F$-invariant in each slot, factoring locally through $D_{i,Q}^{m_i}$ upon projection to $M_Q$. Its maximum tested distance on $\mathcal H_i^{m_i}$ is positive and at most $E\rho\Le X^{-30}$. For $i>0$, substitute into each slot the operation
\[
 (x,y)\mapsto [x,y]F_{i+1},\qquad x,y\in F_{i-1}.
\]
This defines a map $\tau_{i-1}$ on $D_{i-1}^{2m_i}$, additive in each variable. Indeed invariance means $T_i$ factors in that slot through $F_i/[F_i,F]$. Modulo $[F_i,F]$ the group $F_i$ is central, so the commutator of two members of $F_{i-1}$ is multiplicative in each argument and unchanged by multiplying either argument by a member of $F_i$.

The same reasoning is valid after projection to $M_Q$. The induced map on $D_{i,Q}^{m_i}$ is separately invariant under $F_Q$, since the input maps and $F\to F_Q$ are surjective. Thus $\pi_Q\tau_{i-1}$ factors through the required local variables. By \eqref{eq:15-seeds}, on $\mathcal H_{i-1}^{2m_i}$ the commutators range independently through $\mathcal X_i$. Invariance gives exactly the same set of outputs on $\mathcal X_i^{m_i}$ as on $\mathcal H_i^{m_i}$. Hence the positive maximum and the bound $E\rho$ persist. Apply Lemma~\ref{lem:17-7-many-variables} with $\sigma=E\rho$ and $c=1$ to obtain $T_{i-1}$. This completes the descent.

\noindent\emph{A large prime in a character value.} Compose $T_0$ with the quotient maps from $F$ and a character $\psi\in\Psi$ giving a nonzero value on the tested inputs. This gives a map $\beta:F^{2^j}\to\mathbb T$ which is a homomorphism in each slot. On inputs from $Z_0$ all distances to zero are bounded by $E\rho<1/R$. By generation there is a tuple from $S$ with value $v\ne0$.

For every prime $q$, the $q$-part of any element order in $F$ is at most $R$, since each cycle has length at most $R$ on every orbit and the action is faithful. This also holds for the order of $v$, a homomorphic image with the other inputs fixed.

If all its prime divisors were at most $2^j$, keep one of them, say $p$. Assign a distinct slot to each other prime divisor $q$. There are enough slots since there are at most $2^j$ such primes. Replace each assigned input by its $q^{a_q}$th power. The resulting tuple belongs to $Z_0^{2^j}$. Its value is $v$ multiplied by the product of these powers, so has nontrivial $p$-power order at most $R$. Its distance to zero is at least $1/R$, a contradiction.

Thus some prime $p>2^j$ divides the order of $v$. Replacing each original input by its cyclic $p$-part preserves the nonzero $p$-component of $v$, since the map in each variable is a homomorphism.

\noindent\emph{Recovering a tree in the group.} Suppose $T_i$ on inputs represented by $p$-elements of $F_i$ has character value with nonzero $p$-component. If $i<j$, expand the integral operators used to form $T_i$ from $\tau_i$. By additivity in each variable, the value is an integer combination of values of $T_{i+1}$ whose inputs are represented by commutators of pairs of conjugates of these elements. At least one summand still has a nonzero $p$-component after applying the character. Taking the cyclic $p$-part of each such commutator preserves this property.

Starting at $i=0$ gives $j$ successive heights and a single nonidentity $p$-element of $F_j$ at the root. Choose an orbit on which this element acts nontrivially. Restriction to the orbit respects commutators, conjugations and cyclic primary parts. By Lemma~\ref{lem:15-2-prime-tree} we obtain $j\log p\Le C_1 W$, contradicting $j\log p>j^2\log 2$.
\end{proof}

\section{A nilpotent derived subgroup}\label{sec:pp-15-3}
We first prove a coprime action criterion for a soluble group with many independent pairs of quotient maps. A descending induction through the derived series will supply the support condition in that criterion for every element of a suitable derived subgroup.

\begin{lemma}\label{lem:17-8-coprime-support}
Let $G$ be a finite soluble group with a family of quotients $G_Q$ on a finite probability space of indices. Suppose each nonidentity element is nontrivial in the quotients on mass at least $\kappa>0$. For each index $O$ suppose $G\to G_O\times G_Q$ is onto except for $Q$ of mass at most $\epsilon<\kappa$. Then $G$ is nilpotent.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Centralizing normal subgroups of coprime order.} Let $U$ be a Sylow $q$-subgroup and $M$ a normal $p$-subgroup of $G$, where $p\ne q$. We show $[U,M]=1$. Take $M_0=M$ and $M_{i+1}=M_i^p[M_i,M_i]$. This series terminates at one, since every nontrivial finite $p$-group has a quotient of order $p$. If the assertion fails, take the last $i$ with $[U,M_i]\ne1$ and put $V=M_{i+1}$.

The group $U$ fixes $V$ pointwise. Its action on the elementary abelian group $M_i/V$ must be nontrivial. Otherwise for $y\in U$ and $x\in M_i$ the commutator $[y,x]$ lies in $V$ and $[y^k,x]=[y,x]^k$ for positive integers $k$, by pointwise fixation. Taking $k=|y|$ would give $[y,x]=1$ by coprimality.

Over $\mathbb F_p$ average a projection onto any $U$-invariant subspace over $U$. Thus choose a simple submodule $D\Le M_i/V$ with nontrivial action. Take $y\in U$ and $x\in M_i$ with $xV\in D$ moved by $y$. Then $z=[y,x]\ne1$.

If the natural map $D\to (M_i)_Q/V_Q$ is zero, we have $x_Q\in V_Q$, so $z_Q=1$. At every other index the map is injective by simplicity, and the action of $U$ on $D$ factors through $U_Q$.

At least one such injection occurs, say at $O$, by support of $z$. For every $Q$ with $G\to G_O\times G_Q$ onto, $U$ surjects onto $U_O\times U_Q$, since Sylow images are Sylow and a Sylow subgroup of a direct product is the product of its two images. A nontrivial action cannot factor through both projections of this product. Thus $z$ has support at most $\epsilon$, a contradiction.

\noindent\textup{(2)}\enspace \emph{Applying solubility.} Write $D_*=\prod_p O_p(G)$, where $O_p(G)$ is the largest normal $p$-subgroup. Distinct factors centralize each other since their commutators lie in the intersection. If $D_*<G$, take a nontrivial elementary abelian minimal normal subgroup $B/D_*$ of $G/D_*$, of characteristic $q$.

For a Sylow $q$-subgroup $U_0$ of $B$, step~1 gives centralization of $\prod_{p\ne q} O_p(G)$ by $U_0$. This product is a normal Hall $q'$-subgroup of $B$, so $B$ is its direct product with $U_0$.

Then $U_0$ is characteristic in $B$, hence normal in $G$, although it strictly contains $O_q(G)$. This contradiction gives $G=D_*$ and proves nilpotence.
\end{proof}

\begin{proposition}\label{prop:17-8-short-tail}
Let $X\to\infty$, $K=\log X$, $W'=\log R$, $\log K=o(W')$ and $W'=o(K)$. Let $A=\langle Z\rangle$ be a faithful soluble permutation group on at most $X^5$ points, with $1\in Z=Z^{-1}$ and $\log |A|\Le X^5$.

Give the points an invariant probability $\nu$ and a partition into $A$-invariant sets $O$ of size at most $R$. Use $A_O$ for the induced permutation group on $O$, and $\nu$ also for the probability induced on the partition.

Fix $0<\kappa\Le1$. Suppose every $1\ne g\in A$ with $|g|_Z\Le X^{3000}$ moves points of mass at least $\kappa$. For each $O$, suppose $A\to A_O\times A_Q$ is onto except for $Q$ of total mass at most $\kappa/100$.

Take $J=\lceil C_2\sqrt{W'}\rceil$ for any fixed $C_2>\sqrt{C_1/\log 2}$ with $C_1$ from Lemma~\ref{lem:15-2-prime-tree}. Then $A^{(J)}$ is nilpotent with exponent at most $R^{O_\kappa(1)}$, and every one of its elements has $Z$-length at most $X^{20}$.
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{An integer bounding the exponent of each subgroup with short representatives.} Refine the partition to actual $A$-orbits, using their point masses. For each refined $O$ the pair assertion holds except possibly over the original exceptional sets for its parent, so the same bound holds. A permutation moving point mass at least $\kappa$ acts nontrivially on orbits of total mass at least $\kappa$.

Put $A_j=A^{(j)}$ and $s=\operatorname{dl}A$. By \eqref{eq:transitive-exponent}, $\log\exp A_O\Le C W'$ and $s\Le C W'$ for an absolute $C$. The latter follows by embedding $A$ in the product. We may assume $s>J$. Define
\[
 b_p=\max\{a\Ge0:\nu\{O:p^a\mid\exp A_O\}\Ge\kappa\},
       \qquad D=\prod_p p^{b_p}.
\]
Then $\log D\Le C W'/\kappa$ by summing the mean prime valuations. In particular $D=X^{o(1)}$.

If every member of a subgroup $H\Le A$ has a representative of length at most $X^{3000}$, then $\exp H\mid D$. Indeed, if $x\in H$ has order $p^a>1$, the support bound for $x^{p^{a-1}}$ shows $p^a\mid\exp A_O$ on mass at least $\kappa$. Apply this to each cyclic primary part in $H$.

\noindent\textup{(2)}\enspace \emph{From a deeper group to a detectable quotient.} Set $X_*=X^{10}$ and prove by descent for $s\Ge j\Ge J$ that all members of $A_j$ have representatives of length at most $(s-j)X_*^{248}$. This holds at $s$. Assume it at $j+1$. Define
\begin{equation}\label{eq:15-tail-lifts}
 \mathcal T_j=\{x\in A_j: |x|_Z\Le X_*^{245},\ x^D=1\},
  \qquad L=A_{j+1}\langle x^a:x\in\mathcal T_j,\ a\in A\rangle.
\end{equation}
Then $L$ is normal in $A$ and $L/A_{j+1}$ is abelian of exponent dividing $D$. We may take just the $a$ with $|a|_Z\Le l=\lceil2X^5\rceil$, since the generated subgroup doubles at every strict increase and the first equality makes it normal. At most $l$ of the resulting conjugates suffice to generate this quotient by the same order bound. Therefore representatives for $L/A_{j+1}$ have lengths at most
\[
 lD(X_*^{245}+2l)\Le X_*^{247}.
\]
Combining with the induction hypothesis puts every element of $L$ within length $s X_*^{248}< X^{3000}$. Thus $\exp L\mid D$ by step~1.

If $y\in A_j$ has length at most $X_*^{245}$ and $y_O\in L_O$ outside mass less than $\kappa/4$, then $y^D$ is supported on orbits of total mass less than $\kappa/4$. Its length is at most $DX_*^{245}<X^{3000}$. The support assumption implies $y^D=1$, so by \eqref{eq:15-tail-lifts} $y\in\mathcal T_j\subset L$.

\noindent\textup{(3)}\enspace \emph{Recovering all cosets.} Apply Lemma~\ref{lem:17-7-detect-quotient} to $A$ with parameter $X_*$, $W=W'$ and $\eta=\kappa/4$. The scale hypotheses hold since $\log X_*=10K$. The group order and orbit count satisfy the required bounds. Pair exceptions have mass at most $\kappa/100<\eta/8$, and the previous paragraph gives the required support in $A_j/L$. We have $j^2\log 2>C_1 W'$.

We obtain representatives for $A_j/L$ of length at most $X_*^{240}$. The three lengths suffice for induction since
\[
 X_*^{240}+X_*^{247}+(s-j-1)X_*^{248}
                  \Le(s-j)X_*^{248}.
\]
Now every member of $A_J$ has length below $X^{3000}$, so $\exp A_J\mid D$ and every nonidentity member has the required support on orbits. Derived subgroups preserve joint surjectivity on the same pairs. Thus Lemma~\ref{lem:17-8-coprime-support} applied to the images of $A_J$ on the orbits gives nilpotence.

\noindent\textup{(4)}\enspace \emph{Shortening the representatives.} For $j\Le s$ each $A_j$ has a generating set of $Z$-length at most $X^7$. Start with $Z$. At each step take all pairwise commutators of the current generators and conjugate them by words of length at most $l$. Their normal closure is the next derived group, and the chosen length suffices by the doubling argument in step~2. This bounds generator length by $O(4^s l)<X^7$ since $s=O(W')$ and $W'=o(K)$.

For $J\Le j<s$, choose at most $l$ generators of this kind whose images generate $A_j/A_{j+1}$. Each quotient is abelian of exponent dividing $D$. Successively representing the cosets and passing to the remainder in the next subgroup gives length at most $s l D X^7<X^{20}$ for every element of $A_J$.
\end{proof}

\section{Brackets and point stabilizers}\label{sec:pp-15-4}
Work in a Sylow subgroup of the nilpotent group just obtained. The lower central series lets us vary the inputs of a commutator while keeping its value nontrivial on one orbit. We need two properties of long brackets. A sufficiently long string of inputs from one point stabilizer forces the final power of the commutator to fix that point. To move a given point we can use the same few inputs at most positions.

\begin{definition}\label{def:15-4-series}
Use $x^g=gxg^{-1}$, $[x,y]=xyx^{-1}y^{-1}$, and write $[A,B]$ for the subgroup generated by such commutators. For a nontrivial finite $p$-group $H$ put
\[
 \gamma_1=H,\qquad\gamma_{i+1}=[H,\gamma_i],
 \qquad c=\max\{i:\gamma_i\ne1\},\qquad
 \mathfrak g_i=(\gamma_i/\gamma_{i+1})\otimes\mathbb F_p,
 \qquad \mathfrak g=\bigoplus_{i=1}^c\mathfrak g_i.
\]
The series terminates since every nontrivial finite $p$-group has nontrivial center, by the class equation and induction on the quotient. For an action of $H$ and a point $y$ let $H_y$ be its stabilizer and let $\mathfrak h_i(y)$ be the image of $\gamma_i\cap H_y$ in $\mathfrak g_i$. Put
\begin{equation}\label{eq:15-stabilizers}
 \mathfrak h(y)=\bigoplus_i\mathfrak h_i(y),\qquad
 d_i(y)=\log_p\frac{|\gamma_i y|}{|\gamma_{i+1}y|},\qquad
 D_B(y)=\sum_{i\Le B}d_i(y).
\end{equation}
\end{definition}

\begin{lemma}\label{lem:15-4-grading}
Commutators on representatives turn $\mathfrak g$ into a graded Lie algebra generated by $\mathfrak g_1$. Each $\mathfrak h(y)$ is a graded Lie subalgebra, with $\operatorname{codim}_{\mathfrak g_i}\mathfrak h_i(y)\Le d_i(y)$. Also $H^{(j)}\Le\gamma_{2^j}$.

Some nonzero homomorphism $w:\mathfrak g_c\to\gamma_c$ sends $\mathfrak h_c(y)$ into $H_y$ for every $y$. If $w(z)$ moves $x$, some linear form $\beta$ on $\mathfrak g_c$ kills $\mathfrak h_c(x)$ and satisfies $\beta(z)\ne0$, and each $z'$ with $\beta(z')\ne0$ gives $w(z')$ moving $x$.
\end{lemma}
\begin{proof}
One has $[\gamma_i,\gamma_j]\Le\gamma_{i+j}$. Indeed
\begin{equation}\label{eq:15-cyclic}
 [[a,b^{-1}]^{-1},d]^b [[b,d^{-1}]^{-1},a]^d [[d,a^{-1}]^{-1},b]^a=1,
\end{equation}
by multiplying out. Thus if two cyclic double commutators of normal subgroups vanish in a quotient, the third does too. Induct on $i$, starting at $i=1$. The auxiliary terms for $i+1$ are $[[\gamma_i,\gamma_j],H]$ and $[[\gamma_j,H],\gamma_i]$, both in $\gamma_{i+j+1}$. This also gives the derived series inclusion. The identities
\[
 [uv,w]=[v,w]^u[u,w],\qquad [u,vw]=[u,v][u,w]^v,
\]
give additivity and independence of representatives modulo the next layer. The identity \eqref{eq:15-cyclic} gives Jacobi in degree equal to the sum of the three degrees. The bracket alternates and all these identities survive reduction modulo $p$. Generation follows by the recursion for $\gamma_i$. Intersecting with $H_y$ respects brackets. Before tensoring the index of the stabilizer image in degree $i$ equals
\[
 [\gamma_i:(\gamma_i\cap H_y)\gamma_{i+1}]
     =|\gamma_i y|/|\gamma_{i+1} y|.
\]
Reduction modulo $p$ can only lower the index.

If $\gamma_c$ has exponent $p^e$ set $w(z)=\tilde z^{p^{e-1}}$ for any lift $\tilde z\in\gamma_c$. This is well defined and nonzero since $\gamma_c$ is abelian. It has the asserted stabilizer property. Compose it with projection modulo $\gamma_c\cap H_x$. The image is elementary abelian, so a linear form there separating the image of $z$ from zero gives the required $\beta$.
\end{proof}

\begin{lemma}\label{lem:15-4-run}
Suppose $m\Ge1$, $c\Le p^m$ and $|Hy|\Le p^m$. Put $a=2+\lceil m+4pm^4\rceil$. Any product of homogeneous adjoints in $\mathfrak g$ containing at least $a$ consecutive adjoints of elements of $\mathfrak h(y)$ sends $\mathfrak g$ into $\mathfrak h(y)$. Here $\operatorname{ad}(v)z=[v,z]$.
\end{lemma}
\begin{proof}
Write $\mathfrak h=\mathfrak h(y)$. Let $\mathfrak a$ be the Lie subalgebra of $\operatorname{End}(\mathfrak g)$ generated under brackets and $p$th powers by $\operatorname{ad}\mathfrak g$. Set
\[
 \mathfrak b=\{D\in\mathfrak a:D\mathfrak h\subseteq\mathfrak h\}.
\]
These are positively graded by the degree shift and closed under $p$th powers. The second contains $\operatorname{ad}\mathfrak h$ by Lemma~\ref{lem:15-4-grading}. To see the grading and bound the codimension, take a homogeneous basis of $\mathfrak g$ extending a basis of $\mathfrak h$. The $p^r$th powers of the corresponding adjoints, $r\Ge0$, span $\mathfrak a$. In fact the bracket of two such powers lies in $\operatorname{ad}\mathfrak g$ by Jacobi and $[D^p,E]=(\operatorname{ad}D)^p E$, first commuting a power past an ordinary adjoint and then past another power. For the $p$th power of a sum, the mixed terms are Lie brackets. For a formal indeterminate $t$ in characteristic $p$,
\[
 \frac{\D}{\D t}(D+tE)^p=(\operatorname{ad}(D+tE))^{p-1}E,
\]
by expansion. Divide the coefficient at $t^{j-1}$ by $j$ for $1\Le j<p$ and iterate for more summands. Thus the span is closed. Preservation of a graded subspace is a homogeneous condition. The basis in $\mathfrak h$ contributes only elements of $\mathfrak b$. The other basis vectors number at most $\sum_i d_i(y)\Le m$, and each has at most $1+\log_p c$ nonzero powers of its adjoint. Hence
\[
 n=\operatorname{codim}_{\mathfrak a}\mathfrak b
    \Le m(1+\log_p c)\Le 2m^2.
\]
Choose homogeneous bases of $\mathfrak b$ and of a complement in $\mathfrak a$. Expand the prefix before the consecutive inputs into products with $\mathfrak b$ letters on the left followed by ordered complement letters of multiplicities less than $p$. Indeed interchange adjacent letters at the cost of a bracket of the same total weight, and combine $p$ equal letters into their power.

The number of factors drops in the correction terms and otherwise the inversion count decreases. The leftmost $\mathfrak b$ letters may be left in their existing order. A term with $\lceil m\rceil$ such letters already sends every continuation into $\mathfrak h$, since they induce strict degree increases on $\mathfrak g/\mathfrak h$ of dimension at most $m$.

Append the prescribed $\mathfrak b$ letters one at a time from left to right, putting each prefix in this form while keeping its leftmost $\mathfrak b$ string. In any term of the expansion each new complement letter is formed from a disjoint group of the previous complement letters and possibly the newly appended letter.

Each group giving a complement letter uses an old letter, since the appended letter alone lies in $\mathfrak b$. Pair each surviving complement letter to one of those old letters. Weights do not decrease along the pairs. Unless the leftmost string grows, the appended letter has to merge into a surviving complement letter, strictly increasing a weight.

There were at most $(p-1)n$ complement letters initially, and each can have at most $n$ different weights along its surviving descendants. Hence at most $(p-1)n^2$ steps can fail to increase the leftmost string on any branch. This proves the claim by the choice of $a$.
\end{proof}

\begin{lemma}\label{lem:15-4-inputs}
Assume $|Hx|\Le p^m$ with $m\Ge1$. Let $\beta$ be a nonzero linear form on $\mathfrak g_c$ annihilating $\mathfrak h_c(x)$. For every integer $B\Ge1$ there exist $v_i\in\mathfrak g_1$ with
\[
 \beta(\operatorname{ad}(v_1)\cdots\operatorname{ad}(v_{c-1})v_c)\ne0,
\]
such that, apart from at most $m+1+mc/B$ positions, the inputs lie in a fixed set of at most $D_B(x)$ vectors.
\end{lemma}
\begin{proof}
Write $\mathfrak h=\mathfrak h(x)$. We first record an elementary criterion. If homogeneous subspaces $Z\subseteq V$ satisfy
\[
 \mathfrak g_1\subseteq V,\qquad [Z,V]\subseteq V,\qquad
               V\subseteq Z+\mathfrak h,
\]
then $\mathfrak g=Z+\mathfrak h$. Indeed let $H_0$ be the subalgebra generated by $V\cap\mathfrak h$. The space $Z+H_0$ contains $V$, and brackets with $V\cap\mathfrak h$ preserve it, hence brackets with $H_0$ do too. Also $[Z,Z]\subseteq V$. This makes it a subalgebra, necessarily the whole algebra by Lemma~\ref{lem:15-4-grading}. If $Z\cap\mathfrak h=0$ we also obtain $H_0=\mathfrak h$.

In the quotient truncated above weight $B$, successively choose degree one vectors, requiring the span modulo $\mathfrak h$ of the subalgebra $J$ they generate to grow strictly each time. At most $D_B(x)$ choices are possible. At termination the sum $V$ of the subalgebras generated by $J$ and any one additional degree one vector lies in $J+\mathfrak h$. The criterion with $Z=J$ gives $\mathfrak g=J+\mathfrak h$ in this quotient.

In the full algebra use $J$ for the subalgebra generated by the same vectors. Set $V_1=\mathfrak g_1$ and recursively
\[
 V_i=J_i+\sum_{1\Le j<i}[Z_j,V_{i-j}]\quad(i>1),
\]
choosing $Z_i$ complementary to $V_i\cap\mathfrak h_i$ in $V_i$, inside $J_i$ when $i\Le B$. This choice is possible by the truncated equality. The criterion gives $\mathfrak g=Z\oplus\mathfrak h$ for the sums of these spaces, with $V\cap\mathfrak h$ generating $\mathfrak h$.

For a homogeneous subspace $U$ define $\operatorname{cost}(U)$ to be the least nonnegative integer $t$ for which $U$ lies in the span of bracket monomials in degree one inputs having at most $t$ positions outside the chosen list. The individual monomials need not lie in $U$. If $n_i$ counts $B<j\Le i$ with $Z_j\ne0$, then $n_i\Le m$ and
\begin{equation}\label{eq:15-costs}
 \operatorname{cost}(V_i)\Le1+n_{i-1}i/B,\qquad
 \operatorname{cost}(Z_i)\Le n_i i/B.
\end{equation}
The first follows inductively by adding the costs in each bracket and using zero for $J$. The second follows from $Z_i\subseteq J_i$ in low weights. For $i>B$ and $Z_i\ne0$, $n_i=n_{i-1}+1$ absorbs the additive one.

Start with a right-nested bracket of degree one inputs detected by $\beta$, available by generation. Order the adjoints by placing $\mathfrak h$ before $Z$ using the bracket correction for each interchange, without combining powers. Expand each leftmost $\mathfrak h$ letter into brackets of $V\cap\mathfrak h$, then their adjoints into products of adjoints of these generators. Terms with more than $m$ such factors act trivially modulo $\mathfrak h$, hence are undetected. In every remaining term the sum of degrees is $c-1$. By \eqref{eq:15-costs} each factor of degree $i$ from $Z$ costs at most $mi/B$ and each factor from $V\cap\mathfrak h$ at most $1+mi/B$. Expanding the bracket monomials into products of adjoints by Jacobi therefore gives at most $m+mc/B$ exceptional positions after expansion into degree one adjoints, plus the last input. At least one term is detected.
\end{proof}

\section{Movement and derived length}\label{sec:pp-15-5}
We apply both properties of brackets in a single derived subgroup. Its index in the derived series will be chosen by averaging the orbit losses of \eqref{eq:15-stabilizers}.

\begin{lemma}\label{lem:15-5-stabilizers}
Suppose a finite $p$-group $P$ acts faithfully on a probability space of finitely many points with an invariant partition into sets of size at most $R\Ge2$. Each set is preserved individually. Assume every nonidentity element moves mass at least $\kappa>0$. For each set $O$ suppose that, apart from points $y$ of total mass at most $\kappa/4$, the point stabilizer $P_y$ surjects onto $P_O$, the permutation image on $O$. Then, with $W=\log R$,
\[
 \operatorname{dl}P\ll_\kappa W^{2/3}\log^{1/3}(2+W).
\]
\end{lemma}
\begin{proof}
Write $u=\log p$, $m=W/u$, $b=\log(2pm)$ and $d=\operatorname{dl}P$. We may assume $P\ne1$, so $m\Ge1$. We have $d\Le m$. Indeed a nontrivial transitive $p$-group image has a central element of order $p$. It has no fixed points by transitivity. The kernel on its orbits is abelian, as each orbit restriction centralizes a $p$-cycle. Induction on the number of points bounds the derived length by the base $p$ logarithm of the orbit size for each faithful transitive image. Their joint action is faithful.

\noindent\emph{Choosing a derived group.} Let
\[
 a=2+\lceil m+4pm^4\rceil,\qquad B=\lceil64(m+1)a\rceil,\qquad
 \ell=\lceil\log_2(B+1)\rceil=O(b).
\]
For $0\Le j\Le\lfloor(d-1)/2\rfloor$ use Definition~\ref{def:15-4-series} with $H=P^{(j)}$, indexing the resulting quantities additionally by $j$. The inclusions of Lemma~\ref{lem:15-4-grading} give
\[
 d_{1,j}(y)=\log_p\frac{|P^{(j)}y|}{|P^{(j+1)}y|},
 \qquad
 D_{B,j}(y)\Le\log_p\frac{|P^{(j)}y|}{|P^{(j+\ell)}y|}.
\]
Summing over $j$ bounds these quantities in total by $m$ and $m\ell$, respectively. Fix a $j$ with
\begin{equation}\label{eq:15-average-loss}
 \mathbb E_y(d_1(y)+D_B(y)/\ell)\Le4m/d.
\end{equation}
At $H=P^{(j)}$ the same good points satisfy the stabilizer hypothesis by taking the $j$th derived subgroup of $P_y$. The class $c$ of $H$ is at most $R=p^m$ since each restriction has log order to base $p$ at most $\sum_{i\Ge1}\lfloor R/p^i\rfloor\Le R$ and the restrictions are jointly faithful. Also $c\Ge2^{d-j-1}\Ge2^{(d-1)/2}$. If $c<128(m+1)a$, this gives $d=O(b)$.

\noindent\emph{A point in the support.} Assume $c\Ge128(m+1)a$. Choose a last-layer bracket nontrivial under $w$ by Lemma~\ref{lem:15-4-grading}. Choose a moved point $x$ with $D_B(x)\Le8m\ell/(\kappa d)$, possible by \eqref{eq:15-average-loss} and the support bound. Let $O$ contain $x$. Take the resulting form $\beta$ and a detected bracket from Lemma~\ref{lem:15-4-inputs}.

Divide the first $c-1$ positions into $N=\lfloor(c-1)/a\rfloor$ consecutive full intervals of length $a$ and a remainder. At least $N/2$ intervals contain no exceptional position since $m+1+mc/B\Le c/(128a)+c/(64a)<N/2$. In each such interval there are at most $D_B(x)$ different inputs. Choose lifts in $H$ of each degree one vector and evaluate the bracket as the corresponding nested group commutator followed by the power defining $w$.

\noindent\emph{Independent substitutions.} Within each selected interval replace all occurrences of each distinct input by one common random element of $H$, uniform subject to retaining the restriction of its lift on $O$. Make these choices independently for different inputs and different intervals. Keep all other lifts fixed. In every realization the resulting element moves $x$, hence moves mass at least $\kappa$.

By \eqref{eq:15-average-loss} and Markov's inequality, apart from mass at most $\kappa/4+\kappa/8=3\kappa/8$, the point $y$ has $H_y\to H_O$ surjective and $d_1(y)\Le32m/(\kappa d)$. For such $y$ each substituted element has conditional probability $p^{-d_1(y)}$ of belonging to $H_y\gamma_2$, since that subgroup maps onto $H_O$ and all fibers have the same relative size. Thus in each selected interval the probability that all substituted elements lie in this subgroup is at least
\[
 p^{-256 m^2\ell/(\kappa^2 d^2)}.
\]
If this occurs the degree one inputs in that interval lie in $\mathfrak h_1(y)$. By Lemma~\ref{lem:15-4-run} the bracket is then in $\mathfrak h_c(y)$, and the final power fixes $y$. Independence and expectation now give
\[
 \kappa\Le3\kappa/8+
        \exp\bigl(-(N/2)p^{-256m^2\ell/(\kappa^2 d^2)}\bigr).
\]
Taking logarithms gives $\log N\ll_\kappa 1+m^2\ell u/d^2$. Since $c\Le (N+1)a+1$ and $\log a=O(b)$, this yields $d\ll\log c\ll_\kappa b+m^2ub/d^2$. Together with the earlier case $d=O(b)$ and $d\Le m$, we obtain $d^3\ll_\kappa m^2ub$. Indeed if the first term dominates, $d^3\ll_\kappa m^2 b$ suffices. Finally $m^2ub=W^2 b/u\ll W^2\log(2+W)$.
\end{proof}

\begin{proposition}\label{prop:15-5-depth}
Let $X\to\infty$, $K=\log X$, $W=\log R>0$, $\log K=o(W)$ and $W=o(K)$. A finite soluble permutation group $G=\langle S\rangle$ acts faithfully on at most $X^5$ points with an invariant probability, with $1\in S=S^{-1}$ and $\log|G|\Le X^5$.

Suppose it preserves each member of a partition into sets of size at most $R$. Every nonidentity word of length at most $X^{3000}$ moves mass at least $\kappa$ for a fixed $0<\kappa\Le1$. For each $O$ the map $G\to G_O\times G_Q$ is onto except for $Q$ of total mass at most $\kappa/100$. Then
\[
 \operatorname{dl}G\ll_\kappa W^{2/3}\log^{1/3}(2+W).
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:17-8-short-tail} some $J=O(\sqrt W)$ gives a nilpotent group $T=G^{(J)}$ whose elements all have length at most $X^{20}$. Joint surjectivity on each good pair passes to $T$, since derived groups commute with surjections and products. It passes also to each Sylow subgroup $P$ of $T$, since a Sylow subgroup of a product is the product of its projections. For every point $y$ of a good $Q$ the elements of $P$ fixing $Q$ pointwise already map onto $P_O$. Thus Lemma~\ref{lem:15-5-stabilizers} applies to each Sylow subgroup. Their direct product is $T$ and $J$ is absorbed by the claimed bound.
\end{proof}
\chapter{Actions of normal closures}\label{ch:normal-closures}
A local action on a word ball need not extend to the group. Pairing each generator with its permutation gives a subgroup of a direct product. On words staying in the ball the coordinates agree with the local action.

For a soluble normal subgroup we compare the derived length of a normal closure with that of its permutation image. For a perfect subgroup with sufficiently large nonalternating simple quotients we find new generators acting trivially in the permutation coordinate. The block and column actions of Chapter~\ref{sec:sections} then give centralization.

\section{Small orbits and local actions}\label{sec:pp-16-1}
We begin with a way of cutting down the orbit sizes of a soluble permutation group while retaining normality in an ambient group.

\begin{lemma}\label{lem:21-3-small-orbits}
Let $P\triangleleft\Theta\Le\operatorname{Sym}(\Omega)$, $P$ soluble, $|\Omega|=n\Ge1$. For $R\Ge2$ some $P_1\Le P$ normal in $\Theta$ satisfies
\[
 \log[P:P_1]\ll(n/R)\log^2(2R),\qquad
 |P_1y|\Le R\quad(y\in\Omega).
\]
\end{lemma}
\begin{proof}
Start at $A=P$. For every $A$-orbit $O$ of size $m>R$ take all maximal $A$-invariant equivalence relations on $O$ other than the universal relation. This includes equality when the action is primitive. The actions on their sets of classes are primitive. Intersect the kernels in $A$ of all these actions for all large orbits to obtain $A_+$. The construction is invariant under $\Theta$ whenever $A\triangleleft\Theta$, so $A_+\triangleleft\Theta$.

A primitive quotient of degree $a$ is soluble, hence has order at most $a^C$ for an absolute $C$ by Lemma~\ref{lem:17-1-primitive-order}.

Take the intersections successively. Each intermediate subgroup $A'$ is normal in $A$. If it acts nontrivially on the next primitive quotient it acts transitively on the classes by normality. Thus each of its orbits inside $O$ has equally many points in all $a$ classes. Intersecting with the kernel reduces each such orbit by a factor at least $a$, at log index cost at most $C\log a$. If the action is trivial the cost is zero. The product of these factors for $O$ is at most $m$, as can be seen by following the orbit of any fixed point in $O$. The total cost charged to $O$ in a round is at most $C\log m$.

Replace $A$ by $A_+$ and repeat. Every old large orbit is at least halved because its points are now confined to classes of a proper equivalence relation. Distribute the cost on each such orbit equally among its points. For each point at most one of these orbit sizes lies in each interval $(2^j R,2^{j+1}R]$. The cost per point is therefore
\[
 \ll\sum_{j\Ge0}\frac{1+j+\log R}{2^j R}
            \ll\frac{\log(2R)}R.
\]
The process ends with all orbits of size at most $R$, and summation gives the index bound.
\end{proof}

\begin{definition}\label{def:21-3-graph}
Let $X\Ge1$ be an integer, $H=\langle Y\rangle$, $1\in Y=Y^{-1}$, $\log|H|\Le X$, and let $\sigma$ be a permutation-valued map on $Y^{X^{20}}$ with at most $X^3$ points. Assume it preserves products whenever both arguments and their product belong to that ball. For a subset $Z\subseteq Y$ write
\[
 \begin{aligned}
   \widehat H&=\langle(y,\sigma(y)):y\in Y\rangle,
       &\Theta&=\langle\sigma(Y)\rangle,\\
   \widehat J&=\langle(z,\sigma(z))^{\widehat H}:z\in Z\rangle,
       &J&=\langle Z^H\rangle,\qquad P=\langle\sigma(Z)^\Theta\rangle.
 \end{aligned}
\]
Here the exponents by a group denote sets of conjugates. The two projections of $\widehat J$ are $J$ and $P$. Identity and inverse rules follow from local multiplicativity.
\end{definition}

\begin{lemma}\label{lem:21-3-graph-soluble}
If $J$ is soluble then $\widehat J$ is soluble with $\operatorname{dl}\widehat J=\operatorname{dl}J$. Thus $P$ is a soluble normal subgroup of $\Theta$.
\end{lemma}
\begin{proof}
For $X=1$ we have $|H|\Le2$. For $2\Le X\Le89$ we have $e^X<X^{20}$ by concavity of $20\log X-X$ and the two endpoint values. Thus for $X\Le89$ the domain contains $H$, since the diameter is at most $|H|-1$. The graph of the homomorphism $\sigma$ then projects isomorphically onto $H$.

Let $X\Ge90$. The group $\widehat H$ has log order at most $X+X^3\log(X^3)\Le X^5$. By Lemma~\ref{lem:11-normal-generation}, $\widehat J$ has generators of length at most $1+4X^5\Le5X^5$ in the paired letters. Include the inverses and identity. Put $j=\operatorname{dl}J$. The estimate of Glasby used in Lemma~\ref{lem:41-derived-words} gives $j\Le3\log_2 X+11$. By part~1 of that lemma with $Z=X^5$, each generator in the resulting table for $\widehat J^{(j)}$ is a product of at most $3X^5 4^j$ of the generators just chosen. Hence these words in the paired letters have length at most
\[
  15 X^{10}4^j\Le15\cdot4^{11}X^{16}<X^{20}.
\]
Their first coordinates are trivial. All projected prefixes lie in the local domain, so their second coordinates are also trivial. Hence $\widehat J^{(j)}=1$. The surjection onto $J$ proves equality of derived lengths.
\end{proof}

\leavevmode\phantomsection\label{hyp:21-3-block-model}%
Let $H=\langle Y\rangle$, $1\in Y=Y^{-1}$ and $\log|H|\Le X$, where $K=\log X\to\infty$. Let $\pi$ be a local unitary model on $Y^{X^{4401}}$ with dimension $d\Le X^3$, error at most $X^{-1000}$ and fixed trace gap $0<\gamma\Le1/10$. In the block action, phase and column results we can use either base radius $1$ or $s_*=\lceil X^{4000}\rceil$. Indeed $\norm{\pi(x)-I}\Ge\sqrt{2\gamma}$ for nonidentity elements, so \eqref{eq:5-separation} holds with $\delta_0=\sqrt{2\gamma}$. For both bases $s$ we have $sX^{300}\Le X^{4401}$.

\begin{lemma}\label{lem:21-3-graph-image}
In this setting let $U\triangleleft H$ be soluble. There is a local permutation map $\sigma$ on words of $Y$-length at most $X^{90}$ on at most $d$ points, preserving products on its domain, with the following property. For $Z\subseteq Y\cap U$ and $0\Le j=o(K)$ integral,
\[
 \operatorname{dl}\langle\sigma(Z)^\Theta\rangle\Le j
       \quad\Longrightarrow\quad
 \operatorname{dl}\langle Z^H\rangle\Le j+O(\log(2K)),
     \qquad \Theta=\langle\sigma(Y)\rangle.
\]
One can take $\sigma$ to be the action on the blocks of Lemma~\ref{lem:42-block-action} for $D$ obtained from Lemma~\ref{lem:41-central-layers}, with each block weighted by its dimension. This choice depends on $H,Y,U$ and the model, independently of $Z$.
\end{lemma}
\begin{proof}
\emph{Two finite actions.} Use Lemma~\ref{lem:41-central-layers} on $H,U$ at base radius one, obtaining $D\triangleleft H$ with $D\Le U$, $D'\Le C=Z(D)$ and a symmetric generating table $\mathcal D\subseteq Y^{X^{40}}$. With $J_*=C_H(D)$, the conclusion is
\begin{equation}\label{eq:16-center}
 J_*\cap U\cap Y^{X^{30}}\subseteq Z(J_*).
\end{equation}
Take $\sigma$ from Lemma~\ref{lem:42-block-action} and use the column actions $\theta_E$ of Lemma~\ref{lem:43-column-action} on $\mathcal W=\{y\in Y^{X^{50}}:\sigma(y)=1\}$. Each target $\operatorname{Aut}(F_E)$ has log order $O(K^2)$.

\noindent\emph{Reaching the block kernel.} Put $J=\langle Z^H\rangle\Le U$. By Lemma~\ref{lem:11-normal-generation} choose generators from conjugates with conjugating length at most $\lceil2X\rceil$. Include inverses and identity, using paired words in the graph. Their permutation coordinates belong to the normal closure of $\sigma(Z)$.

Now Lemma~\ref{lem:41-derived-words} gives a symmetric generating table $S_1$ containing identity for $J^{(j)}$ of $Y$-length $O(X^2 4^j)\Le X^3$. Evaluate the same derived expressions in the graph. Their second projections belong to the $j$-th derived group of the indicated permutation closure, so they are identity. Along these words all first-coordinate prefixes are short, hence $\sigma(S_1)=\{1\}$.

\noindent\emph{Column kernels.} The entire ball of $S_1$-length $X^{20}$ is in $\mathcal W$ by local multiplication of $\sigma$ and the bound $X^{23}$ on its $Y$-length. By Lemma~\ref{lem:81-local-solubility} the groups $\langle\theta_E(S_1)\rangle$ are soluble. Apply Lemma~\ref{lem:41-derived-words} at a log order bound $C' K^2$ with $C'$ sufficiently large. They have a common derived length bound $j_1=O(\log(2K))$.

Applying the word construction of that lemma to $\langle S_1\rangle$ now gives generators $S_2$ of $J^{(j+j_1)}$ at $S_1$-length $O(X4^{j_1})\Le X^2$. By the local multiplication of $\theta_E$ all the generators have trivial actions for every $E$.

\noindent\emph{Last two commutators.} For every $c\in\mathcal D$ and $x\in S_2$, Lemma~\ref{lem:43-phase-witness} gives $[x,c]\in C$ commuting with every member of $\mathcal W$, in particular with $S_2$. The identity
\[
 [uv,c]=u[v,c]u^{-1}[u,c],
\]
extends $x\mapsto[x,c]$ to a homomorphism on $\langle S_2\rangle$ into the abelian group $C\cap C_H(\langle S_2\rangle)$. Hence $J^{(j+j_1+1)}\Le J_*$. Again Lemma~\ref{lem:41-derived-words} gives generators of this subgroup of $Y$-length at most $X^7$, since the preceding $Y$-length was at most $X^5$. They belong to $U$ and thus to $Z(J_*)$ by \eqref{eq:16-center}. The next derived group is trivial.
\end{proof}

\section{Perfect subgroups and short soluble elements}\label{sec:pp-16-2}
Let $T$ have increasing balls $V_s$ and $\log|T|\Le X$, for sufficiently large $X$ and $K=\log X$. Take $Q=X^{C_0}$ with fixed $C_0\Ge C_{\mathrm{soc}}$ from Lemma~\ref{lem:61-small}. We use the \hyperref[hyp:63-range]{section range} at $X$ and $\lceil X^7\rceil$ with the same exponent.

\leavevmode\phantomsection\label{def:21-7-perfect}%
Suppose $P\Le T$ is perfect and there is a soluble $R_P\triangleleft P$ with
\[
 P/R_P=\prod_{j\in I}T_j,\qquad
 \log|T_j|> C_*K^2,
\]
where each $T_j$ is nonabelian simple and nonalternating and $C_*$ is the constant of Lemma~\ref{lem:13-degree}. The empty product is allowed.

\begin{lemma}\label{lem:21-7-kill-letters}
Let $1\in Y=Y^{-1}$ generate $P$ and assign to each $y\in Y$ a permutation $\sigma(y)$ of a common set of at most $2X^6$ points, with $\sigma(1)=1$ and $\sigma(y^{-1})=\sigma(y)^{-1}$. There is a symmetric generating set $Y'$ of $P$ containing $1$ in which each element has a specified $Y$-word of length at most $Q^{1/10}$ giving the identity permutation when evaluated letter by letter.
\end{lemma}
\begin{proof}
Form $\widetilde P=\langle(y,\sigma(y)):y\in Y\rangle$. On any orbit $O$ of the permutation group let $N_O$ be the first projection of the kernel of the action of $\widetilde P$ on $O$. It is normal in $P$ and $P/N_O$ is a quotient of the permutation group on $O$. If $P/N_O$ is nontrivial, then $P/(N_O R_P)$ is also nontrivial, since a soluble perfect group is trivial. By Lemma~\ref{lem:41-coordinate-kernels} this last group maps onto one of the $T_j$. By Lemma~\ref{lem:46-permutation-quotient} that factor has a nontrivial permutation representation on at most $2X^6$ points. Its complex permutation representation contradicts Lemma~\ref{lem:13-degree}.

Thus $N_O=P$. The image on $O$ is transitive of degree at most $\lceil X^7\rceil$ and hence has diameter at most $\lceil X^7\rceil^{C_0/100}$ by Lemma~\ref{lem:61-small}. Use Lemma~\ref{lem:63-schreier} on the paired generators and project. This yields generators of $P$ with words of length at most $2\lceil X^7\rceil^{C_0/100}+1$ killing the permutations on $O$.

From two such generating tables take all cross commutators, then conjugate them by $Y$-words of length at most $\lceil2X\rceil$. The normal closure of the commutators is $P$, since after factoring it out the two generating sets commute and the quotient is perfect. Thus the indicated conjugates suffice by Lemma~\ref{lem:11-normal-generation}. They give the identity permutation on the union of the two previous sets of orbits since every letter preserves each orbit. Add inverses and the empty word.

A balanced binary tree combining all orbit tables takes at most $\lceil\log_2(2X^6)\rceil$ levels. Each changes a length bound $l$ to at most $4l+2\lceil2X\rceil$. The final length is $O(X^{12}(X^{7C_0/100}+X))\Le Q^{1/10}$. If there are no points use the original letters.
\end{proof}

\Needspace{20\baselineskip}
\begin{proposition}\label{prop:21-7-centralize}
Take $P\Le H\Le T$ with $P$ as above, and let $A\triangleleft H$ be soluble. Suppose both $P$ and $H$ have generating sets in $V_r$, $r\Ge1$. On $V_{rQX^{300}}$ assume a local unitary model of dimension $d\Le X^3$, error at most $X^{-1000}$ and operator distance from $I$ at least a fixed positive constant on every nonidentity element. Then
\[
 A\cap V_{rQX^{29}}\subseteq C_T(P).
\]
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{Block permutations.} Use base radius $s=rQ$. Apply Lemma~\ref{lem:41-central-layers} to $H,A$ to get $D\triangleleft H$, $D'\Le C=Z(D)$, with generating table $\mathcal D$ in $V_{sX^{40}}$. With $H_*=C_H(D)$ we have $H_*\triangleleft H$ and
\[
 H_*\cap A\cap V_{sX^{30}}\subseteq Z(H_*).
\]
Take the permutations $\sigma$ of Lemma~\ref{lem:42-block-action} and the actions $\theta_E$ of Lemma~\ref{lem:43-column-action}. These results and Lemma~\ref{lem:43-phase-witness} apply with any fixed positive operator separation, as assumed in \eqref{eq:5-separation}. For a symmetric generating set $Y\subseteq V_r$ of $P$ with identity, use Lemma~\ref{lem:21-7-kill-letters} on $\sigma(Y)$, interpreted as permutations attached to the letters of $Y$. The resulting generators $Y_1$ satisfy $\sigma(Y_1)=\{1\}$ by local multiplication through every prefix.

\noindent\textup{(2)}\enspace \emph{Column actions.} On $Y_1$ attach the permutation representation of the combined $\theta_E$ on the disjoint union of their underlying groups $F_E$. This is faithful on $\prod_E\operatorname{Aut}(F_E)$ and has degree at most $\sum_E 2(\dim E)^2\Le2X^6$. Use Lemma~\ref{lem:21-7-kill-letters} again to get generators $Y_2$ of $P$. The resulting words and prefixes have $Y$-length at most $Q^{1/5}$, so belong to $V_s$. At boundaries of the $Y_1$ letters their prefixes have $\sigma=1$. They thus lie in the domain $\mathcal W$ in \eqref{eq:5-tests}, and local multiplication gives $\theta_E(Y_2)=\{1\}$ for every block.

\noindent\textup{(3)}\enspace \emph{Centralization.} For $c\in\mathcal D$ and $y\in Y_2$, part~1 of Lemma~\ref{lem:43-phase-witness} gives $[y,c]\in C$ commuting with $\mathcal W$, hence with $P$. By $[uv,c]=u[v,c]u^{-1}[u,c]$ the map $y\mapsto[y,c]$ on $P$ therefore takes values in the abelian group $C\cap C_H(P)$ and is a homomorphism. It is trivial by perfectness. This proves $P\Le H_*$.

For $a\in A\cap V_{sX^{29}}$ and $y\in Y$, normality of $H_*$ and $A$ gives
\[
 [y,a]\in H_*\cap A\cap V_{sX^{30}}\subseteq Z(H_*).
\]
As $P\Le H_*$ the identity gives a homomorphism from $P$ into $Z(H_*)$. It vanishes too, so $a\in C_T(P)$.
\end{proof}

% The two radii, the action on a flag and the rank argument.
  \addtocontents{toc}{\protect\NextContentsPage}
\part{Commuting samples and measurements}\label{part:phases}
\chapter{Commuting samples and short products}\label{ch:extraction}
A large set of short elements in a soluble subgroup gives a large commuting set, given control of the derived length. We obtain this control from permutation actions on blocks. We then consider a different source of commuting relations. If a soluble group normalizes an abelian group, we record its action on a set of elements of the abelian group. Two words with the same record have a quotient centralizing that set.

Both arguments require estimates on a ball of words. In the second, the unitaries multiply exactly on the ball but need only approximately preserve a given subspace. We construct a model on that subspace with a common decomposition into blocks.

\section{Two bounds for commuting sets}\label{sec:pp-17-1}
We use the two alternatives of Section~\ref{sec:81}. The first lemma needs only a local volume bound and a derived length hypothesis. In the second we have an order bound and must estimate the derived length.

\begin{lemma}\label{lem:17-1-local}
Let $M\to\infty$, $k_m=\log M$. Suppose increasing balls in a finite group satisfy $\log |V_{M^{500}}|\Le M$. On $V_{M^{400}}$ assume a local unitary model of dimension $d\Le M^3$, operator error at most $M^{-1000}$ and fixed trace gap $\gamma>0$. Let $Y\subseteq V_1$ generate a soluble group of derived length $o(k_m)$. Suppose
\[
 b=\log|Y|\Ge k_m^5,\qquad
 L_*=\log(k_m^4(2+d/b))=o(k_m).
\]
There is a pairwise commuting set $A$ such that
\[
 A\subseteq (Y\cup Y^{-1}\cup\{1\})^{\lceil\exp(C_\gamma L_*)\rceil},
 \qquad \log|A|\gg_\gamma b/\log^2(2+d/b).
\]
\end{lemma}
\begin{proof}
Decrease the trace gap if necessary to make it less than $1/4$. The local hypotheses and \eqref{eq:9-sample} hold with $X=M$, $s=1$ and $k=k_m$. By Lemma~\ref{lem:81-derived-sample} some $Y'\subseteq Y$ has $S=(Y')^{-1}Y'$ of log size at least $(1-o(1))b$ generating a group of derived length $O_\gamma(L_*)$. Use Proposition~\ref{prop:83-commuting-sample}, observing that $\log(2k_m)=O(L_*)$.
\end{proof}

\begin{proposition}\label{prop:17-1-cover}
Let $1\in Y=Y^{-1}$ generate $H$ with $\log|H|\Le X$ and let $U\triangleleft H$ be soluble. Put $K=\log X\to\infty$, $W>0$, $\log K=o(W)$, $W=o(K)$ and $R=\lceil e^W\rceil$.

On $Y^{\lfloor X^{8500}\rfloor}$ assume a local unitary model of dimension $d\Le X^3$, error $\Le X^{-1000}$ and fixed trace gap $\gamma>0$. Then there exists $D\triangleleft H$ contained in $U$ such that
\[
 \operatorname{dl}D\ll_\gamma W^{2/3}\log^{1/3}(2+W)+\log(2K).
\]
For every $g\in H$, the part of $Y^{\lfloor X^{1000}\rfloor}$ in $gU$ lies in at most $\exp(O_\gamma(L))$ left cosets of this same $D$, where
\begin{equation}\label{eq:17-cover-cost}
 L=\frac dR\log^2(2R)+(R\log(2R))^3.
\end{equation}
\end{proposition}
\begin{proof}
We may decrease $\gamma$ to at most $1/10$. Write $\widetilde Y=Y^{\lfloor X^{4010}\rfloor}$ and $\mathcal Z=Y^{\lfloor X^{1000}\rfloor}$. Apply Lemma~\ref{lem:21-3-graph-image} with letters $\widetilde Y$, valid since $4010+4401<8500$. Take its permutation map $\sigma$ through $\widetilde Y$-length $X^{90}$ and put
\[
 \Theta=\langle\sigma(\widetilde Y)\rangle=\langle\sigma(Y)\rangle,\qquad
 P=\langle\sigma(\widetilde Y\cap U)^\Theta\rangle.
\]
The equality follows from local multiplication on prefixes. The points are blocks, at most $d$ of them, with invariant masses given by their dimensions divided by $d$. If $z\in\widetilde Y$ moves a block, Lemma~\ref{lem:42-block-action} gives a nonidentity commutator of squared Hilbert--Schmidt displacement at most $4d$ times the moved mass plus $o(1)$. The gap gives at least $2\gamma d$, so the moved mass is at least $\gamma/4$. The group $P$ is soluble by Lemma~\ref{lem:21-3-graph-soluble} since $\widetilde Y\cap U$ has soluble normal closure. Use Lemma~\ref{lem:21-3-small-orbits} to obtain $P_1\Le P$ normal in $\Theta$ with
\[
 \log[P:P_1]\ll (d/R)\log^2(2R),\qquad
 |P_1 y|\Le R.
\]
Let $\mathcal Q$ be the set of $P_1$-orbits with induced probability $\nu$. The partition and masses are preserved by $\Theta$.

\noindent\emph{Refinement before taking normal closure.} Partition $\mathcal Z$ by $U$-cosets, choose a representative $z_C$ per class $C$ and subdivide by the coset $\sigma(z_C^{-1}z)P_1$. Each class splits into at most $[P:P_1]$ parts. For this partition $\mathcal C$ set
\begin{equation}\label{eq:17-refine}
 \Delta(\mathcal C)=\bigcup_{C\in\mathcal C} C^{-1}C,\qquad
 A(\mathcal C)=\langle\sigma(\Delta(\mathcal C))\rangle.
\end{equation}
Since $\Delta(\mathcal C)\subseteq U\cap\widetilde Y$, local multiplication gives $A(\mathcal C)\Le P_1$. Refinement can only shrink this subgroup.

Set $\kappa=\gamma/1000$, $T=\lceil R\log_2 R\rceil$, $\epsilon=\kappa/(100T)$. Write $A_Q$ for the restriction of a subgroup $A\Le P_1$ to $Q$. For each $O\in\mathcal Q$ let
\begin{equation}\label{eq:17-exceptions}
 E(A,O)=\{Q\in\mathcal Q: A\to A_O\times A_Q
                              \text{ is not onto}\}.
\end{equation}
If $A=A(\mathcal C)$ in \eqref{eq:17-refine} has $\nu(E(A,O))>\epsilon$ for some $O$, pick new representatives in all current classes and subdivide each by $\sigma(z_C^{-1}z)|_O$. The new subgroup lies in $\ker(A\to A_O)$. The image of this kernel on each $Q\in E(A,O)$ is a proper subgroup of $A_Q$. Otherwise one could correct the $Q$ restriction arbitrarily after prescribing the $O$ restriction. Put
\[
 \mathcal I(A)=\sum_Q\nu(Q)\log |A_Q|.
\]
Thus $\mathcal I(A)$ decreases by at least $\epsilon\log 2$ per step. Initially it is at most $R\log R$, so at most $O_\gamma((R\log(2R))^2)$ steps occur. Each step costs at most $\log(R!)$ in the logarithm of the number of parts per coset. Thus the final partition has at most $\exp(O_\gamma(L))$ parts per $U$-coset, uniformly in the number of cosets.

\noindent\emph{The common normal subgroup.} Use the final $\Delta=\Delta(\mathcal C)$, $A=A(\mathcal C)$ and put
\[
 P_*=\langle A^\Theta\rangle\Le P_1,\qquad D=\langle\Delta^H\rangle\Le U.
\]
Fix $O$. Since $\Theta$ preserves the distribution on $\mathcal Q$, \eqref{eq:17-exceptions} gives $\nu(E(A^\theta,O))\Le\epsilon$ for every $\theta\in\Theta$. At most $T$ such groups generate $(P_*)_O$ upon restriction, since every strict enlargement doubles the order and the final order is at most $R!$. Outside the union of their exceptional sets, the joint image contains $(P_*)_O\times 1$ and projects onto $(P_*)_Q$. Thus $\nu(E(P_*,O))\Le T\epsilon=\kappa/100$.

We have $\log|\Theta|\Le\log(d!)<X^5$. By Lemma~\ref{lem:11-normal-generation} the group $P_*$ is generated by the conjugates of $\sigma(\Delta)$ by $\sigma(Y)$ words of length at most $X^6$. A product of at most $X^{3000}$ of these generators lifts to a word of length
\[
 X^{3000}(2X^{1000}+2X^6)<\lfloor X^{4010}\rfloor,
\]
in $Y$. Thus its permutation, when nonidentity, moves mass at least $\gamma/4$ by local multiplication and the block bound. By Proposition~\ref{prop:15-5-depth} applied with $\log R=W+o(1)$ we have
\[
 \operatorname{dl}P_*\ll_\gamma W^{2/3}\log^{1/3}(2+W)=o(K).
\]
Now Lemma~\ref{lem:21-3-graph-image} for $\Delta\subseteq\widetilde Y\cap U$ bounds $\operatorname{dl}D$ as claimed. Each final part lies in a coset of $D$, giving the assertion simultaneously for every $g$.
\end{proof}

\begin{lemma}\label{lem:17-1-abelian}
Let $Y$ generate a finite soluble group $H$ of log order at most $X$. Set $K=\log X\to\infty$, $b=\log|Y|>1$, $S_0=Y\cup Y^{-1}\cup\{1\}$. On $S_0^{\lfloor X^{9000}\rfloor}$ let a local unitary model have dimension $d\Le X^3$, operator error at most $X^{-1000}$ and fixed trace gap $\gamma>0$. Suppose
\[
 W>0,\qquad \log K+\log(2+d/b)=o(W),\qquad W=o(\log b).
\]
There is a pairwise commuting set $A$ satisfying
\[
 \log|A|\gg_\gamma b/\log^2(2+d/b),\qquad A\subseteq S_0^{\lceil e^{J}\rceil},
 \qquad J=C_\gamma\bigl(W^{2/3}\log^{1/3}(2+W)+\log(2K)\bigr).
\]
In particular for $W=K^{.51}$ the length is at most $\lceil\exp(K^{.35})\rceil$.
\end{lemma}
\begin{proof}
We may reduce $\gamma$ below $1/10$. Since $b\Le X$ we have $W=o(K)$. Use Proposition~\ref{prop:17-1-cover} with letters $S_0$ and $U=H$. By \eqref{eq:17-cover-cost} the cost of specifying the coset of $D$ containing a letter is
\[
 O_\gamma(d e^{-W}(1+W)^2+e^{3W}(1+W)^3)=o(b),
\]
in logarithmic size. Restrict $Y$ to a largest class $Y'$ for this record. Then $S=(Y')^{-1}Y'$ has $\log |S|\Ge(1-o(1))b$ and generates a subgroup of $D$. Use the global alternative of Section~\ref{sec:81} and \eqref{eq:9-sample} with the $S_0$ balls, $s=1$, $k=K$, noting $b\Ge K^5$ and $\log(K^4(2+d/b))=o(K)$. The derived length from Proposition~\ref{prop:17-1-cover} is $o(K)$, so Proposition~\ref{prop:83-commuting-sample} gives both bounds on increasing $C_\gamma$. Here $J=O_\gamma(K^{.34}\log^{1/3}(2K))=o(K^{.35})$.
\end{proof}

\section{Simultaneous compression of unitaries}\label{sec:pp-18-1}
Let a family of commuting unitaries almost preserve the image of an orthogonal projection $P$. We partition their joint spectrum, controlling both the variation of the phases in each class and the entries of $P$ between distinct classes. This lets us adjust the compression to the image of $P$ for all the unitaries at once.

\leavevmode\phantomsection\label{def:18-1-local}%
On a symmetric set $B$ containing the identity, an exact local unitary action is a family of unitaries $U_g$ with $U_1=I$ and $U_xU_y=U_{xy}$ whenever $x,y,xy\in B$. In particular $U_{x^{-1}}=U_x^*$. All spaces are complex and finite dimensional. Here $\norm{A}_2^2=\operatorname{tr}(A^*A)$ is unnormalized. For an orthogonal projection $P$ of rank $p\Ge1$, put
\begin{equation}\label{eq:17-defects}
 c_P(U)=\norm{PU-UP}_2/\sqrt p,\qquad
 d_P(U)=\norm{(U-I)P}_2/\sqrt p.
\end{equation}

\begin{definition}\label{def:18-1-partition}
Take orthogonal projections $E_\omega$ resolving $I$, and write $\mu(\omega)=\operatorname{tr}(PE_\omega)/p$. For a partition $\mathcal C$ of the indices let $E_C=\sum_{\omega\in C}E_\omega$. Write $L(\mathcal C)$ for the entropy of the class with law $\mu$, in nats, and put
\begin{equation}\label{eq:17-entropy}
 T=\sum_C E_CPE_C,\qquad
 e(\mathcal C)=p^{-1}\sum_{C\ne C'}\norm{E_CPE_{C'}}_2^2
              =p^{-1}\operatorname{tr}(T-T^2).
\end{equation}
The equality follows by orthogonality and $\operatorname{tr}T=\operatorname{tr}P^2=p$.
\end{definition}

\begin{lemma}\label{lem:18-1-entropy}
Classes of mass below $1/(2p)$ have total mass at most $2e(\mathcal C)$. With at most $2^j$ classes,
\[
 L(\mathcal C)\Le\log(4p)+2j e(\mathcal C).
\]
\end{lemma}
\begin{proof}
Write $T$ as in \eqref{eq:17-entropy}. On a small class the trace of $T$ is below $1/2$, so $T-T^2\succeq T/2$ there. For entropy, first distinguish the two sizes, then use at most $2p$ classes above the threshold and $2^j$ below it. The entropy bound $\log q$ for $q$ symbols follows by concavity of $\log$ applied to the reciprocal probabilities.
\end{proof}

\begin{lemma}\label{lem:18-1-partition}
Let $U_y=\sum_\omega \omega(y)E_\omega$ for $y\in D$ be a finite family of unitaries with $c_P(U_y)\Le\epsilon$. Suppose $0<\tau<1/4$ and $10^6\epsilon\log(4p)\Le\tau^4$. There is a partition given by simultaneous binary tests on real or imaginary parts of the values $\omega(y)$ with
\begin{equation}\label{eq:17-partition}
 e(\mathcal C)\Le\tau^2/200,\qquad
 \sum_C\min_{|\zeta|=1}\sum_{\omega\in C}\mu(\omega)|\omega(y)-\zeta|^2
       \Le\tau^2\quad(y\in D).
\end{equation}
\end{lemma}
\begin{proof}
Start with one class. Put $m=\lceil100\log(4p)/\tau^2\rceil$. If the phase estimate fails at $y$, sample a class by mass, then two independent indices $\omega,\omega'$ within it. Using $\omega'(y)$ as a candidate phase shows $\mathbb E|\omega(y)-\omega'(y)|^2>\tau^2$. Thus for one component $\alpha$, real or imaginary, the expected square difference exceeds $\tau^2/2$.

Cut all classes by one threshold uniform on $[-1,1]$ for $\alpha$. The expected separation probability is $\mathbb E|\alpha-\alpha'|/2>\tau^2/8$. For a binary law its entropy bounds the disagreement probability of two independent draws, by $-\log x\Ge1-x$. Thus the expected gain in $L$ exceeds $\tau^2/8$.

The newly separated matrix entries give
\[
 \mathbb E\Delta e\Le\frac1{2p}\sum_{\omega,\omega'}
   \norm{E_\omega PE_{\omega'}}_2^2|\omega(y)-\omega'(y)|
 \Le\frac{\norm{P}_2\norm{PU_y-U_yP}_2}{2p}\Le\epsilon/2.
\]
Choose a cut increasing $L-4m e$ by at least $\tau^2/16$, possible by the bound on $\epsilon$. Up to $m$ steps this quantity is bounded above by $\log(4p)-2m e$ by Lemma~\ref{lem:18-1-entropy}. Hence the construction stops before $m$ steps and $2m e\Le\log(4p)$ there.
\end{proof}

\begin{lemma}\label{lem:18-1-joint}
Suppose $U$ is an exact local action on $B$ and $c_P(U_g)\Le\epsilon$ for $g\in B$. Take $D,H\subseteq B$ such that the $U_y$ for $y\in D$ commute pairwise and commute with every $U_h$ for $h\in H$. Let $0<\tau<1/4$ and $10^6\epsilon\log(4p)\Le\tau^4$.

There are a block decomposition of the image of $P$ and unitaries $\sigma(g)$ on it preserving identity and inverses exactly, with $\sigma(D)$ scalar on each block, $\sigma(H)$ preserving every block, and
\[
 \norm{U_gP-\sigma(g)P}_2\Le10\tau\sqrt p \quad(g\in B).
\]
The normalized Hilbert--Schmidt multiplication defect of $\sigma$ on local triples is at most $30\tau$. For a product of $m$ letters in $B$ with all prefixes in $B$, the product of their $\sigma$ matrices on $P$ differs from the true product on $P$ by at most $10m\tau\sqrt p$ in $\norm{\cdot}_2$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:18-1-partition} to the joint eigenspaces for $D$. Diagonalize $T$ within the classes and let $Q$ project onto $p$ eigenvectors with largest eigenvalues. Then
\[
 \operatorname{tr}(QP)=\operatorname{tr}(QT)\Ge\operatorname{tr}(T^2)=p(1-e).
\]
Indeed $0\preceq T\preceq I$ and $\operatorname{tr}T=p$, so using its eigenvalues as weights gives at most the sum of the largest $p$. Thus $\norm{P-Q}_2^2\Le2pe$. Take a unitary polar factor $J$ of $QP$ from the image of $P$ onto that of $Q$, extending on the null space. By $1-a\Le1-a^2$ for the singular values $a$ of this restriction,
\[
 \norm{(J-I)P}_2^2\Le2\norm{(I-Q)P}_2^2\Le2pe.
\]
Split $Q$ by the projections $E_C$. For $y\in D$ let $Z_y$ on the original space be given by the optimizing phases on classes. The phase estimate in \eqref{eq:17-partition} is $\norm{(U_y-Z_y)P}_2^2\Le\tau^2p$, whence
\[
 \norm{(U_y-Z_y)Q}_2\Le\tau\sqrt p+2\sqrt{2pe}.
\]
Choose phases compatibly on inverse pairs, extending to $D^{-1}$. For self-inverse elements the class means are real so an optimizing sign exists. Use $I$ at the identity.

For the remaining $g$ take a unitary polar factor $Z_g$ of $QU_gQ$ on the image of $Q$. Use adjoints on inverse pairs and self-adjoint polar factors for involutions. If $g\in H\cup H^{-1}$ the compression preserves each block since $U_g$ preserves all joint eigenspaces. Choose the polar factors within blocks in this case. Comparing singular values via $(1-a)^2\Le1-a^2$ gives
\[
 \norm{(U_g-Z_g)Q}_2\Le2\norm{(I-Q)U_gQ}_2
        \Le2\epsilon\sqrt p+4\sqrt{2pe}.
\]
Transport the blocks and unitaries back by $J$. Comparing $U_gP$ with $U_gJP$ and the transported output with its image by $J$ adds at most $2\sqrt{2pe}$. This proves the one-letter estimate. Telescoping from the right, each suffix of compressed letters acts unitarily on the image of $P$, giving the product estimate. On a local triple one further comparison gives the defect.
\end{proof}

\section{Recording conjugates from spectral data}\label{sec:pp-18-2}
Suppose that short words normalize an abelian group. To record $y^{-1}ay$ it suffices to distinguish the spectral values of $(y^{-1}ay)a^{-1}$. We will use a common set of sample points for all $a$. The difficulty is to predict the spectral label of a translated point with a record short enough for a counting argument.

\leavevmode\phantomsection\label{hyp:18-2-table}%
Let $K\to\infty$, $L=\lceil\exp(K^{.47})\rceil$. Take $1\in S=S^{-1}\subseteq V_s$ in a finite group with increasing balls, and a nonempty $Y\subseteq S$. Suppose $H=\langle S\rangle$ is soluble of derived length $d\Le K^{.35}$. Let $H$ normalize an abelian group $A$ and take a nonempty $D\subseteq A\cap V_t$. Put
\[
 Z=\{(y^{-1}ay)a^{-1}:a\in D,\ y\in Y\}.
\]
On $V_{1000(t+sL)}$ take an exact local action $U$ and a projection $P$ of rank $1\Le p\Le e^{3K}$. Using \eqref{eq:17-defects}, assume
\begin{equation}\label{eq:17-separation}
 c_P(U_g)\Le\epsilon=\exp(-K^{.37})\quad(g\in S^L\cup D),\qquad
 d_P(U_{z^{-1}z'})\Ge\gamma\quad(z\ne z'\in Z),
\end{equation}
where $0<\gamma<1$ is fixed. Use the parameters
\begin{equation}\label{eq:17-parameters}
 \begin{aligned}
   &b\Ge1+\log|D|+\log|Z|,\qquad \log(2+p/b)\Le K^{.115},\\
   &m=\lceil C_\gamma b\rceil,\qquad M=\lceil K^{10}(1+p/m)\rceil,\qquad
   R=M^{40},\qquad \rho=M^{-200},\qquad \delta=M^{-1000},
 \end{aligned}
\end{equation}
with $C_\gamma$ a sufficiently large constant. Thus $\log M=O(K^{.115})$.

\leavevmode\phantomsection\label{def:18-2-readings}%
Write $\mathbb T$ multiplicatively as the unit circle. On $\mathbb T^{D\times H}$ use the left action $(g\omega)_{a,x}=\omega_{a,xg}$. A function reads radius $j$ if it only uses $x\in S^j$. Consider $U_{x^{-1}ax}$ for $a\in D$ and $x\in S^{100L}$. They commute by normality, commutativity and exact local multiplication, since all pairwise products are in the domain. Resolve $I$ into their joint spectral projections $E_\omega$, indexed by eigenvalue arrays completed by ones elsewhere. Let $\mu(\omega)=p^{-1}\operatorname{tr}(PE_\omega)$ and $E(C)=\sum_{\omega\in C}E_\omega$ for an event $C$, summing over actual spectral points.

\begin{lemma}\label{lem:18-2-shift}
If $g\in S^L$ and $C$ reads radius at most $99L$, then
\[
 E(g^{-1}C)=U_g^*E(C)U_g,\qquad |(g\mu)(C)-\mu(C)|\Le\epsilon.
\]
For $z=(y^{-1}ay)a^{-1}\in Z$ put $v_z(\omega)=\omega_{a,y}\overline{\omega_{a,1}}$ on the spectral points. This is independent of the expression, and $\mathbb E_\mu|v_z-v_{z'}|^2\Ge\gamma^2$ for distinct $z,z'$.
\end{lemma}
\begin{proof}
For $x\in S^{99L}$, exact local multiplication gives
\[
 U_g^*U_{x^{-1}ax}U_g=U_{(xg)^{-1}a(xg)}.
\] Joint functional calculus gives the first identity. The probability difference is at most $\norm{U_gPU_g^*-P}_1/(2p)$ by trace zero. Rank at most $2p$ bounds this by $c_P(U_g)/\sqrt2$. The coordinate monomial is the eigenvalue of $U_z$, since all partial products stay in the domain. Applying the same fact to the quotient gives the expectation as $d_P(U_{z^{-1}z'})^2$, which is at least $\gamma^2$ by \eqref{eq:17-separation}.
\end{proof}

\begin{lemma}\label{lem:18-2-labels}
There are labels $\lambda_i(\omega)\in\{0,\ldots,2p\}$ reading radius $iL$, $0\Le i\Le6$, phase functions $\alpha_a$ and prediction functions $F_{g,i}$ such that
\begin{equation}\label{eq:17-predict}
 \begin{aligned}
 \mathbb P_\mu\bigl(|\omega_{a,1}-\alpha_a(\lambda_0(\omega))|>\gamma/20\bigr)
                &\Le\delta &&(a\in D),\\
 \mathbb P_\mu\bigl(F_{g,i}(\lambda_{i+1}(\omega))\ne\lambda_i(g\omega)\bigr)
                &\Le\delta &&(g\in S^L,\ 0\Le i<6).
 \end{aligned}
\end{equation}
A fixed translation of the argument by a word of length at most $20L$ increases either bound to at most $2\delta$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:18-1-partition} to the values $\omega_{a,1}$ with $\tau=\delta^{10}$. Its numerical hypothesis holds by \eqref{eq:17-parameters}, since $\log M=O(K^{.115})$ and $\log p\Le3K$. Merge all classes of mass less than $1/(2p)$ into label $0$. This only decreases $e$ and changes the phase estimate on mass at most $2e$ by Lemma~\ref{lem:18-1-entropy}, with $e$ evaluated before merging. Markov's inequality then gives the first assertion. All cuts and mergers use only the indicated coordinates and define labels on the whole array space. Unseen values can be assigned arbitrarily within the same rule.

For $\lambda_i$ start with one class. Until each $\lambda_i(g\omega)$ is predictable from the current class with error at most $\delta/2$, take a violating $g$. Two conditionally independent points in a random class differ in output with probability above $\delta/2$, since the maximal label probability dominates the sum of squared probabilities.

Split all classes by the inverse image under $\lambda_i(g\omega)$ of a random subset of labels chosen with independent fair coins. Expected entropy gain is greater than $\delta/4$ by the binary disagreement bound. This cut reads radius $(i+1)L$. Its projection has the form $U_g^*EU_g$ by Lemma~\ref{lem:18-2-shift}, with $E$ a sum of label projections for $\lambda_i$. Thus the increase of $e$ is at most
\[
 c_P(U_g^*EU_g)^2\Le 2 e(\lambda_i)+8\epsilon^2.
\]
Indeed the new off-class entries are among the entries across the cut, and $p^{-1}\norm{PE-EP}_2^2\Le e(\lambda_i)$. Choose a cut with the stated entropy gain. At each of at most six levels, in the first $N=\lceil20\log(4p)/\delta\rceil$ steps the recurrence bounds $e$ by $O((10N)^6\tau^2)=o(\delta^2)$, since $\epsilon=o(\tau)$. Completing $N$ steps contradicts Lemma~\ref{lem:18-1-entropy}. Merge the small classes as before, losing at most twice the preceding value of $e$ in prediction probability. This constructs $\lambda_{i+1}$ and the predictors. The last assertion follows by applying Lemma~\ref{lem:18-2-shift} up to twenty times, since the events before translation read at most $7L$.
\end{proof}

\leavevmode\phantomsection\label{def:18-2-rows}%
Fix the labels and functions of Lemma~\ref{lem:18-2-labels}. Write $H_j=H^{(j)}$. For a distribution $\nu$ on short elements of $H_j$ and a label $\lambda_i$, write $Q(\omega)$ for the law of $\lambda_i(a\omega)$ under $a\sim\nu$. For a probability vector $Q$ set $\operatorname{tail}(Q,t)=\sum_{v:Q(v)<t}Q(v)$. Total variation is half the $\ell^1$ distance.

\begin{lemma}\label{lem:18-2-rows}
For each $0\Le j\Le d$ one can take three distributions $\nu_j^a,\nu_j^b,\nu_j^c$ on $H_j$, with rows $A_j,B_j,C_j$ using respectively $\lambda_1,\lambda_6,\lambda_4$. Give these distributions input lengths $u$ in the order displayed and by increasing $j$, starting at $10$ and multiplying by $10M^{405}$ at each step. Each is supported on $S^{uM^{405}}$ and its row satisfies
\begin{equation}\label{eq:17-rows}
 \mathbb E_\mu\norm{Q(c\omega)-Q(\omega)}_{\mathrm{TV}}\Le\rho
 \qquad(c\in H_j\cap S^u).
\end{equation}
The support and input lengths are all less than $L/100$.
\end{lemma}
\begin{proof}
The length bound follows from
\[
 \log\bigl(100(10M^{405})^{3d+4}\bigr)
      =O(K^{.35+.115})=o(K^{.47}).
\]
For each distribution start at the identity. For a violating $c$, average the distribution with its right translate by $c$. The new row is the average of $Q(\omega)$ and $Q(c\omega)$. For laws $q,r$, the entropy of their average is at least the average of their entropies plus $\norm{q-r}_{\mathrm{TV}}^2/2$. Indeed for two coordinates $x,y$ the Jensen difference for $x\log x$ is at least $(x-y)^2/(4(x+y))$ for $x+y>0$.

To see this, put $z=(x-y)/(x+y)$ and use $(1+z)\log(1+z)+(1-z)\log(1-z)\Ge z^2$ by two derivatives. Sum and apply Cauchy--Schwarz. Row entropies lie in $[0,\log(2p+1)]$ and read radius at most $7L$ through $M^{405}$ steps. Thus Lemma~\ref{lem:18-2-shift} and Jensen's inequality give mean entropy increase at least $\rho^2/2-\epsilon\log(2p+1)>\rho^2/3$ at a violation. The procedure stops before $M^{405}$ steps.
\end{proof}

\begin{lemma}\label{lem:18-2-list}
Fix the distributions of Lemma~\ref{lem:18-2-rows} and put $\eta=K^{-2}$. For each $i$ there is a list $\mathcal L_i$ of at most $3R$ possible labels per input label. Given fixed $y\in Y$, $\omega=y\xi$ with $\xi\sim\mu$, and $c\in H_i$ of length at most the input of $\nu_i^a$, outside probability $O(R\rho)$ one has
\[
 \operatorname{tail}(A_i(\omega),1/R)<\eta
 \quad\Longrightarrow\quad
  \lambda_0(\omega)\in\mathcal L_i(\lambda_2(c^{-1}\omega)).
\]
\end{lemma}
\begin{proof}
For input $v$ let $\widetilde A$ be the law of $F_{a,1}(v)$ for $a\sim\nu_i^a$. Draw independently a fresh $a\sim\nu_i^a$ and $u\sim\widetilde A$. List the labels with probability at least $1/(3R)$ under $F_{a^{-1},0}(u)$. For $v=\lambda_2(c^{-1}\omega)$, the mean distance in total variation of $\widetilde A$ from $A_i(\omega)$ is at most $2\delta+\rho+2\epsilon$ by Lemmas~\ref{lem:18-2-labels},~\ref{lem:18-2-rows} and~\ref{lem:18-2-shift}.

For this estimate compare first with $A_i(c^{-1}\omega)$, then transfer the row bound to the translated argument. The mean failure of $F_{a^{-1},0}(\lambda_1(a\omega))=\lambda_0(\omega)$ is at most $2\delta$. All translated row comparisons here and below read radius at most $30L$, since rows take a single translate of length less than $L$, and the additional translations use fewer than twenty such words.

By Markov's inequality, off the stated exception the row distance is at most $1/(10R)$ and the latter failure conditional on $\xi$ is at most $1/10$. When the tail is small, a fraction at least $9/10-\eta$ of the $a$ both decode correctly and yield a label of mass at least $1/R$ in $A_i(\omega)$. The independent draw hits this label with probability at least $9/(10R)$. This puts the desired output on the list.
\end{proof}

\begin{lemma}\label{lem:18-2-spread}
Use Lemma~\ref{lem:18-2-rows} and fix $y\in Y$, $0\Le j<d$, $\omega=y\xi$ with $\xi\sim\mu$, and $g\in\operatorname{supp}\nu_j^b$. Put $\eta=K^{-2}$. Except on a set of draws of $\xi$ of probability $O(\rho/\eta)$, the inequality $\operatorname{tail}(A_j(\omega),1/R)\Ge\eta$ implies both bounds below.
\[
 \operatorname{tail}(B_j(\xi),R^{-1/2})\Ge\eta/2,\qquad
 \operatorname{tail}(C_j(yg\xi),R^{-1/2})\Ge\eta/2.
\]
The exception for the first bound is independent of $g$.
\end{lemma}
\begin{proof}
Draw independent $a,h,r$ from $\nu_j^a,\nu_j^b,\nu_j^c$. Compare $B_j(\xi)$ with the law of $\lambda_6(hy^{-1}a\omega)$ conditional on $\xi$. Their mean distance is at most $\rho$ using \eqref{eq:17-rows} with the right shift $y^{-1}ay\in H_j$. For fixed $h$, five predictions by Lemma~\ref{lem:18-2-labels}, first with $yh^{-1}$ and then four identities, recover $\lambda_1(a\omega)$ from the latter label except with average probability $O(\delta)$.

For $x=yg\xi$, compare $C_j(x)$ with the conditional law of $\lambda_4(ra\omega)$, using the right shift $ayg^{-1}y^{-1}\in H_j$. The distance has mean at most $\rho+\epsilon$ by Lemma~\ref{lem:18-2-shift}. For fixed $r$, use $r^{-1}$ and two identities to recover $\lambda_1(a\omega)$ with the same average error. Both shifts are inside the respective input lengths, by the factor $10$ between support and next input.

In either comparison, outside probability $O(\rho/\eta)$ the row distance and the conditional prediction error are each at most $\eta/10$. The labels of mass at least $R^{-1/2}$ in the first row of the comparison form a set of size at most $\sqrt R$. For each fixed $h$ or $r$, at most $\sqrt R$ outputs can be predicted from it. Independence from $a$ bounds the chance that $\lambda_1(a\omega)$ belongs to these outputs by $1-\eta+R^{-1/2}$. Adding the two errors leaves mass at least $\eta/2$ outside the set, as claimed.
\end{proof}

\begin{lemma}\label{lem:18-2-freeze}
There is $Y'\subseteq Y$ with $[D,Y'(Y')^{-1}]=1$ and
\[
 \log |Y'|\Ge\log|Y|-O_\gamma\bigl(b\log(K+Kp/b)\bigr).
\]
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:18-2-labels} and~\ref{lem:18-2-rows}. For each $j<d$ take public independent samples of $M^2$ elements $g$ from $\nu_j^b$ and $M^6$ elements $r$ from $\nu_j^c$. Also take random sets $I_j,J_j$ of labels by independent inclusion with probabilities $M^{-1},M^{-4}$ respectively. The common record for $y$ stores the tables
\begin{equation}\label{eq:17-tables}
 F_{y,5}|_{I_j},\qquad F_{h_g,3}|_{J_j}
         \quad(h_g=yg^{-1}y^{-1},\ g\text{ in the first sample}),
\end{equation}
for all $j$. Expected length in bits is
\[
 O\bigl(d(2p+1)(M^{-1}+M^{-2})\log(2p+1)\bigr)=o(m).
\]
For public $\xi\sim\mu$, put $\omega=y\xi$. Record the last $j$ with $\operatorname{tail}(A_j(\omega),1/R)\Ge\eta=K^{-2}$, using $-1$ if none. Then $j<d$ since $H_d=1$. If $j=-1$, recover $\lambda_0(\omega)$ from Lemma~\ref{lem:18-2-list} at $i=0$, $c=y$ by its list index for $\lambda_2(\xi)$.

For $j\Ge0$ seek sampled $g,r$ with $\lambda_6(g\xi)\in I_j$ and $\lambda_4(ryg\xi)\in J_j$. By Lemma~\ref{lem:18-2-spread} the two rows supplying these labels have mass at least $\eta/2$ on labels of probability below $M^{-20}$, subject to the exceptions there. For a fixed such row and inclusion probability $q$, the selected mass on those labels has expectation at least $q\eta/2$ and variance at most $qM^{-20}$.

The probability it falls below $q\eta/4$ is $O(M^{-20}/(q\eta^2))$. With $N$ draws the additional failure probability is at most $\exp(-Nq\eta/4)$. For $(q,N)=(M^{-1},M^2)$ and $(M^{-4},M^6)$ the total is $O(M^{-14})$ each. For the second choice apply this conditionally for every first sample entry, before choosing a successful pair.

Record both sample indices. Put $x=yg\xi$. From the public label $\lambda_6(g\xi)$ apply in order
\[
 F_{y,5},\quad F_{r,4},\quad F_{h_g,3},\quad F_{r^{-1},2}.
\]
The first and third use \eqref{eq:17-tables}. The others are public. Correct predictions give successive labels
\[
 \lambda_5(x),\quad\lambda_4(rx),\quad\lambda_3(h_g r x),
      \quad\lambda_2(\omega'),\qquad \omega'=r^{-1}h_g r x.
\]
Since $h_g x=\omega$, we have $\omega=c\omega'$ with $c=h_g r^{-1}h_g^{-1}r\in H_{j+1}$. Its length is within the input of $\nu_{j+1}^a$. Thus Lemma~\ref{lem:18-2-list} at $i=j+1$ recovers $\lambda_0(\omega)$ by one more list index.

For fixed $y$ and independent public randomness the total failure probability for one point is
\[
 O\bigl(d(1+M^2)(\rho/\eta+M^{-14})+
               (1+dM^8)(R\rho+\delta)\bigr)=O(K^{-5}).
\]
Indeed use a union bound over all levels and first entries for the tails and sampled hits, then all sampled pairs for the four predictions and lists. These bounds precede selection of any indices. A flag permits writing the label directly on failure at cost $O(K)$ bits. Otherwise all indices together take $O(\log M)$ bits.

Draw $m$ independent public points, using the common samples and tables throughout. By Lemma~\ref{lem:18-2-shift} any distinct $z,z'\in Z$ have $|v_z-v_{z'}|\Ge\gamma/2$ with probability at least $\gamma^2/8$, since the squared distance is at most four. With probability at least $.99$ every such pair has distance at least $\gamma/2$ on at least $\gamma^2m/16$ points. Indeed for the count $N$ of successes the lower tail is bounded by
\[
 e^{\gamma^2m/16}\mathbb E e^{-N}
 \Le \exp\bigl((1/2-(1-e^{-1}))\gamma^2m/8\bigr),
\]
and $|Z|^2\Le e^{2b}$. Increase $C_\gamma$ as necessary. For each fixed $y$, by \eqref{eq:17-predict} and its translated version, prediction of $\xi_{a,y}$ by $\alpha_a(\lambda_0(y\xi))$ has failure probability at most $2\delta$ per point at tolerance $\gamma/20$. Outside probability $o(1)$ every $a\in D$ has fewer than $\gamma^2m/100$ failures by the bound $e^b 2^m(2\delta)^{\gamma^2m/100}$.

The expected record length averaged over public data and uniform $y$ is $O(m\log M)$. By Markov's inequality choose the implied length cutoff so the chance of exceeding it is less than $1/10$. Thus some public choice has the pair separation property and at least half the $y$ satisfy both the prediction and length bounds. Using fixed width entries with the stated flags gives at most $\exp(O(m\log M))$ records among them.

Take the largest class $Y'$ with identical records. For $y,y'\in Y'$ all recovered labels agree. For each $a$, the readings of $(y^{-1}ay)a^{-1}$ and $((y')^{-1}ay')a^{-1}$ differ by at most $\gamma/10$ except on fewer than $2\gamma^2m/100$ points. Pair separation forces equality, so $y'y^{-1}$ centralizes $a$. This proves the lemma since $m\log M=O_\gamma(b\log(K+Kp/b))$.
\end{proof}
\chapter{Restrictions of a commuting set}\label{ch:scales}
We will use the same commuting set in several conjugation tests. Each test may require us to pass to a smaller set. Two different properties have to survive these restrictions. In the group, a centralizer coset that meets the original set sparsely must still meet the restricted set sparsely. In a local model, a matrix which nearly commutes with the surviving elements must give information about the original set.

The first property follows by counting. For the second we choose the set by maximizing a function of a state on diagonal matrices. We then study products of the diagonal entries and compare their distributions under further restrictions.

\section{A commuting set for the short model}\label{sec:pp-19-1}
Write $h(A)=\log|A|$ for nonempty finite sets and $\partial A=A^{-1}A$. We keep the group conventions of Section~\ref{sec:11}. For matrices we distinguish the additive commutator $[U,V]_{\mathrm{add}}=UV-VU$.

\begin{definition}\label{def:22-1-windows}
For $K\to\infty$ put $e(c)=\lceil\exp(K^c)\rceil$. Take
\begin{equation}\label{eq:18-scales}
 \begin{gathered}
 W=K^{.111},\qquad \mathcal L_j=K^{.461+.003(j-1)}\quad(1\Le j\Le2),\\
 \mathcal H=K^{.466},\qquad Z_*=K^{.468},\qquad\varepsilon=e^{-100Z_*},
 \qquad r_*=e(.39),\qquad L=e(.464),\\
 \rho=\lceil e^{\mathcal L_{1.7}}\rceil,\qquad
 N=\lceil e^{\mathcal L_{1.75}}\rceil,\qquad
 \Lambda=e^{\mathcal L_{1.5}},\qquad
 p=\lceil\mathcal H/W\rceil=\lceil K^{.355}\rceil,\qquad
 n=\lceil K^{.35}\rceil.
 \end{gathered}
\end{equation}
The index $j$ ranges over a real interval. The integer $p$ is a trace power and $n$ counts positions in a word.
\end{definition}

\begin{definition}\label{def:22-1-detection-data}
Take increasing balls $V_r$ in a finite group $T$, a real number $f$ and a dimension $d$ with
\[
 K^{.471}\Le\log f\Le K,\qquad
 f\Le d\Le e^{2K},\qquad \log(d/f)=o(W),\qquad h(V_{4L})\Le3f.
\]
On $V_{4L}$ use unitaries $\pi(x)$ preserving identity and inverses exactly. For $x,y,xy$ in this domain and every nonidentity $z$ in the domain assume
\[
 \norm{\pi(x)\pi(y)-\pi(xy)}_2\Le\varepsilon\sqrt d,\qquad
 \operatorname{Re}\operatorname{tr}\pi(z)\Le(1-\gamma)d,
\]
for a fixed $0<\gamma\Le1/10$. We call these data a short model. As before $\norm{\cdot}_2$ is the unnormalized Hilbert--Schmidt norm. The operator norm will be denoted by $\norm{\cdot}$. Write $h_*$ for nonnegative bounds that are $o(f/K^c)$ for every fixed $c>0$. Such bounds may increase by fixed factors, sums or polynomial factors in $K$.
\end{definition}

\begin{lemma}\label{lem:22-1-comparisons}
For fixed $1\Le j<j'\Le2$ and fixed $A,B>0$,
\[
 \begin{gathered}
 \log d\sim\log f,\qquad
 \log K=o(W),\qquad W=o(\mathcal L_j),\qquad
 \mathcal L_j=o(\mathcal L_{j'}),\qquad
 \\ \mathcal L_2=o(\mathcal H),\qquad \mathcal H=o(Z_*),\qquad
 Z_*=o(\log f),\\
      d e^{-BW}=o(f/K^A),\qquad e^{A\mathcal H}=o(f/K^B),\\
      \varepsilon e^{A\mathcal H}=o(e^{-99Z_*}),\qquad
      r_* e^{AW} N=o(L).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
The powers of $K$ in \eqref{eq:18-scales} are strictly ordered at the indicated indices. Substitute $\log d=\log f+o(W)$ and compare logarithms for the remaining estimates.
\end{proof}

\begin{definition}\label{def:22-7-activity}
In the short model fix a pairwise commuting $B^+$ and put
\[
 b=h(B^+)\Ge f/(2K^{.344}),\qquad a=f/K^{.459},\qquad
 \mathcal D^+=\{1\}\cup B^+\cup(B^+)^{-1}\cup\partial B^+
                 \subseteq V_{r_*}.
\]
Assume that all $\pi(u)$ for $u\in\mathcal D^+$ are diagonal in a single orthonormal basis. Require that for $z\in V_{e(.47)}$,
\begin{equation}\label{eq:18-activity}
 [z,\partial B^+]\ne1\quad\Longrightarrow\quad
               |B^+\cap w C_T(z)|<e^{-a}|B^+|\qquad(w\in T).
\end{equation}
Thus the test for every difference comes from the same set. We have $nb/f\Ge K^{.006}/2$.
\end{definition}

\begin{lemma}\label{lem:19-1-inherit}
If $U$ is a left translate of a nonempty subset of $B^+$ of log size at least $b-h_*$ and $p_0\in\partial B^+$, then for $z\in V_{e(.47)}$ with $[z,p_0]\ne1$,
\[
 |U\cap w C_T(z)|<e^{-a+h_*}|U|\qquad(w\in T).
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:18-activity}, since $p_0\in\partial B^+$. Left translation permutes the left cosets of $C_T(z)$, and the restriction loses at most a factor $e^{h_*}$ in size.
\end{proof}

\section{Persistence of approximate commutation}\label{sec:pp-19-2}
In this section the parameters are local. We work entirely with the diagonal unitaries and their actual products. The estimate relates commutators with two different sets of differences.

\begin{lemma}\label{lem:22-5-relative}
On a space of dimension $n\Ge1$ let $U_y$ be diagonal unitaries indexed by a nonempty finite set $Y_0$. Suppose $a>0$, $P>1$ and
\[
 W_g\to\infty,\qquad \log(2+n/a)\Le 2W_g,\qquad
 \log\log(3+n)=o(W_g),\qquad W_g=o(\log P).
\]
Write
\[
 D(Y)=\{U_y^*U_{y'}:y,y'\in Y\},\qquad h(Y)=\log|Y|.
\]
Fix $\epsilon>0$. There is $Y\subseteq Y_0$ with $h(Y)\Ge h(Y_0)-O_\epsilon(a W_g)$ such that the following implication holds. Let $Y'\subseteq Y$ have $h(Y')\Ge h(Y)-a$. If a contraction $Z$ satisfies
\[
 \norm{Zu-uZ}_2\Le P^{-1}\sqrt n\qquad(u\in D(Y')),
\]
then $\norm{Zp-pZ}_2\Le\epsilon\sqrt n$ for every $p\in D(Y)^2$.
\end{lemma}
\begin{proof}
Use the Hilbert--Schmidt inner product on the space of diagonal matrices, of dimension $r=n$. A distribution on diagonal unitaries $M$ gives a state $A=\mathbb E\widehat M\widehat M^*$ where $\widehat M=M/\sqrt n$ and the product is an outer product of vectors. Denote left and right multiplication by $x$ by $L_x,R_x$. For every such state and diagonal unitary $p$ the following quantity is independent of the distribution,
\begin{equation}\label{eq:18-trace}
 F_p=(R_p-I)^*(R_p-I),\qquad
 \operatorname{tr}(A F_p)=\norm{p-I}_2^2/n.
\end{equation}
Indeed $\norm{M(p-I)}_2=\norm{p-I}_2$.

\noindent\emph{Optimization over restrictions.} For any $b>0$ write $\Phi_b$ for the \hyperref[def:20-1-truncation]{truncated functional} with upper endpoint $b$ and lower endpoint $\min(b/4,1/r)$. If $B$ is a maximizer over a convex family of states and $A$ is feasible, the directional derivative at $B$ towards $A$ is nonpositive.

Differentiating under the integral by the inverse matrix formula gives $\operatorname{tr}\phi'(B)(A-B)$ for this derivative. Thus by Lemma~\ref{lem:20-1-truncation}, for $Q=\mathbf1_{(b/2,\infty)}(B)$,
\[
 \norm{A-QAQ-(B-QBQ)}_1\Le 2\sqrt{54(\Phi_b(B)-\Phi_b(A))}.
\]
Fix a small $\delta>0$ in terms of $\epsilon$, and put
\[
 \zeta=e^{-W_g},\qquad b=\zeta^{-8}/a,\qquad
 \theta=\zeta^{-4}/a,\qquad \alpha=\delta^2/216.
\]
By the dimension bound, $\Phi_b$ ranges from zero to at most $\log(4+br)\Le C_1W_g$ for an absolute $C_1$. Let
\[
 j_*=\lfloor C_1W_g/\alpha\rfloor+1,\qquad
 l_j=2^{j_*-j}\lceil\zeta^{-10}\rceil
                   \qquad(0\Le j\Le j_*).
\]
Maximize $\Phi_b$ over states arising from probability laws on $D(Y_j)^{l_j}$. These states form a compact convex set. If there is a restriction $Y_{j+1}\subseteq Y_j$ of log loss at most $2a$ for which the maximum with length $l_{j+1}$ drops by more than $\alpha$, make that restriction. There are fewer than $j_*$ steps. At termination write $Y^\circ=Y_j$ and let $B$ be the final maximizer. Every feasible state $A$ within $\alpha$ of this maximum satisfies, with $B_0=B-QBQ$,
\begin{equation}\label{eq:18-low}
 \norm{A-QAQ-B_0}_1\Le\delta.
\end{equation}
In particular this holds for an optimizing state from any allowed restriction at the shorter length.

\noindent\emph{Right averaging and one record.} Start with such a shorter optimizer for $Y^\circ$ itself. While there is $u\in D(Y^\circ)$ with $\norm{R_u A R_u^*-A}_1>\zeta^4$, average $A$ with $R_u A R_u^*$. The functional $\Phi_b$ does not decrease by concavity. At upper endpoint $2$ the high projection in Lemma~\ref{lem:20-1-truncation} is zero for every state.

Applying that bound to the two states and their mean shows that $\Phi_2$ increases by at least $\zeta^8/864$, since the trace norm distance from either state to their mean exceeds $\zeta^4/2$. Its range is $O(\log(2r))$, so $O(\log(2r)\zeta^{-8})<l_{j+1}$ steps suffice. Each step adds at most one letter. Thus the resulting state $\rho$ is feasible at length $l_j$, satisfies \eqref{eq:18-low}, and is within $\zeta^4$ of all its indicated right translates.

Put $T_0=\psi(\rho)$ where $\psi(x)=\min(1,\sqrt{x/\theta})$. Then $\operatorname{tr}T_0^2\Le1/\theta$ and
\begin{equation}\label{eq:18-move}
 \norm{(T_0R_u-R_uT_0)\sqrt\rho}_2\Le\zeta^2.
\end{equation}
Indeed $\sqrt y|\psi(x)-\psi(y)|\Le|\sqrt x-\sqrt y|$ for $x,y\Ge0$. Squaring in the eigenbasis of $\rho$ and summing with weights $|(R_u)_{ij}|^2$ bounds the square by $\norm{\sqrt\rho-R_u\sqrt\rho R_u^*}_2^2\Le\norm{\rho-R_u\rho R_u^*}_1$. For the last inequality, valid for all positive matrices $A,B$, put $H=\sqrt A-\sqrt B$ and use
\[
 \norm{A-B}_1\Ge\operatorname{tr}(\operatorname{sign}(H)(A-B))
   =\operatorname{tr}|H|(\sqrt A+\sqrt B)\Ge\operatorname{tr} H^2.
\]
The equality follows by expanding $A-B=\sqrt A H+H\sqrt B$ and the final inequality by evaluating diagonal entries in an eigenbasis of $H$.

Take a distribution of $M$ realizing $\rho$. The contraction $J_0=\mathbb E L_M^*T_0^2 L_M$ is positive and $J_1=\mathbf1_{(\zeta^2,\infty)}(J_0)$ has rank at most $1/(\theta\zeta^2)=a\zeta^2$. Fix $y_*\in Y^\circ$ and write $u_y=U_{y_*}^*U_y$.

In the unit ball of the image of $J_1$ take a maximal $\zeta$-separated set. For each $y$ record a nearest point to $J_1(u_y^*/\sqrt n)$ in this set and keep a largest class $Y$. Disjoint balls of radius $\zeta/2$ bound the log loss by $2a\zeta^2\log(1+2/\zeta)=o(a)$. This proves the size bound including the earlier restrictions. For $y,y'\in Y$ we have
\[
 \mathbb E\norm{T_0(Mu_y^*-Mu_{y'}^*)}_2^2/n\Le 8\zeta^2,
\]
by $J_0\Le J_1+\zeta^2 I$. Move $T_0$ onto $M$ in each term using \eqref{eq:18-move} and multiply on the right by $u_{y'}$. The root mean square of $\norm{(T_0M)(U_y^*U_{y'}-I)}_2/\sqrt n$ is at most $\sqrt8\zeta+2\zeta^2$. Here $T_0M$ denotes the image of the matrix vector $M$ under $T_0$. This bound doubles for products of two such differences by telescoping. Hence
\begin{equation}\label{eq:18-high}
 \operatorname{tr}(T_0\rho T_0 F_p)=o(1)
            \qquad(p\in D(Y)^2).
\end{equation}
\noindent\emph{Returning to the original truncation.} Set $H=Q\rho Q$. Then $\rho=H+B_0+E_0$ with $\norm{E_0}_1\Le\delta$. As $B_0\Ge0$,
\[
 \begin{aligned}
    \operatorname{tr}\bigl((I-T_0)H(I-T_0)\bigr)&\Le 2\theta/b+\delta,\\
    \operatorname{tr}(T_0HT_0 F_p)&\Le o(1)+4\delta.
 \end{aligned}
\]
For the first line compress to the image of $(I-T_0)Q$, of dimension at most $2/b$, and use $(I-T_0)\rho(I-T_0)\Le\theta I$. For the second line use \eqref{eq:18-high} and $\norm{F_p}\Le4$. Splitting $(R_p-I)\sqrt H$ through $T_0+(I-T_0)$ now gives $\operatorname{tr}HF_p=O(\delta)+o(1)$ since $\theta/b=\zeta^4$.

Let $A$ be any feasible state within $\alpha$ of the maximum at $Y^\circ,l_j$ and put $H_A=QAQ$. The identity \eqref{eq:18-trace} and the common approximation \eqref{eq:18-low} outside $Q$ give
\[
 \operatorname{tr}(H_A F_p)=O(\delta)+o(1),\qquad
 \norm{R_pH_A R_p^*-H_A}_1=O(\sqrt\delta)+o(1).
\]
The second estimate uses the two-factor Hilbert--Schmidt bound for the trace norm after subtracting the products through $\sqrt{H_A}$. When $A_p=R_pAR_p^*$ is feasible as well, it has the same value of $\Phi_b$ as $A$, by unitary invariance. Thus
\[
 H_{A_p}=H_A+Q R_pB_0 R_p^*Q+E_1,\qquad
         \norm{E_1}_1=O(\sqrt\delta)+o(1).
\]
The two $H$ terms have traces within $2\delta$ by the common approximation. The middle term is positive, so its trace norm is $O(\sqrt\delta)+o(1)$. Using the common approximation again gives $\norm{A_p-A}_1=O(\sqrt\delta)+o(1)$.

For $Y'$ in the statement take $A$ maximizing at $Y',l_{j+1}$. This restriction from $Y^\circ$ costs at most $2a$, and $l_{j+1}+2\Le l_j$, so both $A,A_p$ satisfy the required conditions. Fix a law on $D(Y')^{l_{j+1}}$ realizing $A$. Every $M$ in its support satisfies $\norm{ZM-MZ}_2/\sqrt n\Le l_{j+1}P^{-1}=o(1)$. The map $M\mapsto(ZM-MZ)/2$ from the matrix space to all matrices is a contraction. Apply the squared norm of this map as a trace test on $A_p$ and on $A$. Since $[Z,Mp]_{\mathrm{add}}=[Z,M]_{\mathrm{add}}p+M[Z,p]_{\mathrm{add}}$, we obtain
\[
 \norm{Zp-pZ}_2^2/n
   =\mathbb E\norm{ZMp-MpZ}_2^2/n+o(1)
   \Le O(\sqrt\delta)+o(1).
\]
Choosing $\delta$ sufficiently small proves the implication.
\end{proof}

\section{Products of phases with disjoint supports}\label{sec:pp-19-3}
The next two sections allow general growth rates. Take $K\to\infty$, $W>0$, $\log K=o(W)$, $W=o(K)$ and $d\Le e^{3K}$. We use \hyperref[def:93-information]{entropy and mutual information} for finite sets of labels. A label may have the same value as another label. Restrictions and uniform choices always count the labels themselves.

\leavevmode\phantomsection\label{def:22-8-matching}%
Let $\mu$ be a law on a finite set $B$ with functions $\chi_i:B\to\mathbb T$, $1\Le i\Le d$, where we now identify $\mathbb T$ with the unit circle by $x\mapsto\exp(2\pi i x)$ and write the group law multiplicatively. Consider a term
\[
 r_e=\prod_{j=1}^{l}\chi_{i_j}^{\varepsilon_j}
       \qquad(1\Le l\Le4,\ \varepsilon_j\in\{1,-1\}).
\]
Its support is the set of indicated indices. The list may contain repetitions. A matching is a family of terms with pairwise disjoint supports. We say that the matching bound holds with constant $L_0\Ge1$ if for every matching and all complex coefficients,
\begin{equation}\label{eq:matching-bound}
 \log\mathbb E_\mu\exp\Bigl(
    \operatorname{Re}\sum_e b_e(r_e-\mathbb E_\mu r_e)\Bigr)
                 \Le L_0\sum_e |b_e|^2.
\end{equation}
We use $\operatorname{Var}Z=\mathbb E|Z-\mathbb EZ|^2$ for a complex variable.

\begin{lemma}\label{lem:22-8-restrict}
For every fixed $c>0$ a nonempty $B$ has a nonempty subset $B_0$ of log loss at most $de^{-cW}$ on which the uniform law satisfies the matching bound with $L_0=e^{O_c(W)}$.
\end{lemma}
\begin{proof}
Choose $q=e^{-(c+2)W}$, $A=10^5q^{-4}$. Choose a label $x$ uniformly. Independently of $x$, include each coordinate in $I$ independently with probability $q$. Round each phase on $I$ to a nearest point of a fixed grid of $\lceil4\pi e^{20K}\rceil$ equally spaced points on the circle. This gives absolute error at most $e^{-20K}$. Denote the record by $Z$. Thus $\mathsf H(Z\mid I)\ll Kqd$.

For any matching and $\sum_e|b_e|^2=1$ write $Y=\operatorname{Re}\sum_e b_e r_e$. Estimate it by retaining only those terms with support contained in $I$, multiplying each by $q^{-|\operatorname{supp} e|}$ and using the recorded phases.

For exact phases and a fixed label the summands are independent and the estimate is unbiased. The sum of the squares of their range lengths is at most $4q^{-8}$. The additional rounding error is at most $10e^{-20K}q^{-4}\sqrt d=o(1)$. Hence the actual estimate $\widehat Y$ satisfies
\[
 \Pr_I(|\widehat Y-Y|>u)\Le 2e^{-q^8u^2/16}
                     \qquad(u\Ge1).
\]
Indeed the logarithmic moment generating function of a centered real variable in a range of length $l$ has second derivative at most $l^2/4$, the variance bound under each exponential tilt. Its value is therefore at most $s^2 l^2/8$ at $s$. Add these estimates and optimize the exponential Markov bound with threshold $u/2$.

\noindent\textup{(1)}\enspace \emph{The splitting rule.} Form a deterministic binary tree of subsets of $B$ without using $I$. At a node take the uniform law there. For each $Y$ take the midpoint $m$ of its interval of medians. If there is a $Y$ and $t\Ge A$ with
\[
 p(t)=\Pr(Y\Ge m+t)>\exp(-t^2/A^2),
\]
split as follows. Otherwise the node is a leaf. Negate the coefficients to cover lower tails.

Put $p=p(t)$ and $u=100q^{-4}\sqrt{\log(1/p)}$. If $p(t-2u)>\sqrt p$, decrease $t$ by $2u$ and repeat with the new $p$. Each decrease at least halves $\log(1/p)$, so the sum of all possible decreases is bounded by
\[
 200(1-2^{-1/2})^{-1}q^{-4}\sqrt{\log(1/p_{\mathrm{initial}})}
             <t_{\mathrm{initial}}/2.
\]
The thresholds stay positive and $p\Le1/2$, so this ends with $p(t-2u)\Le\sqrt p$.

Split by $D_1=\mathbf1_{\{Y\Ge m+t\}}$. The estimate $D_2=\mathbf1_{\{\widehat Y\Ge m+t-u\}}$ satisfies
\[
 \Pr(D_2=1\mid D_1=1)\Ge1-p^{20},\qquad
           \Pr(D_2=1)\Le\sqrt p+p^{20}.
\]
These inequalities follow from the bound for each fixed label. By Lemma~\ref{lem:93-calculus},
\[
 \mathsf I(D_1;I,Z)\Ge\mathsf I(D_1;D_2)
               \gg p\log(1/p)\gg\mathsf H(D_1).
\]
For the middle inequality use the contribution with $D_1=1$ in the conditional relative entropy formula. If $p\Le1/16$, its Bernoulli relative entropy before multiplication by $p$ is at least
\[
 (1-p^{20})\log\frac1{\sqrt p+p^{20}}
                   -p^{20}(1+20\log(1/p))\Ge\tfrac14\log(1/p).
\]
For $1/16\Le p\Le1/2$ the parameters differ by a fixed amount, and the second derivative in the first parameter of binary relative entropy is at least four.

\noindent\textup{(2)}\enspace \emph{Counting the loss.} Each split is proper, so the tree is finite. With $D_*$ the leaf, apply \eqref{eq:10-chain} and the entropy chain rule of Lemma~\ref{lem:93-calculus} to all successive choices, padding with deterministic choices as needed. Conditional on reaching a node the label remains independent of $I$, so all bounds apply conditionally. Thus
\[
 \mathsf H(D_*)\ll\mathsf I(D_*;I,Z)
             =\mathsf I(D_*;Z\mid I)\ll Kqd.
\]
A largest leaf costs at most this entropy, hence at most $de^{-cW}$.

\noindent\textup{(3)}\enspace \emph{Exponential moments on the leaf.} For every indicated $Y$ let $Y'$ be an independent copy under the uniform law on the leaf. The two tails relative to a median give
\[
 \Pr(|Y-Y'|>u)\Le4e^{-u^2/(4A^2)},\qquad
         \mathbb E|Y-Y'|^{2j}\Le4 j!(4A^2)^j\quad(j\Ge1).
\]
The first bound is trivial for $u<2A$, and integration gives the second. By Jensen's inequality and the symmetry of $Y-Y'$,
\[
 \mathbb E e^{s(Y-\mathbb E Y)}
 \Le\mathbb E e^{s(Y-Y')}
 \Le 1+4\sum_{j\Ge1}\frac{(4s^2 A^2)^j}{j!}
 \Le\exp(16s^2 A^2),
\]
using $(2j)!\Ge(j!)^2$. Scaling gives the assertion.
\end{proof}

\begin{lemma}\label{lem:22-8-moments}
Suppose the matching bound holds. For any matching we have
\begin{equation}\label{eq:matching-moments}
 \begin{aligned}
     \operatorname{Var}_\mu\Bigl(\sum_e b_e r_e\Bigr)
                          &\Le4L_0\sum_e |b_e|^2,\\
     \sum_e|\mathbb E_\nu r_e-\mathbb E_\mu r_e|^2
                          &\Le4L_0 D(\nu\Vert\mu),
 \end{aligned}
\end{equation}
for every law $\nu$ absolutely continuous with respect to $\mu$, with $D$ relative entropy.
\end{lemma}
\begin{proof}
Apply \eqref{eq:matching-bound} at $s b_e$ for real $s$ and compare second derivatives at zero. Repeat with $i b_e$ and add. For a real function $F$ on the label set,
\[
 \mathbb E_\nu F\Le\log\mathbb E_\mu e^F+D(\nu\Vert\mu),
\]
by comparing $\nu$ to the law with density proportional to $e^F$ relative to $\mu$, using Lemma~\ref{lem:93-calculus}. Take $F$ as the specified centered real part and maximize the linear expression minus $L_0\sum|b_e|^2$ over the coefficients.
\end{proof}

\begin{lemma}\label{lem:22-8-phase-covariance}
Let $D_x=\operatorname{diag}(\chi_i(x))$ where $x$ has law $\mu$ satisfying the matching bound. Regard a matrix as a vector with Hilbert--Schmidt norm. Its covariance is the mean outer product of its centered vector with itself. For a contraction $U$,
\[
 \norm{\operatorname{Cov}(D_x^* U D_x)}\Le16L_0.
\]
For a product of $m$ independent such phases with constants bounded by $L_0$, the right side becomes $16m L_0$. Fixed diagonal unitary multipliers and a common unitary change of basis are allowed.
\end{lemma}
\begin{proof}
Put $w_{ij}=|U_{ij}|^2$. Each row sum and column sum is at most one. Assign to each directed edge $(i,j)$ with $w_{ij}>0$ a subset of $[0,4]$ of length $w_{ij}$, disjoint from those of all other edges sharing either index. To do this process the edges in any order. At each endpoint the total weight already assigned is at most $2-w_{ij}$, counting both incoming and outgoing edges. At least $2w_{ij}$ of the interval remains available. One can take finite unions of half-open intervals, including for loops.

A uniform point of $[0,4]$ selects a matching $\mathcal M$ with inclusion probabilities $w_{ij}/4$. For $\norm{Z}_2=1$,
\[
 \langle Z,D_x^* U D_x\rangle
   =\mathbb E_{\mathcal M}\sum_{(i,j)\in\mathcal M}
          (4\overline Z_{ij}/\overline U_{ij})\bar\chi_i(x)\chi_j(x).
\]
Use Jensen's inequality for the centered variable, then the variance bound in \eqref{eq:matching-moments} on each matching. This bounds its variance by
\[
 4L_0\sum_{w_{ij}>0}(w_{ij}/4)
                         \frac{16|Z_{ij}|^2}{w_{ij}}\Le16L_0.
\]
For independent products take successive conditional expectations of this scalar inner product as the factors are revealed in order. Conditional on earlier choices, each new difference is the centered inner product for one fresh diagonal conjugation of a contraction. Indeed the previous factors are fixed and averaging the remaining conjugates preserves contractivity. The differences are orthogonal in mean square, so their variances sum to at most $16mL_0$. Fixed diagonal factors can be absorbed in the contraction, and a unitary change of basis preserves the norms.
\end{proof}

\section{Ratios of phases after restriction}\label{sec:pp-19-4}
We keep the growth assumptions of Section~\ref{sec:pp-19-3}. For a law $\mu$ on labels and unit circle variables $u,v$ write
\begin{equation}\label{eq:distance-mod-scalars}
 d_\mu(u,v)=\inf_{|z|=1}\norm{u-zv}_{L^2(\mu)}
                 =\sqrt{2-2|\mathbb E_\mu u\bar v|}.
\end{equation}
This is a pseudometric by the triangle inequality in $L^2$ and invariance under a constant phase. Since $\operatorname{Var}_\mu u=1-|\mathbb E_\mu u|^2$, we have
\[
 \operatorname{Var}_\mu u\Le d_\mu(u,1)^2\Le 2\operatorname{Var}_\mu u.
\]

\begin{definition}\label{def:22-9-graph}
Take the uniform law $\mu$ on a finite label set $B$ whose phases $\chi_i$ satisfy the matching bound with $L_0=e^{O(W)}$. Fix $0<\delta_1\Le1$ with $\delta_1^{-1}\Le e^{O(W)}$ and put
\begin{equation}\label{eq:ratio-scales}
 b=\delta_1/100,\quad u_0=b/100,\quad
 \epsilon_0=u_0^2/100,\quad R=\lceil10^6 L_0/b^2\rceil.
\end{equation}
Using the distance in \eqref{eq:distance-mod-scalars}, define the active rows and directed edges by
\begin{equation}\label{eq:phase-graph}
 \mathcal A=\{i:d_\mu(\chi_i,1)\Ge\delta_1\},\qquad
 \mathcal G=\{(i,j): i\in\mathcal A,\ d_\mu(r_{ij},1)\Le b\},
              \qquad r_{ij}=\chi_i\bar\chi_j.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:22-9-degree}
Every active row of $\mathcal G$ has a loop and each column used by an edge has $d_\mu(\chi_j,1)\Ge\delta_1-b$. Both the incoming and outgoing degrees are at most $R$ as defined in \eqref{eq:ratio-scales}.
\end{lemma}
\begin{proof}
Suppose a matching of size $m$ has terms at $d_\mu$-distance at most $s$ from a single unit circle variable $u$, with $\sqrt{\operatorname{Var}_\mu u}\Ge 2s$. After multiplying the terms by constant phases, their average is within $s$ of $u$ in $L^2$. Centering is orthogonal projection. Thus the variance of the average is at least $\operatorname{Var}_\mu u/4$, and by Lemma~\ref{lem:22-8-moments} it is at most $4L_0/m$. In particular
\[
 m\operatorname{Var}_\mu u\Le16 L_0.
\]
The loop and column assertions are immediate from the definitions. For either degree apply the estimate to individual phases on the opposite endpoints, with $u$ the phase on the given endpoint and $s=b$. Here $\sqrt{\operatorname{Var}_\mu u}\Ge(\delta_1-b)/\sqrt2$.
\end{proof}

\begin{lemma}\label{lem:22-9-robust}
For the uniform law $\nu$ on any nonempty subset of $B$ of log loss $h$, there is a set of at most $O((K+1)L_0^2\epsilon_0^{-6}h)$ exceptional active rows with the following property. If $\mathcal C$ is a set of ordered pairs from the remaining active rows to arbitrary columns, and the $r_{ij}$ on $\mathcal C$ have $d_\nu$-diameter at most $u_0$, then either at most $10R^2$ different rows occur or $\mathcal C\subseteq\mathcal G$.
\end{lemma}
\begin{proof}
\textup{(1)} In terms with $|\mathbb E_\nu r_e-\mathbb E_\mu r_e|>\epsilon_0$ take a maximal matching. The set $C$ of its indices has size $\Le16L_0h/\epsilon_0^2$ by Lemma~\ref{lem:22-8-moments}, since $D(\nu\Vert\mu)=h$. Thus any term using only indices outside $C$ has deviation at most $\epsilon_0$. In particular two ratios with all indices outside $C$ at $d_\nu$-distance at most $u_0$ have $d_\mu$-distance at most $2u_0$, by the bound on their four-index moment.

Under $\nu$ record the phases in $C$ to error $e^{-20K}$ in a variable $Z$ using the same grid as in Lemma~\ref{lem:22-8-restrict}. Averaging the second inequality of \eqref{eq:matching-moments} with $\nu(\cdot\mid Z)$ as the new law gives
\[
 \sum_e\mathbb E_\nu|\mathbb E_\nu(r_e\mid Z)-\mathbb E_\mu r_e|^2
                 \Le4L_0(h+\mathsf H_\nu(Z))\ll L_0(h+K|C|),
\]
for each matching. Indeed the conditional density relative to $\mu$ on the fiber is $e^h/\Pr_\nu(Z)$. Take another maximal matching, now of terms on at most two indices with root mean square deviation greater than $\epsilon_0$ in this formula. Declare its indices and $C$ exceptional where they are active rows. The displayed estimates imply the size bound.

If a one- or two-index term $r_e$ on the remaining active rows is within $2b$ in $L^2(\nu)$ of a function of $Z$,
\[
 1-|\mathbb E_\mu r_e|^2
     \Le1-\mathbb E_\nu|\mathbb E_\nu(r_e\mid Z)|^2+2\epsilon_0
     \Le4b^2+2\epsilon_0.
\]
Here we used maximality of the second matching, the unit modulus bound and the least squares property of conditional expectation.

\noindent\textup{(2)} Consider the edges of $\mathcal C$ with columns in $C$. For two such edges $(i,j),(l,k)$, the ratio $\chi_i\bar\chi_l$ is within $u_0$ in $L^2(\nu)$ of a constant phase times $\chi_j\bar\chi_k$, which is determined by $Z$ up to error $2e^{-20K}$. The last inequality gives $d_\mu(\chi_i,\chi_l)\Le3b$. The matching estimate from Lemma~\ref{lem:22-9-degree} for individual phases now bounds the number of distinct rows here by $R$.

\noindent\textup{(3)} Suppose more than $10R^2$ rows occur overall. Among edges outside $C$ in both indices the $d_\mu$-diameter of ratios is at most $2u_0$. In any given column there are at most $R$ different rows by Lemma~\ref{lem:22-9-degree} and its matching estimate. Select one edge per occurring row, giving more than $10R^2-R$ edges.

Each index occurs in at most $R+1$ of these, so a greedy matching has more than $R$ members. Every ratio with both indices outside $C$ in $\mathcal C$ must have $d_\mu(r_{ij},1)\Le b/2$. Otherwise take it as $u$ in the matching estimate, with $\sqrt{\operatorname{Var}_\mu u}>b/(2\sqrt2)$, and use the selected matching with $s=2u_0$ to contradict its size.

For these edges we also have $d_\nu(r_{ij},1)\Le b$ by the first matching. If there were still an edge in $\mathcal C$ with column in $C$, its ratio would satisfy $d_\nu(r_{ij},1)\Le b+u_0$. Thus $\chi_i$ would be within $2b$ in $L^2(\nu)$ of a constant phase times a recorded phase. The estimate for predictable terms gives $d_\mu(\chi_i,1)<3b$, contradicting activity. This proves the assertion for unrestricted columns.
\end{proof}

\begin{lemma}\label{lem:22-9-dephase}
With $\nu$ and the exceptional rows of Lemma~\ref{lem:22-9-robust}, put $D_x=\operatorname{diag}(\chi_i(x))$. Fix one label $y$ in the restricted set. Let
\[
 \xi=\prod_{h=1}^m D_y^*D_{x_h},\qquad
      m=\lceil10^{12}K^3/u_0^2\rceil,\qquad
           \widehat\xi=\xi\otimes\overline\xi,
\]
with $x_h$ independent of law $\nu$. On matrix vectors, identifying $vw^*$ with $v\otimes\bar w$, the operator $\widehat\xi$ acts by $Y\mapsto\xi Y\xi^*$. Let $T_0\Ge0$ act on the space of matrix vectors supported in the remaining active rows, $T_{ii}$ its compression to row $i$, and $\Pi$ a coordinate projection containing all edges of $\mathcal G$ there. Then
\[
 \norm{\mathbb E_\xi\widehat\xi^* T_0\widehat\xi}_2^2
  \Le e^{-30K}\norm{T_0}_2^2+
         4\norm{\Pi T_0\Pi}_2^2+40R^2\sum_i\norm{T_{ii}}_2^2.
\]
The conclusion still holds on deleting any additional rows.
\end{lemma}
\begin{proof}
For pairs of coordinates $s=(i,j)$ and $t=(l,k)$ put $u=d_\nu(r_s,r_t)$. The squared modulus of the multiplier of the $s,t$ entry is $(1-u^2/2)^{2m}\Le e^{-mu^2}$. If this exceeds $e^{-30K}$, then $u<u_0/(10^4K)$.

Partition the ordered pairs in the remaining rows using $d_\nu$. Take a uniform random ordering and independently a radius uniform on $[u_0/4,u_0/2]$. Assign each point to the first center in the ordering at distance at most this radius. The classes have diameter at most $u_0$. Two points at distance $u$ are separated with probability at most
\[
 \frac{4u}{u_0}\sum_{j=1}^{d^2}\frac1j.
\]
Indeed order the possible centers by the smaller distance to the two points. If the $j$th center is the first in the random ordering covering one of the two and misses the other, the radius belongs to an interval of length at most $u$, and this center precedes all the previous $j-1$ in the random ordering.

Thus, whenever the multiplier exceeds the indicated threshold in squared modulus, both points lie in one class with probability at least $1/2$. With $E_{\mathcal C}$ the coordinate projections this bounds the squared norm by
\[
 e^{-30K}\norm{T_0}_2^2+
                2\mathbb E\sum_{\mathcal C}\norm{E_{\mathcal C}T_0 E_{\mathcal C}}_2^2.
\]
In this sum the classes contained in $\mathcal G$ together cost at most $\norm{\Pi T_0\Pi}_2^2$ before the factor two. Every other class uses at most $10R^2$ rows by Lemma~\ref{lem:22-9-robust}. Split its projection into row projections $E_i$. Positivity gives
\[
 \norm{E_i T_0 E_j}_2^2
          \Le\norm{E_iT_0E_i}_2\norm{E_j T_0 E_j}_2,
\]
by Cauchy--Schwarz on $T_0^{1/2}E_i T_0^{1/2}$ and $T_0^{1/2}E_j T_0^{1/2}$. Sum over rows in each class, then over classes. For a given row the column subsets are disjoint. This gives the result with room in the constants.
\end{proof}
\chapter{Measurements of translates}\label{ch:sampling}
We need a product of short words whose conjugation action has two properties. For one prescribed matrix the random conjugate should concentrate near its mean. In other spaces we want the mean to be nearly invariant under a further random difference. A single law on the letters will give both estimates.

The matrix on which concentration is needed depends on the averaging law. We choose a sequence of laws, minimizing a sum of trace powers at each step, and stop when the minimizing matrix changes little. Estimates on the derivative then allow us to restrict the commuting set while retaining control of both the matrix and the projections used to measure it.

\section{A common law for several actions}\label{sec:pp-20-1}
First we approximate the powers of a positive contraction by a common family of resolvents. The sum of the absolute coefficients for the $j$th power is at most a constant depending on $l$ times $(j+1)^{-1/2}$. This permits the same law to control the errors at all positions in a product.

\begin{lemma}\label{lem:22-10-powers}
For $l\Ge2$ and an integer $N\Ge1$ with $\log(2+N)\Le e^l$, there are real $t_a\Ge e^{-Cl}$, $1\Le a\Le M\Le e^{Cl}$, and real $c_{ja}$ for $0\Le j\Le N$ such that
\begin{equation}\label{eq:resolvent-approximation}
 \begin{aligned}
   \sum_a|c_{ja}|&\Le e^{Cl}/\sqrt{j+1},\\
   \sup_{0\Le x\Le1}\sqrt x
       \biggl|(1-x)^j-\sum_a c_{ja}\frac{\sqrt{t_a}}{1+t_a x}\biggr|
       &\Le e^{-l}/\sqrt{j+1}.
 \end{aligned}
\end{equation}
Here $C$ is absolute and the zeroth power is identically one.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Fourier transforms for the large powers.} Choose $B=C_0l$ with $C_0$ a sufficiently large absolute constant. First suppose $j\Ge2B$. Put
\[
 g_j(u)=e^{u/2}(1-e^u)_+^j,\qquad h(u)=\frac{e^{u/2}}{1+e^u}.
\]
For $\widehat f(\zeta)=\int_{\mathbb R}f(u)e^{-i\zeta u}\,\D u$ we have
\[
 \widehat h(\zeta)=\frac{\pi}{\cosh(\pi\zeta)},\qquad
 \widehat g_j(\zeta)=\frac{j!}{\prod_{b=0}^j(b+1/2-i\zeta)}.
\]
For the first identity integrate on a rectangle up to height $2\pi i$ and let its width tend to infinity. The vertical integrals vanish by exponential decay, the top integral is $e^{2\pi\zeta}$ times the bottom integral in the limit, and the only pole at $\pi i$ has residue $-i e^{\pi\zeta}$. For the second identity substitute $x=e^u$ and integrate by parts repeatedly. At zero, $\widehat g_j(0)\ll(j+1)^{-1/2}$ by $(1-x)^j\Le e^{-jx}$. Therefore
\[
 \int_{|\zeta|>B}|\widehat g_j(\zeta)|\,\D\zeta
              \Le e^{-2l}/\sqrt{j+1}.
\]
Indeed in the quotient by $\widehat g_j(0)$ the factors $2\Le b\Le B/2$ are bounded by $1/\sqrt2$ and the factors $b=0,1$ together by $O(1/(1+\zeta^2))$.

\noindent\textup{(2)}\enspace \emph{Truncation and a common grid.} Define the real function
\[
 a_j(v)=\frac1{2\pi}\int_{-B}^{B}
        \frac{\widehat g_j(\zeta)}{\widehat h(\zeta)}
                             e^{i\zeta v}\,\D\zeta.
\]
Conjugate symmetry makes $a_j$ real. The logarithmic derivative on the real axis satisfies
\[
 \biggl|\frac{\widehat g_j'(\zeta)}{\widehat g_j(\zeta)}\biggr|
 \Le\sum_{b=0}^j(b+1/2)^{-1}\ll\log(j+2)\ll e^l.
\]
Thus $\widehat g_j/\widehat h$ and its derivative are bounded by $e^{O(l)}/\sqrt{j+1}$ on $[-B,B]$. Differentiating in $v$ and integrating by parts in $\zeta$ gives
\[
 |a_j(v)|+|a_j'(v)|+|v a_j(v)|\Le e^{C_2l}/\sqrt{j+1},
\]
for an absolute $C_2$. By Fubini, $a_j*h$ is the frequency truncation of $g_j$ to $[-B,B]$. For the inversion step one can first insert $e^{-\varepsilon\zeta^2/2}$ in the full inverse integral. By the Gaussian integral this convolves $g_j$ with the centered normal density of variance $\varepsilon$, so continuity gives $g_j$ as $\varepsilon\downarrow0$. The integrable transform allows the same limit inside the integral.

For $u\Le0$ restrict the convolution integral in $v$ to
\[
 -e^{(C_2+8)l}\Le v\Le (2C_2+16)l.
\]
On the left use the bound for $v a_j(v)$ and the integral of $h$. On the right use $h(u-v)\Le e^{-v/2}$. The omitted tails are $O(e^{-8l}/\sqrt{j+1})$. A common uniform grid with mesh comparable to $e^{-(3C_2+30)l}$ approximates the integral by a Riemann sum within the same bound, using the interval length, the derivative estimate and boundedness of $h,h'$.

This uses at most $e^{O(l)}$ points. The weights, the mesh times $a_j(v_a)$, have absolute sum $\Le e^{O(l)}/\sqrt{j+1}$. With $x=e^u$ and $t_a=e^{-v_a}$,
\[
 h(u-v_a)=\sqrt x\frac{\sqrt{t_a}}{1+t_a x}.
\]
The estimates give the claim on $(0,1]$, and at zero the weighted inequality is automatic.

\noindent\textup{(3)}\enspace \emph{Interpolation for the small powers.} For $0\Le j<2B$ interpolate $F(t)=(1+tx)^{-1}$ at $m=\lceil C_3l\rceil$ equally spaced nodes in $[1/32,1/16]$, including both ends. For the interpolant $p(t)$ of degree less than $m$,
\[
 F(t)-p(t)=\frac{(-x)^m\prod_a(t-t_a)}
                      {(1+tx)\prod_a(1+t_a x)}.
\]
This follows by multiplying by $1+tx$, using the roots and evaluating at $-1/x$ when $x>0$. Thus on $|t|=1/8$ the error is at most $2(3/16)^m$. Take the sum
\[
 \sum_{b=0}^j\binom jb[t^b]p(t).
\]
By the Cauchy coefficient estimate this differs from $(1-x)^j$ by at most $2\cdot9^j(3/16)^m$. Take $C_3$ sufficiently large. Each Lagrange basis polynomial on this circle is bounded by $e^{O(m)}$, since its denominator has modulus $[32(m-1)]^{1-m}(a-1)!(m-a)!$ and $(a-1)!(m-a)!\Ge (m-1)!/2^{m-1}$.

The combined coefficients of $F(t_a)$ thus have absolute sum $e^{O(l)}$, which also permits division by $\sqrt{t_a}$ and inclusion of the factor $1/\sqrt{j+1}$ by enlarging the absolute constant. Unite the two grids.
\end{proof}

\begin{lemma}\label{lem:22-10-sampling}
Take a finite nonempty set of labels with uniform law $\nu$, and unitaries $U_g$ on $\mathbb C^d$ indexed by these labels. Let $R_g$ denote $Z\mapsto U_g Z U_g^*$ on the real Hilbert space of matrices with inner product $\operatorname{Re}\operatorname{tr}(Z^*Z')$. Suppose $M$ is a positive contraction, $l\Ge2$, $\log(2+N)\Le e^l$, $N$ a positive integer and $\ell\Ge1$. There is a law $\mu$ with relative entropy
\[
 D(\mu\Vert\nu)\Le e^{Cl}d/\ell,
\]
for an absolute constant $C$. For independent $g_i,h_i$ of law $\mu$ put $G=\prod_{i=1}^N U_{g_i}^*U_{h_i}$, $A=\mathbb E_\mu R_g$, $B=A^*A$. Then
\begin{equation}\label{eq:sample-concentration}
 \begin{aligned}
         GMG^*&=Q+Y+Z,\qquad Q=B^NM=\mathbb E GMG^*,\\
       \mathbb E e^{\langle D_1,Y\rangle}
             &\Le\exp\bigl(e^{Cl}\ell\norm{D_1}_2^2/2\bigr)
                            \qquad\text{for every }D_1,\\
       \mathbb E\norm{Z}_2^2&\Le e^{-2l}d,
 \end{aligned}
\end{equation}
with $Y,Z$ centered. Here $Q$ is a positive contraction and $G^*$ has the same law as $G$.

For any family of unitaries $V_g$ on a Hilbert space and $C_1=(\mathbb E_\mu V_g)^*(\mathbb E_\mu V_g)$ we have, for any vector $T_0$,
\begin{equation}\label{eq:sample-averaging}
 \begin{aligned}
    \mathbb E\Bigl(\prod_{i=1}^N V_{g_i}^*V_{h_i}\Bigr)T_0&=C_1^N T_0,\\
   \mathbb E_{g,h\sim\mu}\norm{(V_g^*V_h-I) C_1^N T_0}^2
                           &\Le2\norm{T_0}^2/(2N+1),
 \end{aligned}
\end{equation}
with independent $g,h$.
\end{lemma}
\begin{proof}
\textup{(1)} Use \eqref{eq:resolvent-approximation} with accuracy parameter $2l$. Minimize, over laws $\mu$ and matrices $Q_a,D_a$,
\[
 \ell D(\mu\Vert\nu)+\sum_a\bigl(\norm{M-Q_a}_2^2+
             t_a\mathbb E_\mu\norm{R_g Q_a-D_a}_2^2\bigr).
\]
For fixed $\mu$ the quadratic minimum occurs at
\[
 D_a=A Q_a,\qquad Q_a=(I+t_a(I-B))^{-1}M,
\]
by first minimizing over $D_a$ and then differentiating in $Q_a$. These choices are continuous in $\mu$ since $0\Le B\Le I$, so the full minimum exists. Compare to $Q_a=D_a=0$, $\mu=\nu$ to get the entropy bound, using $\norm{M}_2^2\Le d$.

\noindent\textup{(2)} With $Q_a,D_a$ fixed at the minimum, $\mu$ is proportional to $\nu$ times the weight $\exp(-\sum_a t_a\norm{R_g Q_a-D_a}_2^2/\ell)$. Indeed the entropy and expectation terms equal $\ell$ times the relative entropy to the normalized weighted law minus $\ell$ times the log normalizer. Change one $D_a$ to $D_a+H$ and minimize in the law again. By minimality, comparing the two normalizers gives
\[
 \mathbb E_\mu\exp((2t_a/\ell)\langle H,R_g Q_a-AQ_a\rangle)
                        \Le\exp(t_a\norm{H}_2^2/\ell).
\]
Changing instead $Q_a$ to $Q_a+H$ gives
\[
 \mathbb E_\mu\exp((2t_a/\ell)\langle H,R_g^*D_a-A^*D_a\rangle)
                        \Le\exp((1+t_a)\norm{H}_2^2/\ell).
\]
Here the deterministic linear term cancels using $M-Q_a=t_a(Q_a-A^*D_a)$. Say a centered vector has parameter $v$ if the exponential moment tested against $H$ is at most $\exp(v\norm{H}_2^2/2)$. The two centered vectors inside the tests, after multiplication by $\sqrt{t_a}$, have parameters bounded by $e^{O(l)}\ell$, since $t_a^{-1}\Le e^{O(l)}$.

For $S=R_g^*R_h$ with independent labels use
\[
 (S-B)Q_a=R_g^*(R_h Q_a-D_a)+(R_g^*D_a-A^*D_a).
\]
Conditioning first on $g$ gives the same bound for the parameter of $\sqrt{t_a}(S-B)Q_a$. Put
\[
 T_j=\sum_a c_{ja}\sqrt{t_a} Q_a,\qquad W_j=B^j M-T_j.
\]
H\"older's inequality with weights proportional to $|c_{ja}|$ bounds the parameter of $(S-B)T_j$ by $e^{O(l)}\ell/(j+1)$. The weighted approximation from Lemma~\ref{lem:22-10-powers} applied to $I-B$ gives
\[
 \mathbb E\norm{(S-B)W_j}_2^2=\langle W_j,(I-B^2)W_j\rangle
       \Le 2\langle W_j,(I-B)W_j\rangle\Le2e^{-4l}d/(j+1).
\]
\noindent\textup{(3)} Writing $S_i=R_{g_i}^*R_{h_i}$ we have the exact expansion
\[
 GMG^*-B^NM=\sum_{i=1}^N
         S_1\cdots S_{i-1}(S_i-B)(T_{N-i}+W_{N-i}).
\]
Take the $T$ terms as $Y$ and the $W$ terms as $Z$. Each is a sum of martingale differences for the successive choices. Conditional exponential estimates for $Y$ multiply, since earlier isometries preserve the test norm. Their parameters sum to at most $e^{O(l)}\ell(1+\log N)=e^{O(l)}\ell$.

The $Z$ terms are orthogonal in mean square, with total squared norm in expectation at most $2e^{-4l}d(1+\log N)\Le e^{-2l}d$. Inversion of $G$ interchanges the pairs in reverse order. The other expectation formula is immediate by independence and its squared difference estimate follows from
\[
 2\langle T_0,C_1^{2N}(I-C_1)T_0\rangle
                 \Le2\norm{T_0}^2/(2N+1),
\]
by spectral calculus.
\end{proof}

\begin{lemma}\label{lem:22-10-translate}
Let $V_s$ be increasing balls in a group and let $\mu$ be a law on $V_r$ of relative entropy at most $h_1$ from the uniform law. Suppose $\log |V_{r+\rho}|-\log |V_r|\Le h_2$. If $B\subseteq V_r$ has $\mu(B)\Ge1/4$, then for any finite nonempty family of labels with values $x\in V_\rho$, one can keep labels of log loss at most $4(h_1+\log2)+h_2$ and find a common $z\in V_{r+\rho}$ with $zx\in B$ on all retained labels.
\end{lemma}
\begin{proof}
Condition on membership in $B$ and use Lemma~\ref{lem:93-calculus} to obtain
\[
 h_1\Ge\log |V_r|-\mathsf H(\mu)
     \Ge\mu(B)\log(|V_r|/|B|)-\log2.
\]
For each label the $|B|$ possible left translators lie in $V_{r+\rho}$. Average over this ball and use the size bounds.
\end{proof}

\begin{definition}\label{def:22-10-sampling-scale}
Return to the short model of Definition~\ref{def:22-1-detection-data}. Take $\rho,N,\Lambda$ from \eqref{eq:18-scales}. For $g\in V_{4L}$ write $U_g=\pi(g)$. We use actual matrix products for the unitaries $G$ of Lemma~\ref{lem:22-10-sampling}. A corresponding group element is the product with each factor $U_g^* U_h$ replaced by $g^{-1}h$.
\end{definition}

\begin{lemma}\label{lem:22-10-local-law}
Fix $C_h,C_l\Ge1$. There is a common $r$ with $\rho\Le r\Le\rho e^{(C_h+2)W}$, and for each positive contraction $M$ a law $\mu$ on $V_r$ such that
\begin{equation}\label{eq:sampling-cost}
 \log|V_{r+\rho}|-\log|V_r|\Le f e^{-C_h W},\qquad
           D(\mu\Vert\operatorname{Unif}(V_r))\Le f e^{-C_hW}.
\end{equation}
In particular \eqref{eq:sample-concentration} and \eqref{eq:sample-averaging} hold with $l=C_l W$ and $\ell=e^{O_{C_h,C_l}(W)}$. Each product $G$ has a corresponding group element in $V_{2Nr}$, with Hilbert--Schmidt model error at most $2N\varepsilon\sqrt d$. For every fixed $c>0$ we have $e^{cW}Nr\Le e^{\mathcal L_{1.8}}<L$.
\end{lemma}
\begin{proof}
Take consecutive intervals of length $\rho$ starting at $\rho$ up to $\lceil e^{(C_h+1)W}\rceil\rho+\rho$. These endpoints are all at most $L$, by Lemma~\ref{lem:22-1-comparisons}. The total increase is at most $\log |V_{4L}|\Le3f$. Choose an interval with the indicated bound. Apply Lemma~\ref{lem:22-10-sampling} on its left ball.

Here $\log(2+N)\Le e^{C_lW}$, $d/f\Le e^W$, so taking $\ell=e^{(CC_l+C_h+2)W}$ with the absolute constant of that lemma suffices. The radius assertion follows from $\mathcal L_{1.75}+O(\mathcal L_{1.7}+W)=o(\mathcal L_{1.8})$, and local multiplication on prefixes proves the error bound.
\end{proof}

\section{A sum of trace powers}\label{sec:pp-20-2}
Keep the short model of Definition~\ref{def:22-1-detection-data} and the sampling rule in Definition~\ref{def:22-10-sampling-scale}. We iterate an averaging map on each of two positive operators and take a geometric average of the iterates. Only products of the fixed length $N$ will be interpreted as words in the group.

\begin{definition}\label{def:22-11-geometry}
Let $H=\mathbb C^d$ and $\mathscr H=H\otimes\bar H$, identified with matrix vectors by $u\otimes\bar v\leftrightarrow uv^*$. Use $\operatorname{tr}$ on $H$, $\operatorname{Tr}$ on $\mathscr H$, and partial traces specified on simple tensors by $\operatorname{Tr}_2(A\otimes B)=(\operatorname{tr}B)A$ and $\operatorname{Tr}_1(A\otimes B)=(\operatorname{tr}A)B$. Write $|Y\rangle\langle Y|$ for a matrix vector's outer product and $\widehat U=U\otimes\bar U$, which acts by $Y\mapsto UYU^*$.

Take two families of projections $P_a,Q_b$ on $H$, mutually orthogonal within each family, and a bipartite graph $\mathcal R$ on their indices. Each rank and each degree is at most $r_b\Le e^{C_bW}$ with $C_b$ fixed. Set $\Pi=\sum_a P_a$. Either family may be empty. Fix $C_D,C_t,C_h\Ge1$ and put
\begin{equation}\label{eq:design-parameters}
 D_*=e^{C_D W},\quad B_*=D_*^2,\quad \tau=e^{-C_t W},
   \quad p=\lceil\mathcal H/W\rceil,\quad \alpha=e^{C_\alpha\mathcal H},
\end{equation}
with another fixed constant $C_\alpha\Ge1$. A feasible matrix satisfies $V=V\Pi$, $\norm{V}\Le D_*$. For $D_a(V)=VP_aV^*$ define two operators
\begin{equation}\label{eq:design-operators}
 \mathcal E(V)=\sum_a |D_a(V)\rangle\langle D_a(V)|,\qquad
 \mathcal J(V)=\sum_{(a,b)\in\mathcal R}D_a(V)\otimes\overline{Q_b}.
\end{equation}
To control the operator and both of its partial traces at once, put
\[
 \mathfrak b(T_0)=\max\bigl(\norm{T_0},\norm{\operatorname{Tr}_1 T_0},\norm{\operatorname{Tr}_2 T_0}\bigr)
       \qquad (T_0\Ge0\text{ on }\mathscr H).
\]
\end{definition}

\begin{definition}\label{def:22-11-design}
Choose the common radius in Lemma~\ref{lem:22-10-local-law} for $C_h$ and $C_l=5C_t$. Given laws $\mu_i$ on this ball put $U=\pi(g)^*\pi(h)$ with independent $g,h$ of law $\mu_i$ and define on operators on $\mathscr H$
\[
 \mathcal P_i(T_0)=\mathbb E\widehat U T_0\widehat U^*,\qquad
 \mathcal G_i=z\sum_{m\Ge0}(1-z)^m\mathcal P_i^m,\qquad z=1/N.
\]
With $\mathcal B$ ranging over the two operators $\mathcal E,\mathcal J$ define
\begin{equation}\label{eq:trace-objective}
 R_{i,\mathcal B}(V)=\mathcal G_i(\mathcal B(V)),\qquad
 \Phi_j(V)=\norm{V-\Pi}_2^2+
            \frac{\alpha}{2p}\sum_{i\Le j,\mathcal B}\operatorname{Tr}
                                             R_{i,\mathcal B}(V)^p.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:22-11-convex}
The two operators $\mathcal B(V)$ are positive semidefinite with $\mathfrak b(\mathcal B(V))\Le e^{O(W)}$ and trace $\Le d e^{O(W)}$, uniformly on the feasible set. The same holds for $R_{i,\mathcal B}$. The constants in these bounds depend only on $C_D,C_b$. The objective after subtraction of $\norm{V-\Pi}_2^2$ is convex over real lines.
\end{lemma}
\begin{proof}
In the first expression of \eqref{eq:design-operators}, factor out $V\otimes\bar V$ and its adjoint, leaving a sum of outer products of orthogonal vectors $P_a$ of squared norms at most $r_b$. The partial traces are $\sum_a D_a^2$ and its conjugate, bounded in norm by $D_*^4$ because $\sum_a D_a\Le D_*^2 I$. For $\mathcal J$ factor out $V\otimes I$ and its adjoint, leaving a projection.

Its first-space marginal is $\sum_{a,b\sim a}\operatorname{rank}(Q_b)D_a$, bounded by $r_b^2D_*^2I$. The other is $\sum_{a,b\sim a}\operatorname{tr}(D_a)\overline{Q_b}$ with the same bound. Taking traces gives the trace bounds. Unitary averages preserve the bounds and positivity.

The map $\mathcal P_i$ is a positive self-adjoint contraction in Hilbert--Schmidt inner product. Indeed it equals $\mathcal U^*\mathcal U$ with $\mathcal U$ the mean action $T_0\mapsto\widehat{\pi(g)}T_0\widehat{\pi(g)}^*$. Thus $\mathcal G_i$ is self-adjoint.

As a map on matrix vectors $\mathcal E(V)$ sends positive semidefinite matrices to positive semidefinite matrices. This property is preserved by $\mathcal G_i$, since each summand is an average of conjugations of the map by unitary conjugations, and is also preserved by composition.

Along a real line write $R=R_{i,\mathcal B}(V)$. The second derivative of $\operatorname{Tr} R^p$ is
\[
 p\sum_{k=0}^{p-2}\operatorname{Tr}(R^k R' R^{p-2-k}R')
             +p\operatorname{Tr}(R^{p-1}R'').
\]
Each term of the sum is a squared norm before multiplication by $p$. For $\mathcal J$, $R''$ is positive semidefinite, since $D_a''=2V' P_a(V')^*$. For $\mathcal E$ write $S=\mathcal G_i(R^{p-1})$, moving the average to the other side of the trace. Then $S$ is positive semidefinite and preserves positive semidefinite matrices. We have
\[
 \operatorname{Tr}(R^{p-1}R'')
    =2\sum_a \bigl(\langle D_a',S D_a'\rangle+
                    \operatorname{Re}\langle D_a'',S D_a\rangle\bigr)
               \Ge0.
\]
Here the first summand uses operator positivity and the second uses positivity of both matrices in the inner product. This proves convexity.
\end{proof}

\begin{definition}\label{def:22-11-optimum}
Set $V^{(0)}=\Pi$. At step $i$ use Lemma~\ref{lem:22-10-local-law} with $M=V^{(i-1)}(V^{(i-1)})^*/B_*$ to choose $\mu_i$. Let $V^{(i)}$ minimize $\Phi_i$ of \eqref{eq:trace-objective} on the feasible set. This exists by compactness and is unique by Lemma~\ref{lem:22-11-convex}. Stop at the first $j$ with
\begin{equation}\label{eq:trace-stopping}
 \norm{V^{(j)}-V^{(j-1)}}_2\Le\tau^4\sqrt d.
\end{equation}
Write $V=V^{(j)}$, $M=VV^*/B_*$, $D_a=D_a(V)$ and abbreviate $R_{i,\mathcal B}(V)$ by $R_{i,\mathcal B}$. The final law means $\mu_j$.
\end{definition}

\begin{lemma}\label{lem:22-11-stopping}
We have $j\Le2\tau^{-8}$. For $G$ sampled from the final law as in Lemma~\ref{lem:22-10-sampling},
\[
 GMG^*=Q+Y+Z,\qquad Q=\mathbb E GMG^*,\qquad
               \mathbb E\norm{Z}_2^2\Le25\tau^8 d,
\]
where $Y$ is centered and for every matrix $D_1$,
\[
 \mathbb E\exp(\operatorname{Re}\operatorname{tr}(D_1^*Y))
               \Le\exp(e^{O(W)}\norm{D_1}_2^2/2).
\]
One may restrict $V$ in $M$ to a union of blocks omitting total rank at most $\tau^8d$, adjusting the mean and increasing the remainder bound to $64\tau^8d$. The exponential moment constant depends only on $C_h,C_t$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:22-11-convex}, at a minimizer $V^{(i-1)}$ the value of $\Phi_{i-1}$ at any feasible point exceeds its minimum by at least the squared distance to the minimizer. Indeed the first directional derivative towards that point is nonnegative and the quadratic term contributes the squared distance beyond the tangent.

Since the added terms of $\Phi_i$ are nonnegative, each unsuccessful step increases the minimum by more than $\tau^8 d$. All minima are at most $d$ by comparison with zero.

By \eqref{eq:trace-stopping} the normalized matrices $M$ at the last two steps differ by at most $2\tau^4\sqrt d$ in Hilbert--Schmidt norm, using $D_*\Ge1$. The contraction from the preceding step has the asserted concentration by \eqref{eq:sample-concentration} and Lemma~\ref{lem:22-10-local-law}, with remainder of root mean square at most $\tau^5\sqrt d$.

Change the matrix and its mean, costing at most $4\tau^4\sqrt d$. Deleting input blocks subtracts from $M$ a positive contraction of rank at most $\tau^8d$, with the further change to the centered variable at most $2\tau^4\sqrt d$. These changes affect only the remainder.
\end{proof}

\begin{lemma}\label{lem:22-11-tail}
Fix $C_\theta\Ge1$ and set $\theta=e^{-C_\theta W}$. For $C_\alpha$ sufficiently large in terms of $C_D,C_b,C_\theta$, there are projections $J_{\mathcal B}$ on $\mathscr H$ of rank at most
\[
 m_*=d\exp(-C_\alpha\mathcal H/2),
\]
such that
\[
 \mathbb E_G\widehat G\,\mathcal B(V)\,\widehat G^*
              \Le 2\theta I+e^{O(W)} J_{\mathcal B}
              \qquad(\mathcal B=\mathcal E,\mathcal J).
\]
Here $G$ uses the final law. The right coefficient depends only on $C_D,C_b$. The inequality continues to hold on deleting any input blocks from $V$.
\end{lemma}
\begin{proof}
Write $T_0=\mathcal B(V)$, $\mathcal P=\mathcal P_j$, $R=R_{j,\mathcal B}$, and $b_*=e^{O(W)}\Ge1$ for the bound on $\norm{T_0}$ in Lemma~\ref{lem:22-11-convex}. The left side is $\mathcal P^N(T_0)$. We first compare this operator with nearby integer powers.

On $1/2\Le s\Le3/2$ approximate $\mathcal P^{Ns}(T_0)$ by an operator-valued polynomial $B(s)$ of degree $m=\lceil200K\rceil$. For each eigenvalue $0<x\Le1$ of the map $\mathcal P$ expand $x^{Ns}$ at $s=1$ to degree $m$.

Its modulus on $|s-1|=3/4$ is at most one, so the Taylor remainder on the real interval is $\Le3(2/3)^{m+1}$. Use zero for $x=0$. The spectral theorem on the Hilbert space of operators and $\norm{T_0}_2\Le d b_*$ bound the approximation error in operator norm by $e^{-20K}$.

On this interval $\sup_s\norm{B'(s)}\ll m^3\sup_s\norm{B(s)}$. In fact for a scalar matrix coefficient use the finite cosine expansion after $s=1+\tfrac12\cos u$. Orthogonality bounds each cosine coefficient by twice the supremum and $|\sin(hu)|\Le h|\sin u|$ bounds the derivative in $s$ of its $h$th cosine by $2h^2$.

Take the supremum over unit test vectors. On the grid $Ns\in\mathbb Z$ the original operator has norm at most $b_*$ since it is an average of unitary conjugates. The mesh $1/N=o(m^{-3})$ therefore gives $\sup_s\norm{B(s)}\Le2b_*$. For every integer $h$ with $0\Le h-N\Le c\theta N/(K^3b_*)$, $c>0$ sufficiently small,
\[
 \mathcal P^h(T_0)\Ge\mathcal P^N(T_0)-\theta I.
\]
The geometric weights here sum to at least a constant times $\theta/(K^3 b_*)$, and other terms are positive. Hence
\[
 \mathcal P^N(T_0)\Le\theta I+C' K^3 b_*\theta^{-1}R.
\]
By the objective at zero, $\operatorname{Tr} R^p\Le2p d/\alpha$. The spectral subspace of $\mathcal P^N(T_0)$ above $2\theta$ has dimension at most
\[
 (C' K^3 b_* \theta^{-2})^p\, 2p d/\alpha\Le m_*,
\]
by the min-max principle, using $pW=(1+o(1))\mathcal H$ and $\log K=o(W)$. Take it as $J_{\mathcal B}$. Since $\norm{\mathcal P^N(T_0)}\Le b_*$ the claim follows. Deleting blocks removes positive summands in either expression before averaging.
\end{proof}

\section{The derivative at the minimum}\label{sec:pp-20-3}
We now keep the minimizing matrix $V$ and the laws $\mu_i$ of Definition~\ref{def:22-11-optimum} fixed. We compute the contribution of each term of \eqref{eq:trace-objective} to the derivative. The test of approximate commutation will involve the square roots of the positive operators $c_{\mathcal B}\alpha S_\nu$ defined below.

\begin{definition}\label{def:22-12-gradients}
For each $\nu=(i,\mathcal B)$, $1\Le i\Le j$, $\mathcal B=\mathcal E$ or $\mathcal J$, use
\[
 S_\nu=\mathcal G_i(R_{i,\mathcal B}^{p-1}),\qquad
 A_\nu=\sqrt{c_{\mathcal B}\alpha S_\nu},\qquad
           c_{\mathcal E}=1,\quad c_{\mathcal J}=1/2.
\]
Define the contribution to the derivative on block $P_a$ by
\[
 \begin{aligned}
    B_{\nu a}&=(A_\nu^2 D_a)VP_a &&(\mathcal B=\mathcal E),\\
    B_{\nu a}&=\sum_{b\sim a}
       \operatorname{Tr}_2\bigl(A_\nu^2(I\otimes\overline{Q_b})\bigr)VP_a
                                           &&(\mathcal B=\mathcal J).
 \end{aligned}
\]
In the first line $A_\nu^2 D_a$ is the operator $A_\nu^2$ applied to the matrix vector $D_a=VP_aV^*$.
\end{definition}

\begin{lemma}\label{lem:22-12-stationarity}
There is $L_0\Ge0$ on $H$ such that
\begin{equation}\label{eq:trace-stationarity}
 \Pi=V+\sum_{\nu,a} B_{\nu a}+L_0 V,\qquad
 L_0(VV^*-B_*I)=0,\qquad \norm{L_0 V}_1\Le d/D_*.
\end{equation}
Let $q_{\nu a}=\operatorname{Re}\operatorname{tr}((VP_a)^*B_{\nu a})$. For orthonormal bases $(e_{bh})_h$ of the images of $Q_b$ these numbers are
\[
 \begin{aligned}
      q_{\nu a}&=\norm{A_\nu D_a}_2^2 &&(\mathcal B=\mathcal E),\\
      q_{\nu a}&=\sum_{b\sim a,h}\norm{A_\nu(VP_a\otimes\bar e_{bh})}_2^2
                                           &&(\mathcal B=\mathcal J).
 \end{aligned}
\]
In the last line the norm is for a map from $H$ to $\mathscr H$, with $VP_a\otimes\bar e_{bh}$ sending $x$ to $VP_a x\otimes\bar e_{bh}$. We have
\[
 \begin{gathered}
          \sum_\nu q_{\nu a}\Le \operatorname{rank}P_a,\qquad
          \sum_{\nu,a} q_{\nu a}=
             \alpha\sum_{i,\mathcal B}c_{\mathcal B}
                         \operatorname{Tr}R_{i,\mathcal B}^p\Le d,\\
          \mathfrak b(A_\nu^2)\Le e^{O(\mathcal H)},\qquad
                       \norm{A_\nu}_2^2\Le d e^{O(W)}.
 \end{gathered}
\]
The implied constants in the last line may depend on $C_D,C_b,C_\alpha$. We allow this dependence also when using these bounds in the rest of this section.
\end{lemma}
\begin{proof}
To differentiate at $V$, use the following objective on feasible $X_0$ with $A_\nu$ fixed,
\begin{equation}\label{eq:fixed-objective}
 \Psi(X_0)=\norm{X_0-\Pi}_2^2+
   \tfrac12\sum_{\nu=(i,\mathcal E),a}\norm{A_\nu D_a(X_0)}_2^2
   +\sum_{\nu=(i,\mathcal J),a,b\sim a,h}
                     \norm{A_\nu(X_0P_a\otimes\bar e_{bh})}_2^2.
\end{equation}
Indeed the derivative of a trace power contribution is $\tfrac\alpha2\operatorname{Tr}(S_\nu\,\D\mathcal B)$ by self-adjointness of $\mathcal G_i$. Both sums are the corresponding linear functionals of $\mathcal B(X_0)$. The first is convex by the positivity argument in Lemma~\ref{lem:22-11-convex} applied with fixed $S_\nu$, and the second is a squared norm. Their derivative at $V$ in direction $Y$ equals
\[
 2\operatorname{Re}\operatorname{tr}
      \Bigl(Y^*\sum_{\nu,a} B_{\nu a}\Bigr).
\]
For the first use $\D D_a=YP_aV^*+VP_aY^*$ and positivity of $A_\nu^2 D_a$ as a matrix. For the second the sum over $e_{bh}$ is the partial trace, positive since its quadratic form is a sum of positive forms. Thus $V$ also minimizes $\Psi$.

Put $Z=\Pi-V-\sum B_{\nu a}$. The one-sided derivative condition means $V$ maximizes $\operatorname{Re}\operatorname{tr}Z^*X_0$ over the feasible set. Since $Z=Z\Pi$ we can maximize over the whole operator norm ball by replacing $X_0$ by $X_0\Pi$.

In a singular value decomposition of $Z$, each right singular unit vector with nonzero singular value must be mapped by $V$ to $D_*$ times its paired left vector. Otherwise the maximum $D_*\norm{Z}_1$ would not be attained. Hence $Z=L_0V$ with $L_0=(ZZ^*)^{1/2}/D_*$, and $VV^*$ acts by $B_*$ on the support of $L_0$.

Multiply \eqref{eq:trace-stationarity} on the right by $P_a$ and take the inner product with $VP_a$. The expressions for $q_{\nu a}$ follow by cyclicity and the partial trace. They are nonnegative, as is $\operatorname{tr}((VP_a)^*L_0 VP_a)$.

Subtracting $\norm{VP_a}_2^2$ from $\operatorname{Re}\operatorname{tr}((VP_a)^*P_a)$ leaves at most $\operatorname{rank}P_a$ by completing the square. Summing gives $B_*\operatorname{tr}L_0\Le d$, so $\norm{L_0V}_1=D_*\operatorname{tr}L_0\Le d/D_*$. Moving $\mathcal G_i$ under the trace gives the sum of the $q_{\nu a}$.

For $R=R_{i,\mathcal B}$ use $R^{p-1}\Le\norm{R}^{p-2}R$. The operator and both marginal bounds on $A_\nu^2$ follow from Lemma~\ref{lem:22-11-convex}, $pW=O(\mathcal H)$ and the definition of $\alpha$, since $\mathcal G_i$ averages unitary conjugations on both factors. By trace preservation and H\"older,
\[
 \operatorname{Tr}S_\nu=\operatorname{Tr}R^{p-1}
      \Le (2d/\alpha)^{(p-2)/(p-1)}(d e^{O(W)})^{1/(p-1)}
      \Le d e^{O(W)}/\alpha.
\]
By \eqref{eq:design-parameters}, $\log\alpha/(p-1)\sim C_\alpha W$, yielding the required Hilbert--Schmidt bound.
\end{proof}

\begin{lemma}\label{lem:20-3-tensor}
For a self-adjoint $A$ on $\mathscr H$ suppose both partial traces of $A^2$ are bounded above by $mI$. Then for unitaries $U,U'$ on $H$,
\[
 \norm{[A,\widehat U-\widehat U']_{\mathrm{add}}}_2
              \Le 4\sqrt m\norm{U-U'}_2.
\]
\end{lemma}
\begin{proof}
Put $D=U-U'$ and expand the difference as $D\otimes\bar U+U'\otimes\bar D$. We have
\[
 \norm{(D\otimes\bar U)A}_2^2=
       \operatorname{tr}(D^*D\operatorname{Tr}_2 A^2)\Le m\norm{D}_2^2.
\]
Use the other partial trace for the second term and adjoints for multiplication from the other side.
\end{proof}

\begin{lemma}\label{lem:22-12-derivative-average}
For each $\nu=(i,\mathcal B)$ take independent $g,h$ of law $\mu_i$ and put $U=\pi(g)^*\pi(h)$. We have
\[
 \mathbb E\norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2
               \Le d e^{-\mathcal L_{1.73}}.
\]
For an arbitrary nonempty finite family of labels with group values $x\in V_\rho$ one may keep labels at log cost
\[
 O\bigl(j(f e^{-C_hW}+1)\bigr),
\]
so that for all retained $x,y$, all unitaries $U$ within Hilbert--Schmidt distance $e^{-70Z_*}\sqrt d$ of $\pi(x^{-1}y)$ and all $\nu$,
\begin{equation}\label{eq:19-commutation}
 \norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2
             \Le d e^{-\mathcal L_{1.71}}.
\end{equation}
\end{lemma}
\begin{proof}
Write $S=S_\nu$, $R=R_{i,\mathcal B}$, $\mathcal P=\mathcal P_i$ and $T=S+e^{-20K}I$. For $x,y>0$,
\[
 (x-y)(\log x-\log y)\Ge4(\sqrt x-\sqrt y)^2,
\]
by Cauchy--Schwarz on the integral of $1/\sqrt s$ between them. Sum in a spectral basis of $T$ with weights the squared entries of $\widehat U$. Using that $U$ and $U^{-1}$ have the same law gives
\[
 2\mathbb E\norm{[\sqrt T,\widehat U]_{\mathrm{add}}}_2^2
         \Le\operatorname{Tr}((S-\mathcal P S)\log T).
\]
Indeed both mixed products in the expansion have mean $\operatorname{Tr}((\mathcal P T)\log T)$, and $\mathcal P$ preserves the identity. Since $S=zR^{p-1}+(1-z)\mathcal P S$, the trace norm of $S-\mathcal P S$ is at most $2z(1-z)^{-1}\operatorname{Tr}S$. By Lemmas~\ref{lem:22-12-stationarity} and~\ref{lem:22-1-comparisons}, $\norm{\log T}=O(K)$ and $\norm{\sqrt T-\sqrt S}_2^2\Le d^2e^{-20K}$. Multiply by $c_{\mathcal B}\alpha$ and restore the original square root to get
\[
 \mathbb E\norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2
   \ll K d e^{O(W)}/N+\alpha d^2 e^{-20K}
              \Le d e^{-\mathcal L_{1.73}},
\]
since $d\Le e^{2K}$ and $\log\alpha=O(\mathcal H)=o(K)$.

For each $\nu$ choose a fixed $g_0$ such that at least half the $\mu_i$ mass of $h$ satisfies the pointwise squared bound $d e^{-\mathcal L_{1.72}}$ for $\pi(g_0)^*\pi(h)$. Apply Lemma~\ref{lem:22-10-translate} with \eqref{eq:sampling-cost} to obtain a common left translator for the retained labels. The difference of two resulting unitaries in the group sense is $\pi(z_0x)^*\pi(z_0y)$ for this translator $z_0$, within Hilbert--Schmidt distance $\varepsilon\sqrt d$ of $\pi(x^{-1}y)$ by local multiplication on $V_{4L}$.

Commutator norms with unitary products are bounded by sums of the individual norms. Applying Lemma~\ref{lem:20-3-tensor} with $m=e^{O(\mathcal H)}$ from Lemma~\ref{lem:22-12-stationarity} shows that the replacement of this difference by $U$ costs at most
\[
 4\sqrt m(\varepsilon+e^{-70 Z_*})\sqrt d\Le e^{-60 Z_*}\sqrt d,
\]
in the tensor commutator. This proves the bound. Restrict successively for the $2j$ indices.
\end{proof}

\begin{lemma}\label{lem:22-12-midpoint}
Let $U$ be unitary, preserving each $P_a,Q_b$ and satisfying \eqref{eq:19-commutation} for all $\nu$. For $V^\sharp=UVU^*$,
\[
 \begin{aligned}
 &\norm{V^\sharp-V}_2^2+
 \sum_{\nu=(i,\mathcal E),a}\norm{A_\nu(D_a(V^\sharp)-D_a)}_2^2\\
 &\quad+\sum_{\nu=(i,\mathcal J),a,b\sim a,h}
     \norm{A_\nu((V^\sharp-V)P_a\otimes\bar e_{bh})}_2^2
                                  \Le d e^{-\mathcal L_{1.69}}.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Use the objective $\Psi$ in \eqref{eq:fixed-objective} with its coefficients fixed. Its first term is unchanged. In the other terms replacing $V$ by $V^\sharp$ gives the same sums of squares as replacing each $A_\nu$ by $A_\nu\widehat U$. For $\mathcal J$ use $Ue_{bh}$ as bases of the same subspaces and absorb $U^*$ on the input. Using $\widehat U A_\nu$ would give the original values. For either operator, the squared error in the vectors of the sums of squares is bounded by
\[
 \norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2\,
                      \norm{\mathcal B(V)}.
\]
This follows by summing outer products of the input vectors, which gives $\mathcal E(V)$ or $\mathcal J(V)$, respectively. The original sum of squared norms is at most $d$ by Lemma~\ref{lem:22-12-stationarity}. Using Lemma~\ref{lem:22-11-convex}, the bound on $j$ in Lemma~\ref{lem:22-11-stopping} and Cauchy--Schwarz yields
\[
 0\Le\Psi(V^\sharp)-\Psi(V)\Le d e^{-\mathcal L_{1.70}}.
\]
For $V_{\mathrm{mid}}=(V+V^\sharp)/2$ we have $0\Le D_a(V_{\mathrm{mid}})\Le(D_a+D_a(V^\sharp))/2$. The map $D\mapsto\norm{A_\nu D}_2^2$ for $\mathcal E$ is nondecreasing on the positive cone. For $D_2\Ge D_1\Ge0$ the difference is the real part of $\langle D_2-D_1,A_\nu^2(D_2+D_1)\rangle$, nonnegative by preservation of positive matrices.

Thus the average of each ordinary term at the two endpoints minus its value at $V_{\mathrm{mid}}$ is at least $\norm{A_\nu(D_a(V^\sharp)-D_a)}_2^2/8$. The rectangle terms and initial quadratic give the corresponding squared differences divided by four by the parallelogram identity. Use $\Psi(V_{\mathrm{mid}})\Ge\Psi(V)$ and the last estimate to conclude.
\end{proof}

\section{Measuring a translate}\label{sec:pp-20-4}
We turn from the minimizing matrix to the measurement of a translate. Throughout this section $G$ denotes the matrix product of Definition~\ref{def:22-10-sampling-scale} with the final law $\mu_j$. Thus $G$ is exactly unitary. A group word enters only when we compare $G$ to the model of that word.

\begin{definition}\label{def:22-13-measurement}
Let $\mathcal T^0$ be a positive contraction on $\mathscr H$ with both partial traces $I$. Put
\begin{equation}\label{eq:mean-measurement}
 \mathcal T=\mathbb E_G\widehat G^*\mathcal T^0\widehat G,
\end{equation}
where $G$ is sampled using the final law. Define the cuts and the partial trace by
\begin{equation}\label{eq:measurement-cuts}
 R=\mathbf1_{[u,\infty)}(\mathcal T),\qquad
 Q=\operatorname{Tr}_2R,\qquad
 E_h=\mathbf1_{[\sigma,\infty)}(Q),\qquad F=I-E_h,
\end{equation}
where $u\in[1/(3\Lambda),2/(3\Lambda)]$ and $\sigma\in[1/\Lambda,2/\Lambda]$.
\end{definition}

\begin{lemma}\label{lem:22-13-complete}
If $T_0\Ge0$ on $\mathscr H$ has $\mathfrak b(T_0)\Le b$ with $b>0$ and $d\Ge2$, there exists a positive contraction $\mathcal T^0$ with both partial traces $I$ such that $T_0\Le4b\mathcal T^0$.
\end{lemma}
\begin{proof}
Write $Z=T_0/(4b)$, $A=I-\operatorname{Tr}_2 Z$, $B=I-\operatorname{Tr}_1 Z$. Both are between $3I/4$ and $I$ with equal trace. Take $\mathcal T^0=Z+(A\otimes B)/\operatorname{tr}A$. Its norm is at most $1/4+4/(3d)\Le1$ and both partial traces are identities.
\end{proof}

\begin{lemma}\label{lem:22-13-cuts}
The thresholds in \eqref{eq:measurement-cuts} can be chosen so that
\[
 \mathfrak b(R)\Le\beta=3\Lambda^2,\quad
 \operatorname{rank}R\Le\beta d,\quad
 \operatorname{tr}(F Q)\Le2d/\Lambda,\qquad
                  \mathcal T\Le\Lambda^{-1}I+R.
\]
For every unitary $U$ satisfying
\[
 \norm{[\mathcal T,\widehat U]_{\mathrm{add}}}_2
             \Le e^{-\mathcal L_{1.68}}\sqrt d,
\]
the same cuts give
\[
 \norm{[R,\widehat U]_{\mathrm{add}}}_2+
 \norm{[Q,U]_{\mathrm{add}}}_2+\norm{[E_h,U]_{\mathrm{add}}}_2
                        \Le e^{-\mathcal L_{1.64}}\sqrt d.
\]
\end{lemma}
\begin{proof}
Both partial traces of $\mathcal T$ are $I$ by the form of the conjugation. Thus $R\Le3\Lambda\mathcal T$ gives the rank and marginal bounds. The other two operator estimates follow directly by the thresholds.

Here is the choice ensuring uniformity. Put $\epsilon=e^{-\mathcal L_{1.68}}$. At most $4\Lambda d$ eigenvalues of $\mathcal T$ are within $\sqrt\epsilon$ of the interval for $u$, by trace. Pick $u$ by averaging so at most $24\Lambda^2\sqrt\epsilon\,d$ eigenvalues are within $\sqrt\epsilon$ of $u$. In a spectral basis the squared norm of $[R,\widehat U]_{\mathrm{add}}$ is bounded by
\[
 48\Lambda^2\sqrt\epsilon\,d+\epsilon d.
\]
Indeed the entries with a near row or column use the unit norm of each row or column. At all other entries across the cut divide the commutator entry for $\mathcal T$ by an eigenvalue difference of magnitude at least $\sqrt\epsilon$.

Put $R'=\widehat U R\widehat U^*$. Partial trace contracts the trace norm of a self-adjoint operator by decomposing it into its positive and negative parts. Since the difference has rank at most $2\beta d$,
\[
 \norm{Q-UQU^*}_2^2\Le 2\beta\norm{\operatorname{Tr}_2(R-R')}_1
                  \Le 2\beta\sqrt{2\beta d}\,\norm{R-R'}_2.
\]
Both commutators are then at most $\epsilon_1\sqrt d$ for $\epsilon_1=e^{-\mathcal L_{1.66}}$. Average over the interval for $\sigma$ to keep at most $2\Lambda\sqrt{\epsilon_1}d$ eigenvalues within $\sqrt{\epsilon_1}$ of it.

The entry estimate for the second cut is $4\Lambda\sqrt{\epsilon_1}d+\epsilon_1d$ for the squared norm of the commutator. These estimates imply the assertion since $\log\Lambda=\mathcal L_{1.5}$ and the scales satisfy Lemma~\ref{lem:22-1-comparisons}.
\end{proof}

\begin{definition}\label{def:22-13-shifts}
For these cuts, a distribution of unitary matrices $U$ is said to test the subspace $E_h H$ if it satisfies the following conditions.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item For every point of its support,
\[
 \norm{[R,\widehat U]_{\mathrm{add}}}_2+\norm{[E_h,U]_{\mathrm{add}}}_2
                           \Le e^{-\mathcal L_{1.64}}\sqrt d.
\]
\item For any event of mass at least $1/2$ in the sampling space, and any finite nonempty family of labels with values $y\in V_\rho$, one can keep labels at log loss $O(f e^{-C_hW}+1)$, find a common unitary $U_0$, and select a unitary $U_y$ in the event for each retained label such that $\norm{U_0\pi(y)-U_y}_2\Le e^{-90Z_*}\sqrt d$.
\end{itemize}
\end{definition}

\begin{lemma}\label{lem:22-13-shifts}
For any $\mathcal T^0$ the cuts of Lemma~\ref{lem:22-13-cuts} admit a distribution testing $E_h H$. Moreover, for any nonempty finite family of labels with values $x\in V_\rho$, one can keep labels at log loss $O(f e^{-C_hW}+1)$ so that
\[
 \norm{[\mathcal T,\widehat U]_{\mathrm{add}}}_2
                    \Le e^{-\mathcal L_{1.68}}\sqrt d,
\]
whenever $\norm{U-\pi(x^{-1}y)}_2\Le e^{-70Z_*}\sqrt d$ for two retained labels and $U$ is unitary.
\end{lemma}
\begin{proof}
On the space of operators on $\mathscr H$ let $V_g$ be conjugation by $\widehat{\pi(g)}$. The product $G$ is symmetric in law under inversion, so \eqref{eq:mean-measurement} expresses $\mathcal T$ as the average of the products of $N$ independent differences $V_g^*V_h$ acting on $\mathcal T^0$. By \eqref{eq:sample-averaging} and $\norm{\mathcal T^0}_2^2\Le d$,
\[
 \mathbb E_{g,h\sim\mu_j}\norm{(V_g^*V_h-I)\mathcal T}_2^2
                                         \Le2d/(2N+1).
\]
Fix $g_0$ for which a set $B$ of $h$ of mass at least $1/2$ has the norm on the left at most $e^{-\mathcal L_{1.7}}\sqrt d$. This is possible by the bound on the second moment and the size of $N$. Take $U=\pi(g_0)^*\pi(h)$ with $h$ conditioned on $B$. Lemma~\ref{lem:22-13-cuts} now gives the first condition.

Every event of conditional probability at least half has original probability at least $1/4$. Apply Lemma~\ref{lem:22-10-translate} with Lemma~\ref{lem:22-10-local-law} to the corresponding values of $h$, obtaining a left translator $z_0$. For each retained $y$ take $h=z_0y$ and $U_0=\pi(g_0)^*\pi(z_0)$. Local multiplication gives the second requirement.

Applying this argument with the whole event to a family of labels gives a common left translator. Differences of the corresponding unitaries have tensor commutator norm at most $2e^{-\mathcal L_{1.7}}\sqrt d$ and are within Hilbert--Schmidt distance $\varepsilon\sqrt d$ of the model differences. Since $0\Le\mathcal T^2\Le\mathcal T$ and both partial traces of $\mathcal T$ are $I$, Lemma~\ref{lem:20-3-tensor} shows that moving the unitary by at most $2e^{-70Z_*}\sqrt d$ costs at most $8e^{-70Z_*}\sqrt d$. This proves the uniform restriction.
\end{proof}

\section{Two sets of phases}\label{sec:pp-20-5}
Take the short model and a single commuting test set $B^+$ as in Definition~\ref{def:22-7-activity}. We will use its elements both as labels to be recovered and as phases for independent conjugations. We choose the labels first and then fix the blocks in the objective.

\begin{definition}\label{def:22-14-input}
Use sets $\mathcal A\subseteq\Psi\subseteq B^+$ with $b_{\mathcal A}=h(\mathcal A)\Ge b-h_*$. For $y\in\mathcal A$ and $x\in\Psi$ put
\[
 D_y=\pi(y),\qquad Z_x=\pi(x)=\operatorname{diag}(\chi_i(x)).
\]
Take the uniform law $\mu$ on $\Psi$ and require the matching bound with constant $L_0=e^{O(W)}$. Use the graph \eqref{eq:phase-graph} at a threshold $\delta_1$, retaining $\mathcal A$ for the label set and $b$ for $h(B^+)$. More explicitly, the first blocks are the coordinate lines $P_i$ with $d_\mu(\chi_i,1)\Ge\delta_1$. Join $i$ to $j$ when $d_\mu(\chi_i\bar\chi_j,1)\Le\delta_1/100$. Use these edges for $\mathcal R$ and the incident column lines for the second blocks $Q_j$. The degree and rank requirements of Definition~\ref{def:22-11-geometry} hold for a fixed $C_b$ by Lemma~\ref{lem:22-9-degree}. Put $\Pi=\sum_a P_a$.
\end{definition}

\begin{lemma}\label{lem:20-5-select}
Such sets exist with $\Pi$ projecting onto the span of the coordinate vectors with $v_i\Ge\theta$, where
\[
 v_i=1-|\mathbb E_\Psi\chi_i|^2,\qquad
 10^{-7}\gamma\Le\theta\Le2\cdot10^{-7}\gamma,\qquad
 \#\{i:|v_i-\theta|\Le e^{-40W}\}
                    \Le2\cdot10^7\gamma^{-1} e^{-40W}d.
\]
Moreover $\norm{(\pi(p_0)-I)(I-\Pi)}_2\Le\sqrt{\gamma d}/100$ for $p_0\in\partial\mathcal A$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:22-8-restrict} on $B^+$ with $c=10$ gives $\Psi$, losing at most $d e^{-10W}=h_*$ by Lemma~\ref{lem:22-1-comparisons}. Choose $\theta$ by averaging on this interval. Set $\delta_1=\sqrt{2-2\sqrt{1-\theta}}$ for the active coordinates. For $M=\mathbb E_\Psi Z_x$,
\[
 \mathbb E_\Psi\norm{(Z_x-M)(I-\Pi)}_2^2
   =\sum_{i:v_i<\theta}v_i\Le 2\cdot10^{-7}\gamma d.
\]
Take $\mathcal A$ where this squared norm is at most $4\cdot10^{-7}\gamma d$, keeping at least half the labels. For $p_0=x^{-1}y$ with $x,y\in\mathcal A$, use the difference $Z_y-Z_x$, multiply by $Z_x^*$ on the left and add the model error $\varepsilon\sqrt d$. This gives the assertion. We keep the uniform law on $\Psi$ for the independent conjugations.
\end{proof}

\begin{definition}\label{def:22-14-parameters}
Fix $C_m=C_D=100$ and put
\begin{equation}\label{eq:recovery-parameters}
 C_u=3010,\qquad C_t=20 C_u,\qquad C_{\mathrm{del}}=30(C_t+C_D).
\end{equation}
Use the optimum of Definition~\ref{def:22-11-optimum}, with $C_h$ chosen sufficiently large in terms of these constants and the input bounds. The choice of $C_\alpha$ may follow these choices. In estimates used to choose $C_\alpha$ we indicate explicitly when constants are independent of it.

A label difference means the unitary $D_{y_0}^*D_y$ or $Z_{x_0}^*Z_x$, respectively. Its group value is $y_0^{-1}y$ or $x_0^{-1}x$.
\end{definition}

\begin{lemma}\label{lem:22-14-prepare}
For any sufficiently large fixed $C'$ depending only on the input and the constants through $C_{\mathrm{del}}$, one may choose $C_h$ so that there are restrictions $\mathcal A_1\subseteq\mathcal A$ and $\Psi_1\subseteq\Psi$ with log losses at most $de^{-C'W}$. These restrictions have the following properties.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item All their label differences $U$ preserve each $P_a,Q_b$ and satisfy
\begin{equation}\label{eq:prepared-differences}
 \norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2
        \Le d e^{-\mathcal L_{1.71}},\qquad
 \norm{[V,U]_{\mathrm{add}}}_2\Le \sqrt d\,e^{-\mathcal L_{1.68}}.
\end{equation}
\item One can omit some first blocks, of total rank at most $d e^{-C_{\mathrm{del}}W}$, writing $\Pi'$ for the sum of the others and $V'=V\Pi'$. A random diagonal unitary $\xi$ independent of all other choices is obtained as a product of $e^{O(W)}$ differences from $\Psi_1$. It has a group value in $V_{r_* e^{O(W)}}$, with Hilbert--Schmidt model error at most $e^{-90Z_*}\sqrt d$.

For a contraction $Z$ we have $\norm{\operatorname{Cov}(\xi^*Z\xi)}\Le e^{O(W)}$. Write $\mathcal P_{\mathcal R}'$ for the coordinate projection onto the union of rectangles on the remaining rows. For every $T_0\Ge0$ on matrix vectors supported in these rows, with $T_{ii}$ its diagonal row compressions,
\[
 \norm{\mathbb E_\xi\widehat\xi^* T_0\widehat\xi}_2^2
  \Le e^{-30K}\norm{T_0}_2^2+
   e^{O(W)}\Bigl(\norm{\mathcal P_{\mathcal R}'T_0\mathcal P_{\mathcal R}'}_2^2+
                              \sum_i\norm{T_{ii}}_2^2\Bigr).
\]
\item For $U$ any label difference from $\mathcal A_1$, or any realization of $\xi$,
\[
 \norm{[U,V']_{\mathrm{add}}}_2\Le e^{-\mathcal L_{1.67}}\sqrt d.
\]
\end{itemize}
The constants in $O(W)$ here are independent of $C_\alpha$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:22-12-derivative-average} to each label set separately. Their values lie in $V_{r_*}\subseteq V_\rho$ and their unitary differences have Hilbert--Schmidt error at most $\varepsilon\sqrt d$ from the model of the quotient. By Lemma~\ref{lem:22-11-stopping}, $j\Le2e^{8C_tW}$. Take $C_h>C'+8C_t+10$ to keep each loss below $de^{-(C'+1)W}$, using $f\Le d$ and $e^{O(W)}=d^{o(1)}$.

On the retained phase labels apply Lemma~\ref{lem:22-8-restrict} with $c=C'+2$. This keeps the claimed total cost and gives a matching bound $e^{O(W)}$ on $\Psi_1$. We make the two restrictions separately and need no inclusion between $\mathcal A_1$ and $\Psi_1$. The estimates in \eqref{eq:prepared-differences} follow from the restriction and Lemma~\ref{lem:22-12-midpoint}, since $e^{-\mathcal L_{1.69}/2}\Le e^{-\mathcal L_{1.68}}$.

Apply Lemma~\ref{lem:22-9-robust} directly from $\Psi$ to $\Psi_1$. The number of exceptional rows is at most $e^{O(W)}de^{-C'W}$, with the coefficient using the matching constant on $\Psi$ and the original threshold.

Each deleted row is one first block. Thus $C'$ can be chosen before $C_h$ to give the stated rank bound. The two estimates use $V'$ with the sampling laws held fixed. The objective and its derivatives are unchanged.

Fix a label of $\Psi_1$ and use it as $y$ in Lemma~\ref{lem:22-9-dephase}. The product there, of length $e^{O(W)}$, provides $\xi$ and the estimate on $T_0$. Its covariance bound follows from Lemma~\ref{lem:22-8-phase-covariance} applied with the new matching constant.

Telescoping on the actual differences gives the model error since all prefixes are in $V_{r_* e^{O(W)}}\subseteq V_L$. All factors preserve $\Pi'$, so commutation with $V'$ costs at most the sum of the bounds for $V$. All these exponents can be fixed independently of $C_\alpha$.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Phases and centralizers}\label{part:return}
\chapter{Recovering phases}\label{ch:phase-recovery}
We form a word by placing an independent label at each of $n$ positions and conjugating each resulting factor by a random product from the preceding chapter. The labels have total entropy much larger than the log size of the ball containing the word. Even if we reveal some additional records and noisy observations, the information available about the labels is still too small to recover all of them.

We estimate each label given the later ones. The information bound forces a large list of possible labels at some position. On a common set obtained from this list, the corresponding phases are close after a fixed measurement. A separate covering estimate controls the columns left undetermined.

\section{One noisy observation}\label{sec:pp-21-1}
Keep the constants of \eqref{eq:recovery-parameters} and the two restrictions of Lemma~\ref{lem:22-14-prepare}. We first estimate the effect of a single position on a positive operator on the space of matrices. The estimate will also apply conditionally, with that operator determined by earlier records.

\begin{definition}\label{def:22-15-step}
Let $D$ be any unitary label difference from $\mathcal A_1$, and let $\xi$ be the independent phase product. Take $G$ as in Lemma~\ref{lem:22-10-sampling} for the final law. On the union of the remaining squares $P_a\times P_a$ take the entries of $Z$ to be mutually independent centered circular complex Gaussians of variance $\sigma_n^2=e^{4W}$. Set the other entries to zero. The real and imaginary parts have variance $\sigma_n^2/2$ each. Take $G,\xi,Z$ mutually independent. Define
\begin{equation}\label{eq:independent-matrices}
 \begin{aligned}
   A&=G D\xi G^*,\qquad M_G=G V'(V')^*G^*/B_*,\\
   H_1&=G V'D\xi(V')^* G^*/B_*,
       \qquad N_1=G V'Z(V')^*G^*/B_*.
 \end{aligned}
\end{equation}
The matrix $H_1$ is a contraction and $M_G$ is a positive contraction. The noisy observation consists of the retained diagonal blocks of $D\xi+Z$. Together with $G$ it determines $H_1+N_1$.

For any fixed matrix $L$ of norm at most $\tau^{-1}$ use the linear maps on $\mathscr H$
\[
 \mathscr D(Y)=H_1^* L Y A,\qquad
                  \mathscr N(Y)=N_1^* L Y A.
\]
\end{definition}

\begin{lemma}\label{lem:22-15-means}
We have
\[
 \norm{H_1^*-A^*M_G}_2+\norm{[A,M_G]_{\mathrm{add}}}_2
                         \Le e^{-\mathcal L_{1.65}}\sqrt d.
\]
For $Q_M=\mathbb E M_G$ the decomposition of $M_G-Q_M$ from Lemma~\ref{lem:22-11-stopping} holds with the enlarged remainder bound. For any fixed contraction $J$ the conditional covariance of $H_1^* J A$ for fixed $G,D$ has norm at most $e^{O(W)}$, uniformly in $J$, independently of $C_\alpha$.
\end{lemma}
\begin{proof}
The first inequality follows by moving $D,\xi$ and their inverses across $V'$ and $(V')^*$, using Lemma~\ref{lem:22-14-prepare} and $\norm{V'}\Le D_*$. The omission costs at most $\tau^8 d$ in rank, so Lemma~\ref{lem:22-11-stopping} applies. For the covariance write
\[
 H_1^* J A
     =B_*^{-1}G V'\xi^*
        \bigl(D^*(V')^*G^*JGD\bigr)\xi G^*.
\]
The two factors with $V'$ can each be divided by $D_*$ to give contractions. Apply the covariance bound from Lemma~\ref{lem:22-14-prepare} to the middle conjugation and use that multiplication on either side by contractions contracts Hilbert--Schmidt norm.
\end{proof}

\begin{lemma}\label{lem:22-15-rearrange}
Let $T_0=\sum_j|Y_j\rangle\langle Y_j|\Ge0$ on $\mathscr H$. Define
\[
 \Phi_{T_0}(Z_0)=\sum_jY_j^* Z_0Y_j.
\]
Then $T_0$ determines $\Phi_{T_0}$, and with $\mathfrak b$ as in Definition~\ref{def:22-11-geometry} we have
\[
 \norm{\Phi_{T_0}}_2=\norm{T_0}_2,\qquad
 \norm{\Phi_{T_0}}\Le\mathfrak b(T_0).
\]
Replacing $Y_j$ by $LY_j$ gives $\widetilde T_0$ with
\[
 \norm{\widetilde T_0}_2\Le\norm{L}^2\norm{T_0}_2,\qquad
     \mathfrak b(\widetilde T_0)\Le\norm{L}^2\mathfrak b(T_0).
\]
The same bounds hold for multiplication on the right.
\end{lemma}
\begin{proof}
The entry of $\Phi_{T_0}$ from $(i,l)$ to $(u,v)$ is $\sum_j\overline{(Y_j)_{iu}}(Y_j)_{lv}$, the $(lv,iu)$ entry of $T_0$. This gives the Hilbert--Schmidt equality. The two partial traces are $\sum_jY_jY_j^*$ and the conjugate of $\sum_jY_j^*Y_j$. By Cauchy--Schwarz,
\[
 |\operatorname{tr}(X^*\Phi_{T_0}(Z_0))|
            \Le\Bigl(\sum_j\norm{Y_j X}_2^2\Bigr)^{1/2}
                   \Bigl(\sum_j\norm{Z_0 Y_j}_2^2\Bigr)^{1/2}
            \Le\mathfrak b(T_0)\norm{X}_2\norm{Z_0}_2.
\]
The last estimates follow from the same partial trace formulas and conjugation of $T_0$ by $L\otimes I$ or $I\otimes\bar L^*$.
\end{proof}

\begin{lemma}\label{lem:22-15-propagation}
For any fixed $C_1>0$ one may take $C_\theta$ sufficiently large, then $C_\alpha$ sufficiently large, so that for every fixed $T_0\Ge0$ and $L,D$ as in one step,
\[
 \mathbb E_G\bigl\lVert \mathbb E_{\xi,Z}
        (\mathscr D T_0\mathscr D^*+\mathscr N T_0\mathscr N^*)\bigr\rVert _2^2
 \Le e^{-C_1 W}\norm{T_0}_2^2+
                   e^{O(W)} m_* \mathfrak b(T_0)^2 ,
       \qquad m_*=d e^{-C_\alpha\mathcal H/2}.
\]
The constant in the last $O(W)$ is independent of $C_\theta,C_\alpha$.
\end{lemma}
\begin{proof}
Write $T_0=\sum_j|Y_j\rangle\langle Y_j|$ and use $\widetilde T_0$ of Lemma~\ref{lem:22-15-rearrange}. Put $\theta=e^{-C_\theta W}$. For either $\mathcal B=\mathcal E,\mathcal J$ let $R_G=\widehat G\,\mathcal B(V')\,\widehat G^*$. For any fixed linear map $L_1$ on $\mathscr H$ we have
\[
 \mathbb E_G\operatorname{Tr}(L_1^*L_1 R_G)
    \Le2\theta\norm{L_1}_2^2+e^{O(W)}m_*\norm{L_1}^2,
\]
by Lemma~\ref{lem:22-11-tail}, even after omitting blocks. The factors implicit in $e^{O(W)}$ below are independent of $C_\theta,C_\alpha$.

\noindent\textup{(1)} Hold $G,\xi$ fixed. After averaging in $Z$ the rearranged map associated with $\mathscr N T_0\mathscr N^*$ is
\[
 Z_0\longmapsto \frac{\sigma_n^2}{B_*^2}
         A^*\Phi_{\widetilde T_0}\bigl(
                  \widehat G\,\mathcal E(V')\,\widehat G^*(Z_0)\bigr) A.
\]
Indeed for any matrix $X_0$ the expectation of $Z X_0 Z^*$ is $\sigma_n^2\sum_a\operatorname{tr}(P_a X_0)P_a$ on retained blocks by independence of entries. Inserting $V'$ on the two sides gives precisely the displayed operator.

For $\mathcal B=\mathcal E$ its squared Hilbert--Schmidt norm is
\[
 (\sigma_n^4/B_*^4)\operatorname{Tr}(\Phi_{\widetilde T_0}^*\Phi_{\widetilde T_0}R_G^2).
\]
We have $R_G^2\Le e^{O(W)} R_G$ by Lemma~\ref{lem:22-11-convex}. Jensen's inequality in $\xi$, the trace bound and Lemma~\ref{lem:22-15-rearrange} give
\[
 \mathbb E_G\norm{\mathbb E_{\xi,Z}\mathscr N T_0\mathscr N^*}_2^2
       \Le e^{O(W)}\bigl(\theta\norm{T_0}_2^2+m_*\mathfrak b(T_0)^2\bigr).
\]
\noindent\textup{(2)} Set
\[
 Y'_j=D^*(V')^*G^*L Y_j GD,\qquad
    T'=\sum_j|Y'_j\rangle\langle Y'_j|=U\widetilde T_0 U^*,\qquad
    U=(D^*(V')^*G^*)\otimes\overline{D^*G^*}.
\]
Then $\mathscr D(Y_j)=B_*^{-1} G V'\xi^*Y'_j\xi G^*$. As $D$ preserves all the blocks, $T'$ is supported in the retained active rows. Average first in $\xi$ using Lemma~\ref{lem:22-14-prepare}. The outer multiplications including $B_*^{-1}$ are contractions. It follows that the squared norm after averaging is bounded by
\[
 e^{-30K+O(W)}\norm{T_0}_2^2+
        e^{O(W)}\Bigl(\norm{\mathcal P_{\mathcal R}' T'}_2^2+
                                  \sum_i\norm{T'_{ii}}_2^2\Bigr).
\]
We used Lemma~\ref{lem:22-15-rearrange} and $\norm{L}\Le\tau^{-1}$ for the first term. Since $D$ preserves each of the two families,
\[
 U^*\mathcal P_{\mathcal R}'U
        =\widehat G\,\mathcal J(V')\,\widehat G^*.
\]
Thus the rectangle term is at most $\norm{U}^2\operatorname{Tr}(\widetilde T_0^2 R_G)$ with $\mathcal B=\mathcal J$. Apply the trace bound with $L_1=\widetilde T_0$.

For a row $i$ in $P_a$ the compression $T'_{ii}$ has the same norm and Hilbert--Schmidt norm as
\[
 \Phi_{\widetilde T_0}
       (G V'D e_i e_i^*D^*(V')^*G^*),
\]
by conjugation and transposition. The argument is positive and bounded by $G D_a(V')G^*$. The map $\Phi_{\widetilde T_0}$ preserves positive matrices and Hilbert--Schmidt norm is nondecreasing in positive order. Therefore
\[
 \sum_i\norm{T'_{ii}}_2^2\Le
       r_b\operatorname{Tr}(\Phi_{\widetilde T_0}^*
              \Phi_{\widetilde T_0}R_G)
                  \qquad(\mathcal B=\mathcal E).
\]
This uses the identity between a sum of squares over the blocks and the trace against their outer products. Apply the trace bound again. Averaging over $G$ and adding the previous estimates costs a further factor two in squared norms. Now choose $C_\theta$ to absorb all multiples of $\theta$ and then $C_\alpha$ to give Lemma~\ref{lem:22-11-tail}. Since $W=o(K)$, the term with $e^{-30K}$ is also absorbed.
\end{proof}

\section{Covariances of partial products}\label{sec:pp-21-2}
Repeat the preceding experiment independently at each position, allowing the label laws to vary. We keep a finite record of the choices and estimate the conditional covariance of a product given this record.

\begin{lemma}\label{lem:22-16-classify}
For a random matrix $J$ of finite support with $\norm{J}_2\Le\sqrt d$ and $\ell\Ge1$ there is a deterministic record of entropy $\Le C(d/\ell)\log(2+d)$ such that in each positive probability class the covariance as a matrix vector has operator norm at most $\ell$.
\end{lemma}
\begin{proof}
If the covariance norm in a current class exceeds $\ell$, project onto a top eigenvector and split by squares of side $\sqrt\ell/4$ in the complex plane. The conditional variance along this vector was greater than $\ell$ and in each new class it is at most $\ell/8$ by the diameter of a square. The other orthogonal coordinates cannot increase their variance on average, by the least squares property of conditional means.

The mean drop in total variance within the class is at least $\ell/2$. There are $O((1+\sqrt{d/\ell})^2)$ occupied squares. Each split is proper, so this recursion terminates. Weighting the drops by the probabilities of reaching each class, their sum is at most $d$. The entropy chain rule of Lemma~\ref{lem:93-calculus} therefore gives the claim.
\end{proof}

\begin{definition}\label{def:22-16-prefixes}
At position $i=1,\ldots,n$ take a fresh independent label difference $D_i$ with a prescribed law, together with independent samples $G_i,\xi_i,Z_i^{\mathrm{noise}}$ as in one step. Write $A_i,H_i,N_i,M_i$ for the four matrices $A,H_1,N_1,M_G$ in \eqref{eq:independent-matrices}. The labels are chosen from $\mathcal A_1$ relative to a fixed anchor at each position, which may vary with $i$. Start with trivial record $\mathcal C_0$. Put
\begin{equation}\label{eq:prefix-products}
 B_i=A_1\cdots A_{i-1},\qquad
 U_i=\prod_{h<i} L_h^*(H_h+N_h),\qquad
 W_i=U_i^* B_i,\qquad Z_i=\mathbb E[W_i\mid\mathcal C_{i-1}].
\end{equation}
The products are in increasing order, with empty products equal to $I$. Take $L_i$ to be the inverse of $Z_i$ on singular values at least $\tau$, zero on the omitted singular directions. Thus $L_i Z_i=I-J_i$ where $J_i$ projects onto the omitted right singular directions, $\norm{L_i}\Le\tau^{-1}$ and $\norm{Z_i J_i}_2\Le\tau\sqrt d$.

We form $B_i,U_i,W_i,Z_i,L_i,J_i$ for $1\Le i\Le n+1$. New samples and records are needed only for $1\Le i\Le n$. For these indices, with $Y_i=H_i^*(I-J_i)A_i$, set
\[
 \bar Y_i=\mathbb E_{\xi_i}Y_i,
\]
for fixed $\mathcal C_{i-1},G_i,D_i$. Given the previous record, apply Lemma~\ref{lem:22-16-classify} to $\bar Y_i$ with $\ell=e^{C_{\mathrm{rec}}W}$. Append the resulting record to form $\mathcal C_i$. The conditional entropy cost is at most $h_0=C d e^{-C_{\mathrm{rec}}W}\log(2+d)$. The constant $C_{\mathrm{rec}}$ is taken sufficiently large in terms of $C_h,C_t$ and the exponential moment constant of Lemma~\ref{lem:22-11-stopping}, independently of $C_\theta,C_\alpha$.
\end{definition}

\begin{lemma}\label{lem:22-16-deficit}
For every $i\Le n$ we have
\[
 Z_{i+1}=\mathbb E[Y_i\mid\mathcal C_i],\quad
 \norm{Z_i}\Le1,\quad
 \mathbb E\operatorname{tr}(M_i J_i)
    =\mathbb E\operatorname{tr}(Q_M J_i)
                 \ll i\tau d,\qquad Q_M=\mathbb E M_i.
\]
\end{lemma}
\begin{proof}
The new record depends only on the previous one and $G_i,D_i$. Given $\mathcal C_i,G_i,D_i$, the past retains its conditional law given $\mathcal C_{i-1}$, and the fresh phase and noise have their original independent laws. Expand
\begin{equation}\label{eq:prefix-error}
 W_{i+1}
    =Y_i+N_i^*(I-J_i)A_i
            +(H_i^*+N_i^*)L_i(W_i-Z_i)A_i.
\end{equation}
The last two terms have mean zero conditional on $\mathcal C_i$, by centering first the past in the last term. The formula for $Z_{i+1}$ and the contraction bound follow since $Z_1=I$ and $Y_i$ is a contraction.

Write $\bar M_i=\mathbb E[M_i\mid\mathcal C_i]$. Then
\[
 \mathbb E\norm{\bar M_i-Q_M}_2\ll\tau^4\sqrt d.
\]
To see this, apply Lemmas~\ref{lem:22-15-means} and~\ref{lem:22-11-stopping} to the fresh $M_i$, independent of the old record. For a new record of conditional probability $p_1$ the conditional mean of the subgaussian term has norm at most $\sqrt{2v_1\log(1/p_1)}$, with $v_1=e^{O(W)}$ its parameter.

Indeed apply Jensen to the exponential on this event, test in the direction of its conditional mean and optimize the length. Average to get $\sqrt{2v_1 h_0}$, at most $\tau^4\sqrt d$ by the choice of $C_{\mathrm{rec}}$. The conditional mean of the remainder contributes at most $8\tau^4\sqrt d$ in expectation by its mean square estimate.

Now fix $\mathcal C_i$ and write $a_1=\operatorname{tr}(\bar M_i J_{i+1})$, $b_1=\operatorname{tr}(\bar M_i J_i)$, $\epsilon_1=e^{-\mathcal L_{1.65}}$. Replace $H_i^*$ by $A_i^*M_i$ in the conditional mean of $Y_i$ using Lemma~\ref{lem:22-15-means}. Taking the trace against $J_{i+1}$ costs $O(\epsilon_1 d)$ for this replacement and for replacing $A_i^*M_i A_i$ by $M_i$. The resulting cross term is the conditional mean of the inner product of
\[
 M_i^{1/2}A_i J_{i+1}\quad\text{and}\quad
 M_i^{1/2}J_i A_i.
\]
By Cauchy--Schwarz and the bound on $\norm{Z_{i+1}J_{i+1}}_2$,
\[
 a_1\Le \tau d+O(\epsilon_1 d)+
                \sqrt{a_1+O(\epsilon_1 d)}\sqrt{b_1}.
\]
Bounding the product by half the sum of squares gives $a_1\Le b_1+O(\tau d)$. Replacing $\bar M_i$ by $Q_M$ in both traces costs $O(\tau^4d)$ in expectation. Sum from $J_1=0$ and use independence of $M_i$ from $J_i$.
\end{proof}

\begin{definition}\label{def:22-16-covariance}
Take $T_i=\operatorname{Cov}(W_i\mid\mathcal C_{i-1})$ as an operator on $\mathscr H$, the conditional expectation of the outer product of $W_i-Z_i$ with itself. Use the maps $\mathscr D_i,\mathscr N_i$ from Definition~\ref{def:22-15-step} with $L=L_i$. Put $T_1^{(0)}=T_1^{(1)}=0$ and
\[
 \begin{aligned}
      T_{i+1}^{(0)}&=\operatorname{Cov}(Y_i\mid\mathcal C_i)+
         \operatorname{Cov}(N_i^*(I-J_i)A_i\mid\mathcal C_i),\\
      T_{i+1}^{(1)}&=\mathbb E[
         \mathscr D_i T_i\mathscr D_i^*+
                \mathscr N_i T_i\mathscr N_i^*\mid\mathcal C_i].
 \end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:22-16-estimates}
We have $T_i=T_i^{(0)}+T_i^{(1)}$ and, for all records of positive probability,
\begin{equation}\label{eq:20-covariance}
 \mathfrak b(T_i^{(0)})\Le e^{C_0W},\qquad
          \mathfrak b(T_i)\Le e^{C_3\mathcal H},
\end{equation}
with fixed $C_0,C_3$ independent of $C_\theta,C_\alpha$. Given any fixed $C_{\mathrm{old}}>0$, one may choose $C_\theta$ and then $C_\alpha$ sufficiently large that for all $i$,
\begin{equation}\label{eq:20-old}
 \mathbb E\norm{T_i^{(1)}}_2^2
                \Le d e^{-C_{\mathrm{old}}W}.
\end{equation}
All these estimates are uniform in the choices of label laws.
\end{lemma}
\begin{proof}
\emph{The two contributions.} Use the expansion \eqref{eq:prefix-error}. The conditional law of the past there gives zero cross terms between the term involving $W_i-Z_i$ and the first two terms. The two terms inside that last summand have zero cross moment by centering the noise. This also eliminates the cross term between $Y_i$ and $N_i^*(I-J_i)A_i$. The stated decomposition follows.

For $Y_i$, the covariance norm given $\mathcal C_i,G_i,D_i$ is bounded by $e^{O(W)}$ by Lemma~\ref{lem:22-15-means}. Its conditional mean $\bar Y_i$ has conditional covariance norm at most $\ell$ given $\mathcal C_i$ by construction. Adding by the law of total covariance gives the bound for the operator norm. The partial traces of the centered covariance are at most those of the second moment, bounded by $I$ since $Y_i$ is a contraction.

The vector covariance of $(Z_i^{\mathrm{noise}})^*$ has norm at most $\sigma_n^2$ and both partial traces have norm at most $r_b\sigma_n^2$. The transformation to $N_i^*(I-J_i)A_i$ uses left and right contractions for fixed $G_i,D_i,\xi_i$. Apply Lemma~\ref{lem:22-15-rearrange} and then conditionally average. This proves the first bound.

\noindent\emph{Uniform bounds on transport.} For the transported term the deterministic part has $\mathfrak b$ at most $\tau^{-2}\mathfrak b(T_i)$ by Lemma~\ref{lem:22-15-rearrange}. In the other part, for fixed $G_i,D_i,\xi_i$ we have
\[
 \mathbb E N_i^*N_i\Le r_b\sigma_n^2 I,\qquad
             \mathbb E N_iN_i^*\Le r_b\sigma_n^2 I.
\]
For the operator norm, dominate $T_i$ by $\mathfrak b(T_i)I$ before applying the transport. The resulting bound is $\tau^{-2}r_b\sigma_n^2\mathfrak b(T_i)$ by the first inequality. For the marginals write $T_i=\sum_q|X_q\rangle\langle X_q|$.

The two sums of products of $N_i^* L_i X_q A_i$ and their adjoints are bounded in mean by the same expression, using the first inequality after summing $X_q X_q^*$ in the first marginal, and the second inequality before summing $X_q^*L_i^*L_iX_q$ in the other.

Hence $\mathfrak b(T_{i+1}^{(1)})\Le e^{C_2W}\mathfrak b(T_i)$. Iterate for at most $n=\lceil K^{.35}\rceil$ steps, using $nW=O(\mathcal H)$. These bounds prove the claimed independence of $C_0,C_3$.

\noindent\emph{Averaging over fresh choices.} For the mean square estimate condition first on $\mathcal C_i,G_i,D_i$ and average the fresh phase and noise. They retain their unconditional laws, since the record does not use them. Then average over $G_i,D_i$ given $\mathcal C_i$, bounding the squared norm by Jensen. Finally average the records. Given $\mathcal C_{i-1}$ the input $T_i,L_i$ is fixed and $G_i,D_i$ are fresh independent draws. Thus Lemma~\ref{lem:22-15-propagation} gives
\[
 \mathbb E\norm{T_{i+1}^{(1)}}_2^2
   \Le e^{-C_1W}\mathbb E\norm{T_i}_2^2+
        d\exp\bigl(O(W)-C_\alpha\mathcal H/2+2C_3\mathcal H\bigr).
\]
Also $\norm{T_i^{(0)}}_2^2\Le\norm{T_i^{(0)}}\operatorname{Tr}T_i^{(0)}\Le d e^{2C_0W}$. Choose $C_1>2C_0+C_{\mathrm{old}}+5$, choose $C_\theta$ as in that lemma, and then $C_\alpha$ large enough for it and larger than $5C_3+10$. The inequality $\norm{T_i}_2^2\Le2\norm{T_i^{(0)}}_2^2+2\norm{T_i^{(1)}}_2^2$ now gives the mean square estimate by induction.
\end{proof}

\section{Recovery given a suffix}\label{sec:pp-21-3}
We choose the label laws in Definition~\ref{def:22-16-prefixes} successively, always before sampling any labels. The finite label at position $i$ will be denoted by $x_i$, and $D_i$ is the corresponding unitary difference. Put $\mathcal L'(Y)=\sum_{a:\,P_a\Le\Pi'}P_a Y P_a$. As an operator on matrix vectors it is an orthogonal projection of rank at most $r_b d$.

\leavevmode\phantomsection\label{def:22-17-procedure}%
Put $\eta=\sqrt{f/(nb)}$, so $\eta\to0$ by the activity bound and $\eta\Ge(3n)^{-1/2}$ since $b\Le h(V_{4L})\Le3f$. In particular $h_*=o(\eta b_{\mathcal A})$ by $b_{\mathcal A}\Ge b-h_*$ and the lower bound on $b$. Fix $C_{\mathrm{old}}>100(C_t+C_D+C_u+C_b+1)$ and take $C_\theta,C_\alpha$ as in Lemma~\ref{lem:22-16-estimates}. At position $i$ take
\begin{equation}\label{eq:20-measurement}
 R_i^0=\mathbb E\bigl[(L_i\otimes I)
             T_i^{(0)}(L_i\otimes I)^*\bigr].
\end{equation}
This is determined by previous laws alone. By Lemma~\ref{lem:22-15-rearrange} and \eqref{eq:20-covariance} we have $\mathfrak b(R_i^0)\Le\tau^{-2} e^{C_0W}$. By Lemma~\ref{lem:22-13-complete} take a positive contraction $\mathcal T_i^0$ with both partial traces $I$ and $R_i^0\Le 4\tau^{-2} e^{C_0W}\mathcal T_i^0$. Take its average $\mathcal T_i$ and cuts $R_i,Q_i,E_{h,i},F_i$ as in Lemma~\ref{lem:22-13-cuts}.

Use Lemma~\ref{lem:22-13-shifts} on $\mathcal A_1$ to obtain $\mathcal A_{1,i}$, with the cut estimates valid for all label differences since their Hilbert--Schmidt model errors are at most $\varepsilon\sqrt d$. Fix $x_{*,i}\in\mathcal A_{1,i}$ and take $x_i$ uniform there, with
\[
 D_i=D_{x_{*,i}}^*D_{x_i}.
\]
Hence $h(\mathcal A_{1,i})\Ge b_{\mathcal A}-o(\eta b_{\mathcal A})$ by Lemmas~\ref{lem:22-14-prepare},~\ref{lem:22-1-comparisons} and $b_{\mathcal A}\Ge b-h_*$. These deterministic choices of laws are made before drawing the independent positions.

At each position use
\begin{equation}\label{eq:20-signal}
 \begin{aligned}
   H_i'&=\mathcal L'\bigl((V')^*F_i(I-G_i^*J_iG_i)V'\bigr),\\
   H_i^0&=\mathcal L'\bigl((V')^*F_iV'\bigr).
 \end{aligned}
\end{equation}
Only $H_i'$ depends on the realized draws. Write $s_0=e^{-C_u W}$.

\begin{lemma}\label{lem:22-17-recover}
Use the same observations for recovery at every position $i$.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item For $1\Le j\Le n$ reveal the draws defining $G_j,\xi_j$, including the independently sampled labels defining their group words.
\item Let $g_j,\zeta_j$ be the group values for $G_j,\xi_j$. For the word itself reveal only the single matrix
\[
 \pi\Bigl(\prod_{j=1}^n g_j x_{*,j}^{-1}x_j\zeta_j g_j^{-1}\Bigr),
\]
with factors in increasing order.
\item Give the discrete records $\mathcal C_n$ and the noisy blocks from Definition~\ref{def:22-15-step} at all positions.
\end{itemize}
For a fixed $i$, given these observations and the actual suffix labels $x_{i+1},\ldots,x_n$, one can estimate $H_i' D_i$ to within $s_0^3\sqrt d$ in Hilbert--Schmidt norm with failure probability $o(\eta)$ under the original law. Moreover $H_i'$ is known under the same observations, and
\[
 \Pr(\norm{H_i'-H_i^0}_2>s_0^2\sqrt d)=o(\eta).
\]
\end{lemma}
\begin{proof}
The records give $L_i,J_i$ and the noisy observations give $U_i$ via \eqref{eq:prefix-products}. Thus \eqref{eq:20-signal} gives $H_i^\prime$ without the label $x_i$. First suppose the exact unitary product is known and use the estimate
\[
 \mathcal L'\bigl((V')^*F_i G_i^* L_i U_i^*
                           B_i A_i G_i\xi_i^* V'\bigr).
\]
The prefix $B_i A_i$ is obtained by removing the known suffix. Since $A_i G_i\xi_i^*V'=G_iD_iV'$, the expression equals
\[
 \mathcal L'\bigl((V')^*F_iG_i^* L_i W_i G_i D_i V'\bigr).
\]
We bound its error in three parts.

\noindent\emph{Conditional mean.} Replacing $W_i$ by $Z_i$ gives $L_i Z_i=I-J_i$. Moving $D_i$ across $V'$ then gives $H_i'D_i$, since $D_i$ preserves all retained blocks. The change in this move is at most $D_*e^{-\mathcal L_{1.67}}\sqrt d$ by Lemma~\ref{lem:22-14-prepare}. The deterministic comparison is
\[
 \norm{H_i'-H_i^0}_2^2
    \Le D_*^2\norm{J_iG_i V'}_2^2
    =D_*^4\operatorname{tr}(M_i J_i).
\]
By Lemma~\ref{lem:22-16-deficit} its expectation is $O(D_*^4 n\tau d)$. Markov's inequality gives the probability assertion, since $D_*^4 n\tau s_0^{-4}=o(\eta)$.

\noindent\emph{Centered fluctuation.} Conditional on $\mathcal C_{i-1},G_i,D_i$ the input $W_i-Z_i$ has covariance $T_i$. For a linear measurement $\mathcal M$ its expected squared output is $\operatorname{Tr}(\mathcal M^*\mathcal M T_i)$.

Thus the two positive contributions from Lemma~\ref{lem:22-16-estimates} can be bounded separately. On $T_i^{(1)}$ use rank $\Le r_b d$ and operator norm $\Le D_*^2/\tau$ of the displayed measurement. By Cauchy--Schwarz and \eqref{eq:20-old} the contribution after expectation is at most
\[
 \sqrt{r_b d}\,(D_*^4/\tau^2)
                 \sqrt{\mathbb E\norm{T_i^{(1)}}_2^2}
        \Le d\sqrt{r_b}\,D_*^4\tau^{-2} e^{-C_{\mathrm{old}} W/2}.
\]
On $T_i^{(0)}$ move $D_i$ across $V'$ before estimating. For a second moment with $\mathfrak b\Le e^{C_0W}$, right multiplication by a matrix $C$ gives total squared mass at most $e^{C_0W}\norm{C}_2^2$ by the second marginal. Thus this move costs squared mass at most
\[
 D_*^2\tau^{-2}e^{C_0W-2\mathcal L_{1.67}}d.
\]
Remove the rightmost $D_i$ by unitary invariance. Now apply $L_i$ on the left, conjugate by $G_i^*$ and apply the fixed measurement $Y\mapsto\mathcal L'((V')^*F_i YV')$. By \eqref{eq:20-measurement} the averaged second moment before measurement is
\[
 \mathbb E_{G_i}\widehat G_i^*R_i^0\widehat G_i
                \Le 4\tau^{-2}e^{C_0W}\mathcal T_i,
\]
by independence. Use $\mathcal T_i\Le\Lambda^{-1}I+R_i$ from Lemma~\ref{lem:22-13-cuts}. The identity term uses the rank $r_bd$ and norm bound $D_*^2$. The term $R_i$ first meets the projection $F_i\otimes I$, with trace after compression $\operatorname{tr}(F_i Q_i)\Le2d/\Lambda$. The two terms give at most
\[
 e^{O(W)}(r_b+2)d/\Lambda.
\]
This bounds the main term after the move. A factor two in combining it with the move error is harmless.

\noindent\emph{Replacing the product.} For $G_i$ the group value is in $V_{2Nr}$ by Lemma~\ref{lem:22-10-local-law}. The remaining factors have group values in $V_{r_* e^{O(W)}}$ by Lemma~\ref{lem:22-14-prepare}. All prefixes of the full word lie in $V_L$, since
\[
 n(4Nr+r_* e^{O(W)})<L.
\]
Each actual matrix factor expands into model matrices and adjoints. Multiplication along prefixes bounds the Hilbert--Schmidt error of the full product by $n(4N+e^{O(W)})\varepsilon\sqrt d\Le e^{-90Z_*}\sqrt d$. The estimator replaces $B_i A_i$ by the observed matrix times $(A_{i+1}\cdots A_n)^*$. Removing this exact suffix leaves the error unchanged.

With probability at least $1-nd^2 e^{-K^2}$ every complex noise entry has modulus at most $K e^{2W}$ by integration of its Gaussian density. The blocks have rank at most $r_b\Le e^{C_bW}$, so on this event
\[
 \norm{U_i}\Le\bigl(\tau^{-1}(1+r_b K e^{2W})\bigr)^n
               \Le e^{O(\mathcal H)},
\]
for every $i$. Here $\norm{N_i}\Le\norm{Z_i^{\mathrm{noise}}}$, $\norm{H_i}\Le1$ and $nW=O(\mathcal H)$. The linear measurement on the product has norm at most $D_*^2\tau^{-1}\norm{U_i}$ on matrix vectors. Thus the replacement costs at most $e^{-80Z_*}\sqrt d$ on this event.

The first two parts were estimated under the original law. Their error in estimating $H_i'D_i$ has mean squared norm $o(\eta s_0^6 d)$ by the choice of $C_{\mathrm{old}}$ and Lemma~\ref{lem:22-1-comparisons}. Use Markov's inequality with threshold $s_0^3\sqrt d/2$ and add the probability $nd^2e^{-K^2}=o(\eta)$ of the noise exception.
\end{proof}

\begin{lemma}\label{lem:22-17-list}
For some position $i$, a realization $H'$ of $H_i'$ with $\norm{H'-H_i^0}_2\Le s_0^2\sqrt d$ and $\mathcal A_0\subseteq\mathcal A_{1,i}$ satisfy
\[
 h(\mathcal A_0)\Ge(1-\eta)b_{\mathcal A},
\]
and all the signals $H'D_{x_{*,i}}^*D_x$, $x\in\mathcal A_0$, lie in a common Hilbert--Schmidt ball of radius $s_0^3\sqrt d$.
\end{lemma}
\begin{proof}
Write $\mathbf x=(x_1,\ldots,x_n)$ and let $\mathcal O$ consist of the observations in Lemma~\ref{lem:22-17-recover}. The first, public choices are independent of $\mathbf x$. The group product takes at most $|V_L|$ values, of log size at most $3f$. The discrete records have entropy at most $nh_0$ by the chain rule.

Conditional on the public choices, product, labels and records, the Gaussian noises retain their original independent laws, since none of these data uses the noises. In each noisy block observation the signal, aggregated over that position, has squared norm at most $d$, by unitarity. The Gaussian estimate of Lemma~\ref{lem:93-Gaussian} applied to the concatenated real and imaginary entries with variance $\sigma_n^2/2$ gives
\begin{equation}\label{eq:20-information}
 \mathsf I(\mathbf x;\mathcal O)
      \Le 3 f+n h_0+n d/\sigma_n^2
      =3 f+o(f).
\end{equation}
Here $C_{\mathrm{rec}}$ was taken large and $\log(d/f)=o(W)$.

If the conclusion fails then for the realized suffix and observations at position $i$ the estimate of Lemma~\ref{lem:22-17-recover} supplies a list of candidate labels of size less than $\exp((1-\eta)b_{\mathcal A})$.

Use the empty list if $H_i'$ fails its required bound, and otherwise take every candidate in the indicated ball about the estimate. The realized label lies in this list except with probability $o(\eta)$, uniformly in $i$. Giving the indicator of failure and applying Lemma~\ref{lem:93-calculus} yields
\[
 \mathsf H(x_i\mid\mathcal O,x_{i+1},\ldots,x_n)
            \Le\log2+(1-\eta)b_{\mathcal A}+o(\eta)b_{\mathcal A}.
\]
Each independent label has entropy at least $b_{\mathcal A}-o(\eta b_{\mathcal A})$. The chain rule \eqref{eq:10-chain} in reverse order would therefore give $\mathsf I(\mathbf x;\mathcal O)\Ge(1-o(1))n\eta b_{\mathcal A}$. But
\[
 \frac{n\eta b_{\mathcal A}}{f}
 =(1+o(1))\sqrt{\frac{nb}{f}}\longrightarrow\infty,
\]
by the choice of $\eta$ and Definition~\ref{def:22-14-input}. This contradicts \eqref{eq:20-information}.
\end{proof}

\begin{proposition}\label{prop:22-17-concentration}
One can choose a measurement with cuts $R,Q,E_h,F$ and a set $\mathcal A_0\subseteq\mathcal A_1$ of log size at least $(1-\eta)b_{\mathcal A}$ such that every $u\in\partial\mathcal A_0$ satisfies
\[
 \begin{aligned}
     \norm{[R,\widehat{\pi(u)}]_{\mathrm{add}}}_2+
        \norm{[E_h,\pi(u)]_{\mathrm{add}}}_2
                          &\Le e^{-\mathcal L_{1.62}}\sqrt d,\\
               \norm{F V(\pi(u)-I)}_2 &\Le e^{-C_m W}\sqrt d.
 \end{aligned}
\]
These cuts also have the arbitrary restriction and distribution assertions of Lemma~\ref{lem:22-13-shifts}.
\end{proposition}
\begin{proof}
Take the position and set from Lemma~\ref{lem:22-17-list} and use its cuts. For $x\in\mathcal A_0$ put $D(x)=D_{x_{*,i}}^*D_x$, and use the diagonal projection $T_0=\mathbf1_{[s_0,\infty)}(|H'|)$. Indeed $H'$ is diagonal since the first blocks are coordinate lines. For $u=x^{-1}y$ with $x,y\in\mathcal A_0$, the common ball implies
\[
 \norm{T_0(D(y)-D(x))}_2\Le2s_0^2\sqrt d,\qquad
 \norm{T_0(\pi(u)-I)}_2\Le 3s_0^2\sqrt d.
\]
For the second bound use diagonality and the model error $\varepsilon\sqrt d$ between $D(x)^*D(y)$ and $\pi(u)$. The commutator assertions for $\pi(u)$ follow directly from Lemmas~\ref{lem:22-13-shifts} and~\ref{lem:22-13-cuts}, since the group difference itself is allowed.

By diagonality and $V'=V'\Pi'$ we have
\[
 \norm{FV'(I-T_0)}_2^2
       =\operatorname{tr}(H_i^0(I-T_0))
       \Le\sqrt d\,\norm{H_i^0(I-T_0)}_2\Le2s_0d.
\]
Here $H_i^0$ differs from $H'$ by at most $s_0^2\sqrt d$ and $\norm{H'(I-T_0)}\Le s_0$. Split the input through $T_0$ and $I-T_0$, and restore the omitted first blocks of total rank at most $d e^{-C_{\mathrm{del}}W}$ by Lemma~\ref{lem:22-14-prepare}. The resulting bound on $\norm{FV(\pi(u)-I)}_2$ is
\[
 \bigl(3D_*s_0^2+2\sqrt{2s_0}
                   +2D_*e^{-C_{\mathrm{del}}W/2}\bigr)\sqrt d
              \Le e^{-C_m W}\sqrt d.
\]
The distribution and further restrictions use the same fixed measurement by Lemma~\ref{lem:22-13-shifts}.
\end{proof}

\section{Covering estimates for matrix images}\label{sec:pp-21-4}
For the column estimate we need to cover sets in the image of a linear map on matrices. We do this by comparing two bounds for a Gaussian maximum. Use $H=\mathbb C^d$ and $\mathscr H=H\otimes\bar H$ with the inner product and partial traces of Definition~\ref{def:22-11-geometry}. In this section all Gaussian vectors are standard on the underlying real Euclidean spaces. In particular the real and imaginary parts along a complex orthonormal basis are independent standard real Gaussians.

\begin{lemma}\label{lem:22-18-Gaussian-series}
For independent standard real Gaussians $g_i$ and self-adjoint matrices $A_i$ of size $m$ with $\sum_i A_i^2\Le cI$,
\[
 \mathbb E\Bigl\lVert \sum_i g_iA_i\Bigr\rVert
                   \ll\sqrt{c\log(2m)}.
\]
For points $v_1,\ldots,v_n$ in a real Euclidean space at pairwise distances at least $\epsilon>0$, and a standard Gaussian $g$,
\[
 \mathbb E\max_i\langle g,v_i\rangle
                \gg\epsilon\sqrt{\log n}.
\]
\end{lemma}
\begin{proof}
For $Z=\sum_i g_iA_i$ and $p\Ge1$ integral, integration by parts against the Gaussian density gives
\[
 \mathbb E\operatorname{tr} Z^{2p}
   =\sum_i\sum_{j=0}^{2p-2}
         \mathbb E\operatorname{tr}(A_i Z^j A_i Z^{2p-2-j})
     \Le (2p-1)c\mathbb E\operatorname{tr} Z^{2p-2}.
\]
Expand in an eigenbasis of $Z$. For $p>1$ use the arithmetic-geometric mean inequality on $|\lambda_u|^j|\lambda_v|^{2p-2-j}$ with weights $j/(2p-2)$ and $1-j/(2p-2)$ applied to the absolute powers of degree $2p-2$.

The squared entries $|(A_i)_{uv}|^2$ are symmetric in the indices, so sum and use $\sum_iA_i^2\Le cI$. For $p=1$ use this inequality directly. Hence $\mathbb E\norm{Z}\Le m^{1/(2p)}\sqrt{2pc}$ and we may take $p=\lceil\log(2m)\rceil$.

For the second bound let $X_i=\langle g,v_i\rangle$ and let $Y_i$ be independent centered Gaussians of variance $\epsilon^2/2$, independent of $X$. For $t>0$ put $F_t(x)=t^{-1}\log\sum_i e^{tx_i}$ and $p_i=e^{tx_i}/\sum_j e^{tx_j}$. The Hessian is $t(\operatorname{diag}(p)-pp^*)$. Differentiate $\mathbb E F_t(\sqrt u X+\sqrt{1-u}Y)$ for $0<u<1$. Integration by parts in each underlying Gaussian, using the displayed Hessian, gives the derivative
\[
 \frac t4\sum_{i,j}\mathbb E(p_i p_j)
       \bigl(\mathbb E(X_i-X_j)^2-\mathbb E(Y_i-Y_j)^2\bigr)\Ge0.
\]
The differentiation is valid on every compact subinterval by bounded first and second derivatives of $F_t$. By continuity at the endpoints and $0\Le F_t(x)-\max_i x_i\Le t^{-1}\log n$, it follows that $\mathbb E\max_i X_i\Ge \mathbb E\max_i Y_i$. A standard normal exceeds $x\Ge1$ with probability $\gg e^{-x^2/2}/x$, by integration over $[x,x+1/x]$.

At $x=\sqrt{\log n}$ the maximum of $n$ independent standard normals therefore exceeds $x$ with probability tending to one. Its negative part has mean bounded by the mean absolute value of one variable. This gives the claim for large $n$, and for the remaining $n\Ge2$ use the maximum of two.
\end{proof}

\begin{lemma}\label{lem:22-18-column-net}
Let $A\Ge0$ on $\mathscr H$ with $\mathfrak b(A^2)\Le b$. Use the linear map $\mathcal L:x\mapsto L_x$ taking $H$ into the Hilbert space of operators from $\bar H$ to $\mathscr H$, where
\[
 L_x u=A(x\otimes u).
\]
For a self-adjoint operator $B$ on $H$, $l\Ge1$, $s>0$ and $\epsilon>0$, consider the set
\[
 \{B\mathcal L^*D:\operatorname{rank}D\Le l,\ \norm{D}_2\Le s\}.
\]
It has an $\epsilon$-net of log size at most $C l s^2 b\norm{B}^2\epsilon^{-2}\log(2d)$ with points in that set.
\end{lemma}
\begin{proof}
For any orthonormal basis $(e_i)_i$ of $H$ we have
\[
 \mathcal L^*\mathcal L=\operatorname{Tr}_2 A^2,\qquad
 \sum_i L_{e_i}L_{e_i}^*=A^2,\qquad
 \sum_i L_{e_i}^*L_{e_i}=\operatorname{Tr}_1 A^2,
\]
by expanding the tensor coordinates. For $g$ standard Gaussian on $H$ in the real convention, choose the eigenbasis of $B$ and use the self-adjoint dilation
\[
 \begin{pmatrix}0&L_{Bg}\\L_{Bg}^*&0\end{pmatrix}.
\]
Its Gaussian coefficients use $L_{e_i}$ and $iL_{e_i}$ multiplied by the eigenvalues. The sum of their squares is bounded by $2b\norm{B}^2I$ by the last formulas. By Lemma~\ref{lem:22-18-Gaussian-series} and the trace norm estimate $\norm{D}_1\Le\sqrt l\,s$,
\[
 \mathbb E\sup_D\operatorname{Re}\langle g,B\mathcal L^*D\rangle
           \Le\sqrt l\,s\,\mathbb E\norm{L_{Bg}}
           \ll\sqrt{l b}\,s\norm{B}\sqrt{\log(2d)}.
\]
Take a maximal $\epsilon$-separated subset, finite by compactness, and use the second bound of Lemma~\ref{lem:22-18-Gaussian-series} to bound its log size.
\end{proof}

\begin{corollary}\label{cor:22-18-vectors}
Suppose $A$ satisfies the hypotheses of Lemma~\ref{lem:22-18-column-net}. The vectors $(Az)v$ for $\norm{z}_2,\norm{v}\Le1$ have an $\epsilon$-net of log size at most $Cb\epsilon^{-2}\log(2d)$.

For a projection $A=R$ with $\mathfrak b(R)\Le b$, put $Q=\operatorname{Tr}_2R$, $E_h=\mathbf1_{[\sigma,\infty)}(Q)$ with $\sigma>0$, and for $l\Ge1$ let $a_l(v)$ be the Hilbert--Schmidt distance from $L_v$ to maps of rank at most $l$. There is a net $\mathcal N\subseteq E_hH$ with
\[
 \begin{aligned}
     \log|\mathcal N|&\Le C l b^2\sigma^{-2}\epsilon^{-2}\log(2d),\\
     \operatorname{dist}(v,\mathcal N)
           &\Le \norm{(I-E_h)v}+\sqrt b\,a_l(v)/\sigma+\epsilon
                                     \qquad(\norm{v}\Le1).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
If $b=0$ then $A=0$, so the singleton $\{0\}$ works for both assertions. Suppose $b>0$. For the first assertion take $D=z\bar v^*$ of rank at most one and $B=I$. Testing against $x$ gives $\mathcal L^*D=(Az)v$. For the second use $B=Q^+$, the inverse of $Q$ on $E_h H$ extended by zero. Since $Q=\mathcal L^*\mathcal L$, $Q^+\mathcal L^*L_v=E_h v$.

Use a best rank-$l$ truncation $D$ of $L_v$, with $\norm{D}_2\Le\norm{L_v}_2\Le\sqrt b$ by the singular value decomposition. Then $\norm{Q^+\mathcal L^*(D-L_v)}\Le\sqrt b\,a_l(v)/\sigma$. Apply Lemma~\ref{lem:22-18-column-net} with $s=\sqrt b$ and $\norm{Q^+}\Le1/\sigma$.
\end{proof}

\section{The columns of the derivative}\label{sec:pp-21-5}
We return to the derivative in Definition~\ref{def:22-12-gradients}. The stationarity equation \eqref{eq:trace-stationarity} expresses $\Pi-V$ as a sum over the blocks. Truncation of the singular values separates a part controlled in trace norm from a part whose individual columns we can cover. We use the same sampling parameters as in Section~\ref{sec:pp-20-2}.

\begin{definition}\label{def:22-19-factors}
For $\nu=(i,\mathcal B)$ write $A=A_\nu$ in the following definitions. Define $M_\nu:H\otimes\mathscr H\to H$ on pure tensors by
\[
 M_\nu(v\otimes z)=(Az)v.
\]
Use $N_\nu$ obtained by replacing every singular value $s$ of $M_\nu$ by $\min(s,\lambda)$, where $\lambda=e^{\mathcal L_{1.47}}$. Define $J_\nu:H\to H\otimes\mathscr H$ by
\[
 \begin{aligned}
       J_\nu x&=\sum_a VP_a x\otimes A D_a
                                      &&(\mathcal B=\mathcal E),\\
       J_\nu x&=\sum_{a,b\sim a,h}e_{bh}\otimes A(VP_a x\otimes\bar e_{bh})
                                      &&(\mathcal B=\mathcal J).
 \end{aligned}
\]
Here $(e_{bh})_h$ is an orthonormal basis of $Q_bH$. The second expression is independent of these bases by the pairing of $e_{bh}$ and $\bar e_{bh}$. Put
\begin{equation}\label{eq:20-truncation}
 B'=\sum_\nu N_\nu J_\nu,\qquad B'_a=B'P_a,\qquad
                                  Z=\Pi-V-B'.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:22-19-truncate}
We have $M_\nu J_\nu=\sum_a B_{\nu a}$, $\norm{J_\nu}\Le e^{O(W)}$ and
\[
 \begin{gathered}
        \norm{B'}+\norm{Z}\Le e^{\mathcal L_{1.49}},\qquad
        \norm{Z}_1\Le d/D_*+d e^{-\mathcal L_{1.46}},\\
    \norm{U N_\nu-N_\nu(U\otimes\widehat U)}_2
                           \Le\norm{[\widehat U,A_\nu]_{\mathrm{add}}}_2
               \qquad(U\text{ unitary}).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
The product formula for $\mathcal E$ follows by applying $A_\nu$ twice. In the rectangle formula the value at $x$ is the sum of $A_\nu^2(VP_a x\otimes\bar e_{bh})$ contracted on the second factor with $\bar e_{bh}$. This is the partial trace in Definition~\ref{def:22-12-gradients}.

For $\mathcal E$, factor $V\otimes I$ out of $J_\nu$ and use orthogonality of the $P_a$ and $\norm{A_\nu D_a}_2^2\Le r_b$ from Lemma~\ref{lem:22-12-stationarity}. For $\mathcal J$, use Cauchy--Schwarz on the at most $r_b$ neighbors contributing at each $e_{bh}$. Then
\[
 \norm{J_\nu x}^2\Le r_b\sum_a q_{\nu a}\norm{P_a x}^2
                       \Le r_b^2\norm{x}^2,
\]
where $q_{\nu a}$ is the squared norm sum of that lemma.

We have $\norm{M_\nu}_2=\norm{A_\nu}_2$ by rearranging entries, and for every unitary $U$,
\[
 \norm{U M_\nu-M_\nu(U\otimes\widehat U)}_2
                        =\norm{[\widehat U,A_\nu]_{\mathrm{add}}}_2.
\]
On $v\otimes z$ the difference is $((\widehat U A_\nu-A_\nu\widehat U)z)Uv$, so sum over orthonormal bases of $v$ and $z$. Truncation contracts the distance between $M_\nu$ and $U M_\nu(U\otimes\widehat U)^*$ in Hilbert--Schmidt norm. Apply $s\mapsto\max(-\lambda,\min(s,\lambda))$ to the self-adjoint dilations with the rectangular matrices in their upper right corners.

This gives the dilations of the truncated matrices by singular value decomposition. For any two self-adjoint matrices, summing the squared differences of their eigenvalues against the squared overlaps of their two eigenbases gives the squared Hilbert--Schmidt distance. A scalar function of Lipschitz constant one can only decrease that sum. This proves the commutator estimate.

The bound on $\norm{B'}$ follows from the bound for $J_\nu$, the inequality $\norm{N_\nu}\Le\lambda$ and the number of terms from Lemma~\ref{lem:22-11-stopping}. Thus $Z=\Pi-V-B'$ has the stated operator bound as well. Also
\[
 \norm{M_\nu-N_\nu}_1\Le\lambda^{-1}\norm{M_\nu}_2^2
                             \Le d e^{O(W)}/\lambda.
\]
Since $Z=L_0 V+\sum_\nu(M_\nu-N_\nu)J_\nu$ with the multiplier $L_0$ of \eqref{eq:trace-stationarity}, the trace norm estimate follows.
\end{proof}

\begin{lemma}\label{lem:22-19-commute}
If the unitary $U$ preserves every $P_a,Q_b$ and satisfies \eqref{eq:19-commutation} for every $\nu$, then
\[
 \norm{[U,V]_{\mathrm{add}}}_2+\norm{[U,B']_{\mathrm{add}}}_2+\norm{[U,Z]_{\mathrm{add}}}_2
                             \Le e^{-\mathcal L_{1.63}}\sqrt d.
\]
In particular this holds for the restricted label differences in Lemma~\ref{lem:22-14-prepare}. For such a difference replaced by the model of its group value the bound holds with $1.63$ replaced by $1.62$.
\end{lemma}
\begin{proof}
Write $V^\sharp=UVU^*$, and $J_\nu^\sharp$ for $J_\nu$ at $V^\sharp$ keeping $A_\nu$ fixed. We compare $J_\nu^\sharp U$ to $(U\otimes\widehat U)J_\nu$. For $\mathcal E$ the discrepancy consists of terms
\[
 UVP_a x\otimes(A_\nu\widehat U-\widehat U A_\nu)D_a.
\]
On squaring the Hilbert--Schmidt norm the inputs for distinct $a$ are orthogonal. The result is bounded by
\[
 r_b D_*^2\norm{\mathcal E(V)}\,
                        \norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2.
\]
For $\mathcal J$ use bases $Ue_{bh}$ in the expression for $J_\nu^\sharp$. Within each fixed input block the first tensor factors are orthonormal. Summing on basis vectors of $P_aH$ gives the bound $\norm{\mathcal J(V)}\,\norm{[A_\nu,\widehat U]_{\mathrm{add}}}_2^2$, since the sum of the outer products of $Ve\otimes\bar e_{bh}$ over the indicated bases and neighbors is $\mathcal J(V)$.

Next compare $J_\nu^\sharp$ to $J_\nu$. In the rectangle case the squared difference is given by the corresponding sum in Lemma~\ref{lem:22-12-midpoint}. In the other case split first at $V^\sharp P_a x\otimes A_\nu D_a$ to get the squared norm bound
\[
 2r_b D_*^2\sum_a\norm{A_\nu(D_a(V^\sharp)-D_a)}_2^2
                            +2r_b\norm{V^\sharp-V}_2^2.
\]
Use Lemmas~\ref{lem:22-12-midpoint},~\ref{lem:22-11-convex} and~\ref{lem:22-1-comparisons} in these bounds. We obtain
\[
 \norm{J_\nu U-(U\otimes\widehat U)J_\nu}_2^2
                               \Le d e^{-\mathcal L_{1.68}}.
\]
Multiply this error by $\lambda$ in norm, and use the commutator estimate of Lemma~\ref{lem:22-19-truncate} with the bound for $\norm{J_\nu}$ on its right. Summation over $\nu$ yields the assertion for $B'$. The bounds on $V$ and $Z$ follow from Lemma~\ref{lem:22-12-midpoint} and $Z=\Pi-V-B'$.

For the model replacement the change in each commutator is at most $2\varepsilon\sqrt d$ times the corresponding operator norm, negligible by Lemmas~\ref{lem:22-19-truncate} and~\ref{lem:22-1-comparisons}.
\end{proof}

\begin{proposition}\label{prop:22-19-width}
One may mark a collection of first blocks of total rank at most $d e^{-\mathcal L_{1.60}}$ as exceptional. For any set $I$ of the other first blocks, and any nonempty finite family of labels with values in $V_\rho$, some nonempty subfamily has log loss at most
\[
 h_*+|I|e^{O(\mathcal H)},
\]
and every pair $x,y$ of retained values satisfies
\begin{equation}\label{eq:20-width}
 \biggl\lVert (\pi(x)-\pi(y))B'\sum_{a\in I}P_a\biggr\rVert _2
      \Le e^{-\mathcal L_{1.55}}\sqrt{|I|}+e^{-50Z_*}\sqrt d.
\end{equation}
The bounds are uniform in $I$ and in the family.
\end{proposition}
\begin{proof}
\emph{The commutator errors.} For $\nu=(i,\mathcal B)$ and $U=\pi(g)^*\pi(h)$ with $g,h$ independent of law $\mu_i$, write
\[
 U N_\nu J_\nu=N_\nu(U\otimes\widehat U)J_\nu+Y_\nu.
\]
By Lemmas~\ref{lem:22-19-truncate} and~\ref{lem:22-12-derivative-average},
\[
 \mathbb E\norm{Y_\nu}_2^2\Le d e^{-\mathcal L_{1.71}}.
\]
Fix $g=g_0$ keeping this estimate for the mean over $h$. Mark all indices $a$ with $\mathbb E_h\norm{Y_\nu P_a}_2^2>e^{-\mathcal L_{1.68}}$. By orthogonality and $r_b\Le e^{O(W)}$, the total rank marked over all $\nu$ is at most $d e^{-\mathcal L_{1.60}}$. For a given $I$ avoiding them, at least half the $\mu_i$ mass has
\[
 \sum_{a\in I}\norm{Y_\nu P_a}_2^2
                 \Le 2 |I| e^{-\mathcal L_{1.68}}.
\]
By Lemmas~\ref{lem:22-10-translate} and~\ref{lem:22-10-local-law} we can restrict the given labels with log loss $O(f e^{-C_hW}+1)$ and take $h=z_0 x$ in that event with a common $z_0$. The matrices $U$ are then within Hilbert--Schmidt distance $\varepsilon\sqrt d$ of $\pi(g_0)^*\pi(z_0)\pi(x)$.

\noindent\emph{A net for the main term.} It remains to record the main term. The set
\[
 \{N_\nu(v\otimes z):\norm{v}\Le1,\ \norm{z}_2\Le1\},
\]
has an $e^{-\mathcal L_{1.56}}$-net of log size $e^{O(\mathcal H)}$. Indeed, $N_\nu=C_\nu M_\nu$ with a contraction $C_\nu$ on $H$ by the singular value truncation. Use Corollary~\ref{cor:22-18-vectors} and $\mathfrak b(A_\nu^2)\Le e^{O(\mathcal H)}$ from Lemma~\ref{lem:22-12-stationarity}, then apply $C_\nu$ to the net. The factor $\log(2d)$ and the reciprocal squared precision are absorbed since $\log K=o(\mathcal H)$ and $\mathcal L_{1.56}=o(\mathcal H)$.

On a basis vector of $P_aH$, the formula for $J_\nu$ gives at most $e^{O(W)}$ pure tensors, each with product of norms $\Le e^{O(W)}$ by the weights in Lemma~\ref{lem:22-12-stationarity}. The unitary $U\otimes\widehat U$ preserves that form and those bounds. Thus fixed multiples of the last net, scaled to the respective upper bounds, suffice to record the resulting vectors after $N_\nu$.

\noindent\emph{Combining the records.} Use one such record per summand and column on $I$ and keep a largest common class. Its additional log cost is $\Le |I| e^{O(\mathcal H)}$. The aggregate Hilbert--Schmidt diameter over $I$ for the main term is at most $\sqrt{|I|}\,e^{O(W)-\mathcal L_{1.56}}$. The contribution of $Y_\nu$ has norm at most $\sqrt{2|I|}e^{-\mathcal L_{1.68}/2}$ on each label. The model error uses the sum $P_I=\sum_{a\in I}P_a$ once. Indeed,
\[
 \norm{(U-\pi(g_0)^*\pi(z_0)\pi(x))N_\nu J_\nu P_I}_2
              \Le\varepsilon\sqrt d\,e^{\mathcal L_{1.47}+O(W)},
\]
by the operator bounds for $N_\nu,J_\nu$. Removing the common unitary multiplier preserves the diameter.

Restrict successively for each $\nu$, with its own $g_0,z_0$. By Lemma~\ref{lem:22-11-stopping} and the choice of $C_h$, the total translation cost is $O(e^{8C_tW}(f e^{-C_hW}+1))=o(f/K^c)$ for every fixed $c>0$. Summing the diameter bounds in norm over at most $4e^{8C_t W}$ terms suffices since $\mathcal L_{1.55}=o(\mathcal L_{1.56})$ and $\mathcal L_{1.47}=o(Z_*)$.
\end{proof}

\section{A single measurement for both sets}\label{sec:pp-21-6}
We need two size estimates. The recovered labels need only have log size $(1-o(1))b$. To use the test of Section~\ref{sec:pp-19-1}, the log loss must instead be negligible compared with $a$. We retain a second set of labels for this purpose. Both sets use the same derivative matrices and measurement.

\begin{definition}\label{def:22-20-output}
For a short model and commuting set as in Definition~\ref{def:22-7-activity}, the \emph{joint phase and column data} consist of a set $B$ containing $1$ and a test set $U_{\mathrm{test}}\subseteq B^+$ such that
\[
 h(B)\Ge(1-o(1))b,\qquad h(U_{\mathrm{test}})\Ge b-h_*,\qquad
                  B\cup\partial B\subseteq\partial B^+.
\]
Put $\mathcal D=\partial B\cup\partial U_{\mathrm{test}}$. This is a symmetric commuting set in $\mathcal D^+$ and $\pi(\mathcal D)$ is diagonal in the original basis. Use the following additional data.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item There are mutually orthogonal coordinate lines with projections $P_a$ and sum $\Pi$. Outside a set of at most $d e^{-35W}$ exceptional coordinates, every pair of coordinates in $\Pi$ and $I-\Pi$ respectively has diagonal phases differing by at least $e^{-50W}$ in some $\pi(z)$ for $z$ in a single set $\mathcal Z\subseteq\partial U_{\mathrm{test}}$ of size at most $e^{O(W)}$.
\item A measurement has cuts $R,Q,E_h,F$ satisfying Lemma~\ref{lem:22-13-cuts} and a distribution testing $E_hH$ as in Definition~\ref{def:22-13-shifts}. There is a decomposition
\begin{equation}\label{eq:20-decomposition}
 \begin{gathered}
    \Pi=V+B'+Z,\qquad V=V\Pi,\quad B'=\sum_a B'_a,\quad B'_a=B'P_a,\\
    \norm{V}\Le e^{100 W},\qquad \norm{B'}+\norm{Z}\Le e^{\mathcal L_{1.49}},
               \qquad \norm{Z}_1\Le d e^{-90W}.
 \end{gathered}
\end{equation}
The full conclusion of Proposition~\ref{prop:22-19-width} holds for the $B'_a$, with one exceptional collection of lines of total rank at most $d e^{-\mathcal L_{1.60}}$. In particular the same exceptional collection works in \eqref{eq:20-width} for every choice of the other lines and every family of labels.
\item For every $u\in\mathcal D$ and $p_0\in\partial B$,
\begin{equation}\label{eq:20-displacement}
 \begin{gathered}
   \norm{[R,\widehat{\pi(u)}]_{\mathrm{add}}}_2+
       \sum_{T_1\in\{V,B',Z,E_h\}}\norm{[T_1,\pi(u)]_{\mathrm{add}}}_2
                            \Le e^{-\mathcal L_{1.59}}\sqrt d,\\
   \norm{(\pi(p_0)-I)(I-\Pi)}_2\Le\sqrt{\gamma d}/100,\qquad
     \norm{FV(\pi(p_0)-I)}_2\Le e^{-100W}\sqrt d.
 \end{gathered}
\end{equation}
\end{itemize}
\end{definition}

\begin{proposition}\label{prop:22-20-joint}
For every short model with a commuting set satisfying Definition~\ref{def:22-7-activity}, joint phase and column data exist.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:20-5-select} and then Lemma~\ref{lem:22-14-prepare} with a sufficiently large fixed $C'$. The constants $C_h,C_{\mathrm{rec}},C_\theta,C_\alpha$ can be taken in the order specified in Definitions~\ref{def:22-14-parameters},~\ref{def:22-16-prefixes} and Section~\ref{sec:pp-21-3}. In particular the matching constant $L_0$ on the original $\Psi$ was fixed before $C'$. Use Proposition~\ref{prop:22-17-concentration} to choose $\mathcal A_0$ and the measurement. Put $B=x_0^{-1}\mathcal A_0$ for any $x_0\in\mathcal A_0$. Thus $1\in B$, $\partial B=\partial\mathcal A_0$ and $h(B)\Ge(1-o(1))b$ since $nb/f\to\infty$.

Apply Lemma~\ref{lem:22-13-shifts} for this measurement to $\Psi_1$, obtaining $U_{\mathrm{test}}\subseteq\Psi_1$ with additional log loss $O(f e^{-C_hW}+1)$. This gives $h(U_{\mathrm{test}})\Ge b-h_*$. Its group differences under the model have the commutator bounds of Lemma~\ref{lem:22-13-cuts}. The differences from $\partial B$ have the corresponding estimates by Proposition~\ref{prop:22-17-concentration}, which also supplies the $FV$ bound. The $I-\Pi$ bound holds by Lemma~\ref{lem:20-5-select}. On both families of differences the bounds for $V,B',Z$ follow from Lemma~\ref{lem:22-19-commute}. The decomposition \eqref{eq:20-truncation} has the required operator and trace norm bounds by Lemma~\ref{lem:22-19-truncate} with $D_*=e^{100W}$, and the required restriction estimate is Proposition~\ref{prop:22-19-width}.

It remains to separate the two parts of the coordinates with model matrices of group differences. The log loss from $\Psi$ to $U_{\mathrm{test}}$ is at most $d e^{-(C'-1)W}$. By Lemma~\ref{lem:22-8-moments},
\[
 \sum_i|\mathbb E_{U_{\mathrm{test}}}\chi_i-\mathbb E_\Psi\chi_i|^2
                  \Le4L_0 d e^{-(C'-1)W}.
\]
Choose $C'$ large enough that outside $d e^{-40W}$ indices the means differ by at most $e^{-41W}$. Also exclude the coordinates within $e^{-40W}$ of the variance threshold in Lemma~\ref{lem:20-5-select}. For remaining indices on opposite sides the squared moduli of the new means differ by at least $e^{-40W}$.

Fix $y\in U_{\mathrm{test}}$ and put $\chi_i'=\bar\chi_i(y)\chi_i$. For each such pair $i,j$, the expectation of $|\chi_i'-\chi_j'|$ is at least $e^{-40W}/2$ by comparing the moduli of the means. A uniform draw thus gives distance at least $2e^{-50W}$ with probability at least $e^{-40W}/8$.

With $\lceil e^{41W}\rceil$ independent draws the chance of missing any of at most $d^2$ pairs is $o(1)$ since $\log d\Le2K$. Fix successful draws and take $\mathcal Z$ to consist of the resulting $y^{-1}x$. The diagonal matrices $\pi(y)^*\pi(x)$ and $\pi(y^{-1}x)$ differ by at most $\varepsilon\sqrt d$ in Hilbert--Schmidt norm. For all draws together at most
\[
 \lceil e^{41W}\rceil e^{102W}\varepsilon^2 d,
\]
coordinates exhibit a change greater than $e^{-51W}$. Include these in the exceptions. Their combined count with both previous exceptions is below $d e^{-35W}$, proving the required separation.
\end{proof}
\chapter{The centralizer of a difference}\label{ch:centralizer-tests}
Fix the data of Definition~\ref{def:22-20-output}. We seek a difference $p_0$ of two distinct elements of $B$ whose centralizer is large. The trace gap turns small displacement into commutation if the two displacements are small on complementary spaces. We will choose these spaces as sums of coordinate blocks.

There are two steps. First we find many differences which move very little on the discarded blocks. We then remove the remaining blocks one by one. An entropy estimate lets us bring a difference back within the same word length bound at each step. To pass from displacement estimates to statements about a normal closure we will use a second model, defined on a larger ball.

\section{A partition by diagonal phases}\label{sec:pp-22-1}
Use $H=\mathbb C^d$ and $\mathscr H=H\otimes\bar H$. For the measurement in Definition~\ref{def:22-20-output} keep the notation \eqref{eq:measurement-cuts}. Both partial traces of $R$ are bounded by $\beta I$, where $\beta=3\Lambda^2$. We first partition the coordinate lines so that a few tests distinguish the parts and the matrices in \eqref{eq:20-decomposition} nearly preserve them in mean square.

\begin{definition}\label{def:23-1-scales}
Use
\[
 \begin{gathered}
     R_b=\lceil e^{4W}\rceil,\quad q=1/R_b,\qquad
     l=\lceil e^{\mathcal L_{1.51}}\rceil,\qquad
     \zeta=e^{-\mathcal L_{1.52}},\quad
     \tau=e^{-\mathcal L_{1.54}}.
 \end{gathered}
\]
Call a coordinate block small if it has dimension at most $R_b$. In this chapter $\tau$ always denotes the phase precision. The letters $B,\mathcal Z$ have diagonal model matrices $D_b=\pi(b)$ in the basis of Definition~\ref{def:22-20-output}.
\end{definition}

\begin{lemma}\label{lem:23-1-partition}
There is a list $\mathcal T$ of at most $e^{3\mathcal L_{1.54}}$ tests from $B\cup\mathcal Z$, including $\mathcal Z$, and a partition of the coordinates into nonempty blocks with projections $C$. Put $\mathscr P(M)=\sum_C CMC$. Then
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item there is a set of at most $O(\tau^6 d)$ boundary coordinates. For two coordinates in distinct blocks with at least one outside the boundary set the phases differ by $\gg\tau^{10}$ on some test,
\item each $b\in B$ has a block scalar unitary $T_b$ with $\norm{D_b-T_b}_2\Le2\tau\sqrt d$,
\item for every sum $J$ of blocks and $u\in\mathcal D$,
\[
 [J,\pi(u)]_{\mathrm{add}}=0,
\]
\item for $M\in\{E_h,V,Z,FV\}$,
\[
 \norm{M-\mathscr P(M)}_2\Le e^{-\mathcal L_{1.538}}\sqrt d.
\]
\end{itemize}
The small blocks meeting both $\Pi$ and $I-\Pi$ have total rank $o(d)$.
\end{lemma}
\begin{proof}
For each chosen test cut its diagonal phases into equal arcs of angular width in $[\tau/4,\tau/2]$, shifting all endpoints together. Choose the shift so that $O(\tau^9d)$ coordinates are within angular distance $\tau^{10}$ of an endpoint. This is possible since the expected count under uniform shift is $O(\tau^9 d)$. Use half-open arcs, giving all identical phases the same arc. Refine the partition by each new arc index, starting with a single part. First use every test in $\mathcal Z$.

If for some $b\in B$ the squared error of the phases of $D_b$ from their means on the current parts exceeds $\tau^2 d$, add this test. Take a uniform coordinate and then an independent coordinate within its current part, uniform conditional on that part.

The mean squared difference of their phases exceeds $2\tau^2$. Since two phases in one arc differ by at most $\tau/2$, and the distance is always at most two, the probability of splitting the two coordinates is at least $\tau^2/4$.

This is a lower bound for the entropy increase of the partition, by $-\sum p_i\log p_i\Ge1-\sum p_i^2$ within each part. Thus at most $4\tau^{-2}\log(2d)$ further tests are needed. Rounding each part mean to the nearest point on the unit circle costs at most the root mean square error on that part, giving the bound on $T_b$.

The union of endpoint neighborhoods gives the boundary count and the separation away from the boundary, since $4\tau^{-2}\log(2d)+|\mathcal Z|\Le e^{3\mathcal L_{1.54}}$. The small blocks meeting both sides must touch the exceptions of Definition~\ref{def:22-20-output}, since the test separation $e^{-50W}$ there exceeds the arc width. Their total rank is at most $R_b e^{-35W}d=o(d)$. For $u\in\mathcal D$ the diagonal $\pi(u)$ commutes exactly with every sum of coordinate blocks.

For the four matrices in the last assertion the off-block squared norm is at most
\[
 O\Bigl(\tau^6d\norm{M}^2+
         \tau^{-20}\sum_{b\in\mathcal T}\norm{[M,D_b]_{\mathrm{add}}}_2^2\Bigr),
\]
using the row and column norm bound at boundary indices. Since all the tests belong to $\mathcal D$, the commutator bounds of \eqref{eq:20-displacement} apply directly. For $FV$ expand the commutator, using $F=I-E_h$. The operator norms are at most $e^{\mathcal L_{1.49}}+e^{100W}$, so the claimed error follows by Lemma~\ref{lem:22-1-comparisons}.
\end{proof}

\begin{definition}\label{def:23-1-regular}
Use a partition as in Lemma~\ref{lem:23-1-partition}. Let $E_0$ be $\mathscr P(E_h)$ rounded at $1/2$ to a projection. Choose an orthonormal basis $(f_i)$ within the blocks making $E_0$ diagonal. For $x\in H$ define $L_x:\bar H\to\mathscr H$ by $L_x z=R(x\otimes z)$ and let $a_l(x)$ be its Hilbert--Schmidt distance to matrices of rank at most $l$. Put
\[
 S_i=L_{f_i}(L_{f_i}^*L_{f_i}+\zeta^2 I)^{-1/2},
             \qquad g_i=\norm{S_i}_2^2.
\]
Call $i$ heavy when $g_i>l/2$.
\end{definition}

\begin{lemma}\label{lem:23-1-marking}
We have $a_l(f_i)^2\Le l\zeta^2$ for every index which is not heavy. There are at most $4qd$ marked indices such that, whenever a unitary $U$ diagonal in this basis has $|u_i-1|\Le\tau$ at all marked indices,
\[
 \sum_{i:\,g_i>l/2}|u_i-1|^2
    \ll \tau^2 d+(l q^3\zeta^2)^{-1}\norm{[R,\widehat U]_{\mathrm{add}}}_2^2 ,
          \qquad U f_i=u_i f_i.
\]
\end{lemma}
\begin{proof}
For eigenvalues $t$ of $L_{f_i}^*L_{f_i}$ with multiplicity, $g_i=\sum t/(t+\zeta^2)$. When $g_i\Le l/2$, at most $l$ eigenvalues are at least $\zeta^2$, and the rest sum to at most $2\zeta^2g_i$. Truncate singular values for the first claim.

Set $w_{ijkh}=|\langle f_k\otimes\bar f_h,S_i\bar f_j\rangle|^2$. For fixed $i$ the weights sum to $g_i$. The marginal at each $j$ is at most one by $\norm{S_i}\Le1$. Each marginal at $k$ or at $h$ is at most $\beta$ by $S_i S_i^*\Le R$ and the partial traces. We have the estimate
\[
 \sum_{i,j,k,h}w_{ijkh}|u_i\bar u_j-u_k\bar u_h|^2
                      \Le\zeta^{-2}\norm{[R,\widehat U]_{\mathrm{add}}}_2^2.
\]
In fact $L\mapsto L(L^*L+\zeta^2 I)^{-1/2}$ is $\zeta^{-1}$-Lipschitz in Hilbert--Schmidt norm. Apply $t\mapsto t/\sqrt{t^2+\zeta^2}$ to the self-adjoint dilation and compare spectral entries as in Lemma~\ref{lem:22-19-truncate}. Compare $L_{f_i}$ and $\bar u_i\widehat U L_{f_i}\bar U^*$. The squared differences before the map sum to the squared commutator norm by testing on $f_i\otimes\bar f_j$, and after the map give the displayed sum.

Take three independent Bernoulli subsets of indices of density $q$. Keep a term if $j,k,h$ belong to the respective subsets. For fixed $i$ the sum $G_i$ of the retained weights has mean $q^3g_i$ and variance at most $3\beta g_i$. Indeed two indicators are independent unless one position shares an index, and the weight products for each type of sharing are at most the corresponding sum of squared marginals.

Mark the three subsets together with all heavy $i$ for which $G_i<q^3g_i/2$. By Chebyshev the expected additional count is $\Le24\beta d/(lq^6)=o(qd)$, since $l q^7/\beta\to\infty$. Choose a realization marking at most $4qd$ indices. At every unmarked heavy $i$, we have $G_i\Ge q^3l/4$ and on every retained term
\[
 |u_i-1|\Le |u_i\bar u_j-u_k\bar u_h|+3\tau.
\]
Square and average by the retained weights. Sum over the unmarked heavy indices and use the commutator estimate, bounding marked terms directly.
\end{proof}

\begin{definition}\label{def:23-1-retained}
Fix the distribution testing $E_hH$ from Definition~\ref{def:22-20-output}. Write
\begin{equation}\label{eq:block-errors}
 d_i(U)^2=
  \norm{L_{U f_i}-\widehat U L_{f_i}\bar U^*}_2^2
                 +\norm{[E_h,U]_{\mathrm{add}} f_i}^2.
\end{equation}
Retain small blocks $C\Le\Pi$ meeting all of these conditions.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item The block has no original boundary coordinate, and is orthogonal to the exceptional $P_a$ in Proposition~\ref{prop:22-19-width}.
\item Its errors satisfy
\begin{equation}\label{eq:retained-errors}
 \norm{(E_h-E_0)C}_2+
  \sum_{M\in\{V,Z,FV\}}\norm{(M-\mathscr P(M))C}_2
                        \Le e^{-\mathcal L_{1.53}}.
\end{equation}
\item Both $\norm{CZC}$ and $\norm{CFVC}$ are at most $1/10$.
\item No $f_i$ of the block is heavy, and for every $f_i$ in the block with $E_0 f_i=f_i$ we have $\mathbb E d_i(U)^2\Le e^{-\mathcal L_{1.55}}$.
\end{itemize}
The boundary indices refer to the original coordinate basis. The final conditions use the rotated basis within each block. Let $J_0$ denote the sum of the retained blocks.
\end{definition}

\begin{lemma}\label{lem:23-1-initial}
There is a subset $B_1\subseteq B$ with $h(B_1)\Ge(1-o(1))b$ such that every $p_0\in\partial B_1$ satisfies
\[
 \norm{(\pi(p_0)-I)(I-J_0)}_2\Le(\sqrt\gamma/100+o(1))\sqrt d.
\]
Thus $\partial B_1$ centralizes $\mathcal D$ and all $x\in V_L$ with $\norm{(\pi(x)-I)J_0}_2\Le\sqrt{\gamma d}/100$.
\end{lemma}
\begin{proof}
First record on $B$ the scalars of $T_b$ on all marked indices and on every block of rank $>R_b$ to precision $\tau/4$. There are at most $5d/R_b$ positions. The log cost is $O(d\mathcal L_{1.54}/R_b)=h_*=o(b)$ by Lemma~\ref{lem:22-1-comparisons}. Use a largest common class $B_1$ and $h(B)\Ge(1-o(1))b$. For $b,c\in B_1$ put $p_0=b^{-1}c$ and $U=T_b^*T_c=\sum_C u_C C$. By Lemma~\ref{lem:23-1-partition} and the model bounds,
\[
 \norm{\pi(p_0)-U}_2\Le5\tau\sqrt d,\qquad
       \norm{[R,\widehat U]_{\mathrm{add}}}_2\ll\sqrt\beta\,\tau\sqrt d.
\]
For the latter estimate expand the difference of tensor products from $\widehat{\pi(p_0)}$. For any matrix $M$ the norm $\norm{(M\otimes I)R}_2$ and its second-factor counterpart are at most $\sqrt\beta\,\norm{M}_2$, by the partial traces. Use the same estimates on adjoints and then \eqref{eq:20-displacement} for $p_0\in\mathcal D$.

\noindent\emph{Small total rank.} Among the small blocks, those meeting both sides of $\Pi$, containing a boundary coordinate or meeting an exceptional $P_a$ have total rank $o(d)$ by Lemma~\ref{lem:23-1-partition} and Proposition~\ref{prop:22-19-width}. For the latter two estimates multiply the number of boundary indices or total exceptional rank by $R_b$, using the common original coordinate basis. Also
\[
 \norm{E_h-E_0}_2\Le2\norm{E_h-\mathscr P(E_h)}_2.
\]
Indeed the squared norm on the right before the factor four equals $\operatorname{tr}(\mathscr P(E_h)-\mathscr P(E_h)^2)$, which dominates the squared change by rounding. Using Lemma~\ref{lem:23-1-partition} and summing the squares of errors over mutually orthogonal input blocks, the blocks failing \eqref{eq:retained-errors} have total rank at most
\[
 O(R_b d e^{-2\mathcal L_{1.538}+2\mathcal L_{1.53}})=o(d),
\]
among the small blocks. The small blocks with $\norm{CZC}>1/10$ have total rank at most $10R_b\norm{Z}_1=o(d)$, by trace norm duality applied to the direct sum of the individual tests. Finally, in \eqref{eq:block-errors} summing $\mathbb E d_i(U')^2$ over $i$ for the distribution of $U'$ gives the mean of the squared norms of the two commutators in Definition~\ref{def:22-13-shifts}.

For the first term evaluate on the basis $\overline{U'}\bar f_j$ and sum over both indices, using
\[
 (L_{U'f_i}-\widehat{U'}L_{f_i}\overline{U'}^*)\overline{U'}\bar f_j
    =(R\widehat{U'}-\widehat{U'} R)(f_i\otimes\bar f_j).
\]
The total rank of small blocks removed for this reason is at most $R_b d e^{-2\mathcal L_{1.64}+\mathcal L_{1.55}}=o(d)$.

\noindent\emph{Small displacement.} By \eqref{eq:20-displacement} and the approximation to $\pi(p_0)$ we have $\norm{FV(U-I)}_2\Le2e^{-100W}\sqrt d$, since $\tau e^{100W}=o(e^{-100W})$. Thus on small blocks with $\norm{CFVC}>1/10$,
\[
 \sum_C\operatorname{rank}(C)|u_C-1|^2
   \Le 100 R_b\sum_C |u_C-1|^2\norm{FVC}_2^2=o(d).
\]
On small blocks meeting heavy indices the same left side is bounded by $R_b$ times the sum in Lemma~\ref{lem:23-1-marking}, since $U$ is scalar on the entire block. This is $o(d)$ by
\[
 R_b\tau^2\bigl(1+\beta/(l q^3\zeta^2)\bigr)=o(1),
\]
and the tensor commutator estimate. The argument applies to every pair in the one chosen class. The discarded blocks themselves are independent of that pair.

On blocks of rank $>R_b$ the displacement of $U$ is bounded by $\tau$ in operator norm by the record. On blocks in $I-\Pi$ use the displacement bound in \eqref{eq:20-displacement} directly. Summing the estimates and replacing $U$ by $\pi(p_0)$ gives the asserted bound.

For $x$ as in the statement, estimate $(\pi(x)-I)(\pi(p_0)-I)$ by splitting through $J_0$ and its complement. The norm is at most $(4\sqrt\gamma/100+o(1))\sqrt d$, since $\norm{(I-J_0)(\pi(p_0)-I)}_2=\norm{(\pi(p_0)-I)(I-J_0)}_2$ by unitarity. The reverse product has the same bound.

Subtraction and local multiplication give $\norm{\pi([x,p_0])-I}_2<\sqrt{2\gamma d}$. All products lie in $V_{4L}$ since $2L+2r_*<4L$, so the trace gap forces commutation. For $\mathcal D$ use $\partial B_1\subseteq\mathcal D$ and commutativity.
\end{proof}

\section{Covering the columns on a sum of blocks}\label{sec:pp-22-2}
Fix a sum $J$ of retained blocks of rank $r$. We want a small cover for the matrices $\pi(x)J$. We first cover the columns selected by $E_0$ and then use the decomposition \eqref{eq:20-decomposition} to recover the remaining columns. We continue to use $h_*$ for a bound which is $o(f/K^c)$ for every fixed $c>0$.

\begin{lemma}\label{lem:23-2-high}
For any nonempty finite family of labels of group values in $V_\rho$, one can restrict at log cost at most $h_*+r e^{O(\mathcal H)}$ so that every retained pair $x,y$ satisfies
\[
 \norm{(\pi(x)-\pi(y)) E_0 J}_2\ll e^{-\mathcal L_{1.48}}\sqrt r+e^{-90Z_*}\sqrt d.
\]
\end{lemma}
\begin{proof}
Assume $r>0$. Let $\mathcal I$ consist of the $i$ in these blocks with $E_0 f_i=f_i$. With probability at least $1/2$ under the distribution of Definition~\ref{def:22-13-shifts},
\[
 \sum_{i\in\mathcal I}d_i(U)^2\Le2r e^{-\mathcal L_{1.55}},
\]
by the last condition in Definition~\ref{def:23-1-retained}. For each such $U$,
\[
 \sum_{i\in\mathcal I}
  \bigl(\norm{(I-E_h)U f_i}^2+a_l(U f_i)^2\bigr)
     \ll r\bigl(e^{-\mathcal L_{1.55}}+
                 e^{-2\mathcal L_{1.53}}+l\zeta^2\bigr).
\]
For the first term commute $U$ past $E_h$ and use $\norm{(E_h-E_0)C}_2\Le e^{-\mathcal L_{1.53}}$. For the second term compare $L_{U f_i}$ with $\widehat U L_{f_i}\bar U^*$, whose distance to rank $l$ is at most $\sqrt l\zeta$ by Lemma~\ref{lem:23-1-marking}.

Use the event just obtained in Definition~\ref{def:22-13-shifts} on the given labels. This costs $O(f e^{-C_hW}+1)$ and provides a common unitary $U_0$ and, for each retained $x$, a unitary $U_x$ in the event with $\norm{U_x-U_0\pi(x)}_2\Le e^{-90Z_*}\sqrt d$.

Apply Corollary~\ref{cor:22-18-vectors} with $A=R$, $b=\beta$, $\sigma$ the threshold for $E_h$ and $\epsilon=e^{-\mathcal L_{1.48}}$. For every $x$ record nearest net points for $U_x f_i$, $i\in\mathcal I$. Each record costs at most
\[
 O(l\beta^2\sigma^{-2}\epsilon^{-2}\log(2d))\Le e^{O(\mathcal H)}.
\]
The aggregate squared error is $O(r\epsilon^2)$, since the preceding squared error estimate times $1+\beta/\sigma^2$ is $o(r\epsilon^2)$ by Lemma~\ref{lem:22-1-comparisons} and Definition~\ref{def:23-1-scales}. Keep a largest common class and remove the common left multiplier $U_0$, adding error at most $2e^{-90Z_*}\sqrt d$. This gives the claim.
\end{proof}

\begin{proposition}\label{prop:23-2-columns}
There is a fixed $C_w\Ge1$ with the following property. Given $J$ and a nonempty finite family with group values in $V_\rho$, we can retain a nonempty subfamily at log cost at most $h_*+r e^{C_w\mathcal H}$. For all pairs $x,y$ of values in this subfamily,
\[
 \norm{(\pi(x)-\pi(y))J}_2\Le e^{-\mathcal L_{1.4}}\sqrt r+e^{-10 Z_*}\sqrt d.
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:23-2-high}, then Proposition~\ref{prop:22-19-width} for the indices $a$ with $P_a J\ne0$. By construction they are nonexceptional. There are at most $r$, since $P_a,J$ are coordinate projections in the original basis. Write $M=\pi(x)-\pi(y)$ on the resulting restriction. By $B'_a=B'_aP_a$ and orthogonality of the input blocks,
\[
 \norm{MB'J}_2\Le e^{-\mathcal L_{1.55}}\sqrt r + e^{-50Z_*}\sqrt d.
\]
The bounds in \eqref{eq:retained-errors} imply
\[
 \norm{E_h V J-E_0 J V J}_2\Le e^{-\mathcal L_{1.525}}\sqrt r.
\]
Indeed $\norm{(I-J)VJ}_2\Le e^{-\mathcal L_{1.53}}\sqrt r$ by comparing $V$ with $\mathscr P(V)$. After this replacement $\norm{(E_h-E_0)J}_2\Le e^{-\mathcal L_{1.53}}\sqrt r$ is multiplied by at most $\norm{V}\Le e^{100W}$. Consequently Lemma~\ref{lem:23-2-high} yields $\norm{M E_h VJ}_2\Le e^{-\mathcal L_{1.47}}\sqrt r+ e^{-80Z_*}\sqrt d$, using $\norm{M}\Le2$ and multiplying the error from the high subspace by at most $e^{100W}$.

On the range of $J$ take
\[
 A_J=\sum_{C\Le J} C(I-Z-FV)C.
\]
Its distance from the identity of that space is at most $1/5$ by the two operator norm tests, so the inverse there has norm at most $5/4$. Extend by zero on the orthogonal complement. By \eqref{eq:20-decomposition} and $\Pi J=J$,
\[
 \norm{(B'+E_h V)J-A_J}_2
      =\norm{(I-Z-FV)J-A_J}_2\Le 2e^{-\mathcal L_{1.53}}\sqrt r,
\]
by the selected errors for $Z,FV$. Thus $\norm{MA_J}_2$ is bounded by the sum of the preceding bounds, with the last one multiplied by two. Right multiplication by the inverse gives the conclusion by Lemma~\ref{lem:22-1-comparisons}. This also covers $J=0$ by taking the whole family.
\end{proof}

\begin{definition}\label{def:23-2-return-scales}
Select $C_{\mathrm{sep}}>C_w+1$ with $C_w$ from Proposition~\ref{prop:23-2-columns}. Put
\[
 \begin{gathered}
      s_c=\sqrt d\,e^{-C_{\mathrm{sep}}\mathcal H},\qquad
      N_{\mathrm{av}}=L_1=\lceil e^{\mathcal L_{1.2}}\rceil,\qquad
      L_z=\lceil e^{18\mathcal L_{1.54}}\rceil,\qquad
      v=e(.0001),\qquad R_{\mathrm{ret}}=e(.4608).
 \end{gathered}
\]
For a sum $J$ of retained blocks define
\[
 r_J(x)=\norm{(\pi(x)-I)J}_2,\qquad
 \mathcal P_J(M)=\sum_{C\Le J} CMC,\qquad
 D_J(G)=\mathbb E r_J(G)^2,
\]
for group elements and group-valued random variables in the model domain.
\end{definition}

\begin{lemma}\label{lem:23-2-scales}
For each fixed $c>0$ we have
\[
 \begin{gathered}
   100 N_{\mathrm{av}}(L_z r_*+v^c R_{\mathrm{ret}})\Le L,\qquad
   v^c R_{\mathrm{ret}}\Le\rho,\qquad
   e^{-Z_*}d=o(s_c^2),\qquad 2\sqrt{R_b}=o(s_c).
 \end{gathered}
\]
For any sum $J'$ of retained blocks with rank at most $R_b N_{\mathrm{av}} v^c s_c^2$, a nonempty family in $V_\rho$ can be restricted at log loss at most $h_*$ to have
\[
 \norm{(\pi(x)-\pi(y))J'}_2=o(s_c),
\]
for all remaining pairs.
\end{lemma}
\begin{proof}
The logarithms of the terms in the first radius comparison are bounded by $O(\mathcal L_{1.54}+K^{.4608}+cK^{.0001})=o(\log L)$. The second follows similarly. The other two comparisons follow from $\mathcal H=o(\min(Z_*,\log d))$ in Lemma~\ref{lem:22-1-comparisons}. Apply Proposition~\ref{prop:23-2-columns}. The rank cost is at most
\[
 d\exp\bigl((C_w-2C_{\mathrm{sep}})\mathcal H+O(W+\mathcal L_{1.2}+cK^{.0001})\bigr)
                  =o(f/K^b),
\]
for each fixed $b>0$ by Lemma~\ref{lem:22-1-comparisons}. The diameter estimate follows from $e^{-\mathcal L_{1.4}}\sqrt{R_b N_{\mathrm{av}} v^c}=o(1)$ and $e^{-10Z_*}\sqrt d=o(s_c)$.
\end{proof}

\begin{lemma}\label{lem:23-2-averaging}
There is a random product $z$ of at most $L_z$ elements of $B\cup\mathcal Z$ with the following property. Take any $G$ supported in $V_L$, independent of $z$, with $D_J(G)\Le N_{\mathrm{av}}v^c s_c^2$ for a fixed $c>0$. For $G'=zGz^{-1}$ and $w'=\mathbb E\pi(G')J$ we have uniformly
\[
 D_J(G')\Le D_J(G)+o(s_c^2),\qquad
               \norm{w'-\mathcal P_J(w')}_2=o(s_c).
\]
\end{lemma}
\begin{proof}
For each test $b$ from Lemma~\ref{lem:23-1-partition} choose an independent uniform integer $n_b\in\{0,\ldots,l_z-1\}$ with $l_z=\lceil\tau^{-14}\rceil$. Let $z$ be the product of $b^{n_b}$ in a fixed order and use the corresponding diagonal unitary $D_z$ formed from the $D_b$. The length is at most $e^{3\mathcal L_{1.54}} l_z\Le L_z$.

The model matrices $D_b=\pi(b)$ are diagonal. By multiplication on prefixes, $\pi(G')$ differs from $D_z\pi(G)D_z^*$ by at most $2L_z\varepsilon\sqrt d$ in Hilbert--Schmidt norm since $L+2L_z r_*<4L$. As $D_z$ commutes with $J$, this changes the expected squared displacement by at most $8L_z\varepsilon d=o(s_c^2)$, using the bound $2\sqrt d$ on each displacement.

Write $w=\mathbb E\pi(G)J$. By Jensen, $\norm{w-J}_2\Le\sqrt{N_{\mathrm{av}}v^c}\,s_c$. In the original diagonal basis consider entries of $w-J$ whose column belongs to $J$ and whose row is outside that column's block.

By retention the column is outside the boundary set, so the phases on these two indices differ by $\gg\tau^{10}$ at some test. The average conjugation multiplier on this entry is at most $O(\tau^{-10}/l_z)$ in modulus by the finite geometric sum for that test and independence. All columns outside $J$ are zero. Consequently
\[
 \norm{w'-\mathcal P_J(w')}_2
    \ll L_z\varepsilon\sqrt d+
            \frac{\tau^{-10}}{l_z}\sqrt{N_{\mathrm{av}}v^c}\,s_c=o(s_c).
\]
This estimate uses the displacement of the mean from $J$, which is controlled by the energy hypothesis.
\end{proof}

\section{Separation and entropy gain}\label{sec:pp-22-3}
Suppose many elements have small displacement on $J$ but are mutually separated on the same space. We will choose a law on these elements and use it repeatedly to increase the entropy of a product. The choice of law may change at each step. We use the real Hilbert--Schmidt inner product on matrices, and write $\mathsf H$ for entropy with natural logarithms.

\begin{lemma}\label{lem:23-3-center}
Suppose a finite family of vectors $W_x$ in a real Hilbert space, indexed by $\mathcal X$, satisfies
\[
 |\mathcal X|\Ge e^b,\qquad
 \norm{W_x-w}_2\Le5r,\qquad
 \norm{W_x-W_y}_2\Ge r/2\quad(x\ne y),
\]
where $r>0$ and $b\to\infty$. There is a probability $\mu$ on $\mathcal X$ such that with $u=\mathbb E_\mu W_x$ and $\lambda=100r^2/b$ we have
\[
 \mathbb E_\mu\norm{W_x-u}_2^2\Ge r^2/10,\qquad
 \mathbb E_\mu\exp\langle W_x-u,Z\rangle\Le \exp(\lambda\norm{Z}_2^2/4),
\]
for every $Z$.
\end{lemma}
\begin{proof}
For the uniform probability $\nu$ maximize $\mathbb E_\nu\exp(-\norm{W_x-u}_2^2/\lambda)$ over $u$. The maximum exists in the finite dimensional span of the vectors, since orthogonal projection can only increase the objective and the objective tends to zero at infinity there.

Reweight $\nu$ by these exponential factors and normalize to obtain $\mu$. Differentiation gives $u=\mathbb E_\mu W_x$, and comparison with $u+\lambda Z/2$ gives the asserted exponential bound by expanding squares.

At $w$ the objective is at least $e^{-b/4}$. Hence each atom of $\mu$ has mass at most $e^{-3b/4}$. The variance is half the expected squared distance between two independent samples and so is at least $r^2(1-e^{-3b/4})/8$.
\end{proof}

\begin{lemma}\label{lem:23-3-separation}
In this lemma let $b$ denote any parameter with $b\Ge f/K^c$ for some fixed $c>0$ and $f=o(b\log N_{\mathrm{av}})$. For $s_c/100\Le r\Le10v s_c$, there is no set $\mathcal X\subseteq V_{vR_{\mathrm{ret}}}$ satisfying
\[
 h(\mathcal X)\Ge2b,\qquad r_J(x)\Le4r,\qquad
               \norm{(\pi(x)-\pi(y))J}_2\Ge r\quad(x\ne y).
\]
\end{lemma}
\begin{proof}
Assume such a set exists. Starting with $G_0=1$, form random variables $G_n$ for $0\Le n\Le N_{\mathrm{av}}$ with
\[
 D_J(G_n)\Le40n r^2,\qquad
   \norm{w_n-\mathcal P_J(w_n)}_2=o(s_c),\qquad
                   w_n=\mathbb E\pi(G_n)J.
\]
In each step we multiply on the left by a member of $\mathcal X$, then by the inverse of an independent member, then conjugate by a product as in Lemma~\ref{lem:23-2-averaging}.

Each step increases the radius by at most $2vR_{\mathrm{ret}}+2L_z r_*$. Thus all products lie in $V_L$ by Lemma~\ref{lem:23-2-scales}. The error in the second inequality will be uniform from a fresh application of Lemma~\ref{lem:23-2-averaging} at each step.

\noindent\emph{Controlling the exceptional blocks.} At step $n<N_{\mathrm{av}}$ put $G=G_n$, $w=w_n$ and $\bar w=\mathcal P_J(w)$. Both matrices are contractions in operator norm. By orthogonal projection and Jensen,
\[
 \norm{\bar w-J}_2^2\Le\norm{w-J}_2^2\Le40n r^2.
\]
Write $J'$ for the sum of the blocks $C\Le J$ with $\norm{C(w-I)C}>1/4$. There are at most $640n r^2$ such blocks, each of rank at most $R_b$.

Use Lemma~\ref{lem:23-2-scales} with exponent $3$ in the rank bound to take $\mathcal X'\subseteq\mathcal X$ of log size at least $b$ and diameter at most $r/10$ on $J'$. This choice depends only on the distribution of $G$. On the other blocks of $J$ the least singular value of $\bar w$ is at least $3/4$.

Thus $W_x=\pi(x)w$ for $x\in\mathcal X'$ satisfies the hypotheses of Lemma~\ref{lem:23-3-center}. Indeed for the estimate from $w$ replace $w$ by $\bar w$ at cost $o(r)$ and use $J\bar w=\bar w$.

For separation, on $J-J'$ the original difference has norm at least $9r/10$, which after right multiplication by the corresponding part of $\bar w$ gives at least $27r/40$. Returning to $w$ costs $o(r)$.

\noindent\emph{Information gain.} Take independent variables $X_1,X_2$ with the probability in Lemma~\ref{lem:23-3-center}, also independent of $G$. Put $Y=X_1G$ and $Z(Y)=\pi(Y)J-J$. The conditional mean of $Z(Y)$ given $X_1$ is $W_{X_1}-J$ up to Hilbert--Schmidt error at most $\varepsilon\sqrt d$ by model multiplication. Hence
\[
 \begin{aligned}
  \mathbb E\langle W_{X_1}-u,Z(Y)\rangle
    &=\mathbb E\norm{W_{X_1}-u}_2^2+O(\varepsilon d)\Ge r^2/11,\\
  \mathbb E\norm{Z(Y)}_2^2&\Le200(n+1)r^2.
 \end{aligned}
\]
For the latter estimate use $r_J(X_1G)\Le r_J(G)+4r+\varepsilon\sqrt d$ by inserting $\pi(X_1)J$. Both error bounds follow from Lemma~\ref{lem:23-2-scales}.

For each value $y$ the relative entropy of the conditional law of $X_1$ given $Y=y$ with respect to $\mu$ is at least
\[
 a\,\mathbb E\bigl[\langle W_{X_1}-u,Z(y)\rangle\mid Y=y\bigr]
               -a^2\lambda\norm{Z(y)}_2^2/4,
\]
for any $a>0$. This follows by comparing instead to $\mu$ tilted by $\exp(a\langle W_x-u,Z(y)\rangle)$, using nonnegativity of relative entropy by Jensen and the exponential bound in Lemma~\ref{lem:23-3-center}. The average of the original relative entropies is $\mathsf H(Y)-\mathsf H(Y\mid X_1)$ by expanding the logarithms. Given $X_1$ the product is a translate of $G$. With $a=1/(2000(n+1)\lambda)$ we obtain
\[
 \mathsf H(Y)-\mathsf H(G)\gg b/(n+1).
\]
\noindent\emph{Energy after the inverse multiplication.} Put $G'=X_2^{-1}Y$, $T_0=\mathbb E\pi(X_1)$ and $C_0=I-T_0^*T_0$. Conditional on $X_2$, the distribution of $G'$ is a translate of the law of $Y$, so $\mathsf H(G')\Ge\mathsf H(Y)$ by concavity. By independence $\mathbb E\pi(G')J$ differs from $T_0^*T_0 w$ in Hilbert--Schmidt norm by at most $2\varepsilon\sqrt d$ from the two products and preservation of inverses. The trace error is at most $2\varepsilon d$ by Cauchy--Schwarz. Since $D_J(G)=2\operatorname{tr}J-2\operatorname{Re}\operatorname{tr}w$,
\[
 D_J(G')-D_J(G)=2\operatorname{Re}\operatorname{tr}(C_0 w)+O(\varepsilon d).
\]
The inequalities $0\Le C_0\Le I$ give
\[
 \norm{JC_0}_2^2\Le\operatorname{tr}(J C_0 J)
     =\mathbb E\norm{(\pi(X_1)-T_0)J}_2^2
     \Le\mathbb E r_J(X_1)^2\Le16r^2.
\]
Consequently $|\operatorname{tr}(C_0(w-\bar w))|\Le4r\norm{w-\bar w}_2=o(r^2)$, using $(w-\bar w)J=w-\bar w$. The real trace of $C_0\bar w$ is at most $\operatorname{tr}(J C_0 J)$ because $\bar w=J\bar w J$ is a contraction. Thus $D_J(G')-D_J(G)\Le32r^2+o(r^2)$.

Conjugate $G'$ independently as in Lemma~\ref{lem:23-2-averaging} to obtain $G_{n+1}$. The energy hypothesis there holds with exponent $3$, since $r\Le10v s_c$ and $n<N_{\mathrm{av}}$. Conditioning on the conjugator proves $\mathsf H(G_{n+1})\Ge\mathsf H(G')$, and both inductive estimates hold. Summing the gains gives $3f\Ge h(V_L)\Ge\mathsf H(G_{N_{\mathrm{av}}})\gg b\log N_{\mathrm{av}}$, a contradiction.
\end{proof}

\section{Removing one block at a time}\label{sec:pp-22-4}
We now shrink $J$. The next lemma lets us enlarge both the word length and the permitted displacement, then take a left difference to restore both bounds. In the rest of this chapter $R$ denotes a radius. We will no longer need the spectral projection with that name.

\begin{definition}\label{def:23-4-masks}
Start with the sum $J_0$ of the retained blocks. Choose an order and remove one whole block at a time, writing the resulting sums as $J_1,\ldots,J_\ell=0$. For $0\Le j\Le\ell$ and $1\Le R\Le R_{\mathrm{ret}}$ put
\[
 F_j(R)=\{x\in V_{2R}:r_{J_j}(x)\Le s_c\}.
\]
These sets are symmetric since $\pi(x^{-1})=\pi(x)^*$ and $\norm{(\pi(x)^*-I)J_j}_2=\norm{(\pi(x)-I)J_j}_2$. They increase with $R$ and $j$. For $j<\ell$ put $J_j^+=J_{j+1}$, and put $J_\ell^+=0$. Fix
\[
 m=f/K^{.4595}.
\]
\end{definition}

\begin{lemma}\label{lem:23-4-overlap}
There is a single integer $e(.391)\Le R\Le R_{\mathrm{ret}}$ such that
\[
 h(V_{2vR})-h(V_R)=o(m),\qquad
      f\log v=o(m\log N_{\mathrm{av}}),\qquad a-h_*\Ge 5m.
\]
Use this $R$ for every $j$. Consider any nonempty $\mathcal X\subseteq V_{vR/4}$ with
\[
 r_{J_j^+}(x)\Le v s_c\qquad(x\in\mathcal X).
\]
If $h(\mathcal X)\Ge m$, two distinct elements have $x^{-1}y\in F_j(R)$.
\end{lemma}
\begin{proof}
Start with $R_0=\lceil e(.391)\rceil$ and take $R_{i+1}=\lceil2vR_i\rceil$ for $0\Le i<\lceil K^{.46}\rceil$. Consider the intervals $[R_i,2vR_i]$. The logarithm of the last endpoint is at most $K^{.391}+O(K^{.4601})<K^{.4608}$, so the total log growth is at most $3f$. One interval, with $R=R_i$, gives log growth at most $3f/K^{.46}=o(m)$. The ratio $f\log v/(m\log N_{\mathrm{av}})=O(K^{-.002})$ tends to zero, and $a/m=K^{.0005}$.

By Lemma~\ref{lem:23-2-scales}, $r_{J_j}(x)\Le v s_c+2\sqrt{R_b}\Le2v s_c$ since the added block has rank at most $R_b$. Suppose $h(\mathcal X)\Ge m$ and the assertion on left differences fails. For each $x$ there are $| V_R|$ elements $g$ of $V_{2vR}$ with $gx\in V_R$. Thus for some $g$ we can keep a subset $\mathcal X_0$ of log size at least $m-o(m)$ with $g\mathcal X_0\subseteq V_R$.

The left differences of this subset lie in $V_{2R}$. Hence the matrices $\pi(x)J_j$ for $x\in\mathcal X_0$ are pairwise separated by at least $s_c-o(s_c)$ in Hilbert--Schmidt norm. Indeed
$\norm{\pi(x)^*\pi(y)-\pi(x^{-1}y)}_2\Le \varepsilon\sqrt d=o(s_c)$. They all lie in a ball of radius $2v s_c$ around $J_j$.

Put $l=\lceil\log_{5/3}(16v)\rceil$. In the current ball of radius $u$ take a maximal $3u/5$-separated subset of the current matrices. If its log size is less than $m/(3l)$, one ball of radius $3u/5$ covers a proportion at least $e^{-m/(3l)}$ of them. Restrict to that ball. If this continues for $l$ steps there are still at least $e^{m/2}$ matrices in a ball of diameter at most $s_c/4$, which is impossible.

We therefore have a separated set of log size at least $m/(3l)$ in a ball of radius $u$ with $s_c/8\Le u\Le2v s_c$. Choose an indexing element $x_0$ from the set and replace each indexing element $x$ by $x_0^{-1}x$. The resulting group elements lie in $V_{vR_{\mathrm{ret}}}$.

Their displacement is at most $2u+o(s_c)$, and their separation at least $3u/5-o(s_c)$ since the common left multiplication has Hilbert--Schmidt error at most $\varepsilon\sqrt d$. Taking $r=11u/20$ and $b=m/(6l)$ contradicts Lemma~\ref{lem:23-3-separation}. Here $l=O(\log v)$, so $b\Ge f/K$ and $f=o(b\log N_{\mathrm{av}})$.
\end{proof}

\begin{lemma}\label{lem:23-4-delete}
For a sum $J$ of retained blocks, take a word $u$ of length $l\Le v$ in letters of $V_{2 R_{\mathrm{ret}}}$. Delete some letters $x$ with $r_J(x)\Le s_c$. If every undeleted letter belongs to $\mathcal D$ and the undeleted word equals $1$, then
\[
 r_J(u)\Le l s_c+o(s_c).
\]
\end{lemma}
\begin{proof}
Use products of the unitary matrices of the letters, at total error at most $2v\varepsilon\sqrt d=o(s_c)$ at the two endpoints by Lemma~\ref{lem:23-2-scales}. All prefixes belong to $V_L$. Delete letters from right to left. At each deletion the suffix matrix $M$ consists entirely of undeleted letters, so by Lemma~\ref{lem:23-1-partition} it commutes with $J$. The change on the selected columns has norm
\[
 \norm{(\pi(x)-I)M J}_2=\norm{(\pi(x)-I)J M}_2=r_J(x).
\]
Summing proves the assertion.
\end{proof}

\section{A longer model and a finite orbit test}\label{sec:pp-22-5}
Fix the difference $p_0$ and consider its conjugates under groups that grow with each block removed. A trace gap on a longer ball lets us test commutation with an entire orbit by testing only the first few generations of conjugates. Here the gap and dimension may differ from those in the preceding sections.

\begin{definition}\label{def:23-5-long}
In addition to the short model with parameter $f$ on $T$, take an integer $P$ with $e(.53)\Le P\Le e^K$. Suppose $h(V_{P^{500}})\Le P$. We call a second local unitary model $\pi_+$ on $V_{P^{4C_{\mathrm{soc}}+1700}}$ with
\[
 d_+\Le P^3,\qquad \log(2+d_+/f)=o(\log f),
\]
operator error $\Le P^{-1000}$ and fixed trace gap $0<\gamma_+\Le1/10$ a \emph{long model}. Here $C_{\mathrm{soc}}$ is from Lemma~\ref{lem:61-small}. The two models need only be defined on the indicated balls of the same group.
\end{definition}

\begin{definition}\label{def:23-5-layers}
Use joint data and fix $R$ from Lemma~\ref{lem:23-4-overlap}. Choose $B_1$ from Lemma~\ref{lem:23-1-initial} and $1\ne p_0\in\partial B_1$, possible since $h(B_1)\Ge(1-o(1))b\to\infty$. For $0\Le j\Le\ell$ put
\[
 \begin{aligned}
  F_j&=F_j(R),\qquad H_j=\langle\mathcal D,F_j\rangle,\qquad
  N_j=\langle gp_0g^{-1}:g\in H_j\rangle,\\
  A_j&=Z(N_j),\qquad
  \mathcal U_j=(\{p_0\}\cup F_j)\cap(A_j\setminus\{1\}),\qquad
  n_0=\lceil10^6\gamma_+^{-2}K\rceil.
 \end{aligned}
\]
We have $p_0\in\mathcal D\subseteq V_{r_*}\subseteq V_R$ and the groups $H_j,N_j$ increase with $j$. In particular each $N_j\triangleleft H_j$ and $A_j$ is an abelian normal subgroup of $H_j$.
\end{definition}

\begin{lemma}\label{lem:23-5-truncate}
Take a symmetric set $\Psi$ of automorphisms of $T$, containing $1$, with $\psi(V_s)\subseteq V_{s+4R}$ for $s\Ge1$. If $u\in V_{2R}$ commutes with all $\psi(p_0)$ for $\psi\in\Psi^{n_0}$, then it centralizes the full $\langle\Psi\rangle$-orbit of $p_0$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:7-3-orbit-tests} in $T\rtimes\langle\Psi\rangle$ with alphabet $\Psi$, initial test $p_0$, candidates $V_{P^3}\subseteq T$, $m=n_0$ and $L=2P$. Images of $u$ or $p_0$ through $2P+n_0$ steps stay in $V_{P^3}$ since $R,n_0=P^{o(1)}$.

All test and witness pairs lie in $T$. By Lemma~\ref{lem:73-short-chain} there are fewer than $n_0$ strict drops, since $256\gamma_+^{-2}\log d_+\Le768\gamma_+^{-2}K<n_0$ and the second model covers radius $(2+4n_0)P^3$.

The products in the volume condition lie in $V_{2P^4}$, of log size at most $P<2P\log2$. By hypothesis $u$ passes every test, so it centralizes the full orbit.
\end{proof}

\section{Small orbits in an abelian normal subgroup}\label{sec:pp-22-6}
If $A_j$ contains elements of $\mathcal U_j$, we can work with their scalar actions on blocks of the long model. The permutation group of these blocks has a subgroup of small index with small orbits. We will fix the action on one orbit at a time and use Lemma~\ref{lem:23-4-overlap} after each choice.

\begin{lemma}\label{lem:23-6-orbits}
Let $A\triangleleft H\Le T$ with $A$ abelian. The space of $\pi_+$ admits a block partition $\mathcal P$ with the following data. For $x\in H\cap V_P$ there is a dimension-preserving permutation $\sigma(x)$ of the blocks, multiplying exactly when both inputs and their product lie in this domain. For $u\in A\cap V_P$ there are unit scalars $\lambda_B(u)$ with
\[
 \bigl\lVert \pi_+(u)-\bigoplus_{B\in\mathcal P}\lambda_B(u)I_B\bigr\rVert
                     \Le P^{-75}.
\]
Whenever $[u,x]$ lies in the same ball,
\[
 \lambda_B([u,x])
   =\lambda_B(u)\overline{\lambda_{\sigma(x)^{-1} B}(u)}+O(P^{-75}).
\]
There are an integer $R_{\mathrm{orb}}\Ge1$ and a subgroup $\Theta_0\Le\Theta=\langle \sigma(H\cap V_P)\rangle$ with all orbits of size at most $R_{\mathrm{orb}}$ and
\[
 \log[\Theta:\Theta_0]+\log(R_{\mathrm{orb}}!)=o(m),
 \qquad m=f/K^{.4595}.
\]
\end{lemma}
\begin{proof}
Put $P_1=P^4$, $Q_1=P_1^{C_{\mathrm{soc}}}$, $s_1=P^{4C_{\mathrm{soc}}+1300}$. Use Lemma~\ref{lem:42-block-action} with parameter $P$ and base radius $s_1$, for $J=H$ and $D=Z(D)=A$. The trace gap gives $\norm{\pi_+(x)-I}^2\Ge d_+^{-1}\norm{\pi_+(x)-I}_2^2\Ge 2\gamma_+$ for $x\ne1$. Thus the hypotheses on the model in Section~\ref{hyp:4-1-matrix-data} hold without a volume bound at this radius.

Since $s_1P^{300}\Le P^{4C_{\mathrm{soc}}+1700}$ this gives unitaries permuting the blocks within $P^{-80}$ of the model on $H\cap V_{s_1P^{90}}$. Use their permutations on the smaller domain $H\cap V_P$. Substituting in $uxu^{-1}x^{-1}$ together with the scalar approximants for $u$ gives the asserted scalar formula.

\emph{The permutation representation.}
Set $Y=\sigma(H\cap V_P)$. The group $\Theta$ has log order at most $d_+\log(2d_+)\Le P_1$. Use the exact permutation representation on the $d_+$ points $(B,l)$ with $1\Le l\Le\dim B$, keeping the second coordinate fixed. A permutation $\omega$ moves $m(\omega)$ points, the sum of dimensions of the moved blocks. Each nonidentity permutation has operator distance at least one from $I$.

For $1\ne\omega\in Y^{Q_1 P_1^{300}}$ lift each letter into $H\cap V_P$ and form the product $y$. All prefixes have radius at most $P Q_1 P_1^{300}<s_1$. The extended local action therefore gives $\sigma(y)=\omega$. By Lemma~\ref{lem:42-block-action} some nonidentity $[y,a]\in V_{s_1 P^{120}}$ satisfies
\[
 2\gamma_+ d_+\Le\norm{\pi_+([y,a])-I}_2^2
                           \Le4m(\omega)+o(1).
\]
The permutation representation thus has trace gap at least $\gamma_+/3$ on the indicated word ball.

\emph{Order beyond the radical.}
Put $U=\operatorname{Rad}\Theta$, $Z=\Theta/U$ and $A_1=\operatorname{Soc}(Z)$ as in Section~\ref{def:63-socle}. Every nonabelian simple factor of $A_1$ is a quotient of a subgroup of $\Theta$ and has a nontrivial permutation representation on at most $d_+$ points by Lemma~\ref{lem:46-permutation-quotient}. A nonalternating factor then has log order at most $C_*\log^2 P_1$ by Lemma~\ref{lem:13-degree} since $d_+\Le P_1^{10}$. Thus all these factors are small in the sense of Definition~\ref{def:61-large} at scale $P_1$.

Lemma~\ref{lem:61-small} gives the diameter hypothesis of Section~\ref{hyp:63-range} at $P_1,Q_1$. By Lemma~\ref{lem:63-base} the socle is generated by images of words of length at most $Q_1^{1/10}$ in $Y$. Its diameter for these generators is at most $Q_1^{1/100}$, so all its elements have lifts of length at most $Q_1$. The kernel on the preimage of $A_1$ is soluble. Apply Lemma~\ref{lem:84-visible-size} to $\Theta$ with its $Y$-balls, parameter $P_1$, base $Q_1$ and the exact permutation representation. The ambient order bound is now available, the representation has dimension at most $P_1^3$, and the trace gap holds even through $Q_1 P_1^{300}$. Therefore
\[
 \log |A_1|\ll_{\gamma_+} K^4,\qquad
 \log |Z|\ll_{\gamma_+} K^8.
\]
For the second estimate, recall from Section~\ref{def:63-socle} that $Z$ acts faithfully on $A_1$ by conjugation. Images of at most $\log_2|A_1|$ generators determine an automorphism, by adjoining generators while the order increases. The estimates include the trivial socle case.

Take
\[
 W_\circ=\sqrt{(\log(2+d_+/f)+\log(2K))\log f},\qquad
 R_{\mathrm{orb}}=\lceil e^{4W_\circ}\rceil.
\]
Use part~2 of Lemma~\ref{lem:81-permutation-blocks} on $U$ acting on the blocks. This gives $\Theta_0\Le U$ with the stated orbit sizes and
\[
 \log[\Theta:\Theta_0]+\log(R_{\mathrm{orb}}!)
   \ll_{\gamma_+} K^8+K^2 d_+/R_{\mathrm{orb}}
                            +R_{\mathrm{orb}}\log R_{\mathrm{orb}}=o(m).
\]
Indeed $\log K+\log(2+d_+/f)=o(W_\circ)$ and $W_\circ=o(\log f)$. Only this cost uses the orbit bound.
\end{proof}

\begin{lemma}\label{lem:22-6-digits}
Put $L_1=N_{\mathrm{av}}$ and $\theta=L_1^{-4}$. In this lemma let $\mathcal Z$ denote any nonempty subset of $V_{vR/4}$. On a fixed subspace of the space of $\pi_+$ let $M_z$ be unitaries with $\norm{M_z-I}\Le4\theta$ such that the restriction of $\pi_+(z)$ to this subspace differs from $M_z$ by at most $P^{-20}$ in operator norm, viewing both maps as taking values in the ambient space. Some $\mathcal Z'\subseteq\mathcal Z$ has
\[
 h(\mathcal Z')\Ge h(\mathcal Z)-\frac{3f}{\lfloor\log_{1000} L_1\rfloor}
        = h(\mathcal Z)-o(m),\qquad
    \norm{M_z-M_{z'}}\Le\theta/3\quad(z,z'\in\mathcal Z').
\]
\end{lemma}
\begin{proof}
Take a maximal subset $\mathcal Z_0$ with pairwise distances greater than $\theta/6$ in the indicated matrices. Put $q=\lfloor\log_{1000} L_1\rfloor$. For a tuple $(z_i)_{0\Le i<q}$ from this subset use the product of $z_i^{1000^i}$ in increasing order. Its length is at most $L_1$ in the given letters and all prefixes lie in $V_L$ by Lemma~\ref{lem:23-2-scales}. Hence the second model restricted to the subspace is within $2L_1P^{-20}$ of the corresponding product of $M_{z_i}^{1000^i}$ by telescoping, as $L=P^{o(1)}$. This product equals
\[
 I+\sum_{i<q}1000^i(M_{z_i}-I)+O(L_1^2\theta^2),
\]
by expanding and bounding the binomial tail in operator norm. At the last differing index $j$ of two tuples the linear terms differ by more than $1000^j\theta/6$. Lower terms cost at most $8\theta\sum_{i<j}1000^i<1000^j\theta/100$, and the remaining errors are $o(\theta)$. Thus the group products are distinct, so $q h(\mathcal Z_0)\Le h(V_L)\Le3f$. Keep a largest part of the cover by balls of radius $\theta/6$. Since $\log L_1\sim K^{.4616}$ the log loss is $o(m)$.
\end{proof}

\begin{lemma}\label{lem:23-6-reset}
Fix $0\Le j\Le\ell$ with $\mathcal U_j\ne\varnothing$. Classify each member of this set as passing or failing a prescribed test. Suppose each failing $u$ admits $\mathcal X\subseteq V_{v^{1/3}R}$ with $h(\mathcal X)\Ge4m$ having distinct left cosets $xC_T(u)$ and satisfying for all $x,y\in\mathcal X$
\[
 y^{-1}x\in H_j,\qquad
 r_{J_j^+}([u,y^{-1}x])\Le v s_c.
\]
Then some member of $\mathcal U_j$ passes.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:23-6-orbits} to $A_j\triangleleft H_j$. Starting with any $u\in\mathcal U_j$, maintain
\[
 |\lambda_B(u)-1|\Le\theta=N_{\mathrm{av}}^{-4},
\]
on all blocks of a collection of processed $\Theta_0$-orbits, initially empty. If $u$ fails, take its $\mathcal X$. Fix $x_*\in\mathcal X$ and take a largest class with common $\sigma(x_*^{-1}x)\Theta_0$. Relative to one member $x_1$ of this class all $\sigma(x_1^{-1}x)$ lie in $\Theta_0$.

Restrict again by recording their permutations on one new orbit. Take $x_0$ in the final class. By local multiplication, for the retained $x$ the permutations of $d_x=x_0^{-1}x$ belong to $\Theta_0$ and fix the new orbit pointwise. These restrictions cost $o(m)$ in log size. All relative differences are in $H_j$ and have radius at most $2v^{1/3}R<P$.

The commutators $z_x=[u,d_x]$ lie in $A_j$ by normality. They are distinct, since equality for $x,y$ gives $d_y^{-1}d_x=y^{-1}x\in C_T(u)$. Their radii are at most $(4+4v^{1/3})R<vR/4<P$. On all processed orbits and the new one, the scalar formula in Lemma~\ref{lem:23-6-orbits} gives $|\lambda_B(z_x)-1|\Le2\theta+O(P^{-75})$. Take the direct sum of those scalar matrices in Lemma~\ref{lem:22-6-digits}, retaining a set of commutators of log size at least $4m-o(m)$ with scalar diameter at most $\theta/3$.

Their displacement on $J_j^+$ is at most $v s_c$ by the test hypothesis. By Lemma~\ref{lem:23-4-overlap} two different commutators have left difference $u'\in F_j$. It lies in $A_j$ and is nonidentity, so $u'\in\mathcal U_j$. On the processed and new orbits the second model's multiplication and the scalar approximations give
\[
 |\lambda_B(u')-1|\Le\theta/3+O(P^{-75})\Le\theta.
\]
This adds an orbit while keeping $u'$ in the same original radius. If every member failed, after finitely many steps a nonidentity $u'$ would satisfy the scalar bound on every block. This would place $\pi_+(u')$ within $\theta+P^{-75}=o(1)$ of $I$ in operator norm, contrary to its fixed trace gap.
\end{proof}
\chapter{Bounds for soluble subsets}\label{ch:soluble-subsets}
Suppose a large subset of the first ball generates a soluble subgroup. We use it to construct the commuting set of Definition~\ref{def:22-7-activity}. We will show that the existence of this set forces a nontrivial abelian normal subgroup of the ambient group, provided we can test commutation on a long enough ball.

The two applications differ in the available representations. In the first we have an exact action and a projection of small rank which the action almost preserves. In the second a single local model serves on both balls, and we have an a priori bound on derived length. In both cases $2F$ bounds the log size of $V_{e(.47)}$. We will bound the log size of a soluble sample by $F/K^{.12}$.

\section{Two constructions of a commuting set}\label{sec:pp-23-1}
We first give the hypotheses for the case of a projection. We call these the ordinary hypotheses. Throughout this chapter $e(c)=\lceil\exp(K^c)\rceil$, as in Definition~\ref{def:22-1-windows}.

\leavevmode\phantomsection\label{hyp:23-1-ordinary}%
Let $K=\log X\to\infty$ with $X$ an integer, and take increasing balls $V_r$ in a finite group $T$ with $\log|T|\Le X$. Write $h(A)=\log|A|$ and $\partial A=A^{-1}A$. Suppose
\begin{equation}\label{eq:22-ordinary}
 K^{.52}\Le \log F\Le K,\qquad h(V_{e(.47)})\Le2F.
\end{equation}
On $V_{X^{10000}}$ let a local unitary model $\pi_+$ have operator error at most $X^{-1000}$, fixed trace gap $0<\gamma_+\Le1/10$, and dimension $d_+\Le X^3$ with $\log(2+d_+/F)\Le K^{.506}$. On $V_{e(.471)}$ take an exact local action $U$ and a projection $P$ of rank $1\Le p_0\Le F\exp(K^{.11})$ with
\[
 c_P(U_g)\Le e^{-K^{.513}},\qquad
 d_P(U_g)\Ge\sqrt{2\gamma_0}\quad(g\ne1),
\]
for fixed $0<\gamma_0\Le1/10$, with the first bound throughout the domain. Here $p_0$ denotes a rank. We return to the notation for a group difference when applying the preceding chapter.

\begin{lemma}\label{lem:23-1-commuting}
If $Y\subseteq V_1$ generates a soluble group and $h(Y)\Ge F/K^{.12}$, there is a pairwise commuting $B_0\subseteq V_{e(.38)}$ with $h(B_0)\Ge b_0=F/K^{.344}$.
\end{lemma}
\begin{proof}
Enlarge $Y$ by inverses and $1$ if necessary. Apply Proposition~\ref{prop:17-1-cover} to $\langle Y\rangle$ with the entire group as the soluble normal subgroup, generating set $Y$ and parameter $W=K^{.51}$ in that proposition. The logarithmic cost of the coset record is
\[
 O_{\gamma_+}\bigl(d_+ e^{-W}(1+W)^2+e^{3W}(1+W)^3\bigr)=o(F/K^{10}).
\]
For a largest class $Y'$ put $S=\partial Y'$ and $H=\langle S\rangle$. Then $h(S)\Ge h(Y)-o(F/K^{10})$ and
\[
 \operatorname{dl}H=O_{\gamma_+}(K^{.34}\log^{1/3}(2K)+\log(2K))
       \Le K^{.35},
\]
for large $K$. Apply Lemma~\ref{lem:82-short-tests} with $s=1$, $k=K$ in Section~\ref{hyp:81-sample}, using $Y$ and $\pi_+$. Indeed $h(Y)\Ge K^5$ and $\log(K^4(2+d_+/h(Y)))=o(K)$. Since $S^{\lfloor X^3\rfloor}\subseteq V_{X^4}$, we obtain $D\triangleleft H$ and tests $\mathcal T\subseteq D\cap S^u$, $u\Le e(.355)$, with
\[
 D'\Le A=Z(D),\qquad C_H(\mathcal T)\cap S^{\lfloor X^3\rfloor}
      = C_H(D)\cap S^{\lfloor X^3\rfloor},\qquad
       C_H(D)\cap S^8\text{ pairwise commuting}.
\]
Reduce $\mathcal T$ to $O_{\gamma_+}(K)$ tests. Choose one new member whenever it strictly decreases the common centralizer on $S^{\lfloor X^3\rfloor}$. The same witness gives a strict decrease on $V_{2X^3}$, so Lemma~\ref{lem:73-short-chain} rules out more than $256\gamma_+^{-2}\log d_+$ steps, using the first integer number of steps exceeding this bound. If no tests remain, take $B_0=S$.

If $h(A\cap S^{e(.36)})\Ge b_0$, use this set as $B_0$. Henceforth suppose this log size is smaller. Put
\[
 A_*=A\cap S^{100(u+1)},\qquad R_*=\lceil\exp(2K^{.11})\rceil.
\]
\emph{Centralizing the short center.}
Use Lemma~\ref{lem:18-2-freeze} with letters $S$, the group $A$ normalized by $H$, and $D,Y$ there equal to $A_*,S$. The set $A_*$ and the required commutators belong to $A\cap S^{e(.36)}$. Thus $b=2b_0+1$ is allowed, $\log(2+p_0/b)=O(K^{.11})<K^{.115}$, and $\gamma=\sqrt{2\gamma_0}$ suffices. The entire domain needed has radius at most $1000(200(u+1)+2e(.47))\Le e(.471)$. This gives $Y_1\subseteq S$ with
\begin{equation}\label{eq:22-centralization}
 [Y_1 Y_1^{-1},A_*]=1,\qquad
       h(Y_1)\Ge h(S)-O_{\gamma_0}(b_0 K^{.11}).
\end{equation}
For the short model use Lemma~\ref{lem:18-1-joint} with $\tau=e^{-K^{.30}}$, $D$ there equal to $A_*$, and all elements of $S^{e(.36)}$ centralizing $A_*$ as the preserving family. Their matrix commutations hold exactly since the two-letter products lie in the domain. The numerical hypothesis follows from $\log p_0=O(K)$.

Write $M(g)$ for the resulting unitaries on $P$, $E$ for its blocks with dimensions $n_E$, and $\mu_E=n_E/p_0$. The restriction $M_E(v)$ is a scalar $\lambda_E(v)I_E$ on $A_*$. Products of at most ten letters of $S^{e(.36)}$ evaluate within $100\tau\sqrt{p_0}$ of the corresponding true products on $P$, since all prefixes are in the domain.

Call short blocks with $n_E\Le R_*$ small. Define
\[
 d_s(v,w)^2=\sum_{E\ {\mathrm{small}}}\mu_E|\lambda_E(v)-\lambda_E(w)|^2,
 \qquad J=\{v\in A_*:d_s(v,1)\Le\sqrt{\gamma_0}/4\}.
\]
On all blocks combined the distance for distinct $v,w\in A_*$ is at least $\sqrt{2\gamma_0}-20\tau$ by the displacement of $v^{-1}w$. Two distinct members of $J$ have $d_s\Le\sqrt{\gamma_0}/2$, hence their phases on some large block differ by at least $\sqrt{\gamma_0}/2$. Recording a circle net of mesh $\sqrt{\gamma_0}/8$ on every large block is injective. Thus $h(J)=O_{\gamma_0}(p_0/R_*)$.

\emph{Using the long model on the remaining differences.}
Apply Lemmas~\ref{lem:81-trace-blocks} and~\ref{lem:42-block-action} at base radius $2$ to $H,D,A$. Write $\sigma$ for the permutation of the long blocks and $\lambda_E^+(v)$ for their phases on $A_*$. Each nonidentity $v\in J$ is detected on a random long block, drawn proportionally to dimension, with probability at least $\gamma_+/4$ at threshold $|\lambda_E^+(v)-1|\Ge\sqrt{\gamma_+/2}$. Indeed the expected squared distance is at least $2\gamma_+-O(X^{-75})$ and the maximum is four. Independent sampling and a union bound with $\lceil4(1+h(J))/\gamma_+\rceil$ draws give a set $\mathcal N$ detecting all of them.

On $Y_1$ record $\sigma(y)^{-1}E$ for every $E\in\mathcal N$. Multiply a largest class on the right by a fixed member's inverse to get $1\in W'\subseteq S^2$. By \eqref{eq:22-centralization} it centralizes $A_*$, and it fixes each selected long block by local multiplication. This record, and each subsequent record of log cost $O(K^2)$ per selected long block, cost at most
\[
 O_{\gamma_0,\gamma_+}\bigl(K^2(1+p_0/R_*)\bigr)=o(F/K^{10}).
\]
\emph{Two types of commutator records.}
The first type is for $y\in W'$ and uses all entries
\[
 z_y(c,t)=[ycy^{-1},t]\qquad(c,t\in\mathcal T).
\]
The second is for any fixed nonempty $W''\subseteq (W')^{-1}W'$ with $[W'',\mathcal T]\subseteq A$, using $z_w(t)=[w,t]$ for $w\in W''$. All entries and differences $v^{-1}w$ of corresponding entries $v,w$ lie in $A_*$, by normality and $D'\Le A$ in the first case and the hypothesis in the second. Their $S$-lengths are at most $8u+16$. The letters from $\mathcal T$ preserve every short block and fix each selected long block, since $D$ centralizes $A$ and Lemma~\ref{lem:42-block-action} gives the identity permutation on $D$ within its domain. Letters from $W'$ and $(W')^{-1}W'$ do so by construction.

On a selected long block, substitute the restrictions of the block-permuting approximants for the letters, using adjoints for inverses. The resulting commutator is within $O(X^{-75})$ in operator norm of its long scalar, by local multiplication and the approximations. By Lemma~\ref{lem:83-single-block} with $\eta=X^{-70}$ the log number of possible arrays of rounded values is $O(\log^2(2d_+))=O(K^2)$, using part~2 for the first type and part~1 for the second. Equality of these records puts all corresponding long scalars within $O(X^{-70})$.

On a small block $E$, substitute $M_E$ for the letters. For each fixed input $y$ or $w$ call the block good if all resulting commutators are within $\eta=e^{-K^{.26}}$ in operator norm of the respective scalar $\lambda_E(z) I_E$. The total mass of bad small blocks for this input is at most
\[
 (|\mathcal T|+1)^2 R_* (200\tau)^2/\eta^2 \Le e^{-K^{.25}}.
\]
Indeed for each entry the full Hilbert--Schmidt error is at most $200\tau\sqrt{p_0}$ by the short product estimate. Failure in one block contributes at least $\eta^2$ to its square, and the weight of that block is at most $R_*/p_0$. For a fixed small block, apply Lemma~\ref{lem:83-single-block} just to the inputs good there, since $\eta R_*^6=o(1)$. The log count of rounded arrays is $O(\log^2(2R_*))$, with one extra symbol for a bad block. In particular the first type only uses commutators with a common $y$ within each array. It needs no joint good-block condition on pairs of inputs.

\emph{Sampling and exact recovery.}
For each type fix its input set, then draw $m=\lceil C b_0\rceil$ independent short blocks according to $\mu_E$, for a sufficiently large constant $C=C(\gamma_0)$. If $v,w\in A_*$ have $d_s(v,w)>\sqrt{\gamma_0}/8$, then the chance of drawing a small block on which the phase distance exceeds $\sqrt{\gamma_0}/16$ is at least $\gamma_0/1000$, by the squared distance and the bound four.

Count the draws with multiplicity. For every such pair simultaneously, at least $m\gamma_0/2000$ hits occur with probability at least $.99$. Indeed the failure bound per pair from the exponential moment of minus the count is $\exp(-(1/2-e^{-1})m\gamma_0/1000)$, and there are at most $e^{2b_0}$ pairs. The expected fraction of inputs with more than $m\gamma_0/10000$ bad small blocks is $o(1)$ by Markov's inequality. Choose a sample with the simultaneous hits and retain at least half the inputs obeying the bad-block limit.

Store the rounded arrays or bad symbols at the sampled small blocks, with the selected long records. The log cost including the restriction is
\begin{equation}\label{eq:22-record}
 O_{\gamma_0,\gamma_+}\bigl(1+m\log^2(2R_*)+K^2(1+p_0/R_*)\bigr)
                  =O_{\gamma_0,\gamma_+}(F/K^{.124}).
\end{equation}
For two equal records, corresponding entries $v,w$ must have $d_s(v,w)\Le\sqrt{\gamma_0}/8$. Otherwise one of the many hit blocks is good for both, contradicting agreement of the rounded scalars. Since $v^{-1}w\in A_*$, short multiplication now gives $d_s(v^{-1}w,1)\Le\sqrt{\gamma_0}/8+200\tau$, so $v^{-1}w\in J$. Its long scalars on $\mathcal N$ are all within $O(X^{-70})$ of one by local multiplication. Detection forces $v=w$.

\emph{Back to the group.}
Take a largest first record class $W_1$ among retained inputs. Fix $v\in W_1$ and put $W''=v^{-1}W_1$. For $y\in W_1$ and $c\in\mathcal T$, the element
\[
 (vcv^{-1})^{-1}ycy^{-1}\in D\cap S^{2u+8},
\]
centralizes $\mathcal T$, by equality of the commutators with each $t\in\mathcal T$. Thus it centralizes $D$ by the short tests and belongs to $A$. Conjugating by $v^{-1}$ gives $c^{-1}wc w^{-1}\in A$ for $w=v^{-1}y$. Conjugating in turn by $c$ gives $[w,c]\in A$, since $A$ is normal. Thus $[W'',\mathcal T]\subseteq A$. Take a largest class $W_2$ after the second record, with a fresh sample. Equality of all $[w,t]$ gives
\[
 B_0=\partial W_2\subseteq C_H(\mathcal T)\cap S^8
              =C_H(D)\cap S^8.
\]
These elements commute pairwise, and two uses of \eqref{eq:22-record} give $h(B_0)\Ge h(Y)-O_{\gamma_0,\gamma_+}(F/K^{.124})\Ge b_0$. All choices of $B_0$ lie in $V_{e(.38)}$.
\end{proof}

\begin{lemma}\label{lem:23-1-stabilize}
Suppose Definition~\ref{def:22-1-detection-data} holds with $f=F$ and $\log(d/F)\Le2K^{.11}$. Assume the unitaries, multiplication bound and trace gap extend to $V_{e(.471)}$. We need the volume bound only on $V_{4L}$. Suppose $B_0\subseteq V_{e(.38)}$ is pairwise commuting with $h(B_0)\Ge F/K^{.344}$ and the model is diagonal on $\{1\}\cup B_0\cup B_0^{-1}\cup\partial B_0$ in one orthonormal basis. Then some $B^+\subseteq B_0$ gives centralizer activity.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:22-5-relative} with $U_y=\pi(y)$ for $y\in B_0$ and
\[
 a=F/K^{.459},\quad W_g=2K^{.11},\quad
 n=d,\quad P=e(.20),\quad\epsilon=\sqrt\gamma/10.
\]
Indeed $\log(2+d/a)\Le2W_g$, $\log\log(3+d)=o(W_g)$ and $W_g=o(\log P)$. The restricted set $B^+$ has
\[
 h(B^+)\Ge F/K^{.344}-O_\gamma(F/K^{.349})\Ge F/(2K^{.344}).
\]
For $z\in V_{e(.47)}$, if some $B'\subseteq B^+$ in a left coset of $C_T(z)$ has $h(B')\Ge h(B^+)-a$, then $[z,\partial B']=1$. Hence $\pi(z)$ commutes with each $\pi(x)^*\pi(y)$ for $x,y\in B'$ up to additive error at most $6\varepsilon\sqrt d$, by local multiplication in the two orders. This is at most $P^{-1}\sqrt d$.

The lemma gives error $\epsilon\sqrt d$ for every $x,y\in B^+$. Therefore each group commutator $[z,x^{-1}y]$ has model distance from $I$ at most $(\epsilon+6\varepsilon)\sqrt d<\sqrt{2\gamma d}$, forcing triviality by the trace gap. All prefixes are covered since $2e(.47)+4e(.38)\Le e(.471)$. This proves \eqref{eq:18-activity}.
\end{proof}

\begin{proposition}\label{prop:23-1-ordinary}
Under the ordinary hypotheses, if $Y\subseteq V_1$ generates a soluble group and $h(Y)\Ge F/K^{.12}$, there exists a short model with centralizer activity and $f=F$.
\end{proposition}
\begin{proof}
Take $B_0$ from Lemma~\ref{lem:23-1-commuting}. Apply Lemma~\ref{lem:18-1-joint} on $V_{e(.471)}$ to $D=\{1\}\cup B_0\cup B_0^{-1}\cup\partial B_0$, whose matrices commute since pair products are in the domain. Use $\tau=e^{-K^{.469}}$, allowed since $10^6\log(4p_0)e^{-K^{.513}}\Le\tau^4$.

Choosing bases on the blocks gives diagonal matrices on $D$, normalized multiplication error $30\tau\Le\varepsilon$ and displacement at least $\sqrt{2\gamma_0}-10\tau$ off the identity. This gives trace gap $\gamma_0/2$ for large $K$. If $p_0<F$, take $\lceil F/p_0\rceil$ copies in direct sum, preserving normalized bounds. Thus $F\Le d\Le e^{2K}$ and $\log(d/F)\Le2K^{.11}=o(W)$. The volume condition follows from \eqref{eq:22-ordinary} and $4L<e(.47)$. Apply Lemma~\ref{lem:23-1-stabilize}.
\end{proof}

\leavevmode\phantomsection\label{hyp:23-1-starter}%
We now give the hypotheses for the second case. We call these the intermediate model hypotheses. Take $K\to\infty$, $M=e(.53)$ and a finite group $T$ with increasing balls $V_r$. Suppose
\[
 \tfrac12 K^{.472}\Le\log F=O(K^{.525}),\quad
 h(V_{e(.47)})\Le2F,\quad h(V_{M^{500}})\Le M.
\]
On $V_{M^{500}}$ take a local unitary model of dimension at most $F e(.09)$, operator error at most $M^{-1000}$ and fixed trace gap $0<\gamma_0\Le1/10$. Suppose $Y\subseteq V_1$ has $h(Y)\Ge F/K^{.12}$ and generates a soluble group of derived length $o(\log M)$.

\begin{proposition}\label{prop:23-1-starter}
The intermediate model hypotheses give a short model with centralizer activity and $f=F$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:17-1-local}, since the dimension is $M^{o(1)}$, $h(Y)\Ge(\log M)^5$ and the parameter $L_*$ there is $O(K^{.09})$. This yields commuting $B_0\subseteq V_{e(.10)}$ with $h(B_0)\gg_{\gamma_0} F/K^{.30}\Ge F/K^{.344}$. Use Lemma~\ref{lem:42-diagonal-approximation} on $\{1\}\cup B_0\cup B_0^{-1}\cup\partial B_0$ with $\delta=M^{-1000}$. Replace the model on this set by the diagonal approximants. Choose adjoints on inverse pairs and $I$ at $1$. For involutions replace each diagonal entry by the nearer sign.

Indeed its distance to the spectrum of the true self-adjoint unitary is at most $M^{-340}$ by evaluating the error on that basis vector. Thus all changes cost at most $2M^{-340}$ in operator norm. On $V_{e(.471)}$ the resulting normalized multiplication defect is at most $7M^{-340}<\varepsilon$ and the trace gap is at least $\gamma_0/2$. Take copies in direct sum as necessary to get $F\Le d\Le e^{2K}$ with $\log(d/F)\Le2K^{.11}$. As $K^{.471}\Le\log F\Le K$ and $4L<e(.47)$, Lemma~\ref{lem:23-1-stabilize} applies.
\end{proof}

\section{A central element in a normal closure}\label{sec:pp-23-2}
For the contradiction we use only the two models of Chapters~\ref{ch:scales} and~\ref{ch:centralizer-tests} and a family of automorphisms. Including automorphisms allows us to work in a subgroup even when the first ball does not generate it.

\begin{proposition}\label{prop:23-2-empty}
Let $T$ have trivial soluble radical. Take a symmetric set $\Omega$ of automorphisms with $1\in\Omega$ and $\operatorname{Inn}T\Le\langle\Omega\rangle$. Assume
\[
 \omega(V_s)\subseteq V_{s+2}\quad(s\Ge1,\ \omega\in\Omega).
\]
Then a short model satisfying Definition~\ref{def:22-7-activity} and a long model as in Definition~\ref{def:23-5-long} cannot coexist for the same balls and parameter $f$.
\end{proposition}
\begin{proof}
Assume the two models exist. Use Proposition~\ref{prop:22-20-joint}, then take the sets and layers of Definition~\ref{def:23-5-layers} with $R,m$ from Lemma~\ref{lem:23-4-overlap}. Write $U=U_{\mathrm{test}}$. We use
\[
 p_0\in\partial B\subseteq\mathcal D,\qquad
 \partial U\subseteq\mathcal D,\qquad [\mathcal D,\mathcal D]=1.
\]
For $z\in V_{e(.47)}$ with $[z,p_0]\ne1$, every left coset of $C_T(z)$ contains less than an $e^{-a+h_*}$ fraction of $U$, by Lemma~\ref{lem:19-1-inherit}. Here $a-h_*\Ge5m$.

By Lemma~\ref{lem:23-1-initial} the element $p_0$ centralizes $F_0$, as $s_c=o(\sqrt d)$ and $2R<L$. Thus $H_0$ centralizes $p_0$, so $N_0=\langle p_0\rangle$ and $p_0\in\mathcal U_0$. We prove $\mathcal U_j\ne\varnothing$ for every $j$.

\emph{One more block.}
Let $j<\ell$ with $\mathcal U_j\ne\varnothing$ and $\Sigma=\mathcal D\cup F_{j+1}$. Test $u\in\mathcal U_j$ for commutation with every $gp_0g^{-1}$ for $g\in\Sigma^{n_0}$. Conjugation by a letter increases the radius by at most $4R$. A passing element therefore centralizes $N_{j+1}$ by Lemma~\ref{lem:23-5-truncate}. It lies in $N_j\Le N_{j+1}$ and in $\{p_0\}\cup F_{j+1}$, so belongs to $\mathcal U_{j+1}$.

For a failing $u$ fix a witness $g$. Then $z=g^{-1}ug$ fails to commute with $p_0$ and has radius at most $(4n_0+2)R<e(.47)$ since $n_0=O_{\gamma_+}(K)$ and $R\Le e(.4608)$. Fix $x_*\in U$. For each $x\in U$ put $c_x=x_*^{-1}x\in\mathcal D$. Assign each letter of $g$ to one of the two sets in $\Sigma$ and remove those from $F_{j+1}$ to form $g^\circ$. Put
\begin{equation}\label{eq:22-deleted}
 w_x=(g c_x g^{-1})(g^\circ c_x(g^\circ)^{-1})^{-1}.
\end{equation}
The word consists of at most $4n_0+2$ letters in $V_{2R}$. Removing the designated letters and their inverses leaves the identity word in $\mathcal D$, in the sense that its product is $1$. By Lemma~\ref{lem:23-4-delete},
\[
 r_{J_j^+}(w_x)\Le v s_c,\qquad w_x\in V_{vR/4},
\]
since $n_0=o(v)$. We have $w_xH_j=g c_x g^{-1}H_j$. Taking one representative for each such coset, Lemma~\ref{lem:23-4-overlap} gives fewer than $e^m$ representatives, since distinct cosets cannot have a left difference in $F_j\subseteq H_j$. Retain a fraction at least $e^{-m}$ of $U$ for which
\[
 g(y^{-1}x)g^{-1}\in H_j,
\]
for every retained pair. Among these elements $g c_x g^{-1}$ take one representative from each left coset of $C_T(u)$ that occurs, obtaining $\mathcal X$. Two of the original elements give the same coset precisely when $y^{-1}x\in C_T(z)$. Thus $h(\mathcal X)\Ge a-h_*-m\Ge4m$. The representatives lie in $V_{v^{1/3}R}$ as $4n_0+1<v^{1/3}$.

For a left difference of representatives use the same deletions as in \eqref{eq:22-deleted}. Consider the commutator
\[
 [u,g(y^{-1}x)g^{-1}].
\]
If $u\in F_j$, also delete $u$ and its inverse, allowed since $F_j\subseteq F_{j+1}$. Otherwise $u=p_0$. The remaining word consists of letters in $\mathcal D$ and evaluates to $1$, since $y^{-1}x\in\partial U\subseteq\mathcal D$. At most $4n_0+4=o(v)$ letters are used, so Lemma~\ref{lem:23-4-delete} gives displacement on $J_j^+$ at most $v s_c$. This verifies all hypotheses of Lemma~\ref{lem:23-6-reset} for each failing $u$. A passing element exists, proving the induction.

\emph{The final orbit.}
Now $J_\ell=J_\ell^+=0$ and $F_\ell=V_{2R}$. Test $u\in\mathcal U_\ell$ for commutation with all $\omega(p_0)$ for $\omega\in\Omega^{n_0}$. For a failure choose a witnessing $\omega$ and use $z=\omega^{-1}(u)$, of radius at most $2R+2n_0<e(.47)$. From the $\omega(c_x)$, $x\in U$, take representatives of distinct left cosets of $C_T(u)$.

As above the log size of the resulting set is at least $a-h_*$. All lie in $V_{R+2n_0}\subseteq F_\ell$, so their left differences lie in $H_\ell$. The displacement requirement is automatic on $J_\ell^+=0$. Apply Lemma~\ref{lem:23-6-reset} once more.

A passing element $u$ centralizes $N=\langle\omega(p_0):\omega\in\langle\Omega\rangle\rangle$ by Lemma~\ref{lem:23-5-truncate}. This subgroup is normal in $T$ since the action includes all inner automorphisms. In particular $N_\ell\Le N$. Thus $1\ne u\in Z(N)$, a nontrivial abelian normal subgroup of $T$, a contradiction. This also applies when $V_{2R}$ generates a proper subgroup.
\end{proof}

\section{The two bounds for soluble subsets}\label{sec:pp-23-3}
We apply the contradiction just proved first with the intermediate model, then under the ordinary hypotheses of Section~\ref{sec:pp-23-1}. The length available for the model used on the longer ball is essential in both applications.

\begin{proposition}\label{prop:23-3-starter}
Let $K\to\infty$, $M=e(.53)$ and let $T$ be finite with trivial soluble radical. Take increasing balls $V_r$ such that $V_1$ generates $T$ and
\[
 \tfrac12 K^{.472}\Le\log F=O(K^{.525}),\qquad
 h(V_{e(.47)})\Le2F,\qquad h(V_{M^{500}})\Le M.
\]
On $V_{M^{4C_{\mathrm{soc}}+1700}}$, with $C_{\mathrm{soc}}$ from Lemma~\ref{lem:61-small}, assume a local unitary model of dimension at most $F e(.09)$, operator error at most $M^{-1000}$ and fixed trace gap $\gamma_0>0$. Then every nonempty $Y\subseteq V_1$ generating a soluble group of derived length $o(\log M)$ satisfies
\[
 h(Y)< F/K^{.12}.
\]
\end{proposition}
\begin{proof}
If the bound fails along a subsequence, reduce $\gamma_0$ to at most $1/10$ and apply Proposition~\ref{prop:23-1-starter}. Use $f=F$ and $P=M$ in Definition~\ref{def:23-5-long}, keeping the original model there. Its dimension is $M^{o(1)}$ and $\log(2+d_+/F)=O(K^{.09})=o(\log F)$. The conjugations by $V_1$ have radius increment at most two and generate $\operatorname{Inn}T$. This contradicts Proposition~\ref{prop:23-2-empty}.
\end{proof}

\begin{lemma}\label{lem:23-3-ordinary}
Assume the ordinary hypotheses of Section~\ref{hyp:23-1-ordinary}, with $\pi_+$ and all its estimates available on $V_{X^{4C_{\mathrm{soc}}+1700}}$. Suppose $T$ has trivial soluble radical and a symmetric set of automorphisms containing $1$ acts with radius increment at most two and generates a subgroup containing $\operatorname{Inn}T$. Then every nonempty $Y\subseteq V_1$ generating a soluble subgroup satisfies $h(Y)<F/K^{.12}$.
\end{lemma}
\begin{proof}
For a violation, Proposition~\ref{prop:23-1-ordinary} gives a short model with centralizer activity. Take $P=X$ and $f=F$ in Definition~\ref{def:23-5-long} and use the long model there. Indeed $h(V_{X^{500}})\Le\log |T|\Le X$, and $\log(2+d_+/F)\Le K^{.506}=o(\log F)$. This contradicts Proposition~\ref{prop:23-2-empty}.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Invariant flags}\label{part:flags}
\chapter{Actions on a flag}\label{ch:flags}
An element acting trivially on the layers of a flag can still move most of the ambient space. For example, a single unipotent Jordan block of size $b$ fixes each successive quotient in its standard flag, but its difference from the identity has rank $b-1$. Thus a bound on the sum of the layer ranks need not bound the rank on the original space.

We will replace the element by a short word. We require one word to work for a whole family of flags, with a nonidentity image in at least one of the given classical factors. In this chapter we construct such words when we can use a power, interpolate along a unipotent subgroup, or take sufficiently many differences in a group of small nilpotency class. The next chapter treats the passage to derived groups.

\section{Ranks on successive quotients}\label{sec:pp-24-1}
We use $x^g=gxg^{-1}$ and $[x,y]=xyx^{-1}y^{-1}$. For word length we adjoin inverses and the identity. When bounding rank by the number of generators we count just the original list. For a group equipped with a length function we distinguish it from word length in a specified set of generators.

\leavevmode\phantomsection\label{def:24-1-flag-data}%
Let $X$ be a sufficiently large integer, $K=\log X$ and $p$ a prime. Let $P$ be normal in a finite group $\widehat\Gamma$ and $\ell$ a nonnegative symmetric subadditive length on $\widehat\Gamma$ with $\ell(1)=0$. Consider a homomorphism
\[
 \pi=(\pi_i)_i:P\longrightarrow\prod_{i\in I}T_i,\qquad
             \log |P|\Le 2X,\qquad \log|\pi(P)|\Le X.
\]
The factors $T_i$ form a finite list of nonabelian classical simple groups in characteristic $p$ with natural dimensions $n_i\Le X$. Use the natural covers by matrices modulo scalars, of types $\mathrm{SL}$, $\mathrm{SU}$, $\mathrm{Sp}$ and $\Omega$, using the symplectic realization in odd orthogonal dimension in even characteristic. For $\mathrm{SL}$ assume $n_i\Ge6$. In all other types assume Witt index at least ten.

An index is active if $\pi_i(P)\ne1$. For each active $i$ there is a symmetric set $\mathcal A_i\subseteq\widehat\Gamma$ containing $1$ with $\ell(a)\Le X^3$ for $a\in\mathcal A_i$. For each $a\in\mathcal A_i$ there is $t_a\in T_i$ with $\pi_i(x^a)=t_a\pi_i(x)t_a^{-1}$ for every $x\in P$. These $t_a$ must generate $T_i$. We call them the inner letters at $i$. On every coordinate $j$ we require
\begin{equation}\label{eq:flag-orders}
 \operatorname{ord}(\pi_j(x^a))=\operatorname{ord}(\pi_j(x))
                  \qquad(x\in P,\ a\in\mathcal A_i).
\end{equation}
In particular $\pi_i(P)=T_i$ at each active index, by simplicity and invariance under the inner generators. Thus $\log|T_i|\Le X$ there. Conjugation by words in these sets preserves the set of nonidentity coordinates.

Take a finite family of linear representations of $\widehat\Gamma$ over fields of characteristic $p$, on spaces $E$ with $\dim E\Le X^2$. Each has a $\widehat\Gamma$-invariant flag
\[
 0=E_0\subseteq E_1\subseteq \cdots\subseteq E_b=E.
\]
The length $b$ may depend on $E$. By a layer we mean a quotient $M=E_i/E_{i-1}$, counted with its position. On an invariant subquotient $Q$ write
\[
 r_Q(x)=\operatorname{rank}(x-I\mid Q),\qquad
 e_F(Q)=\dim[F,Q],\qquad [F,Q]=\sum_{x\in F}(x-I)Q,
\]
for $x\in\widehat\Gamma$ and a subgroup $F\Le\widehat\Gamma$. We suppress the name of the representation. Write $\rho_E(y)=\sum_M r_M(y)$ for the sum along the flag. For $y\in P$ with $\pi(y)\ne1$ put $L_0=\ell(y)+1$ and
\begin{equation}\label{eq:flag-words}
 \mathcal W(y)=
 \{v\in P:\ \pi(v)\ne1,\quad r_E(v)\Le144\rho_E(y)
                            \text{ for every }E\}.
\end{equation}

\begin{definition}\label{def:24-1-control}
Fix $0<\gamma<1$. We say there is control at $B\Ge1$ if
\begin{equation}\label{eq:flag-kernel}
 x\in P,\quad\ell(x)\Le B,\quad\pi(x)=1
                         \quad\Longrightarrow\quad x\in Z(P),
\end{equation}
and the following local model is available. There is a homomorphism $\tau:P\to G$ to a finite group with increasing balls $V_a$, with $\pi$ factoring through $\tau$. For some $D_{\mathrm{wr}}\Ge1$ one has
\begin{equation}\label{eq:flag-model-radius}
 \tau(x)\in V_{D_{\mathrm{wr}}(\ell(x)+1)}
                          \qquad(x\in P,\ \ell(x)\Le B).
\end{equation}
On $V_{D_{\mathrm{wr}}B}$ there is a local unitary model of dimension at most $X^3$, error at most $X^{-1000}$ and trace gap $\gamma$. All sufficiently large scale conditions may depend on $\gamma$. The multiplier $D_{\mathrm{wr}}$ is used when testing a word in the model. Output lengths will be measured by $\ell$.
\end{definition}

\leavevmode\phantomsection\label{def:24-1-round}%
We first seek an element of \eqref{eq:flag-words} for flags of length at most $\lceil K^{1/3}\rceil$. For \emph{one round} we take the preceding data, a specified $y\in P$ with $\pi(y)\ne1$, and an integer $1\Le m\Le\lceil K^{1/3}\rceil$ bounding all flag lengths. Require control at $B=X^{10000}L_0$. When we use an initial subgroup $H_0$, it is generated by two conjugates of $y$ by words in the sets $\mathcal A_i$, each conjugate of length at most $X^9 L_0$. In particular $\pi_i(H_0)=1$ whenever $\pi_i(y)=1$.

The following size comparisons hold uniformly for this choice of $m$ and every fixed $C>0$.
\[
 m^2\log(2m)=o(K),\qquad K^{Cm}=X^{o(1)},\qquad
                 50^{4m}=X^{o(1)}.
\]

\begin{lemma}\label{lem:24-1-rank-descent}
For the invariant flags of this section the following bounds hold.
\begin{enumerate}
\item If $F$ is generated by $x_1,\ldots,x_c$, then $[F,Q]=\sum_{j=1}^c(x_j-I)Q$. If those generators are conjugates of $y$ or $y^{-1}$, then on every layer $M$ one has $e_F(M)\Le c\,r_M(y)$.
\item If a flag on $E$ has at most $m$ layers, then $\operatorname{rank}((x-I)^m\mid E)\Le\rho_E(x)$. If $x$ has order prime to $p$, then $r_E(x)=\rho_E(x)$.
\item Let $F$ have at most $c$ generators and $F_1\Le F'$. If $Q_0\subseteq Q$ are successive prefixes of the flag with layer $M=Q/Q_0$, then
\begin{equation}\label{eq:flag-prefix-rank}
 e_{F_1}(Q)\Le e_F(Q_0)+c\,e_F(M).
\end{equation}
Thus for subgroups $F_0,\ldots,F_m$ with $F_{j+1}\Le F_j'$ and at most $c$ generators for each $F_j$, if $m$ bounds the flag length, then $e_{F_m}(E)\Le c\sum_M e_{F_0}(M)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The equality follows from $uv-I=(u-I)v+(v-I)$ and $u^{-1}-I=-(u-I)u^{-1}$. Conjugation by $\widehat\Gamma$ preserves every layer and rank there.

The image of $x-I$ projects onto the image on the top layer. Choose a complement to the kernel of this projection in the image. Its contribution after the remaining $m-1$ powers has dimension at most the top layer rank. The kernel lies in the preceding prefix, where induction applies. The zero prefix starts the induction. If $x$ has order prime to $p$, its action splits the flag by averaging projections over its cyclic group, giving the equality.

Put $U=[F,Q]$. This is $F$-invariant. The map $x\mapsto x-I$ modulo maps into $[F,U]$ is additive on products in $F$, since $(x-I)(z-I)Q\subseteq[F,U]$. Thus $[F_1,Q]\subseteq[F,U]$. The projection of $U$ onto $M$ has image $[F,M]$. On its kernel the generating differences take values in $[F,Q_0]$. On a complement they contribute dimension at most $c\,e_F(M)$ by the first part. This proves \eqref{eq:flag-prefix-rank}. Apply it from the top down, lowering the subgroup index by one at each step and bounding all layer contributions by those for $F_0$. The final prefix is zero.
\end{proof}

\begin{lemma}\label{lem:24-1-short-series}
Let $A$ be a finite group with $\log|A|\Le2X$, given with a generating set. Put
\[
 d_*=\lceil4\log_2(2X)\rceil+1.
\]
The last term $A^{(\infty)}$ of the derived series is $A^{(d_*)}$, and each derived group has generators of length at most $X^{11}$. If $A$ is soluble of exponent dividing $e$, then every element is a word of length at most $4X\cdot X^{11}e$. More precisely, every element is an ordered product of powers of at most $4X$ specified words of length at most $X^{11}$.
\end{lemma}
\begin{proof}
Since $A/A^{(\infty)}$ is soluble, the derived length estimate in Lemma~\ref{lem:41-derived-words} with size bound $2X$ gives the assertion about the last term. The generator length there is $O(X4^{d_*})<X^{11}$ for large $X$.

In the soluble case, for each consecutive abelian quotient select generators among the images of the indicated words, adding a generator only when the generated subgroup grows. Each addition at least doubles its order. The number of choices over all quotients is at most $\log_2|A|\Le4X$. Represent the first abelian image in the chosen order, cancel on the left and proceed down the series. Exponents can be reduced modulo $e$.
\end{proof}

\begin{lemma}\label{lem:24-1-trace-test}
Let a finite group $A$ with a generating set act on a finite abelian group $V$ of log order at most $2X$. Use a composition series of $V$ as a $\mathbb Z[A]$-module, whose factors are elementary abelian. If the action is nontrivial on a simple factor, there is an absolutely irreducible subquotient of a scalar extension of that factor and a word in $A$ of length at most $X^4$ with an eigenvalue different from one on it.
\end{lemma}
\begin{proof}
Let the factor have characteristic $q$. Extend scalars to an algebraic closure of $\mathbb F_q$. If every irreducible subquotient has trivial action, the group acts by upper unitriangular matrices. It then has a nonzero common fixed vector over the extension and hence over $\mathbb F_q$, by solving the linear equations there. This contradicts simplicity and nontriviality. Choose a nontrivial irreducible subquotient $V_1$ of dimension $n\Le\log_2|V|\Le4X$ over the algebraic closure.

The linear span $\mathcal A$ of the group matrices is the whole endomorphism algebra. Indeed, for linearly independent vectors $v_1,\ldots,v_j$, the tuples $(a v_1,\ldots,a v_j)$ for $a\in\mathcal A$ form a submodule of $V_1^j$. For $j=1$ they exhaust $V_1$. By induction the projection onto the first $j-1$ components is full. The kernel is either the last copy of $V_1$ or zero.

In the latter case the last component is an equivariant linear function of the others. Every commuting endomorphism is scalar since an eigenspace is invariant. Thus this function is a scalar linear combination of the components, contradicting independence at $a=I$. Taking a basis proves the span assertion.

Some matrix of the group has trace different from $n$ in this field. Otherwise $\operatorname{tr}((g-I)h)=0$ for every pair in the group, forcing $g=I$ by the span assertion and nondegeneracy of the trace pairing. The augmented vectors $(g,1)$ of words of length at most $n^2$ span the augmented vectors of the whole group. Indeed the space starts with dimension one and has dimension at most $n^2+1$, and equality of consecutive spans gives invariance under multiplication by every letter. The functional $(g,c)\mapsto\operatorname{tr}(g)-nc$ therefore detects a word of length at most $n^2<X^4$. Its eigenvalues cannot all be one.
\end{proof}

\begin{lemma}\label{lem:24-1-prime-groups}
For $q$ prime and $q\ne p$ let $d_q$ be the largest power of $q$ at most $X^2$, allowing $1$. If $A$ is a $q$-subgroup of $\prod_i T_i$, then $A$ has an abelian normal subgroup $D$ containing $x^{d_q}$ for every $x\in A$.

The derived length of $A$ is at most $1+\lfloor 2K/\log q\rfloor$. For $z\in Z(A)\cap A'$ one has $z^{d_q}=1$.
\end{lemma}
\begin{proof}
Each coordinate group acts faithfully by conjugation on the endomorphism space of its natural module, since exactly the scalars act trivially. The dimension in each coordinate is at most $X^2$. Work over an algebraic closure. We show that a finite $q$-group acting linearly in characteristic different from $q$ is monomial in a suitable basis, meaning it permutes the basis lines.

Averaging projections gives complete reducibility. On each irreducible summand pass to the faithful image. If this is abelian it acts by scalars. Otherwise choose a maximal abelian normal subgroup $B$. Its centralizer equals $B$. Indeed a nontrivial centralizer modulo $B$ would be a nontrivial normal subgroup of the quotient group and would contain a nonidentity central element of that quotient by conjugacy class counting. A lift would enlarge $B$ by a cyclic group modulo $B$, remaining abelian and normal.

In particular $B$ cannot consist entirely of scalars. There are at least two character spaces of $B$, permuted transitively by irreducibility. By induction on group order a stabilizer acts monomially on one of these spaces. Transporting its basis to the remaining spaces gives the desired basis.

Let $D$ be the kernel of the simultaneous permutation action in these bases. It embeds into a product of diagonal groups, and every permutation cycle has length dividing $d_q$. A permutation $q$-group of degree $n$ has derived length at most $\lfloor\log_q n\rfloor$. Restrict to orbits and argue by induction on $n$. In a nontrivial transitive action a central permutation of order $q$ has all cycles of length $q$. The induced action on these cycles has degree $n/q$, and its kernel is abelian since it acts on each cycle by rotations. This proves the bound.

Finally $z$ acts on each irreducible summand as a scalar with determinant one, since it is central and in the derived group. Each such scalar has $q$-power order dividing the dimension of the summand, hence dividing $d_q$. Faithfulness gives the last assertion.
\end{proof}

\begin{lemma}\label{lem:24-1-small-orders}
In one round take $p>X^{10}$ and an initial subgroup $H_0$. Suppose $w\in H_0$ has $\ell(w)+1\Le X^{3000}L_0$, $\pi(w)\ne1$, and each coordinate of $\pi(w)$ has order at most $X^2$ prime to $p$. There is $v\in\mathcal W(y)$ with $\ell(v)+1\Le X^{20}(\ell(w)+1)$.
\end{lemma}
\begin{proof}
Let $d$ be the largest of the coordinate orders and fix an index $i$ attaining it. For two elements of $P$ with nonidentity $i$-th coordinates, we may conjugate the second by a word in $\mathcal A_i$ of length at most $\lceil2X\rceil$ in those letters so that their commutator still has nonidentity $i$-th coordinate. This follows from Lemma~\ref{lem:11-normal-generation} in $T_i$. Each such conjugator has $\ell$-length at most $3X^4$.

For each distinct coordinate order $a$ that does not divide $d$, use one leaf $w^a$. It is trivial wherever the order is $a$ and nontrivial at $i$, since $a<d$. Pair the leaves in a balanced binary tree using the commutators just described, duplicating leaves to reach a power of two. By \eqref{eq:flag-orders}, every coordinate killed at a leaf stays trivial on the path to the root. The resulting $b_0\in P$ is nontrivial at $i$ and supported only on coordinates with order dividing $d$. If there are no such leaves put $b_0=w$. There are at most $X^2$ different orders before padding. Each level changes the length bound $l$ to at most $4l+12X^4$. Thus $\ell(b_0)\Le X^{10}(\ell(w)+1)$.

Take a commutator of $b_0$ with a conjugate to make its $i$-th coordinate nonidentity, then conjugate this commutator to make it fail to commute with $w$ there. This gives $b=[b_1,b_2]$ with each $b_j$ a conjugate of $b_0$ and $\pi_i([w,b])\ne1$. Each $[w^d,b_j]$ has trivial projection, and all these tests as well as $v=[w,b]$ have length plus one at most $X^{20}(\ell(w)+1)$. Thus \eqref{eq:flag-kernel} gives $[w^d,b_j]\in Z(P)$. Consequently $w^d$ fixes $b$ by conjugation.

Write $w=w_p w_{p'}$ as the product of its commuting parts of $p$-power order and of order prime to $p$. Both are powers of $w$, by the Chinese remainder theorem. As $p\nmid d$, $w_p$ is a power of $w^d$, so $v=[w_{p'},b]$. A commutator has rank of its difference from $I$ at most twice that for its first input, by writing it as a product with a conjugate of the inverse. By Lemma~\ref{lem:24-1-rank-descent},
\[
 r_E(v)\Le2r_E(w_{p'})\Le 2\sum_M e_{H_0}(M)
                                \Le 4\rho_E(y).
\]
We need only $w$ to form $v$ with $b$. The possibly long power defining $w_{p'}$ serves only to bound ranks.
\end{proof}

\section{Shortening conjugators in a classical group}\label{sec:pp-24-2}
Fix an index where the image of $y$ is nonidentity. We first obtain elementary matrices there as products of conjugates, with no length bound on the conjugators. A linear span argument shortens them when $p\Le X^{10}$. For larger $p$ we use polynomials in several variables, bounding the degree in each variable.

\begin{lemma}\label{lem:24-2-elementary}
In an active coordinate let $T=T_i$ have natural dimension $n$, and let $Y$ be a lift of a nonidentity element to the natural matrix cover. There is a copy of $\mathrm{SL}_3$ over the prime field in the cover with the following property. Consider the four matrices
\[
 I\pm E_{12},\qquad I+E_{23},\qquad I+E_{31}.
\]
Each is a product of at most eight conjugates of $Y$ or $Y^{-1}$ by elements of the cover, with equally many positive and negative signs. Here $E_{ij}$ is a matrix unit. In the linear case the copy acts on three basis vectors, fixing the rest. In the form-preserving cases it acts also by inverse transpose on the three dual basis vectors of hyperbolic pairs.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The linear group.} In the linear case choose an elementary shear $s$ not commuting with $Y$, since commuting with every off-diagonal matrix unit forces a matrix to be scalar. The element $u=[Y,s]$ has
\[
 0<\operatorname{rank}(u-I)\Le2.
\]
Choose $e\in\ker(u-I)$ outside $\operatorname{im}(u-I)$, possible since $n\Ge6$. There is a linear functional $f$ vanishing on $e$ with $fu^{-1}\ne f$, since the nonzero image of $u^{-1}-I$ equals the image of $u-I$. Direct multiplication gives
\[
 [u,I+ef]=I+e(fu^{-1}-f).
\]
This is a nonidentity shear. A change of basis makes it any of the displayed shears, and the determinant of that basis change can be adjusted on a spare coordinate.

\noindent\textup{(2)}\enspace \emph{Elementary isometries.} For a preserved form write $\langle x,y\rangle$ with the first entry conjugate linear, using trivial conjugation except in the unitary case. Write $\langle y,x\rangle=\epsilon\overline{\langle x,y\rangle}$ with $\epsilon=-1$ in the symplectic case and $\epsilon=1$ otherwise. Use the polar form in the orthogonal case, requiring singular vectors to have quadratic value zero. All vectors are singular in the symplectic case. For orthogonal independent singular vectors $e,v$ put
\[
 R(e,v)x=x+v\langle e,x\rangle-\epsilon e\langle v,x\rangle.
\]
This lies in the cover. Indeed, take $e=e_1,\ v=f_2$ in hyperbolic coordinates with $\langle e_i,f_j\rangle=\delta_{ij}$. It acts as $I-E_{12}$ on the first half and by inverse conjugate transpose on the other. This action preserves the quadratic form as well in the orthogonal case. The special linear subgroup on the two halves belongs to the cover, since in the orthogonal case its elementary generators are commutators of such generators on three indices.

To justify this choice of coordinates, extend the independent list of mutually orthogonal singular vectors by hyperbolic partners. Pair the first vector to one and the others to zero by nondegeneracy. Add a multiple of the first vector to make this partner singular, using the surjective trace from the quadratic field extension in the unitary case. The trace is a nonzero linear map over the fixed field, since the polynomial $t+t^q$ does not vanish everywhere on $\mathbb F_{q^2}$. Split off this plane and continue.

A space containing a hyperbolic plane is spanned by singular vectors. By the same calculation, a vector perpendicular to the plane becomes singular on adding a vector of the plane with opposite value.

If $Y$ commuted with all $R(e,v)$ it would preserve their two-dimensional difference images $\langle e,v\rangle_{\mathrm{span}}$. Each singular line is the intersection of two such planes, since intersecting a maximal totally singular subspace with the perpendicular of a given vector loses at most one dimension. Thus all singular lines would be eigenlines. Independent orthogonal singular vectors have the same eigenvalue, by considering their sum. Any two remaining singular lines have a common perpendicular singular line distinct from both. The spanning assertion would force $Y$ to be scalar.

\noindent\textup{(3)}\enspace \emph{Obtaining a shear.} Choose $s=R(e_0,v_0)$ with $u=[Y,s]\ne I$. Now $\operatorname{rank}(u-I)\Le4$. In its kernel we can choose a hyperbolic pair $e,f$. Indeed each of the two paired totally singular halves of dimension at least ten meets the kernel in codimension at most four, so their intersections have a nonzero pairing. The complement $L=\langle e,f\rangle_{\mathrm{span}}^{\perp}$ is preserved by $u$, and $u$ acts nontrivially there. Choose a singular $v\in L$ with $w=uv-v\ne0$. Multiplication of $R(e,uv)R(e,v)^{-1}$ gives
\[
 a=[u,R(e,v)],\qquad
 ax=x+w\langle e,x\rangle-\epsilon e\langle w,x\rangle
                    +c e\langle e,x\rangle,
\]
for a scalar $c$. Take a singular $t\in L\cap w^\perp$ independent of $w$. There is a singular $z\in L\cap t^\perp$ with $\langle z,w\rangle\ne0$. Indeed, split off a hyperbolic pair containing $t$ to see that $(L\cap t^\perp)/\langle t\rangle_{\mathrm{span}}$ is nondegenerate and spanned by singular vectors. The image of $w$ is nonzero. There is ample dimension in each of these choices, since taking perpendiculars to three vectors in the original totally singular half loses at most three dimensions.

Put $b=R(t,z)$, so $b$ fixes $e,f$ and $bw=w-\epsilon t\langle z,w\rangle$. Conjugating $a$ by $b$ replaces $w$ by $bw$ with unchanged $c$. The nonzero difference $bw-w$ is singular and perpendicular to $w$, so direct substitution yields
\[
 [b,a]=R(e,bw-w).
\]
In hyperbolic coordinates this is the desired shear on the first half and its dual on the second. Signed permutations and scalings of the first half give the required choices, correcting the determinant on a spare index. Finally $[Y,s]$ uses two conjugates of opposite signs. Each subsequent commutator with a fixed matrix doubles their number and preserves sign balance, giving at most eight.
\end{proof}

\begin{lemma}\label{lem:24-2-small-characteristic}
In one round with $p\Le X^{10}$ there is $v\in\mathcal W(y)$ with $\ell(v)+1\Le X^{30} L_0$. Neither short kernel centrality nor the model is needed for this conclusion.
\end{lemma}
\begin{proof}
Choose $i$ with $\pi_i(y)\ne1$, and let $n=n_i$. On the natural matrix cover put
\[
 J(L)=\operatorname{tr}L\operatorname{tr}(L^{-1})
      =\operatorname{tr}(\operatorname{Ad} L).
\]
Here $\operatorname{Ad}$ acts on all matrices by conjugation. If the projective image has $p$-power order, then a $p$-power of $L$ is scalar. All eigenvalues coincide, so $J(L)=n^2$ in characteristic $p$.

Use Lemma~\ref{lem:24-2-elementary}. In the linear case multiply $I+E_{12}$ by $I\pm E_{21}$, the latter available by conjugation. Both the product and its inverse have trace $n\pm1$. For a preserved form multiply $I\pm E_{12}$, $I+E_{23}$ and $I+E_{31}$ in that order, with the corresponding actions on the dual space. On the first half the trace increases by $\pm1$, and the inverse has unchanged trace because the reversed order has no three-term cycle. On the other half these changes are interchanged. Thus again both full traces are $n\pm1$. At least one sign gives $(n\pm1)^2\ne n^2$ since the two differences are $1+2n$ and $1-2n$.

Fix the resulting sequence of at most 24 signed conjugates. For each position take the augmented vector
\[
 \bigl(\operatorname{Ad}(gY^{\pm1}g^{-1}),1\bigr),
\]
in dimension $n^4+1$, with $Y$ lifting $\pi_i(y)$. Conjugation on the first coordinate factors through $T_i$. The spans of the orbits under inner words of length at most $j$ stabilize by $j=n^4$, since the span starts with dimension one and equality at consecutive steps gives invariance. For a list of these vectors $(A_j,c_j)$ consider
\[
 \operatorname{tr}\Bigl(\prod_j A_j\Bigr)-n^2\prod_j c_j.
\]
It is multilinear. Since it is nonzero for one list, it is nonzero for some list using at most $n^4$ letters in each conjugator. Lift the conjugators to words in $\mathcal A_i$. The product $z\in P$ of the corresponding conjugates of $y^{\pm1}$ has $\ell(z)\Le24(\ell(y)+2n^4X^3)$, and its projection at $i$ has order other than a power of $p$.

Take $p^a$ the least power of $p$ at least $m$ and set $v=z^{p^a}$. Its projection remains nonidentity. Since $p^a\Le pm$, the length bound follows. In each representation,
\[
 r_E(v)=\operatorname{rank}((z-I)^{p^a}\mid E)
            \Le\rho_E(z)\Le24\rho_E(y),
\]
by Lemma~\ref{lem:24-1-rank-descent} and subadditivity of rank of differences from the identity on products.
\end{proof}

\leavevmode\phantomsection\label{def:24-2-directions}%
Assume $p>X^{10}$ and fix an active coordinate of natural dimension $n$. Work over an algebraic closure of the natural field. In the span argument a rational vector, matrix or scalar means one defined over the original finite scalar field. Let $\mathcal G$ be $\mathrm{SL}_n$ in both linear and unitary cases, $\mathrm{Sp}_n$ in the symplectic case and $\mathrm{SO}_n$ in the orthogonal case.

The space $\mathfrak g$ of tangent matrices at $I$ consists of the trace-zero matrices for $\mathrm{SL}_n$, and of the skew-adjoint matrices for the other two groups. Indeed these are the linear terms of the defining equations, and local coordinates will also be given below. For matrices put $\operatorname{ad}_A(B)=AB-BA$.

\begin{lemma}\label{lem:24-2-span}
For $0\ne A\in\mathfrak g$, the conjugates of $A$ by the finite natural cover span $\mathfrak g$ over the algebraic closure. A basis can be taken using at most $n^2$ inner generating letters per conjugator.
\end{lemma}
\begin{proof}
Let $\mathcal M$ be the span. If a polynomial family of matrices preserves $\mathcal M$ by conjugation on the prime field and the conjugation polynomial has degree less than $p$, its coefficients preserve $\mathcal M$ by interpolation. In particular, for such a family $C(t)$ with $C(0)=I$, differentiation at zero gives stability under $\operatorname{ad}_{C'(0)}$.

\noindent\textup{(1)}\enspace \emph{Linear and unitary cases.} For the linear group the families $I+tR$, with $R$ a rational rank-one square-zero matrix, suffice. Their directions span the trace-zero matrices by the matrix units off the diagonal and the matrices $(e_i+e_j)(e_i^*-e_j^*)$. Here $e_i^*$ are the dual basis vectors. In the unitary case use an orthonormal basis, a nonzero $\theta$ in the quadratic field with $\overline\theta=-\theta$, and rational isotropic vectors $v$. Consider the matrices
\[
 I+t\theta v\overline v^{\mathsf T}.
\]
They belong to the special unitary group for $t$ in the fixed field. An orthonormal basis exists by diagonalization and surjectivity of the norm, which follows from cyclicity of the finite multiplicative group. To diagonalize, a nondegenerate Hermitian space has a vector of nonzero norm, since evaluation on all $x+a y$ would otherwise annihilate every pairing by varying $a$. Split off such vectors in turn.

For $v=e_i+c e_j$ with $c^{q+1}=-1$, where the fixed field has order $q$, the direction divided by $\theta$ is
\[
 E_{ii}-E_{jj}+c E_{ji}-c^{-1}E_{ij}.
\]
The functions $1,c,c^{-1}$ are linearly independent on these $q+1>2$ scalars. The directions therefore span all trace-zero matrices. In both cases the conjugation polynomials have degree at most two. It follows that $\mathcal M$ is stable under brackets with every trace-zero matrix.

The nonzero trace-zero matrix $A$ cannot be scalar since $p>n$. If $A_{ji}\ne0$ for $i\ne j$, then $\operatorname{ad}_{E_{ij}}^2(A)=-2A_{ji}E_{ij}$. For a diagonal nonscalar $A$ a single bracket with a suitable $E_{ij}$ suffices. From $E_{ij}$ we obtain $E_{ii}-E_{jj}$ by bracketing with $E_{ji}$. Bracketing with this diagonal gives all off-diagonal units incident to $i$ or $j$, since $2$ is invertible. Further brackets give all remaining units off the diagonal and all diagonal differences.

\noindent\textup{(2)}\enspace \emph{Symplectic case.} Use $I+tR_u$ where $R_u x=u\langle u,x\rangle$, first with rational vectors $u$. Identifying matrices with bilinear forms via the nondegenerate form, these directions span all symmetric forms, by using basis vectors and their pairwise sums. This is the symplectic tangent space. Thus $\mathcal M$ is stable under all these brackets over the algebraic closure. We have
\[
 \operatorname{ad}_{R_u}^2(A)=-2\langle u,Au\rangle R_u.
\]
The symmetric form $(u,v)\mapsto\langle u,Av\rangle$ is nonzero, so some $u_0$ has nonzero diagonal value. For arbitrary $u$, the diagonal value at $u+t u_0$ is nonzero for all but finitely many scalars $t$. Interpolating the matrix $R_{u+t u_0}$ at zero gives $R_u\in\mathcal M$, as required.

\noindent\textup{(3)}\enspace \emph{Orthogonal case.} Identify $a\wedge b$ with $x\mapsto a\langle b,x\rangle-b\langle a,x\rangle$. For nonzero rational singular $e$ and rational $b\perp e$ put $R=e\wedge b$. As $R^3=0$, the exponential is
\[
 I+tR+t^2R^2/2.
\]
This gives an additive one-parameter group of isometries with determinant one. For rational $t$ it lies in $\Omega$. To see this, complete $e$ to a hyperbolic pair and add a multiple of $e$ to $b$ to make it perpendicular to the pair. Negation on that plane and the identity on its complement give a special isometry sending $R$ to $-R$. Its commutators with the additive group yield the whole group since $2$ is invertible. Interpolation in degree at most four gives stability under $\operatorname{ad}_R$.

The set of directions giving this stability is a linear subspace closed under the matrix Lie bracket, by the Jacobi identity. Take a rational hyperbolic basis $e_i,f_i$ on the hyperbolic part, and an orthogonal basis on its orthogonal complement. The directions already include all basis wedges involving one hyperbolic vector, except $e_i\wedge f_i$. For distinct $i,j$ consider the wedges
\[
 (e_i+e_j)\wedge(f_i-f_j),\qquad
 (e_i+f_j)\wedge(f_i-e_j).
\]
They supply the differences and sums of the missing terms for $i\ne j$. The bracket of $e_i\wedge b$ with $f_i\wedge c$ supplies, up to sign, $b\wedge c$ for two distinct vectors in the orthogonal complement basis. Hence the whole orthogonal tangent space stabilizes $\mathcal M$ by brackets.

Over the algebraic closure take an orthonormal basis and write $J_{ij}=E_{ij}-E_{ji}$. On the basis $J_{ab}$ for $a<b$, the map $-\operatorname{ad}_{J_{ij}}^2$ projects onto the coordinates with exactly one of $a,b$ in $\{i,j\}$. This follows by multiplying the matrix units. These projections distinguish any two distinct pairs by taking one index in their symmetric difference and one outside their union. Products of the projections and their complements can thus isolate one nonzero coordinate of $A$. From one $J_{ab}$ all follow by bracketing, since $\operatorname{ad}_{J_{ij}}(J_{jk})=J_{ik}$ for distinct indices.

In every case the orbit spans the whole space. Successive word spans under the inner generators stabilize within $n^2$ steps. Scalars in the natural cover do not affect conjugation.
\end{proof}

\begin{lemma}\label{lem:24-2-substitution}
Suppose $\mathcal C(t)\in\mathcal G$ and $\mathcal C(t)^{-1}$ are polynomial in $t$ of degree at most $2n$, with $\mathcal C(0)=I$ and $\mathcal C'(0)\ne0$. There are $a\Le n^2$ conjugators $g_j$ of inner letter length at most $n^2$ with the following property. Put
\[
 B(t_1,\ldots,t_a)=\prod_{j=1}^a g_j \mathcal C(t_j)g_j^{-1}.
\]
If a polynomial of degree at most $D$ in the entries of a tuple of elements of $\mathcal G$ and their inverses is nonzero somewhere on that tuple space, then upon substituting independent copies of $B$ it remains a nonzero polynomial of degree at most $2nD$ in each parameter.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Local coordinates.} Choose conjugators by Lemma~\ref{lem:24-2-span} so that the derivatives at zero form a basis of $\mathfrak g$. For $\mathrm{SL}_n$ take all entries except the bottom right one as coordinates near $I$, solving the determinant equation for the last entry when its cofactor is nonzero. For the groups preserving a bilinear form use
\[
 Z=(g-I)(g+I)^{-1},\qquad g=(I+Z)(I-Z)^{-1}.
\]
These are inverse rational maps on the indicated sets of invertibility. The adjoint of $Z$ is $-Z$, and conversely such a $Z$ gives an isometry of determinant one since $\det(I+Z)=\det(I-Z)$. The linear term of the coordinate change at $I$ is division by two on the tangent space. Thus in either chart the map $B$, centered at $I$, has an invertible linear term. Its formal power series inverse is obtained one homogeneous term at a time by solving with that linear term.

If the substituted polynomial vanished identically, the formal inverse in each variable group would make the rational expression in chart coordinates identically zero as a series at the identity. Its denominators have nonzero constant terms, so its numerator would be the zero polynomial. Hence the original function would vanish at every tuple in the charts.

\noindent\textup{(2)}\enspace \emph{Paths from the identity.} Each group element is joined to $I$ by a rational matrix function of one variable defined at $0,1$ with the prescribed endpoint values. For $\mathrm{SL}_n$ write it as a product of elementary shears and multiply each shear parameter by the variable. Row elimination suffices, since in two coordinates
\[
 (I+a E_{12})(I-a^{-1}E_{21})(I+a E_{12})
              =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix},
\]
and products of these matrices give reciprocal diagonal scalings.

In the symplectic case use transvections $I+tR_u$. If two nonzero vectors $v,w$ pair nontrivially, a transvection in direction $w-v$ sends $v$ to $w$. Otherwise use an intermediate vector pairing nontrivially with both, available over the infinite field. After a first vector $e$ has been fixed, two possible partners with $\langle e,v\rangle=\langle e,w\rangle=1$ can be matched by the same construction in this affine hyperplane. Both forbidden pairing conditions cut out proper affine hyperplanes, and the directions of the transvections now lie in $e^\perp$. Induction on the orthogonal complement of the pair gives the factorization.

In the special orthogonal case match consecutive vectors of an orthonormal basis by reflections. For $v,w$ of the same nonzero norm, at least one of $v-w,v+w$ is nonsingular. Its reflection sends $v$ to $w$ or $-w$, and in the latter case reflection in $w$ finishes. Continuing in the perpendicular gives an even number of reflections by determinant one. In each consecutive pair with directions $a,b$, replace $b$ by $(1-t)a+t b$. The reflection is rational in the direction with only the norm in the denominator, and each pair is the identity at zero.

Along such paths to an arbitrary tuple, the charts are valid except for finitely many parameter values because they are valid at zero. The rational function must vanish identically along the paths, hence at one as well, a contradiction. Finally each parameter occurs in just one factor of $B$ and just one factor of its inverse, giving the degree bound.
\end{proof}

\begin{lemma}\label{lem:24-2-unipotent-words}
In one round fix $p>X^{10}$ and $i$ with $\pi_i(y)\ne1$. Suppose one of the following holds.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item There is $x\in P$ with $\ell(x)\Le X^{2000}L_0$ such that $\pi_i(x)$ is a nonidentity $p$-element.
\item There are $s,b\in P$ with lengths at most $X^{2000}L_0$ and a $p$-element $u\in T_i$ such that
\[
 \pi_i([s^j,b])=[u^j,\pi_i(b)]\quad(j\in\mathbb Z),
      \qquad [u,\pi_i(b)]\ne1.
\]
\end{itemize}
Then some $v\in\mathcal W(y)$ satisfies $\ell(v)+1\Le X^{2200}L_0$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{A polynomial curve.} Write $n=n_i$. In the first case put $u=\pi_i(x)$. Choose a unipotent lift $I+N$ of $u$ in the natural cover by taking the $p$-part of any lift. Set
\[
 F(t)=\sum_{j=0}^{n-1}\binom{t}{j}N^j.
\]
This polynomial matrix has determinant one and gives the integer powers of $I+N$ on the prime field. Its inverse is $F(-t)$ and in the symplectic and orthogonal cases it preserves the form, by interpolation in degree at most $2(n-1)<p$. In the first case set $\mathcal C=F$. In the second lift $\pi_i(b)$ to $B_0$ in the natural cover and use
\[
 \mathcal C(t)=F(t)B_0 F(-t)B_0^{-1}.
\]
The derivative of $F$ at zero is $\log(I+N)$, given by the finite sum $\sum_{j=1}^{n-1}(-1)^{j-1}N^j/j$. This matrix is nonzero. In the second case the derivative of $\mathcal C$ is its difference from its conjugate by $B_0$. If the difference vanished, $B_0$ would commute with $I+N$ by the inverse truncated exponential, contradicting the commutator hypothesis. The two finite series are inverse by the usual polynomial identities modulo degree $n$ with denominators prime to $p$. Hence Lemma~\ref{lem:24-2-substitution} applies.

\noindent\textup{(2)}\enspace \emph{A nonzero word.} Choose three products of conjugates of $y^{\pm1}$ which at the indicated coordinate give the three elementary matrices with positive signs in Lemma~\ref{lem:24-2-elementary}. Initially allow arbitrary inner conjugators there. Starting with these three words $a_0,b_0,c_0$, take
\[
 a_{j+1}=[a_j,b_j],\qquad b_{j+1}=[b_j,c_j],
                           \qquad c_{j+1}=[c_j,a_j].
\]
On the three-dimensional space each round again yields the edges of a directed triangle, with coefficients $\pm1$. This follows from $[I+sE_{ij},I+tE_{jk}]=I+stE_{ik}$ on three distinct indices and inversion when the order is reversed. Thus after $m$ rounds $a_m$ is nonscalar there.

\noindent\textup{(3)}\enspace \emph{Finite specialization.} Treat the at most 24 initial conjugating positions as independent matrix variables in $\mathcal G$, using the same variable whenever a position recurs. Use a fixed lift of $\pi_i(y)$. A linear functional on matrices vanishing on scalars and nonzero at the exhibited $a_m$ gives a polynomial in the conjugators and their inverses of degree at most $D=16\cdot4^m$.

Indeed the expanded word has at most $8\cdot4^m$ conjugated factors. By Lemma~\ref{lem:24-2-substitution} we obtain a nonzero polynomial of degree at most $2nD<p$ in each parameter. Successive univariate interpolation supplies a nonzero value with all parameters integers between $0$ and $2nD$.

Use the corresponding products of curve values in the coordinate. Every curve factor at an integer $j$ is realized projectively by $x^j$ or $[s^j,b]$. Lift the fixed conjugators of that curve by words in $\mathcal A_i$. Only the resulting conjugation action is needed, so scalar choices of lifts have no effect. There are at most $n^2$ factors per initial conjugator. Each costs at most
\[
 2n^2 X^3 + 2(2nD+1)X^{2000}L_0,
\]
in $\ell$. Since $D=X^{o(1)}$, the resulting $v=a_m$ lies in $P$ with $\pi_i(v)\ne1$ and $\ell(v)+1\Le X^{2200}L_0$.

\noindent\textup{(4)}\enspace \emph{The rank bound.} Finally take $F_j=\langle a_j,b_j,c_j\rangle$ for these actual words. We have $F_{j+1}\Le F_j'$ and $e_{F_0}(M)\Le24 r_M(y)$ on each layer, by bounding the three difference images by the sum of the individual ranks of their factors. Hence Lemma~\ref{lem:24-1-rank-descent} gives $r_E(v)\Le72\rho_E(y)$ simultaneously.
\end{proof}

\section{Differences in a nilpotent group}\label{sec:pp-24-3}
For $h$ in a group put $\partial_h z=[h,z]$, so $\partial_h^2 z=[h,[h,z]]$. On an abelian subgroup normalized by $h$ the operation is the additive operator $h-1$ for conjugation. In a group of class three we want the same linear difference after taking logarithms in a representation. We combine two words whose cubic terms cancel.

\begin{definition}\label{def:24-3-orbit-word}
For elements $x,y$ write
\[
 S(x,y)=x^{-1}y^2x^{-1},\qquad
 T(x,y)=S(x,y)^8 S(x^2,y^2)^{-1}.
\]
Given $z,h$, set $W_0=z$ and $W_{j+1}=T(W_j,W_j^h)$. For every symmetric subadditive length $\ell$ we have
\begin{equation}\label{eq:flag-orbit-cost}
 \ell(W_{j+1})\Le40(\ell(W_j)+\ell(h)),\qquad
 \ell(W_j)\Le50^j(\ell(z)+\ell(h)).
\end{equation}
Indeed each copy of $S(W_j,W_j^h)$ costs at most $4\ell(W_j)+4\ell(h)$ and the squared arguments cost at most twice this. The second estimate follows by summing the geometric series.
\end{definition}

\begin{lemma}\label{lem:24-3-exact-log}
Suppose a finite $p$-group of nilpotency class at most three acts on a space of dimension $a<p$ in characteristic $p>3$. On this representation one has
\begin{equation}\label{eq:orbit-logarithm}
 \log T(x,y)=12(\log y-\log x),
\end{equation}
for any two group elements. The logarithm is the polynomial $\sum_{j=1}^{a-1}(-1)^{j-1}(x-I)^j/j$.
\end{lemma}
\begin{proof}
The assertion is immediate in dimension zero. In positive dimension the matrices are simultaneously upper unitriangular after a change of basis. Indeed in a nontrivial image take a central element of order $p$. Its nonzero fixed space is invariant and proper. Applying induction there and on the quotient gives the assertion. Products of $a$ strictly upper triangular matrices vanish. Thus the usual single-variable exponential and logarithm polynomials truncated before degree $a$ are inverse by formal substitution.

Write $A=\log x$, $B=\log y$. All left-nested fourfold matrix Lie brackets of $A,B$ are zero, where the matrix bracket here means $[U,V]_{\mathrm{Lie}}=UV-VU$. To check this, take a fourfold group commutator on $\exp(t_i U_i)$ with $U_i\in\{A,B\}$. For all $t_i$ in the prime field these are integer powers, and the group commutator is the identity.

Its entries have total degree less than $a$, since each homogeneous term of degree $j$ contains $j$ strictly upper triangular factors. Thus the identity holds polynomially. The coefficient of $t_1t_2t_3t_4$ is the corresponding fourfold Lie bracket, by retaining the term linear in each new variable at each commutator. In particular triple Lie brackets commute with $A$ and $B$.

Set $C=[A,B]_{\mathrm{Lie}}$ and $F(t)=\exp(-tA)\exp(2tB)\exp(-tA)$. With $\operatorname{ad}_U(V)=[U,V]_{\mathrm{Lie}}$, we compute
\[
 \begin{aligned}
     F'F^{-1}
      &=-A+\exp(-t\operatorname{ad}_A)(2B)
             +\exp(-t\operatorname{ad}_A)\exp(2t\operatorname{ad}_B)(-A)\\
      &=2(B-A)+t^2[2B-A,C]_{\mathrm{Lie}}.
 \end{aligned}
\]
The formula for conjugation by an exponential follows by multiplying the two exponential polynomials and using the binomial expansion of left multiplication minus right multiplication. Here all Lie terms after the double bracket vanish. In the first exponential term the linear and quadratic contributions are $-2tC$ and $t^2[A,C]_{\mathrm{Lie}}$. In the last term they are $2tC$ and $2t^2[B-A,C]_{\mathrm{Lie}}$.

The two coefficients in the final derivative commute. Hence
\[
 F(t)=\exp\bigl(2t(B-A)+t^3[2B-A,C]_{\mathrm{Lie}}/3\bigr).
\]
Both sides solve the same differential equation with initial value $I$ and degree less than $a$, so comparing successive coefficients proves the equality. The logarithms at $t=1,2$ commute. Eight times the first minus the second cancels the cubic term and gives the asserted logarithm.
\end{proof}

\begin{lemma}\label{lem:24-3-orbit-rank}
In one round let $p>X^{10}$ and take an initial subgroup $H_0$. For $h,z\in H_0$ put
\[
 U=\langle z^{h^i}:i\in\mathbb Z\rangle,\qquad l=4m.
\]
If $U$ has class at most three, then
\begin{equation}\label{eq:flag-orbit-rank}
 r_E(W_l)\Le2\sum_M e_{H_0}(M)\Le4\rho_E(y)
                                  \quad\text{for every }E.
\end{equation}
For any homomorphism $\phi$ from $U$ to an abelian group one has $\phi(W_l)=12^l\phi(\partial_h^l z)$ in additive notation.
\end{lemma}
\begin{proof}
The abelianization of $U$ carries conjugation by $h$. On it, $T(x,y)$ is $12(y-x)$, so the abelianization gives the identity before applying any $\phi$.

Write the finite nilpotent group $U$ as $U_p\times U_{p'}$, its Sylow $p$-subgroup times all other Sylow factors. Both factors are characteristic, hence normalized by $h$. On $E$ averaging over $U_{p'}$ splits
\[
 E=E_{\mathrm{fix}}\oplus E_a,\qquad
 E_{\mathrm{fix}}=E^{U_{p'}},\qquad E_a=[U_{p'},E].
\]
This splitting respects the flag and gives the same decomposition $M=M_0\oplus M_a$ with $M_0=M^{U_{p'}}$ on each layer, since the averaging idempotent preserves every prefix. The intersections of the prefixes with $E_{\mathrm{fix}}$ give an $h$-invariant flag with layers $M_0$ by this same averaging. The summands $M_a$ and $(h-I)M_0$ lie in $[H_0,M]$ and have zero intersection. Thus
\[
 \dim E_a+\sum_M r_{M_0}(h)\Le\sum_M e_{H_0}(M).
\]
On $E_{\mathrm{fix}}$ only the $p$-part of each word remains. Put $A=h\mid E_{\mathrm{fix}}$. By \eqref{eq:orbit-logarithm} and conjugation equivariance,
\[
 \log(W_l\mid E_{\mathrm{fix}})=12^l(\operatorname{Ad}_A-I)^l
                                \log(z\mid E_{\mathrm{fix}}).
\]
On $E_{\mathrm{fix}}$ the logarithm has the rank of the difference from the identity since the remaining polynomial factor has constant term one. For any matrix $Z$ the product $((\operatorname{Ad}_A-I)^l Z) A^l$ is the $l$-th power of left multiplication by $A-I$ minus right multiplication by $A-I$, applied to $Z$. The multiplications commute. Grouping terms with at least $m$ left factors and the rest with at least $m$ right factors gives total rank at most $2\operatorname{rank}((A-I)^m)$. By Lemma~\ref{lem:24-1-rank-descent} this is at most $2\sum_M r_{M_0}(h)$. Adding $\dim E_a$ proves the result.
\end{proof}

\leavevmode\phantomsection\label{def:24-3-lifted-generators}%
In one round with $p>X^{10}$ and an initial $H_0$, take $M\Le\pi(H_0)$ with a generating set and specified lifts in $H_0$ of length at most $X^{30}L_0$. We include inverses and the identity with their lifts. Relative length in $M$ is word length in this generating set. An expression in it always lifts by the specified letters. Equalities in $M$ need not give equalities of those expressions in $H_0$.

We also allow a homomorphism $\psi:M\to M_*$ onto a group satisfying
\begin{equation}\label{eq:23-kernel}
 x\in\ker\psi,\qquad |x|_{\mathrm{rel}}\Le X^{1000}
                           \quad\Longrightarrow\quad x=1.
\end{equation}
In particular the identity homomorphism is allowed.

\begin{lemma}\label{lem:24-3-two-tests}
Use these lifted generators and the homomorphism $\psi$. Let $h,z\in M$ have relative length at most $X^{400}$ and put $l=4m$. Either of the following conditions suffices for a $v\in\mathcal W(y)$ with $\ell(v)+1\Le X^{5000}L_0$.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item The orbit of $\psi(z)$ under $\psi(h)$ consists of pairwise commuting elements, and $\partial_h^l z\ne1$ in $M$.
\item There is $D\triangleleft M_*$ with $D'\Le Z(D)$, generated by images of words of relative length at most $X^{400}$. We have $\psi(z)\in D$, and $\psi(\partial_h^l z)$ is nonidentity modulo $Z(D)$.
\end{itemize}
\end{lemma}
\begin{proof}
Lift $h,z$ by their expressions to $\widetilde h,\widetilde z\in H_0$. The group $U$ generated by the full orbit of $\widetilde z$ under $\widetilde h$ is generated already by
\[
 \widetilde z^{\widetilde h^i},
    \qquad 0\Le i\Le \lceil4X\rceil+2.
\]
Indeed, the first time adding the next conjugate does not enlarge the subgroup, conjugation by $\widetilde h$ stabilizes it by finiteness. Every strict enlargement doubles the order at least, and $\log|P|\Le2X$.

In the first case the pair commutators of these generators vanish under $\psi\pi$, and in the second the triple commutators do. The expressions projecting to $M$ have relative length at most $X^{405}$, so \eqref{eq:23-kernel} gives the same identities in $M$. In particular $\pi(U)$ is abelian in the first case. The specified commutators of the lifts have length at most $X^{435}L_0$ and belong to $Z(P)$ by \eqref{eq:flag-kernel}. Hence $U$ modulo $U\cap Z(P)$ has class at most two. Indeed the pair commutators there commute with every generator. Thus $U$ has class at most three.

Let $A$ be $\pi(U)$ in the first case and $D/Z(D)$ in the second. Write $\phi:U\to A$ for the natural homomorphism given in the first case by $\pi$ and in the second by $\psi\pi$ followed by reduction. Put $\delta=\phi(\partial_{\widetilde h}^l\widetilde z)\ne0$. By Lemma~\ref{lem:24-3-orbit-rank}, if $12^l\delta\ne0$, then $v=W_l$ has nonidentity projection and satisfies \eqref{eq:flag-orbit-rank}.

Otherwise take the largest $j<l$ with $12^j\delta\ne0$ and set
\[
 w=(\partial_{\widetilde h}^l\widetilde z)^{12^j}.
\]
In the first case $\pi(w)$ is nonidentity of order dividing $12$. In the second, $\psi\pi(w)$ is noncentral in $D$ with central twelfth power. Choose a lift $a$ of a given generator of $D$ with $\psi\pi([w,a])\ne1$. This commutator in $D$ has twelfth power one by the class bound. The same holds for $\pi([w,a])$ by the short kernel condition on $\psi$.

All the expressions just used, including the twelfth powers, are of relative length at most $X^{410}$. Indeed \eqref{eq:flag-orbit-cost} bounds the length of $W_l$ by $50^l$ times the sum of the initial lengths, and $w$ costs at most $3\cdot 2^l12^l X^{400}$. Their actual lifts have length at most $X^{440}L_0$. Apply Lemma~\ref{lem:24-1-small-orders} to $w$ in the first case or $[w,a]$ in the second. The required bound follows in every case.
\end{proof}

\begin{lemma}\label{lem:24-3-prime-coordinates}
Use the lifted generators. Suppose $M$ is nonabelian nilpotent and every nontrivial coordinate image of $M$ is a $q_i$-group for a prime $q_i\ne p$ that may depend on the coordinate. Then there is $v\in\mathcal W(y)$ with $\ell(v)+1\Le X^{5000}L_0$.
\end{lemma}
\begin{proof}
Choose the last nonidentity derived group $A=M^{(j+1)}$ and put $D=M^{(j)}$. There are generating sets of $A,D$ of relative length at most $X^{11}$ by Lemma~\ref{lem:24-1-short-series}. Choose noncommuting $h,k$ among the generators of $D$. Their conjugations on the abelian group $A$ commute since $D'=A$. If either of the operators $(h-1)^{4m}$ and $(k-1)^{4m}$ on $A$ is nonzero, test it on a generator of $A$ and apply Lemma~\ref{lem:24-3-two-tests} with $\psi$ the identity.

Otherwise choose $a,b\Ge0$ with largest sum for which
\[
 z=\partial_h^a\partial_k^b[h,k]\ne1.
\]
The choice exists with $a,b<4m$ by commutation of the operators. Thus $z$ belongs to the center and derived group of $\langle h,k\rangle$. By Lemma~\ref{lem:24-1-prime-groups} its order in each coordinate is prime to $p$ and at most $X^2$. It has relative length at most $10\cdot2^{8m}X^{11}<X^{13}$. Use its indicated lift in Lemma~\ref{lem:24-1-small-orders} to finish.
\end{proof}
\chapter{Lifting through the middle quotient}\label{ch:lifting}
Keep the notation of Section~\ref{def:24-1-flag-data}. To iterate \eqref{eq:flag-prefix-rank} we seek two elements of the derived group generating a subgroup with nonsoluble image. Their lengths must grow slowly enough to allow $\lceil K^{1/3}\rceil$ steps.

We first treat soluble images. When such an image is not nilpotent, one abelian section detects arbitrarily high differences. We modify an element detected on this section until we can apply the tests of Section~\ref{sec:pp-24-3}. For a nonsoluble image we use a perfect normal subgroup. A short conjugate either gives a word with the required rank bound or lets us choose another pair with nonsoluble image.

\section{Actions on two abelian sections}\label{sec:pp-24-4}
Throughout this section suppose $p>X^{10}$. We study a soluble subgroup $M$ of the image of an initial subgroup $H_0$. First we remove the normal Sylow $p$-subgroup of $M$. In the quotient we choose a normal subgroup $D$ of class at most two and examine the actions on $D/D'$ and $D'$.

\begin{lemma}\label{lem:24-4-normal-Sylow}
A finite soluble linear group $G$ of degree $a$ in characteristic $p>a^2$ has a normal Sylow $p$-subgroup.
\end{lemma}
\begin{proof}
Extend scalars to an algebraic closure and let $L$ be generated by all $p$-elements of $G$. Restrict the natural representation to $L$ and let $L_*$ be the image of $L$ on the direct sum of the composition factors of this restriction. Every normal $p$-subgroup of $L_*$ is trivial. Indeed its fixed space on each irreducible summand is nonzero by triangularization of $p$-groups, and normality makes that space invariant under $L_*$. For triangularization, a nontrivial $p$-group image has a central element of order $p$ with a nonzero proper fixed space, giving induction on the dimension.

Suppose $L_*\ne1$. It is generated by $p$-elements and hence cannot be abelian. Let $D$ be its last derived term not contained in $Z(L_*)$. It is normal and nilpotent of class at most two. Its Sylow $p$-subgroup is characteristic, hence trivial. Each $p$-element $u\in L_*$ normalizes $Z(D)$. The character spaces of $Z(D)$ are permuted by $u$ and number at most $a<p$, so each is preserved. They span the space since $Z(D)$ has order prime to $p$.

Fix one such space $W$. The conjugation image of $D$ on $\operatorname{End}(W)$ is abelian since $D'\Le Z(D)$. Its order is prime to $p$, and $u$ permutes its simultaneous character spaces, now numbering at most $a^2<p$. Thus $u$ centralizes this conjugation image.

Thus $[u,b]$ for $b\in D$ acts as a scalar on each $W$, so $[u,b]\in Z(D)$ and commutes with $u$. Hence $[u,b]^{\operatorname{ord}(u)}=1$, yet its order is prime to $p$. So $[u,D]=1$. Such $u$ generate $L_*$, contrary to the choice of $D$.

Thus $L_*=1$. The group $L$ acts trivially on the composition factors, so it is a $p$-group by upper unitriangularity. It is normal in $G$ and contains every Sylow $p$-subgroup.
\end{proof}

\begin{lemma}\label{lem:24-4-central-test}
For sufficiently large $X$ let $M_*$ be a finite soluble group of log order at most $X$ with a generating set and word balls $B_a^*$. Then there is $D\triangleleft M_*$ generated by elements in $B^*_{X^{340}}$ such that
\begin{equation}\label{eq:flag-centralizer}
 D'\Le Z(D),\qquad C=C_{M_*}(D),\qquad
               C\cap B^*_{X^{330}}\subseteq Z(C).
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:41-central-layers} with $J=U=M_*$, $V_t=B_t^*$ and $s=X^{300}$. The two radii are $sX^{30}=X^{330}$ and $sX^{40}=X^{340}$.
\end{proof}

\begin{definition}\label{def:24-4-actions}
Use the hypotheses for one round in Section~\ref{def:24-1-round}, an initial subgroup $H_0$, and $M\Le\pi(H_0)$ with lifts as in Section~\ref{def:24-3-lifted-generators}. Assume $M$ is soluble. Write $O_p(M)$ for its largest normal $p$-subgroup. Set
\[
 \psi:M\to M_*=M/O_p(M),\qquad
        V=D/D'\oplus D',\qquad \theta:M\to\operatorname{Aut}(V),
                       \qquad d=8m,
\]
where $D\triangleleft M_*$ and $C=C_{M_*}(D)$ are as in Lemma~\ref{lem:24-4-central-test} for the image generating set. The action is conjugation via $\psi$. Denote by $V_q$ the $q$-primary summand of $V$, by $\theta_q$ the corresponding action and by $G_q$ its image. Trivial summands are allowed. We will prove \eqref{eq:23-kernel} for this particular $\psi$ whenever the required word has not yet been found.
\end{definition}

\begin{lemma}\label{lem:24-4-action-tests}
With these actions suppose that no $v\in\mathcal W(y)$ has $\ell(v)+1\Le X^{5000}L_0$.
\begin{enumerate}
\item The order of $M_*$ is prime to $p$. The kernel of $\psi$ contains no nonidentity element of relative length at most $X^{1000}$.
\item For $u\in M$ with $|u|_{\mathrm{rel}}\Le X^{25}$ one has
\begin{equation}\label{eq:24-nilpotence}
 (\theta(u)-1)^d V=0,\qquad
 (\theta(u)-1)^{4m} D'=0.
\end{equation}
\item Each $G_q$ is a $q$-group. For $q\ne p$ and $d_q$ the largest power of $q$ at most $X^2$, one has
\begin{equation}\label{eq:24-primary}
 \exp G_q\mid d_q^2,\qquad
 \operatorname{dl}(G_q)\Le 1+\lfloor 2K/\log q\rfloor,
\end{equation}
where $\operatorname{dl}$ denotes derived length.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The defining characteristic.} Each coordinate image of $M$ acts faithfully on a space of dimension at most $X^2$ by conjugation on natural matrices. By Lemma~\ref{lem:24-4-normal-Sylow} it has a normal Sylow $p$-subgroup. The subgroup generated by all $p$-elements of $M$ embeds in the direct product of these Sylow groups, so is itself a normal Sylow $p$-subgroup of $M$.

If a nonidentity element of the kernel had the indicated short length, it would have a nontrivial $p$-element in a coordinate $i$ with $\pi_i(y)\ne1$, since its lift is in $H_0$. The lift has length at most $X^{1030}L_0$. By Lemma~\ref{lem:24-2-unipotent-words} this would give the excluded $v$.

\noindent\textup{(2)}\enspace \emph{The two tests.} Put $l=4m$. Choose generators of $D$ as in Lemma~\ref{lem:24-4-central-test}, with expressions lifted to $M$. For each such lift $b$ the second test of Lemma~\ref{lem:24-3-two-tests} implies
\[
 \psi(\partial_u^l b)\in Z(D).
\]
The expression $\partial_u^l b$ has relative length at most $3\cdot 2^l X^{340}<X^{400}$. Its image in $Z(D)$ has commuting conjugates under $\psi(u)$, since $D$ is normal. The first test therefore gives $\partial_u^{2l}b=1$ in $M$. Passing to $D/D'$ gives the required power on that summand because the chosen images generate it.

The pair commutators of the generators of $D$ generate $D'$ since $D'\Le Z(D)$. Each has a lift in $M$ of relative length at most $4X^{340}$. Applying the first test directly to these lifts gives the claimed power on $D'$.

\noindent\textup{(3)}\enspace \emph{The primary summands.} Since $|V|=|D|\Le e^X$, Lemma~\ref{lem:24-1-trace-test} shows that the action of $M$ on every simple factor of an invariant composition series of $V_q$ is trivial. Indeed a short word with an eigenvalue different from one is ruled out by the second part. The ring of endomorphisms of $V_q$ lowering this series by at least one step is nilpotent and has additive order a power of $q$. Adding the identity gives a group of this same order containing $G_q$.

For $q=p$ the summand is trivial. For $q\ne p$, let $Q$ be a Sylow $q$-subgroup of $M$. By the first part it maps isomorphically to a Sylow subgroup $Q_*$ of $M_*$. It surjects onto $G_q$, a $q$-group. Lemma~\ref{lem:24-1-prime-groups} gives the derived length bound and an abelian normal subgroup of $Q_*$ containing all $d_q$-th powers.

The Sylow $q$-subgroup $D_q$ of $D$ is characteristic in $D$ by nilpotence, hence contained in $Q_*$. The two summands of $V_q$ are $D_q/D_q'$ and $D_q'$.

Take $x\in Q_*$, $b\in D_q$, $g=x^{d_q}$ and $c=[g,b]$. The given abelian normal subgroup contains $g$, $b^{d_q}$ and $c$, so
\[
 [g^{d_q},b]=c^{d_q},\qquad [g,b^{d_q}]=1.
\]
The second equality implies $c^{d_q}\in D_q'$ by passing to $D_q/D_q'$. If $b\in D_q'$ then $c$ also belongs to $D_q'$ and commutes with $b$, so $c^{d_q}=1$. Thus $x^{d_q^2}$ acts trivially on both summands.
\end{proof}

\begin{lemma}\label{lem:24-4-long-difference}
Suppose $M$ is finite soluble and nonnilpotent, with $\log|M|\Le X$ and a generating set. Let $Z_\infty$ be the terminal term of its upper central series and $A$ the last derived term not contained in $Z_\infty$. Put $B=A/(A\cap Z_\infty)$. Then $B$ is nonzero abelian.

There are two distinct primes $r,\xi$ and an element $h\in M$ of length at most $X^4$ such that for each choice of positive integers $a,e$ with $\xi\nmid a$ and $r\nmid e$, there is $z\in A$ of length at most $X^{11}$ for which
\begin{equation}\label{eq:flag-persistent}
 (h^a-1)^j(e\bar z)\ne0\quad\text{in } B
                 \qquad(j\Ge0).
\end{equation}
Here $\bar z$ is the image in $B$, written additively, and $h$ acts by conjugation.
\end{lemma}
\begin{proof}
The group $M/Z_\infty$ is nontrivial and centerless by termination of the upper central series and nonnilpotence. The image $B$ of $A$ is nontrivial and abelian by the choice of $A$. Some simple factor of the action of $M$ on $B$ has nontrivial action, since otherwise the first nonzero term of an invariant composition series would be central in $M/Z_\infty$.

Take such a factor of characteristic $r$. By Lemma~\ref{lem:24-1-trace-test} choose $h$ with an eigenvalue $\lambda\ne1$ on an absolutely irreducible subquotient after extension. Pick a prime $\xi$ dividing the order of $\lambda$, necessarily different from $r$. Under the given restrictions $\lambda^a-1\ne0$ and $e$ is nonzero on the factor. Consequently the kernels of the endomorphisms $e(h^a-1)^j$ of $B$ are increasing proper subgroups. Their union is proper by finiteness. Some member of the generating set of $A$ furnished by Lemma~\ref{lem:24-1-short-series} maps outside that union.
\end{proof}

\section{Correcting the primary actions}\label{sec:pp-24-5}
We now seek a short word in the kernel of $\theta$ which still has nonzero image in the abelian group $B$ of Lemma~\ref{lem:24-4-long-difference}. The main difficulty is to satisfy all the primary conditions at once. For large primes we will use a logarithm on a finite abelian group. For small primes we will exploit divisibility of the difference operator.

\begin{lemma}\label{lem:24-5-additive-quotient}
Let $d\Ge2$ be an integer, let $q>4d^2$ be prime and let $V$ be a finite abelian $q$-group. Suppose $G$ is a $q$-subgroup of $\operatorname{Aut}(V)$ with $(g-I)^d=0$ for all $g\in G$. For $F\Le G$ put
\[
 \log x=\sum_{j=1}^{d-1}\frac{(-1)^{j-1}}j(x-I)^j,\qquad
 L_F=\langle\log x:x\in F\rangle_{\mathrm{add}}
                               \ \subseteq\operatorname{End}(V).
\]
Then $\log F=L_F$ and the map $x\mapsto\log x$ induces an isomorphism $F/F'\to L_F/L_{F'}$ equivariant under every automorphism of $V$ normalizing $F$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Polynomial identities.} For $V=0$ both groups in the assertion are trivial. Otherwise use scalars in $\mathbb Z/q^s\mathbb Z$ for $q^s=\exp V$. The exponential through degree $d-1$ and the displayed logarithm are inverse on the individual nilpotent differences, by composition in one variable modulo its $d$-th power.

All additive subgroups of the endomorphism ring are also scalar submodules. For polynomials in central variables of degree less than $q$ in each variable, membership of all evaluations in such a submodule implies membership of every coefficient. In each variable one can invert the Vandermonde matrix on the integers from zero through the degree, since the differences are units.

Let $x,y\in F$, $A=\log x$, $B=\log y$. Integer powers $x^t,y^u$ are the truncated exponentials of $tA,uB$. The polynomial $\log([x^t,y^u])$ has degree at most $2(d-1)^2$ in each parameter. Its integer values lie in $L_{F'}$. The coefficient of $tu$ is $AB-BA$, so bilinearity gives
\[
 [L_F,L_F]_{\mathrm{Lie}}\subseteq L_{F'}.
\]
\noindent\textup{(2)}\enspace \emph{Logarithmic derivative.} Put $g(t)=x\exp(tB)$ and $C(t)=\log g(t)$ using the same truncated polynomials. The polynomial $(g(t)-I)^d$ vanishes at every integer and has degree at most $d(d-1)<q$. It vanishes identically by interpolation. Thus $C(t)^d=0$ and $\exp C(t)=g(t)$ as polynomial identities, by substitution into the one-variable identities. Also $C(t)$ has degree at most $(d-1)^2$ with coefficients in $L_F$.

Write $\operatorname{ad}_C(Z)=CZ-ZC$. With $C=C(t)$ the derivative is
\[
 g'(t)g(t)^{-1}
   =\sum_{j=0}^{2d-2}
        \frac{\operatorname{ad}_C^j(C')}{(j+1)!}.
\]
Indeed one may add the derivatives of the zero terms $C^l/l!$ for $d\Le l\Le2d-1$ before multiplying by $\exp(-C)$. Only $C^i C' C^j$ with $i,j<d$ need be considered. Their coefficients are
\[
 \sum_{u=0}^j\frac{(-1)^{j-u}}{(i+u+1)!(j-u)!}
    =\frac{(-1)^j}{(i+j+1)!}\binom{i+j}{j},
\]
by the alternating partial sum of binomial coefficients. These are precisely the coefficients on the right.

\noindent\textup{(3)}\enspace \emph{The abelian quotient.} Modulo $L_{F'}$ coefficient by coefficient, the derivative expression is $C'$. Expanding by left and right multiplication through degree $2d-2$ gives
\[
 g'g^{-1}=xBx^{-1}=\exp(\operatorname{ad}_A)B\equiv B\pmod{L_{F'}}.
\]
All positive degrees of $C$ are less than $q$, so this derivative comparison gives $C(1)-C(0)\equiv B$. Hence
\[
 \log(xy)\equiv\log x+\log y\pmod {L_{F'}}.
\]
The induced map $F/F'\to L_F/L_{F'}$ is surjective by additive generation. Induct on $|F|$. The trivial group starts the induction. For nontrivial $F$, its derived group is proper because $F$ is a $q$-group. Thus $|L_{F'}|=|F'|$ by induction, and surjectivity implies $|L_F|\Le|F|$. The reverse inequality follows by injectivity of the logarithm. We have equality, both conclusions follow, and equivariance follows from the polynomial formula.
\end{proof}

\begin{lemma}\label{lem:24-5-large-primes}
Use the abelian actions and suppose no $v\in\mathcal W(y)$ has $\ell(v)+1\Le X^{5000} L_0$. For $q>4d^2$ every $g\in G_q$ satisfies $(g-I)^d=0$. If $h_0,z_0\in M$ and
\[
 U=\langle z_0^{h_0^i}:i\in\mathbb Z\rangle,
\]
then for $j\Ge0$ and $l\Ge2dj$ one has
\[
 \theta_q(\partial_{h_0}^l z_0)\in\theta_q(U)^{(j)}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:24-4-action-tests}, $G_q$ is a $q$-group. By Lemma~\ref{lem:24-1-short-series}, each element is an ordered product $\prod_i s_i^{t_i}$ with at most $4X$ factors, the $s_i$ given by words of relative length at most $X^{11}$ in $M$. By \eqref{eq:24-nilpotence} each $(s_i-I)^d$ vanishes. In $(\prod_i s_i^{t_i}-I)^d$ substitute
\[
 s_i^{t_i}=\sum_{j<d}\binom{t_i}{j}(s_i-I)^j.
\]
The resulting polynomial has degree in each parameter at most $d(d-1)$. For integers between zero and this degree the relative length is at most $4X d^2 X^{11}<X^{25}$, so the polynomial vanishes on this grid by the same tests. By interpolation over the scalar ring as in Lemma~\ref{lem:24-5-additive-quotient}, it vanishes identically.

On $\operatorname{End}(V_q)$ conjugation by $A=\theta_q(h_0)$ satisfies $(\operatorname{Ad}_A-I)^{2d}=0$. After right multiplication by $A^{2d}$ the operator expands using left and right multiplication by $A-I$, and each term contains at least $d$ on one side. The preceding lemma applied to each derived subgroup of $\theta_q(U)$ thus shows that $2d$ consecutive differences by $A$ send it into the next derived group. Conjugation by $A$ preserves all of them. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:24-5-small-primes}
Use the abelian actions and suppose no $v\in\mathcal W(y)$ has $\ell(v)+1\Le X^{5000}L_0$. Let $\xi$ be a prime, $h,z\in M$ and $|h|_{\mathrm{rel}}\Le X^4$. For any prime $q$ set $d_q$ equal to the largest power of $q$ not exceeding $X^2$. Put
\[
 \begin{gathered}
       Q_*=4d^2,\qquad
       a=\prod_{\substack{q\Le Q_*\\ q\ {\mathrm{prime}},\ q\ne\xi}}
                       q^{\lceil\log_q d\rceil+2},\qquad
       e=\begin{cases} d_\xi^2 & \xi\Le Q_*,\\1 & \xi>Q_*,\end{cases}\\
                         h_0=h^a,\qquad z_0=z^e.
 \end{gathered}
\]
Then $\xi\nmid a$, $\log a=O(d^2\log(2d))=o(K)$, $e\Le X^4$, and for all primes $q\Le Q_*$,
\[
 \theta_q(\partial_{h_0}^l z_0)=1
             \qquad(l\Ge\lceil4K\rceil+10).
\]
\end{lemma}
\begin{proof}
The bounds on $a,e$ follow by counting at most $4d^2$ prime factors before taking powers. Every factor in $a$ contributes $O(\log(2d))$ to its logarithm. If $q=\xi$ is among the indicated primes, $\theta_q(z_0)=1$ by Lemma~\ref{lem:24-4-action-tests}. Here $q<p$ since $p>X^{10}$.

Fix another $q\Le Q_*$. Write $\theta_q(h_0)=I+N$. By \eqref{eq:24-nilpotence} for $h$ and the binomial theorem,
\[
 NV_q\subseteq q^2 V_q.
\]
Indeed, putting $b=\lceil\log_q d\rceil+2$, we have $q^b\mid a$ and $v_q\binom{q^b}{i}\Ge b-v_q(i)\Ge2$ for $1\Le i<d$. The valuation bound follows by extracting the factor $q^b/i$. Raising to a further integer power preserves the inclusion.

Write $d_q^2=q^j$. The bound in \eqref{eq:24-primary} gives $(I+N)^{q^j}=I$. In the expansion, terms with $i\Ge2$ satisfy
\[
 \binom{q^j}{i}N^iV_q\subseteq q^{j+1} NV_q
          \qquad(2\Le i\Le q^j),
\]
because $N^iV_q\subseteq q^{2(i-1)}NV_q$ and $2(i-1)-v_q(i)\Ge1$. Thus $q^jNV_q\subseteq q^{j+1}NV_q$, which forces $q^jNV_q=0$ by iteration. The invariant subgroup $T=\sum_{g\in G_q}gNV_q$ satisfies $q^jT=0$ and $T\subseteq q^2 V_q$.

For $A=I+N$ and $g\in G_q$,
\[
 [A,g]-I=(N(g-I)-(g-I)N)A^{-1}g^{-1}.
\]
Thus $([A,g]-I)V_q\subseteq T$. If $(g-I)V_q\subseteq q^u T$ for $u\Ge0$, the new image lies in $q^{u+2}T$ since $NT\subseteq q^2 NV_q$ and $NV_q\subseteq q^2V_q$. After $l$ differences the image lies in $q^{2(l-1)}T$. Since $j\Le4K/\log 2$, the stated $l$ suffices.
\end{proof}

\begin{lemma}\label{lem:24-5-isolate}
Use the abelian actions, again supposing no $v\in\mathcal W(y)$ has $\ell(v)+1\Le X^{5000}L_0$. Put
\[
 k=\lceil4K/m\rceil+1.
\]
Let $U\Le M$ have generators of relative length at most $X^{20}$. For $v_0\in U$ assume $\theta_q(v_0)=1$ if $q\Le 4d^2$, and $\theta_q(v_0)\in\theta_q(U)^{(k)}$ otherwise. There exists $c_0\in U'$ with
\[
 |c_0|_{\mathrm{rel}}\Le X^{65},\qquad \theta(v_0 c_0)=1.
\]
\end{lemma}
\begin{proof}
Write $S$ for the indicated generators. By \eqref{eq:24-primary} the $k$-th derived subgroup of $G_r$ is trivial for $r>\exp m$. This holds also for $r=p$ by the triviality of $V_p$. For each prime $4d^2<q\Le\exp m$ with $G_q\ne1$, construct a correction as follows. If there are no such primes, take $c_0=1$.

Use a full binary tree of depth $k$. Assign one distinct leaf to each prime $r\Le\exp m$ other than $q$ for which $G_r\ne1$. There are enough leaves since $2^k\Ge\exp m$ by $m\Le\lceil K^{1/3}\rceil$. At a leaf assigned to $r$ take the set
\[
 S_r=\{s^{d_r^2}:s\in S\},
\]
where $d_r$ is the largest power of $r$ at most $X^2$. At other leaves take $S$. Every leaf generates $\theta_q(U)$ after applying $\theta_q$, since $d_r^2$ is prime to $q$. An assigned leaf has trivial action on $V_r$ by the exponent bound.

At each parent take all commutators between the two child sets and conjugate them by all $S$-words of length at most $\lceil2X\rceil$. Include inverses and the identity. At height $j$ above the leaves the set lies in $U^{(j)}$. Its $\theta_q$-image generates $\theta_q(U)^{(j)}$, and every prime assigned to a leaf below has trivial action there.

If both child images generate $F=\theta_q(U)^{(j-1)}$, the normal closure of the cross commutators in $\theta_q(U)$ is $F'$. Indeed it is contained in $F'$ by normality, and in the quotient both generating sets commute elementwise with each other, so $F$ has abelian image. The indicated conjugating length suffices by Lemma~\ref{lem:11-normal-generation}. For a prime already killed on one side, the commutators still act trivially.

Thus the root set lies in $U^{(k)}$, maps onto generators of $\theta_q(U)^{(k)}$ and acts trivially on all $V_r$ with $r\ne q$. The larger primes are covered by derived length. The leaf lengths are at most $X^{24}$. At a parent the length bound becomes at most four times the previous bound plus $2\lceil2X\rceil X^{20}$. Therefore each root element has relative length at most
\[
 4^k(X^{24}+O(X^{21}))<X^{35}.
\]
Since $\theta_q(U)^{(k)}$ is soluble of exponent at most $X^4$, Lemma~\ref{lem:24-1-short-series} gives $\theta_q(v_0)^{-1}$ as a word of length at most $4X\cdot X^{11}\cdot X^4$ in the root images. Lift that expression to $U^{(k)}$ with relative length at most $X^{60}$. Each active prime divides $|M|$, so at most $\log_2|M|\Le2X$ such corrections are needed. The product lies in $U'$ and gives the claimed simultaneous action.
\end{proof}

\begin{proposition}\label{prop:24-5-soluble}
In one round with $p>X^{10}$ take an initial $H_0$ and a subgroup $M\Le\pi(H_0)$ with specified lifts of its generators as above. If $M$ is soluble and nonnilpotent, then there exists $v\in\mathcal W(y)$ as in \eqref{eq:flag-words} with $\ell(v)+1\Le X^{5000}L_0$.
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{An abelian section.} Suppose no such $v$ exists. Use the abelian groups $V$ and actions $\theta$ of Definition~\ref{def:24-4-actions}. All tests of Lemma~\ref{lem:24-4-action-tests} hold, including the short kernel condition on $\psi$.

Apply Lemma~\ref{lem:24-4-long-difference} in the original $M$ to get $A,B,r,\xi,h$. Choose $a,e$ as in Lemma~\ref{lem:24-5-small-primes}. We have $\xi\nmid a$ and $r\nmid e$ since $r\ne\xi$. We may therefore choose $z\in A$ satisfying \eqref{eq:flag-persistent}. For $h_0=h^a$ and $z_0=z^e$ both relative lengths are at most $X^{17}$, and
\begin{equation}\label{eq:flag-abelian-value}
 \overline{\partial_{h_0}^j z_0}
     =(h^a-1)^j(e\bar z)\ne0
                     \quad(j\Ge0),
\end{equation}
in $B$. The group $U=\langle z_0^{h_0^i}:i\in\mathbb Z\rangle$ lies in $A$ by normality. Taking powers from $0$ to $\lceil2X\rceil+2$ suffices to generate $U$, since equality of two successive generated subgroups gives stability under $h_0$ and all strict enlargements double the order at least. This yields generators of relative length at most $X^{20}$.

\noindent\textup{(2)}\enspace \emph{Correcting the difference.} Set $k=\lceil4K/m\rceil+1$, $l=2dk+\lceil4K\rceil+10$ and $v_0=\partial_{h_0}^l z_0\in U$. Then
\[
 l\Le110K,\qquad
 |v_0|_{\mathrm{rel}}\Le 3\cdot2^l X^{17}<X^{100}.
\]
By Lemmas~\ref{lem:24-5-small-primes} and~\ref{lem:24-5-large-primes} we can apply Lemma~\ref{lem:24-5-isolate} to $v_0$. Thus $\theta(v_0c_0)=1$ for some $c_0\in U'$ of relative length at most $X^{65}$. As $U'\Le A'$, this correction has zero image in $B$.

\noindent\textup{(3)}\enspace \emph{Central action.} An automorphism $\alpha$ of $D$ trivial on $D/D'$ and $D'$ defines an element of the additive group
\[
 \operatorname{Hom}(D/D',D'),\qquad bD'\mapsto\alpha(b)b^{-1}.
\]
Indeed the values are central in $D$, and changing the representative by an element of $D'$ does not change a value. This correspondence is injective, respects products by addition since $D'$ is fixed, and intertwines the conjugation action of $M$. It applies to conjugation by $\psi(v_0 c_0)$.

The difference from the identity of the action of $h_0$ on this Hom group has zero $12m$-th power. To see this, let $L$ be composition on the left by its action on $D'$ and $R$ composition on the right by its action on $D/D'$. They commute, and conjugation acts by $L R^{-1}$. By the short tests, $(L-I)^{4m}=(R-I)^{8m}=0$. Expand $(L-R)^{12m}$ to obtain the claim. Hence
\[
 z_*=\partial_{h_0}^{12m}(v_0 c_0),\qquad
 \psi(z_*)\in C=C_{M_*}(D),\qquad |z_*|_{\mathrm{rel}}<X^{150}.
\]
\noindent\textup{(4)}\enspace \emph{A nontrivial image.} The length bound and \eqref{eq:flag-centralizer} give $\psi(z_*)\in Z(C)$. Since $C$ is normal in $M_*$, the $\psi(h_0)$-orbit lies in this abelian group. The correction lies in $U^\prime$, so \eqref{eq:flag-abelian-value} gives in $B$
\[
 \overline{\partial_{h_0}^{4m} z_*}
        =(h^a-1)^{l+16m}(e\bar z)\ne0.
\]
Thus $\partial_{h_0}^{4m}z_*\ne1$ in $M$ itself. The first case of Lemma~\ref{lem:24-3-two-tests} now gives the excluded $v$, a contradiction.
\end{proof}

\section{Short pairs in the derived group}\label{sec:pp-24-6}
We turn to nonsoluble images. We have to keep track of three groups here. The perfect subgroup is given in $\pi(H_0)$, we form words in $H_0$, and we bound centralizer chains in a quotient of $\tau(H_0)$ using the local model. The next lemma allows us to test centralization in any of the three groups for words of the lengths we need.

\leavevmode\phantomsection\label{def:24-6-words}%
Use one round with $p>X^{10}$ and an initial $H_0$. Write $W\Le\pi(H_0)$, generated by $S$ with specified lifts $\widetilde S$ in $H_0$ of length at most $X^{30}L_0$. Write $\widetilde W=\langle\widetilde S\rangle$. We allow labelled letters, including their inverses and the identity, and measure the lengths in $S,\widetilde S$ by the corresponding expressions. Set
\[
 k_0=\lfloor K^2\rfloor,\qquad k_1=\lceil K^4\rceil,
  \qquad d_*=\lceil4\log_2(2X)\rceil+1.
\]

\begin{lemma}\label{lem:24-6-perfect-lift}
Suppose $N\triangleleft W$ is perfect and has a generating set of $S$-length at most $X^{80}$. There is a perfect $\widetilde N\triangleleft\widetilde W$ mapping onto $N$, with generators of $\widetilde S$-length at most $X^{93}$. For every $u\in\widetilde S^{\lfloor X^{200}\rfloor}$,
\[
 \pi(u)\in C_W(N)
    \quad\Longleftrightarrow\quad
 u\in C_{\widetilde W}(\widetilde N)
    \quad\Longleftrightarrow\quad
 \tau(u)\in C_{\tau(\widetilde W)}(\tau(\widetilde N)).
\]
\end{lemma}
\begin{proof}
Lift the given generators, take their normal closure in $\widetilde W$, then take the last derived group of that closure. The result $\widetilde N$ maps onto $N$ by normality and perfectness of $N$. By Lemma~\ref{lem:11-normal-generation} with log order bound $2X$, the closure adds at most $2\lceil4X\rceil$ letters to each generating expression. Taking the last derived group multiplies the length by at most $X^{11}$ by Lemma~\ref{lem:24-1-short-series}. This gives the asserted generating set $\widetilde Y$.

If $\pi(u)$ centralizes $N$, the commutators $[u,b]$ for $b\in\widetilde Y$ belong to the projection kernel and have $\ell$-length at most $X^{231}L_0$. Hence they belong to $Z(P)$ by \eqref{eq:flag-kernel}. It follows that $u$ commutes with all of $\widetilde N$ modulo $Z(P)$.

Then $b\mapsto [u,b]$ on $\widetilde N$ is a homomorphism into $Z(P)$ by the commutator identity. It is trivial since $\widetilde N$ is perfect. Centralizing $\widetilde N$ implies the assertion for $\tau$, and the latter implies that for $\pi$ by factorization.
\end{proof}

\begin{lemma}\label{lem:24-6-perfect-test}
Let $N\triangleleft W$ be nontrivial and perfect, generated in $S$-length at most $X^{80}$. Let $a$ have a specified $S$-expression of length at most $X^{80}$, lifting to $\widetilde a$. Suppose
\[
 [a,a^g]\in C_W(N)
            \qquad(g\in S^{k_0}).
\]
For the perfect lift of the preceding lemma, either $\widetilde a$ centralizes $\widetilde N$ or there is $v\in\mathcal W(y)$ with $\ell(v)+1\Le X^{5000} L_0$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Short centralizer tests.} Write $C=C_{\widetilde W}(\widetilde N)$ and $\rho:\widetilde W\to\widetilde W/C$. Take the images under $\rho$ of $\widetilde a$ as initial test, $\widetilde S$ as alphabet and $\widetilde S^{\lfloor X^{110}\rfloor}$ as candidates. Test the conjugates through $k_0$ steps. All commutators tested have length at most $X^{120}$ in $\widetilde S$. By Lemma~\ref{lem:24-6-perfect-lift}, each test has the same answer in the quotient
\[
 \tau(\widetilde W)/C_{\tau(\widetilde W)}(\tau(\widetilde N)).
\]
Both tests and witnesses of strict drops lift into the ball of radius $u_*=D_{\mathrm{wr}} X^{160}L_0$ for the model. Indeed all words of $\widetilde S$-length at most $X^{120}$ have $\ell$-length at most $X^{150} L_0$, so \eqref{eq:flag-model-radius} applies. The same ball contains generators for $\tau(\widetilde N)$.

The model of dimension at most $X^3$ with trace gap $\gamma$ is available on $V_{u_*(2X)^2}$ with error at most $X^{-1000}$. This meets the hypotheses of Lemma~\ref{lem:21-1-quotient-chain} with size parameter $2X$, restricting the balls to $\tau(\widetilde W)$ if necessary. The same tests and witnesses give the same strict drops there, so in any order there are at most $O_\gamma(K)<k_0$.

\noindent\textup{(2)}\enspace \emph{An abelian normal closure.} Apply Lemma~\ref{lem:7-3-orbit-tests} in $\rho(\widetilde W)$ with $m=k_0$ and $L=\lceil4X\rceil$. Its log order is at most $2X<L\log2$, and the conjugates of $\widetilde a$ through $L$ steps have length at most $X^{80}+2L<X^{110}$. By the hypothesis and Lemma~\ref{lem:24-6-perfect-lift}, $\rho(\widetilde a)$ passes every test. It therefore commutes with all its conjugates, which generate an abelian normal subgroup $A$. By Lemma~\ref{lem:11-normal-generation} the conjugates through $L$ steps already generate $A$.

Write $J=\rho(\widetilde N)$, a perfect normal subgroup. If $[J,A]=1$, then $[\widetilde a,\widetilde N]\Le C\cap\widetilde N=Z(\widetilde N)$. Perfectness gives $[\widetilde a,\widetilde N]=1$ by the homomorphism argument above.

Otherwise $B=[J,A]\ne1$. It is normal, abelian and contained in $J$. In fact $B=[J,B]$. For every $b\in A$ the map $j\mapsto [j,b]\bmod[J,B]$ on $J$ is a homomorphism to the abelian group $B/[J,B]$, because $J$ acts trivially on the target. Perfectness forces all these maps to vanish. Thus some simple factor of the $J$-action on $B$ has nontrivial action, since otherwise successive differences would lower a composition series to zero.

\noindent\textup{(3)}\enspace \emph{A nontrivial action.} Take the generating set $\widetilde Y$ of $\widetilde N$ from the preceding lemma. The additive group $B$ is generated by the images of
\[
 z=[b,\widetilde a^g],\qquad b\in\widetilde Y,\quad
                     g\in\widetilde S^{\lceil4X\rceil}.
\]
Indeed the sum of the difference images on $A$ for generators of $J$ contains every difference image, by $(xy-I)=(x-I)y+(y-I)$. Apply these differences to the indicated conjugate generators of $A$. All $z$ belong to $\widetilde N$ by normality.

By Lemma~\ref{lem:24-1-trace-test}, since $\log|B|\Le2X$, choose $h\in\widetilde N$ of $\widetilde Y$-length at most $X^4$ for which $\rho(h)$ has an eigenvalue different from one on a simple subquotient after extending scalars. Hence some $z$ above satisfies, for $l=4m$,
\[
 \delta=\rho(\partial_h^l z)
        =(\rho(h)-1)^l\rho(z)\ne0\quad\text{in }B.
\]
\noindent\textup{(4)}\enspace \emph{The orbit word.} Both $h,z$ have $\widetilde S$-length at most $X^{98}$. The orbit group $U=\langle z^{h^i}:i\in\mathbb Z\rangle$ lies in $\widetilde N$ with $\rho(U)\Le B$. Hence $U'\Le Z(\widetilde N)$ and $U$ has class at most two.

Take $W_l$ from Definition~\ref{def:24-3-orbit-word}. Its $\widetilde S$-length is at most $2\cdot50^lX^{98}<X^{101}$ by \eqref{eq:flag-orbit-cost}. By Lemma~\ref{lem:24-3-orbit-rank}, if $12^l\delta\ne0$ then $v=W_l$ has the required rank bound and $\rho(v)\ne1$. Lemma~\ref{lem:24-6-perfect-lift} now gives $\pi(v)\ne1$.

\noindent\textup{(5)}\enspace \emph{A bounded power.} Otherwise take the largest $j<l$ with $12^j\delta\ne0$, and put $w=(\partial_h^l z)^{12^j}$. Then $\rho(w)\ne1$ and $w^{12}\in Z(\widetilde N)$. The $\widetilde S$-length is at most $3\cdot 2^l12^l X^{98}<X^{101}$. Thus $\pi(w)$ does not centralize $N$.

Take $b\in\widetilde Y$ with $\pi([w,b])\ne1$. Both $w$ and $w^b$ are in $\widetilde N$ with images in $B$, so $[w,w^b]$ is central in $\widetilde N$, and its twelfth power is one. Also $(w^b)^{12}=w^{12}$. Commuting factors past each other in the 24th power gives
\[
 ([w,b])^{24}=\bigl(w(w^b)^{-1}\bigr)^{24}=1,
\]
because the central commutator enters with exponent $\pm\binom{24}{2}$, a multiple of twelve. This element $v=[w,b]$ has order prime to $p$. By Lemma~\ref{lem:24-1-rank-descent} and $v\in H_0$, it has rank at most $2\rho_E(y)$ on every $E$. Its $\widetilde S$-length is at most $X^{103}$, so all successful expressions have $\ell$-length plus one below $X^{5000}L_0$.
\end{proof}

\begin{lemma}\label{lem:24-6-prime-factor}
Let $W$ be nonsoluble and suppose every pair in $S$ generates a nilpotent group. For each prime $r$ let $s_r$ be the $r$-part of $s\in S$, and put $W_r=\langle s_r:s\in S\rangle$. Then
\[
 W=\prod_r W_r,\qquad [W_r,W_{r'}]=1\quad(r\ne r').
\]
If $W_p$ is nonsoluble, choose $q=p$. Otherwise choose any prime $q$ with $W_q$ nonsoluble. Such a choice exists, and $N_q=W_q^{(\infty)}$ is nontrivial, perfect, normal in $W$ and generated by $S$-words of length at most $X^{20}$.
\end{lemma}
\begin{proof}
The parts $s_r$ are powers of $s$. In the finite nilpotent group generated by a pair of letters, parts for distinct primes commute. This proves the product description. The $W_r$ are normal and at least one is nonsoluble since the product is a homomorphic image of the external direct product. The assertions on $N_q$ except length now follow.

The factors may intersect. For an expression in the letters of $S$, evaluate the same expression with each occurrence of $s$ replaced by $(s_r)_r$ in the external product. Multiplication of the coordinates gives its value in $W$. We retain the expression when making such evaluations. No uniqueness of a tuple over a given element of $W$ is required.

For each $r\ne p$ let $d_r$ be the largest power of $r$ not exceeding $X^2$. For $s,t\in S$,
\[
 [s_r^{d_r},t_r^{d_r}]=1.
\]
Indeed $s_r,t_r$ lie in a common $r$-subgroup by the pair hypothesis. Their powers belong to a common abelian subgroup by Lemma~\ref{lem:24-1-prime-groups}.

Use a full binary tree of depth $d_*$. Give each $r\notin\{p,q\}$ with $W_r\ne1$ a separate leaf. Each such $r$ divides $|W|$, so there are at most $2X$ assignments. At a leaf for $r$ take all expressions
\[
 [s^{d_r},t^{d_r}]^g,\qquad s,t\in S,\qquad
                         g\in S^{\lceil2X\rceil}.
\]
At unused leaves replace the exponent by one. The assigned $r$ coordinate vanishes by the displayed relation. At every leaf the $q$ coordinates generate $W_q'$. Indeed the powers used there are prime to $q$, so the powered $q$-parts generate $W_q$. Their pair commutators normally generate $W_q'$, and the $q$ coordinates of the conjugators give all required words for Lemma~\ref{lem:11-normal-generation} since $\log|W_q|\Le X$.

At each parent take all commutators between the two child sets, conjugated by all $S$-words of length at most $\lceil2X\rceil$. Include inverses and the identity throughout. At height $j$ above the leaves the $q$ coordinates generate $W_q^{(j+1)}$. In fact, when both child sets generate $W_q^{(j)}$ in that coordinate, quotienting by the normal closure of their cross commutators makes this group abelian. That closure is contained in its derived group by normality, which proves equality. The same conjugator bound suffices.

All coordinate values at height $j$ belong to $W_r^{(j+1)}$ in their respective factors. A coordinate killed below stays trivial. At the root, the only possible unassigned coordinate besides $q$ is $p$ when $q\ne p$, and then $W_p$ is soluble. By Lemma~\ref{lem:24-1-short-series} it vanishes at the root, while the $q$ coordinates generate $N_q$. Thus each root expression lies in $N_q$, and together they generate $N_q$. Their lengths start at most $4X^2+2\lceil2X\rceil$ and increase by a factor of four plus $2\lceil2X\rceil$ at each level. The final length is $O(4^{d_*}X^2)<X^{20}$.
\end{proof}

\begin{lemma}\label{lem:24-6-nilpotent-pairs}
If $W$ is nonsoluble and every pair in $S^{k_1}$ generates a nilpotent group, then there is $v\in\mathcal W(y)$ with $\ell(v)+1\Le X^{5000}L_0$.
\end{lemma}
\begin{proof}
Choose $q,N_q$ as in Lemma~\ref{lem:24-6-prime-factor}. Some letter $s\in S$ fails to centralize $N_q$, since a nontrivial perfect subgroup cannot be central.

If $q=p$, choose $b$ in the short generating set of $N_p$ with $[s,b]\ne1$. The commuting factor description gives
\[
 [s^j,b]=[s_p^j,b]\qquad (j\in\mathbb Z).
\]
Choose a coordinate $i$ where this is nonidentity at $j=1$. Because $W\Le\pi(H_0)$, we have $\pi_i(y)\ne1$. Lift $s,b$ to $H_0$ by their specified expressions of $\ell$-length at most $X^{50}L_0$. The displayed equality in coordinate $i$ now gives the second case of Lemma~\ref{lem:24-2-unipotent-words}.

Suppose $q\ne p$. Put $a=s^{d_q}$, using the power of the specified lift $\widetilde s$ for its lift. If $g\in S^{k_0}$, then $s,s^g\in S^{k_1}$ since $1+2k_0\Le k_1$. Therefore $s_q,(s_q)^g$ lie in a common $q$-subgroup and their $d_q$-th powers commute. By normality and pairwise commutation of the factors $W_r$,
\[
 [a,a^g]\in\prod_{r\ne q} W_r\Le C_W(N_q).
\]
Apply Lemma~\ref{lem:24-6-perfect-test}. Unless the conclusion is already obtained, $\widetilde s^{d_q}$ centralizes the perfect lift $\widetilde N_q$. Since $p\nmid d_q$, the $p$-part of $\widetilde s$ is a power of $\widetilde s^{d_q}$ and also centralizes $\widetilde N_q$. Choose a generator $b$ of $\widetilde N_q$ from Lemma~\ref{lem:24-6-perfect-lift} with $\pi([\widetilde s,b])\ne1$, possible since $s$ fails to centralize $N_q$. Now
\[
 v=[\widetilde s,b]=[\widetilde s_{p'},b].
\]
The first expression costs at most $2(1+X^{93}) X^{30}L_0$ in $\ell$. By the second, and Lemma~\ref{lem:24-1-rank-descent} applied to $\widetilde s_{p'}\in H_0$, we have $r_E(v)\Le4\rho_E(y)$ on every space.
\end{proof}

\begin{proposition}\label{prop:24-6-next-pair}
In one round take $p>X^{10}$ and an initial $H_0$. Suppose $H=\langle x_1,x_2\rangle\Le H_0$ has nonsoluble projection and $\ell(x_i)\Le L$ for $1\Le L\Le X^{11}L_0$. Then either some $v\in\mathcal W(y)$ has $\ell(v)+1\Le X^{5000}L_0$, or there are $x'_1,x'_2\in H'$ satisfying
\begin{equation}\label{eq:derived-pair}
 \ell(x'_i)\Le K^8 L,\qquad
 \pi(\langle x'_1,x'_2\rangle)\ \text{is nonsoluble}.
\end{equation}
\end{proposition}
\begin{proof}
Suppose the first conclusion fails. Take $M=\pi(H)$ with generators $A=\{1,\pi(x_1)^{\pm1},\pi(x_2)^{\pm1}\}$, keeping the indicated lifts. Write
\[
 t=[\pi(x_1),\pi(x_2)],\qquad N=M^{(\infty)}.
\]
Here $N\ne1$ is perfect and has generators of $A$-length at most $X^{11}$ by Lemma~\ref{lem:24-1-short-series}. Moreover $t\notin C_M(N)$, since its normal closure equals $M'$ and $N\Le M'$. If $M'$ centralized $N$, then $N$ would be abelian.

Starting with $u_0=t$, choose inductively
\[
 u_{j+1}=[u_j,u_j^{g_j}]\notin C_M(N),\qquad
                 g_j\in A^{k_0},\qquad 0\Le j<d_*.
\]
Such a choice follows from Lemma~\ref{lem:24-6-perfect-test} applied with $W=M$, $S=A$, since its centralization conclusion would imply that $u_j$ centralizes $N$. The $A$-length changes from $l$ to at most $4l+4k_0$, and every tested word $u_j$ has length at most $4^{d_*}(4+2k_0)<X^{11}$.

Now form the generating set
\[
 S=\{1\}\cup\{(t^{\pm1})^g:g\in A^{d_*k_0}\},
                    \qquad W=\langle S\rangle.
\]
We have $u_{d_*}\in W^{(d_*)}$. Indeed push all conjugations down to the leaves of the depth-$d_*$ commutator expression. On each path the total conjugating length is at most $d_* k_0$. All leaves therefore belong to $S$. As $u_{d_*}\ne1$, Lemma~\ref{lem:24-1-short-series} implies that $W$ is nonsoluble. Its letters have specified lifts in $H'$ of length at most $(4+2d_* k_0)L\Le K^4L$.

By Lemma~\ref{lem:24-6-nilpotent-pairs}, some pair in $S^{k_1}$ generates a nonnilpotent group. Lift that pair by its expressions to $x'_1,x'_2\in H'$. Their lengths are at most
\[
 (4+2d_* k_0) k_1 L\Le K^8 L\Le X^{30} L_0.
\]
If the projected pair generated a soluble group, Proposition~\ref{prop:24-5-soluble} would give the excluded $v$. Therefore its group is nonsoluble. Only the short leaf expressions are used in the two new generators.
\end{proof}

\section{From the layers to the whole flag}\label{sec:pp-24-7}
We can now work with all the given flags simultaneously. First choose two conjugates of the original element and apply the preceding alternatives. For a longer flag we will apply the result twice, first within intervals of the flag and then to the flag of interval endpoints.

\begin{proposition}\label{prop:24-7-one-round}
Assume the hypotheses for one round in Section~\ref{def:24-1-round}. For the given $y\in P$ with $\pi(y)\ne1$ there exists $v\in P$ such that
\begin{equation}\label{eq:short-flag-return}
 \pi(v)\ne1,\qquad \ell(v)+1\Le X^{10000}(\ell(y)+1),\qquad
            r_E(v)\Le144\rho_E(y)\quad\text{for every } E.
\end{equation}
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{Choosing two conjugates.} For $p\Le X^{10}$ apply Lemma~\ref{lem:24-2-small-characteristic}. Assume $p>X^{10}$. If some $\pi_i(y)$ is a nonidentity $p$-element, use Lemma~\ref{lem:24-2-unipotent-words} with $x=y$.

Suppose some $\pi_i(y)$ has order divisible by two distinct primes $q,r$. Its $q$-part and $r$-part are nonidentity. By Lemma~\ref{lem:11-normal-generation} choose a conjugator $g$ of at most $\lceil2X\rceil$ letters in $\mathcal A_i$ such that the $q$-part of $\pi_i(y)$ fails to commute with the $r$-part of $\pi_i(y^g)$. Both parts belong to the group generated by $\pi_i(y),\pi_i(y^g)$ since they are powers. Thus this group is nonnilpotent. Take $H_0=\langle y,y^g\rangle$.

In the remaining case every nonidentity coordinate has prime power order for a prime $q_i\ne p$. Choose an active coordinate where $y$ has nonidentity image, and by the same conjugating bound choose $g$ so that the images of $y,y^g$ do not commute there. Put $H_0=\langle y,y^g\rangle$. If $\pi(H_0)$ is nilpotent, each of its nontrivial coordinate images is a $q_i$-group. Indeed both generators have $q_i$-power order there, by \eqref{eq:flag-orders}, and a finite nilpotent group has a unique Sylow subgroup for each prime. Apply Lemma~\ref{lem:24-3-prime-coordinates}.

\noindent\textup{(2)}\enspace \emph{Descent.} In both constructions $\ell(g)\Le3X^4$, so the initial generators have length at most $X^9 L_0$. We are left with $\pi(H_0)$ nonnilpotent. If it is soluble, use Proposition~\ref{prop:24-5-soluble} with the initial generators as lifts. Otherwise apply Proposition~\ref{prop:24-6-next-pair} successively, using \eqref{eq:derived-pair} at each passage to the derived group. Unless a word in $\mathcal W(y)$ with length plus one at most $X^{5000}L_0$ has been obtained, this gives
\[
 H_{j+1}\Le H_j',\qquad \pi(H_j)\text{ nonsoluble},\qquad
       H_j=\langle x_{j,1},x_{j,2}\rangle,\quad
        \ell(x_{j,i})\Le X^9 K^{8j}L_0.
\]
The construction runs through $j=m$ since $8m\log K=o(K)$, so every input length is at most $X^{11}L_0$. At every step the rank bounds for possible outputs are calculated using the original $H_0$. The two new generators need only the displayed length increase.

After $m$ steps choose one of the two generators $v$ of $H_m$ with nonidentity projection. Iterating \eqref{eq:flag-prefix-rank} of Lemma~\ref{lem:24-1-rank-descent} gives
\[
 r_E(v)\Le e_{H_m}(E)
     \Le2\sum_M e_{H_0}(M)\Le4\rho_E(y),
\]
on each space at once. This proves the conclusion.
\end{proof}

\begin{proposition}\label{prop:24-7-whole-flag}
Take the data of Section~\ref{def:24-1-flag-data} with $K=\log X$ and $y\in P$, $\pi(y)\ne1$. Suppose every flag has length at most $K^{2/3}$ and control holds at radius $B=X^{20000}(\ell(y)+1)$. For all sufficiently large $X$ depending only on the fixed trace gap, there is $v\in P$ satisfying
\begin{equation}\label{eq:whole-flag-return}
 \pi(v)\ne1,\qquad \ell(v)+1\Le B,\qquad
        \operatorname{rank}(v-I\mid E)\Le
          144^2\sum_{M\ \mathrm{layer\ of}\ E}
                              \operatorname{rank}(y-I\mid M)
                            \quad\text{for every }E.
\end{equation}
In particular the inequalities can be summed with any nonnegative weights on the spaces.
\end{proposition}
\begin{proof}
Take $m=\lceil K^{1/3}\rceil$. For each flag, divide its successive layers into consecutive intervals of $m$ layers, with the last interval allowed to be shorter. There are at most $m$ intervals. For each interval from $E_i$ to $E_j$, use the entire subquotient $E_j/E_i$ with its induced flag as one representation. These are again representations of $\widehat\Gamma$ of dimension at most $X^2$. Apply \eqref{eq:short-flag-return} of Proposition~\ref{prop:24-7-one-round} to the family of all these subquotients together. This produces one $z\in P$ with
\[
 \pi(z)\ne1,\qquad \ell(z)+1\Le X^{10000}(\ell(y)+1),\qquad
      \sum_{\mathrm{intervals}} r_{E_j/E_i}(z)\Le144\rho_E(y)
                         \quad\text{on each original flag}.
\]
On the original spaces retain just the interval endpoints in each flag. Their layers are exactly the subquotients in this sum. Control is available at the required radius $X^{10000}(\ell(z)+1)\Le B$ by restriction. A second application with input $z$ proves the simultaneous result. Neither application uses weights.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{The extremal group}\label{part:comparison}
\chapter{Relative size and natural dimension}\label{ch:comparison}
We now choose the group and generating set to which we will apply the preceding results. A maximal displacement constant on its own would give little information about the displacement of a simple section. We weight it by two quantities, the natural dimension and the relative log size of the generating set. The first gives a saving when the dimension falls. The second bounds the growth of displacement balls in the maximizing group.

For a subgroup of the maximizing group we will retain the action on certain simple factors of its radical quotient. We first show what can be lost by retaining only this action. We then identify a perfect subgroup on which short words act through the retained factors.

\section{The weight and the choice of a pair}\label{sec:pp-25-1}
Fix a bound $Z$ on the log order of the groups in the comparison. The estimates for short words, local models and large factors will use a larger parameter $X$. In the proof of Theorem~\ref{thm:uniform} we will distinguish this internal parameter from the bound $\lceil\log|G|\rceil$ in the theorem.

\begin{definition}\label{def:25-1-scales}
Let the integer bound $Z$ tend to infinity. We also write $Z_b$ for this bound when $Z$ denotes a generating set or a matrix. Put
\begin{equation}\label{eq:25-scale}
 \begin{gathered}
 B_0=\log Z,\qquad \ell=1+\log(1+B_0),\qquad
 X=\lceil\exp(B_0\ell)\rceil,\qquad K=\log X,\qquad \lambda=\log K,\\
 v=K^{.4999},\qquad a=K^{.20},\qquad
 L_-=K^{.50025},\qquad L=K^{.5004},\qquad
 e(c)=\lceil\exp(K^c)\rceil.
 \end{gathered}
\end{equation}
Only simple groups of log order at most $Z$ enter the maximization. Take the size parameter in Definition~\ref{def:61-large} to be $X$. The fixed constants and lengths for the rank tests are
\begin{equation}\label{eq:iteration-scales}
 \begin{gathered}
 t=10^{-6},\quad J_*=\lceil24/t\rceil,\quad
 \kappa=K^{-.3t},\quad \sigma=K^{-.4t},\\
 M=e(.49),\quad L'=\lfloor M^{3/2}\rfloor,\quad
 \mathcal M=M^2,\quad U=M^{50000},\qquad
 T=e(.499),\quad R=e(.52).
 \end{gathered}
\end{equation}
Use integer parts for word lengths unless a rounding is specified. The letter $T$ denoting a simple section is local to the corresponding statement. Let $F=100$.
\end{definition}

\begin{definition}\label{def:25-1-weight}
Take the section exponent $C_{\mathrm{soc}}$ in Lemma~\ref{lem:61-small}. Use $Q=X^{C_0}$ with $C_0\Ge C_{\mathrm{soc}}$ a sufficiently large fixed integer. Write $C_L$ for the exponent in Lemma~\ref{lem:74-large-window} at error $X^{-1000}$. Fix
\begin{equation}\label{eq:25-loss}
 R_0>10^6(J_*+1)(F+C_0+C_L+10^5),\qquad
 \mathscr R=2R_0.
\end{equation}
First fix the accuracies and powers of $X$ needed for models based on $C_{\mathrm{soc}}$. Choose $C_0$ to dominate those powers, then choose $R_0$. All these choices precede the extremum and are independent of $Z$.\ The required lower bound on $C_0$ for the orbit model is specified in Chapter~\ref{ch:selection}.

Call $(T,J)$ \emph{eligible} if $T$ is large at $X$, $b=h(T)=\log|T|\Le Z$ and $J$ is a symmetric generating set containing $1$. Write $n_T$ for the natural dimension of $T$, use $D_J=D_0(J)$ as in \eqref{eq:word-data} and put $s=h(J)$. Define
\begin{equation}\label{eq:25-weight}
 \Phi(T,s)=100\mathscr R K v\bigl(1+\log(1+\log n_T)\bigr)
                        +\frac K L\log\frac b{s}.
\end{equation}
A nonabelian group cannot be generated by a single element, so $1\Le\log 3\Le s\Le b$. The classical order formulas \citep[Chapters 1 and 3]{Wilson} give $n_T\ll\sqrt b$, hence $n_T\Le Z$ eventually. Therefore
\begin{equation}\label{eq:25-weight-size}
 \begin{aligned}
   K&=B_0\ell+o(1),\qquad
   \log Z=o(K/\sqrt\ell),\\
   100\mathscr R Kv&\Le\Phi(T,s)
       \ll Kv\ell+K^2/L\ll B_0^{3/2}.
 \end{aligned}
\end{equation}
Indeed $Kv\ell=K^{1.4999}\ell$ and $K^2/L=K^{1.4996}$. Both are $o(B_0^{3/2})$ since $\ell=O(\log B_0)$. The constants in this estimate are absolute.
\end{definition}

\leavevmode\phantomsection\label{hyp:25-1-extremal}%
Suppose for arbitrarily large $Z$ some eligible pair satisfies $D_J>\exp\Phi(T,h(J))$. For each such $Z$ maximize
\[
 D_J\exp(-\Phi(T,h(J))),
\]
over all eligible pairs, including those for which the last inequality fails. The maximum exists since there are finitely many pairs up to isomorphism. For a maximizing group $P$ and generating set $S$ write
\begin{equation}\label{eq:25-extremal}
 \begin{gathered}
 B=h(P),\quad n=n_P,\quad h=h(S),\quad k=\log h,\qquad
 u=a+\frac{\log n}v,\\
 D=D_S,\quad D_*=DX^{-R_0},\quad D_1=DX^{-10\mathscr R},\qquad
 \rho_j=nK^{-.1tj}\quad (0\Le j\Le J_*).
 \end{gathered}
\end{equation}
In the real regular representation on the orthogonal complement of the constants choose a minimizing unit vector $w$ for $D_S^{-1}$. Write $\ell_P$ for displacement at $Dw$ as in Definition~\ref{def:12-displacement}. Put $V_r=\{g:\ell_P(g)\Le r\}$ and $H(r)=h(V_r)$. We use this one displacement even when generators and subgroups change. All ensuing asymptotic statements about the extremum are uniform along this sequence.

\begin{definition}\label{def:25-1-selected}
For $H\Le P$ let $q_H:H\to H/\operatorname{Rad}H$ denote the quotient by the soluble radical. When $\log n>20a$, select every large simple factor $T_i$ of the socle of $H/\operatorname{Rad}H$ with natural dimension $n_i\Ge ne^{-u}$. Write $I(H)$ for the index set. This choice is invariant under conjugation by $H$. Indeed, by Lemma~\ref{lem:12-1-section} applied in both directions the natural dimension of a large group is independent of its classical presentation.
\end{definition}

\begin{lemma}\label{lem:25-1-size}
For the extremal pair,
\[
 k\Le B_0=o(K),\qquad \log D>100\mathscr R Kv,\qquad
 u=O(K^{.5001})=o(L_-).
\]
All $DX^{-c}$ with $c$ fixed dominate every fixed power of $X$. Every large simple section $T$ of $P$ has the defining characteristic of $P$ and $n_T\Le n$. In the selection range $u<(\log n)/10$ and
\[
 h(T_i)\gg e^{36a},\qquad n_i^2/n\to\infty,\qquad
 \sum_{i\in I(H)} n_i\Le n,\qquad |I(H)|\Le e^u.
\]
For $H\Le P$ let $\widehat H$ be its full inverse image in the natural cover. Take the preimage of the selected product under $\widehat H\to H/\operatorname{Rad}H$ and extend scalars to an algebraic closure of the defining field. On restriction to the stable derived group of this preimage, each nontrivial composition factor of the natural module is projectively a natural module for one selected factor, up to duality and field twists.
\end{lemma}
\begin{proof}
The numerical inequalities follow from \eqref{eq:25-scale}, \eqref{eq:25-weight-size} and \eqref{eq:25-extremal}, $h\Le B\Le Z$ and $n\Le Z$. Apply Lemma~\ref{lem:12-1-section} to the natural projective action. In the selection range $a<(\log n)/20$ and $1/v=o(1)$, so $n_i\Ge n^{.9}$. Use the classical order bound $h(T_i)\gg n_i^2$.

The stable derived group in the statement maps onto the selected product with soluble kernel. By Lemma~\ref{lem:121-scalar-kernel}, the kernel acts by scalars on each composition factor and the simple groups in the product act through tensor factors. By Lemma~\ref{lem:121-projective-degree} any nontrivial tensor factor for $T_i$ has dimension at least $n_i$. For large $Z$ we have $n_i n_j>100n$ for every pair of selected indices, including $i=j$. Thus at most one tensor factor is nontrivial on any given constituent, and $n<n_i^2/100$ forces it to be of the indicated type.

Each $T_i$ must occur on some constituent. Otherwise the perfect residual of its full preimage acts by scalars on every constituent, hence trivially by perfectness. It would be unitriangular while mapping onto $T_i$. Count one constituent per $T_i$ to obtain both sum and count bounds.
\end{proof}

\begin{lemma}\label{lem:25-1-comparison}
Let $T$ be any large simple section of $P$, including $P$. Use $b=h(T)$ and $s=h(J)$ for a symmetric generating set $J$ of $T$ containing $1$.
\begin{enumerate}
\item The displacement constants satisfy
\begin{equation}\label{eq:25-comparison}
 \frac{\log(D_J/D)}K
  \Le -100\mathscr R\,\frac{v\log(n/n_T)}{1+\log n}
               +\frac{\log(h/B)-\log(s/b)}L.
\end{equation}
\item If $s/b\Ge(h/B)e^{-L}$, either of the following conditions gives $\Delta(T,J)\Le D_1$.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item $n_T<ne^{-u}$.
\item $\log n\Le20a$ and $n_T\Le(1-2^{-32})n$.
\end{itemize}
\item If $D_J\Ge DX^{-c}$, $c\Ge0$, the displacement balls $V'_r$ associated to $J$ satisfy
\begin{equation}\label{eq:25-growth}
 \log h(V'_r)\Le k-\log(B/b)+L(c+\log r/K) \qquad(r\Ge1).
\end{equation}
In particular $V_1=S$ and $H(r)\Le h r^{L/K}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The change in weight.} The pair $(T,J)$ is eligible since $b\Le B\Le Z$. By maximality $\log(D_J/D)\Le\Phi(T,s)-\Phi(P,h)$. In \eqref{eq:25-weight} bound the difference of $\log(1+y)$ at $y=\log n_T$ and $y=\log n$ by its tangent at the second argument.

\noindent\textup{(2)}\enspace \emph{Dimension saving.} The last term of part~1 is at most one. In the first case $vu=va+\log n\Ge 1+\log n$. In the second, $v/(1+20a)\to\infty$ and $\log(n/n_T)$ is bounded below by a positive constant. In both cases the right side is at most $-10\mathscr R-3$. Now use $\Delta(T,J)\Le200X D_J$ from \eqref{eq:diameter-comparison}.

\noindent\textup{(3)}\enspace \emph{Test the ball.} It contains $J$. Testing with the same minimizing unit vector gives $D_{V'_r}\Ge D_J/r$. Apply \eqref{eq:25-comparison} to $V'_r$, dropping the nonpositive dimension term by Lemma~\ref{lem:25-1-size}. For $P,S$ take $c=0$. Since $S\subseteq V_1$ and $H(1)\Le h$, the two sets coincide.
\end{proof}

\section{Actions and local models}\label{sec:pp-25-2}
We use the same displacement on every subgroup of $P$. The representation used to define it stays fixed, but we can choose different local models on smaller balls. In particular we can improve the dimension bound for a model required only on a ball of polynomial radius.

\begin{definition}\label{def:25-2-action}
Suppose $\log n>20a$. For $\Gamma\Le P$ let $A_0(\Gamma)$ be the product of the selected factors of the socle of $q_\Gamma\Gamma$, regarded as a subgroup by putting all other coordinates equal to one. Use the full conjugation action
\[
 \alpha_\Gamma:\Gamma\longrightarrow\operatorname{Aut}(A_0(\Gamma)).
\]
Its image contains the inner automorphism group and may permute isomorphic factors. We abbreviate $\alpha_\Gamma$ to $\alpha$ and $A_0(\Gamma)$ to $A_0$. For a symmetric generating set $Y\subseteq V_{X^{F+20}}$ of $\Gamma$ containing $1$ put
\[
 A=\alpha\Gamma,\qquad \Sigma=\alpha Y,\qquad f=h(\Sigma).
\]
We call $(\Gamma,Y)$ with this action a \emph{current action}. We call $P$ the parent group. For this group we always allow $\Gamma=P$, $\alpha_P$ the identity after identifying $P$ with its inner group, also when $\log n\Le20a$.
\end{definition}

\begin{definition}\label{def:25-2-separated}
A \emph{separated model} at $X$ is a local unitary model of dimension $d\Le X^3$, error at most $X^{-1000}$, operator distance at least $10^{-5}$ from the identity and absolute trace gap $\gamma=10^{-36}/4$ at every nonidentity element.
\end{definition}

\begin{lemma}\label{lem:25-2-windows}
There is a separated model on $V_{DX^{-C_L}}$. For any fixed $b>0$ and any fixed accuracy exponent $c\Ge1000$, a separated model on $V_{X^b}$ can be taken of error at most $X^{-c}$ with $\log(2d)\Le k+O_{b,c}(L)$. Moreover,
\begin{equation}\label{eq:25-support}
 p(x)\Ge nK^{-1.01}\qquad
   (1\ne x\in V_{DX^{-7\mathscr R}}).
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:74-large-window} to $A_s=V_s$ and $J=S$. The first radius is the endpoint in that lemma. At any fixed power the radius condition follows from Lemma~\ref{lem:25-1-size}. The dimension bound there uses $H(X^{b+c'})$ for some fixed $c'$ depending only on $c$. By \eqref{eq:25-growth} applied in $P$ with $c=0$ this is at most $h\exp((b+c')L)$.

For the last assertion use the temporary symmetric generating set $V_{DX^{-7\mathscr R}}$, which contains $S$. Its $X^{4000}$-th power is contained in $V_{DX^{-C_L}}$ by \eqref{eq:25-loss}. The restricted model therefore satisfies the hypotheses of Section~\ref{hyp:112-window} in the word metric of this generating set. Apply Corollary~\ref{cor:112-long-support} with radius parameter one.
\end{proof}

\section{The cost of recording the other factors}\label{sec:pp-25-3}
The action on the selected factors may have a large kernel modulo the soluble radical. We estimate the number of images of short words in any one fiber. The key point is that an element invisible on the selected factors can be tested on factors where the change in dimension already gives a diameter saving.

\begin{definition}\label{def:25-3-cost}
Set
\[
 h_\flat=h e^{-L},\qquad E=K^3+K h_\flat.
\]
Whenever $k>K^{.524}$ and $f\Ge h e^{-4L_-}$ we have $E=o(f K^{-c})$ for every fixed $c$. Indeed $K^3/f\Le K^3\exp(4L_--k)$ and $K h_\flat/f\Le K\exp(4L_--L)$.
\end{definition}

\begin{lemma}\label{lem:25-3-record}
Let $H\Le P$ have a symmetric generating set $Y'\subseteq V_{X^{F+20}}$ containing $1$. Use the socle coordinates of Section~\ref{def:63-coordinates} at $Q$, writing $U_i,S_i,h_i$ for the factors, conditional inner generating sets and their log sizes. Let $q_H$ denote the quotient by the soluble radical. For any nonempty $W\subseteq (Y')^{\lfloor Q^{1/5}\rfloor}$ either
\[
 \log|q_H W|\ll E,
\]
or there is a word $x$ of $Y'$-length at most $Q^{1/4}$ with $q_H(x)$ in the socle satisfying all the following conditions.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item Its support omits each source factor on which the elements of $W$ induce the same isomorphism to the same destination.
\item Every large factor in its support has $h_i/\log|U_i|\Ge h_\flat/B$.
\item Some large factor in its support has $\Delta(U_i,S_i)>D_*$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $M'$ be the union of orbits of small factors visible as in Section~\ref{def:63-coordinates}. Their product has lifts over the radical of length at most $Q$ in $Y'$ by Lemma~\ref{lem:63-visible}. Use Lemma~\ref{lem:25-2-windows} up to radius $X^{F+320}Q$ and apply Lemma~\ref{lem:84-visible-size} with $s=X^{F+20}Q$. The permutation on $M'$ and full isomorphisms there have log cost
\[
 O((k+L)^2\log(2+k+L)).
\]
Indeed for fixed destinations the choices per source are at most $|U_i||\operatorname{Out}U_i|$, with $|\operatorname{Out}U_i|\ll\log |U_i|$ by Kohl's bound \citep[Theorem~1]{Kohl}.

For each large factor violating the density condition, record the destination and the isomorphism up to inner automorphisms. There are at most $X$ factors. Since $\log|U_i|\Le X$, the same bound on outer automorphisms gives log cost $O(K)$ per source. Within such a class, left differences have length at most $2Q^{1/5}$ and act by elements of $S_i$. Thus $h_i$ more in log cost suffices. By Section~\ref{def:63-coordinates} we have $h_i\Ge K$. The total cost for these sources is $O(h_\flat)$ because $\sum_i\log|U_i|\Le B$.

If the first conclusion fails with the constant just obtained, choose $w_1,w_2\in W$ with equal records and distinct radical images. Then $z=w_1^{-1}w_2$ centralizes in the quotient all recorded sources and every source with common action. The socle has trivial centralizer there by Section~\ref{def:63-socle}. For some $y$ in the generating set of Lemma~\ref{lem:63-base} the word $x=[z,y]$ has nontrivial image in the socle. The image is trivial on all the indicated factors, and its length bound follows from $4Q^{1/5}+2Q^{1/10}\Le Q^{1/4}$. If its support were entirely small, every coordinate in the support would have belonged to $M'$.

The small factors have diameter at most $Q^{1/100}<D_1$ by Lemmas~\ref{lem:61-small} and~\ref{lem:25-1-size}. If every large factor in the support has diameter at most $D_*$ in its conditional letters, Lemma~\ref{lem:63-isolate} gives lifts of every element of one such factor, over a soluble kernel, in $V_s$ with $s=X^{F+20}Q^2 D_*$. Since $sX^{300}\Le DX^{-C_L}$, Lemma~\ref{lem:25-2-windows} and Proposition~\ref{prop:46-simple-section} contradict largeness.
\end{proof}

\begin{corollary}\label{cor:25-3-fibers}
For any current action with $\log n>20a$ and any nonempty $W\subseteq Y^{\lfloor Q^{1/5}\rfloor}$,
\[
 h(q_\Gamma W)\Le h(\alpha_\Gamma W)+O(E).
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:25-3-record} to each fiber of $\alpha_\Gamma$ on $W$. The second alternative would require a large unselected factor of relative density at least $h_\flat/B$ with diameter above $D_*$. By Lemma~\ref{lem:25-1-comparison} its diameter is at most $D_1<D_*$. Sum the resulting bounds on the number of radical images over the fibers and take logarithms.
\end{proof}

\section{Selection under restriction}\label{sec:pp-25-4}
Before restricting to a subgroup, we check that selection respects inclusion. This is a statement about all finite groups of bounded log order. The two groups must use the same dimension threshold.

\leavevmode\phantomsection\label{def:25-4-parts}%
Fix a real dimension threshold $\nu\Ge1$ for all groups of log order at most $X$. Select the large factors of natural dimension at least $\nu$ in the socle of $q_HH=H/\operatorname{Rad}H$. Let $A_0(H)$ be their product, with identity elsewhere, and $\alpha_H$ the full conjugation action on it. The selection is invariant by Lemma~\ref{lem:12-1-section}. Put
\[
 U_H=q_H^{-1}(A_0(H)),\qquad J_H=U_H^{(\infty)}.
\]
The stable derived subgroup $U^{(\infty)}$ is the eventual value of the derived series and contains every perfect subgroup of $U$. With $\nu=1$ write $A^+(H),\alpha_H^+,U^+(H),P^+(H)$ for the same four objects.

\begin{lemma}\label{lem:25-4-nesting}
For $H'\Le H$ the following assertions hold.
\begin{enumerate}
\item $J_H$ is normal in $H$ and perfect, maps onto $A_0(H)$ and has soluble kernel. Moreover $J_{H'}\Le J_H$.
\item Neither $H/U_H$ nor $\ker\alpha_H$ has a large simple section of dimension at least $\nu$. In particular $H'\cap\ker\alpha_H\Le\ker\alpha_{H'}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The selected product is normal modulo the radical, so $U_H$ is normal in $H$. By perfectness all derived groups surject onto it. Any nontrivial image of $J_{H'}$ is perfect, so factoring out the image of the soluble kernel leaves a nontrivial quotient of $A_0(H')$. Thus it has a selected factor of $H'$ as a section.

For both $H/U_H$ and $\ker\alpha_H$, all possible nonabelian simple sections come from a permutation group of degree at most $X$ or from an unselected socle factor. Indeed modulo the radical $H$ acts faithfully on its socle. Remove the permutations, then the outer actions, which are soluble \citep[Proposition~1.18]{NikolovSegal}. In the product of inner automorphism groups the selected factors have been divided out for $H/U_H$ and are trivial for $\ker\alpha_H$. For a simple section, intersection of its source with a normal subgroup either surjects or lies in the kernel, justifying this passage through the series.

A large section has log order above $C_*(\log X)^2$. This excludes all factors below the order cutoff. It also excludes sections of permutation groups and alternating factors of degree $O(X)$, by Lemmas~\ref{lem:46-permutation-quotient} and~\ref{lem:13-degree}. Every remaining classical factor outside the selection has natural dimension below $\nu$ or below the absolute dimension cutoff. Apply Lemma~\ref{lem:12-1-section} to exclude any selected section.

The exceptional groups are sections of matrix groups of bounded degree \citep[Chapter~4]{Wilson}. A linear group of degree $b$ embeds in the projective group of degree $b+1$ by $g\mapsto[\operatorname{diag}(g,1)]$. The cutoff in Definition~\ref{def:61-large} exceeds these degrees. A section of a section is a section, so Lemma~\ref{lem:12-1-section} applies here too. Thus $J_{H'}\Le U_H$, giving $J_{H'}\Le J_H$ by perfectness.

The same argument proves both exclusions in the statement. The image of $H'\cap\ker\alpha_H$ in the action of $H'$ is normal. If nontrivial it has a nontrivial commutator with $A_0(H')$, since the centralizer of the group of inner automorphisms of a centerless group in its automorphism group is trivial. Its intersection with $A_0(H')$ then contains a whole factor, contradicting the exclusion just proved.
\end{proof}

\section{A perfect subgroup generated from short words}\label{sec:pp-25-5}
The perfect group $J_H$ may contain elements of large displacement. We start instead with its intersection with a single ball of the parent group. Using the same ball for every $H$ will preserve the inclusions just proved.

\leavevmode\phantomsection\label{def:25-5-perfect}%
For $\log n>20a$ apply Section~\ref{def:25-4-parts} with the single threshold $\nu=ne^{-u}$ from Definition~\ref{def:25-1-selected}. Put
\[
 \begin{gathered}
 r_\circ=D_1 X^{F+C_0+50},\qquad
 H_0=\langle x^g:x\in J_H\cap V_{r_\circ},\ g\in H\rangle,\qquad
 P_H=H_0^{(\infty)} \quad(H\Le P).
 \end{gathered}
\]
Put $I_*(H)=\{i\in I(H):q_H(P_H)\text{ projects nontrivially to }T_i\}$. In the fixed natural central cover of $P$ write $\widehat H$ for the full preimage and $\widehat P_H$ for the stable derived subgroup of the preimage of $P_H$. A parent length on $\widehat H$ is the displacement $\ell_P$ of its image. A word length in generators of $H$ is also taken on its image. In particular it vanishes on the central kernel.

\begin{lemma}\label{lem:25-5-normal}
The group $P_H$ is perfect, normal in $H$, contained in $J_H$ and maps onto the product of the factors in $I_*(H)$ with soluble kernel. The same holds for $\widehat P_H$ over this product, with normality in $\widehat H$. Both constructions respect inclusions of groups.

If $H$ has generators in $V_{X^{F+20}}$, then $P_H$ has generators in $V_{r_\circ X^{40}}$. Also, if $H'\Le H$ and $x\in P_{H'}$ with $q_{H'}(x)\ne1$, then $q_H(x)\ne1$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:25-4-nesting} and normality of $H_0$ in $H$. A normal subgroup of a product of nonabelian simple groups is a subproduct by Lemma~\ref{lem:41-coordinate-kernels}. Passing to the stable derived group preserves that product image. The preimage in the natural cover adds a central kernel, and its stable derived subgroup still surjects onto $P_H$. All operations are monotone, using the same $V_{r_\circ}$ and Lemma~\ref{lem:25-4-nesting} at the first step.

For the generator assertion, conjugate by words of length at most $\lceil2X\rceil$ by Lemma~\ref{lem:11-normal-generation}, obtaining generators in $V_{2r_\circ}$. The quotient $H_0/P_H$ is soluble of log order at most $X$. Thus $P_H=H_0^{(\lceil4\log_2 X\rceil)}$ and Lemma~\ref{lem:41-derived-words} gives the length bound. Finally $H'\cap\operatorname{Rad}H$ is a soluble normal subgroup of $H'$ and is contained in $\operatorname{Rad}H'$.
\end{proof}

\begin{lemma}\label{lem:25-5-kernel}
Let $H$ have generators in $V_{X^{F+20}}$. For $z\in H\cap V_{DX^{-7\mathscr R}}$ the following are equivalent.
\begin{enumerate}
\item $z$ induces the identity on $q_H(P_H)$.
\item $z$ centralizes $P_H$.
\item Every lift of $z$ centralizes $\widehat P_H$.
\end{enumerate}
In particular the implications from part~1 hold if $\alpha_H(z)=1$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{From the quotient to the group.} Take $r=10DX^{-7\mathscr R}$. Both $H$ and $P_H$ have generators in $V_r$ by Lemma~\ref{lem:25-5-normal}. Their log orders are at most $X$ and the simple factors occurring in the image of $P_H$ are large by Lemma~\ref{lem:25-1-size}. The model from Lemma~\ref{lem:25-2-windows} covers $V_{rQX^{300}}$ since $rQX^{300}\Le DX^{-C_L}$. Apply Proposition~\ref{prop:21-7-centralize} with the soluble normal subgroup $\operatorname{Rad}H$. Thus all members of this radical in $V_r$ centralize $P_H$.

Under the first condition the commutators $[a,z]$ with the indicated short generators $a$ of $P_H$ lie in $\operatorname{Rad}H\cap V_r$, and in $P_H$ by normality. They are central in $P_H$. The identity $[a b,z]=a[b,z]a^{-1}[a,z]$ makes $a\mapsto[a,z]$ a homomorphism on $P_H$ into its center. It vanishes by perfectness. This gives the second condition.

\noindent\textup{(2)}\enspace \emph{From the group to the cover.} Now every lift of $z$ commutes with $\widehat P_H$ modulo the central kernel of the cover. The commutator with this lift defines a homomorphism from $\widehat P_H$ to that kernel. It is trivial by perfectness.

\noindent\textup{(3)}\enspace \emph{Projection.} Surjectivity in Lemma~\ref{lem:25-5-normal} shows that part~3 gives part~1.
\end{proof}

\begin{lemma}\label{lem:25-5-accounted}
Let $H\Le P$ have symmetric generators $Y'\subseteq V_{X^{F+20}}$ containing $1$. If all members of nonempty $W\subseteq(Y')^{\lfloor Q^{1/5}\rfloor}$ act identically on $q_H(P_H)$, including the factor permutation, then $\log|q_H W|\ll E$.

More generally, whenever the second alternative of Lemma~\ref{lem:25-3-record} holds for $(H,Y',W)$, each selected factor in the resulting support belongs to $I_*(H)$. At every such factor there is an element of $P_H$ with nonidentity projection and $Y'$-length at most $D_1 X^{C_0+60}$.
\end{lemma}
\begin{proof}
The support in the second alternative contains a selected factor. Indeed all its large factors have relative density at least $h_\flat/B$, so its large unselected factors have conditional diameter at most $D_1$ by Lemmas~\ref{lem:25-1-size} and~\ref{lem:25-1-comparison}, and the small factors have smaller diameter by Lemma~\ref{lem:61-small}. Keep any selected factor $i$ in the support. By Lemma~\ref{lem:63-remove}, removing the unselected ones gives $y\in U_H$ of $Y'$-length at most $D_1 X^{C_0+4}$, still nontrivial at $i$.

If a normal subgroup $N\triangleleft H$ lies in $U_H$ and has a nontrivial projection to $i$, then its image contains $T_i$ and the image of $N^{(\infty)}$ contains $T_i$ as well. This follows from normality in the socle and perfectness.

Use this with $N$ the normal closure of $y$. Take conjugates of length at most $\lceil2X\rceil$ in the conjugating letters, and apply Lemma~\ref{lem:41-derived-words} at $\lceil4\log_2 X\rceil$ as in Lemma~\ref{lem:25-5-normal}. The resulting generators of $N^{(\infty)}\Le J_H$ have $Y'$-length at most $D_1 X^{C_0+16}$. One of them projects nontrivially to $i$. Its parent length is at most $D_1 X^{C_0+16+F+20}\Le r_\circ$.

The normal closure of that generator is contained in $H_0$. Repeat the same argument to reach $P_H$, adding at most a factor $X^{12}$ to the length. This proves the more general assertion. With the common action hypothesis the support must omit $I_*(H)$ by Lemma~\ref{lem:25-3-record}, a contradiction.
\end{proof}

\begin{corollary}\label{cor:25-5-terminal}
For a current action with $k>K^{.524}$, $f\Ge h e^{-4L_-}$ and $\log n>20a$, there is an $x\in P_\Gamma$ with $q_\Gamma(x)\ne1$ and $|x|_Y\Le D_1 X^{C_0+60}$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:25-3-record} with $Y'=W=Y$. Since $\alpha_\Gamma$ factors through $q_\Gamma$, we have $h(q_\Gamma W)\Ge f$ and $E=o(f)$ by Definition~\ref{def:25-3-cost}. Apply Lemma~\ref{lem:25-5-accounted} to its second alternative.
\end{proof}

\begin{corollary}\label{cor:25-5-commute}
Let $x\in\Gamma$, $H\Le\Gamma$. If $[x,H]\subseteq C_\Gamma(P_\Gamma)$, conjugation by any lift of $x$ commutes with the action of $\widehat H$ on $\widehat P_\Gamma$, and that lift centralizes $\widehat P_H$. Suppose $\Gamma$ has generators in $V_{X^{F+20}}$, as it does for a current action. It then suffices that $x$ and generators $Z$ of $H$ have parent length at most $D X^{-7\mathscr R}/4$ and $[\alpha_\Gamma(x),\alpha_\Gamma(Z)]=1$.
\end{corollary}
\begin{proof}
The action of $\Gamma$ on $P_\Gamma$ lifts to the action on $\widehat P_\Gamma$ with the same kernel by perfectness, as in Lemma~\ref{lem:25-5-kernel}. For $a\in P_H\Le P_\Gamma$ the commutator $[x,a]$ is in $P_\Gamma\cap C_\Gamma(P_\Gamma)$, so again it vanishes by perfectness of $P_H$. Lift once more to the central cover. The sufficient condition follows by applying Lemma~\ref{lem:25-5-kernel} to the individual commutators and then taking the generated group in the quotient by $C_\Gamma(P_\Gamma)$.
\end{proof}

\section{Tests on the selected factors}\label{sec:pp-25-6}
Continue to assume $\log n>20a$. We can now bound the number of tests needed to check commutation with all conjugates of a short element in the action on the factors indexed by $I_*(H)$. This will also let us recognize elements acting trivially by testing only a short list of conjugates in a subgroup.

\leavevmode\phantomsection\label{def:25-6-tests}%
For $H\Le P$ generated in $V_{X^{F+20}}$, let
\[
 \beta_H:H\longrightarrow \operatorname{Aut}(q_H(P_H)),
\]
be the conjugation action. Its image contains the inner group. Write $a_*=DX^{-7\mathscr R}/10$ and $m_*=\lceil 10^6\gamma^{-2}K\rceil$.

\begin{lemma}\label{lem:25-6-chain}
For tests and candidates lifting to $H\cap V_{a_*}$, a chain of intersections with centralizers in $\beta_H(H)$ has fewer than $m_*$ strict drops. Suppose $A=A^{-1}\subseteq H$ contains $1$ and lies in $V_{X^{F+20}}$, and $x\in H\cap V_{a_*/2}$. One can choose fewer than $m_*$ conjugates $x^{g_j}$, $g_j\in A^{m_*}$, with the following property. If $b\in H\cap V_{a_*/2}$ commutes in this action with them all, then $b$ commutes in the action with $x^g$ for all $g\in\langle A\rangle$.
\end{lemma}
\begin{proof}
For two lifts of length at most $a_*$ the commutator has length at most $4a_*$. Thus commuting in this action is equivalent by Lemma~\ref{lem:25-5-kernel} to commuting modulo $C_H(P_H)$. By Lemma~\ref{lem:25-5-normal} the group $P_H$ is generated in $V_{a_*}$. The model in Lemma~\ref{lem:25-2-windows} covers $V_{a_*X^2}$, so Lemma~\ref{lem:21-1-quotient-chain} gives the bound, using lifts of each test and each removed candidate.

Apply Lemma~\ref{lem:7-3-orbit-tests} in $\beta_H(H)$ to the images of $A$ as alphabet, $\{x\}$ as initial tests and $H\cap V_{a_*}$ as candidates. Take $m=m_*$ and $L=\lceil2X\rceil$. By Lemma~\ref{lem:25-1-size}, both $x^{A^{m_*}}$ and $b^{A^L}$ lie in $V_{a_*}$, since $2(m_*+L)X^{F+20}<a_*/2$. The image group has log order at most $X$. Lifting the list of tests proves the claim.
\end{proof}

\Needspace{26\baselineskip}
\begin{lemma}\label{lem:25-6-triple}
For a current action $(\Gamma,Y)$ let $x\in P_\Gamma$ satisfy $q_\Gamma(x)\ne1$ and $\ell_P(x)\Le D X^{-8\mathscr R}$. There are $d\in Y$, $g_1,g_2\in Y^{\lceil K^2\rceil}$ such that
\[
 u=[d,x],\qquad z=[[u,u^{g_1}],u^{g_2}]
  \quad\text{satisfy}\quad q_\Gamma(z)\ne1.
\]
There is also $a=x^g$ with $g\in Y^{\lceil2X\rceil}$ such that $q_\Gamma([a,z])\ne1$. All the displayed commutators lie in $P_\Gamma$.
\end{lemma}
\begin{proof}
The image of $x$ acts nontrivially on the centerless product $q_\Gamma(P_\Gamma)$. Some generator $d$ fails to centralize it there, since the action contains the inner group. In particular $q_\Gamma(u)\ne1$. The subgroup generated by the conjugates of $q_\Gamma(u)$ contains each simple coordinate on which it is nontrivial. Thus $u$ cannot commute in the action with all its conjugates.

By Lemma~\ref{lem:25-6-chain} some $g_1$ of $Y$-length at most $m_*\Le K^2$ gives $q_\Gamma([u,u^{g_1}])\ne1$. The new element is in the same normal closure in the product, which has trivial center. Apply the same argument with this new candidate and the same test $u$ to choose $g_2$. The parent lengths in both tests are at most $100(DX^{-8\mathscr R}+X^{F+20}(K^2+1))<a_*/2$.

Finally $z$ lies in the normal closure of $x$ in $\Gamma$. Its image lies in a nontrivial subproduct and cannot centralize it. Apply Lemma~\ref{lem:11-normal-generation} to choose $a$. Membership in $P_\Gamma$ follows throughout from normality.
\end{proof}

\begin{lemma}\label{lem:25-6-radical}
Suppose $H=\langle A\rangle$, $1\in A=A^{-1}\subseteq V_{X^{F+20}}$. Let $J\Le H$ and $z\in A^2\cap\operatorname{Rad}J$ satisfy $z^g\in J$ for every $g\in A^{\lceil K^9\rceil}$. Then $\beta_H(z)=1$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:7-3-radical-test} with $\beta=\beta_H$ and $m=m_*$. Indeed $A^{X^{12}}\subseteq V_{a_*/2}$ by Lemma~\ref{lem:25-1-size}. If $w\in A^{X^{12}}$ commutes in the action with all $w^a$ for $a\in A^{m_*}$, then Lemma~\ref{lem:25-6-chain} gives commutation with the full orbit. Thus the image of $w$ generates an abelian normal subgroup under conjugation.

By Lemma~\ref{lem:25-5-normal} the inner group of $q_H(P_H)$ is a product of nonabelian simple groups. The abelian normal subgroup intersects this product trivially, so centralizes it. An automorphism of a centerless group commuting with all inner automorphisms fixes every element. This proves the required commutator criterion.
\end{proof}
\chapter{Displacement in a quotient}\label{ch:volume}
The descent will change both the subgroup and the soluble kernel. We need to compare two lengths under these changes. To combine ranks on a flag we use a fixed multiple of the displacement in $P$. To count elements modulo a soluble kernel we use a displacement on the quotient, constructed so that each point of a small quotient ball has a short representative in $P$.

We also need tests for centralizers before we know which large factors to select. In the last section we obtain them for an arbitrary group with a local model on a sufficiently large word ball.

\section{Applying the flag bound in the cover}\label{sec:pp-25-7}
We first apply the flag estimate to the perfect subgroup of Section~\ref{sec:pp-25-5}. The generating elements needed there must preserve each factor. For this purpose we use short lifts of generators of the socle, even if the subgroup itself permutes the factors.

\begin{definition}\label{def:25-7-length}
For any lift $\widehat x$ of $x$ to the natural cover set
\[
 D_{\mathrm{wr}}=X^{F+C_0},\qquad \lambda_{\mathrm{ret}}(\widehat x)=\ell_P(x)/D_{\mathrm{wr}}.
\]
This is a symmetric subadditive length, independent of the level and the subgroup. We also write $\lambda_{\mathrm{ret}}(x)$ for the same number.
\end{definition}

\begin{lemma}\label{lem:25-7-return}
Let $\log n>20a$ and let $(\Gamma,Y)$ be a current action. Take $\widehat x\in\widehat P_\Gamma$ with $q_\Gamma(x)\ne1$ and $\ell_P(x)\Le DX^{-7.5\mathscr R}$. Consider any finite family of linear $\widehat\Gamma$-modules $E$ in the characteristic of $P$ of dimensions at most $X^2$, with invariant flags of lengths at most $K^{2/3}$. There exists $\widehat z\in\widehat P_\Gamma$ satisfying
\begin{equation}\label{eq:26-return}
 \begin{gathered}
 q_\Gamma(z)\ne1,\qquad 1+\lambda_{\mathrm{ret}}(\widehat z)
     \Le X^{20000}(1+\lambda_{\mathrm{ret}}(\widehat x)),\\
 \operatorname{rank}_E(\widehat z-I)\Le
          144^2\sum_{M}\operatorname{rank}_M(\widehat x-I)
                            \quad\text{for every }E,
 \end{gathered}
\end{equation}
where the sum runs over the layers of the flag on $E$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:whole-flag-return} of Proposition~\ref{prop:24-7-whole-flag} to $\widehat P_\Gamma\triangleleft\widehat\Gamma$ with length $\lambda_{\mathrm{ret}}$. Use the covering map $\tau:\widehat P_\Gamma\to P_\Gamma$, $\pi=q_\Gamma\circ\tau$ and balls $P_\Gamma\cap V_s$. The central kernel consists of determinant-one scalars, of order at most $n$. Thus $h(\widehat P_\Gamma)\Le2X$. The image has log order at most $X$. Its factors have growing dimensions and the required characteristic and Witt indices by Lemmas~\ref{lem:25-1-size} and~\ref{lem:25-5-normal}.

For the inner letters of Section~\ref{def:24-1-flag-data} use the generating set of the full socle given by Lemma~\ref{lem:63-base}. Lift it symmetrically to $\widehat\Gamma$, including the identity. Since its letters have $Y$-length at most $Q^{1/10}$, their normalized lengths are at most
\[
 Q^{1/10} X^{F+20}/D_{\mathrm{wr}}\Le X^3.
\]
They induce inner actions which generate each active factor and preserve all individual orders. Thus even when $\Gamma$ permutes factors, the required generators exist.

Put $b=X^{20000}(1+\lambda_{\mathrm{ret}}(\widehat x))$. By Definition~\ref{def:25-1-weight} and Lemma~\ref{lem:25-1-size},
\[
 D_{\mathrm{wr}}b=X^{20000}(D_{\mathrm{wr}}+\ell_P(x))
              \Le DX^{-7\mathscr R}.
\]
Each element in the projection kernel of normalized length at most $b$ centralizes $\widehat P_\Gamma$ by Lemma~\ref{lem:25-5-kernel}. The required model on $P_\Gamma\cap V_{D_{\mathrm{wr}}b}$ is the restriction supplied by Lemma~\ref{lem:25-2-windows}. Since $\ell_P(x)=D_{\mathrm{wr}}\lambda_{\mathrm{ret}}(\widehat x)$ for every lift, the length requirement \eqref{eq:flag-model-radius} holds as well. This verifies Definition~\ref{def:24-1-control}.
\end{proof}

\section{Displacement modulo a subgroup}\label{sec:pp-25-8}
Let $N$ be a subgroup of $P$. Averaging over $N$ in the original representation gives a displacement for conjugation on the normalizer modulo $N$. We add a second summand to this representation. It will detect cosets missing a prescribed ball in $P$.

\begin{definition}\label{def:25-8-quotient}
Let $(U,\zeta)$ be the parent representation and vector defining $\ell_P$. There is a second unitary representation $L$ with a unit vector $\xi$ such that
\begin{equation}\label{eq:26-gram}
 \langle L_a\xi,L_b\xi\rangle
         =\exp(-\ell_P(a^{-1}b)^2/X^{32})\qquad(a,b\in P).
\end{equation}
Indeed $\ell_P(a^{-1}b)=\norm{U_a\zeta-U_b\zeta}$. After factoring out a positive constant the kernel is the exponential of $2\langle U_a\zeta,U_b\zeta\rangle/X^{32}$ on the real representation. Each term of the exponential series is positive semidefinite by tensor powers. Its Gram space on the finite set $P$ carries the left translation action, with $\xi$ the vector indexed by $1$.

For $N\Le P$ and $(T,z)=(U,\zeta)$ or $(L,\xi)$ put
\[
 A_N(T,z)=
 \bigl(\mathbb E_{a\in N}(T_a z)(T_a z)^*\bigr)^{1/2},
 \qquad w_N=A_N(U,\zeta)\oplus X^4 A_N(L,\xi).
\]
In each summand take the space of matrices commuting with $T(N)$ with the unnormalized Hilbert--Schmidt norm. The square root belongs to it by change of variable in $N$ and uniqueness of positive square roots. The normalizer of $N$ acts by conjugation and $N$ acts trivially. Write $d_N(g)$ for the displacement at $w_N$, also viewed on the quotient by $N$, and $B_N(s)$ for its balls in the current quotient.
\end{definition}

\begin{lemma}\label{lem:25-8-comparison}
Let $N\Le M\Le P$ and let $g$ normalize both. Then
\begin{enumerate}
\item $d_1(g)\Le2\ell_P(g)$ and $d_M(g)\Le\sqrt2\,d_N(g)$.
\item If $d_N(g)\Le X^2$, then $gN$ meets $V_{X^{18}}$.
\item For $y\in C_P(N)$ one has $\ell_P(gyg^{-1})\Le\ell_P(y)+2d_N(g)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Comparing displacements.} For rectangular matrices $B,C$ of the same size,
\[
 \bigl\lVert (BB^*)^{1/2}-(CC^*)^{1/2}\bigr\rVert _2\Le\sqrt2\norm{B-C}_2.
\]
For self-adjoint matrices, taking the absolute value contracts this distance. In a pair of eigenbases this follows termwise from $\big||s|-|t|\big|\Le|s-t|$, with weights given by squares of overlaps. Apply this to the self-adjoint matrices with off-diagonal blocks $B,B^*$ and $C,C^*$ and zero diagonal blocks, then keep just the first diagonal block of their absolute values. For $N=1$ take columns $z,T_gz$ and use $\norm{L_g\xi-\xi}\Le\sqrt2 X^{-16}\ell_P(g)$. The squared bound is $(2+4X^{-24})\ell_P(g)^2$.

For the inclusion put $A=A_N(T,z)$ and form the block rows
\[
 B=|M|^{-1/2}(T_b A)_{b\in M},\qquad
 C=|M|^{-1/2}(T_b T_g A T_g^*)_{b\in M}.
\]
Then $BB^*=A_M(T,z)^2$ by $MN=M$, and $CC^*=T_gBB^*T_g^*$ since $g$ normalizes $M$. Also $\norm{B-C}_2=\norm{A-T_gAT_g^*}_2$. Combine the two summands.

\noindent\textup{(2)}\enspace \emph{A short representative.} Put $A=A_N(L,\xi)$ and $A'=L_g A L_g^*$. These matrices have Hilbert--Schmidt norm one and $\norm{A-A'}_2\Le X^{-2}$. Thus $\operatorname{tr}(AA')\Ge1-X^{-4}/2$. By the rank bound $\operatorname{rank}(AA')\Le |N|$, Cauchy--Schwarz and \eqref{eq:26-gram},
\[
 \tfrac14\Le |N|\norm{AA'}_2^2
  =|N|\operatorname{tr}(A^2(A')^2)
  =|N|\mathbb E_{a,b\in N}
         \exp(-2\ell_P(a^{-1}gb)^2/X^{32}).
\]
Since $g$ normalizes $N$, each $a^{-1}gb$ lies in $gN$. If the coset missed $V_{X^{18}}$, the right side would be at most $\exp(X-2X^4)$, a contradiction.

\noindent\textup{(3)}\enspace \emph{Conjugation.} Put $A=A_N(U,\zeta)$. For $y\in C_P(N)$,
\[
 \norm{(U_y-I)A}_2^2=\mathbb E_{b\in N}\norm{(U_y-I)U_b\zeta}^2=\ell_P(y)^2.
\]
Apply this to $gyg^{-1}$ too. Replacing $U_g^*AU_g$ by $A$ after conjugation costs at most $2d_N(g)$.
\end{proof}

\begin{definition}\label{def:25-8-position}
In the range $\log n>20a$ let $\Gamma\Le P$ have a soluble normal subgroup $A$ generated in $V_{X^{25}}$. Suppose $\Gamma=\langle Y_0\rangle A$ for some $Y_0\subseteq V_{X^{21}}\cap\Gamma$. Form
\[
 J_0=\operatorname{Rad}\Gamma\cap V_{X^{22}},\qquad
 N=\langle A,J_0^\Gamma\rangle,\qquad
 \pi:\Gamma\longrightarrow\Gamma/N.
\]
Here $J_0^\Gamma$ is the union of conjugates. We call $(\Gamma,N)$ a \emph{position}. This pair stays fixed when only the radius changes. With $Y_N$ the symmetric generating set of $N$ constructed below, containing $1$, write
\[
 B_N(r)=\{\pi(g):g\in\Gamma,\ d_N(g)\Le r\},\qquad
 Y(r)=\mathcal Y_N(B_N(r))\quad(0<r\Le X^2).
\]
For any symmetric $C\subseteq B_N(X^2)$ containing $1$, the \emph{table} $\mathcal Y_N(C)$ consists of one representative in $\Gamma\cap V_{X^{18}}$ for each point of $C$, the inverses of the representatives, and $Y_N$. Take $1$ for the identity and use the same representatives on nested sets. The initial position is $\Gamma=P$, $A=N=1$, $Y_0=S$. Representatives exist by part~2 of Lemma~\ref{lem:25-8-comparison}.
\end{definition}

\begin{lemma}\label{lem:25-8-representatives}
\begin{enumerate}
\item The new kernel is normal and soluble with generators $Y_N\subseteq V_{X^{25}}$. The map $\Gamma/N\to q_\Gamma\Gamma$ is injective on $B_N(X^2)$. We have
\begin{equation}\label{eq:26-injective}
 \pi Y(r)=B_N(r),\qquad |q_\Gamma Y(r)|=|B_N(r)|
                    \qquad(1\Le r\Le X^2).
\end{equation}
The table $Y(r)$ generates $\Gamma$ whenever its quotient image generates. At the initial position $Y(2)$ contains $S$.
\item Suppose $Y_N\subseteq Z'=Z'^{-1}\subseteq Y(r)^c$, $1\Le c\Le X$, and put $H=\langle Z'\rangle$. Using $A'=N$ gives a new position $(H,N_H)$. Denote the corresponding table at radius $r_H$ by $Y_H(r_H)$. For $2cr\Le r_H\Le X^2$ the table $Y_H(r_H)$ generates $H$ and
\[
 \alpha_H Z'\subseteq\alpha_H Y_H(r_H).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Both $A$ and $J_0$ lie in the radical. In $\Gamma/A$ take conjugates of $J_0$ by words of length at most $\lceil2X\rceil$ in the images of $Y_0$ and their inverses, using Lemma~\ref{lem:11-normal-generation}. Lift those words literally and include generators of $A$. The added elements have displacement at most $X^{22}+2\lceil2X\rceil X^{21}<X^{25}$. Symmetrize and add $1$ to obtain $Y_N$. Two representatives with the same radical image have left difference in $J_0$, so represent the same coset. This proves injectivity and both equalities. Including $Y_N$ proves generation. Use $d_1(g)\Le2\ell_P(g)$ at the start.

Since $N\Le H$ and $N\triangleleft\Gamma$, we can erase kernel letters in a chosen expression for each $z\in Z'$. The remaining words are in $H$, have displacement at most $cX^{18}\Le X^{19}$ and generate $H$ modulo $N$. They supply $Y'_0$ for the new position. For $z\in Z'$ we have $d_N(z)\Le cr$, so $d_{N_H}(z)\Le\sqrt2 cr$ by Lemma~\ref{lem:25-8-comparison}. The new ball contains the images of all generators even before any volume estimate. Since $N_H\Le\operatorname{Rad}H$, the old generators and their new representatives have the same $\alpha_H$ labels.
\end{proof}

\begin{lemma}\label{lem:25-8-volume}
Suppose $1\Le r\Le r'\Le X^2$ and $Y=Y(r)$ generates $\Gamma$. For $1\Le m\Le r'/r$,
\begin{equation}\label{eq:26-volume}
 (\alpha_\Gamma Y)^m\subseteq\alpha_\Gamma Y(r'),\qquad
 h(B_N(r'))\Le h(\alpha_\Gamma Y(r'))+O(E).
\end{equation}
\end{lemma}
\begin{proof}
Products project into the larger ball by subadditivity, and $\alpha_\Gamma$ factors through $\pi$. The larger ball generates in the quotient, hence $Y(r')$ generates by Lemma~\ref{lem:25-8-representatives}. Its image modulo the radical has exactly the size of the ball by \eqref{eq:26-injective}. Apply Corollary~\ref{cor:25-3-fibers} with the enlarged generating set itself.
\end{proof}

\section{Centralizer chains in the radical quotient}\label{sec:pp-25-9}
In this section we set aside the extremal hypothesis. A preliminary diameter estimate for permutation groups will control the action on certain classes of large factors. We then use a local model to bound the number of these classes and the length of centralizer chains in the entire radical quotient.

\begin{lemma}\label{lem:25-9-permutation}
For any $G\Le S_r$, $r\Ge1$,
\[
 \log(2+\Delta(G))\ll\sqrt r\log^3(2r).
\]
\end{lemma}
\begin{proof}
Cycle lengths at most $\sqrt r$ contribute a divisor of $\lfloor\sqrt r\rfloor!$ to an element order. The remaining cycles number at most $\sqrt r$. Thus the log order of any element in any section is $O(\sqrt r\log(2r))$. An abelian section needs at most $O(r\log(2r))$ generators from any given generating set, by successive doubling. Writing a product of powers gives the same bound $O(\sqrt r\log(2r))$ on the log of twice its diameter plus one.

For an extension with kernel and quotient diameters bounded by $d_1,d_2$ respectively, the diameter $d$ satisfies $2d+1\Le(2d_1+1)(2d_2+1)$ by Lemma~\ref{lem:63-schreier}. By Lemma~\ref{lem:41-derived-words} a soluble section has derived length $O(\log(2r))$, so its log diameter cost is $O(\sqrt r\log^2(2r))$.

Pass to the quotient by the radical. Each factor of its socle has a faithful permutation action of degree at most $r$ by Lemma~\ref{lem:46-permutation-quotient}. For a nonalternating factor Lemmas~\ref{lem:13-degree} and~\ref{lem:6-1-power} bound the log diameter by $O(\log^{.70}(2r))$. For an alternating factor $A_s$ we have $s\Le r$ by the order bound, and Proposition~\ref{prop:alternating} gives polynomial diameter in $r$. The direct product bound \citep[Theorem~5.5]{EMST} gives polynomial diameter for the socle, since the number of factors and maximum rank are $O(r\log(2r))$.

Each nonabelian simple factor $T$ has even order by the classification \citep[Chapters 1, 3 and 4]{Wilson}. In its regular action an involution acts by $|T|/2$ disjoint transpositions. The sign character is trivial by simplicity, so $4\mid |T|$. The exponent of two in $r!$ is less than $r$, so there are at most $r/2$ factors. The quotient above the socle is an extension of a permutation group on these factors by a soluble group, by Section~\ref{def:63-socle} and the bound on outer automorphism groups \citep[Proposition~1.18]{NikolovSegal}. Iterate on this permutation group. There are $O(\log(2r))$ rounds with the same upper bounds on each cost.
\end{proof}

\leavevmode\phantomsection\label{def:25-9-setup}%
Let $h(H)\Le X$, $K=\log X$ and $Q=X^{C_0}$ for fixed $C_0\Ge C_{\mathrm{soc}}$ from Lemma~\ref{lem:61-small}. Use a symmetric generating set $Y$ of $H$ containing $1$. Assume on $Y^{Q^{10}}$ a local unitary model of dimension $d\Le X^3$, operator error at most $X^{-1000}$, fixed trace gap $0<\gamma<1$ and operator distance at least $10^{-5}$ from the identity at nonidentity elements. Write $q=q_H$ for the radical quotient map.

\begin{lemma}\label{lem:25-9-all-large}
Use these data and the notation of Section~\ref{def:25-4-parts} with $\nu=1$. Then
\begin{enumerate}
\item $P^+(H)$ has generators in $Y^{Q^3}$.
\item For $z\in Y^{Q^4}$ the equality $\alpha_H^+(z)=1$ is equivalent to $z\in C_H(P^+(H))$.
\item In the action on all large factors every chain of intersections with individual centralizers has fewer than $\lceil10^6\gamma^{-2}K\rceil$ strict drops if the tests and witnesses lift in $Y^Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Generators.} For each large factor take a generator from Lemma~\ref{lem:63-base} nontrivial there. Apply Lemma~\ref{lem:63-remove} to all small factors in its support with conditional diameter at most $Q^{1/100}$. The result has length $O(Q^{1+1/100}X^3)<Q^2$, still acts nontrivially there and lies over the large product. The normal closure $D$ of all these elements maps onto that product by Lemma~\ref{lem:41-coordinate-kernels}. Hence $U^+(H)/D$ is soluble and $D^{(\infty)}=P^+(H)$, also for the empty product.

By Lemma~\ref{lem:11-normal-generation} the group $D$ has generators of length at most $Q^2+2\lceil2X\rceil$. Apply Lemma~\ref{lem:41-derived-words} to the soluble quotient $D/D^{(\infty)}$ and the first $\lceil4\log_2 X\rceil$ derived groups of $D$. This gives generators of length $O(X^9(Q^2+X))\Le Q^3$.

\noindent\textup{(2)}\enspace \emph{Action kernel.} Write $P'=P^+(H)$. Apply Proposition~\ref{prop:21-7-centralize} to $P'\Le H$ and $\operatorname{Rad}H$ with $r=Q^4$. The model covers $V_{rQX^{300}}$ in the word metric of $Y$, since $rQX^{300}\Le Q^{10}$. For $z$ in the indicated kernel each commutator $[a,z]$ for a generator $a$ from part~1 lies in $P'\cap\operatorname{Rad}H$ and has length at most $4r$, hence is central in $P'$ since $4r\Le rQX^{29}$.

Now $[ab,z]=a[b,z]a^{-1}[a,z]$ shows that $a\mapsto[a,z]$ on $P'$ is a homomorphism into its center. Perfectness kills it. The converse follows by surjectivity onto $A^+(H)$.

\noindent\textup{(3)}\enspace \emph{Short tests.} A test and witness commute in the action exactly when their lifts commute modulo $C_H(P')$, by part~2 on their commutator. Use Lemma~\ref{lem:21-1-quotient-chain} with $N=P'$ at radius $Q^4$ and Lemma~\ref{lem:25-4-nesting} for normality.
\end{proof}

\begin{lemma}\label{lem:25-9-classes}
For a word $x$ with $q(x)$ in the socle use the support on its large coordinates only. Say that $i\preceq j$ if occurrence of $i$ forces occurrence of $j$ on all such words of length at most $r$. There is an integer $r\in[Q^{.21},Q^{.22}]$ for which $H$ preserves this preorder. With that choice,
\begin{enumerate}
\item Every nonempty support at radius $r$ contains a maximal equivalence class. The group permutes the maximal classes.
\item For each maximal class $C$ and each $i\in C$ there is a word of length at most $Q^{1/4}$ whose radical image belongs to the socle, is nontrivial at $i$ and has large support contained in $C$.
\item There are $O_\gamma(K)$ maximal classes.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Invariance.} At most $X^2$ ordered pairs can disappear as the radius increases. Choose $r$ in the interval such that the relation agrees at $r$ and $r+2$. Conjugation of a word by a letter adds at most two to its length. Thus each letter and its inverse preserve the relation. Nonempty supports are upward closed and the quotient order is finite.

\noindent\textup{(2)}\enspace \emph{Intersection.} Every large coordinate occurs by Lemma~\ref{lem:63-base}. For each large index $j$ outside $C$ choose a word witnessing $i\npreceq j$, and add a socle generator nontrivial at $i$. Combine these at most $X+1$ words by a balanced tree. At each pair $x,y$ take $[x,y^g]$ with $g$ of length at most $\lceil2X\rceil$ in the socle generators. Such a conjugator fixes each factor setwise and can be chosen to leave the commutator nontrivial at $i$ by Lemma~\ref{lem:11-normal-generation}. The support of the commutator is contained in the intersection of the two supports. Each level changes a length bound $s$ to at most $4s+4\lceil2X\rceil Q^{1/10}$, so the final length is $O(X^2(r+XQ^{1/10}))<Q^{1/4}$.

\noindent\textup{(3)}\enspace \emph{Counting.} For each class take the word from part~2 and a conjugate by a socle word as there which does not commute with it at $i$. Both lengths are below $Q$. In the action on all large factors, the second word commutes with the first words of all other classes because their large supports are disjoint. Each pair therefore witnesses a strict drop. Apply Lemma~\ref{lem:25-9-all-large}.
\end{proof}

\begin{lemma}\label{lem:25-9-quotient}
For tests and candidates lifting to $Y^Q$, a chain of intersections with centralizers of individual elements in $qH$ has $O_\gamma(K^3)$ strict drops, starting with any subset.
\end{lemma}
\begin{proof}
Take visible small factors as in Section~\ref{def:63-coordinates}, with the power $Q'=Q^8$. Their product lifts within $Y^{Q'}$ by Lemma~\ref{lem:63-visible}. Since $Q'X^{300}\Le Q^{10}$, Lemma~\ref{lem:84-visible-size} and Kohl \citep[Theorem~1]{Kohl} bound the log order of the action $\varphi$ on these factors by $O_\gamma(K^2\log(2+K))$, including the permutation and all isomorphisms.

If $z$ has length at most $4Q$ and acts trivially on both this small product and the full large product, then $q(z)=1$. Otherwise some socle generator $c$ from Lemma~\ref{lem:63-base} at $Q$ gives a commutator $[z,c]$ with nontrivial socle image by Section~\ref{def:63-socle}. Its length is at most $8Q+2Q^{1/10}<(Q')^{1/4}$, and only small factors outside the visible set can occur. This contradicts visibility at $Q'$.

At each strict drop retain a removed witness. One of the two actions detects its commutator with the test. For the subsequence detected by $\alpha_H^+$ apply Lemma~\ref{lem:25-9-all-large}, since each witness passed all earlier tests. In the subsequence detected by $\varphi$ each test strictly decreases the subgroup centralizing all previous tests of that subsequence in $\varphi(H)$. Each decrease has index at least two. Add the two bounds.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Ranks under restriction}\label{part:descent}
\chapter{The sum of ranks under restriction}\label{ch:rank-levels}
During a sequence of restrictions we keep a family of representations and an upper bound $\rho$ for a sum of ranks. The subgroup shrinks, and so do the algebras spanned by its perfect subgroup. If an element $x$ centralizes the next perfect subgroup, conjugation by $x$ fixes the smaller algebras pointwise. We would like to bound the sum of the ranks lost in this way.

The ordinary dimension drops of the algebras can be too large. We put weights on quotients of two-sided ideals and measure the rank of conjugation on these quotients. To control the sum over a sequence we also keep track of the rows and columns used by earlier differences. These choices will give a rank function at each stage before the next restriction is known.

\section{The two actions on each space}\label{sec:pp-26-1}
Work in the natural central cover of the extremal group $P$. We need a class of representations which contains the natural module and is closed under taking certain spaces of matrices. In the latter spaces we keep the left and right actions separately.

\begin{definition}\label{def:26-1-family}
Assume $\log n>20a$. Then the selection parameter $u=a+(\log n)/v$ satisfies
\[
 \log K=o(u),\qquad 10u<\log n,\qquad u=O(K^{.5001}).
\]
These estimates follow from $a=K^{.20}$, $v=K^{.4999}$, $\log n\Le\log Z_b=o(K)$ and Lemma~\ref{lem:25-1-size}. We keep this same $u$ at all levels. Work with a current action $(\Gamma,Y)$ and the algebraic closure of the defining field. Write $V$ for the natural module of the cover of $P$. Use a finite list of nonzero spaces $E$, with weights $a_E$ that are powers of two with integer exponents. The group may permute its selected factors. Each space has dimension $d_E\Le n^2$ and carries three representations
\[
 R_E:\widehat\Gamma\to\mathrm{GL}(E),\qquad
 \theta_{E,s}:\widehat P_\Gamma\to\mathrm{GL}(E)\quad(s=1,2).
\]
We call the two actions $\theta_s$ the two sides of $E$ and often omit $E$ in subscripts. The requirements are as follows.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item The kernel of the natural cover acts by scalars in $R$. The two $\theta_s$ commute elementwise, and $R(g)=\theta_1(g)\theta_2(g)$ for $g\in\widehat P_\Gamma$.
\item For $\widehat y\in\widehat\Gamma$ and $g\in\widehat P_\Gamma$ we have
$R(\widehat y)\theta_s(g)R(\widehat y)^{-1}=\theta_s(g^{\widehat y})$.
\item For each $E,s$ separately the action $\theta_s$ is trivial or its module is a subquotient of a direct sum of copies of $V$, or of a direct sum of copies of $V^*$, restricted to $\widehat P_\Gamma$.
\end{itemize}
Write $A_s$ for the linear span of $\theta_s(\widehat P_\Gamma)$ in $\operatorname{End}(E)$, a unital algebra. On it use the conjugation action $T_y=\operatorname{Ad}_{R(\widehat y)}$ for $y\in\Gamma$. It is independent of the lift. For any such algebra and any invariant subquotient $F$ of $E$ write
\[
 s_{A}(y)=\max_{b\in A}\operatorname{rank}(T_y b-b),\qquad
                    A_F=\operatorname{im}(A\to\operatorname{End}(F)).
\]
When using $s_{A_F}$ we require invariance under the group and $A$. Unsubscripted ranks on a space of matrices refer to the rank of a matrix on its underlying space. The rank of a linear operator on the matrix space itself will carry that space as subscript.
\end{definition}

\begin{definition}\label{def:26-1-entry}
Use $J_*$ from \eqref{eq:iteration-scales} and $\rho_j$ from \eqref{eq:25-extremal}. For $0\Le j\Le J_*$ an input at level $j$ consists of a current action and a family satisfying
\begin{equation}\label{eq:rank-input}
 a_E\Ge n^{-15j},\qquad \sum_E a_E d_E\Le n,\qquad
 \sum_{E,s}a_E s_{A_s}(y)\Le\rho_j\qquad(y\in\Gamma).
\end{equation}
We use the rank condition on the whole group. At level zero the natural module of the parent with weight one works, with the first action the natural restriction and the other trivial. Restriction to a subgroup preserves \eqref{eq:rank-input} and the family conditions, since both algebras shrink by Lemma~\ref{lem:25-5-normal}. This gives an input at the same level whenever the subgroup is equipped with a current action.
\end{definition}

\begin{lemma}\label{lem:26-1-modules}
On each side of each space, $\dim A_s\Le n^2$. Every nontrivial simple constituent for $\theta_s$ has dimension at least $n e^{-u}$. The family requirements persist under group restriction, duality and passage to subquotients invariant under all three actions. A flag invariant under $R$ and one side is invariant under both.

On the space $A_s$, with group action $T_y$, the independent actions
\[
 b\mapsto\theta_s(g)b,\qquad b\mapsto b\theta_s(g)^{-1}
               \qquad (g\in\widehat P_\Gamma),
\]
satisfy the same requirements, also on invariant quotients of two invariant two-sided ideals.
\end{lemma}
\begin{proof}
For copies of $V$ the group algebra acts through its image on $V$ alone, of dimension at most $n^2$. Its kernel still acts as zero on subquotients. The same is true for $V^*$ and the trivial representation.

On a simple constituent of $V$ or $V^*$ the soluble kernel is scalar by Lemmas~\ref{lem:121-scalar-kernel} and~\ref{lem:25-5-normal}. If the constituent is nontrivial, perfectness excludes a scalar action.

A nontrivial tensor factor therefore gives a projective module for a selected simple group. Its dimension is at least $n_i$ by Lemma~\ref{lem:121-projective-degree}, since the constituent has dimension at most $n\Le X$. Here $n_i\Ge ne^{-u}$ by Lemma~\ref{lem:25-1-size}. These descriptions persist for the smaller perfect group, by restriction of the subquotient description and a new application of the same argument.

For an invariant flag use $\theta_2(g)=\theta_1(g)^{-1}R(g)$, and likewise with the two sides interchanged. Duality preserves all conditions, interchanging $V$ and $V^*$ in the subquotient condition.

On $A_s$ the two indicated actions have product $T_g$ because the other side centralizes $A_s$. They are equivariant by the corresponding identity for $\theta_s$. For the left action, the matrix space embeds in $d_E$ copies of the $\theta_s$-module. For the right action use $d_E$ copies of its dual. The scalar kernel acts trivially by conjugation. If $F$ is already an invariant subquotient of $E$, this argument applies to $A_{s,F}$ by replacing $E$ by $F$. It also applies to the ideal quotients by taking subquotients again.
\end{proof}

\begin{lemma}\label{lem:26-1-flags}
On a space $E$ let $F_i$ and $G_j$ be increasing flags from zero to $E$ of lengths $l,m$, invariant under the three actions. There is a flag of length at most $l+m$ invariant under the same actions such that the following hold.
\begin{enumerate}
\item For every endomorphism preserving both flags, the sum of ranks on the new layers is at most the sum on the layers of either original flag.
\item The same comparison holds for the sum of $s_{A_H}(y)$ over the layers $H$, for either side. It also holds for the corresponding image algebras of any further subgroup containing $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace Set $F_0=G_0=0$ and $H_k=\sum_{i+j\Le k} F_i\cap G_j$. There are natural isomorphisms
\[
 H_k/H_{k-1}\simeq
 \bigoplus_{i+j=k,\ i,j\Ge1}
 \frac{F_i\cap G_j}{(F_{i-1}\cap G_j)+(F_i\cap G_{j-1})}.
\]
Indeed choose complements to the denominators inside their numerators. Their bases together give a common adapted basis. This follows by induction on $i+j$, using
\[
 (F_{i-1}\cap G_j)\cap(F_i\cap G_{j-1})=F_{i-1}\cap G_{j-1}.
\]
The direct sum map given by addition is independent of these choices and respects all operators preserving both flags. For fixed $i$ the summands over $j$ are the successive quotients of the induced flag on $F_i/F_{i-1}$. Ranks on the quotients add to at most the original rank by block triangularity. Reversing the roles gives the other inequality.

\noindent\textup{(2)}\enspace Apply part~1 to $T_y b-b$. For every finite set of layers the greatest possible ranks on them are attained by the same $b$ in the given algebra. Indeed choose one nonvanishing maximal minor for each positive rank, viewed as a polynomial on the algebra. Their product is nonzero and the field is infinite. This applies also to a smaller algebra normalized by $y$. Taking the maxima gives part~2.
\end{proof}

\begin{lemma}\label{lem:26-1-equality}
In a current action, for $y,y'\in\Gamma$ of parent displacements at most $DX^{-7\mathscr R}/2$ with $\alpha_\Gamma(y)=\alpha_\Gamma(y')$, $T_y,T_{y'}$ agree on each current algebra and all its invariant quotients. If $x\in\Gamma$ centralizes $\widehat P_{H}$ by conjugation of lifts, where $H\Le\Gamma$, then $T_x$ fixes the image algebras for the two sides of $H$ pointwise.
\end{lemma}
\begin{proof}
By symmetry and subadditivity $\ell_P(y^{-1}y')\Le DX^{-7\mathscr R}$. The difference $y^{-1}y'$ centralizes $\widehat P_\Gamma$ on lifting by Lemma~\ref{lem:25-5-kernel}. Apply the equivariance in Definition~\ref{def:26-1-family} on each spanning set. The second assertion follows identically from equivariance, using Lemma~\ref{lem:25-5-normal} to restrict the actions.
\end{proof}

\section{Weights on the image algebra}\label{sec:pp-26-2}
Fix one space $E$ of the family. On every invariant subquotient $F$ we choose three weighted flags, on the image algebra, on $F$ and on $F^*$. The same normalization on every $F$ will let us compare two changes separately, first a restriction of the algebra and then a change of the subquotient.

\begin{definition}\label{def:26-2-filtration}
Fix an input space $E$ and one of its two sides. On $E$ or an invariant subquotient $F$ use the image algebra $A$ of this side, so $\dim A\Le n^2$ by Lemma~\ref{lem:26-1-modules}. Put
\[
 \lambda_E=2^{\lfloor\log_2(n^2 e^{-6u}/d_E)\rfloor},\qquad
 g(v)=v+\tfrac1{10}(v+e^{-v}-1).
\]
A weighted flag is given by a basis with real weights. Its spaces at threshold $c$ are spanned by the vectors of weight at least $c$. Two choices giving the same spaces at every threshold define the same weighted flag. A basis adapted to a flag is always given the corresponding weights.

Take nonnegative weights $u_l,s_i,t_j$ on bases of $A,F,F^*$ respectively. In $F\otimes F^*=\operatorname{End}(F)$ require that a nonzero coefficient of the $l$-th matrix at position $(i,j)$ implies $u_l\Le s_i+t_j$. Equivalently
\[
 A_{\Ge c}\subseteq
       \sum_{a+b\Ge c} F_{\Ge a}\otimes (F^*)_{\Ge b}
               \qquad(c\in\mathbb R).
\]
Thus the two tensor bases may be chosen independently. Define
\[
 \Psi_E(A;F)=
     \min\biggl(\sum_i g(s_i)+\sum_j g(t_j)
                       +\frac1{\lambda_E\log 2}\sum_l 2^{-u_l}\biggr).
\]
We keep $\lambda_E$ unchanged when $F$ is replaced by one of its subquotients. The potential of the zero space is zero.
\end{definition}

\begin{lemma}\label{lem:26-2-optimum}
There is a unique minimizing triple of weighted flags. The two flags on $F,F^*$ are invariant under the group and both sides. The spaces $A_{\Ge c}$ are two-sided ideals invariant under $T$. The weights of the matrix flag are at most $6\log_2 n$ for large $n$.
\end{lemma}
\begin{proof}
For fixed bases only the pattern of nonzero coefficients matters, and there are finitely many patterns. On each pattern the constraints are closed. On bounded sublevels $g(v)\Ge v$ bounds both tensor weights and the constraint then bounds each matrix weight. The zero weights are feasible, proving attainment.

Any two weighted flags have a common adapted basis as in Lemma~\ref{lem:26-1-flags}. For two minimizers take one such basis on each space. The average of the two weight lists in these bases is feasible. All three cost functions are strictly convex, forcing the lists to agree at each position. Hence the flags are unique.

Conjugation by the group and independent left and right multiplication by the chosen side preserve the tensor description and the cost. They therefore preserve the flags. In particular the left multipliers preserve the flag on $F$ and the duals of the right multipliers preserve that on $F^*$. Spanning gives two-sided ideals, and invariance under the other side follows by Lemma~\ref{lem:26-1-modules}.

For a positive weight $s_i$ decrease it by a sufficiently small $h>0$. Decrease all $u_l$ with a tight constraint at this row by $h$ as well. Each is at least $s_i$. The modified weights are feasible, and the gain at the row has derivative $g'(s_i)\Ge1$. Optimality therefore implies
\[
 1\Le(\dim A)2^{-s_i}/\lambda_E.
\]
The column calculation is identical. Since $\lambda_E\Ge e^{-6u}/2$, $n>e^{10u}$ and $\dim A\Le n^2$, each positive tensor weight is at most $3\log_2 n$. Indeed $2n^2e^{6u}<n^3$ eventually. The matrix bound follows from feasibility.
\end{proof}

\begin{lemma}\label{lem:26-2-mass}
For $B\Le A$ define $m_A(B)=\lambda_E^{-1}\sum_{l:b_l\in B}2^{-u_l}$ using a basis $b_l$ adapted simultaneously to $B$ and the minimizing flag. This number is independent of the basis, and
\begin{equation}\label{eq:weighted-mass}
 m_A(A)\Le1.1\dim F,\qquad
 m_A(B)\Le2.2\operatorname{urk}B,\qquad
 \operatorname{urk}B=\max_{b\in B}\operatorname{rank} b.
\end{equation}
\end{lemma}
\begin{proof}
The weights on $B$ are determined with multiplicities by $\dim(B\cap A_{\Ge c})$. Raising all matrix and row weights by $h$ preserves feasibility. The right derivative is nonnegative and $g'\Le1.1$, proving the first bound.

Choose $b\in B$ of maximum rank $r$. Then $B\ker b\subseteq\operatorname{im} b$. Indeed in bases putting $b$ in rank normal form, for each $c\in B$ the coefficient of $z$ in the minor of $b+zc$ extending the identity block by any one row and column is the corresponding lower right entry of $c$. These minors vanish identically since the field is infinite.

Use the basis adapted to $B$, and choose bases for the other two flags adapted also to $\operatorname{im} b$ and $(\ker b)^\circ$ respectively, where the superscript denotes an annihilator. Each nonzero position of a matrix in $B$ uses at least one of these two sets of indices. Raise the weights of the corresponding $2r$ basis vectors and those of the matrix basis vectors in $B$ by $h$. The derivative bound now gives $m_A(B)\Le2.2r$.
\end{proof}

\begin{definition}\label{def:26-2-measured}
Use the minimizing flags from Lemma~\ref{lem:26-2-optimum}. For integers $j\Ge0$ put
\begin{equation}\label{eq:27-measured}
 M_j=A_{\Ge j}/A_{\Ge j+2},\qquad b_j=2^{-j}/\lambda_E,\qquad
 L_A(y)=\sum_{j\Ge0} b_j\operatorname{rank}_{M_j}(T_y-I).
\end{equation}
Only nonzero layers are used. Their number is $O(1+\log n)$ and each $b_j$ is a power of two in $[n^{-15},n^{15}]$, since $0\Le j\Le 6\log_2 n$ on these layers and $e^{-6u}/2\Le\lambda_E\Le n^2$.
\end{definition}

\begin{lemma}\label{lem:26-2-decrease}
The following estimates hold.
\begin{equation}\label{eq:27-ranks}
 \sum_j b_j\dim M_j\Le7\dim F,\qquad
                      L_A(y)\Le16s_A(y).
\end{equation}
If $A'\subseteq A$ is a smaller image algebra on $F$, then $\Psi_E(A';F)\Le\Psi_E(A;F)$. If also $T_x$ is the identity on $A'$, then
\begin{equation}\label{eq:27-drop}
 \Psi_E(A';F)\Le\Psi_E(A;F)-\frac{L_A(x)}{6\log 2}.
\end{equation}
\end{lemma}
\begin{proof}
An index with weight $z$ occurs at the integers $j\Ge0$ with $j\Le z<j+2$, of total weight at most $6\cdot 2^{-z}/\lambda_E$. Hence the dimension sum is at most $6m_A(A)$. For $B=(T_y-I)A$ the rank on $M_j$ is at most
\[
 \dim(B\cap A_{\Ge j})-\dim(B\cap A_{\Ge j+2}).
\]
Thus $L_A(y)\Le6m_A(B)$. Since $\operatorname{urk}B=s_A(y)$, both estimates follow from \eqref{eq:weighted-mass}.

For $A'$ use the intersections with the old flag and keep both tensor flags. This saves $(m_A(A)-m_A(A'))/\log 2$. When $T_x$ fixes $A'$ the rank on $M_j$ is at most the codimension of the image of $A'\cap A_{\Ge j}$ there. In a basis adapted also to $A'$ the weighted sum of these codimensions is at most $6(m_A(A)-m_A(A'))$. Reoptimizing can only decrease the cost.
\end{proof}

\begin{lemma}\label{lem:26-2-change}
If $G$ is an invariant subspace or quotient of $F$ and $q=\dim F-\dim G$, then
\[
 0\Le\Psi_E(A;F)-\Psi_E(A_G;G)
             \ll q\bigl(1+u+\log(d_E/q)\bigr).
\]
For $q=0$ the upper bound is understood as zero.
\end{lemma}
\begin{proof}
For a subspace use tensor bases adapted to the subspace and its annihilator, and for a quotient use the kernel and its annihilator. Adapt the matrix basis also to the kernel of $A\to A_G$. These choices can all respect the minimizing flags. The induced matrix entries come from the retained rows and columns with unchanged weights. Omitting the kernel basis vectors therefore gives feasible weights on the image. All discarded costs are nonnegative.

Conversely let $q>0$. From optimal bases on the smaller space extend or lift the two tensor bases to the larger space, giving every added vector weight
\[
 H=\Biggl\lceil\log_2\biggl(1+\frac{n^2}{q\lambda_E}\biggr)\Biggr\rceil.
\]
Lift the matrix basis of $A_G$, truncating its weights from above at $H$, and complete it by a basis of the kernel of weight $H$. Every entry outside the retained rectangle uses at least one added position. Kernel matrices vanish in the rectangle, so this is feasible. The increase in matrix cost is at most $n^2 2^{-H}/(\lambda_E\log 2)=O(q)$. The extra rows and columns cost $O(qH)$ and $H=O(1+u+\log(d_E/q))$ by Definition~\ref{def:26-2-filtration}.
\end{proof}

\section{Recovering ranks on layers}\label{sec:pp-26-3}
We use the ideal quotients $M_j$ of \eqref{eq:27-measured} to recover ranks on layers of $F$. The matrix quotients have width two since a matrix acting on a layer of width one can move a nonzero row past the next integer threshold.

\begin{lemma}\label{lem:26-3-multiplication}
For $Z\in A$ write $Z_L$ and $Z_R$ for left and right multiplication by $Z$. On the minimizing flags,
\[
 \begin{aligned}
  \sum_{h\Ge1} \operatorname{rank}_{F_{\Ge h}/F_{\Ge h+1}} Z
        &\Le\sum_{j\Ge0} b_j\operatorname{rank}_{M_j} Z_L,\\
  \sum_{h\Ge1} \operatorname{rank}_{(F^*)_{\Ge h}/(F^*)_{\Ge h+1}} Z^*
        &\Le\sum_{j\Ge0} b_j\operatorname{rank}_{M_j} Z_R.
 \end{aligned}
\]
All indices are integers, and $Z^*$ denotes the dual endomorphism.
\end{lemma}
\begin{proof}
The indicated maps preserve the flags by Lemma~\ref{lem:26-2-optimum}. In each row layer $[h,h+1)$ with $h\Ge1$ take a basis adapted to the finer flag and to the kernel of $Z$ on this layer. Mark the row vectors outside the kernel. Thus the number of marked vectors is the left side of the first inequality.

On the matrix layer $[j,j+1)$ use a basis adapted to the finer flag and to
\[
 \operatorname{im}\bigl(
  \{b\in A_{\Ge j}:Zb\in A_{\Ge j+2}\}
                         \to A_{\Ge j}/A_{\Ge j+1}\bigr).
\]
For the vectors in this image use lifts $b_l$ with $Zb_l\in A_{\Ge j+2}$. Such a lift retains its weight in $[j,j+1)$ since lifts differ in $A_{\Ge j+1}$. Call the other vectors of this layer exceptional. Their number is at most $\operatorname{rank}_{M_j} Z_L$.

Consider a nonzero coefficient of $b_l$ in a marked row $i$ and column $c$ at which $u_l=s_i+t_c$. Every nonzero entry in that column has row weight at least $s_i$ by feasibility. For $h=\lfloor s_i\rfloor$ the projection of this column to the row layer $[h,h+1)$ is outside the kernel of $Z$, since its coordinate at the marked row is nonzero. Thus $Zb_l$ has in this column a nonzero entry with row and column weights summing to less than
\[
 h+1+t_c\Le u_l+1<j+2,\qquad j=\lfloor u_l\rfloor.
\]
Thus $Zb_l\notin A_{\Ge j+2}$ and $b_l$ is exceptional.

Decrease all marked row weights and all positive exceptional matrix weights by the same sufficiently small amount. All tight constraints on a marked row are covered, since there $u_l\Ge1$. The remaining strict constraints have positive slack. The row cost saved per unit decrease is at least one per mark. The matrix cost derivative per exceptional vector is at most $b_j$ on its layer. Optimality gives the first inequality. Interchange the two tensor factors to obtain the second.
\end{proof}

\begin{lemma}\label{lem:26-3-layers}
Some flag on $F$ of length $O(u)$ invariant under the group and both sides has layers $G$ with
\[
 \sum_G s_{A_G}(y)
       \Le4L_A(y)+4d_E e^{-7u}\qquad(y\in\Gamma).
\]
\end{lemma}
\begin{proof}
Let $W=F_{\Ge1}$ and $U=((F^*)_{\Ge1})^\circ$ for the minimizing flags. Consider
\[
 0\Le W\Le W+U\Le F.
\]
All spaces are invariant by Lemma~\ref{lem:26-2-optimum}. Every matrix in $A_{\Ge2}$ sends $U$ into $W$. Thus on $(W+U)/W$ the image algebra has dimension at most the number of matrix weights below two, which is at most
\[
 4\lambda_E m_A(A)\Le4.4\lambda_E\dim F
    \Le4.4n^2 e^{-6u}<(ne^{-u})^2,
\]
by \eqref{eq:weighted-mass}. A nontrivial simple constituent would have dimension at least $ne^{-u}$ by Lemma~\ref{lem:26-1-modules}. The algebra would map onto its full matrix algebra by the irreducible matrix algebra theorem over the algebraic closure, as proved in Lemma~\ref{lem:24-1-trace-test}. Hence all constituents are trivial. The side acts through a unitriangular group and is perfect, so it acts trivially. All matrices in the image are scalar, giving zero contribution to $s$.

Refine $W$ by its integer thresholds and the last quotient using the dual of the intersection flag on $(W+U)^\circ\Le(F^*)_{\Ge1}$. For $a\in A$ put $Z=a-T_y a$. For $b\in A$,
\[
 \begin{aligned}
  Zb&=(I-T_y)(ab)+(T_y a)(T_y b-b),\\
  bZ&=(I-T_y)(ba)+(T_y b-b)(T_y a).
 \end{aligned}
\]
Multiplication descends to every $M_j$ because its defining spaces are ideals. Each of $Z_L,Z_R$ therefore has rank at most $2\operatorname{rank}_{M_j}(T_y-I)$ there. Apply Lemma~\ref{lem:26-3-multiplication} to the two ends, where restriction to the dual intersection flag can only reduce the ranks. Use the simultaneous choice of a maximizing $a$ in Lemma~\ref{lem:26-1-flags} to get the bound $4L_A(y)$ before shortening.

Set $h_*=\lceil20u\rceil$. Decrease all row weights at least $h_*$ by a common sufficiently small amount, and decrease all matrix weights at least $h_*$ by the same amount. This is feasible since tight constraints at those rows involve only such matrix weights. The derivative at the optimum gives
\[
 \dim F_{\Ge h_*}\Le n^2 2^{-h_*}/\lambda_E
                      \Le 2d_E e^{-7u}.
\]
Here $20\log 2-6>7$. The same holds for the column flag. On each end keep the part at and above $h_*$ as one layer. Its dimension bounds its new contribution, giving the stated inequality and length.
\end{proof}

\section{A sum of difference spaces}\label{sec:pp-26-4}
Consider a sequence of restrictions within one level, with the input family fixed. At each of certain restrictions we record an element $x_i$ centralizing the next perfect subgroup on lifting. We call these restrictions \emph{charged}. For each space and each side we bound the maximum matrix rank in the sum of all preceding difference spaces. The proof uses a minor evaluated at points chosen two at a time, with each pair of choices depending on the later choices.

\begin{lemma}\label{lem:26-4-multiplicity}
Let $E_i$ be finite dimensional spaces over an infinite field, $v_i\in E_i$, $1\Le i\Le m$. For independent uniform bits $\epsilon_i$ let
\[
 Z_i=b_i(\epsilon_{i+1},\ldots,\epsilon_m)+\epsilon_i v_i,
\]
for arbitrary functions $b_i$ into $E_i$. For a polynomial $P$ separately homogeneous of degrees $a_i$ with $P(v_1,\ldots,v_m)\ne0$ we have
\begin{equation}\label{eq:two-point-multiplicity}
 \mathbb E\operatorname{mult}_{(Z_i)}P\Le\tfrac12\sum_i a_i,
\end{equation}
where the multiplicity at $z$ is the least total degree in the nonzero expansion $P(z+u)$ in new variables $u$.
\end{lemma}
\begin{proof}
Induct on $m$, starting with a nonzero constant. Write $Q(z)=P(v_1,z)$ on the tail and fix the tail bits with resulting point $z$. Let $l=\operatorname{mult}_z Q$ and choose a nonzero coefficient of a monomial $u^\beta$ of degree $l$ in $Q(z+u)$. The coefficient $R(x)$ of $u^\beta$ in $P(b_1+xv_1,z+u)$ has degree exactly $a_1$, with this nonzero leading coefficient by homogeneity. At $e=0,1$,
\[
 \operatorname{mult}_{(b_1+ev_1,z)}P\Le l+\operatorname{mult}_e R.
\]
Indeed the substitution on the first space is linear in the perturbation from this point and cannot lower the least degree. The two multiplicities of $R$ sum to at most $a_1$, so conditional averaging gives at most $l+a_1/2$. Apply induction to $Q$.
\end{proof}

\begin{corollary}\label{cor:26-4-two-values}
For matrices $Z_i,v_i$ of a common shape as in Lemma~\ref{lem:26-4-multiplicity}, suppose $\operatorname{rank}\sum_i c_i Z_i\Le r$ for every bit string and all scalars $c_i$. Then $\operatorname{rank}\sum_i v_i\Le2r$.
\end{corollary}
\begin{proof}
If the latter rank is $l>0$, take an $l$-minor nonzero at $\sum_i v_i$. Evaluate this minor at $\sum_i c_i V_i$ in matrix variables $V_i$. A coefficient of a monomial $\prod_i c_i^{a_i}$ remains nonzero at the $v_i$. This coefficient is separately homogeneous of degrees $a_i$ with sum $l$. At each realization $Z_i$, for all $c_i$ the minor vanishes to order at least $l-r$ in the perturbation matrices by expansion in columns. Since the field is infinite the same holds for every coefficient. Apply \eqref{eq:two-point-multiplicity} to get $l-r\Le l/2$.
\end{proof}

\begin{definition}\label{def:26-4-history}
Start at a level with rank bound $\rho$. Fix the spaces $E$ throughout this sequence. Use $i$ to number the charged restrictions. Let $\Gamma_i$ be the subgroup before the $i$-th such restriction, and $\Delta_i\Le\Gamma_i$ the resulting subgroup. We allow arbitrary further restrictions before $\Gamma_{i+1}\Le\Delta_i$. Each $\Gamma_i$ is a subgroup of the original input group. Use $A_{i,E,s}$ for the two image algebras at $\Gamma_i$, with the actions restricted to $\widehat P_{\Gamma_i}$. Write $T_y$ for conjugation on the ambient endomorphism space.

At the $i$-th restriction there is $x_i\in\Gamma_i$ whose lifts centralize $\widehat P_{\Delta_i}$. This is the only centralization required. For arbitrary choices $y_i=x_i^{g_i}$ with $g_i\in\Delta_i$, put
\[
 D_{i,E,s}=(T_{y_i}-I)A_{i,E,s},\qquad
 B_{i,E,s}=\sum_{l<i}D_{l,E,s}.
\]
We also use $B_{m+1,E,s}$ after a sequence of $m$ charges, with $\Gamma_{m+1}=\Delta_m$ if there are no intervening restrictions. The conjugation by $y_i$ fixes the image algebras at $\Delta_i$ pointwise by Lemma~\ref{lem:26-1-equality} and normality of $\widehat P_{\Delta_i}$.
\end{definition}

\begin{lemma}\label{lem:26-4-total}
At each prefix we have
\begin{equation}\label{eq:prefix-rank}
 \sum_{E,s}a_E\operatorname{urk} B_{i,E,s}\Le 2\rho.
\end{equation}
Moreover all the earlier $B_{l,E,s}$, $l\Le i$, are closed under independent left and right multiplication by $A_{i,E,s}$.
\end{lemma}
\begin{proof}
For the bound take a prefix of $m$ charges. In each block $(E,s)$ choose $a_{l,E,s}'\in A_{l,E,s}$ for $1\Le l\Le m$ such that the sum of $v_{l,E,s}=(T_{y_l}-I)a_{l,E,s}'$ has maximum rank in $B_{m+1,E,s}$. For a bit string put
\[
 z=y_1^{\epsilon_1}\cdots y_m^{\epsilon_m},\qquad
 g_l'=y_{l+1}^{\epsilon_{l+1}}\cdots y_m^{\epsilon_m}.
\]
For a single block suppress $E,s$. Since $g_l'\in\Gamma_l$ the matrix $T_{g_l'}^{-1}a_l'$ belongs to $A_l$. All earlier $T_{y_h}$ fix $A_l$ pointwise. Hence
\[
 (T_z-I)T_{g_l'}^{-1}a_l'
          =a_l'-T_{g_l'}^{-1}a_l'+\epsilon_l v_l.
\]
The first two terms on the right depend only on the suffix. Clear the weights by a common denominator $N$ and use $Na_E$ copies of each block. For any linear combination over $l$ the block on the left is $T_z-I$ applied to a matrix in the input algebra. The rank on the direct sum is bounded by $N\rho$ by \eqref{eq:rank-input}, since $z$ lies in the input group. Apply Corollary~\ref{cor:26-4-two-values} and divide by $N$. This proves the estimate for arbitrary prefixes.

For $h<i$ every $b\in A_i$ belongs to $A_h$ and is fixed by $T_{y_h}$. Thus left or right multiplication by $b$ takes $D_h$ into $D_h$. This proves the remaining assertion.
\end{proof}

\section{Increasing covers by rows and columns}\label{sec:pp-26-5}
A matrix of maximum rank in a matrix space gives a choice of rows and columns covering that space, as in the proof of Lemma~\ref{lem:26-2-mass}. As the space increases we need the covering subspaces to increase as well, with each choice determined by the preceding spaces and equivariant under changes of basis. We construct weighted flags first and then take their subspaces of weight at least $1/2$.

\leavevmode\phantomsection\label{def:26-5-pairing}%
For this calculation we allow arbitrary real weights. A pair $a$ of weighted flags is given on $E$ and $E^*$. Write $\operatorname{tr}a$ for the sum of all its weights, $\norm{a}^2$ for the sum of their squares, and $\mathbf1$ for weight one on both spaces. For two pairs $a,b$, write $\langle a,b\rangle$ for the sum of the products of corresponding weights in common adapted bases. It is independent of the bases by the intersection description in Lemma~\ref{lem:26-1-flags}. Sums of weight lists in a specified basis are always taken in that basis.

\begin{lemma}\label{lem:26-5-concave}
In any fixed bases, with the weights of $a$ as variables, the function $\langle a,b\rangle$ for fixed $b$ is concave and positively homogeneous.
\end{lemma}
\begin{proof}
On either space $b$ is the sum of a constant weight and a nonnegative combination of weight-one flags of nested subspaces. In a basis adapted to both flags the corresponding pairings add. For a subspace $S$ of dimension $r$ with weight one and zero elsewhere we have
\[
 \langle a,S\rangle
   =\min_I\sum_{i\in I}a_i,
\]
where $I$ ranges over sets of $r$ coordinate functionals independent on $S$. Indeed, scan the functionals by nondecreasing weight, retaining each that increases the span on $S$. The number retained below $c$ is $r-\dim(S\cap E_{\Ge c}^a)$ on the space in question. These are exactly the counts in a common adapted basis. They are maximal at every threshold among independent choices, giving the formula. A minimum of linear functions has the required properties.
\end{proof}

\begin{lemma}\label{lem:26-5-cover}
Let $0=B_1\Le B_2\Le\cdots\Le B_m\Le E\otimes E^*$ be matrix spaces. There exist increasing $L_i\Le E$ and $L_i'\Le E^*$, chosen using just $B_1,\ldots,B_i$, such that
\begin{equation}\label{eq:prefix-cover}
 \begin{gathered}
 L_1=L_1'=0,\qquad
 B_i\subseteq L_i\otimes E^*+E\otimes L_i',\\
                  \dim L_i+\dim L_i'\Le8\operatorname{urk}B_i.
 \end{gathered}
\end{equation}
The choices are equivariant for independent invertible transformations of the two tensor factors.
\end{lemma}
\begin{proof}
Start with the two zero weight lists at $i=1$. Given the previous pair $a^-$, minimize
\[
 \norm{a}^2+\norm{a^-}^2-2\langle a,a^-\rangle,
\]
over pairs $a$ for which every nonzero position of $B_i$ has sum of weights at least one. This means that $B_i$ lies in the tensor filtration at one, independently of adapted bases. To see existence use bases adapted to both $a^-$ and the candidate $a$. There are only finitely many patterns of positions and permutations of the old weights. In each realized pattern fix such bases. The problem there is squared Euclidean distance to a nonempty closed polyhedron. For uniqueness, in bases adapted to two minimizers their average is feasible, and the objective is strictly convex by Lemma~\ref{lem:26-5-concave}. This also proves equivariance.

In bases common with the previous flags no new weight is smaller than its old value. Raising such a weight to its previous value would preserve feasibility and strictly decrease the objective. All weights are therefore nonnegative and each threshold space increases. By induction all weights are at most one since truncating at one is now feasible and moves a larger weight closer to its previous value.

Fix a final index $t$ for this calculation. Take a matrix $b$ of maximum rank in $B_t$. Give weight one to $\operatorname{im}b$ and $(\ker b)^\circ$, zero elsewhere, to form the pair $\eta$. By the minor argument in Lemma~\ref{lem:26-2-mass}, $\eta$ is feasible for every $i\Le t$ and $\operatorname{tr}\eta=2\operatorname{urk}B_t$. In bases adapted to $a,\eta$ consider $a+h(2\eta-\mathbf1)$ for $h>0$. At each active position the sum of tensor weights does not decrease. By superadditivity from Lemma~\ref{lem:26-5-concave} and linearity for constant shifts, the pairing with $a^-$ increases by at least
\[
 h(2\langle\eta,a^-\rangle-\operatorname{tr}a^-).
\]
Thus the objective changes by a nonnegative amount bounded above by
\[
 2h(2\langle a,\eta\rangle-\operatorname{tr}a
            -2\langle a^-,\eta\rangle+\operatorname{tr}a^-)+O(h^2).
\]
Divide by $2h$ and let $h\downarrow0$. Summing to step $t$ gives
\[
 \operatorname{tr}a^{(t)}\Le2\langle a^{(t)},\eta\rangle\Le2\operatorname{tr}\eta.
\]
No common basis for three flags was needed.

Take the two spaces of weights at least $1/2$ at each step. The filtration condition gives the cover and the trace bound gives the asserted total dimension.
\end{proof}

\begin{lemma}\label{lem:26-5-deterministic}
Let $V,V'$ be finite dimensional. For a random subspace $D\Le V$ with finite support let $C(D)$ be the largest maximizer under inclusion of
\[
 \mathbb E\dim(L\cap D)-\tfrac14\dim L.
\]
This space exists, is equivariant under change of basis, satisfies $\dim C(D)\Le4\mathbb E\dim D$ and increases under pointwise enlargement of $D$. Let $D'\Le V'$ also have finite support on the same probability space. For a fixed tensor $b\in V\otimes V'$, write $r_{L,L'}(b)$ for its rank in $(V/L)\otimes(V'/L')$. Then
\begin{equation}\label{eq:deterministic-cover}
 r_{C(D),C(D')}(b)\Le2\mathbb E r_{D,D'}(b).
\end{equation}
\end{lemma}
\begin{proof}
The objective has finitely many values and is supermodular. For each fixed $D$, the sum of the two intersections with $D$ is contained in the intersection of the sum with $D$. The intersection of the two intersections is exact. Thus sums of maximizers are maximizers, giving the largest one by finite dimension. Equivariance follows by uniqueness and the dimension bound by comparison with zero.

On replacing $D$ by a larger random subspace $D_1$, the change in objective is increasing in $L$, since it is the expected dimension of the image of $L\cap D_1$ modulo $D$. Apply supermodularity to the two maximizers and add this increasing difference to deduce that their sum maximizes the new objective.

Write $C=C(D)$ and $\bar D=(D+C)/C$. For any fixed $F\Le V/C$, comparison of its preimage with $C$ gives $\mathbb E\dim(F\cap\bar D)\Le\dim F/4$.

In the tensor product of the two deterministic quotients, removing the further spaces $\bar D,\bar D'$ costs at most the sum of their intersection dimensions with the fixed column and row spaces. Indeed, each quotient reduces the rank by its intersection dimension on the corresponding support, and taking a quotient on one side only shrinks the other support. In expectation this costs at most half the initial rank. The final tensor is a quotient of the one modulo $D,D'$, so no independence is needed.
\end{proof}

\section{The total rank over the restrictions}\label{sec:pp-26-6}
The previous two sections control sums of matrix differences. We now make the test at a new restriction depend only on the preceding subgroups and witnesses. A flag with three layers separates the estimate into two parts. On the middle layer we count the increase of a cover. On the two ends we use the decrease in the minimum cost from Section~\ref{sec:pp-26-2}.

\begin{definition}\label{def:26-6-test}
Before the $i$-th charge, take independent uniform $g_l\in\Delta_l$ for $l<i$ in the construction of Definition~\ref{def:26-4-history}. In each block $(E,s)$ form the two covers $L_i,L_i'$ for the prefix $B_1,\ldots,B_i$ by Lemma~\ref{lem:26-5-cover}. From their laws set
\[
 W_i=C(L_i),\qquad U_i=C(L_i')^\circ,
\]
as in Lemma~\ref{lem:26-5-deterministic}. At index $i$ use the layers $F$ of
\[
 0\Le W_i\cap U_i\Le U_i\Le E.
\]
The spaces here are deterministic. Write $A_{i,F}$ for the image of the current side on a layer. Define
\[
 \ell_i(y)=\sum_{E,s}a_E\sum_{F} L_{A_{i,F}}(y),
\]
using $\lambda_E$ throughout. The two ends are $W_i\cap U_i$ and $E/U_i$, even when either is zero. The middle layer is $U_i/(W_i\cap U_i)$. Omit zero layers from the sum. Changes of group or letters without a charge leave this choice of $W_i,U_i$ in place and use the current algebras. Before the first charge, $W_1=0$ and $U_1=E$.

Fix the preceding triples $(\Gamma_l,x_l,\Delta_l)_{l<i}$ and the current subgroup $\Gamma_i$. The conjugators $g_1,\ldots,g_{i-1}$ enter the test only through their joint law. No actual restriction or witness depends on any realization. In particular one can fix a history first and then average over a product of uniform measures without conditioning on the choice of restrictions.
\end{definition}

\begin{lemma}\label{lem:26-6-invariant}
The spaces $W_i$ increase and $U_i$ decrease in each block. Both are invariant under the current group and both sides. Moreover
\[
 \sum_{E,s}a_E(\dim W_i+\operatorname{codim}U_i)\Le64\rho ,
         \qquad \ell_i(y)\Le16\rho\quad(y\in\Gamma_i).
\]
The function $\ell_i$ is a weighted sum of ranks $\operatorname{rank}_{M_\nu}(T_{\nu,y}-I)$ in genuine linear representations of $\Gamma_i$. With their weights denoted by $\omega_\nu$,
\[
 \sum_\nu\omega_\nu\dim M_\nu\Le14n.
\]
When the group is equipped with a current action, these operators at small parent displacement are determined by the current labels as in Lemma~\ref{lem:26-1-equality}.
\end{lemma}
\begin{proof}
Each realized prefix is closed under independent multiplication by the current side by Lemma~\ref{lem:26-4-total}. The distribution of the whole prefix is invariant under conjugation by the current group because $\Gamma_i\Le\Delta_l$ for each $l<i$ and these earlier conjugators were chosen independently. Thus Lemmas~\ref{lem:26-5-cover} and~\ref{lem:26-5-deterministic} give invariance under the group and the chosen side. Use Lemma~\ref{lem:26-1-modules} for the other side. The same two lemmas give monotonicity and the bound $4\cdot8\cdot2\rho$ by \eqref{eq:prefix-rank}.

For each side the sum of the three maxima $s_{A_{i,F}}(y)$ is at most the maximum on the initial space, by the simultaneous minor argument in Lemma~\ref{lem:26-1-flags} and inclusion of algebras. Use \eqref{eq:27-ranks} and \eqref{eq:rank-input}. Each measured rank comes from an invariant ideal quotient with scalar kernel acting trivially by Lemma~\ref{lem:26-1-modules}. The dimension sum is at most $7$ times the weighted dimension per side, proving the last bound.
\end{proof}

\begin{proposition}\label{prop:26-6-sum}
For $m$ successive charged restrictions as above,
\[
 \sum_{i=1}^m\ell_i(x_i)
            \ll \rho\bigl(1+u+\log(2+mn/\rho)\bigr).
\]
In particular if $\ell_i(x_i)>\sigma\rho$ at every charge, then
\begin{equation}\label{eq:27-charges}
 m\ll u/\sigma=O(K^{.5001004}).
\end{equation}
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{Middle layers.} For the fixed history take the product of the uniform laws on $\Delta_1,\ldots,\Delta_m$ and use its prefixes throughout. Fix the current conjugate $y_i$ and an arbitrary $b\in D_{i,E,s}$ for this choice. As a member of the current algebra $b$ preserves the deterministic $W_i,U_i$. Its rank on $U_i/(W_i\cap U_i)$ is exactly $r_{W_i,U_i^\circ}(b)$ in the notation of Lemma~\ref{lem:26-5-deterministic}. Apply \eqref{eq:deterministic-cover} with expectation over the earlier choices only. For every realization one has
\[
 r_{L_i,L_i'}(b)\Le
     \dim L_{i+1}-\dim L_i+\dim L_{i+1}'-\dim L_i',
\]
since the expanded cover kills $b$ and a quotient loses at most the dimensions removed. Hence twice the expected right side bounds the maximum middle rank. It is legitimate to maximize before averaging over $y_i$ since the right side is independent of $b$. The maximum equals the one for $x_i$ by conjugation invariance under $\Delta_i$. Now average over $g_i$ as well. Weighted summation telescopes to at most $32\rho$ by \eqref{eq:prefix-cover} and \eqref{eq:prefix-rank}. The total measured middle contribution is at most $16\cdot32\rho$ by Lemma~\ref{lem:26-2-decrease}.

\noindent\textup{(2)}\enspace \emph{Changing the algebras.} At the ends use
\[
 \Psi_i=\sum_{E,s}a_E\sum_{F\ \mathrm{an\ end}}\Psi_E(A_{i,F};F).
\]
It is initially zero. First keep the flags and restrict the algebras to the next subgroup. The lifts of $x_i$ centralize its perfect subgroup. By Lemma~\ref{lem:26-1-equality} and \eqref{eq:27-drop} the potential drops by at least the measured end contribution divided by $6\log 2$. Any further uncharged restriction before the new test can only decrease the potential.

\noindent\textup{(3)}\enspace \emph{Changing the flags.} With the restricted algebra, the old and new first layers have the common invariant subspace $W_i\cap U_{i+1}$. Its codimension in the new first layer is at most $\dim W_{i+1}-\dim W_i$. The old last layer is a quotient of the new last layer, of kernel dimension $\dim U_i-\dim U_{i+1}$. Use Lemma~\ref{lem:26-2-change} on both comparisons. The weighted sum $q_*$ of all these added dimensions $q$, over both ends, all blocks and all updates, is at most $64\rho$ by Lemma~\ref{lem:26-6-invariant}. We include the final update using $\Delta_m$.

The sum of all potential increases is at most a constant times
\[
 q_*(1+u)+\sum_{i,E,s,F}a_E q\log(d_E/q).
\]
Ignoring zero terms and applying concavity with weights $a_E q/q_*$ bounds the logarithmic sum by $q_*\log(4mn/q_*)$ when $q_*>0$. This is $O(\rho(1+\log(2+mn/\rho)))$ by setting $z=q_*/\rho$ and bounding $z\log(1/z)$ above for $0<z\Le64$. The potential stays nonnegative. With steps~1 and 2 this proves the first assertion.

\noindent\textup{(4)}\enspace \emph{Number of charges.} For $m\Le\lceil K^2\rceil$ the logarithm in the result is $O(\log K)=o(u)$ since $\rho\Ge nK^{-3}$. Thus $m\ll u/\sigma=o(K^2)$ if every charge is above the threshold. Applying this to prefixes rules out reaching the cutoff. To get the displayed power use $u=O(K^{.5001})$ and $\sigma=K^{-.4t}$ with $t=10^{-6}$.
\end{proof}

\section{The two types of restriction}\label{sec:pp-26-7}
For a single step we isolate the properties of $\ell_i$ needed to choose a restriction. A single element with large rank can certify a charged restriction. A bound on the rank throughout a word ball leads to another possibility, in which we pass to subquotients with trivial action of the new centralizer.

\begin{definition}\label{def:26-7-trial}
Assume $\log n>20a$. Take $0\Le j<J_*$, $\rho=\rho_j$ and a position $(\Gamma,N)$ with standard table $Y=Y(r)$ generating $\Gamma$ at a radius $1\Le r\Le X^2$. Use the current labels $\Sigma=\alpha_\Gamma(Y)$, $f=\log|\Sigma|$, and require
\[
 Y\subseteq V_{X^{25}},\qquad f\Ge h e^{-4L_-}.
\]
A trial uses a finite sum
\[
 \ell(y)=\sum_\nu\omega_\nu\operatorname{rank}(T_{\nu,y}-I),
\]
with weights that are integral powers of two and genuine linear representations of $\Gamma$ over the algebraic closure of the defining field. Write $M_\nu$ for their spaces. Require
\[
 \omega_\nu\Ge n^{-15(j+1)},\qquad
       \sum_\nu \omega_\nu\dim M_\nu\Le14n.
\]
We allow an empty sum. We require that on $\Gamma\cap V_{X^{F+10}}$ each operator be determined by the label $\alpha_\Gamma(y)$. In particular $\ell$ is defined on $\Sigma^U$ by lifting to $Y^U$, since $U=M^{50000}<X$ eventually. The function $\ell$ on $\Gamma$ is invariant under inversion and conjugation. For labels we use this invariance when the lifts and their inverses or conjugates stay in the indicated domain. Recall that $F=100$. A group element or short label is \emph{high} if $\ell>\sigma\rho$, and \emph{low} otherwise.

The function in Definition~\ref{def:26-6-test} satisfies all the requirements on the rank function by Lemma~\ref{lem:26-6-invariant} and the individual weight bound in Definition~\ref{def:26-2-measured}. Indeed $X^{F+10}<DX^{-7\mathscr R}/2$ by Lemma~\ref{lem:25-1-size}.
\end{definition}

\begin{definition}\label{def:26-7-step}
A step from a trial is determined by an actual symmetric generating set $Z'$ of a subgroup $H\Le\Gamma$ such that
\[
 1\in Y_N\subseteq Z'\subseteq Y^U,\qquad
  f'=\log|\alpha_H Z'|\Ge f K^{-20}.
\]
In particular $N\Le H$ and $Z'\subseteq V_{X^{26}}$. At least one of the following must hold.
\begin{enumerate}
\item There is an $x\in\Gamma$ with $\ell(x)>\sigma\rho$ and $[x,H]\subseteq C_\Gamma(P_\Gamma)$.
\item We have $\ell(z)\Le\kappa\rho/8$ on $(Z')^M$.
\end{enumerate}
We call these a high step and a low step respectively. In the first case the lifts of $x$ centralize $\widehat P_H$ by Corollary~\ref{cor:25-5-commute}. In particular it suffices that a high $x\in Y^{L'}$ has label centralizing $\alpha_\Gamma(Z')$. Indeed all the corresponding words have parent displacement at most $X^{26}$ by Definition~\ref{def:25-1-scales}, so the short commutator condition in that corollary applies.
\end{definition}

\leavevmode\phantomsection\label{def:26-7-reduced}%
Use the test $\ell_i$ of Definition~\ref{def:26-6-test} and a low step with new group $H$ and generators $Z'$. Write $M_\nu$ for its measured ideal quotients before the step, with actions $T_{\nu}$, and set
\[
 \mathcal C=C_H(P_H).
\]
A reduction consists of flags $0\Le C_\nu\Le U_\nu\Le M_\nu$ invariant under the restricted action and both independent actions of $\widehat P_H$, with
\[
 \sum_\nu\omega_\nu(\dim C_\nu+\operatorname{codim}U_\nu)
                     \Le16\sigma\rho,\qquad
             D_\nu=U_\nu/C_\nu,\qquad T_\nu(\mathcal C)|_{D_\nu}=1.
\]
The independent actions on an ideal quotient are the left and right multiplications of Lemma~\ref{lem:26-1-modules}, restricted by Lemma~\ref{lem:25-5-normal}.

\begin{lemma}\label{lem:26-7-reduce}
For the test $\ell_i$, a high step can be charged as in Definition~\ref{def:26-4-history}. After a low step, either the restriction admits a charge with $\ell_i(x_i)>\sigma\rho$ or there is a reduction. In a reduction the operators on all $D_\nu$ for elements of $H$ are determined by $\alpha_H$ at parent displacement at most $DX^{-7\mathscr R}/2$. The action of $H$ on each $D_\nu$ factors through $H/N_H$ for any soluble normal subgroup $N_H$ of $H$ generated in $V_{X^{25}}$.
\end{lemma}
\begin{proof}
For a high step use Corollary~\ref{cor:25-5-commute}. If $\ell_i(x_i)>\sigma\rho$ for any $x_i\in\mathcal C$ in a low step, charge it. Every lift centralizes $\widehat P_H$ by perfectness as in Lemma~\ref{lem:25-5-kernel}. The element is used only for the charge and may have arbitrary length. This argument requires no high step with this witness.

Otherwise fix $\nu$, suppress the index and on $M_\nu$ minimize over arbitrary subspaces $W,U$ the function
\[
 \frac{\dim W+\operatorname{codim}U}{8}
         +\mathbb E_{g\in\mathcal C}\operatorname{rank}
                      (P_W(T_g-I)|_U),
\]
with $P_W$ the quotient modulo $W$ and $g$ uniform. There are finitely many values. The function is submodular in the two coordinates by the rank identity in Lemma~\ref{lem:113-stable-minima}. Hence there is a unique largest minimizing pair. Conjugation by $H$ permutes $\mathcal C$ by normality, so the pair is invariant under the action of $H$. The independent actions of $\widehat P_H$ commute with the operators of $\mathcal C$ by equivariance and centralization on the cover. They also preserve both subspaces. With $C=W\cap U$, comparison with $(0,M_\nu)$ gives the required size bound after weighted summation, even with $8$ in place of $16$.

On $D=U/C$ write $b_g=T_g-I$. Its rank equals the rectangular rank in the objective. For any fixed subspace $F\Le D$, enlarge $W$ by the inverse image of $F$ in $U$. The dimension penalty increases by $\dim F/8$ and the rank drops by $\dim(F\cap\operatorname{im}b_g)$. Thus the expected intersection dimension is at most $\dim F/8$.

For $F'\Le D^*$ shrink $U$ to the inverse image of $(F')^\circ$. Restriction of rows to this space kills their intersection with $F'$, so the same argument bounds its expected dimension by $\dim F'/8$. By Lemma~\ref{lem:111-rank-difference}, for each $c\in\mathcal C$,
\[
 \mathbb E_g\operatorname{rank}(b_g-b_c)
      \Ge\mathbb E_g\operatorname{rank}b_g+\tfrac34\operatorname{rank} b_c.
\]
Multiplying on the left by $T_c^{-1}$ gives the expected rank of $b_{c^{-1}g}$, so $b_c=0$. Thus $\mathcal C$ acts trivially on each $D_\nu$.

Elements with equal labels in the stated range have difference of displacement at most $DX^{-7\mathscr R}$. This difference lies in $\mathcal C$ by Lemma~\ref{lem:25-5-kernel} applied to $H$ with its generators $Z'\subseteq V_{X^{26}}$. The specified generators of $N_H$ have identity label since $N_H\Le\operatorname{Rad}H$. Each is therefore trivial on every $D_\nu$, as is $N_H$ itself. No such triviality on the full $M_\nu$ is needed.
\end{proof}
\chapter{Reducing the rank bound}\label{ch:compression}
At level $j$ we have a rank bound $\rho_j$. A low step gives a substantially smaller bound on a word ball, but the input to level $j+1$ requires a bound on an entire subgroup. Moreover we must be able to return from an element of that subgroup to an element of the original group without losing the rank saving.

We will use a short list of elements, the probes, chosen before we vary the radius of the quotient ball. If a probe has many distinct conjugates in the action on the selected factors, we use them to construct a subgroup on which the new rank bound holds. Otherwise we centralize the probes in this action and use their images and row spaces to define a new family of representations. In each case we give the estimate needed in the reverse direction.

\section{Products of low rank}\label{sec:pp-27-1}
We start with the weighted rank function of a trial as in Definition~\ref{def:26-7-trial}. We will apply the results of Chapter~\ref{sec:rank} to one direct sum with integer multiplicities. The dimension stays small because $J_*$ is fixed and the parameter $X$ of \eqref{eq:25-scale} grows faster than every fixed power of $Z_b$.

\begin{lemma}\label{lem:27-1-integer}
In a trial, there is a positive integer $N_{\mathrm{den}}\Le2n^{15(j+1)}$ such that the rank function multiplied by $N_{\mathrm{den}}$ is the rank after subtracting the identity on a direct sum of dimension
\begin{equation}\label{eq:28-dim}
 d\Le14N_{\mathrm{den}}n\Le28 Z_b^{15(J_*+1)+1}=X^{o(1)}.
\end{equation}
The same holds after replacing the summands by invariant subquotients under a subgroup.
\end{lemma}
\begin{proof}
Take $N_{\mathrm{den}}=2^{\lceil15(j+1)\log_2 n\rceil}$. Every $N_{\mathrm{den}}\omega_\nu$ is a positive integer and gives the corresponding multiplicity. Use $n\Le Z_b$ from Definition~\ref{def:25-1-weight}. Finally $J_*$ is fixed and $\log Z_b/K\to0$.
\end{proof}

\begin{lemma}\label{lem:27-1-low}
In a trial suppose $f\to\infty$ and $\log|\Sigma^U|\Le2f$. Let $\varnothing\ne\mathcal D\subseteq\Sigma^{L'}$ consist of low labels. There is a nonempty $\mathcal D'\subseteq\mathcal D$ with $\log|\mathcal D'|\Ge\log|\mathcal D|-o(f)$ such that
\[
 \ell(x)\Le\kappa\rho/8
        \quad\Bigl(x\in
         \bigl(\bigl((\mathcal D')^{-1}\mathcal D'\bigr)^{\Sigma^{\mathcal M}}\bigr)^{\mathcal M}
                       \Bigr).
\]
One may conjugate the $\mathcal M$ factors independently by elements of $\Sigma^{\mathcal M}$. The estimate holds on all lifts in $Y^U$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:27-1-integer} and put $p=N_{\mathrm{den}}\sigma\rho$, $r=N_{\mathrm{den}}\kappa\rho/8$. If $d\Le r$, take $\mathcal D'=\mathcal D$. Otherwise
\[
 dK^{-10}\Le p<r<d,\qquad
 p/r=8K^{-.1t}\longrightarrow0,
\]
since $\rho\Ge nK^{-3}$ and $d\Le14N_{\mathrm{den}}n$. Form the group generated by the pairs $(\alpha_\Gamma(y),T_y)$ for $y\in Y$ with the direct sum representation. For all lengths up to $U$ projection to the labels is bijective on the corresponding balls by Definition~\ref{def:26-7-trial}. This provides the same volume bound and well-defined lifts of $\mathcal D$.

Apply Lemma~\ref{lem:105-rank-compression} with $X'=X$, word parameter $\mathcal M$, initial radius $L'$ and outer radius $U$. Indeed $d\Le X$, $\log\mathcal M\Ge(\log K)^5$ and $L'\mathcal M^{20000}\Le M^{40001.5}<U$. The loss in log size is at most
\[
 1+2\cdot10^{11}(p/r)\log(e r/p)f=o(f).
\]
Project the resulting subset back to the labels. All the displayed products have length at most $\mathcal M(2L'+2\mathcal M)\Le U$. All lifts of length at most $U$ with the same label have the same matrices, even when the labels permute the factors. Divide the resulting rank bound by $N_{\mathrm{den}}$.
\end{proof}

\section{Passing from a sample to a subgroup}\label{sec:pp-27-2}
After the reduction of Section~\ref{sec:pp-26-7} we count products in quotient balls. The conjugators will be short words in the original generators. The elements being conjugated may have large word length in those generators, so we need a version of the rank estimate which separates the two radii.

\begin{lemma}\label{lem:27-2-record}
Let $H$ be generated by a finite symmetric set $Z$ containing $1$. Let $T$ be a representation of $H$ of dimension at most $d$, where $d\Ge1$. Suppose a finite nonempty $E\subseteq H$ satisfies $\operatorname{rank}(T_y-I)\Le p$ for $y\in E$, with $p>0$. Let $l\Ge2$, $i\Ge0$ and $a\Ge10^{12}l(1+d)^3$ be integers. Put
\[
 \mathcal A_{q,r}=
   \bigl(\{1\}\cup E^{Z^r}\cup(E^{-1})^{Z^r}\bigr)^q,\qquad
 b_\circ=\log|\mathcal A_{l+1,2a}|,\qquad
 m=\lceil1000(i+1+\log(l+1))\rceil.
\]
There are $H$-invariant spaces $W\Le F$ and a nonempty $E'\subseteq E$ such that
\[
 \begin{aligned}
  \dim W+\operatorname{codim} F&\Le32(l+1)p,\\
  \log |E'|&\Ge\log |E|-2^{-i-4}-m b_\circ/l,\\
  \operatorname{rank}_{F/W}(T_y-I)&<p/8\qquad(y\in(E')^{-1}E').
 \end{aligned}
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Products.} Use the sets $\mathcal A_{q,r}$ of Section~\ref{def:103-products} for input $E$ and conjugators in $Z^r$. Set $r_q=a+(q-1)\lfloor a/l\rfloor$ and $b_q=\log|\mathcal A_{q,r_q}|$ for $1\Le q\Le l+1$. The sets are nested and $r_{l+1}\Le2a$, so some $q\Le l$ has $b_{q+1}-b_q\Le b_\circ/l$. All products in $\mathcal A_{q,r_{q+1}}$ have rank after subtraction of $I$ at most $P=(l+1)p$ by subadditivity and conjugation invariance. Left multiplication by a member of $E$ sends that set into $\mathcal A_{q+1,r_{q+1}}$.

\noindent\textup{(2)}\enspace \emph{Exact invariance.} For each integer $r_q\Le r\Le r_{q+1}$ minimize the sum of the energies of the image and row spaces of $T_y-I$ over laws of $y$ on $\mathcal A_{q,r}$ with atoms at most $e^{-b_q}$. The uniform law at $r_q$ stays feasible. These minima exist by Lemma~\ref{lem:101-energy-gap}, decrease weakly and belong to $[0,2d]$. Since $\lfloor a/l\rfloor\Ge a/(2l)$, increasing some $r$ by one decreases the sum by at most $4dl/a$. Use a minimizing law at the smaller radius.

Conjugating by a letter in $Z$ and averaging with the original law gives a feasible law at the larger radius. The two subspace laws transform exactly by the given and contragredient actions.

Put $\omega=1/(256d)$. For the two slope flags together there are at most $2d$ slopes. Their closed $\omega$-neighborhoods have total length at most $4d\omega<1/16$, so choose a threshold $\beta\in[1/16,1/8]$ outside them. By Lemma~\ref{lem:101-transport} the sum of the distances moved by the two threshold spaces under any letter is at most $8dl/(a\omega^2)<1$. This integer is zero.

Denote the image threshold space by $W$ and the annihilator of the row threshold space by $A$. Both are invariant. By Lemma~\ref{lem:101-slope-bound} each of $\dim W,\operatorname{codim}A$ is at most $16P$. For the image modulo $W$ and the rows restricted to $A$, denoted by $C_y$ and $R_y$, the expected dimension of intersection with any fixed subspace is at most one eighth of that subspace's dimension.

\noindent\textup{(3)}\enspace \emph{Recovery.} Draw $m$ independent samples $y_j$. Call a tuple good if for each of the two lists $C_{y_j},R_{y_j}$ the empirical mean intersection with every subspace of dimension at least $p/8$ is at most one quarter of that dimension. The failure probability is at most $1024(l+1)e^{-m/25}\Le2^{-i-5}$ by Lemma~\ref{lem:101-uniform-intersections}.

Every tuple has probability at most $e^{-mb_q}$. For a good tuple and $x\in E$ record $(xy_j)_{j=1}^m$. There are at most $e^{mb_{q+1}}$ records. Within a fiber the tuple is fixed by $x$. Thus a largest fiber gives a nonempty $E'$ of size at least $|E|(1-2^{-i-5})\exp(m(b_q-b_{q+1}))$. For the log bound use $\log(1-z)\Ge-2z$ for $0\Le z\Le1/2$.

For $x,x'\in E'$ we have $T_{(x')^{-1}x}=T_{y'_j}T_{y_j}^{-1}$. Modulo $W$ on $A$, the difference from the identity is the sum of a map with image in $C_{y'_j}$ and one with row space in $R_{y_j}$, by expanding
\[
 (T_{y'_j}-I)T_{y_j}^{-1}+(T_{y_j}^{-1}-I).
\]
The row assertion uses $T_{y_j}^{-1}-I=-T_{y_j}^{-1}(T_{y_j}-I)$. If the rank were at least $p/8$, averaging Lemma~\ref{lem:103-two-spaces} in $j$ would bound it by half itself. Taking $F=A+W$ preserves this rank on $F/W$ by invariance of $W$.
\end{proof}

\begin{definition}\label{def:27-2-flat}
After a low step with a reduction, keep the group $H$, the original generators $Z'$ of that step and the test $\ell_i$. The action on $M_\nu$ is now restricted to $H$. Take a position on $H$ as in Definition~\ref{def:25-8-position}, with kernel $N_H$ and generators $Y_{N_H}\subseteq V_{X^{25}}$. Fix $r_H\Ge1$ with $d_{N_H}(z)\Le r_H$ for every $z\in Z'$.

For the position constructed with the old kernel $N$ as incoming subgroup, we may take $r_H=2Ur$ when $2Ur\Le X^2$, by part~2 of Lemma~\ref{lem:25-8-representatives}. For $1\Le c r_H\Le X^2$ write
\[
 Y_H(c r_H)=\mathcal Y_{N_H}(B_{N_H}(c r_H)),\qquad
 \Xi_c=\alpha_H Y_H(c r_H).
\]
Thus $\Xi_c$ consists of the labels of all elements of $H$ of quotient displacement at most $c r_H$. In particular $\Xi_c\Xi_{c'}\subseteq \Xi_{c+c'}$ whenever the radii are in range. We call the interval flat at an integer $s$ if, with $\lambda=\log K$ and $T=e(.499)$,
\begin{equation}\label{eq:28-flat}
 \begin{gathered}
      s\Ge s_0=\lceil Z_b^{1000(J_*+1)}\rceil,\qquad
      sr_H=X^{o(1)},\\
      b=\log|\Xi_s|\Ge K^{1/2},\qquad
      \log|\Xi_{3sT}|\Le2b.
 \end{gathered}
\end{equation}
Only the sample radius varies with $s$. The kernels, the representations and the generating set $Z'$ stay fixed.
\end{definition}

\begin{lemma}\label{lem:27-2-exact}
In a flat interval take $\mathcal D\subseteq Y_H(3sr_H)$ with distinct labels and $\log|\mathcal D|\Ge b/\lambda^2$. Suppose
\[
 \sum_\nu\omega_\nu\operatorname{rank}_{D_\nu}(T_{\nu,y}-I)
             \Le\kappa\rho \qquad(y\in\mathcal D).
\]
There is $\mathcal E\subseteq\mathcal D$ of log size at least $\log|\mathcal D|-o(b/\lambda^2)$ such that
\[
 \ell_i(y)=o(\rho_{j+1})\qquad
       (y\in\langle\mathcal E^{-1}\mathcal E,N_H\rangle).
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The joint action.} Use Lemma~\ref{lem:27-1-integer} to form the direct sum of the $D_\nu$ with multiplicities $N_{\mathrm{den}}\omega_\nu$. Write $\mathcal T$ for its representation and $d$ for its dimension. Form
\[
 \psi:H\longrightarrow\mathcal G,\qquad
          \psi(y)=(\alpha_H(y),\mathcal T_y),
\]
with $\mathcal G$ the image. Both maps factor through $H/N_H$, by Lemma~\ref{lem:26-7-reduce} for the second. On each quotient ball of radius at most $X^2$, the first coordinate determines the second. Indeed choose representatives of parent displacement at most $X^{18}$ by part~2 of Lemma~\ref{lem:25-8-comparison}, then apply the same reduction to representatives with equal labels. This uses only the shortness of these representatives.

\noindent\textup{(2)}\enspace \emph{Record sizes.} On $\mathcal G$ use the generating set $\psi(Z')$. For the record lemma the input will be $\psi(\mathcal D)$ or a subset translated on the left by an inverse of one of its members. In both cases use preimages of quotient displacement at most $6sr_H$. The conjugators in Lemma~\ref{lem:27-2-record} have length at most $2a$ in $\psi(Z')$, with $a=s_0$. For $l\Le K^4$ the entire recorded product has a preimage at displacement at most
\[
 (l+1)(6s+4s_0)r_H\Le K^6s r_H\Le3sT r_H\Le X^2.
\]
By the first part and \eqref{eq:28-flat}, the number of possible pairs is at most $|\Xi_{3sT}|$ and $b_\circ\Le2b$. This argument does not require any bound on the $Z'$-word lengths of the sample.

\noindent\textup{(3)}\enspace \emph{Nested middle spaces.} Put $p_\tau=8^{-\tau}N_{\mathrm{den}}\kappa\rho$ for this calculation and start with the whole direct sum as middle and $\mathcal E_0=\mathcal D$. At stage $\tau$ with $p_\tau\Ge1$ and nonzero middle, use Lemma~\ref{lem:27-2-record} on that middle with
\[
 i=\tau,\qquad p=p_\tau,\qquad l=l_\tau=\lceil\lambda^3\rceil(\tau+1)^3,\qquad a=s_0.
\]
Indeed $N_{\mathrm{den}}\rho\Le 2n^{15(J_*+1)+1}$ gives $\tau=O_t(K)$, so $l\Le K^4$. By \eqref{eq:28-dim} and \eqref{eq:25-scale} we have $d\Le28Z_b^{15(J_*+1)+1}$ and $K=O(\sqrt{Z_b})$. Hence $10^{12}l(1+d)^3\Le s_0$.

Initially the input is $\psi(\mathcal E_0)$. At later stages take $\psi(x_\tau^{-1}\mathcal E_\tau)$ with any $x_\tau\in\mathcal E_\tau$. Take the retained subset back to $\mathcal E_{\tau+1}\subseteq\mathcal E_\tau$ using injectivity on the original sample. Lift the two new invariant spaces to full preimages in the previous upper space. On the new middle the next input has rank after subtraction of $I$ at most $p_\tau/8$ because the translation cancels in the differences. Thus the initial bound and the record sizes in the preceding step apply inductively.

\noindent\textup{(4)}\enspace \emph{Cost and conclusion.} The two ends together have dimension at most $\sum_\tau32(l_\tau+1)p_\tau=O(\lambda^3 N_{\mathrm{den}}\kappa\rho)$. The loss of log size is at most
\[
 1+O\biggl(b\sum_{\tau\Ge0}
    \frac{\tau+1+\log\lambda}{\lambda^3(\tau+1)^3}\biggr)
            =o(b/\lambda^2).
\]
Here $1=o(b/\lambda^2)$ since $b\Ge K^{1/2}$. The process terminates when the middle is zero or the bound for the input falls below one. Thus the remaining input acts trivially on the middle, even at an immediate stop. Differences of retained elements and $N_H$ therefore act trivially there, as does the group they generate.

By Lemma~\ref{lem:102-rectangle-rules} the full rank is at most the total end dimension. Divide by $N_{\mathrm{den}}$ and use the same rule to restore the two ends of each $M_\nu$. This gives
\[
 \ell_i(y)\ll \lambda^3\kappa\rho+16\sigma\rho
                   =o(\rho_{j+1}),
\]
on the stated group since $\kappa=K^{-.3t}$, $\sigma=K^{-.4t}$ and $\rho_{j+1}=K^{-.1t}\rho$.
\end{proof}

\section{Probes chosen before sampling}\label{sec:pp-27-3}
Keep the group $H$ after the reduction and the generating set $Z'$ of the low step. We choose the probes now, independently of the sampling radius. We use one flag on the whole direct sum, without requiring it to split across the summands.

\begin{definition}\label{def:27-3-probes}
At a reduction write $\overline T_{\nu,y}$ for the induced action of $y\in H$ on $D_\nu$. For a list $d_1,\ldots,d_m$ from $(Z')^{\lceil K^{300}\rceil}$ use, for each $\nu$, the following spaces with weight $\omega_\nu$.
\[
 C_\nu,\quad M_\nu/U_\nu,\quad
 \operatorname{im}(\overline T_{\nu,d_a}-I),\quad
 \operatorname{im}\bigl(\overline T_{\nu,d_a}^{-\mathsf T}-I\bigr)
               \qquad(1\Le a\Le m).
\]
The first two occur only once. The last two are subspaces of $D_\nu$ and its dual, respectively. Here the exponent $-\mathsf T$ denotes inverse transpose. Omit zero spaces. Use the two independent multiplications and their dual actions as appropriate. For a family $\mathscr E$ with group action and weights $a_E$ write
\[
 r_{\mathscr E}(\widehat x)=
       \sum_{E\in\mathscr E} a_E\operatorname{rank}(R_E(\widehat x)-I),
\]
whenever the action preserves the indicated spaces.
\end{definition}

\begin{lemma}\label{lem:27-3-tested}
We can choose $m=O(\log K)$ probes using just $Z'$ and the reduced representations. Suppose $J\Le H$ is generated by elements of $V_{X^{27}}$ whose $\alpha_H$ labels centralize those of all the probes. The resulting list $\mathscr D$ satisfies the representation and weight conditions of Definition~\ref{def:26-1-family} at $J$ with weighted dimension $o(\rho_{j+1})$.

For $\widehat x\in\widehat J$, $d\in Z'$ and $g_1,g_2\in (Z')^{\lceil K^2\rceil}$ put
\[
 c=[d,x],\qquad z=[[c,c^{g_1}],c^{g_2}].
\]
Counting the three layers of each summand with multiplicity, we have
\begin{equation}\label{eq:28-probes}
 \sum_\nu\omega_\nu\sum_{B\in\{C_\nu,D_\nu,M_\nu/U_\nu\}}
                  \operatorname{rank}_B(T_{\nu,z}-I)
              \ll r_{\mathscr D}(\widehat x)+nK^{-10}.
\end{equation}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{One flag.} Use the direct sum $V'$ of the $D_\nu$ with multiplicities $N_{\mathrm{den}}\omega_\nu$ from Lemma~\ref{lem:27-1-integer}. Denote its representation by $\mathcal T$ and dimension by $d'$. Apply Proposition~\ref{prop:113-linear-probes} with alphabet $\mathcal T((Z')^{\lceil K^2\rceil})$, parameter $\lceil K^{10}\rceil$ and rank bound $\min(d',N_{\mathrm{den}}\kappa\rho/8)$.

The required products have length at most $\lceil K^2\rceil\lceil K^{10}\rceil^{16}\Le K^{300}<M$ in $Z'$ and the bound follows by restriction from the low step. We obtain the probes by taking words for the matrices. There is a flag $W\Le U'\Le V'$ with
\[
 \begin{gathered}
    W\Le\sum_a\operatorname{im}(\mathcal T_{d_a}-I),\qquad
     (U')^\circ\Le\sum_a\operatorname{row}(\mathcal T_{d_a}-I),\\
    \operatorname{rank}\bigl(P_W(\mathcal T_g-I)|_{U'}\bigr)
                \ll N_{\mathrm{den}} n K^{-20}
         \qquad(g\in (Z')^{\lceil K^2\rceil}).
 \end{gathered}
\]
Here $d'\Le14N_{\mathrm{den}}n$. For a zero direct sum use an empty list of probes and zero flag.

\noindent\textup{(2)}\enspace \emph{Invariance.} Each probe has parent displacement at most $X^{26}\lceil K^{300}\rceil\Le X^{27}$. Its products in the two orders with one of the indicated generators of $J$ have equal labels and displacements at most $2X^{27}$. By Lemma~\ref{lem:26-7-reduce} the action of $J$ on each $D_\nu$ therefore commutes with all probes.

By Corollary~\ref{cor:25-5-commute} lifts of the probes also centralize $\widehat P_J$. Equivariance gives commutation with the two multiplications for $\widehat P_J$. This yields invariance of all the images, including on the duals. The ends $C_\nu,M_\nu/U_\nu$ already have the required actions by reduction. By Lemma~\ref{lem:26-1-modules} all these spaces inherit the family conditions as invariant subquotients or duals, with dimensions at most $n^2$. The weighted dimension of the list is at most
\[
 16\sigma\rho+2m\kappa\rho/8=o(\rho_{j+1}).
\]
\noindent\textup{(3)}\enspace \emph{Correcting the matrices.} Write $r=r_{\mathscr D}(\widehat x)$. We have
\[
 \operatorname{rank}\bigl((\mathcal T_x-I)|_W\bigr)
    +\operatorname{rank}\bigl(P_{U'}(\mathcal T_x-I)\bigr)\Le N_{\mathrm{den}}r.
\]
Bound the first term by summing over probe images. For the second take the dual and restrict to $(U')^\circ$. The row space of $\mathcal T_{d_a}-I$ is the image of $\mathcal T_{d_a}^{-\mathsf T}-I$, and $\mathcal T_x^{\mathsf T}-I$ and $\mathcal T_x^{-\mathsf T}-I$ have the same rank on any fixed domain by left multiplication. The corresponding parts of the list give both bounds.

In a basis for the flag, make the first block column and last block row of $\mathcal T_x$ those of the identity. The rank cost is at most $N_{\mathrm{den}}r$ by changing the column first, then the remaining part of the row. The result is block upper triangular with identity end blocks. Its nullity equals that of the middle block and is at most $N_{\mathrm{den}}r$, so repair that block to an invertible one at the same additional cost.

\noindent\textup{(4)}\enspace \emph{Commutators.} Use Lemma~\ref{lem:114-repair} on $\mathcal T_d,\mathcal T_{g_1},\mathcal T_{g_2}$ to obtain flag-preserving invertible matrices with identity middle block at cost $O(N_{\mathrm{den}} n K^{-20})$ each. In the corrected word the first commutator has all three diagonal blocks equal to the identity, as do its conjugates. This group has nilpotency class at most two, since commutators can have a nonzero off-diagonal block only in position $(1,3)$. Hence the corrected word for $z$ is the identity. Rank distance is unchanged by inversion and subadditive for products of corresponding invertible matrices, so
\[
 \operatorname{rank}(\mathcal T_z-I)\ll N_{\mathrm{den}}(r+nK^{-20}).
\]
Divide by $N_{\mathrm{den}}$. On the two remaining layers of each $M_\nu$ we bound the rank for $z$ by a constant times that for $x$, by expanding $[d,x]$ as a product of a conjugate of $x$ and its inverse, then using conjugation invariance and subadditivity. Their total cost is $O(r)$. This proves the stated bound.
\end{proof}

\section{The return to the original family}\label{sec:pp-27-4}
We return to the initial family at this level and refine the flags of the last test. The algebras in the test are those immediately before the low step, even when the elements tested belong to the new subgroup.

\begin{lemma}\label{lem:27-4-refined}
For the last test $\ell_i$ at a reduction let $\mathscr E$ be the input family for the rank level. There are flags of length $O(u)$ on the original $E$, preserved by the group before the low step and both of its sides on the cover. Give every nonzero layer $V$ the original weight $a_E$ of its space $E$. Denote the resulting list by $\mathscr F$. Then
\[
 \sum_{E,s} a_E\sum_{V} s_{A_{s,V}}(y)
          \Le 4\ell_i(y)+24ne^{-7u}\qquad (y\in H).
\]
Here $H$ is the group after the step and $A_{s,V}$ is the image on $V$ of the side algebra immediately before it. For $\widehat a,\widehat y\in\widehat P_H$ this also gives
\[
 r_{\mathscr F}([\widehat a,\widehat y])
                 \Le4\ell_i(y)+24ne^{-7u}.
\]
\end{lemma}
\begin{proof}
Fix $E$ and a side. On each of the at most three layers in Definition~\ref{def:26-6-test} take the flag of Lemma~\ref{lem:26-3-layers} and concatenate by full preimages. All are invariant under both sides by Lemma~\ref{lem:26-1-modules}. Combine the flags for the two sides on $E$ by Lemma~\ref{lem:26-1-flags}, omitting repetitions. This preserves the length bound and can only reduce the sum for either side. Adding the estimates with the original weights gives the first assertion since their weighted dimensions sum to at most $n$ and there are two sides and at most three layers each.

By Lemma~\ref{lem:25-5-normal} and equivariance, on each such layer
\[
 \begin{aligned}
  \operatorname{rank}\bigl(\theta_s([\widehat a,\widehat y])-I\bigr)
        &=\operatorname{rank}\bigl(\theta_s(\widehat a)
                                   -T_y\theta_s(\widehat a)\bigr)\\
        &\Le s_{A_{s,V}}(y).
 \end{aligned}
\]
The product of the two actions is $R$ there. Sum the two ranks to conclude.
\end{proof}

\begin{lemma}\label{lem:27-4-lift}
Take $\mathscr F$ from Lemma~\ref{lem:27-4-refined}, $\mathscr D$ and $J$ as in Lemma~\ref{lem:27-3-tested}. Suppose $\widehat x\in\widehat P_J$ satisfies $q_J(x)\ne1$ and $\ell_P(x)\Le DX^{-8\mathscr R}$. Use the length $\lambda_{\mathrm{ret}}$ of Definition~\ref{def:25-7-length}. There is $\widehat x_1\in\widehat P_H$ satisfying
\[
 \begin{gathered}
     q_H(x_1)\ne1,\qquad 1+\lambda_{\mathrm{ret}}(\widehat x_1)\Le X^3(1+\lambda_{\mathrm{ret}}(\widehat x)),\\
     r_{\mathscr F}(\widehat x_1)\ll
                       r_{\mathscr D}(\widehat x)+nK^{-10}.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
We have $\widehat x\in\widehat P_H$ and $q_H(x)\ne1$ by Lemma~\ref{lem:25-5-normal}. Apply Lemma~\ref{lem:25-6-triple} to $(H,Z')$ to obtain $d,g_1,g_2$ and $z$ as in Lemma~\ref{lem:27-3-tested} with $q_H(z)\ne1$. Lift the defining word taking lifts of the letters and using $\widehat x$, so $\widehat z\in\widehat P_H$ by normality. By \eqref{eq:28-probes} this gives the weighted rank bound on the three layers of the $M_\nu$.

In $q_H(P_H)$ the conjugates of $q_H(z)$ under $H$ generate a nontrivial product of simple groups by Lemma~\ref{lem:25-5-normal}. By Lemma~\ref{lem:11-normal-generation} the conjugators of $Z'$-length at most $\lceil2X\rceil$ suffice. As the generated product is centerless one can first make $q_H([z,z^a])$ nonidentity and then choose $b$ with
\[
 z'=[[z,z^a],z^b],\qquad q_H(z')\ne1,
         \qquad a,b\in (Z')^{\lceil2X\rceil}.
\]
On each $M_\nu$ replace all three diagonal blocks of the matrices of $z,z^a,z^b$ by identities, in a basis adapted to $C_\nu\Le U_\nu\Le M_\nu$. Conjugation preserves the ranks of the diagonal differences since $H$ preserves the flag. The cost per matrix equals the sum of these three ranks. The corrected word is trivial by the same three-block calculation as in Lemma~\ref{lem:27-3-tested}. Thus for the lift $\widehat z'$ given by this word,
\[
 \ell_i(z')\ll r_{\mathscr D}(\widehat x)+nK^{-10}.
\]
The image $q_H(z')$ lies in the product generated by conjugates of $q_H(x)$. Again use Lemma~\ref{lem:11-normal-generation} to choose $\widehat c$ a conjugate of $\widehat x$ by a lift of a word in $(Z')^{\lceil2X\rceil}$ with $q_H([c,z'])\ne1$. Set $\widehat x_1=[\widehat c,\widehat z']$. It lies in $\widehat P_H$ and the asserted rank bound follows by Lemma~\ref{lem:27-4-refined}, since $e^{-7u}=o(K^{-10})$.

Every letter of $Z'$ has parent displacement at most $X^{26}$ and hence $\lambda_{\mathrm{ret}}\Le1$ on any lift. The expanded word has a bounded number of occurrences of $\widehat x^{\pm1}$ and of lifted words of length at most $\lceil2X\rceil$ in $Z'$. By symmetry and subadditivity its normalized length is $O(\lambda_{\mathrm{ret}}(\widehat x)+X)$, giving the claimed multiplier.
\end{proof}

\section{Passing to the next level}\label{sec:pp-27-5}
Fix the probes of Lemma~\ref{lem:27-3-tested}. At any radius satisfying \eqref{eq:28-flat} we obtain both the input for the next level and a way back to the original family. The two bounds use the same sample of representatives.

\begin{proposition}\label{prop:27-5-passage}
Consider a reduction of the test at level $j<J_*$, with a flat interval at $s$. Write $\mathscr E$ for the original family of the level. There exists a sample $\mathcal A\subseteq Y_H(3sr_H)$ with distinct $\alpha_H$ labels and
\[
 \log|\mathcal A|\Ge b/(2\lambda^2).
\]
Set $Z_{\mathrm{new}}=\mathcal A^{-1}\mathcal A\cup Y_{N_H}$ and $J=\langle Z_{\mathrm{new}}\rangle$. There is a family $\mathscr E'$ giving an input at level $j+1$ on $J$. For every $\widehat x\in\widehat P_J$ with $q_J(x)\ne1$ and $\ell_P(x)\Le DX^{-8\mathscr R}$ there exists $\widehat y\in\widehat P_H$ with
\begin{equation}\label{eq:28-transfer}
 \begin{gathered}
      q_H(y)\ne1,\qquad
      1+\lambda_{\mathrm{ret}}(\widehat y)\Le X^{30000}(1+\lambda_{\mathrm{ret}}(\widehat x)),\\
      r_{\mathscr E}(\widehat y)\ll r_{\mathscr E'}(\widehat x)+n K^{-10}.
 \end{gathered}
\end{equation}
The output also belongs to the perfect subgroup on the cover at the start of the level and is nontrivial modulo the radical there.
\end{proposition}
\begin{proof}
Choose the probes $d_l$ of Lemma~\ref{lem:27-3-tested} before testing any sampling radii. Keep the flags and family $\mathscr F$ of Lemma~\ref{lem:27-4-refined}. At a flat interval consider the sets
\[
 \mathcal O_l=\{\alpha_H(g d_l g^{-1}):g\in Y_H(sr_H)\}.
\]
Every conjugate here has quotient displacement at most $(2s+\lceil K^{300}\rceil)r_H\Le3sr_H$. Indeed $d_l$ uses at most $\lceil K^{300}\rceil<s_0$ original letters by Definition~\ref{def:27-3-probes} and the parameter bounds in Definition~\ref{def:27-2-flat}, since $K=O(\sqrt{Z_b})$. Hence $\mathcal O_l\subseteq\Xi_{3s}$. In both cases below $Z_{\mathrm{new}}$ is symmetric, contains $1$ and lies in $V_{2X^{25}}$ by the table bounds, so it defines a current action on $J$.

\textup{(1)}\enspace \emph{A large set of conjugates.} Suppose $\log|\mathcal O_l|\Ge b/\lambda^2$ for some $l$. Choose one representative per such label in $Y_H(3sr_H)$. Its operators on the $D_\nu$ agree with those of the corresponding actual conjugate by Lemma~\ref{lem:26-7-reduce}. Indeed the representative has parent displacement at most $X^{25}$ and the conjugate at most $2X^{25}+\lceil K^{300}\rceil X^{26}\Le X^{28}$.

Each conjugate has weighted sum of ranks on the $D_\nu$ after subtracting identity at most $\kappa\rho/8$. This follows by conjugation invariance of ranks, the low step on $(Z')^M$ and restriction to the subquotients. Use Lemma~\ref{lem:27-2-exact} on the representatives to obtain $\mathcal A$. It has the required log size and $\ell_i(z)=o(\rho_{j+1})$ throughout $J$, including the added kernel.

Use $\mathscr E'=\mathscr F$ restricted to $J$. The total weighted dimension is unchanged from $\mathscr E$ and the individual weights are at least $n^{-15j}$. Dimensions and module conditions follow by Lemma~\ref{lem:26-1-modules}. The side algebras for $J$ are contained in the images of those before the low step by Lemma~\ref{lem:25-5-normal}. Thus Lemma~\ref{lem:27-4-refined} bounds the weighted sum of their maxima at $z\in J$ by
\[
 4\ell_i(z)+24ne^{-7u}=o(\rho_{j+1}),
\]
since $\rho_{j+1}\Ge nK^{-3}$ and $\log K=o(u)$. This proves \eqref{eq:rank-input} at level $j+1$. In the reverse direction use $\widehat x_1=\widehat x$.

\Needspace{20\baselineskip}
\noindent\textup{(2)}\enspace \emph{Small sets of conjugates.} Otherwise take one element of $Y_H(sr_H)$ for each label in $\Xi_s$. Record its conjugations of all probe labels and keep a largest fiber. Its log size is at least
\[
 b-\sum_l\log|\mathcal O_l| \Ge b-O(b/\lambda),
\]
since there are $O(\lambda)$ probes. Take this fiber as $\mathcal A$. It lies in $Y_H(3sr_H)$ by the choice of representatives on nested balls in Definition~\ref{def:25-8-position}. The labels of every left difference centralize all probe labels. The generators of $N_H$ have identity label.

Take $\mathscr E'=\mathscr D$ from Lemma~\ref{lem:27-3-tested} on $J$. The weights are at least $n^{-15(j+1)}$ by Definition~\ref{def:26-7-trial}. Twice the total weighted dimension bounds the sum of both side maxima on every element of $J$, so the estimate $o(\rho_{j+1})$ on that dimension gives the input. This includes an empty probe list. Obtain $\widehat x_1$ by Lemma~\ref{lem:27-4-lift}.

\noindent\textup{(3)}\enspace \emph{A common return.} In either case $\widehat x_1\in\widehat P_H$ with $q_H(x_1)\ne1$, using Lemma~\ref{lem:25-5-normal}. We have
\[
 \begin{aligned}
    r_{\mathscr F}(\widehat x_1)
      &\ll r_{\mathscr E'}(\widehat x)+nK^{-10},\\
    1+\lambda_{\mathrm{ret}}(\widehat x_1)
      &\Le X^3(1+\lambda_{\mathrm{ret}}(\widehat x)),\\
    \ell_P(x_1)
      &\Le X^3(X^{F+C_0}+DX^{-8\mathscr R})
                     \Le DX^{-7.5\mathscr R}.
 \end{aligned}
\]
The last comparison uses Lemma~\ref{lem:25-1-size} and Definition~\ref{def:25-1-weight}. All flags used for $\mathscr F$ are invariant under $\widehat H$ and have length $O(u)<K^{2/3}$. The original spaces have dimension at most $n^2\Le X^2$. Apply \eqref{eq:26-return} of Lemma~\ref{lem:25-7-return} to $(H,Z')$ and multiply its simultaneous estimates by the original weights. Summation gives the asserted rank bound, and the length multiplier is at most $X^{20000+3}$. The final assertion follows by Lemma~\ref{lem:25-5-normal}.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Growth at a polynomial radius}\label{part:growth}
\chapter{A stabilizer and its orbit}\label{ch:initial-orbit}
We need a lower bound on the size of the generating set of the extremal pair before we start reducing ranks. We will prove a statement about arbitrary nonabelian finite simple groups of log order at most $X$. In a fixed polynomial number of steps, either the group is covered or the ball has log size at least $\exp((\log X)^{.525})$.

Suppose both alternatives fail. Follow a subgroup's action on all its large factors. If two growth tests pass, we take the stabilizer of a class of factors and work on a single orbit. Either changing subgroups gives a strict drop in a centralizer chain or this orbit detects the full action on short words.

\section{Growth tests and transfers}\label{sec:pp-28-1}
For this chapter and the next, up to the application to the extremal pair, $X$ is independent of $Z$. We use the notion of a large simple group from Definition~\ref{def:61-large} at this $X$. The constants chosen below provide room for two applications of the local model theorem.

\begin{definition}\label{def:28-1-setup}
Here $X$ is any large integer, $K=\log X$ and $e(c)=\lceil\exp(K^c)\rceil$. Powers of generating sets at real radii use integer parts. We put $x^g=gxg^{-1}$, $x^E=\{x^g:g\in E\}$ and $[x,y]=xyx^{-1}y^{-1}$. Keep the fixed dimension cutoff of Definition~\ref{def:61-large}, including the bound for exceptional groups.

Use $C_{\mathrm{soc}}$ from Lemma~\ref{lem:61-small}. Fix the integers
\[
 \begin{gathered}
 m_*=10^{12},\qquad c_2=4m_*+C_{\mathrm{soc}}+10,\qquad
 a_X=c_2+1000+3001\cdot1000+10,\\
 C_0>100(a_X+C_{\mathrm{soc}}+10^4),\qquad
 Q=X^{C_0},\qquad A_*=100C_0+10^4.
 \end{gathered}
\]
Take $B_*$ from Lemma~\ref{lem:74-large-window} for error $X^{-1000}$ and fix an integer $C>A_*+B_*+10$. The following constants and lengths are local to this proof.
\[
 \begin{gathered}
 a=4C_{\mathrm{soc}}+2000,\qquad b=a+10m_*(a+1),\\
 c=\max\{1000,\lceil1000(a+1)/9\rceil\},\qquad
 C_R=b+3001c+11,\\
 U=e(.474),\qquad M=e(.53),\qquad M_0=e(.473),\qquad
 \nu_B=\lceil K^2\rceil.
 \end{gathered}
\]
In particular $M^{C_R}=X^{o(1)}$. The exponent $a_X$ is an absolute constant.
\end{definition}

\leavevmode\phantomsection\label{hyp:28-1-failure}%
Suppose that the asserted alternatives fail for the chosen $C$. Along a sequence $X\to\infty$ let $G$ be nonabelian finite simple with $h(G)\Le X$ and let $1\in S=S^{-1}$ generate $G$ with
\begin{equation}\label{eq:29-failure}
 \Delta(G,S)>X^C,\qquad \log h(S^{X^C})<K^{.525}.
\end{equation}

\begin{lemma}\label{lem:28-1-parent}
The group $G$ is large. On $S^{X^{A_*}}$ there is a local unitary model of dimension $d_+\Le X^3$ and error at most $X^{-1000}$ such that $\log(2d_+)=O(K^{.525})$. Its absolute trace gap is at least $\gamma=10^{-36}/4$, and its distance from every unit scalar is at least $5\cdot10^{-5}$ at nonidentity elements.
\end{lemma}
\begin{proof}
By \eqref{eq:29-failure} the group cannot be small. Small factors have diameter at most $X^{C_{\mathrm{soc}}/100}$ by Lemma~\ref{lem:61-small}. For the remaining classical group, Lemma~\ref{lem:12-comparison} gives $D_0(S)\Ge\Delta(G,S)/(200X)>X^{A_*+B_*}$. Use Lemma~\ref{lem:74-large-window} with $R=X^{A_*}$ and $A_t=S^{\lfloor t\rfloor}$. Each word has displacement at most its length by the normalization in Section~\ref{def:74-word-data}. The resulting bound on the dimension is $O(1+h(S^{X^C})/K)$. This gives all the assertions.
\end{proof}

\leavevmode\phantomsection\label{def:28-1-action}%
For $H\Le G$ use the radical quotient $q_H:H\to H/\operatorname{Rad}H$ and its socle $A_H$. In Section~\ref{def:25-4-parts} take dimension threshold one, so $A^+(H)$ is the product of all large socle factors. Write $\alpha_H=\alpha_H^+$ for the conjugation action on it, including permutations, and $P^+(H)$ for the stable derived group of $q_H^{-1}(A^+(H))$.

Call $1\in Y=Y^{-1}$ auxiliary if it generates $H$ and lies in $S^{X^{120}}$. Use its conditional inner generating sets $S_i$ at $Q$. Choose the set $\mathcal C$ lifting socle generators by Lemma~\ref{lem:63-base} already at the scale $X^{C_{\mathrm{soc}}}$, so it lies in $Y^{X^{C_{\mathrm{soc}}/10}}$ and also works at $Q$.

\begin{definition}\label{def:28-1-trial}
A \emph{current pair} consists of $H\Le G$ and an auxiliary generating set $Y\subseteq S^{X^2}$ with nontrivial image under $\alpha_H$. Write
\[
 \alpha=\alpha_H,\qquad \Sigma=\alpha(Y),\qquad f=h(\Sigma)>0.
\]
The pair \emph{passes} if
\begin{equation}\label{eq:29-tests}
 h(\Sigma^U)\Le2f,\qquad
 h(\Sigma^{M^{C_R}})\Le f\exp(K^{.085}).
\end{equation}
A \emph{transfer} consists of another generating set $Y'$ and a witness $x$ such that
\begin{equation}\label{eq:29-transfer}
 \begin{gathered}
  1\in Y'=(Y')^{-1}\subseteq Y^{e(.24)},\qquad
  H'=\langle Y'\rangle\Le H,\qquad f'=h(\alpha_{H'}Y')\Ge f/K^3,\\
  x\in Y^{Q^{1/4}},\qquad \alpha(x)\ne1,\qquad
  [\alpha(x),\alpha(H')]=1.
 \end{gathered}
\end{equation}
Only the length of the new generators enters the next step. We use the witness in a chain in the original group.
\end{definition}

\section{Counting transfers by centralizers}\label{sec:pp-28-2}
The subgroup $P^+(H)$ has two uses. Its short generators let us check commutation in $\alpha_H(H)$ by a test in a quotient of $H$. The inclusions $P^+(H')\Le P^+(H)$ for $H'\Le H$ give a single centralizer chain in $G$ counting all transfers, even when the actions vary.

\begin{lemma}\label{lem:28-2-records}
For any auxiliary set $Y$ of $H$, within $Y^{Q^{1/5}}$ the image under $q_H$ of any nonempty fiber of $\alpha_H$ has log size at most $K^{1.2}$. If $A^+(H)=1$, then $h(q_H H)\Le K^{1.2}$.
\end{lemma}
\begin{proof}
Let $I$ be the union of orbits on small factors visible in the sense of Section~\ref{def:63-coordinates}. Every element of their product lifts over the radical in $Y^Q$ by Lemma~\ref{lem:63-visible}. Take $s=X^{120}Q$ in the original word metric. The model of Lemma~\ref{lem:28-1-parent} extends to radius $sX^{300}$. By Lemma~\ref{lem:84-visible-size}, with $l=\log(2d_+)$,
\[
 \log(|I|!)+\sum_{i\in I}h(T_i)
              \ll l^2\log(2+l)=O(K^{1.05}\log K).
\]
Record the permutation on $I$ and all isomorphisms there. For fixed destinations each source has at most $|T_i|\,|\operatorname{Out}(T_i)|$ possibilities. By Kohl's bound \citep[Theorem~1]{Kohl} this adds at most $O(\sum_{i\in I}h(T_i))$ in the logarithm.

If two words with the same records and the same action on the large factors have left difference $z$ with $q_H(z)\ne1$, some $c\in\mathcal C$ has $q_H([z,c])\ne1$ by Section~\ref{def:63-socle}. This socle element has a lift of length at most
\[
 4Q^{1/5}+2Q^{1/10}<Q^{1/4},
\]
and is supported only on small factors outside $I$. This contradicts visibility. In the absence of large factors, every coordinate is visible by $\mathcal C$, so the records determine the full radical quotient action, which is faithful. The cost in either case is at most $K^{1.2}$.
\end{proof}

\begin{lemma}\label{lem:28-2-chains}
Use the trace gap $\gamma$ and dimension $d_+$ of the original model and write $n=\lceil 10^6\gamma^{-2}K\rceil$.
\begin{enumerate}
\item For any auxiliary set $Y$ of $H$, in $\alpha_H(H)$ a chain of intersections with centralizers of individual elements, starting with any subset, has fewer than $n$ strict drops when tests and witnesses of strict drops all lift in $Y^Q$.
\item In a descending sequence of subgroups with current pairs, the number of transfers is $O(\log(2d_+))=O(K^{.525})$. Changes of generators within the same subgroup are allowed.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Testing in a quotient.} For every auxiliary generating set the model from Lemma~\ref{lem:28-1-parent} restricts to $Y^{Q^{10}}$ since $X^{120}Q^{10}<X^{A_*}$. Apply part~3 of Lemma~\ref{lem:25-9-all-large}.

\noindent\textup{(2)}\enspace \emph{Counting in the original group.} Write $P=P^+(H)$ for the current pair. For a transfer $H\to H'$ with witness $x$ as in \eqref{eq:29-transfer}, the elements $[x,y]$ for $y\in Y'$ have $Y$-length at most $2Q^{1/4}+2e(.24)<Q^4$. They centralize $P$ by part~2 of Lemma~\ref{lem:25-9-all-large}. As $C_H(P)$ is normal, $[x,H']\Le C_H(P)$.

By Lemma~\ref{lem:25-4-nesting}, $P'=P^+(H')\Le P$, so $[x,P']\Le Z(P)$. Thus $a\mapsto[a,x]$ on $P'$ is a homomorphism into $Z(P)$ by $[ab,x]=a[b,x]a^{-1}[a,x]$. Perfectness gives $[x,P']=1$.

Since $\alpha_H(x)\ne1$, some generator of $P$ in $Y^{Q^3}$ from part~1 of Lemma~\ref{lem:25-9-all-large} fails to commute with $x$. It commutes with every earlier witness by nesting. This gives a strict drop at every transfer in a chain of ordinary centralizers with tests and strict witnesses of $S$-length at most $r=X^{120}Q^4$.

Use Lemma~\ref{lem:73-short-chain} with $u=v=r$ and $m_0=\lceil10^4\gamma^{-2}\log(2d_+)\rceil$. We have $100X^{-1000}\Le\gamma$ and $10(1+m_0)r\Le X^{A_*}$, so there are fewer than $m_0$ transfers.
\end{proof}

\section{The stabilizer of a class of factors}\label{sec:pp-28-3}
Apply the preorder on large factors from Lemma~\ref{lem:25-9-classes}. The number of maximal classes bounds the cost of passing to a setwise stabilizer. Inside a maximal class we choose a coordinate where the diameter in the conditional generators is large.

\begin{lemma}\label{lem:28-3-slow}
For a passing pair write $I$ for the nonempty set of large factor indices. There are an integer $Q^{.21}\Le R\Le Q^{.22}$, a class $C_1\subseteq I$ with $O(K)$ translates in $H$, a coordinate $i\in C_1$ and $c_1\in Y^{Q^{1/4}}$ with the following properties.
\begin{enumerate}
\item Every element of $Y^R$ whose radical image is in $A_H$ has support containing either all of $C_1$ or none of it. We have $q_H(c_1)\in A_H$. The set of large indices in its support is nonempty and contained in $C_1$.
\item We have $\Delta(T_i,S_i)>Q^2$. If an element of $Y^{Q^{.15}}$ acts trivially on $T_i$, it acts trivially on each $T_j$ with $j\in C_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
The model of Lemma~\ref{lem:28-1-parent} restricts to $Y^{Q^{10}}$, since $X^{120}Q^{10}<X^{A_*}$. Apply Lemma~\ref{lem:25-9-classes} to these letters. Use its radius $R$ and take any maximal class $C_1$. The equivalence relation is mutual implication of occurrence at this radius, so the first support assertion holds. The same lemma supplies $c_1$ and bounds the number of maximal classes, which are permuted by $H$.

If every large factor in the support of $q_H(c_1)$ had conditional diameter at most $Q^2$, the small factors there would also satisfy this by Section~\ref{hyp:63-range}. By Lemma~\ref{lem:63-isolate} a large factor in the support would have lifts over the radical in $Y^{Q^4}$. Use Proposition~\ref{prop:46-simple-section} with $s=X^{120}Q^4$ in the original metric. The model from Lemma~\ref{lem:28-1-parent} covers $sX^{300}$, so this contradicts largeness. Fix a coordinate $i$ violating that diameter bound.

For $y$ as in the statement and $c\in\mathcal C$, $q_H([y,c])$ is in the socle and trivial at $i$. The length bound $2Q^{.15}+2Q^{1/10}<R$ makes it trivial on $C_1$. For each $j\in C_1$, conjugation by $q_H(y)$ followed by projection to $T_j$ thus agrees with the original projection on $q_H(\mathcal C)$. These homomorphisms agree on the full socle, forcing the source to be $j$ and the isomorphism to be the identity.
\end{proof}

\begin{definition}\label{def:28-3-orbit}
For a passing pair use the data from Lemma~\ref{lem:28-3-slow}. Put
\[
 \begin{gathered}
     B=\operatorname{Stab}_H(C_1),\qquad
     \mathscr S=B\cap Y^{\nu_B},\qquad
     O=Bi\subseteq C_1,\qquad D=\prod_{j\in O}T_j.
 \end{gathered}
\]
The stabilizer is setwise. Identify the centerless product $D$ with its inner automorphism group. Write $\theta:B\to L$ for the conjugation action on $D$ and its image, and let
\[
 \Omega=\theta(\mathscr S),\qquad V_s=\Omega^{\lfloor s\rfloor}.
\]
Here $D$ is local notation for the product in this orbit.
\end{definition}

\begin{lemma}\label{lem:28-3-orbit}
\begin{enumerate}
\item For every integer $l\Ge1$ we have $B\cap Y^l\subseteq\mathscr S^l$. In particular $\mathscr S$ generates $B$. Also $h(\alpha\mathscr S)\Ge f-O(\log K)$.
\item We have $D\Le L\Le\operatorname{Aut}(D)$, $C_L(D)=1$, and each nontrivial normal subgroup of $L$ contains $D$. Both $L$ and $\alpha B$ have trivial soluble radical.
\item We have
\[
 D\not\subseteq V_{X^{a_X}},\qquad
 2f\Ge(1-o(1))K^{.474},\qquad
 h(V_s)\Le h(\Sigma^{\nu_B s})\quad(s\Ge1).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:28-3-slow} the index of $B$ is $O(K)$. Choose a representative of $Y$-length $O(K)$ for every right coset $Bg$, using the connected coset graph and choosing $1$ for $B$. If a prefix has representative $r$ and the prefix extended by $y$ has representative $r'$, then $ry(r')^{-1}\in B$ has length $O(K)\Le\nu_B$. Multiplying these elements for a word ending in $B$ gives the word itself.

Choose one representative in $Y$ per value of $\alpha$. Sort these representatives by left cosets $gB$. Left division by one member of the largest class gives distinct actions in $\alpha(B\cap Y^2)$ at loss $O(\log K)$ in log size.

The preimage of the socle lies in $B$. Hence $\alpha B$ contains the inner group of the full large product and $L$ contains $D$. The centralizer of the inner automorphism group of a centerless group in its automorphism group is trivial. Thus a nontrivial normal subgroup has a nontrivial commutator with the inner automorphism group, so contains a nontrivial normal subgroup of that product. Such a subgroup contains a whole coordinate by Lemma~\ref{lem:41-coordinate-kernels}. This excludes a soluble normal subgroup in both cases. In $L$, transitivity gives every coordinate.

If $D\subseteq V_{X^{a_X}}$, every element of the inner factor $T_i$ has a lift in $B$ of $Y$-length at most $\nu_B X^{a_X}<Q$. By Section~\ref{def:63-coordinates} this would give $S_i=T_i$, contrary to Lemma~\ref{lem:28-3-slow}.

The action $\theta$ factors through $\alpha$ on $B$, giving the last volume comparison. For $j=\lfloor U/\nu_B\rfloor$ the ball $V_j$ is proper in $L$ and contains a geodesic of length $j$. The first inequality of \eqref{eq:29-tests} now gives $2f\Ge h(V_j)\Ge\log(j+1)=(1-o(1))K^{.474}$.
\end{proof}

\section{The kernel on one orbit}\label{sec:pp-28-4}
We compare $\alpha$ and $\theta$ on the stabilizer $B$. Given a short element in $\ker\theta$ outside $\ker\alpha$, we can try to pass either to a subgroup generated by its conjugates or to one centralizing their images. We first shorten the tests needed for the second choice.

\begin{lemma}\label{lem:28-4-tests}
Write $n=O(K)$ for the strict upper bound in part~1 of Lemma~\ref{lem:28-2-chains}.
\begin{enumerate}
\item For $y\in B\cap Y^{X^{20}}$, fewer than $n$ tests $y^{g_j}$ with $g_j\in\mathscr S^n$ suffice on $B\cap Y^{X^{20}}$ to test centralization of $y^B$ in the action $\alpha$. In particular if $\alpha(y)\ne1$, some $g\in\mathscr S^n$ gives $\alpha([y,y^g])\ne1$.
\item For $J\Le B$ and $z\in Y^{X^2}\cap\operatorname{Rad}J$, if $z^g\in J$ for every $g\in\mathscr S^{\lceil K^9\rceil}$ then $\alpha(z)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Propagation.} Apply Lemma~\ref{lem:7-3-orbit-tests} in $\alpha B$ to the images of $\mathscr S$, $\{y\}$ and $B\cap Y^{X^{30}}$ as alphabet, initial tests and candidates, with $m=n$ and $L=\lceil2X\rceil$. The log order is at most $X<L\log2$. The tests and the required conjugates of smaller candidates have $Y$-length at most $X^{20}+2(n+L)\nu_B<X^{30}<Q$. Hence Lemma~\ref{lem:28-2-chains} provides the strict drop bound. If $y$ itself passes, its image generates an abelian normal subgroup under conjugation, trivial by part~2 of Lemma~\ref{lem:28-3-orbit}.

\noindent\textup{(2)}\enspace \emph{The radical.} Use Lemma~\ref{lem:7-3-radical-test} with $H=B$, $A=\mathscr S$, $\beta=\alpha|_B$ and $m=n$. Part~1 of Lemma~\ref{lem:28-3-orbit} gives $B\cap Y^{X^2}\subseteq\mathscr S^{X^2}$. Since $\mathscr S^{X^{12}}\subseteq B\cap Y^{X^{20}}$ by $\nu_B X^{12}<X^{20}$, part~1 above gives the required test.
\end{proof}

\leavevmode\phantomsection\label{hyp:28-4-stuck}%
Take a passing pair for which no transfer is possible. Use the class, witness and orbit action from the preceding construction.

\begin{lemma}\label{lem:28-4-kernel}
We have
\begin{equation}\label{eq:29-kernel}
 \mathscr S^{e(.23)}\cap\ker\theta\subseteq\ker\alpha,
       \qquad h(V_1)\Ge(1-o(1))f.
\end{equation}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Possible successor sets.} Suppose $\theta(x)=1$ and $\alpha(x)\ne1$ for some $x\in\mathscr S^{e(.23)}$. For a set $W\subseteq\mathscr S^{e(.23)+2n+4}$, where $n$ is as in Lemma~\ref{lem:28-4-tests}, let
\[
 Y'=\{1\}\cup
    \bigcup_{g\in\mathscr S^{\lceil K^{10}\rceil}}
             (W\cup W^{-1})^g,\qquad H'=\langle Y'\rangle.
\]
We have $Y'\subseteq Y^{e(.24)}$. When $W\subseteq\ker\theta$, normality in $B$ gives $Y'\subseteq\ker\theta$. Then all of $Y'$ act trivially on $T_i$ and so, by Lemma~\ref{lem:28-3-slow}, on every coordinate in $C_1$. Thus $\alpha(H')$ centralizes $\alpha(c_1)\ne1$, giving the required witness for a transfer. If instead $\alpha(W)$ centralizes $\alpha(x^B)$, all conjugates used do so as well, and we can take $x$ as the witness.

Indeed $\nu_B(e(.23)+2n+4+2\lceil K^{10}\rceil)\Le e(.24)<Q^{.15}$, and both possible witnesses have $Y$-length at most $Q^{1/4}$. In both cases $Y'$ is auxiliary since $X^2 e(.24)<X^{120}$.

In either case $h(q_{H'} Y')\Ge h(\alpha W)$ for nonempty $W$. Indeed any left difference of elements of $W$ in $\operatorname{Rad}H'$ has $Y$-length at most $X^2$, and all its $\mathscr S^{\lceil K^9\rceil}$-conjugates belong to $H'$. Apply part~2 of Lemma~\ref{lem:28-4-tests}.

\noindent\textup{(2)}\enspace \emph{When $f\Ge K^3$.} Take $W=x^{\mathscr S^{n+1}}$ in $\ker\theta$. If $h(\alpha W)<f/K^{1.5}$, pick one $s\in\mathscr S$ per value of $\alpha$ and record
\[
 \alpha\bigl((x^{g_j})^s\bigr),
\]
for the fewer than $n$ tests from Lemma~\ref{lem:28-4-tests} for $x^B$. Since $(x^{g_j})^s=x^{sg_j}\in W$, this costs at most $nf/K^{1.5}=o(f)$ in log size. Replace $W$ by the largest record class left divided by one of its members. Its elements have $\mathscr S$-length at most two and centralize the tested conjugates in the action. Hence they centralize $\alpha(x^B)$ there, and by Lemma~\ref{lem:28-3-orbit} we have $h(\alpha W)\Ge f/2$.

Either choice gives a witness and $h(\alpha W)\Ge f/K^{1.5}$. By Lemma~\ref{lem:28-2-records} applied to its own action,
\[
 f'\Ge h(q_{H'}Y')-K^{1.2}
     \Ge f/K^{1.5}-K^{1.2}\Ge f/K^3.
\]
This gives a transfer.

\noindent\textup{(3)}\enspace \emph{When $f<K^3$.} Take $W=\{x\}$. If $A^+(H')\ne1$, then $\alpha_{H'}Y'$ generates a nonabelian group, so $f'\Ge\log3>f/K^3$ and again there is a transfer. Otherwise $H'$ has no large section by Lemma~\ref{lem:25-4-nesting} since $U^+(H')=\operatorname{Rad}H'$ is soluble, and $h(q_{H'}H')\Le K^{1.2}$ by Lemma~\ref{lem:28-2-records}. Consider
\[
 A_j=\langle\alpha(x^{\mathscr S^j})\rangle
           \qquad(0\Le j\Le\lceil K^4\rceil).
\]
If two consecutive groups agree, the first is a nontrivial normal subgroup of $\alpha B$. By the proof of part~2 of Lemma~\ref{lem:28-3-orbit} it contains a whole large factor. This gives a large section of $H'$ since $A_j\Le\alpha H'$.

Otherwise at each strict increase choose one conjugate with image outside the preceding group. Form products in the order chosen, using each once or omitting it. All $2^{\lceil K^4\rceil}$ images are distinct, by cancelling after the last different choice. Left differences of these products have $Y$-length at most $X^2$ and all their $\mathscr S^{\lceil K^9\rceil}$-conjugates belong to $H'$ since $\lceil K^4\rceil+\lceil K^9\rceil\Le\lceil K^{10}\rceil$. By Lemma~\ref{lem:28-4-tests} the products also have distinct images in $q_{H'}H'$, contradicting its order bound.

Thus the kernel inclusion holds. Left differences in $\mathscr S$ have length at most two in these generators, and $\theta$ factors through $\alpha$. So $h(V_1)=h(\alpha\mathscr S)\Ge f-O(\log K)=(1-o(1))f$ by Lemma~\ref{lem:28-3-orbit}.
\end{proof}
\chapter{The initial volume bound}\label{ch:growth}
Take a pair which passes the two growth tests \eqref{eq:29-tests}. We will prove that it admits a transfer. In the absence of a transfer, the action on one orbit from Chapter~\ref{ch:initial-orbit} gives a ball $V_1$ of log size at least $(1-o(1))f$, where $f=h(\alpha_H Y)$. This gives a group on which we can apply the moment tests of Chapter~\ref{sec:tests}.

The two volume ranges require different estimates. In the lower range one moment test suffices. In the higher range we first find a large centralizer, extract commuting elements from it, and apply a second test. Once every passing pair admits a transfer, counting transfers and failures of the growth tests gives the lower bound on the initial volume.

\section{A common short conjugator}\label{sec:pp-28-5}
We first give two lemmas for producing a common conjugator. The first reduces a calculation in an automorphism group to a single simple coordinate. The second uses a local model to shorten the resulting word while retaining all its successful tests.

\begin{lemma}\label{lem:28-5-common}
Let $D=\prod_{i\in I}T_i$ be a product of nonabelian simple groups. Regard $D$ as its own group of inner automorphisms and let $D\Le L\Le\operatorname{Aut}(D)$. Take symmetric generating sets $\Omega$ of $L$ and $\mathcal C$ of $D$, both containing $1$. Let $\gamma\Ge1$ satisfy $\mathcal C\subseteq\Omega^{\lfloor\gamma\rfloor}$. Fix an integer $m\Ge1$ and $s\Ge1$.

Suppose a coordinate $i$ is classical of sufficiently large natural dimension at most $X$. Assume that for $x\in\Omega^{\lfloor s\rfloor}$ and $u\in\mathcal C^m$ every nonidentity $[x,u]$ has nonidentity $i$-coordinate. For nonidentity $x_1,\ldots,x_m,z$ in $\Omega^{\lfloor s\rfloor}$, a single $g$ satisfies
\[
 |g|_\Omega\Le (X^{4m}+m+1)\gamma,\qquad
 [x_j,z^g]\ne1\quad\text{for at least }m/24\text{ indices}.
\]
\end{lemma}
\begin{proof}
An automorphism commuting with every inner automorphism fixes all elements, since $Z(D)=1$. For each $x_j$ choose a noncommuting letter of $\mathcal C$. In order, independently keep or omit each chosen letter with probabilities $1/2$ and form the product $u$. For any fixed $j$, condition on all choices except the last letter that fails to commute with $x_j$. The two products differ by a right factor which does not commute with $x_j$, since the subsequent letters do commute with it. Thus at least one of the two products fails to commute with $x_j$.

By expectation fix $u$ with at least $m/2$ nonidentity $[x_j,u]$. Choose $v\in\mathcal C$ with $[z,v]\ne1$. These nonidentity commutators belong to $D$ and are nontrivial at $i$. Apply Lemma~\ref{lem:13-simultaneous} in $T_i$ with the image of $\mathcal C$, and lift the word. There is $b\in\mathcal C^{\lfloor X^{4m}\rfloor}$ with $[[x_j,u],[z,v]^b]\ne1$ for at least $m/6$ indices.

For each such index at least one of $g=b,bv,u^{-1}b,u^{-1}bv$ works. Otherwise $x_j,x_j^u$ would both centralize $z^b,z^{bv}$. This would make $x_j(x_j^u)^{-1}$ commute with $z^b(z^{bv})^{-1}$, contrary to the choice of the index. One candidate works for at least $m/24$ indices, and all have the claimed length.
\end{proof}

\begin{lemma}\label{lem:28-5-shorten}
Let $J$ be a symmetric generating set containing $1$, with word balls $B_v$. Suppose there is a local unitary model $\pi$ on $B_{20(s+a)}$ of dimension $d$, error at most $\epsilon_0$ and operator separation $\norm{\pi(y)-I}\Ge c>0$ at each nonidentity element for a fixed $c$. Here $s,a\Ge1$. Let $m\Ge1$ be fixed, with $\epsilon_0^2d^{3m+1}=o(1)$.

Given $x_1,\ldots,x_m,z\in B_s$, suppose some $g_*\in B_a$ satisfies
\[
 [x_h,z^{g_*}]\ne1\qquad (1\Le h\Le m).
\]
The same conditions hold for some $g$ of $J$-length $O_{m,c}(d^{3m+1})$. Entries in the list may repeat.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Deleting a segment.} Take a shortest word $g=g_1\cdots g_b$ satisfying all the tests. Thus $b\Le a$. For $0\Le i\Le b$ use the prefix $p_i=g_1\cdots g_i$ and the suffix $s_i=g_{i+1}\cdots g_b$. We have $p_i s_i=g$. For $i<j$, the word $p_i s_j$ is shorter, so some $x_h$ commutes with $z^{p_i s_j}$.

\noindent\textup{(2)}\enspace \emph{Linearizing each test.} Give the space of $d$ by $d$ matrices the norm $|Z|=d^{-1/2}\norm{Z}_2$. Define
\[
 \begin{aligned}
 Z_j&=\pi(s_j)\pi(z)\pi(s_j)^*,\\
 D_{h,i}(Z)&=\pi(x_h)\pi(p_i)Z\pi(p_i)^*
                 -\pi(p_i)Z\pi(p_i)^*\pi(x_h).
 \end{aligned}
\]
Then $|Z_j|=1$ and the induced norm of $D_{h,i}$ is at most two. For $i\Le j$ we have
\[
 \bigl|\,|D_{h,i}(Z_j)|-
     |\pi([x_h,z^{p_i s_j}])-I|\,\bigr|\Le12\epsilon_0.
\]
Indeed right multiplication by the adjoints of $\pi(x_h)$ and $\pi(p_i)Z_j\pi(p_i)^*$ in that order gives the multiplicative commutator minus $I$. The expanded product has twelve factors, using $\pi(p_i)$ and $\pi(s_j)$ as single matrices. Every prefix has radius at most $4s+4a$, so the product estimate in Definition~\ref{def:11-model} applies. The normalized norm is bounded by the operator norm.

On the diagonal the normalized norm of the group matrix minus $I$ is at least $c/\sqrt d$ by operator separation. Thus $|D_{h,i}(Z_i)|\Ge c/(2\sqrt d)$ eventually. For $i<j$ some factor has $|D_{h,i}(Z_j)|\Le12\epsilon_0$.

\noindent\textup{(3)}\enspace \emph{Combining the tests.} Choose a norm one linear functional $\psi_{h,i}$ taking the value $|D_{h,i}(Z_i)|$ at $D_{h,i}(Z_i)$. In the Hilbert tensor power of dimension $d^{2m}$ use
\[
 v_j=Z_j^{\otimes m},\qquad
 \ell_i=\bigotimes_{h=1}^m(\psi_{h,i}\circ D_{h,i}).
\]
The vector norms are one and the functional norms are at most $2^m$. We have
\begin{equation}\label{eq:30-linear}
 |\ell_i(v_i)|\Ge(c/2)^m d^{-m/2},\qquad
 |\ell_i(v_j)|\Le 12\cdot 2^{m-1}\epsilon_0\quad(i<j).
\end{equation}
\noindent\textup{(4)}\enspace \emph{Comparing determinants.} Given at least $n=\lceil A d^{3m+1}\rceil$ indices for fixed $A$, keep the first $n$. In the tensor space of dimension $D=d^{2m}$ put $B_i=I+\sum_{j>i}v_jv_j^*$ using the retained indices. By \eqref{eq:30-linear}, for every $i$,
\[
 \ell_i B_i\ell_i^*\Le 4^m+n(12\cdot 2^{m-1}\epsilon_0)^2
                 \Le4^m+1,
\]
eventually. Cauchy--Schwarz applied to $\ell_i B_i^{1/2}$ and $B_i^{-1/2}v_i$ gives $v_i^* B_i^{-1}v_i\Ge c_m d^{-m}$ with $c_m=(c/2)^{2m}/(4^m+1)>0$. This bounds $\det(B_i+v_i v_i^*)/\det B_i=1+v_i^*B_i^{-1}v_i$ from below. Multiply the ratios and use the arithmetic--geometric mean inequality on the final eigenvalues to get
\[
 (1+c_m d^{-m})^n\Le(1+n/D)^D.
\]
Taking logarithms and dividing by $D$ gives $A d\log(1+c_m)\Le \log(2+A d^{m+1})$, using concavity. The right side is at most $\log(2+A)+(m+1)\log d$, a contradiction for sufficiently large fixed $A$ uniformly over $d\Ge1$.
\end{proof}

\section{Models at three radii}\label{sec:pp-28-6}
We return to the orbit $O$ and the group $L$ from Definition~\ref{def:28-3-orbit}. A model on a long ball shortens the conjugator. We then use this shorter conjugator to obtain an absolute trace gap on a smaller ball. The lower volume range will allow a further reduction in dimension.

\leavevmode\phantomsection\label{def:28-6-ranges}%
Use a passing pair without a transfer, with orbit group $L$ and word balls $V_s$. Call the range $\log f\Le K^{.472}$ low and its complement high. In both ranges
\[
 f\to\infty,\qquad \log f\Le K^{.525},
 \qquad h(V_1)\Ge(1-o(1))f.
\]
This follows from Lemma~\ref{lem:28-3-orbit}, \eqref{eq:29-kernel} and $Y\subseteq S^{X^2}$ in \eqref{eq:29-failure}.

\begin{lemma}\label{lem:28-6-models}
The following local unitary models have operator distance at least $5\cdot10^{-5}$ from each unit scalar at all nonidentity elements of their domains.
\begin{enumerate}
\item On $V_{X^{c_2+1000}}$ there is a model of error at most $X^{-1000}$ with $\log(2d_X)=O(K^{.525})$.
\item On $V_{M^a}$ there is a model $\pi_M$ of error at most $M^{-a}$, with absolute trace gap $10^{-36}/4$ and dimension satisfying
\[
 \log(2+d_M/f)=O(K^{.085}),\qquad
 \log(2d_M)=O(K^{.525}).
\]
In the low range we have $\log(2d_M)=O(K^{.472})$.
\item In the low range, on $V_{M_0^{405}}$ there is a model of error at most $M_0^{-1000}$ with $d_0\ll1+f/K^{.473}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For scale $P$, alphabet $J=V_{P^j}$ and integer $c'\Ge1000$, write
\[
 H_P=h(V_{P^{j+3000c'}}).
\]
Every test radius $P^{j+3000c'}$ below is at most $X^{a_X}$. By Lemma~\ref{lem:28-3-orbit} the corresponding ball does not contain $D$, and every nontrivial normal subgroup of $L$ contains $D$ and has trivial centralizer. The alphabet generates $L$. Thus whenever $H_P\Le P$, Proposition~\ref{prop:27-local-model} gives the required scalar separation on $J$, error at most $P^{-9c'}$ and dimension $O(1+H_P/\log P)$.

\noindent\textup{(1)}\enspace \emph{Long radius.} Take $P=X$, $j=c_2+1000$ and $c'=1000$. The volume comparison of Lemma~\ref{lem:28-3-orbit} and $\nu_B X^{a_X}X^2<X^C$ give
\[
 H_X\Le h(\Sigma^{\nu_B X^{a_X}})\Le h(S^{X^C})
           <\exp(K^{.525})=X^{o(1)}.
\]
This proves the first assertion.

\noindent\textup{(2)}\enspace \emph{Intermediate radius.} Put $P=M$, $j=b$, $c'=c$ from Definition~\ref{def:28-1-setup}. With $N=M^{a+1}$ and $s=M^a$ we have $R'=sN^{10m_*}=M^b$. Since $\nu_B<M$, the second inequality of \eqref{eq:29-tests} gives
\[
 H_M\Le h(\Sigma^{M^{C_R}})\Le f\exp(K^{.085})=M^{o(1)}.
\]
This provides a model on $V_{R'}$ of error at most $N^{-1000}$ and dimension satisfying the stated bounds, even after a factor of three.

To obtain the trace gap, consider nonidentity $x_1,\ldots,x_{m_*},z\in V_{R'}$. The image $\theta(\mathcal C)$ generates $D$, with $\Omega$-length at most $X^{C_{\mathrm{soc}}/10}$ by the rewriting in Lemma~\ref{lem:28-3-orbit}. For $x\in V_{R'}$ and $u\in\theta(\mathcal C)^{m_*}$ take the corresponding lifts to $B$. Their commutator has radical image in the socle and $Y$-length at most
\[
 2\nu_B R'+2m_*X^{C_{\mathrm{soc}}/10}<Q^{.21}.
\]
A nonidentity $[x,u]$ therefore has nontrivial $i$-coordinate, since the orbit belongs to $C_1$ and Lemma~\ref{lem:28-3-slow} applies. The natural dimension of $T_i$ is at most $X$ by $h(T_i)\Le X$ and the classical order estimate in Section~\ref{sec:13}. By Lemma~\ref{lem:28-5-common} a single conjugator of $\Omega$-length at most $X^{c_2}$ gives $[x_j,z^g]\ne1$ on at least $m_*/24$ indices.

Apply Lemma~\ref{lem:28-5-shorten} to this successful list in the long model. Its domain contains $V_{20(R'+X^{c_2})}$ and $X^{-2000}d_X^{3m_*+1}=o(1)$. The length reduces to
\[
 O(d_X^{3m_*+1})=M^{o(1)}\Le N,
\]
since $.525<.53$. The list lengths range over a fixed finite set. The ball $V_s$ generates the nontrivial group $L$, $h(V_{R'})\Le H_M\Le N$ and the dimension on $V_{R'}$ is at most $N^3$. Apply Proposition~\ref{prop:72-trace-gap} with size parameter $N$, $k=m_*$ and $R=R'$. It gives the asserted model with error at most $10N^{-1000}\Le M^{-a}$.

\noindent\textup{(3)}\enspace \emph{Short radius.} In the low range take $P=M_0$, $j=405$ and $c'=1000$. Since $\nu_B M_0^{405+3000\cdot1000}<U$, the first growth test gives $H_{M_0}\Le2f=M_0^{o(1)}$. Apply the initial observation with $\log M_0\Ge K^{.473}$.
\end{proof}

\begin{lemma}\label{lem:28-6-volume}
For any $1\Le s\Le e(.46)$ we have
\begin{equation}\label{eq:30-volume}
 \begin{aligned}
     h(V_{s e(.47)})&\Le2f,&
     h(V_{s M^{500}})&\Le M,\\
     h(V_{s M_0^{300}})&\Le M_0 &&\text{in the low range}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:28-3-orbit} the corresponding radii in $\Sigma$ are at most $\nu_B$ times these lengths. We have
\[
 \nu_B e(.46)\max\{e(.47),M_0^{300}\}<U,\qquad
 \nu_B e(.46) M^{500}<M^{C_R}.
\]
The first growth test gives the bound $2f$ in either range. In the low range we also have $2f=M_0^{o(1)}$. For the intermediate scale use the second test and $f\exp(K^{.085})=M^{o(1)}$ in both ranges.
\end{proof}

\section{Soluble subgroups in word balls}\label{sec:pp-28-7}
For the next estimate we work with a model on a ball in an arbitrary finite group. An initial bound on derived length lets us use the volume of this ball in place of an order bound on the subgroup. We will apply the estimate at successively shorter radii.

\leavevmode\phantomsection\label{hyp:28-7-local}%
Let $P$ be a sufficiently large integer and $s\Ge1$. Take increasing balls $V_r$ in a finite group with $h(V_{sP^{300}})\Le P$. On this ball assume a local unitary model of dimension $d\Le P^3$, error at most $P^{-1000}$ and operator distance at least $10^{-5}$ from the identity at nonidentity elements.

Let $\varnothing\ne Z\subseteq V_s$ generate a soluble subgroup $A$ with
\[
 \operatorname{dl} A\Le \ell=\lceil4\log_2 P\rceil.
\]
This last condition follows from $h(A)\Le P$ by Lemma~\ref{lem:41-derived-words}. Write $Y=Z\cup Z^{-1}\cup\{1\}$.

\begin{lemma}\label{lem:28-7-count}
We have
\[
 \operatorname{dl} A\ll\log(2d),\qquad h(Z)\ll d.
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Finite images.} Apply Lemma~\ref{lem:41-central-layers} to $J=U=A$ at scale $P$, obtaining $D_0=\langle\mathcal D\rangle$ with the stated generator and centralizer bounds. The model satisfies the hypotheses in Section~\ref{hyp:4-1-matrix-data} with $X=P$ and $\delta_0=10^{-5}$. Write $\sigma$ for the permutation from Lemma~\ref{lem:42-block-action} on $A\cap V_{sP^{90}}$ and $\tau$ for the combined action of Lemma~\ref{lem:43-column-action} on block-fixing members of $A\cap V_{sP^{50}}$.

On any alphabet in $V_{sP^{20}}$, case~2 of Lemma~\ref{lem:41-derived-words} gives generators through depth $\ell$ of letter length $O(P^9)\Le P^{10}$, since the $P^{12}$-ball has radius at most $sP^{32}$. Also, by Lemma~\ref{lem:81-local-solubility}, any product-preserving map on the $P^{15}$-ball in symmetric letters of $A$ containing $1$, with target of log order at most $P^6$, generates on these letters a group of derived length at most $\ell$.

For $\sigma$ on $Y$ the target has log order at most $d\log(2d)\Le P^5$. Thus the image generated is soluble, and of log order $O(d)$ by Lemma~\ref{lem:44-soluble-permutations}. Its derived length $j\Le\ell$ satisfies $j\ll\log(2d)$ by Lemma~\ref{lem:41-derived-words} with a sufficiently large constant added to the log order bound.

Take symmetric generators $Y_1$ with $1$ for $A^{(j)}$ of $Y$-length at most $P^{10}$ by the word bound above. The expressions have trivial block permutation by local multiplication. All words of $Y_1$-length at most $P^{15}$ still fix the blocks and lie in $V_{sP^{25}}$. Thus $\tau$ applies there, with target of log order $O(d)\Le P^5$ by Lemma~\ref{lem:43-column-action}. The generated image is again soluble, of derived length $j'\Le\ell$ with $j'\ll\log(2d)$.

Using $Y_1$ for the conjugations, take generators $Y_2$ with $1$ and inverses for $A^{(j+j')}$ of $Y_1$-length at most $P^{10}$. They have trivial $\tau$ by the expressions just constructed. All prefixes in $Y_1$ remain in the domain of $\tau$.

\noindent\textup{(2)}\enspace \emph{The last two groups.} For $c\in\mathcal D$ and $y\in Y_2$, $[y,c]$ lies in $Z(D_0)$ and commutes with $Y_2$ by Lemma~\ref{lem:43-phase-witness}. Thus $[uv,c]=u[v,c]u^{-1}[u,c]$ extends $y\mapsto[y,c]$ to a homomorphism from $\langle Y_2\rangle$ to that abelian group. It follows that $A^{(j+j'+1)}\Le C_A(D_0)$.

This derived group has generators of radius at most $sP^{30}$ by the same word bound with the letters $Y_2\subseteq V_{sP^{20}}$. These generators lie in the center of the centralizer. Therefore $\operatorname{dl}A\Le j+j'+2$.

\noindent\textup{(3)}\enspace \emph{Counting.} Record $\sigma$ on $Y$ and in each class left divide by one of its members. Repeat with $\tau$ on the resulting block-fixing elements, now obtaining elements $u$ with trivial $\tau$. Every translated element is a left difference of two elements of $Y$, since previous common left translations cancel. In particular the elements stay in $V_{2s}$. The first recording costs $O(d)$ in log size by part~1, and the second costs $O(d)$ even using the entire target of $\tau$.

Each $c\in\mathcal D$ fixes the blocks since it centralizes $Z(D_0)$. We have $[u,c]\in Z(D_0)$ for every such $c$. Left differences within a class still have trivial $\sigma$ and $\tau$ by local multiplication, so Lemma~\ref{lem:43-phase-witness} also applies to them. Record, on each block $E$, the column $(\chi_E(u,c))_{c\in\mathcal D}$. By Lemma~\ref{lem:42-column-bound} the total log cost is at most $\sum_E\log(2n_E^2)=O(d)$. After another left translation the elements commute with $\mathcal D$ by Lemma~\ref{lem:42-phase-rules}, since the commutators belong to the center and have all phases one. They lie in $C_A(D_0)\cap V_{2s}\subseteq Z(C_A(D_0))$, hence commute pairwise.

The simultaneous diagonal approximations on this class have mutual operator distances at least $10^{-5}/2$ by separation on left differences and Lemma~\ref{lem:42-diagonal-approximation}. Recording an arc of smaller diameter from a fixed finite partition of the unit circle for each diagonal entry identifies a member at log cost $O(d)$. This gives $h(Z)\Le h(Y)\ll d$.
\end{proof}

\begin{lemma}\label{lem:28-7-tiny}
For any finite group $J$ generated by a symmetric set $Y$ containing $1$, suppose $h(q_J J)\Le K^{1.2}$. There is a nonempty $A\subseteq Y^{e(.43)}$ generating a soluble group such that
\[
 h(q_J J)\ll(\log K)^2 h(A).
\]
\end{lemma}
\begin{proof}
In the trivial quotient case take $A=\{1\}$. Otherwise put $N=\prod_{i=1}^j T_i$ for the socle of $q_J J$. Faithfulness of the action on $N$ and Kohl's bound \citep[Theorem~1]{Kohl} give
\[
 h(q_J J)\Le j\log j+h(N)+O(j\log K)
                  \ll h(N)\log K,
\]
since $j\Le h(N)\Le K^{1.2}$. Apply Lemma~\ref{lem:63-base} to $q_J J$ with parameter $\lceil K^{1.2}\rceil$ and the image letters. Its radical is trivial and Lemma~\ref{lem:61-small} supplies the section range. Thus $N$ has generators lifting to words of length $K^{O(1)}$.

Each $T_i$ has log diameter $O(K^{.42})$ by Lemma~\ref{lem:6-1-power}, since $1.2\cdot .35=.42$. The direct product estimate \citep[Theorem~5.5]{EMST} costs a polynomial in $K$, as both the number of factors and their ranks, including alternating degrees, are $O(K^{1.2})$. Thus every element of $N$ lifts in $Y^{e(.43)}$.

Each $T_i$ has a soluble subgroup of log order $\gg h(T_i)/\log K$. For $A_m$ take $\lfloor m/3\rfloor$ disjoint three-cycles, using $m=O(K^{1.2})$ and $h(A_m)\Le m\log m$. In Lie type take a Sylow subgroup in defining characteristic $p$.

Indeed, with rank $r$ and field parameter $q$, the order formulas \citep[Chapters 3 and 4]{Wilson} give $h(T_i)\ll r^2\log q$ and $|T_i|_p=q^{N_i}$ with $N_i\gg r^2$, outside a finite list. In types $A_r,B_r,C_r,D_r$, including the unitary and minus forms, the respective exponents are $r(r+1)/2,r^2,r^2,r(r-1)$, with central quotients of order prime to $p$. For the exceptional families the rank is bounded and the order has a factor $q$ in its $p$-part. A finite $p$-group is soluble. For the remaining finite list use nontrivial cyclic subgroups, adjusting the constant.

Lift one representative per member of the product of these soluble subgroups. The lifts generate a subgroup of a soluble extension and have log count $\gg h(N)/\log K$, proving the claim.
\end{proof}

\section{Two tests for a transfer}\label{sec:pp-28-8}
Again fix a passing pair without a transfer and use the two ranges defined in Section~\ref{sec:pp-28-6}. We bound the log sizes of soluble sets and then of centralizers on the orbit. At low volume this suffices for the moment test. At high volume we will also need the soluble set found inside a large centralizer, in order to extract commuting elements for a second test.

\begin{lemma}\label{lem:28-8-soluble}
Let $\varnothing\ne Z\subseteq V_{e(.46)}$ generate a soluble group. Put $W_d=\log(2d_M)$.
\begin{enumerate}
\item In both ranges $\operatorname{dl}\langle Z\rangle=o(\log M)$ and $W_d\to\infty$.
\item In the low range
\[
 h(Z)\ll f/K^{.473},\qquad
 W_d=O(K^{.472}),\qquad W_d^2=o(f).
\]
\item In the high range $h(Z)<f/K^{.12}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Derived length and packing.} Put $s=e(.46)$. In the long model of Lemma~\ref{lem:28-6-models} use Lemma~\ref{lem:28-7-count} with $P=X$ and base radius $s$. We have $h(L)\Le X$, $sX^{300}<X^{c_2+1000}$, $d_X\Le X^3$ and the derived length hypothesis follows from the order bound. Thus
\[
 \operatorname{dl}\langle Z\rangle
      \ll\log(2d_X)=O(K^{.525})=o(\log M).
\]
In the intermediate model of dimension $d=d_M$, the images of $V_1$ have mutual operator distances at least $10^{-5}$ by applying the model rules to left differences. Disjoint balls of radius $10^{-6}$ about them fit in the ball of radius two in the real normed space of dimension $2d^2$. Comparing volumes gives
\[
 f\ll h(V_1)\ll d^2,
\]
by \eqref{eq:29-kernel}. In particular $W_d\to\infty$ since $f\to\infty$.

\noindent\textup{(2)}\enspace \emph{Two shorter scales.} In the low range use Lemma~\ref{lem:28-7-count} with $P=M$, then $P=M_0$, both at the same $s$. The bounds on the two volumes follow from \eqref{eq:30-volume}. Both domains include $V_{sP^{300}}$, since $s\Le M_0<M$ and $a>405$. The dimensions are $P^{o(1)}$ at their respective scales and the errors at most $P^{-1000}$ by Lemma~\ref{lem:28-6-models}. The first application gives
\[
 \operatorname{dl}\langle Z\rangle
        \ll W_d=O(K^{.472})=o(\log M_0),
\]
allowing the second, which gives $h(Z)\ll d_0$. Since $f\gg K^{.474}$ by Lemma~\ref{lem:28-3-orbit}, we have $d_0\ll 1+f/K^{.473}\ll f/K^{.473}$. Moreover $W_d=O(\log(2f)+K^{.085})$ by Lemma~\ref{lem:28-6-models}, so $W_d^2=o(f)$.

\noindent\textup{(3)}\enspace \emph{High volume.} Apply Proposition~\ref{prop:23-3-starter} to $L$ with $F=f$ and balls $\widetilde V_t=V_{st}$. The first ball generates, $h(L)\Le X$ and $\operatorname{Rad}L=1$ by Lemma~\ref{lem:28-3-orbit}. We have
\[
 K^{.472}<\log F\Le K^{.525},\qquad
 h(\widetilde V_{e(.47)})\Le2F,\qquad
 h(\widetilde V_{M^{500}})\Le M,
\]
by \eqref{eq:30-volume}. The intermediate model has $d_M\Le F e(.09)$, since $\log(2+d_M/f)=O(K^{.085})$. Its error is at most $M^{-1000}$, and its absolute trace gap gives a fixed real trace gap. Its domain contains $\widetilde V_{M^{4C_{\mathrm{soc}}+1700}}$ since $s<M$. Part~1 gives the remaining derived length bound, yielding the assertion.
\end{proof}

\begin{lemma}\label{lem:28-8-centralizers}
Let $1\Le r\Le e(.20)$ and $1\ne y\in V_r$. Write $\mathcal E=C_L(y)\cap V_r$. Then
\begin{equation}\label{eq:30-centralizers}
 h(\mathcal E)\Le f/K^\vartheta,\qquad
 \vartheta=
 \begin{cases}
      .4725 &\text{in the low range},\\
      .117  &\text{in the high range}
 \end{cases}.
\end{equation}
In the high range there is also a set $Z\subseteq V_{2r}$ generating a soluble group with $h(Z)\Ge h(\mathcal E)-f/K^3-K^{1.2}$.
\end{lemma}
\begin{proof}
Take one lift $x$ of $y$ and one lift of each element of $\mathcal E$, all in $\mathscr S^{\lfloor r\rfloor}$. Let $\widehat{\mathcal E}$ be the latter set. Put $Y'=\widehat{\mathcal E}\cup\widehat{\mathcal E}^{-1}\cup\{1\}$ and $H'=\langle Y'\rangle$. Then $\alpha(x)\ne1$. Each commutator of $x$ with a letter of $Y'$ lies in $\ker\theta$ and has $\mathscr S$-length at most $4r<e(.23)$, so belongs to $\ker\alpha$ by \eqref{eq:29-kernel}.

Since $Y'\subseteq Y^{e(.24)}$ and $x\in Y^{Q^{1/4}}$, the failure of \eqref{eq:29-transfer} forces $h(\alpha_{H'}Y')<f/K^3$. Take a largest $\alpha_{H'}$ fiber $\widehat{\mathcal E}_0$ within $\widehat{\mathcal E}$, choose $x_0$ in it and let
\[
 J=\langle x_0^{-1}\widehat{\mathcal E}_0\rangle,\qquad
 E_0=\theta(x_0^{-1}\widehat{\mathcal E}_0),\qquad
 J_0=\theta J=\langle E_0\rangle.
\]
The original choice of lifts was injective under $\theta$, so $h(E_0)\Ge h(\mathcal E)-f/K^3$. We have $J\Le\ker\alpha_{H'}$, which has no large section by Lemma~\ref{lem:25-4-nesting}. Applying Lemma~\ref{lem:28-2-records} to $J$ with the displayed generators symmetrized and with identity gives
\[
 h(q_{J_0}J_0)\Le h(q_JJ)\Le K^{1.2}.
\]
Indeed these generators have $S$-length at most $2\nu_B r X^2\Le X^{120}$, and $\theta(\operatorname{Rad}J)$ is soluble and normal in $J_0$.

In $E_0$ choose a largest fiber of $q_{J_0}$. Left divide by one member to obtain $Z\subseteq\operatorname{Rad}J_0$. The translation by $\theta(x_0)^{-1}$ cancels in differences, so $Z\subseteq V_{2r}$. Hence
\[
 h(\mathcal E)\Le f/K^3+h(q_{J_0}J_0)+h(Z).
\]
This gives the additional claim and, by Lemma~\ref{lem:28-8-soluble}, the high bound as $f/K^3+K^{1.2}+f/K^{.12}\Le f/K^{.117}$.

In the low range apply Lemma~\ref{lem:28-7-tiny} to $J_0$ with $E_0$, its inverses and identity. The resulting soluble sample belongs to $V_{2r e(.43)}\subseteq V_{e(.46)}$ since $4r<e(.23)$. Another application of Lemma~\ref{lem:28-8-soluble} gives
\[
 h(q_{J_0}J_0)\ll f(\log K)^2/K^{.473},\qquad
 h(\mathcal E)\Le f/K^3+O(f(\log K)^2/K^{.473})\Le f/K^{.4725}.
\]
This proves both bounds.
\end{proof}

\begin{lemma}\label{lem:28-8-transfer}
For all sufficiently large parameters, every passing pair admits a transfer.
\end{lemma}
\begin{proof}
Suppose otherwise along a subsequence. We have the orbit models of Lemma~\ref{lem:28-6-models}. Use one of the two ranges throughout by taking a further subsequence.

\noindent\textup{(1)}\enspace \emph{Nearly constant volume.} In the sequence
\[
 1,e(.12),e(.12)^2,\ldots,e(.12)^{\lceil K^{.01}\rceil},
\]
every radius is less than $e(.14)$. The log sizes of the balls start at $(1-o(1))f$ or more by \eqref{eq:29-kernel} and end at most $2f$ by \eqref{eq:30-volume}. Since the number of steps tends to infinity, two consecutive radii $p,q$ satisfy
\[
 f_*=h(V_p)\Ge(1-o(1))f,\qquad
 h(V_q)=(1+o(1))f_*.
\]
For the moment tests below use balls $\widetilde V_t=V_{ut}$ where $p\Le u$ and $uW^6\Le q$. Their log volumes at $1,W^6$ are both $(1+o(1))f_*$. Use $\pi_M$ throughout. It has fixed absolute trace gap and operator error at most $M^{-a}\Le\exp(-100W)$ for all the parameters below, since $W=O(K^{.525})$.

\noindent\textup{(2)}\enspace \emph{Test at the dimension scale.} Take $W=W_d=\log(2d_M)$ and $u=p$. We have $W_d\to\infty$ by Lemma~\ref{lem:28-8-soluble}, $pW_d^6<q$ and $W_d^2=o(f_*)$. The last estimate in the low range follows from the same lemma, and in the high range from $\log f>K^{.472}$.

In the low range \eqref{eq:30-centralizers} gives the remaining condition in Section~\ref{hyp:131-screen} with $\Gamma=f/K^{.4725}=o(f_*/W_d)$, using $W_d=O(K^{.472})$. Part~2 of Proposition~\ref{prop:133-detection} gives a contradiction.

In the high range put
\[
 u_1=p\lceil K^{10}\rceil,\qquad
 u_2=2u_1e(.10),\qquad W_0=K^{.110}.
\]
We have $pW_d^6\Le u_1$ and $u_2 W_0^6<q$ since $q/p=e(.12)$. If every nonidentity element in $V_{u_1}$ had centralizer there of log size at most $f/K^2=o(f_*/W_d)$, part~2 of Proposition~\ref{prop:133-detection} would again give a contradiction. Thus some such centralizer exceeds this bound.

\noindent\textup{(3)}\enspace \emph{Commuting words.} The last part of Lemma~\ref{lem:28-8-centralizers} gives $Z\subseteq V_{2u_1}$ generating a soluble group with
\[
 b_Z=h(Z)> f/K^2-f/K^3-K^{1.2}\Ge f/(2K^2).
\]
Use Lemma~\ref{lem:17-1-local} with balls $V_{2u_1t}$. The derived length is $o(\log M)$ by Lemma~\ref{lem:28-8-soluble}, and \eqref{eq:30-volume} bounds $h(V_{2u_1 M^{500}})$ by $M$. The model $\pi_M$ covers $V_{2u_1 M^{400}}$ with the required dimension, error and trace gap. Also $b_Z\Ge(\log M)^5$ and
\[
 L_*=\log\bigl((\log M)^4(2+d_M/b_Z)\bigr)=O(K^{.085})=o(\log M),
\]
by the bound for $d_M/f$. The length factor $\exp(O(L_*))$ is at most $e(.10)$. Thus there is a pairwise commuting set $A\subseteq V_{u_2}$ with
\[
 h(A)\gg b_Z/\log^2(2+d_M/b_Z)\gg f/K^3.
\]
\noindent\textup{(4)}\enspace \emph{Test at the smaller scale.} Take $W=W_0$ and $u=u_2$. We have $W_0^2=o(f_*)$ and \eqref{eq:30-centralizers} gives $\Gamma=f/K^{.117}=o(f_*/W_0)$. Part~1 of Proposition~\ref{prop:133-detection} yields a state $\rho$ with
\[
 |\operatorname{tr}(\rho\pi_M(z))|\Le 2\exp(-W_0)
                   \qquad(1\ne z\in V_{2u_2}).
\]
This covers all nonidentity left differences in $A$. Use Corollary~\ref{cor:91-gram} with size parameter $M$. We have $A\cup A^2\cup A^{-1}A\subseteq V_{2u_2}$, $d_M\Le M^4$ and error at most $M^{-100}$. Hence
\[
 h(A)\ll(1+d_M\exp(-2W_0))\log(2d_M)=o(f/K^3),
\]
since $\log(2+d_M/f)=O(K^{.085})=o(W_0)$ and $\log f>K^{.472}$. This contradicts the commuting set bound. Both ranges are excluded.
\end{proof}

\section{Growth at the initial radius}\label{sec:pp-28-9}
Each transfer changes the action, and the new volume may be in either range. We can nevertheless count all the transfers by one centralizer chain in the original group $G$. The resulting bound makes the accumulated cost of both growth tests small enough to continue the process indefinitely.

\begin{proposition}\label{prop:28-9-initial}
There is an absolute integer $C$ such that for every sufficiently large integer $X$, every nonabelian finite simple group $G$ of log order at most $X$ and every symmetric generating set $S$ containing $1$,
\[
 \Delta(G,S)\Le X^C
 \qquad\text{or}\qquad
   \log h(S^{X^C})\Ge(\log X)^{.525}.
\]
\end{proposition}
\begin{proof}
Choose $C$ as in Definition~\ref{def:28-1-setup} and suppose \eqref{eq:29-failure} holds. Start at $(G,S)$ with $f=h(S)$ since $G$ is large by Lemma~\ref{lem:28-1-parent} and its inner action is faithful. Apply the two tests \eqref{eq:29-tests}.

\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item If either test fails, choose one failed test and replace $Y$ by the corresponding power, leaving $H$ and the action unchanged. The respective multipliers of $f$ exceed $2$ and $\exp(K^{.085})$.
\item If both tests pass, use Lemma~\ref{lem:28-8-transfer} and take the new pair in \eqref{eq:29-transfer}.
\end{itemize}
Let $g_1,g_2$ count the updates made for each failed test and let $m$ count the transfers. If both tests fail, count only the chosen update. The product of the length multipliers bounds the $S$-length of every current letter. In any prefix with product at most $X$, part~2 of Lemma~\ref{lem:28-2-chains} gives $m=O(K^{.525})$. Since $f\Le h(S^{X^C})$ we have
\[
 \log h(S)+g_1\log2+g_2K^{.085}-3m\log K
                    \Le\log f\Le K^{.525}.
\]
Here $|S|\Ge3$, so $\log h(S)>0$. Thus $g_1=O(K^{.525}\log K)$ and $g_2=O(K^{.440}\log K)$. Even including one further step the logarithm of the product is at most
\[
 \begin{aligned}
   &(m+1)\log e(.24)+(g_1+1)\log U+(g_2+1)C_R\log M\\
   &\hspace{3em}=O\bigl((K^{.765}+K^{.999}+K^{.970})\log K\bigr)=o(K).
 \end{aligned}
\]
Hence there is no first step taking the product beyond $X$. All pairs remain current pairs and every step preserves $f>0$. The estimates are uniform since a sequence of failing pairs at arbitrarily large $X$ would contradict the preceding local lemmas on that sequence. Every step admits a successor, contrary to the bounds on the three counts.
\end{proof}

\begin{corollary}\label{cor:28-9-volume}
For a violating extremal pair,
\begin{equation}\label{eq:30-start-volume}
 K^{.524}< k\Le\log Z=o(K).
\end{equation}
\end{corollary}
\begin{proof}
Return to the scales of Definition~\ref{def:25-1-scales}. By Lemmas~\ref{lem:25-1-size} and~\ref{lem:12-comparison}, $\Delta(P,S)$ exceeds every fixed power of $X$. The group has log order at most $Z\Le X$. Therefore Proposition~\ref{prop:28-9-initial} and \eqref{eq:25-growth} give
\[
 K^{.525}\Le\log h(S^{X^C})
           \Le\log H(X^C)\Le k+CL.
\]
Since $L=K^{.5004}$ we obtain the lower bound. The upper bound follows from $h(S)\Le Z$.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Models on one orbit}\label{part:coordinate}
\chapter{Selecting a simple factor}\label{ch:selection}
Return to the maximizing pair $(P,S)$ and the scales \eqref{eq:25-scale} and \eqref{eq:iteration-scales}. We now have \eqref{eq:30-start-volume}. This lower bound on $k$ allows us to discard records of log size polynomial in $K$ even after several restrictions of the generators.

Our first task is to account for the short generators by their actions on orbits of simple factors. The support classes of Chapter~\ref{ch:volume} reduce the number of orbits to consider. A second comparison of supports groups the classes into blocks. For each block carrying enough of the volume we will construct a quotient in which short words can be distinguished by their action on a single orbit. This quotient will carry an orthogonal representation measuring displacement.

\section{The maximal support classes}\label{sec:pp-29-1}
We specify the volume bounds at which to use the support classes. The shorter test concerns only the selected factors. The longer test counts every element of small displacement in a quotient by a soluble group.

\begin{definition}\label{def:29-1-passing}
Use \eqref{eq:25-extremal} with $K^{.524}<k=o(K)$. Recall that $h(A)=\log|A|$, $h=h(S)$ and
\[
 E=K^3+Kh e^{-L},\qquad e(c)=\lceil\exp(K^c)\rceil,\qquad
 T=e(.499),\quad R=e(.52).
\]
Fix integers $B_{\mathrm{sup}}\Ge1101$ and $A_0>B_{\mathrm{sup}}+2000$. When $\log n>20a$ use a position as in Definition~\ref{def:25-8-position}, consisting of $\Gamma\Le P$ with soluble normal subgroup $N$, projection $\pi:\Gamma\to G=\Gamma/N$, displacement $d_N$ and balls $B(s)=\{g:d_N(g)\Le s\}$. The quotient $q_\Gamma$ by the soluble radical factors through $G$. The resulting map is injective on $B(X^2)$, with representatives of parent displacement at most $X^{18}$ there by Lemmas~\ref{lem:25-8-comparison} and~\ref{lem:25-8-representatives}.

For $1\Le r_N=X^{o(1)}$ take $1\in Y=Y^{-1}\subseteq\Gamma\cap V_{X^{26}}$ generating $\Gamma$ and satisfying $\pi Y\subseteq B(r_N)$. Here $V_s$ is the displacement ball in $P$ and $\alpha_\Gamma$ is the action of Definition~\ref{def:25-2-action}. Put $S_N=\pi Y,\ \Sigma=\alpha_\Gamma Y,\ f=h(\Sigma)$. We call these data a \emph{passing table} if
\begin{equation}\label{eq:31-passing}
 f\Ge h e^{-4L_-},\qquad h(\Sigma^T)\Le2f,\qquad
 h(B(r_N R^{A_0+2}))\Le f\exp(K^{.108})+O(E).
\end{equation}
When $\log n\Le20a$, use the same definition with $\Gamma=P$, $N=1$, $d_N=\ell_P$, $\alpha_P$ the identity, $Y=S$ and $r_N=1$. In this case regard the unique source as selected. The radical quotient is the group itself.

We now specify the lower bound on $C_0$ required in Definition~\ref{def:25-1-weight}. First fix $C_{\mathrm{soc}}$ from Lemma~\ref{lem:61-small} and put $\gamma_+=10^{-36}/4$. Choose an integer $A_+$ larger than
$10^{13}\gamma_+^{-2}+10^{12}C_{\mathrm{soc}}+10^{14}$, increasing it to meet any other prescribed fixed domain exponent. Put $m_*=10^{12}$ and fix integers
\[
 A'=A_++10m_*(A_++1)+10,\quad
 c_+>10(A'+10^{11}),\qquad C_0>100(A'+3000c_++C_{\mathrm{soc}}+10).
\]
Thus $Q=X^{C_0}$ can be used for conditional inner alphabets while the socle generators themselves use only $X^{C_{\mathrm{soc}}}$. Choose $R_0$ as in \eqref{eq:25-loss} after fixing $C_0$ and before taking the maximum.
\end{definition}

\begin{lemma}\label{lem:29-1-cost}
For a passing table, $h e^{-4L_-}\Le f\Le h e^{26L}$. If $d\Ge0$, $\log(2+d/f)=O(L)$, $F\Ge f/K^{20}$, $W=K^{.51}$, $B_{\mathrm{ad}}=K^{.49}$ and $c,C$ are arbitrary positive constants then
\begin{equation}\label{eq:31-cost}
 K^c\bigl(E+d e^{-W}(1+W)^2+e^{CW}(1+W)^3\bigr)
                         =o(F e^{-B_{\mathrm{ad}}}).
\end{equation}
\end{lemma}
\begin{proof}
Since $Y\subseteq V_{X^{26}}$, the upper bound on $f$ follows from \eqref{eq:25-growth}. Thus $\log f=k+O(L)$. For the term with $h e^{-L}$ use $B_{\mathrm{ad}}+4L_-+O(\log K)=o(L)$. For the dimension term use $B_{\mathrm{ad}}+O(L)=o(W)$. The two remaining terms follow from $W=o(\log f)$.
\end{proof}

\begin{definition}\label{def:29-1-classes}
Use the socle of $\Gamma/\operatorname{Rad}\Gamma$ and all its large coordinates with alphabet $Y$ and parameter $Q$. For a source $j$ write $U_j$ for its simple group and $J_j$ for its generating set of inner actions induced by words of length at most $Q$. Call a source \emph{hard} if it is selected and $\Delta(U_j,J_j)>D_*$. Take the maximal support classes $C_1,\ldots,C_m$ of Lemma~\ref{lem:25-9-classes}. Thus the support comparison uses short words mapping into the socle. A coordinate precedes another if its occurrence in a support forces the other's occurrence. The classes are the maximal equivalence classes of this preorder.

Let $\Gamma^\circ$ be the kernel of the permutation of the maximal classes, $G^\circ=\pi\Gamma^\circ$, and put
\[
 S_0=G^\circ\cap S_N^{e(.51)}.
\]
For each $C_i$ choose a hard source $j_i$ if one exists and an arbitrary source otherwise. Let $O_i=\Gamma^\circ j_i$, let $\theta_i:G^\circ\to L_i$ be the action on the factors of that orbit, with $L_i$ its actual image, and put $\Omega_i=\theta_i S_0$. The full action on the visible small factors of Section~\ref{def:63-coordinates} is denoted by $\varphi$.
\end{definition}

\begin{lemma}\label{lem:29-1-classes}
These data satisfy the following properties.
\begin{enumerate}
\item There are $m=O(K)$ maximal classes. The stabilizer of one has index $O(K)$. Each of $\Gamma^\circ$ and $G^\circ$ is generated by its elements of length at most $e(.51)$ in $Y$ and $S_N$ respectively. Words in these kernels can be rewritten in the indicated generators without increasing their lengths.
\item A word of $Y$-length at most $Q^{.15}$ acting trivially at one source of $C_i$ acts trivially on all of $C_i$. The actions on all $O_i$ together with $\varphi$ detect the radical quotient of such words in $\Gamma^\circ$, and $h(\varphi G)=O(K^3)$.
\item $L_i$ contains all inner automorphisms on its factors and permutes them transitively. If $h(\Omega_i)\Ge f/K^{20}$, then $j_i$ is hard. Each nonidentity element of $\Omega_i^{\lfloor Q^{.14}\rfloor}$ acts nontrivially at every source of $O_i$.
\item In the case $\Gamma=P,\ Y=S$ specified for small dimension, the volume requirements hold. There is one class with one source, which is hard.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Permutation kernel.} Use Lemma~\ref{lem:25-9-classes} with the parent model of Lemma~\ref{lem:25-2-windows} on $Y^{\lfloor Q^{10}\rfloor}$. The class permutation factors through the radical quotient. The diameter of its image is at most $\exp O(\sqrt{K}\log^3(2K))$ by Lemma~\ref{lem:25-9-permutation}. Representatives of length bounded by this diameter give, on inserting them between successive letters of a kernel word, one kernel generator per letter of length at most twice this bound plus one. This is below $e(.51)$. Also $S_0=\pi(\Gamma^\circ\cap Y^{e(.51)})$.

\noindent\textup{(2)}\enspace \emph{Detection.} Commute the word with each member of the generating set in Lemma~\ref{lem:63-base} taken at $X^{C_{\mathrm{soc}}}$. Each commutator maps into the socle and has length at most $2Q^{.15}+2X^{C_{\mathrm{soc}}/10}<Q^{.21}$. If the original word acts trivially at a source, that source is absent from all these supports. Thus its whole class is absent. On every coordinate in that class the two homomorphisms on the socle, projection and projection after conjugation, agree on the generating set. They are equal, which gives the first assertion. In particular it applies to words of length $X^4$.

If all the indicated actions are trivial, each commutator misses every maximal class and so has no large support. Its length is below $Q^{1/4}$, hence all remaining support is visible and therefore absent. The word centralizes the socle modulo the radical. The socle has trivial centralizer there by Section~\ref{def:63-socle}. The full visible action costs $O(K^3)$ by Lemmas~\ref{lem:63-visible} and~\ref{lem:84-visible-size}, applied with the parent model at displacement $X^{26}Q$ enlarged by $X^{300}$. The choices of outer automorphism contribute at most a constant times the sum of the log orders by Kohl's bound \citep[Theorem~1]{Kohl}.

\noindent\textup{(3)}\enspace \emph{Hard sources.} Socle lifts belong to $\Gamma^\circ$, so its image contains all inner factors. Transitivity is by definition. For the last assertion, lift an $\Omega_i$ word to a $Y$ word of length at most $e(.51)Q^{.14}<Q^{.15}$ and use part~2.

Suppose there is no hard source in a class. If all its sources have $h(J_j)\Ge h e^{-L}$, every unselected one has $\Delta(U_j,J_j)\Le D_1\Le D_*$ by part~2 of Lemma~\ref{lem:25-1-comparison}. The density test applies since $\log|U_j|\Le\log |P|$. The selected sources have diameter at most $D_*$ by hypothesis. By the support intersection in Lemma~\ref{lem:25-9-classes} there is a word mapping into the socle of length at most $Q^{1/4}$, with nonempty large support contained in the class. The small sources on that support have diameter below $D_*$ by Lemmas~\ref{lem:61-small} and~\ref{lem:25-1-size}.

By Lemma~\ref{lem:63-isolate} every element of one large factor then lifts over a soluble kernel into $V_s$ for $s=X^{26}Q^2 D_*$. Since $sX^{300}<DX^{-C_L}$, the model of Lemma~\ref{lem:25-2-windows} and Proposition~\ref{prop:46-simple-section} contradict largeness. Some source thus has $h(J_j)<h e^{-L}$. Acting on this one source costs $O(K)$ for the destination and outer isomorphism, then at most $h(J_j)$ for the inner choice by taking left differences of length at most $2e(.51)$. Part~2 shows that this determines the action on $O_i$. It follows from Lemma~\ref{lem:29-1-cost} that $h(\Omega_i)<f/K^{20}$.

\noindent\textup{(4)}\enspace \emph{Small natural dimension.} Here $f=h$. The powers $T$ and $R^{A_0+2}$ have $L\log T/K=o(1)$ and $(A_0+2)L\log R/K=O(K^{.0204})=o(K^{.108})$. Thus \eqref{eq:25-growth} gives the two upper bounds in \eqref{eq:31-passing}. The single source is selected, and $\Omega_1$ contains $S$, so part~3 applies.
\end{proof}

\section{A model for the orbit action}\label{sec:pp-29-2}
The choice of a hard source has two consequences. It gives a lower bound for displacement in the conditional alphabet. It also excludes normal subgroups of the orbit action from a long word ball. The latter fact lets us model the entire orbit without inducing a representation from a point stabilizer.

\begin{definition}\label{def:29-2-active}
Call an index $i$ \emph{active} if $h(\Omega_i)\Ge f/K^{20}$. Write $U=U_{j_i}$, $J=J_{j_i}$, and let $F_i\Le L_i$ be the subgroup fixing $j_i$ and acting there by inner automorphisms. Write $\chi:F_i\to U$ for the corresponding homomorphism. Throughout this chapter $U$ denotes this simple group.
\end{definition}

\begin{lemma}\label{lem:29-2-source}
For an active orbit the following assertions hold.
\begin{enumerate}
\item We have $D_J\Ge D X^{-R_0-2}$. The index $q=[L_i:F_i]$ is $O(X)$. For each left coset $a$ of $F_i$ choose a representative $s_a$ of least $\Omega_i$-length. Then
\begin{equation}\label{eq:31-transition}
 \chi(s_{\omega a}^{-1}\omega s_a)\in J
                       \qquad(\omega\in\Omega_i).
\end{equation}
\item Every nontrivial normal subgroup of $L_i$ contains the product of inner factors and has trivial centralizer. This product is not contained in $\Omega_i^{\lfloor Q^{.8}\rfloor}$.
\item Given any fixed positive integer $m$, for all sufficiently large $X$, for every subgroup $H\Le L_i$ of index at most $m$ and every $1\ne x\in\Omega_i^{\lfloor Q^{.14}\rfloor}$,
\[
 C_{L_i}(\langle x^H\rangle)=1.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The lower bound follows from Lemma~\ref{lem:29-1-classes}, the definition of hardness and Lemma~\ref{lem:12-comparison}. By Kohl's estimate \citep[Theorem~1]{Kohl}, $q\ll |O_i|\log |U|\Le X$. Each displayed transition has a $Y$ lift of length at most $(2q-1)e(.51)<Q$, so belongs to the conditional alphabet on applying $\chi$.

The product of the inner factors has trivial centralizer, since the group on which $L_i$ acts has trivial center and conjugation on its inner automorphisms recovers this action. A nontrivial normal subgroup therefore meets it nontrivially by commutation. The intersection is a product of simple factors invariant under a transitive permutation group, and hence the entire product. If that product were covered, every inner action at the source could be lifted with $Y$-length at most $e(.51)Q^{.8}<Q$. Then $J=U$, contrary to hardness.

The action on cosets kills each inner factor, since $|U|>m!$. Thus $H$ contains them all. The intersection of $\langle x^H\rangle$ with the product of inner factors is normal in that product. At each source, $x$ acts nontrivially by Lemma~\ref{lem:29-1-classes}. A suitable element supported at this source gives a commutator nontrivial there, even when $x$ moves the source. Thus the intersection projects nontrivially to every factor, proving the claim.
\end{proof}

\begin{lemma}\label{lem:29-2-orbit}
On $\Omega_i^{\lfloor X^{A_+}\rfloor}$ for an active $i$ there is a local unitary model of dimension $d_+$ with
\begin{equation}\label{eq:31-model}
 \log(2+d_+/f)=O(L),\qquad d_+=X^{o(1)},\qquad
 \epsilon_+\Le X^{-10^{11}}.
\end{equation}
It has absolute trace gap $\gamma_+$, and the model matrix of every nonidentity element has operator distance at least $5\cdot10^{-5}$ from every unit scalar.
\end{lemma}
\begin{proof}
Let $s=\lfloor X^{A_+}\rfloor$, $N'=\lceil X^{A_++1}\rceil$ and $s'=s(N')^{10m_*}\Le X^{A'}$. Apply Proposition~\ref{prop:27-local-model} to the alphabet $\Omega_i^{s'}$, with parameter $X$ and fixed integer $c_+$ as in Definition~\ref{def:29-1-passing}. Part~2 of Lemma~\ref{lem:29-2-source} applies since $s'X^{3000c_+}\Le Q^{.8}$. The required volume is bounded by $\log |L_i|\Le X$. More precisely, for any of the fixed powers $b$ used here,
\[
 h(\Omega_i^{\lfloor X^b\rfloor})
   \Le h(V_{X^{27+b}})
   \Le h\exp((27+b)L),
\]
by the $Y$-lifts and \eqref{eq:25-growth}. The resulting dimension $d$ thus has $\log(2+d/f)=O(L)$ by Lemma~\ref{lem:29-1-cost}. The error $X^{-9c_+}$ is at most $(N')^{-1000}$.

The images of the socle letters in Lemma~\ref{lem:63-base} at $X^{C_{\mathrm{soc}}}$ generate the full product of inner factors. By the rewriting in Lemma~\ref{lem:29-1-classes} they have $\Omega_i$-length at most $X^{C_{\mathrm{soc}}/10}$.

For a test on $m_*$ nonidentity words and one target of length at most $s'$, their commutators with products of at most $m_*$ such socle letters have length less than $Q^{.14}$. Any nonidentity one therefore projects nontrivially to the chosen source. The natural dimension of the source is at most $n\Le X$. Thus the simultaneous test of Lemma~\ref{lem:28-5-common} gives a conjugator of length at most $X^{4m_*+C_{\mathrm{soc}}+10}\Le N'$ succeeding on at least $m_*/24$ entries. This uses only the action on the orbit, including its permutations.

Since $d\Le (N')^3$ and $h(\Omega_i^{s'})\Le N'$, Proposition~\ref{prop:72-trace-gap} now gives the assertion with dimension at most $3d$ and error at most $10(N')^{-1000}$. Here the alphabet is the image of $S_0$ in $L_i$ throughout.
\end{proof}

\begin{lemma}\label{lem:29-2-tests}
Let $D_0$ be a finite group of log order at most $X$ with symmetric generating set $\mathcal S$ containing $1$. Write $\mathcal V_s=\mathcal S^{\lfloor s\rfloor}$. Suppose there is a unitary model on $\mathcal V_{X^{51}}$ of dimension at most $X^3$, error at most $X^{-1000}$ and fixed trace gap $0<\gamma<1$. Set $K=\log X$ and
\[
 \ell=\lceil10^6\gamma^{-2}(1+K)\rceil.
\]
For sufficiently large $X$, any tests in $\mathcal V_{X^{50}}$ on any subset of $\mathcal V_{X^{50}}$ give fewer than $\ell$ strict drops of the common centralizer. For $u,v\in\mathcal V_{X^{10}}$ and $1\in Z=Z^{-1}\subseteq\mathcal V_{X}$, centralizing $v^{Z^\ell}$ implies that $u$ centralizes $v^{\langle Z\rangle}$. If $C_{D_0}(\langle v^{D_0}\rangle)=1$, at most $\ell$ tests from $v^{\mathcal S^\ell}$ suffice to detect every nonidentity $u$ in the stated ball.
\end{lemma}
\begin{proof}
The first assertion follows from Lemma~\ref{lem:73-short-chain}, since $10(1+\ell)X^{50}\Le X^{51}$.

Use Lemma~\ref{lem:7-3-orbit-tests} with alphabet $Z$, test set $\{v\}$, candidates $\mathcal V_{X^{50}}$, $m=\ell$ and $L=\lceil2X\rceil$. Both $v^{Z^\ell}$ and $u^{Z^L}$ are in the candidate set since $X^{10}+2(\ell+L)X<X^{50}$. The order bound gives the assertion for all conjugates. Taking $Z=\mathcal S$ gives the last statement.
\end{proof}

\section{A quotient for each block}\label{sec:pp-29-3}
On the permutation kernel we can compare the supports of short words even when they do not map into the socle. For this comparison we include enough conjugates to recover the permutation action on the new classes of supports.

\begin{definition}\label{def:29-3-blocks}
Put $b=R^{B_{\mathrm{sup}}}$ and, in $G^\circ$, set
\[
 \mathcal A=\{x^g:x\in G^\circ\cap S_N^b,\ g\in S_N^{e(.51)}\},
 \qquad D_i=\{x\in\mathcal A:\theta_i(x)\ne1\}.
\]
Group the classes $C_i$ with equal $D_i$ into a \emph{block}. Retain the blocks for the distinct nonempty inclusion-maximal $D_i$, choosing a representative index $i$ for each. Write $E_i$ for the union of its classes and $\vartheta_i$ for the action of $G^\circ$ on $E_i$. The choice of an orbit $O_i$ in a class need not be equivariant.
\end{definition}

\begin{lemma}\label{lem:29-3-record}
The block system is permuted by $\Gamma$. On $G^\circ\cap S_N^{\lfloor b/2\rfloor}$ the equality tests for $\vartheta_i$ and $\theta_i$ agree. In particular all choices of representative give the same $h(\Omega_i)$. On $\Gamma^\circ\cap Y^{\lfloor b/2\rfloor}$ any one fiber of the joint record $(\theta_i\pi)_i$ over retained blocks has at most $\exp O(K^3)$ different $\alpha_\Gamma$ labels. Conversely, a fiber of $\alpha_\Gamma$ has at most $\exp O(E)$ different joint records. These conclusions include the smaller domain of length $e(.482)$.
\end{lemma}
\begin{proof}
On $\mathcal A$ triviality at the chosen orbit is equivalent to triviality on the entire class by Lemma~\ref{lem:29-1-classes}, since $b+2e(.51)<Q^{.15}$. The family of subsets of classes on which the elements of $\mathcal A$ act nontrivially is invariant under the class permutation group. In fact, after any further conjugation, replace the composite conjugator by a representative of its class permutation of length at most $e(.51)$, using Lemma~\ref{lem:25-9-permutation}. On whole classes this preserves the support pattern. Inclusion and equality of the $D_i$ are exactly implications and equivalences of membership across these patterns. They are therefore preserved as well.

For two words of length at most $b/2$ in the kernel, take their left difference, of length at most $b$ in the kernel. The difference belongs to $\mathcal A$. Equalities on a representative orbit thus imply equality on its whole block. This applies in particular on $S_0$. If all retained records agree, the difference acts trivially on every class by maximality. Its additional visible label $\varphi$ then determines its radical image by Lemma~\ref{lem:29-1-classes}, at cost $O(K^3)$. More explicitly, equal joint and visible labels imply equal radical image and hence equal selected action.

For the converse, on the $Y$ words the radical image determines every orbit record. A fiber of the selected action has log radical image $O(E)$ by Corollary~\ref{cor:25-3-fibers}, since $b<Q^{1/5}$. For $P$ acting on itself the selected label already determines the element.
\end{proof}

\begin{lemma}\label{lem:29-3-pure}
For each active representative $i$ there is a word $w\in G^\circ$ of $S_N$-length at most $bK^{O(1)}$ with
\[
 \theta_i(w)\ne1,\qquad \varphi(w)=1,\qquad
          \theta_j(w)=1\quad(D_j\ne D_i).
\]
Define $M_i=C_{G^\circ}(\langle w^{G^\circ}\rangle)$. Then
\begin{equation}\label{eq:31-centralizer}
 \mathcal A\cap\ker\theta_i \ \subseteq\ M_i\ \subseteq\ \ker\theta_i.
\end{equation}
\end{lemma}
\begin{proof}
There are two letters in $S_0$ with the same $\varphi$ and different $\theta_i$, since $f/K^{20}\gg K^4$ by Lemma~\ref{lem:29-1-cost} whereas the log number of visible values is $O(K^3)$. Use their left difference and, for each $j$ with $D_j\ne D_i$, one element of $D_i\setminus D_j$ as leaves of a balanced binary tree. All leaves are nontrivial under $\theta_i$. Take $\ell$ as in Lemma~\ref{lem:29-2-tests} for $\gamma=\gamma_+$. Join two values by $[x,y^g]$ with $g\in S_0^\ell$ so that the result is nontrivial there. Such a conjugator exists by Lemmas~\ref{lem:29-2-orbit},~\ref{lem:29-2-source} and~\ref{lem:29-2-tests}, lifting letters from $\Omega_i$.

The leaves have $S_N$-length at most $3b$. The bound changes by $s\mapsto4s+4\ell e(.51)$ at each of $O(\log(2m))$ levels, so every word used has length $bK^{O(1)}=X^{o(1)}$. By Lemma~\ref{lem:29-1-classes} rewriting in $S_0$ costs no extra letters. Each operation thus takes place well within the ball for the tests. Each homomorphism $\theta_j$ or $\varphi$ that kills one leaf also kills the root, since its kernel is normal in $G^\circ$. This proves the assertions about $w$.

The right inclusion follows upon applying $\theta_i$ and Lemma~\ref{lem:29-2-source}. For the other one, take $x\in\mathcal A\cap\ker\theta_i$. In every class with $D_j=D_i$ one has $\theta_j(x)=1$. For the remaining classes and the visible action, $w$ is trivial. Hence for $g\in S_0^{\lceil2X\rceil}$ the commutator $[x^g,w]$ acts trivially in every class and at every visible source.

The commutator has a lift of $Y$-length at most $X^{1+o(1)}$ and has trivial radical image by Lemma~\ref{lem:29-1-classes}. Its $d_N$ displacement is at most $X^{1+o(1)}$, so the commutator is trivial by Definition~\ref{def:29-1-passing}. These conjugates of $x$ generate its normal closure by Lemma~\ref{lem:11-normal-generation}. Equivalently $x$ centralizes the normal closure of $w$.
\end{proof}

\leavevmode\phantomsection\label{def:29-3-cover}%
For each active representative take the normal subgroup $M_i$ of Lemma~\ref{lem:29-3-pure} and write
\[
 \rho_i:G^\circ\longrightarrow T_i^0=G^\circ/M_i,\qquad
 \psi_i:T_i^0\longrightarrow L_i,\qquad
 \theta_i=\psi_i\rho_i,\quad S_T=\rho_i S_0.
\]
The set $S_T$ depends on $i$. We use $\psi_i$ as a map of groups and its inverse on short balls only.

\begin{lemma}\label{lem:29-3-injective}
The map $\psi_i$ is injective on $\rho_i(G^\circ\cap S_N^{\lfloor b/2\rfloor})$. It maps $S_T^j$ bijectively to $\Omega_i^j$ for $j\Le R^{B_{\mathrm{sup}}-1}$. The inverse on the image of either domain of injectivity respects a product whenever the product of the chosen lifts stays in that domain.
\end{lemma}
\begin{proof}
Use the left inclusion of \eqref{eq:31-centralizer} on the difference of two representatives. The second assertion follows since $2e(.51)R^{B_{\mathrm{sup}}-1}<b$, and the last follows from injectivity and multiplicativity. This does not require $M_i$ to act trivially on every class of the block.
\end{proof}

\section{Displacements near a fixed vector}\label{sec:pp-29-4}
Fix an active representative $i$. We need a vector with two properties. Few elements should move it a short distance, and the elements moving any nearby point a very short distance should lie in few cosets of a soluble subgroup. We obtain the first property by averaging over $M_i$ and the second by adding a representation induced from $F_i$.

\begin{lemma}\label{lem:29-4-measurement}
There is a displacement $d_i$ in a genuine orthogonal representation of $T_i^0$ such that
\begin{equation}\label{eq:31-displacement}
 \begin{gathered}
 d_i(\rho_i x)\Le2d_N(x),\qquad
 d_i(\rho_i x)\Le X^{.6}\ \Longrightarrow\
       xM_i\cap B(X^{1.4})\ne\varnothing,\\
 d_N(xyx^{-1})\Le d_N(y)+2d_i(\rho_i x)
          \qquad(x\in G^\circ,\ y\in C_{G^\circ}(M_i)).
 \end{gathered}
\end{equation}
Writing $\mathcal D(r)=\{z\in T_i^0:d_i(z)\Le r\}$, we have
\begin{equation}\label{eq:31-volume}
 h(\mathcal D(r_N R^{B_{\mathrm{sup}}+1}))\Le K^{O(1)} f\exp(K^{.108}),
 \qquad h(\mathcal D(X^{.6}))\Le h e^{18L}=fR^{o(1)}.
\end{equation}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The quotient representation.} Let $U_0,v_0$ be the representation and vector giving $d_N$ on $G^\circ$. Use square roots of averaged rank-one operators as in Lemma~\ref{lem:25-8-comparison}, averaging over $M_i$, with the Gaussian kernel
\[
 \langle\xi_g,\xi_{g'}\rangle=\exp(-d_N(g^{-1}g')^2/X^{1.6}),
\]
and weight $X^{.7}$ on the Gaussian component. More explicitly, for a representation and vector $U,z$ use
$A(U,z)=(\mathbb E_{a\in M_i}|U_a z\rangle\langle U_a z|)^{1/2}$.
Take the Hilbert--Schmidt displacement of
$A(U_0,v_0)\oplus X^{.7}A(L,\xi_1)$
under conjugation, with $L_g\xi_1=\xi_g$. The Gaussian Gram matrix is positive by the exponential series and the tensor powers of the Gram matrix of $U_0(g)v_0$. The conjugation action on matrices commuting with $M_i$ factors through $T_i^0$. We may use real Hilbert spaces throughout.

For each component the square-root estimate applied to the columns $|M_i|^{-1/2}U_a z$ and $|M_i|^{-1/2}U_a U_x z$ bounds the displacement by $\sqrt2$ times that at $z$, since $x$ normalizes $M_i$. The Gaussian displacement at $\xi_1$ is at most $\sqrt2 X^{-.8}d_N(x)$, giving the first estimate. If $d_i(\rho_i x)\Le X^{.6}$, write $A=A(L,\xi_1)$ and $A'=L_x A L_x^*$. Their Hilbert--Schmidt norms are one and their distance is at most $X^{-.1}$. Hence
\[
 \tfrac14\Le |\operatorname{tr}(AA')|^2
 \Le |M_i|\operatorname{tr}(A^2(A')^2)
 =|M_i|\mathbb E_{a,b\in M_i}\exp(-2d_N(a^{-1}xb)^2/X^{1.6}).
\]
If all such representatives had displacement above $X^{1.4}$ the right side would be at most $\exp(X-2X^{1.2})$. For the last comparison use $\norm{(U_0(y)-I)A(U_0,v_0)}_2=d_N(y)$ by commutation. The same equality holds for $xyx^{-1}$, and moving $x$ across the square root costs at most $2d_i(\rho_i x)$.

\noindent\textup{(2)}\enspace \emph{Short tests.} We bound the number of records needed to test membership in $M_i$, using the word $w$ of Lemma~\ref{lem:29-3-pure}. On $B(X^{1.8})\cap G^\circ$ common centralizers of tests in this same set give fewer than $\ell_0=K^{O(1)}$ strict drops. Indeed all candidates and tests have representatives in $\Gamma\cap V_{X^{18}}$ by Definition~\ref{def:29-1-passing}. Test commutation on the radical quotient since the products lie in $B(X^2)$, where that quotient is injective. Apply Lemma~\ref{lem:25-9-quotient} with alphabet $\Gamma\cap V_{X^{26}}$, containing $Y$ and admitting the required model on its $Q^{10}$-th power by Lemma~\ref{lem:25-2-windows}.

Apply Lemma~\ref{lem:7-3-orbit-tests} in $G^\circ$ with alphabet $S_0$, initial test $w$, $m=\ell_0$ and $L=\lceil2X\rceil$. The conjugates in $w^{S_0^{\ell_0}}$ have displacement at most $r_N b K^{O(1)}$. Conjugating any candidate of displacement at most $X^{1.5}$ by $S_0^L$ adds only $X^{1+o(1)}$.

Thus tests and conjugated candidates stay in $B(X^{1.8})\cap G^\circ$. By the definition of $M_i$ in Lemma~\ref{lem:29-3-pure}, the resulting list $y_j\in w^{S_0^{\ell_0}}$ detects membership in $M_i$ on $B(X^{1.5})\cap G^\circ$.

\noindent\textup{(3)}\enspace \emph{Counting cosets.} For each element of $\mathcal D(r)$ with $r\Le X^{.6}$ choose by \eqref{eq:31-displacement} a representative $x$ with $d_N(x)\Le X^{1.4}$. The values $xy_jx^{-1}$ determine $xM_i$ since the difference of representatives has displacement below $X^{1.5}$. Each $y_j$ belongs to $\langle w^{G^\circ}\rangle$, so it centralizes $M_i$. For $r\Le r_N R^{B_{\mathrm{sup}}+1}$ the last estimate in \eqref{eq:31-displacement} bounds the displacement of each value by
\[
 r_N b K^{O(1)}+2r\Le r_N R^{A_0+2}.
\]
Each record therefore has log cost at most $f\exp(K^{.108})+O(E)$ by \eqref{eq:31-passing}. Use \eqref{eq:31-cost} and $\ell_0=K^{O(1)}$. For the larger ball just lift to $V_{X^{18}}$ and use \eqref{eq:25-growth} with $L=o(\log R)$.
\end{proof}

\begin{lemma}\label{lem:29-4-tiny}
Fix an integer $C_{\mathrm{tiny}}>2C_{\mathrm{soc}}+R_0+C_L+400$. Use $U,J$ from Definition~\ref{def:29-2-active} with $v_J$ the minimizing unit vector multiplied by $D_J$ and $\lambda$ its action. Suppose
\[
 \norm{z-v_J}\Le2X R^{1003},\qquad
 1\in Y'=Y'^{-1}\subseteq J^{\lfloor2R^{1/2}\rfloor},
 \qquad \norm{(\lambda(y)-I)z}\Le4X^{-C_{\mathrm{tiny}}+2}
                                    \quad(y\in Y').
\]
For $H=\langle Y'\rangle$, the image of $Y'$ modulo $\operatorname{Rad}H$ has log size $O(E)$.
\end{lemma}
\begin{proof}
Set $Q_s=X^{C_{\mathrm{soc}}}$. Each $Y'$ word of length at most $Q_s^2 D X^3$ has displacement at $v_J$ at most
\[
 4X R^{1003}+4X^{2C_{\mathrm{soc}}}D X^{5-C_{\mathrm{tiny}}}
       \Le s=D_J X^{-C_L-301},
\]
by Lemmas~\ref{lem:29-2-source} and~\ref{lem:25-1-size}. By Lemma~\ref{lem:74-large-window} there is a model on the source displacement ball of radius $sX^{300}$ as required by Section~\ref{hyp:41-local-data}, with fixed trace gap. Here $\log |U|\Le Z_b$, and $s\to\infty$.

Use socle coordinates of $H/\operatorname{Rad}H$ at $Q_s$. Record the visible small action at cost $O(K^3)$ as in Lemma~\ref{lem:29-1-classes}, by Lemmas~\ref{lem:63-visible} and~\ref{lem:84-visible-size} on this model. For each large coordinate $U'$ with inner alphabet $J'$ satisfying
\[
 \frac{h(J')}{\log |U'|}<\frac{h e^{-L}}{\log|P|},
\]
record its destination and isomorphism modulo inner automorphisms, then its inner action relative to a fixed word with these data. This costs $O(K)+h(J')$ per source by Kohl's bound \citep[Theorem~1]{Kohl}, since pairwise differences have length at most $2<Q_s$. The sum is $O(h e^{-L})$, using $h(J')\Ge K$ by Section~\ref{def:63-coordinates} and $\sum\log |U'|\Le\log |P|$.

If two letters agree in all these records but differ in the radical quotient, their left difference has a nontrivial commutator there with some socle generator from Lemma~\ref{lem:63-base}. Its support omits the recorded sources. Its length is at most $4+2Q_s^{1/10}<Q_s^{1/4}$, so it must have nonempty large support by visibility. On every large factor of this support the alphabet $J'$ gives diameter at most $D X^3$. Indeed Lemma~\ref{lem:121-central-dimension} at the identity gives dimension at most that of $U$, itself at most $n$. The density comparison \eqref{eq:25-comparison} gives $D_{J'}\Le DX$, and Lemma~\ref{lem:12-comparison} gives the claimed diameter.

Small factors satisfy the bound by Lemma~\ref{lem:61-small}. Lemma~\ref{lem:63-isolate} gives full lifts of one large factor in the displacement ball of radius $s$ over a soluble kernel, contradicting Proposition~\ref{prop:46-simple-section}. The records suffice.
\end{proof}

\begin{proposition}\label{prop:29-4-center}
For each active representative, $T_i^0$ admits an orthogonal representation $U'$ with a vector $v$ displaced at most one by $S_T$. Write $\ell_z(x)=\norm{(U'_x-I)z}$. For $C_{\mathrm{tiny}}$ as in Lemma~\ref{lem:29-4-tiny} set
\[
 m=\bigl\lceil C_{\mathrm{tiny}} K/\log R\bigr\rceil,\qquad
 M=2m\lceil\log R\rceil,\qquad c=1+1/(2M),\qquad \sigma=R^{1000}/\sqrt f.
\]
Then
\begin{equation}\label{eq:31-sum}
 \begin{gathered}
 H_*=\log\sum_{x\in T_i^0}\exp\bigl(-\ell_v(x)^2/(128c^2 M^2\sigma^2)\bigr)
                         \Le K^{O(1)}f\exp(K^{.108}),\\
 h(S_T^{R^{40}})\Le fR.
 \end{gathered}
\end{equation}
For every $\norm{z-v}\Le R^{1003}$ the $\psi_i$ image of
\[
 \{x\in S_T^{\lfloor R^{1/2}\rfloor}:\ell_z(x)\Le X^{-C_{\mathrm{tiny}}+1}\},
\]
lies in at most $\exp(f e^{-K^{.49}})$ left cosets of one soluble subgroup of $L_i$ of derived length at most $\lceil K^{.35}\rceil$.
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{Two representations.} Use the vector for $d_i$ in Lemma~\ref{lem:29-4-measurement}, divided by $4r_N e(.51)$. Its displacement on every letter is at most $1/2$. Add, in direct sum, the following genuine representation of $L_i$ pulled back by $\psi_i$. For each coset $a$ of $F_i$ use one copy of the source representation space. Send that copy to the $ga$ copy by
\[
 \lambda(\chi(s_{ga}^{-1}g s_a)).
\]
Inserting the intermediate representative proves multiplicativity. Put $v_J/(2X)$ in each copy. By \eqref{eq:31-transition} the displacement of an $\Omega_i$ letter is at most $\sqrt q/(2X)<1/2$ in the sum, proving the letter bound.

\noindent\textup{(2)}\enspace \emph{The Gaussian sum.} In the sum for $H_*$ the terms with $d_i\Le r_N R^{B_{\mathrm{sup}}+1}$ cost at most the volume of this ball. For larger $d_i$ up to $X^{.6}$ the negative exponent has magnitude at least $fR^{100}$, since $B_{\mathrm{sup}}\Ge1101$, $e(.51)=R^{o(1)}$ and $M=O(K)$. This dominates the log volume $fR^{o(1)}$ from \eqref{eq:31-volume}. For $d_i>X^{.6}$ it is at least $fX^{1.2-o(1)}>2X$, greater than twice the log group order. This proves the first bound. For the second, $S_0^{R^{40}}$ lies in $B(r_N e(.51)R^{40})$ and \eqref{eq:31-passing} suffices.

\noindent\textup{(3)}\enspace \emph{Small displacements near the center.} Consider the indicated set. Divide its images in $L_i$ by the left cosets of $F_i$, at log cost $O(K)$. Take all left differences within each class, and let $Y'$ be their combined $\chi$ image. Every such difference has length at most $2R^{1/2}$ in $\Omega_i$, so the source word has at most that length in $J$ by telescoping the transitions in \eqref{eq:31-transition}.

Use the block belonging to $F_i$, for which $s_{F_i}=1$. The component of $z$ there, multiplied by $2X$, differs from $v_J$ by at most $2XR^{1003}$. The displacement of each source difference at this vector is at most $4X^{-C_{\mathrm{tiny}}+2}$ by subadditivity. Thus Lemma~\ref{lem:29-4-tiny} applies.

Use Proposition~\ref{prop:17-1-cover} on $H=\langle Y'\rangle$ with normal subgroup $\operatorname{Rad}H$ and $W=K^{.51}$. Its required model is furnished by Lemma~\ref{lem:74-large-window} on the $J$-word ball of radius $X^{9000}$, since $2R^{1/2}X^{8500}<X^{9000}$. Its dimension $d$ has $\log(2+d/f)=O(L)$ by the displacement volume comparison \eqref{eq:25-growth} with $D_J\Ge D X^{-R_0-2}$. There is a common subgroup of derived length at most $\lceil K^{.35}\rceil$, using $W^{2/3}\log^{1/3}(2+W)+\log(2K)=o(K^{.35})$.

Refine each original class by the left coset of this subgroup occupied by the source difference from a fixed representative. Including the cost of the radical image, the logarithm of the number of classes is at most
\[
 O\bigl(K+E+d e^{-W}(1+W)^2+e^{7W}(1+W)^3\bigr)
                         \Le f e^{-K^{.49}},
\]
by \eqref{eq:31-cost}. Rounding $e^W$ up in the covering estimate changes only an absolute factor.

Take in $L_i$ the group generated by all differences within the refined classes. It lies in $F_i$ and maps by $\chi$ into the common soluble subgroup. Its derived group at depth $\lceil K^{.35}\rceil$ has generators of $\Omega_i$-length at most $O(X4^{\lceil K^{.35}\rceil}R^{1/2})<X^3$ by Lemma~\ref{lem:41-derived-words}. Each acts trivially at the source, hence is trivial by Lemma~\ref{lem:29-1-classes}. The refined classes therefore give the required cover in $L_i$.
\end{proof}
\chapter{A small subspace separating short words}\label{ch:reduced-models}
Fix one of the blocks of Chapter~\ref{ch:selection} with an active representative. The representation of Proposition~\ref{prop:29-4-center} has no useful dimension bound. We will find a subspace of controlled dimension on which short words stay separated from scalars and which is almost invariant in Hilbert--Schmidt norm. The dimension estimate uses the Gaussian sum in \eqref{eq:31-sum}. Separation will use the cover by cosets near the center of that sum.

At the end of the chapter we prove a separate restriction on the number of commuting families of short words. It will apply to the small model \eqref{eq:31-model} on the orbit action.

\section{Smoothing an orbit and cutting the spectrum}\label{sec:pp-30-1}
Smooth the projection onto the convex hull of the orbit, after a slight expansion. Iterating this equivariant map gives a sequence of positive derivatives whose traces we can bound. A single spectral projection of their sum will work at all stages of the iteration.

\begin{definition}\label{def:30-1-path}
Fix an active representative. Write $U,v$ for the representation and vector of Proposition~\ref{prop:29-4-center} on $T_i^0$, with the parameters $C_{\mathrm{tiny}},m,M,c,\sigma,H_*$ there. Let $\Pi$ be nearest-point projection onto the convex hull of all $U_xv$. With $\eta$ a standard real Gaussian set
\[
 F_0(z)=\Pi(cz),\qquad F(z)=\mathbb E F_0(z+\sigma\eta),\qquad
 B(z)=DF(z).
\]
Use $v_0=v$, $v_j=F(v_{j-1})$, $T_j=B(v_{j-1})$ for $1\Le j\Le M$. A segment is a consecutive string of $a_R=\lceil\log R\rceil$ steps. Its map is $F^{a_R}$ and its derivative at the corresponding point $v_j$ is $T_{j+a_R}\cdots T_{j+1}$. We use $h(A)=\log|A|$ and $D_y=U_y-I$ throughout this chapter.
\end{definition}

\begin{lemma}\label{lem:30-1-derivatives}
The map $F$ is equivariant and $c$-Lipschitz. The operators satisfy
\[
 0\preceq B(z)\preceq c I,\qquad
 \norm{B(z)-B(w)}_2\Le c\norm{z-w}/\sigma,\qquad
 \operatorname{tr} B(z)\ll M H_*+\norm{z-v}^2/\sigma^2.
\]
Along the path, for $1\Le j\Le M$, we have
\begin{equation}\label{eq:32-path}
 \begin{gathered}
 \norm{v_j-v}\ll M\sigma\sqrt{M H_*}\Le R^{1002},\qquad
 \operatorname{tr}T_j\ll M^3 H_*,\\
 \norm{T_j U_g-U_g T_j}_2\Le R^{-990}\sqrt f\qquad (g\in S_T^R).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The derivative.} Nearest-point projection is nonexpansive by the two supporting half-space inequalities at the projected points. Equivariance holds for $\Pi$ because the convex hull is invariant under the entire action. It persists under Gaussian smoothing. On a polytope, projection agrees pointwise with one of finitely many projections onto affine spans of faces. Indeed a nearest point in the relative interior of a face has residual perpendicular to that face. Away from the proper affine subspaces where distinct formulas coincide, continuity picks a single formula locally. Thus $DF_0$ is $c$ times an orthogonal projection almost everywhere.

By dominated convergence on difference quotients and differentiation of the Gaussian density,
\[
 B(z)=\mathbb E DF_0(z+\sigma\eta)
      =\sigma^{-1}\mathbb E F_0(z+\sigma\eta)\eta^*.
\]
The first formula gives positivity and the operator bound. In the second, $\eta$ has orthonormal coordinates in scalar $L^2$. Apply Bessel's inequality componentwise to $F_0(z+\sigma\eta)-F_0(w+\sigma\eta)$ and use the Lipschitz bound.

\noindent\textup{(2)}\enspace \emph{The trace.} Write $\delta=c-1$, $z=v+h_0$, $b_x=U_x v-v$ and $F_0(z+\sigma\eta)=v+e$. Write $e$ as a convex combination of $b_x$. Let $q$ be the same average of $\norm{b_x}^2$, so $q=-2\langle v,e\rangle$. Comparison with the vertex $v$ gives
\[
 \norm{e}^2+\delta q\Le2c\langle h_0+\sigma\eta,e\rangle.
\]
Put $a=\delta/(4c\sigma)$ and
$Z=\max_x(a\langle\eta,b_x\rangle-a^2\norm{b_x}^2)$.
Jensen and the Gaussian moment formula give
\[
 \mathbb E Z\Le\log\mathbb E e^Z
        \Le\log\sum_x\exp(-a^2\norm{b_x}^2/2)=H_*.
\]
Using $\langle\eta,e\rangle\Le a q+Z/a$ and $2c\langle h_0,e\rangle\Le\norm{e}^2/2+2c^2\norm{h_0}^2$ yields
\[
 \mathbb E\norm{e}^2+\delta\mathbb E q
    \Le4c^2\norm{h_0}^2+16c^2\sigma^2 H_*/\delta.
\]
Thus $\operatorname{tr}B(z)=\sigma^{-1}\mathbb E\langle\eta,e\rangle$ has the stated bound and $\norm{F(v)-v}\ll\sigma\sqrt{M H_*}$. Each step in the path has length at most twice this value since $c^M<2$. Summing proves the displacement and trace bounds, using $M=O(K)=R^{o(1)}$ and $H_*\Le fR$ by \eqref{eq:31-sum}. Finally $\norm{U_gv_{j-1}-v_{j-1}}\Le2R$ by equivariance. The Lipschitz estimate for $B$ applies because $B(U_gz)=U_g B(z)U_g^*$.
\end{proof}

\begin{lemma}\label{lem:30-1-cut}
There is an orthogonal projection $P_0$ with
\[
 \operatorname{rank}P_0\ll M^4 H_*,\qquad
 \max_{g\in S_T^R}\norm{P_0U_g-U_gP_0}_2\Le R^{-250}\sqrt f.
\]
Suppose $y\in S_T^R$ satisfies $\norm{D_y P_0}_2\Le R^{-85}\sqrt f$. For the derivative $C$ of every segment,
\begin{equation}\label{eq:32-segment}
 \norm{D_y C}_2+\norm{C D_y}_2\Le R^{-70}\sqrt f.
\end{equation}
\end{lemma}
\begin{proof}
Take $Q_0=\sum_{j=1}^M T_j$ and $\tau=e^{-400}$. By \eqref{eq:32-path}, $\operatorname{tr}Q_0\ll M^4H_*$. Integrating the number of eigenvalues within $R^{-600}$ of a threshold over $[\tau,2\tau]$ gives a threshold with at most $O(R^{-600}M^4 H_*/\tau^2)$ such eigenvalues. Only eigenvalues above $\tau/2$ can contribute. Let $P_0$ project onto the eigenspaces above this threshold. In the eigenbasis of $Q_0$, the squared commutator norm counts entries crossing the threshold. By unitarity the exceptional rows and columns cost at most twice this count. The remaining cost is at most
\[
 R^{1200}\norm{Q_0 U_g-U_g Q_0}_2^2
 \Le R^{1200} M^2 R^{-1980} f.
\]
This proves the assertions about $P_0$.

Write $C_b$ for a prefix derivative of a segment with $b$ steps. Then $\norm{C_b}\Le2$. For its last factor $T_j$, use $T_j^2\preceq2Q_0$, hence $\norm{T_j(I-P_0)}\Le2\sqrt\tau$. Moving $D_y$ past $T_j$ and splitting the output of $D_y C_{b-1}$ by $P_0$ gives
\[
 \norm{D_y C_b}_2\Le 2\sqrt\tau\,\norm{D_y C_{b-1}}_2
                          +4\norm{P_0D_y}_2+2R^{-990}\sqrt f.
\]
Here $\norm{P_0D_y}_2=\norm{D_yP_0}_2$ by normality. Start at $b=1$ with $\norm{D_y C_1}_2\ll\sqrt{M^3H_*}$ from the trace bound. Since $(2\sqrt\tau)^{a_R-1}\Le R^{-190}$ for large $R$, the result follows for $D_y C$. Moving $D_y$ through all the factors costs at most $4a_R R^{-990}\sqrt f$ by \eqref{eq:32-path}.
\end{proof}

\begin{lemma}\label{lem:30-1-linearization}
For a segment starting at $v_j$ write $F_1=F^{a_R}$ and $C=T_{j+a_R}\cdots T_{j+1}$. Suppose $0<r\Le R^{1/3}$ and $\norm{z-v_j}\Le100r$. Let $d$ be a centered, finitely supported random real vector with $\norm{d}\Le100$ and
\[
 \mathbb E e^{\langle w,d\rangle}\Le\exp(R^5\norm{w}^2/(2f))
                                  \qquad\text{for all }w.
\]
Then
\[
 \norm{F_1(z+rd)-F_1(z)-r C d}_{L^2}\Le rR^{-90}.
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{A matrix depending on the direction.} Suppose $d'$ is a finitely supported random vector satisfying the same moment bound with $R^5/f$ replaced by $1/N$ for $N>0$. For any random matrix $Z=Z(Y)$ of operator norm at most four we have
\begin{equation}\label{eq:32-information}
 \mathbb E\norm{Z d'}^2\Le\frac{64}{N}
           \bigl(I(d';Y)+\mathbb E\norm{Z}_2^2/32\bigr).
\end{equation}
Here $I$ denotes mutual information in natural logarithms, given by the expected relative entropy of the conditional law of the finite input against its marginal. For a fixed matrix $Z$, introduce an independent standard Gaussian $\xi$. The moment bound and the singular values $s_\nu$ give
\[
 \begin{aligned}
 \mathbb E\exp(N\norm{Zd'}^2/64)
 &=\mathbb E\exp(\sqrt{N/32}\langle Z^*\xi,d'\rangle)\\
 &\Le\mathbb E\exp(\norm{Z^*\xi}^2/64)
   =\prod_\nu(1-s_\nu^2/32)^{-1/2}
   \Le\exp(\norm{Z}_2^2/32).
 \end{aligned}
\]
The last inequality uses $s_\nu^2/32\Le1/2$. Apply the entropy inequality $\mathbb E_\mu g\Le D(\mu\Vert\nu)+\log\mathbb E_\nu e^g$ to the conditional law of $d'$ given $Y$ relative to its marginal and integrate. This inequality follows from nonnegativity of relative entropy against the tilted law $e^g\nu/\mathbb E_\nu e^g$, itself Jensen's inequality.

\noindent\textup{(2)}\enspace \emph{Gaussian observations.} For $j<i\Le j+a_R$ put $z_*=F^{i-j-1}(z)$ and $d'=T_{i-1}\cdots T_{j+1}d$, with empty product $I$. We thus differentiate along the original path from $v_j$. We have $\norm{z_*-v_{i-1}}\Le200r$ and $\norm{d'}\Le200$, and may take $N=f/(4R^5)$. Fix $0\Le t\Le1$. Take $n_s=\lceil R^{400}\rceil$ conditionally independent samples
\[
 W_l=z_*+t r d'+\sigma\eta_l,\qquad
 Z=n_s^{-1}\sum_l DF_0(W_l)-T_i.
\]
With $Y$ the sample tuple, the relative entropy of its conditional law to the product Gaussian centered at $z_*$ is at most $n_s r^2\norm{d'}^2/(2\sigma^2)$. Its expectation bounds $I(d';Y)$ since subtracting that information gives the nonnegative relative entropy of the marginal to the same product. Hence $I(d';Y)\Le fR^{-1300}$.

\noindent\textup{(3)}\enspace \emph{The error over a segment.} The conditional expectation of $Z$ given the direction is $B(z_*+t r d')-T_i$ and its squared Hilbert--Schmidt norm is at most $O(r^2/\sigma^2)$ by Lemma~\ref{lem:30-1-derivatives}. Since $0\preceq DF_0\preceq cI$, the conditional second moment of one sample $DF_0(W_l)$ in squared Hilbert--Schmidt norm is at most $c\operatorname{tr}B(z_*+t r d')$. This is $O(M^3 H_*+r^2/\sigma^2)\Le fR^2$ by the sharper path bound $\norm{v_{i-1}-v}\ll M\sigma\sqrt{M H_*}$ there. Thus
\[
 \mathbb E\norm{Z}_2^2\ll r^2/\sigma^2+ fR^2/n_s\Le fR^{-397}.
\]
Apply \eqref{eq:32-information} since $\norm{Z}\Le 2c$. Taking conditional expectations given $d'$ and using Jensen gives
$\norm{(B(z_*+t r d')-T_i)d'}_{L^2}\Le R^{-95}$.
Integrate in $t$ to obtain a one-step error at most $rR^{-95}$. If $e_i$ denotes the $L^2$ error up to step $i$, the Lipschitz bound gives $e_j=0$ and $e_i\Le c e_{i-1}+rR^{-95}$. Summing over $a_R$ steps and using $c^M<2$ proves the claim.
\end{proof}

\section{Contraction of a family of conjugates}\label{sec:pp-30-2}
Consider two consecutive segments. We will use the first to estimate the action of a family of conjugators $y$, and the second for the conjugates $y^{-1}xy$. Between these steps we must control the effect of $y^{-1}$ on a single vector. We start with two estimates that do not require the orbit action.

\begin{lemma}\label{lem:30-2-tilt}
On a finite nonempty set $Y$ let $\nu$ be uniform and let $a_j(y)$ be a finite list of vectors in real Hilbert spaces with $\sum_j\norm{a_j(y)}^2\Le A_0$ everywhere. Given $\lambda>0$ there is a probability law $\mu$ on $Y$ such that, with $b_j=a_j-\mathbb E_\mu a_j$,
\begin{equation}\label{eq:32-tilt}
 \frac{d\mu}{d\nu}\Le e^{A_0/\lambda},\qquad
 \mathbb E_\mu e^{\langle w,b_j\rangle}\Le e^{\lambda\norm{w}^2/4},
 \qquad \mathbb E_\mu b_j b_j^*\preceq(\lambda/2)I.
\end{equation}
\end{lemma}
\begin{proof}
Minimize $\lambda D(\mu\Vert\nu)+\sum_j\mathbb E_\mu\norm{a_j-m_j}^2$ over laws and centers. For fixed $\mu$ take means, so existence follows by compactness. For fixed centers, writing $u=\sum_j\norm{a_j-m_j}^2$, the minimum is $-\lambda\log\mathbb E_\nu e^{-u/\lambda}$ at density proportional to $e^{-u/\lambda}$, by nonnegative relative entropy. The uniform law and zero centers cost at most $A_0$. Thus the minimizing density has the claimed upper bound.

Moving just one center to $m_j+\lambda w/2$ cannot increase the corresponding partition sum, giving the moment inequality after expansion. Differentiation at zero gives the covariance bound.
\end{proof}

\begin{lemma}\label{lem:30-2-column}
Let $U$ be an orthogonal action and $B$ a finite nonempty set in its group. Suppose $\norm{C}\Le1$, $\norm{w}\Le1$, and $\norm{C(U_y-I)}_2\Le E_0$ for $y\in B$. Take $\lambda>0$, $N\Ge1$ integral and put
\[
 d_0=N E_0\sqrt\lambda+\sqrt{\lambda\log|B^N|/N}.
\]
For each nonempty $Y\subseteq B$ there is $Y'\subseteq Y$ satisfying
\[
 \log|Y'|\Ge\log|Y|-1/\lambda-\log2,\qquad
 \norm{C(U_y-U_z)w}\Le4\sqrt{d_0}\quad(y,z\in Y').
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:30-2-tilt} with $a(y)=C U_y w$, $A_0=1$ and write $b_y=a(y)-\mathbb E_\mu a(y)$. For any auxiliary variable $Z$, the moment estimate and the conditional entropy inequality used in Lemma~\ref{lem:30-1-linearization} give
\[
 \mathbb E\norm{\mathbb E(b_y\mid Z)}^2\Le\lambda I(y;Z).
\]
Indeed optimize the linear functional minus $\lambda\norm{u}^2/4$ in each conditional law. Take independent $y_1,\ldots,y_N$ with law $\mu$ and $Z_i=y_1\cdots y_i$, starting with $Z_0=1$. Conditioning on $y_i$ translates the law of $Z_{i-1}$, so
\[
 I(y_i;Z_i)=\mathsf H(Z_i)-\mathsf H(Z_{i-1}),
\]
for Shannon entropy $\mathsf H$. Hence at some $i$ the information is at most $\log|B^N|/N$. With $y=y_i$, insert the prefix to get
\[
 \begin{aligned}
 \mathbb E\norm{b_y}^2
 &=\mathbb E\langle C U_yw,b_y\rangle\\
 &\Le\mathbb E\langle C U_{Z_i} w,b_y\rangle
    +\mathbb E\norm{(U_{Z_{i-1}}^*-I)C^*b_y}\\
 &\Le\sqrt{\lambda\log|B^N|/N}+N E_0\sqrt\lambda.
 \end{aligned}
\]
Use the conditional mean for the first term. For the second, condition on the independent prefix, apply the covariance estimate and telescope $\norm{C(U_{Z_{i-1}}-I)}_2\Le N E_0$. The set with $\norm{b_y}\Le2\sqrt{d_0}$ has mass at least one half. The density bound in \eqref{eq:32-tilt} gives the required cardinality.
\end{proof}

\begin{lemma}\label{lem:30-2-contract}
Let $F_1,F_2$ be the maps on two consecutive segments with initial, intermediate and final vectors $v',v'',v'''$ on the path. Let $C_1,C_2$ be their derivatives at the respective initial vectors. Take $0<r\Le R^{1/3}$, a nonempty set $\mathcal F$ of conjugators with $|\mathcal F|=R^{o(1)}$, a fixed $x$ and a nonempty table $Y_0$ in $T_i^0$. Assume for all $s\in\mathcal F$ and $a=x^s$ or $a=y^s$ with $y\in Y_0$ that
\[
 \norm{D_a v'}\Le r,\qquad
 \max\{\norm{D_a C_1}_2,\norm{C_2D_a}_2\}\Le R^{-70}\sqrt f.
\]
If $N=\lceil R^{30}\rceil$ and $h(Y_0^N)\Le fR$, there is a nonempty $Y_1\subseteq Y_0$ such that, writing $q_y=y^{-1}xy$,
\begin{equation}\label{eq:32-differences}
 h(Y_1)\Ge h(Y_0)-f/R^2,\qquad
 \norm{D_{(q_z^{-1}q_y)^s}v'''}\Le r/R
                     \quad(s\in\mathcal F,\ y,z\in Y_1).
\end{equation}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Linearization under the tilted law.} Put $\lambda=R^4/f$. For a segment with map $F$, initial vector $v_*$ and corresponding derivative $C$, suppose elements $t_s(y)$ have $\norm{D_{t_s(y)}v_*}\Le10r$. Apply Lemma~\ref{lem:30-2-tilt} to the vectors $a_s(y)=D_{t_s(y)}v_*/r$ on the current table with $A_0=100|\mathcal F|$. Write $m_s=\mathbb E a_s$, $d_s=a_s-m_s$. By equivariance and Lemma~\ref{lem:30-1-linearization},
\begin{equation}\label{eq:32-linear}
 D_{t_s(y)}F(v_*)=A_s+r C d_s+\varepsilon_s,\qquad
 A_s=F(v_*+r m_s)-F(v_*),\qquad
 \norm{\varepsilon_s}_{L^2}\Le r R^{-90}.
\end{equation}
The input bounds hold because $\norm{d_s}\Le20$ and $\lambda/2<R^5/f$. A subset of probability at least one half loses at most $100|\mathcal F|f/R^4+\log2$ in log size.

\noindent\textup{(2)}\enspace \emph{Conjugation.} Apply this first to $t_s(y)=y^s$ on $Y_0$. By the covariance bound in \eqref{eq:32-tilt},
$\norm{D_{x^s}C_1 d_s}_{L^2}\Le\sqrt\lambda R^{-70}\sqrt f=R^{-68}$.
The conjugation identity
\[
 D_{q_y^s}v''=U_{y^s}^*(D_{x^s}v''+D_{x^s}D_{y^s}v''),
\]
therefore gives, on a set of mass at least one half and for all $s$ at once,
\[
 D_{q_y^s}v''=U_{y^s}^*c_s+O(rR^{-60}),\qquad
 c_s=D_{x^s}v''+D_{x^s}A_s,\qquad \norm{c_s}\Le6r.
\]
For simultaneity use the squared error bound and sum the exceptional probabilities over $R^{o(1)}$ tests. Here $\norm{m_s}\Le1$ in the first segment and its Lipschitz constant is at most two.

\noindent\textup{(3)}\enspace \emph{The inverse action.} Use Lemma~\ref{lem:30-2-column} successively for each $s$ on the surviving labels under $y\mapsto(y^s)^{-1}$. Use $B=(Y_0^s)^{-1}$, $C=C_2/2$, $w=c_s/(6r)$ and the same $\lambda,N$. The inverse has the same Hilbert--Schmidt bound since $D_{a^{-1}}=-D_aU_{a^{-1}}$. Also $|B^N|=|Y_0^N|$, so
\[
 d_0\Le N R^{-68}+\sqrt{R^5/N}\Le 2R^{-12.5}.
\]
The additional log loss is at most $|\mathcal F|(f/R^4+\log2)$. Consequently the diameter of the values $C_2 D_{q_y^s}v''$ is at most $r R^{-5}$ for each $s$.

\noindent\textup{(4)}\enspace \emph{Taking differences.} Apply \eqref{eq:32-linear} to the second segment with $t_s(y)=q_y^s$. The required displacements are at most $6r$ by subadditivity, equivariance and the Lipschitz bound on the first segment. Since the diameter bound persists, $r\norm{C_2d_s}\Le rR^{-5}$ pointwise. Keeping a set of mass at least one half ensures that all $D_{q_y^s}v'''$ are within $2rR^{-5}$ of their respective $A_s$. Subtract the two values for $y,z$ and apply $U_{q_z^s}^*$ to conclude. The total log loss is at most $f/R^2$ since $\log R=o(\log f)$.
\end{proof}

\section{Separation from scalar matrices}\label{sec:pp-30-3}
Suppose that a short nonidentity word acts almost as a scalar on the projection. Commuting it with one letter removes the scalar. We will apply the preceding contraction to many conjugates of the resulting word. Each pair of segments divides the displacement by $R$. To retain enough words for the last step, we prove the estimate simultaneously for all lists of conjugators of a prescribed size.

\begin{proposition}\label{prop:30-3-separation}
For every active representative, the projection $P_0$ of Lemma~\ref{lem:30-1-cut} in the complexified representation has rank $p$ with
\begin{equation}\label{eq:32-separation}
 \begin{gathered}
 \tfrac14 fR^{-180}\Le p \Le f\exp(K^{.109}),\qquad
 \max_{g\in S_T^R}\norm{P_0 U_g-U_g P_0}_2\Le R^{-250}\sqrt f,\\
 \inf_{\substack{1\ne x\in S_T^{\lfloor R^{1/8}\rfloor}\\|\zeta|=1}}
        \norm{(U_x-\zeta I)P_0}_2> R^{-90}\sqrt f.
 \end{gathered}
\end{equation}
\end{proposition}
\begin{proof}
Write $\psi=\psi_i$, $\Omega=\Omega_i$, $\mathcal V_s=S_T^{\lfloor s\rfloor}$, $\mathcal W_s=\Omega^{\lfloor s\rfloor}$. By \eqref{eq:31-sum} and Lemma~\ref{lem:30-1-cut} the upper rank and commutation bounds hold. For the lower rank bound it suffices to prove separation, since the action on the range of $P_0$ has displacement at most $2\sqrt p$ from any unit scalar, and there is a nonidentity letter by activity.

\noindent\textup{(1)}\enspace \emph{Starting word.} Suppose the separation fails at $x,\zeta$. By Lemma~\ref{lem:29-3-injective} the projected $x$ is nontrivial. Choose $s\in S_T$ such that $a=[x,s]$ has $\psi(a)\ne1$ by Lemma~\ref{lem:29-2-source}. Then
\[
 |a|_{S_T}\Le 4R^{1/8},\qquad
 \norm{D_a P_0}_2\Le 4R^{-90}\sqrt f.
\]
Indeed expand $U_xU_s-U_sU_x$ with $U_x-\zeta I$ in place of $U_x$, then move $P_0$ past the suffixes at total cost $O(R^{-250}\sqrt f)$. By the same commutation estimate, any conjugate of $a^{\pm1}$ by a word of length at most $R^{1/4}$ has displacement on $P_0$ at most $5R^{-90}\sqrt f$. For products of up to $6^{m+1}=R^{o(1)}$ such conjugates this becomes at most $R^{-85}\sqrt f$ by telescoping. All such products have length at most $R^{1/3}$. Thus for every segment derivative $C$ and each of these products $y$,
\[
 \norm{D_y C}_2+\norm{C D_y}_2\Le R^{-70}\sqrt f,
\]
by \eqref{eq:32-segment}. All the matrices used in Lemma~\ref{lem:30-2-contract} are real on the original space.

\noindent\textup{(2)}\enspace \emph{A family of lists.} Let $\ell$ be the chain bound of Lemma~\ref{lem:29-2-tests} for $\Omega$, using the model in \eqref{eq:31-model}, enlarged to an integer at least two. Put $d_*=\lceil K^{.35}\rceil$, $f_i=h(\Omega)$ and
\[
 \begin{gathered}
 b_j=\frac{f_i}{\ell(2\ell)^j},\quad
 t_j=(d_*+m-j+2)\ell,\quad n_j=(\ell+1)^{d_*}(1+\ell^2)^{m-j},\\
 r_j=R^{1/3-j},\qquad 0\Le j\Le m.
 \end{gathered}
\]
Here $m=O(K^{.48})$, $\log n_0=O((m+d_*)\log K)=o(K^{.49})$ and $b_m\Ge f\exp(-o(K^{.49}))$. Let $\mathcal E_j$ be the set of products of at most $6^j$ conjugates of $a^{\pm1}$ by $\mathcal V_{(j+2)\ell}$. For any nonempty list $\mathcal F\subseteq\mathcal V_{t_j}$ of size at most $n_j$ put
\[
 Y_j(\mathcal F)=\{y\in\mathcal E_j:
       \norm{D_{y^s}v_{2j a_R}}\Le r_j\text{ for all }s\in\mathcal F\}.
\]
We prove by induction that $h(\psi Y_j(\mathcal F))\Ge b_j$ for every allowed list. At $j=0$ the word lengths and letter bound give displacement at most $r_0$ for each conjugate even after conjugation by a list element. By Lemmas~\ref{lem:29-2-tests} and~\ref{lem:29-2-source} at most $\ell$ conjugates of $\psi(a)$ by $\mathcal W_\ell$ detect every nontrivial element of $\mathcal W_2$. Recording how $\Omega$ conjugates them distinguishes its letters. Each result lies in $\psi\mathcal E_0$, as required.

\noindent\textup{(3)}\enspace \emph{Induction.} Fix an allowed list $\mathcal F$ at step $j+1$. Starting at $\mathcal F'=\mathcal F$, add sets $\mathcal F g$ with $g\in\mathcal V_\ell$ whenever this strictly increases the common centralizer of $\psi Y_j(\mathcal F')$ within $\mathcal W_{X^{50}}$. The sets of tests decrease under inclusion, so reading this sequence backwards gives fewer than $\ell$ strict changes by Lemma~\ref{lem:29-2-tests}. The radius never exceeds $t_j$ and even with one additional trial the list has at most $(\ell+2)|\mathcal F|\Le n_j$ elements. The induction hypothesis applies throughout.

Write $Y_0'=Y_j(\mathcal F')$ at termination. Set
\[
 \mathcal A=\bigcup_{g\in\mathcal V_\ell}
          Y_j(\mathcal F'\cup\mathcal Fg)^g\subseteq T_i^0.
\]
The set $\psi\mathcal A$ has trivial common centralizer within $\mathcal W_{X^{10}}$. Indeed a candidate conjugated by $\psi(g)^{-1}$ is still in the larger ball, and centralizes $\psi Y_j(\mathcal F'\cup\mathcal F g)$. By termination it centralizes $\psi Y_0'$. This holds for all $g$. Thus testing the conjugates of a single nonidentity element of $\psi Y_0'$ suffices by Lemmas~\ref{lem:29-2-source} and~\ref{lem:29-2-tests}. Choose at most $\ell$ elements of $\mathcal A$ whose images still have trivial common centralizer in $\mathcal W_{X^{10}}$. The tuples $(\psi(y^{-1}xy))_x$ for these choices of $x$ distinguish the elements $\psi(y)$ of $\psi Y_0'$, since pairwise differences lie in $\mathcal W_{X^{10}}$.

Thus some $x\in\mathcal A$ gives at least $\exp(b_j/\ell)$ values $\psi(y^{-1}xy)$, $y\in Y_0'$. Choose one $y$ per value. Each $x^s$ for $s\in\mathcal F$ satisfies the displacement bound at the start of this step since $(z^g)^s=z^{sg}$. The same is true for the selected $y^s$. They are products of at most $6^j$ conjugates by words of length at most $(j+3)\ell+t_{j+1}<R^{1/4}$, so the derivative estimates in part~1 apply.

The $\lceil R^{30}\rceil$-fold products are in $\mathcal V_{R^{40}}$, whose log size is at most $fR$ by \eqref{eq:31-sum}. Apply \eqref{eq:32-differences} on the next two segments. Taking left differences from a fixed output retains distinct projected values and gives elements of $Y_{j+1}(\mathcal F)$. Each uses at most six old products, and conjugator lengths for the original atoms increase by at most $\ell$. The new log size is at least $b_j/\ell-f/R^2\Ge b_{j+1}$, proving the induction.

\noindent\textup{(4)}\enspace \emph{Descent in one soluble subgroup.} By \eqref{eq:32-path} the endpoint $v_M$ is within $R^{1003}$ of $v$. Since $r_m\Le R^{1/3}X^{-C_{\mathrm{tiny}}}$, Proposition~\ref{prop:29-4-center} gives a single soluble subgroup $J_0\Le L_i$ of derived length at most $d_*$ and the indicated left coset cover for the projections of all tested conjugates at step $m$. Their lengths are less than $R^{1/2}$.

For $0\Le i'\Le d_*$ and a list $\mathcal F$ in $\mathcal W_{i'\ell}$ containing $1$, of size at most $(\ell+1)^{i'}$, set
\[
 B_{i'}(\mathcal F)=
   \{y\in\mathcal W_{X-2i'\ell}: y^s\in J_0\text{ for }s\in\mathcal F\},
 \qquad H_{i'}(\mathcal F)=\langle B_{i'}(\mathcal F)\rangle\Le J_0.
\]
Lift the list letter by letter to $\mathcal V_{t_m}$, lifting the identity to the identity. The projected output of the induction at this list has log size at least $b_m$. Record the left coset of every specified conjugate. The log cost $n_m f e^{-K^{.49}}$ is $o(b_m)$. A nontrivial left difference with equal records belongs to $B_{i'}(\mathcal F)$ since $2R^{1/3}<X-2i'\ell$. Thus all these groups are nontrivial.

Start with $i'=0,\ \mathcal F=\{1\}$. If $i'<d_*$ and the current group has derived length $j'\Ge1$, choose a nonidentity word $z$ in its last nontrivial derived group of $\Omega$-length at most $X^{10}$. This is possible by Lemma~\ref{lem:41-derived-words}, since $X^2 4^{d_*}=X^{2+o(1)}$. Use Lemma~\ref{lem:29-2-tests} to take at most $\ell$ elements $g$ of $\mathcal W_\ell$ such that the $z^g$ jointly detect every nonidentity element of $\mathcal W_{X^{10}}$.

Enlarge the list to $\mathcal F''=\mathcal F\cup\bigcup_g\mathcal F g^{-1}$ and increment $i'$. The new group and each of its conjugates by $g^{-1}$ lie in the old group, by the list condition and the decrease of $2\ell$ in the radius.

If the derived length were unchanged, choose a nonidentity $w$ of the same length bound in the new last derived group. Every $w^{g^{-1}}$ belongs to the old last derived group, which is abelian. Hence $w$ commutes with every $z^g$, impossible. Each step therefore decreases the derived length strictly. Nontriviality through $d_*$ steps is a contradiction.
\end{proof}

\section{A bound on commuting families}\label{sec:pp-30-4}
We now consider an arbitrary local unitary model. A family of commuting sets with large images in simple groups cannot have many members in the same model. To see this, we use the product of independent matrix words, one from each set. Every new factor increases the entropy of the resulting state by a fixed fraction of the available entropy. We write $[A,B]_{\mathrm{add}}=AB-BA$ for matrices.

\begin{lemma}\label{lem:30-4-correlation}
Suppose $d=X^{o(1)}$, and $A_j,B_j$ are finitely many pairs of contractions on $\mathbb C^d$. Suppose each $A_j$ and its adjoint have additive commutators of norm at most $X^{-100}$ with every $B_l$ and its adjoint. There is a finitely supported random state $\rho$ with $\mathbb E\rho=I/d$ such that simultaneously for all $j$,
\[
 \bigl|d^{-1}\operatorname{tr}(A_j B_j)
           -\mathbb E\,\operatorname{tr}(\rho A_j)
                      \operatorname{tr}(\rho B_j)\bigr|\Le X^{-1}.
\]
\end{lemma}
\begin{proof}
Split both factors into real and imaginary Hermitian parts. It suffices to achieve error $X^{-1}/4$ for all resulting pairs $A,B$ with a common random state. The commutator bound persists by linearity.

Start at $I/d$. At each step choose a single $A$, the same for all current states, and apply $M_\pm=(I/2\pm A/4)^{1/2}$. On state $\rho$ take outcome $b$ with probability $p_b=\operatorname{tr}(\rho M_b^2)$ and new state $M_b\rho M_b/p_b$. The average stays $I/d$ since $\sum_b M_b^2=I$. For each $B$,
\[
 \norm{[M_b,B]_{\mathrm{add}}}\ll X^{-100}.
\]
Indeed $M_b\Ge I/2$, so the solution of $M_bZ+ZM_b=[M_b^2,B]_{\mathrm{add}}$ is the integral from zero to infinity of $e^{-tM_b}[M_b^2,B]_{\mathrm{add}} e^{-tM_b}$.

After $n$ steps write $D_\alpha$ for the ordered product along outcome string $\alpha$, divided by $\sqrt d$. Its probability is $p_\alpha=\norm{D_\alpha}_2^2$ and $p_\alpha\rho_\alpha=D_\alpha D_\alpha^*$. In
\[
 [M_bD_\alpha,B]_{\mathrm{add}}
       =M_b[D_\alpha,B]_{\mathrm{add}}+[M_b,B]_{\mathrm{add}}D_\alpha,
\]
sum squared Hilbert--Schmidt norms over $\alpha,b$ and take a square root. The first term preserves the previous norm by completeness and the second adds $O(X^{-100})$. Thus
\[
 \mathbb E\norm{[\sqrt\rho,B]_{\mathrm{add}}}_2^2
        \Le 2\sum_\alpha\norm{[D_\alpha,B]_{\mathrm{add}}}_2^2
        \ll n^2 X^{-200}.
\]
For the inequality take the matrix with off-diagonal blocks $D_\alpha,D_\alpha^*$ and diagonal blocks zero. Its commutator norm in Hilbert--Schmidt space with $\operatorname{diag}(B,B)$ cannot increase on replacing the first matrix by its absolute value, by comparing eigenvalue differences. The top block of that absolute value is $\sqrt{p_\alpha\rho_\alpha}$.

For one measurement on $\rho$ the average drop in state entropy is
\[
 \Delta_\rho=\sum_b p_b\,D(\nu_b\Vert\rho),\qquad
 \nu_b=\sqrt\rho M_b^2\sqrt\rho/p_b,\qquad
 D(C\Vert D)=\operatorname{tr}C(\log C-\log D).
\]
Indeed $\sum_b p_b\nu_b=\rho$ and the new states have the spectra of the $\nu_b$. On the support of $\rho$ we have $D(\nu_b\Vert\rho)\Ge\norm{\sqrt{\nu_b}-\sqrt\rho}_2^2$ by \eqref{eq:8-entropy-root}. Consequently
\[
 \begin{aligned}
 \tfrac14\big|\operatorname{tr}(\sqrt\rho A\sqrt\rho B)
        -\operatorname{tr}(\rho A)\operatorname{tr}(\rho B)\big|
 &=p_+|\operatorname{tr}((\nu_+-\rho)B)|\\
 &\Le 2\sqrt{\Delta_\rho}.
 \end{aligned}
\]
The last step splits the difference of squares into two terms and uses Cauchy--Schwarz. Replacing the symmetrized trace on averaging by $d^{-1}\operatorname{tr}(AB)$ costs $O(nX^{-100})$ by the commutator estimate and $\norm{\sqrt\rho}_2=1$. If a pair has error above $X^{-1}/4$, use its $A$ for the next measurement. For $n\Le X^4$ this gives an average entropy decrease $\gg X^{-2}$. Since the total decrease is at most $\log d$, the procedure stops earlier.
\end{proof}

\begin{definition}\label{def:30-4-parallel}
Put $K=\log X$ and take $k_0$ with $\log K=o(k_0)$ and $k_0=o(K)$. Suppose on $V_{sX^{10^9}}$ in a finite group of log order at most $X$ with increasing balls, $s\Ge1$, there is a local unitary model of dimension $d\Le\exp(k_0+o(k_0))$, error $\Le X^{-10^{10}}$ and fixed trace gap $\gamma>0$.

Consider a finite family of symmetric tables $S_i\subseteq V_s$ containing $1$, commuting elementwise across distinct indices. For each $i$ suppose that $\langle S_i\rangle$ maps onto a nonabelian simple group in which the image of $S_i$ has log size at least $\exp(k_0-o(k_0))$, uniformly. Put $r=\lceil\exp(k_0/100)\rceil$ and $\norm{Z}_{\mathrm{av}}=d^{-1/2}\norm{Z}_2$.
\end{definition}

\begin{lemma}\label{lem:30-4-word}
For one table let $\mathcal U$ be its model matrices. There is a matrix word $Z$ on $\mathcal U$ of length $\Le X^{100}$ such that $D_0=(Z-I)/2$ satisfies
\begin{equation}\label{eq:32-word}
 |\operatorname{tr}D_0|\Ge d\gamma/3,\qquad
     \norm{D_0Q}+\norm{QD_0}\Le X^{-4},
\end{equation}
for every orthogonal projection $Q$ of rank at most $r^4$ with $\norm{[Q,U]_{\mathrm{add}}}\Le X^{-500}$ for $U\in\mathcal U$.
\end{lemma}
\begin{proof}
Starting with $B=0$, add such projections $Q_\nu$ while $\operatorname{tr}((I+B)^{-1}Q_\nu)>X^{-10}$. Each addition increases $\log\det(I+B)$ by at least $X^{-10}/2$ by using $\log(1+t)\Ge t/2$ on the eigenvalues of $(I+B)^{-1/2}Q_\nu(I+B)^{-1/2}$. There are fewer than $X^{20}$ steps, since after $l$ steps the log determinant is at most $d\log(1+l)$.

For each chosen $Q_\nu$ take one letter per distinct simple image. Compress their matrices to $Q_\nu$ and partition by an operator norm net at accuracy $X^{-310}$. The log number of cells is $O(r^8 K)$ by volume comparison in real dimension at most $2r^8$, strictly below the log size of the image. Two letters in the same cell give a left difference with nonidentity image whose matrix word differs from $I$ on $Q_\nu$ by at most $X^{-300}$. The leakage outside the projection costs at most $2X^{-500}$ by its commutator bound.

Combine these differences by a balanced tree of commutators, conjugating one child by a word of length at most $\lceil2X\rceil$ to maintain nontrivial image. This is possible by Lemma~\ref{lem:11-normal-generation} in the simple quotient. With no chosen projections use any letter with nontrivial image. The length recurrence $a\mapsto4a+4\lceil2X\rceil$ on paths of depth $\Le\lceil20\log_2 X\rceil$ keeps all lengths below $X^{100}$.

For any particular leaf, follow its projection up the tree. All matrix words used commute with the projection up to $X^{-400}$ by telescoping. A conjugate of a word moving that projection by at most $\epsilon$ in operator norm moves it by at most $\epsilon+2X^{-400}$, by commuting the conjugator past the projection. A product of two words has movement bounded by the sum, and an inverse has the same movement. Writing each commutator as a product of the given child or its inverse with a conjugate of the other sign shows that each level at most doubles the previous error and adds $O(X^{-400})$. Hence $\norm{D_0 Q_\nu}\Le X^{-260}$.

At termination $\norm{D_0(I+B)^{1/2}}^2\Le 1+\sum_\nu\norm{D_0Q_\nu}^2\Le2$. Every admissible $Q$ satisfies $\norm{(I+B)^{-1/2}Q}\Le X^{-5}$ by the stopping rule. Normality of $D_0$ gives $\norm{QD_0}=\norm{D_0Q}$. Finally the matrix word differs from the model of its nonidentity value by at most $X^{100-10^{10}}$. The trace gap gives the first inequality.
\end{proof}

\begin{lemma}\label{lem:30-4-averages}
For $\mathcal U,D_0$ of Lemma~\ref{lem:30-4-word} there are a random matrix word $W$ of length at most $X^{1805}$ and an average $\mathcal E$ of conjugations by matrix words of length at most $X^{10005}$ so that for an independent copy $W'$,
\begin{equation}\label{eq:32-averages}
 \mathbb E\norm{\mathcal E(W'W^*D_0)}_{\mathrm{av}}^2\Le3/r.
\end{equation}
\end{lemma}
\begin{proof}
For $a=900,5000$ construct inverse-symmetric distributions of matrix words of length $\Le X^{2a+5}$ whose conjugation averages $\mathcal E_a$ satisfy
\[
 \norm{[\mathcal E_a(Z),U]_{\mathrm{add}}}_2
             \Le X^{-a}\norm{Z}_2\qquad (U\in\mathcal U).
\]
On the Hilbert space of matrices start with the identity map $T$. When the Hilbert--Schmidt norm of the map $(\operatorname{Ad}U-I)T$ exceeds $X^{-a}$, replace $T$ by $(T+\operatorname{Ad}(U)T)/2$. This reduces the squared Hilbert--Schmidt norm of $T$ by more than $X^{-2a}/4$ from an initial $d^2$. Each step increases the maximum word length by at most one. At termination take $\mathcal E_a=TT^*$, which corresponds to a symmetric distribution and preserves the bound since $T^*$ is contractive.

Let $W$ have the distribution at $a=900$. For unit vectors $u,v$ put $B=\mathcal E_{900}(uu^*)$. This is positive of trace one. In $[r^{-2}/2,r^{-2}]$ choose a threshold at distance at least $X^{-3}$ from its spectrum, possible since $d,r=X^{o(1)}$. The high projection $Q$ has rank $\Le2r^2\Le r^4$. Comparing entries in the eigenbasis of $B$ gives $\norm{[Q,U]_{\mathrm{add}}}\Le X^{-800}$ for the letters. Thus \eqref{eq:32-word} and $B\preceq Q+r^{-2}I$ give
\[
 \mathbb E|\langle u,W^*D_0v\rangle|^2
           =\langle D_0v,B D_0 v\rangle\Le2r^{-2}.
\]
Now take $\mathcal E=\mathcal E_{5000}$. For pairs of words in the support of $W',W$ put $A=W'W^*D_0$ and $B=(\mathcal E^*\mathcal E(A))^*$. Both are contractions. Each such $B$ and its adjoint commute up to $\sqrt d X^{-5000}$ with the letters by self-adjointness of the average. Each $A$ is a linear combination of words of length at most $X^{2000}$ with absolute coefficient sum one. Hence Lemma~\ref{lem:30-4-correlation} applies to all these pairs with the same law of $\rho$.

For any fixed state $\rho$, diagonalize it and condition on $W'$. The preceding vector estimate and Cauchy--Schwarz give $\mathbb E|\operatorname{tr}(\rho A)|\Le\sqrt2/r$. Since $|\operatorname{tr}(\rho B)|\Le1$ and $d^{-1}\operatorname{tr}(AB)=\norm{\mathcal E(A)}_{\mathrm{av}}^2$, the result follows.
\end{proof}

\begin{proposition}\label{prop:30-4-parallel}
The number of tables in Definition~\ref{def:30-4-parallel} is $O_\gamma(1)$.
\end{proposition}
\begin{proof}
Take at most $\lfloor K^2\rfloor$ tables and sample their words $W_i$ of Lemma~\ref{lem:30-4-averages} independently. View unitary matrices as unit vectors in matrix space with norm $\norm{\cdot}_{\mathrm{av}}$. For such a random vector $N$ put $\rho_N=\mathbb E|N\rangle\langle N|$.

At step $i$ let $M=W_1\cdots W_{i-1}$ and use $W,\mathcal E,D_0$ for table $i$. Put $A_w=\rho_{M w}$ and $B=\rho_{M W}$. Each $A_w$ has the spectrum of $\rho_M$ and $B=\mathbb E_w A_w$. For each $w$ define the positive contraction $F_w$ by
\[
 \langle N,F_w N\rangle=\norm{\mathcal E(N w^*D_0)}_{\mathrm{av}}^2.
\]
Words in $M$ commute with the conjugating words in $\mathcal E$ up to $X^{-100}$, by commuting each pair of letters at cost at most twice the model error and summing the costs. Thus $\mathcal E(MZ)=M\mathcal E(Z)+O(X^{-100})$ in operator norm for contractions $Z$. With $a_w=\operatorname{tr}(F_w A_w)$, $b_w=\operatorname{tr}(F_w B)$ this gives
\[
 a_w\Ge\gamma^2/12,\qquad \mathbb E_w b_w\Le4/r.
\]
For the first use $Z=D_0$, trace preservation and \eqref{eq:32-word}. For the second use $Z=W' w^*D_0$ and \eqref{eq:32-averages}.

Apply \eqref{eq:8-measurement} to the binary test $F_w,I-F_w$. One can use the projection onto the first summand after embedding by the isometry $u\mapsto(\sqrt{F_w}u,\sqrt{I-F_w}u)$. Relative entropy is unchanged by the embedding. For singular states add the same proportion of the uniform state to both embedded states and let it tend to zero, using $\operatorname{supp}A_w\subseteq\operatorname{supp}B$. The binary relative entropy is at least $a_w\log(1/b_w)-\log2$. Consequently
\[
 \begin{aligned}
 S(B)-S(\rho_M)&=\mathbb E_w D(A_w\Vert B)\\
         &\Ge(\gamma^2/12)\log(r/4)-\log2
          \gg_\gamma k_0.
 \end{aligned}
\]
The total increase is at most $\log(d^2)=O(k_0)$. This bounds the number considered by a constant independent of $K$, so the cutoff cannot be reached.
\end{proof}
\chapter{A trace gap and soluble cosets}\label{ch:matching}
The separation in \eqref{eq:32-separation} can be very small. We want a fixed trace gap, on a subspace of comparable dimension. We first produce a law on short conjugators under which the probability of commutation is small for every pair of short nonidentity words. A commutator tree with independent leaves and conjugators then converts separation into a uniform estimate for a state. We will realize the state, up to the bounds we need, by a projection in a direct sum.

The last two sections return to the table of Chapter~\ref{ch:selection}. Reading the blocks in order lets us apply the trace estimate separately to each new action. We obtain an upper bound on the number of elements of a short ball in any one coset of a soluble subgroup.

\section{Commuting normal subgroups}\label{sec:pp-30-5}
We first work in an arbitrary finite group with a local model and a condition on normal closures. The group to which we will apply the result is $L_i$. We consider subgroups with few cosets meeting a specified ball, and count how many commuting normal subgroups of such a subgroup can contain short nonidentity words.

\begin{definition}\label{def:30-5-local}
Let $D_0$ be a group of log order at most $X$ with symmetric generating set $\mathcal S$ containing $1$. Put $K=\log X$, $e(c)=\lceil\exp K^c\rceil$, $\mathcal V_s=\mathcal S^{\lfloor s\rfloor}$, $h(A)=\log|A|$, $F=h(\mathcal S)$ and $k_0=\log F$. Assume $K^{.524}/3\Le k_0=o(K)$.

With $C_{\mathrm{soc}}$ as in Lemma~\ref{lem:61-small}, assume a local unitary model on $\mathcal V_{X^{20C_{\mathrm{soc}}+10^{11}}}$ with fixed trace gap $0<\gamma<1$, operator distance from identity at least $10^{-5}$ at nonidentity elements, error at most $X^{-10^{11}}$ and dimension $d$ satisfying
\[
 \log(2+d/F)\Le K^{.506}.
\]
For each fixed integer $m\Ge1$ suppose that for sufficiently large $X$, for every subgroup $H\Le D_0$,
\begin{equation}\label{eq:33-normal}
 [D_0:H]\Le m,\qquad 1\ne x\in\mathcal V_{X^2}
         \quad\Longrightarrow\quad C_{D_0}(\langle x^H\rangle)=1.
\end{equation}
As before $x^s=sxs^{-1}$ and $H$ need not contain $x$. Define
\[
 \ell=\lceil10^6\gamma^{-2}(1+K)\rceil,\qquad
 b(H,r)=\log |\{xH:x\in\mathcal V_r\}|.
\]
In particular $\ell\Le K^2$ for sufficiently large $K$. We use an interval $[l,M]$ and a bound $\epsilon$ in the range
\begin{equation}\label{eq:33-range}
 K^{20}\Le l,\qquad l e(.355)\Le M\Le e(.40),\qquad
                  0\Le\epsilon\Le F\exp(-K^{.37}).
\end{equation}
Write $\mu(l,M,\epsilon)$ for the maximum number of subgroups $P_i\triangleleft H$ commuting elementwise across indices, each containing a nonidentity element of $\mathcal V_l$, for a common subgroup $H$ satisfying $b(H,M)\Le\epsilon$. We take distinct subgroups. We will see that repetitions are impossible even if allowed.
\end{definition}

\begin{lemma}\label{lem:30-5-intersect}
For $1\ne x\in\mathcal V_{X^2}$ and $b(J,K^3)\Le F/(2\ell)$,
\[
 h(x^{J\cap\mathcal V_{2K^3}})\Ge F/(2\ell).
\]
If $P\triangleleft H$, $1\ne x\in P\cap\mathcal V_a$ with $K^{10}\Le a\Le X^{1/2}$, and
\[
 b(H,K^3)+2\sum_i b(H_i,K^3+a)\Le F/(2\ell),
\]
then $h(P\cap\bigcap_i H_i\cap\mathcal V_{3a})\Ge F/(2\ell)$.
\end{lemma}
\begin{proof}
By \eqref{eq:33-normal} with $H=D_0$ and Lemma~\ref{lem:29-2-tests} there are at most $\ell$ members of $x^{\mathcal S^\ell}$ detecting every nonidentity element of $\mathcal V_2$ by noncommutation. The images of these tests under conjugation by a letter determine the letter by taking left differences. Each image belongs to $x^{\mathcal V_{K^3}}$, so this orbit has log size at least $F/\ell$. Use representatives inside $\mathcal V_{K^3}$ for the left cosets of $J$ it meets. Every point of the ball is a representative times a point of $J\cap\mathcal V_{2K^3}$, proving the first bound.

For the second take $J=H\cap\bigcap_i(H_i\cap H_i^{x^{-1}})$. The log coset counts add as upper bounds under intersection, and $b(H_i^s,r)\Le b(H_i,r+|s|_{\mathcal S})$ by using the cosets of $g s$ for $g\in\mathcal V_r$. Now $[g,x]=x^g x^{-1}$ for $g\in J\cap\mathcal V_{2K^3}$ belongs to every required subgroup and has length at most $4K^3+2a\Le3a$.
\end{proof}

\begin{lemma}\label{lem:30-5-triangular}
In a group $J_0$ take a binary tree whose leaves $u$ belong to specified abelian normal subgroups $A_u$ of $J_0$ and whose internal values are the commutators of their two children. Subgroups may repeat. If the root is nonidentity and the tree has height $d_1$ and $m_1$ leaves, there are $m_1-1$ pairs $(w_i,u_i)$ with $u_i$ leaves and
\[
 [w_i,u_i]\ne1,\qquad w_i\in A_{u_j}\quad(j<i).
\]
All lengths in any ambient word metric are at most $10\cdot8^{d_1}$ times the maximum leaf length.
\end{lemma}
\begin{proof}
A subtree value belongs to every specified subgroup below it, by normality. Thus for two child values $u,v$, their commutator belongs to the subgroups on both sides and commutes with $u,v$. If $w$ is in some abelian normal subgroup and $[w,[u,v]]\ne1$, then at least one of $[[w,u],v]$ and $[[w,v],u]$ is nonidentity.

Indeed, on that abelian normal subgroup let $U,V$ act by conjugation by $u,v$. Triviality of both would give $(I-V)(I-U)w=(I-U)(I-V)w=0$, whence $UVw=VUw$. As $[u,v]$ commutes with $vu$, the relation $uv=[u,v]vu$ would imply that $[u,v]$ fixes $w$.

Given such a $w$ and any subtree of value $t$ with $[w,t]\ne1$, we produce a pair for every leaf in it. All the first entries remain in every abelian normal subgroup containing $w$. If the subtree is a leaf, pair that leaf with $w$. Otherwise order the children so that $[[w,u],v]\ne1$. Use $w$ recursively on the first child and $[w,u]$ on the second child. The second input already belongs to all the subgroups of the first child. This gives the asserted membership for earlier leaves.

For the full tree with more than one leaf, first pair all but one of the leaves of the left subtree by induction. Then run the preceding procedure on the right subtree starting with the left value. A single leaf needs no pairs. Every subtree value has length at most $4^{d_1}$ times the maximum leaf length. Each recursive step in forming a first entry at most doubles its length and adds twice that bound, for at most $d_1$ steps.
\end{proof}

\begin{lemma}\label{lem:30-5-abelian}
Suppose $K^{10}\Le a\Le X^{1/4}$, $b(H,K^8a)\Le F\exp(-100(\log K)^2)$ and $A\triangleleft H$ is abelian. Then $A\cap\mathcal V_{10a}=\{1\}$.
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{The tree.} Suppose the intersection contains a nonidentity element. Set
\[
 d_1=\lceil\log_2(2\ell+2)\rceil,\qquad
 m_i=(10\ell)^{d_1-i+2}\quad(0\Le i\Le d_1).
\]
At level $i$ we construct a full commutator tree of height $i$ with fixed labels $p\in\mathcal V_{i\ell}$ on its leaves. For every intersection $J'$ of at most $m_i$ groups $H^s$ with $|s|_{\mathcal S}\Le K^4-i\ell$, it will be possible to choose leaf values with nonidentity root and each leaf of label $p$ in
\[
 A^p\cap J'\cap\bigcap_{\text{all labels }q}H^q
              \cap\mathcal V_{30a+2i\ell}.
\]
For $i=0$ take label $1$ and use Lemma~\ref{lem:30-5-intersect} at length $10a$. Indeed $K^3+10a+K^4\Le K^8a$ and $(1+2m_0)\exp(-100(\log K)^2)<1/(2\ell)$ since $\ell\Le K^2$.

\noindent\textup{(2)}\enspace \emph{Additional intersections.} Given the tree at level $i<d_1$, let $U(J_1)$ be the set of its possible root values under an extra intersection $J_1$, initially unrestricted. Add a batch of at most $2m_{i+1}$ permissible level $i$ constraints whenever doing so strictly increases the centralizer of $U(J_1)$ on $\mathcal V_{X^3}$. This happens fewer than $\ell$ times by Lemma~\ref{lem:29-2-tests}, reading the nested sets in reverse. All values and conjugates needed here have length at most $4^{d_1}(30a+2d_1\ell)+2\ell<X^2$. There is room for another batch since $2(\ell+1)m_{i+1}<m_i$.

\noindent\textup{(3)}\enspace \emph{Joining two copies.} At termination choose $1\ne u\in U(J_1)$. Choose $s\in\mathcal S^\ell$ with $[u,u^s]\ne1$ by Lemma~\ref{lem:29-2-tests} and \eqref{eq:33-normal}. For level $i+1$ join the old tree on the left to a copy with labels $s p$ on the right. For any required new $J'$, impose on the left, in addition to $J_1$, the intersection $J'$ and the groups $H^{s p}$ from the right. On the right before conjugation impose in addition to $J_1$ the intersection $(J')^{s^{-1}}$ and the groups $H^{s^{-1}p}$ from the left.

Each batch costs at most $m_{i+1}+2^i\Le2m_{i+1}$ constraints within the level $i$ length limit. By the stopping rule some left root $v$ fails to commute with $u^s$. Now $v^{s^{-1}}$ fails to commute with $u$, so some right root $v'$ before conjugation gives $[v,(v')^s]\ne1$ by the same stopping rule. Conjugate the right tree by $s$. The two sets of constraints give the required leaf conditions, proving the induction.

\noindent\textup{(4)}\enspace \emph{The centralizer chain.} At height $d_1$ use $J_0=\bigcap_q H^q$. The leaf subgroups $A^p\cap J_0$ are abelian and normal there. Apply Lemma~\ref{lem:30-5-triangular} to get $2^{d_1}-1>\ell$ strict drops from the successive tests $u_i$, with witnesses $w_i$ centralizing all earlier tests. Their lengths are at most $10\cdot8^{d_1}(30a+2d_1\ell)<X^2$, contradicting Lemma~\ref{lem:29-2-tests}.
\end{proof}

\begin{lemma}\label{lem:30-5-radical}
Suppose $b(H,M)\Le\epsilon$ in the range \eqref{eq:33-range} and put $Y=H\cap\mathcal V_M$, $H_0=\langle Y\rangle$. Then
\[
 \operatorname{Rad}H_0\cap\mathcal V_{20l}
   =\operatorname{Rad}H\cap\mathcal V_{20l}=\{1\}.
\]
\end{lemma}
\begin{proof}
For $2r\Le M$, left differences in a common $H$-coset in $\mathcal V_r$ belong to $Y$, so $b(H_0,r)\Le b(H,r)$. Also $\operatorname{Rad}H\cap H_0\Le\operatorname{Rad}H_0$. If $1\ne x\in\operatorname{Rad}H_0\cap\mathcal V_{20l}$, then
\[
 B=x^{H_0\cap\mathcal V_{2K^3}}\subseteq Y\cap\operatorname{Rad}H_0,
        \qquad h(B)\Ge F/(2\ell),
\]
by Lemma~\ref{lem:30-5-intersect}. Apply Proposition~\ref{prop:17-1-cover} to $H_0$ with letters $Y$, radical as soluble subgroup and $W=K^{.51}$. The model in Definition~\ref{def:30-5-local} suffices since $M=X^{o(1)}$. We obtain a normal subgroup $D$ of $H_0$ in the radical of derived length at most $K^{.35}$, and $B$ meets left cosets of $D$ of log count at most
\[
 O_\gamma\bigl(d e^{-W}(1+W)^2+ e^{3W}(1+W)^3\bigr)
                =o(F/\ell),
\]
by the bounds on $d$ and $k_0$. A left difference now gives $1\ne v_0\in D\cap\mathcal V_{50l}$.

Set $a_i=50l K^{16i}$. Up to the derived length of $D$ we have $K^{12}a_i<M$, since $K^{.35}\log K=o(K^{.355})$. Given $1\ne v_i\in D^{(i)}\cap\mathcal V_{a_i}$ take
\[
 Z_i=H\cap\mathcal V_{K^{10}a_i},\qquad J_i=\langle Z_i\rangle\Le H_0.
\]
We have $v_i\in J_i$ and $b(J_i,K^8a_i)\Le b(H,K^8a_i)$ by taking differences as above. If $v_i$ centralizes all its $J_i$-conjugates, its normal closure there is abelian, contradicting Lemma~\ref{lem:30-5-abelian}. By Lemma~\ref{lem:29-2-tests} there is $g\in Z_i^\ell$ with $1\ne v_{i+1}=[v_i,v_i^g]$. This is in $D^{(i+1)}$ by normality in the fixed $H_0$, with length at most $4a_i+4\ell K^{10}a_i\Le a_{i+1}$. At the derived length this is impossible.
\end{proof}

\begin{lemma}\label{lem:30-5-number}
Throughout the range \eqref{eq:33-range},
\[
 1\Le\mu(l,M,\epsilon)\ll_\gamma1.
\]
\end{lemma}
\begin{proof}
Use the full group for the lower bound. By Lemma~\ref{lem:30-5-radical} no admissible subgroup is abelian, so a commuting family cannot have repetitions. Fix such a family $P_i\triangleleft H$, use $Y,H_0$ from that lemma, and take $1\ne x_i\in P_i\cap\mathcal V_l$. Then $N_i=\langle x_i^{H_0}\rangle\Le P_i\cap H_0$ and $\operatorname{Rad}N_i\Le\operatorname{Rad}H_0$ since the radical is characteristic in $N_i$. Take a symmetric generating set $Z_i$ for $N_i$ consisting of the identity and the $Y^{\lceil2X\rceil}$-conjugates of $x_i$ and its inverse by Lemma~\ref{lem:11-normal-generation}. Thus
\[
 B_i=x_i^{H_0\cap\mathcal V_{2K^3}}\subseteq Z_i\subseteq\mathcal V_{X^2},
            \qquad h(B_i)\Ge F/(2\ell),
\]
by Lemma~\ref{lem:30-5-intersect}. Differences in $B_i$ have length at most $3l$, hence $B_i$ injects under the radical quotient $q_i$ of $N_i$ by Lemma~\ref{lem:30-5-radical}.

Apply Lemma~\ref{lem:25-9-classes} in $N_i$ with letters $Z_i$ and $Q_s=X^{C_{\mathrm{soc}}}$. The model covers $Z_i^{Q_s^{10}}$ and $d=X^{o(1)}$. Retain one coordinate per maximal large class, $O_\gamma(K)$ in all. Record on $B_i$ the full action on the visible small factors at log cost $O_\gamma(K^3)$ by Lemmas~\ref{lem:63-visible},~\ref{lem:84-visible-size} and Kohl's bound \citep[Theorem~1]{Kohl}. This uses operator separation in Definition~\ref{def:30-5-local} and a model on $Z_i^{Q_s X^{300}}$. At each retained $j$ record the destination and full isomorphism at log cost $O(K)+h(\chi_j\mathcal A_j)$, where $\mathcal A_j$ and $\chi_j$ give the conditional inner action as in Lemma~\ref{lem:63-records}.

If two records agree, the commutator of the left difference with any generator of Lemma~\ref{lem:63-base} has $Z_i$-length at most $4+2Q_s^{1/10}<Q_s^{.21}$. Its socle image misses every retained coordinate, hence all large ones. Now its small support must be visible, so is also empty. The left difference centralizes the socle modulo the radical and thus has trivial $q_i$-image. Consequently
\[
 F/(2\ell)\Le h(q_i B_i)\Le O_\gamma(K^3)+
                   O_\gamma(K)\max_j h(\chi_j\mathcal A_j),
\]
using zero for an empty maximum. Choose a maximizing $j$ for each $i$. The table $\mathcal A_j$ lies in $N_i\cap\mathcal V_{X^2 Q_s}$, its generated subgroup maps onto the corresponding nonabelian simple factor, and its image has log size $\Ge\exp(k_0-o(k_0))$. These tables commute across indices. Apply Proposition~\ref{prop:30-4-parallel} with $s=X^2Q_s$, using $d\Le\exp(k_0+o(k_0))$ and $sX^{10^9}\Le X^{20C_{\mathrm{soc}}+10^{11}}$.
\end{proof}

\section{Matching translates and testing commutation}\label{sec:pp-30-6}
We sharpen the constant bound on $\mu$ to one. Assume a maximizing family has at least two members. On a suitable interval we can match the members of any two short translates by testing their intersections. The matchings give a permutation map which respects multiplication on a short ball. We construct generators of a subgroup of bounded index whose short products have identity permutation. The normal closure condition forces one of these products to move an index.

\begin{lemma}\label{lem:30-6-one}
If $l\Ge K^{20}$ and $l e(.357)\Le M\Le e(.40)$, then
\[
 \mu(l,M,F\exp(-K^{.38}))=1.
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Choosing an interval.} Assume the maximum is at least two with $\epsilon=F\exp(-K^{.38})$. Given the current $l,M,\epsilon$ put $a=l(M/l)^{1/3}$, $c=l(M/l)^{2/3}$ and consider three new triples
\[
 (10l,a/K^8,4\epsilon),\qquad (10a,c/K^8,4\epsilon),
                        \qquad (10c,M/4,4\epsilon).
\]
The maximum cannot decrease in any of them. Move to one with strict increase if possible. By Lemma~\ref{lem:30-5-number} there are at most $O_\gamma(1)$ moves. All proposed triples stay in \eqref{eq:33-range} for any fixed number of moves, since each new log ratio is at least a third of the old one minus $O(\log K)$ and the original log ratio is at least $K^{.357}$. We reach an interval with all three maxima equal to the current one, say $m\Ge2$. Use $l,M,\epsilon,a,c$ for this last step and fix an attaining family $P_1,\ldots,P_m\triangleleft H$.

\noindent\textup{(2)}\enspace \emph{Matching two translates.} For $s,t\in\mathcal V_{K^5}$ join $i$ on the left to $j$ on the right when $P_i^s\cap P_j^t$ contains a nonidentity element of length at most $a$. Enlarging the length to $c$ gives at most $m$ edges. Indeed $J=H^s\cap H^t$ satisfies $b(J,M/4)\Le2\epsilon$, and the intersections are normal in $J$ and commute across edges since at least one endpoint differs. Use the third triple, with repetitions excluded by Lemma~\ref{lem:30-5-radical}.

Suppose $i$ has no edge at length $a$. By Lemma~\ref{lem:30-5-intersect}, take nonidentity $u\in P_i^s\cap J$, $v_j\in P_j^t\cap J$ for all $j$, of length at most $6l$. Indeed the translated initial witnesses have length at most $2l$, and adding the other translated group costs at most $2\epsilon$ in that lemma. Put $Z=J\cap\mathcal V_{a/K^4}$ and $J'=\langle Z\rangle$. Taking left differences gives $b(J',a/K^8)\Le2\epsilon$. All witnesses belong to $Z$. For every $g\in Z^\ell$,
\[
 [u,v_j^g]\in P_i^s\cap P_j^t,\qquad
 |[u,v_j^g]|_{\mathcal S}\Le24l+4\ell a/K^4<a.
\]
Thus all these commutators vanish. By Lemma~\ref{lem:29-2-tests} $u$ centralizes $v_j^{J'}$. Their normal closures in $J'$ therefore commute and the $v_j$ closures commute with one another. This gives $m+1$ members for the first triple, impossible. The same reasoning works with left and right interchanged. The two edge sets consequently coincide and give a unique matching $\pi_{s,t}$ from left to right.

\noindent\textup{(3)}\enspace \emph{Consistency.} For all indicated translates within the radius $K^5$ we have
\begin{equation}\label{eq:33-consistent}
 \pi_{s,s}=1,\qquad \pi_{vs,vt}=\pi_{s,t},\qquad
                     \pi_{t,u}\pi_{s,t}=\pi_{s,u}.
\end{equation}
The first identity follows from the initial witnesses. For the second, conjugate a witness of length at most $a$ by $v$. This adds at most $4K^5$ and hence gives an enlarged edge.

For the third let $j=\pi_{s,t}(i)$, $h=\pi_{t,u}(j)$ and suppose $P_i^s\cap P_h^u$ has no nonidentity element of length at most $c$. Put $J=H^s\cap H^t\cap H^u$, $Z=J\cap\mathcal V_{c/K^4}$ and $J'=\langle Z\rangle$.

For each matched pair $i',j'$ between $s,t$, take a nonidentity $w_{i'}\in P_{i'}^s\cap P_{j'}^t\cap J$ of length at most $3a$. Use Lemma~\ref{lem:30-5-intersect} on the normal intersection in $H^s\cap H^t$, adding $H^u$. Likewise take $w\ne1$ of length at most $3a$ in $P_j^t\cap P_h^u\cap J$. All these belong to $Z$.

The normal closure of $w$ in $J'$ commutes with that of every $w_{i'}$ with $i'\ne i$, by $j'\ne j$. Also $[w_i,w^g]\in P_i^s\cap P_h^u$ for $g\in Z^\ell$, of length at most $12a+4\ell c/K^4<c$. Thus the two remaining closures commute by Lemma~\ref{lem:29-2-tests}. The $w_{i'}$ closures commute across indices by the $s$ side. This contradicts the second triple since $b(J',c/K^8)\Le3\epsilon$.

\noindent\textup{(4)}\enspace \emph{Bounded index.} Set $\rho(s)=\pi_{s,1}$. For $s,t,st\in\mathcal V_{K^5}$ the identities \eqref{eq:33-consistent} give $\rho(st)=\rho(s)\rho(t)$. Choose in $\langle\rho(\mathcal S)\rangle$ for each permutation $p$ a representative word $t_p$ of length at most $m!$ whose letters have $\rho$-product $p$, with $t_1=1$. Let $E_0$ consist of the identity and all $t_{\rho(y)p}^{-1} y t_p$ with their inverses, $y\in\mathcal S$. Then
\begin{equation}\label{eq:33-index}
 [D_0:\langle E_0\rangle]\Le m!,\qquad
             \rho(E_0^\ell)=\{1\}.
\end{equation}
Left multiplication by letters preserves the union of cosets $t_p\langle E_0\rangle$, which therefore covers $D_0$. All required products have length at most $(2m!+1)\ell<K^5$, giving the second assertion by local multiplication.

\noindent\textup{(5)}\enspace \emph{Producing an edge across indices.} Start with $B=P_2\cap\mathcal V_{3l}$. Intersect it with $H^{s^{-1}}$ for $s\in E_0^\ell$ whenever this strictly increases its centralizer on $\mathcal V_{X^5}$. Reading the sets in reverse gives fewer than $\ell$ operations by Lemma~\ref{lem:29-2-tests}. The final $B$ still contains a nonidentity element by Lemma~\ref{lem:30-5-intersect}, since the coset cost is at most $(1+2\ell)\epsilon$ at the required radii. Consider the family
\[
 \bigcup_{s\in E_0^\ell}(B\cap H^{s^{-1}})^s.
\]
It has trivial common centralizer on $\mathcal V_{3l}$. Indeed, for such a centralizing $z$ each $z^{s^{-1}}$ centralizes $B\cap H^{s^{-1}}$, hence $B$ by the stopping rule. Thus $z$ centralizes $B^{E_0^\ell}$. Apply Lemma~\ref{lem:29-2-tests} with $Z=E_0$ and use \eqref{eq:33-normal} with $H=\langle E_0\rangle$, of bounded index by \eqref{eq:33-index}.

Retain at most $\ell$ tests with this property and let $s_j$ be their translates. By Lemma~\ref{lem:30-5-intersect} there is $1\ne x\in P_1\cap\bigcap_j H^{s_j}\cap\mathcal V_{3l}$. Some retained $y^s$ fails to commute with it, where $y\in B\cap H^{s^{-1}}$. Since $y^s\in H$ and $x\in H^s$ we have
\[
 1\ne[x,y^s]\in P_1\cap P_2^s,\qquad
            |[x,y^s]|_{\mathcal S}\Le12l+4K^5<a.
\]
This forces $\rho(s)(2)=1$, contradicting \eqref{eq:33-index}.
\end{proof}

\begin{lemma}\label{lem:30-6-long}
Suppose $b(H_*,e(.39))\Le F\exp(-K^{.395})$ and $P\triangleleft H_*$ has a nonidentity element of $\mathcal V_{K^{20}}$. Then $C_{D_0}(P)\cap\mathcal V_{X^2}=\{1\}$.
\end{lemma}
\begin{proof}
If $1\ne y$ belongs to this intersection, choose at most $\ell$ tests $y^{s_j}$, $s_j\in\mathcal S^\ell$, whose common centralizer on $\mathcal V_X$ is trivial by Lemma~\ref{lem:29-2-tests} and \eqref{eq:33-normal} with $H=D_0$. Put $J=\bigcap_j H_*^{s_j}$ and $D_j=P^{s_j}\cap J$. Each is normal in $J$, with a nonidentity element of length at most $6K^{20}$ by Lemma~\ref{lem:30-5-intersect}, translating the initial witness and adding all other groups. Also $b(J,e(.38))\Le\ell F\exp(-K^{.395})\Le F\exp(-K^{.38})$.

For normal subgroups $D,D'$ of $J$ with nonidentity witnesses $u,v$ of length at most $l$, $K^{20}\Le l\Le e(.37)$, take $M=l e(.357)$, $Z=J\cap\mathcal V_{3M}$ and $J'=\langle Z\rangle$. Then $b(J',M)\Le b(J,M)\Le F\exp(-K^{.38})$ since $M\Le e(.38)$.

Some $g\in Z^\ell$ gives $[u,v^g]\ne1$. Otherwise their normal closures in $J'$ commute by Lemma~\ref{lem:29-2-tests}, contradicting Lemmas~\ref{lem:30-6-one} and~\ref{lem:30-5-radical}. The commutator belongs to $D\cap D'$ and has length at most $4l+12\ell M\Le l e(.359)$.

Intersect all $D_j$ by a balanced binary tree, carrying a lone subgroup unchanged. The bound $6K^{20} e(.359)^{\lceil\log_2\ell\rceil}<e(.37)$ verifies each use of the previous step. The final nonidentity witness belongs to $\mathcal V_X$ and centralizes every $y^{s_j}$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:30-6-conjugation}
Assume in addition that $h(\mathcal V_{e(.47)})\Le F e(.15)$. There is an integer $1\Le r_0\Le e(.46)$ such that simultaneously for all $1\ne x\in\mathcal S$ and $1\ne z\in\mathcal V_X$,
\begin{equation}\label{eq:33-conjugation}
 \Pr_{g\ \mathrm{uniform\ on}\ \mathcal V_{r_0}}([x,z^g]=1)
                        <\exp(-F\exp(-K^{.42})).
\end{equation}
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{Two radii.} Take integers $q\in[e(.40),e(.415)]$, $r_0\in[e(.43),e(.46)]$ with
\begin{equation}\label{eq:33-radii}
 \begin{aligned}
 h(\mathcal V_{q+e(.39)})-h(\mathcal V_q)&\Le F\exp(-K^{.41}),\\
 h(\mathcal V_{r_0+q})-h(\mathcal V_{r_0})&\Le F\exp(-K^{.43}).
 \end{aligned}
\end{equation}
Use disjoint intervals of lengths $e(.39)$ and then $q$. Their counts have logarithms $(1-o(1))K^{.415}$ and $(1-o(1))K^{.46}$, respectively, while each total increment is at most $F e(.15)$.

Suppose $A=\{g\in\mathcal V_{r_0}:[x,z^g]=1\}$ satisfies $h(A)\Ge h(\mathcal V_{r_0})-F\exp(-K^{.42})$. Put $p(y)=\Pr_{g\ \mathrm{uniform\ on}\ A}([y,z^g]=1)$. We need simultaneous approximations for all $y\in\mathcal V_{X^3}$ by their frequencies in tuples from $A$.

\noindent\textup{(2)}\enspace \emph{Simultaneous sampling.} Take $m_0=\lceil K^{12}\rceil$, $\eta=K^{-4}$. At least half of the $m_0$-tuples approximate every $p(y)$ within $\eta$. To prove this, take two independent samples of size $m_0$. If the first is bad, fix a failing $y$ depending on the first sample. Conditional on it, with probability at least $1-1/(m_0\eta^2)>1/2$ the second frequency for this $y$ is within $\eta/2$ by the variance bound. Thus the failure probability is at most twice the probability that some pair of frequencies differs by more than $\eta/2$.

Swap each pair of entries in the same position independently with probability $1/2$, preserving the law. Conditional on the original samples there are at most $(2m_0+1)^\ell$ possible patterns of successful positions across all $y$. Indeed, among the tests $z^g$ commuting with $y$ retain at most $\ell$ with the same common centralizer on $\mathcal V_{X^3}$ by Lemma~\ref{lem:29-2-tests}. The whole pattern is recovered as those tests commuting with every point of this centralizer, which contains $y$.

For a fixed pattern the difference times $m_0$ is a sum of independent random signs with coefficients of magnitude at most one. Its exponential moment at $t$ is at most $\exp(m_0t^2/2)$ by $\cosh t\Le\exp(t^2/2)$. Taking $t=\pm\eta/2$ and summing over patterns bounds the original failure probability by
\[
 4(2m_0+1)^\ell\exp(-m_0\eta^2/8)=o(1).
\]
\noindent\textup{(3)}\enspace \emph{Common translates.} For $v\in\mathcal V_q$ and good tuples $\mathbf a$, map $(v,\mathbf a)$ to $v^{-1}\mathbf a$ by componentwise left multiplication. Take an image $\mathbf t$ with largest fiber and write $U$ for the possible $v$ in that fiber. Then
\[
 \begin{aligned}
 h(U)&\Ge h(\mathcal V_q)-\log2-m_0\bigl(h(\mathcal V_{r_0+q})-h(A)\bigr)\\
     &\Ge h(\mathcal V_q)-F\exp(-K^{.405}).
 \end{aligned}
\]
We used the second bound of \eqref{eq:33-radii} and the lower bound on $h(A)$. Put $W=UU^{-1}$, $H_*=\langle W\rangle$. Since $U\subseteq H_*u_0$ for any $u_0\in U$, distinct left cosets $sH_*$ give disjoint translates $sU$. By the first bound of \eqref{eq:33-radii},
\[
 b(H_*,e(.39))\Le h(\mathcal V_{q+e(.39)})-h(U)
                             \Le F\exp(-K^{.395}).
\]
For $w=vu^{-1}\in W$, the frequency for $y$ on $u\mathbf t$ equals that for $y^w$ on $v\mathbf t$. Hence $|p(y)-p(y^w)|\Le2\eta$ whenever both inputs belong to $\mathcal V_{X^3}$. Starting with $p(x)=1$ gives $p(x^w)\Ge1-2\ell\eta$ for $w\in W^\ell$.

\noindent\textup{(4)}\enspace \emph{A short normal subgroup witness.} Keep at most $\ell$ of these conjugates with the same centralizer in $\mathcal V_{X^3}$. Since $2\ell^2\eta=o(1)$ by the formula for $\ell$, some $g\in A$ gives $z^g$ commuting with all $x^{W^\ell}$. By Lemma~\ref{lem:29-2-tests} it centralizes $\langle x^{H_*}\rangle$.

Now $P=H_*\cap\langle x^{H_*}\rangle$ is normal in $H_*$. Take $J=H_*\cap H_*^{x^{-1}}$, so $b(J,K^3)\Le F/(2\ell)$ using $x\in\mathcal S$. By Lemma~\ref{lem:30-5-intersect} some $u\in J\cap\mathcal V_{2K^3}$ has $1\ne[u,x]\in P\cap\mathcal V_{K^{20}}$. Yet $z^g\ne1$ centralizes $P$ and has length at most $X+2r_0<X^2$, contradicting Lemma~\ref{lem:30-6-long}.
\end{proof}

\section{From separation to a trace gap}\label{sec:pp-30-7}
Return to a passing table and fix a block with an active representative. Lift the distribution of conjugators to $T_i^0$. Applying this estimate at successive levels of a commutator tree gives a state that separates every short word from the scalars. We then average this state and use its eigenvalues to choose multiplicities.

\begin{definition}\label{def:30-7-density}
For this representative $i$ write $\mathcal B_a=S_T^{\lfloor a\rfloor}$. Use $U,P_0,p$ from Proposition~\ref{prop:30-3-separation}. For $x\in\mathcal B_R$ let $\sigma(x)$ be a unitary polar factor of the compression of $U_x$ to $P_0$, chosen to preserve the identity and inverses. For involutions take the sign of the self-adjoint compression, with value one at zero. Set
\[
 \beta=.513,\quad b_1=.514,\quad b_2=.515,\quad b_3=.516,\quad b_4=.517,
 \qquad \eta=1/16.
\]
All commutators of group elements or unitaries use $[x,y]=xyx^{-1}y^{-1}$, and $[A,B]_{\mathrm{add}}=AB-BA$ denotes an additive commutator.
\end{definition}

\begin{lemma}\label{lem:30-7-laws}
For any integer $1\Le u\Le R$ there is a distribution on $\mathcal B_{u e(.46)}$ such that simultaneously for every two nonidentity $x,y\in\mathcal B_u$,
\[
 \Pr_g([x^g,y]=1)\Le \exp(-f K^{-20}\exp(-K^{.42})).
\]
\end{lemma}
\begin{proof}
Use Proposition~\ref{prop:30-6-conjugation} on $D_0=L_i$ with $\mathcal S=\Omega_i^u$. Here
\[
 f/K^{20}\Le F=h(\mathcal S)\Le h(\mathcal S^{e(.47)})
                  \Le f\exp(K^{.11})\Le F e(.15).
\]
Indeed the words lift to $G^\circ$ with displacement at most $r_N e(.51)u e(.47)$, so \eqref{eq:31-passing} and \eqref{eq:31-cost} give the middle bound. Thus $K^{.524}/3\Le\log F=o(K)$. The model in \eqref{eq:31-model} covers the required domain since $u=X^{o(1)}$, and $\log(2+d_+/F)=O(L)\Le K^{.506}$. Part~3 of Lemma~\ref{lem:29-2-source} gives the bounded-index hypothesis. Lift the uniform law in \eqref{eq:33-conjugation} letter by letter to the short quotient. Apply it with the projected $y$ as first argument and projected $x$ as second. Both are nonidentity by Lemma~\ref{lem:29-3-injective}.
\end{proof}

\begin{lemma}\label{lem:30-7-state}
There is a state $\rho_0$ on $P_0$ with $\norm{\rho_0}\Le R^{200}/f$ and
\[
 \norm{(\sigma(x)-\zeta I)\sqrt{\rho_0}}_2^2\Ge\eta
 \qquad (1\ne x\in\mathcal B_{e(b_4)},\ |\zeta|=1).
\]
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Polar factors.} The compression satisfies
\begin{equation}\label{eq:33-polar}
 \norm{U_gP_0-\sigma(g)P_0}_2\Le2R^{-250}\sqrt f
              \qquad(g\in\mathcal B_R).
\end{equation}
Indeed the leakage is bounded by \eqref{eq:32-separation}, and the squared error inside $P_0$ is no greater than the squared leakage by $(1-s)^2\Le1-s^2$ on each singular value $s$. For a product of $a$ such unitaries the error on $P_0$ is at most $a$ times this bound by replacing the factors from right to left.

\noindent\textup{(2)}\enspace \emph{Separation of convex sets.} The states satisfying the operator norm bound form a nonempty compact convex set since $p\Ge fR^{-180}/4$. If no state works, the open sets where the individual inequalities fail admit a finite subcover. The compact convex set of test-value vectors for these finitely many tests is disjoint from the orthant with every coordinate at least $\eta$. Separate these two sets strictly. The separating coefficients with the orthant above the separating plane are nonnegative by unboundedness in the positive directions, and can be normalized to sum to one. This gives a finite distribution of pairs $(x,\zeta)$. Put
\[
 M=\mathbb E(\sigma(x)-\zeta I)(\sigma(x)-\zeta I)^*.
\]
The separating inequality gives $\operatorname{tr}(\rho M)\Le\eta$ for every allowed state $\rho$. Here $\sigma(x)-\zeta I$ is normal. The spectral subspace above $2\eta$ has dimension less than $fR^{-200}$, or its uniform state would be allowed. Thus
\[
 M\preceq I/8+A,\qquad A\succeq0,\qquad
                 \operatorname{tr} A\Le4 fR^{-200},
\]
by $M\preceq4I$.

\noindent\textup{(3)}\enspace \emph{Independent conjugators.} Use a full binary tree of depth $m=\lceil\log_2(400\log R)\rceil$. Set $u_0=e(b_4)$ and $u_{j+1}=10e(.46)u_j$. Then $\log u_m=O(K^{.517}+K^{.46}\log K)=o(\log R)$, so $u_m<R^{1/8}$. Each leaf independently carries $(x,\sigma(x),\zeta)$ from the finite distribution. Join two independent triples $(x,V,\zeta)$, $(y,W,\xi)$ at height $j$ with an independent conjugator $g$ from Lemma~\ref{lem:30-7-laws} at $u_j$, producing
\[
 \bigl([x^g,y],\ [\sigma(g)V\sigma(g)^*,W],\ 1\bigr).
\]
The group lengths are at most $u_{j+1}$ by $4u_j+4u_j e(.46)\Le u_{j+1}$. The root is nonidentity with probability $1-o(1)$ by the union bound over fewer than $2^m$ joins, since $fK^{-20}\exp(-K^{.42})\gg K$.

\noindent\textup{(4)}\enspace \emph{Second moments.} For a triple at height $j$ put $M_j=\mathbb E(V-\zeta I)(V-\zeta I)^*$. Given $M_j\preceq\eta_j I+A_j$ with $0\Le\eta_j\Le1$ and $A_j\succeq0$, set $D_1=\sigma(g)(V-\zeta I)\sigma(g)^*$, $D_2=W-\xi I$. They are independent. Their second moments obey the same bounds with remainders $\mathbb E_g\sigma(g)A_j\sigma(g)^*$ and $A_j$ respectively. The unitary commutator minus the identity is $(D_1D_2-D_2D_1)$ times a unitary on the right. Its outer product is at most
\[
 2D_1D_2D_2^*D_1^*+2D_2D_1D_1^*D_2^*.
\]
Average first the inside pair in each term, then the outside pair, using $\norm{D_i}\Le2$ on remainders. We obtain $M_{j+1}\preceq4\eta_j^2 I+A_{j+1}$ with positive semidefinite remainder of trace at most $(16+4\eta_j)\operatorname{tr} A_j$. Starting with $\eta_0=1/8$, $A_0=A$ gives $\eta_j=2^{-2^j}/4$. For the root matrix $V_*$,
\[
 \mathbb E\norm{V_*-I}_2^2
    \Le (p/4)2^{-2^m}+4\cdot20^m fR^{-200}
    \Le fR^{-190},
\]
since $p\Le fR^{o(1)}$ and $20^m=(\log R)^{O(1)}$.

Choose an outcome with root $x_*\ne1$ and squared norm at most $2fR^{-190}$. The expansion uses $O(4^m)$ matrices $\sigma(g)$ on $\mathcal B_R$, including leaf matrices and inverses. By the product comparison from \eqref{eq:33-polar} the displacement on $P_0$ is at most $\sqrt{2f}R^{-95}+R^{-240}\sqrt f<R^{-90}\sqrt f$, contradicting \eqref{eq:32-separation}.
\end{proof}

\begin{lemma}\label{lem:30-7-average}
There is a state $\rho$ supported in $P_0$ with
\begin{equation}\label{eq:33-average}
 \begin{aligned}
 \norm{\rho}&\Le R^{200}/f,\\
 \norm{[\sqrt\rho,U_g]_{\mathrm{add}}}_2&\Le2\exp(-K^{b_2})
                                             &&(g\in\mathcal B_{e(\beta)}),\\
 \norm{(U_g-\zeta I)\sqrt\rho}_2^2&\Ge\eta/2
                &&(1\ne g\in\mathcal B_{e(\beta)},\ |\zeta|=1).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Start at the state of Lemma~\ref{lem:30-7-state}. Whenever some $g\in\mathcal B_{e(\beta)}$ has $\norm{[\sqrt\rho,\sigma(g)]_{\mathrm{add}}}_2>\exp(-K^{b_2})$, average $\rho$ with $\sigma(g)\rho\sigma(g)^*$ in equal proportions. This does not increase the operator norm. By Lemma~\ref{lem:20-1-square-roots} the entropy increases by at least $\exp(-2K^{b_2})/4$. Thus at most $4\exp(2K^{b_2})\log(2p)$ steps occur. Extend the final state by zero outside $P_0$. The compression estimate \eqref{eq:33-polar} for $g,g^{-1}$ and $\norm{\sqrt\rho}\Le R^{100}/\sqrt f$ yield the asserted bound on the additive commutator.

The state is a convex combination of $H\rho_0H^*$, with $H$ a product of the compressed unitaries. The corresponding product $h$ has length at most $4e(\beta)\exp(2K^{b_2})\log(2p)<e(b_3)$ since $\log p=O(K)$. For $1\ne g\in\mathcal B_{e(\beta)}$, the nonidentity $h^{-1}gh$ lies in $\mathcal B_{e(b_4)}$. Comparing both terms with $U_{gh}\sqrt{\rho_0}$ using \eqref{eq:33-polar} gives
\[
 \norm{(U_g H-H\sigma(h^{-1}gh))\sqrt{\rho_0}}_2
       \ll e(b_3)R^{-250}\sqrt f\norm{\sqrt{\rho_0}}\Le R^{-140}.
\]
Thus $\norm{(U_g-\zeta I)H\sqrt{\rho_0}}_2^2\Ge\eta/2$. The left side is linear in $H\rho_0H^*$, so averaging proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:30-7-gap}
In a direct sum $\widetilde U$ of copies of the genuine action $U$ there is an orthogonal projection $Q_0$ of rank $d_0$ with $p\Le d_0\Le5p$ such that
\[
 \begin{aligned}
 \norm{[\widetilde U_g,Q_0]_{\mathrm{add}}}_2
      &\Le \exp(-K^\beta)\sqrt{d_0} &&(g\in\mathcal B_{e(\beta)}),\\
 |\operatorname{tr}(Q_0\widetilde U_g)|
      &\Le (1-1/640)d_0 &&(1\ne g\in\mathcal B_{e(\beta)}).
 \end{aligned}
\]
\end{proposition}
\begin{proof}
Use the state $\rho$ of Lemma~\ref{lem:30-7-average}. In an eigenbasis of $\rho$ on the range of $P_0$ write its eigenvalues as $a_i$ and put $w_i=\sqrt{p a_i}$. For a parameter $\theta\in[0,1]$ set
\[
 n_i=1+\sum_{j\Ge0}2^{j+1}\mathbf1_{\{p a_i\Ge2^{j+\theta}\}}.
\]
Below the first threshold $n_i=1$, and if $2^{j+\theta}$ is crossed last then $n_i=2^{j+2}-1$. Hence $p a_i\Le2n_i$ and $n_i\Le1+4p a_i$. Take $N=\max_i n_i\Le1+4pR^{200}/f$ copies of $U$. For eigenvector $i$ keep the first $n_i$ copies in $Q_0$ and use zero outside $P_0$. Thus $p\Le d_0=\sum_i n_i\Le5p$. By \eqref{eq:33-average} for nonidentity inputs and all unit scalars,
\[
 d_0^{-1}\norm{(\widetilde U_g-\zeta I)Q_0}_2^2\Ge
            (p/(2d_0))\norm{(U_g-\zeta I)\sqrt\rho}_2^2\Ge\eta/20.
\]
Taking the minimum in $\zeta$ proves the trace gap $\eta/40$.

Set $\epsilon=\exp(-K^{b_1})$. Call an index a boundary index if $a_i>0$ and $\log_2(p a_i)$ lies within $\epsilon$ of $\theta+\mathbb Z$. Averaging $\theta$ uniformly gives a choice with total boundary mass $\sum a_i\Le2\epsilon$ over these indices. Extend the basis to the full space, with $n_i=0$ on the additional basis vectors. Then
\[
 \norm{[\widetilde U_g,Q_0]_{\mathrm{add}}}_2^2
           =\sum_{i,j}|(U_g)_{ij}|^2|n_i-n_j|,
\]
since $|n_i-n_j|$ counts the copies retaining exactly one index.

For pairs inside $P_0$ with different multiplicities, consider the larger $w_i,w_j$. If its index is a boundary index, use $|n_i-n_j|\Le4\max(w_i,w_j)^2$ and the row and column square sums of one to bound their total contribution by $O(p\epsilon)$. Otherwise a threshold between the two gives $|w_i-w_j|\gg\epsilon\max(w_i,w_j)$, including when one of them vanishes. By \eqref{eq:33-average} this part costs at most
\[
 O\Bigl(\epsilon^{-2}\sum_{i,j\text{ in }P_0}|(U_g)_{ij}|^2
                 |w_i-w_j|^2\Bigr)
                       \ll p\epsilon^{-2}\exp(-2K^{b_2}).
\]
Pairs crossing the boundary of $P_0$ cost at most $N fR^{-500}\Le8pR^{-300}$ by \eqref{eq:32-separation}. The sum is at most $d_0\exp(-2K^\beta)$ uniformly in the required $g$, completing the proof.
\end{proof}

\section{Successive actions on blocks}\label{sec:pp-30-8}
The two domains have different uses. On the longer ball we control the multiplication error in operator norm. On the shorter ball the products lift exactly, and a projection of smaller rank supplies a trace gap. We need both properties for each block's action after fixing all earlier actions.

\begin{proposition}\label{prop:30-8-models}
For any active representative $i$ of a retained block we have the following data.
\begin{enumerate}
\item On $\Omega_i^{\lfloor X^{A_+}\rfloor}$ there is a model of dimension $d_+=X^{o(1)}$ with $\log(2+d_+/f)=O(L)$, error at most $X^{-10^{11}}$, operator separation from unit scalars at least $5\cdot10^{-5}$ and absolute trace gap $\gamma_+$ on nonidentity inputs.
\item On the group $T_i^0$ there is a genuine unitary representation $U$ with a projection $P_i$ of rank $1\Le p_i\Le5 f\exp(K^{.109})$, satisfying
\[
 \begin{aligned}
  \norm{U_g P_i-P_i U_g}_2 &\Le\exp(-K^{.513})\sqrt{p_i}
                            &&(g\in S_T^{e(.513)}),\\
  |\operatorname{tr}(P_i U_g)| &\Le(1-1/640)p_i
                            &&(1\ne g\in S_T^{e(.513)}).
 \end{aligned}
\]
The ball $\Omega_i^{e(.513)}$ maps into $S_T^{e(.513)}$ by the inverse of $\psi_i$ there. This map preserves the identity, inverses and products when the two factors and product are in its domain, and preserves commutation between any pair of inputs.
\end{enumerate}
\end{proposition}
\begin{proof}
For the first assertion apply Lemma~\ref{lem:29-2-orbit}. For the second use Proposition~\ref{prop:30-7-gap} and the rank bound in \eqref{eq:32-separation}. By Lemma~\ref{lem:29-3-injective} the lifts exist and are unique. Compare the two ways of lifting each product or commuting pair inside $S_T^{2e(.513)}$, where $\psi_i$ is still injective.
\end{proof}

\begin{definition}\label{def:30-8-prefixes}
Order the retained blocks $E_i$ by their $\Gamma$-orbits, consecutively within each orbit. Write $j<i$ for earlier blocks in this order. Put
\[
 \begin{gathered}
 r=e(.492),\qquad s=e(.496),\qquad
 N_i=\{x\in\Gamma^\circ:\vartheta_j(\pi x)=1\ \text{for every } j<i\},\\
 W_i(s)=\vartheta_i\pi(N_i\cap Y^s),\qquad b_i=h(W_i(s)).
 \end{gathered}
\]
Call the block \emph{effective} if $b_i\Ge f/K^5$. Use the whole blocks in defining $N_i$. Let $\Gamma_i$ be the kernel of the permutation action of $\Gamma$ on the orbit of the representative class $C_i$.

For an effective block let $C_i'$ be the selected sources in $C_i$, and let $\theta_i^+$ denote the action of $\Gamma_i$ on those sources, with their factors. Write
\[
 \begin{gathered}
 T_i=\theta_i^+(N_i),\qquad D'=\lceil K^{c_1}\rceil,\qquad t_0=8r+D',\\
 V_a^{(i)}=\theta_i^+(N_i\cap Y^{\lfloor t_0 a\rfloor})\quad(a\Ge0).
 \end{gathered}
\]
Here $c_1$ is a sufficiently large fixed constant depending only on the transitive diameter bound. These balls need not be generated by the first one. For brevity write $F=b_i$ within the assertions about a single block.
\end{definition}

\begin{proposition}\label{prop:30-8-prefixes}
The following also holds for the table with $Y=S$ in small natural dimension.
\begin{enumerate}
\item The sum of $b_i$ over the effective blocks is at most $2f$. Every effective block has an active representative, $O_i\subseteq C_i'$, $\log F\Ge K^{.524}/3$ and $\log F=o(K)$.
\item The group $T_i$ of each effective block has log order at most $X$ and trivial soluble radical. The increasing balls $V_a^{(i)}$ satisfy $h(V_{e(.475)}^{(i)})\Le F$. Conjugation by $\Gamma_i\cap Y^{D'}$ induces a symmetric set of automorphisms containing the identity, generating a subgroup containing $\operatorname{Inn}T_i$, and sending $V_a^{(i)}$ into $V_{a+2}^{(i)}$.
\item On $V_{X^{A_+-1}}^{(i)}$ there is a long model as in part~1 of Proposition~\ref{prop:30-8-models}, with $\log(2+d_+/F)\Le K^{.506}$. On $V_{e(.475)}^{(i)}$ we have an injective map into $S_T$ preserving the identity, inverses, local products and commuting pairs. The resulting exact local unitary action and projection satisfy part~2 of Proposition~\ref{prop:30-8-models} throughout this domain, with $p_i\Le F\exp(K^{.11})$.
\item Take any nonempty $\mathcal B\subseteq\Sigma^r$ in one left coset of a soluble subgroup of $\alpha_\Gamma\Gamma$. For each effective block let $m_i$ be any upper bound on $h(Z)$ for nonempty subsets $Z\subseteq\theta_i^+(N_i\cap Y^{2r})\subseteq V_1^{(i)}$ generating soluble subgroups of $T_i$. Then, with $m$ the number of maximal classes,
\begin{equation}\label{eq:33-count}
 h(\mathcal B)\Le\log(m!)+O(K^3)+m f/K^5+
                                  \sum_{i\ {\mathrm{effective}}}m_i.
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(1)}\enspace \emph{Reading in order.} Since $s<e(.51)$, Lemma~\ref{lem:29-3-record} gives $h(\Omega_i)\Ge b_i$ for each block, so an effective one is active. Its chosen source is hard and hence selected by Lemma~\ref{lem:29-1-classes}. Its orbit $O_i$ is selected by invariance. On $N_i\cap Y^s$ equality of $\theta_i^+$ values is equivalent to equality of whole-block actions. Indeed, the selected part contains $O_i$ and lies in the block, so use Lemma~\ref{lem:29-3-record} again.

For each effective block choose one word in $N_i\cap Y^s$ for each distinct action in $W_i(s)$. Products of these choices in order have distinct selected actions. In the selected action one reads the first choice on its $C_i'$ since all later factors act trivially there. Cancel the first word and repeat. Since $m=O(K)$ and $ms<T$, the log number of products is at most $h(\Sigma^T)\Le2f$. This proves the sum bound by the short test in \eqref{eq:31-passing}. The bounds on $\log F$ now follow from Lemma~\ref{lem:29-1-cost}.

\noindent\textup{(2)}\enspace \emph{Normality and automorphisms.} Every block in the orbit of $E_i$ contains a translate of $C_i$, so $\Gamma_i$ fixes each of those blocks. It preserves the set of earlier blocks, since these consist of whole earlier orbits and some blocks from this orbit. Thus $N_i\triangleleft\Gamma_i$. The action on $C_i'$ factors through $\alpha_\Gamma$ restricted to $\Gamma_i$.

Taking socle lifts with all other coordinates trivial shows that $T_i$ contains the product of inner factors on $C_i'$. This normal product has trivial centralizer in the full automorphism group of the product of factors. The radical of $T_i$ meets the inner product trivially, hence centralizes it and is trivial. The log order bound follows from $T_i$ being an image of a subgroup of $\Gamma$.

The permutation action defining $\Gamma_i$ is transitive of degree at most $m=O(K)$. By Lemma~\ref{lem:61-small} at parameter $\lceil K^2\rceil$ its diameter is polynomial in $K$. The kernel therefore has generators of length at most $D'$ by Lemma~\ref{lem:63-schreier}. Their induced conjugations on $T_i$ generate a subgroup containing all conjugations by images of $N_i$. Each conjugation costs at most $2D'$ letters, proving the asserted radius change. The ball axioms follow by inversion, monotonicity and multiplication in $N_i$. Also $t_0 e(.475)\Le s$ since $K^{.492}+K^{.475}+O(1)<K^{.496}$. Part~1 thus bounds $h(V_{e(.475)}^{(i)})$ by $b_i$.

\noindent\textup{(3)}\enspace \emph{Local lifts.} Restricting the $T_i$ action to $O_i$ gives a homomorphism $T_i\to L_i$ since $N_i\Le\Gamma^\circ$. By the rewriting of Lemma~\ref{lem:29-1-classes}, on $V_{X^{A_+-1}}^{(i)}$ its image lies in the long model domain. It is injective there by the same lemma, since left differences have $Y$-length at most $2t_0 X^{A_+-1}<Q^{.15}$ and trivial action at even one source forces trivial action on $C_i$. Pull back the long model.

On $V_{e(.475)}^{(i)}$ the image lies in $\Omega_i$ itself. Use Proposition~\ref{prop:30-8-models} for the short lift and action. Both dimension estimates follow from $F\Ge f/K^5$ and $L=K^{.5004}$. In particular the short action preserves any word relation read with all prefixes in its domain. We will use this observation for soluble subgroups of $T_i$.

\noindent\textup{(4)}\enspace \emph{Branching.} Choose one lift in $Y^r$ for each selected label in $\mathcal B$. Record first the permutation of the maximal classes, then the full actions on the successive blocks, as maps to their destination blocks. Two lifts agreeing through the preceding block have left difference in $N_i\cap Y^{2r}$.

Within each such prefix choose one original lift as anchor and left multiply the lifts by its inverse. The number of possibilities at the current block is at most $\exp(b_i)$ since $2r\Le s$. At an effective block it equals the number of $\theta_i^+$ values of these differences by part~1. Their selected images lie in the same soluble subgroup by the left-coset hypothesis. Since $\theta_i^+$ factors through this action, they give a sample in $T_i$ as in the statement, costing at most $m_i$.

Once the block records agree, the visible small action, at log cost $O(K^3)$, determines the selected label. Indeed take left differences and apply Lemmas~\ref{lem:29-3-record} and~\ref{lem:29-1-classes}. Multiplying the bounds on the numbers of choices at each prefix proves the inequality.
\end{proof}

\Needspace{28\baselineskip}
\section{Intersections with soluble cosets}\label{sec:pp-30-9}
We can now apply the soluble subgroup estimate of Chapter~\ref{ch:soluble-subsets}. At each stage only the choices remaining after an initial part of the record has been fixed enter the estimate. The total cost then follows by summing over the effective blocks.

\begin{proposition}\label{prop:30-9-cosets}
For a passing table, including the case $Y=S$ in small natural dimension, let $D_0$ be any soluble subgroup of $\alpha_\Gamma\Gamma$ and $xD_0$ a left coset. Then
\begin{equation}\label{eq:33-coset}
 |\Sigma^{e(.492)}\cap xD_0|<\exp(f/K^{.119}).
\end{equation}
\end{proposition}
\begin{proof}
For a nonempty intersection use the counting bound \eqref{eq:33-count}. On each effective block take $F=b_i$ and $V_a=V_a^{(i)}$. We have $K^{.52}\Le\log F\Le K$ eventually, $h(V_{e(.47)})\Le F$ and the required radical and automorphism conditions by Proposition~\ref{prop:30-8-prefixes}. This gives \eqref{eq:22-ordinary}. The long domain is sufficient by the choice of $A_+$ in Definition~\ref{def:29-1-passing}. Its absolute trace gap implies the real trace bound. The exact local action on the short ball satisfies the displacement condition of Section~\ref{hyp:23-1-ordinary} since
\[
 \norm{(U_g-I)P_i}_2^2
    =2p_i-2\operatorname{Re}\operatorname{tr}(P_i U_g)
         \Ge 2p_i/640\qquad(1\ne g\in V_{e(.471)}).
\]
Consequently Lemma~\ref{lem:23-3-ordinary} gives the log bound $b_i/K^{.12}$ on every soluble sample required in part~4 of Proposition~\ref{prop:30-8-prefixes}. Uniformity over effective blocks follows by choosing a violating block and sample along a subsequence if necessary. In the application to \eqref{eq:33-count} the soluble groups are generated by the $\theta_i^+$ images of left differences of original lifts in a given prefix. Solubility follows in this image because the selected differences belong to $D_0$ and the action on the selected sources factors through $\alpha_\Gamma$.

With $m=O(K)$ maximal classes the log size of the intersection is therefore at most
\[
 \log(m!)+O(K^3)+m f/K^5+\sum_{i\ {\mathrm{effective}}} b_i/K^{.12}
  \Le O(K^3)+O(f/K^4)+2f/K^{.12}<f/K^{.119}.
\]
Here $\log f=k+O(L)$ with $k>K^{.524}$ by Lemma~\ref{lem:29-1-cost}.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{The return to the original group}\label{part:iteration}
\chapter{Centralizers and restrictions}\label{ch:transfer}
We now seek a step of Definition~\ref{def:26-7-step} whenever the two volume tests \eqref{eq:31-passing} hold. We first find on one orbit a centralizer large in one of two senses. Either the centralizer has many elements in a short ball, or it has many distinct images modulo the soluble radical of the subgroup they generate.

To use this conclusion for the group $\Gamma$ we need to count the labels retained under restriction. We do this by partitioning a set of generators and taking differences within the parts. In the absence of a step, the bounds on these partitions restrict both the conjugacy classes of high labels and the products of low labels.

\section{Two centralizer bounds on one orbit}\label{sec:pp-31-1}
The long model forces a large intersection with a centralizer. If the radical quotient accounts for few elements of the intersection, we can extract many commuting elements. We use the short model to diagonalize them simultaneously. Applying the moment estimate again contradicts their number.

\begin{lemma}\label{lem:31-1-obstruction}
For a passing table take an active representative $i$ of a retained block. In $L_i$ let $V'_s\subseteq\Omega_i^{\lfloor s\rfloor}$ be increasing balls. Suppose there are integers $z,q'$ such that
\[
 1\Le z,\qquad z e(.4)\Le q'\Le e(.48),\qquad
 h(V'_s)\sim f_*\asymp f\qquad (z\Le s\Le ze(.4)),
\]
uniformly in $s$. For $1\ne y\in V'_{q'}$ put $C(y)=C_{L_i}(y)\cap V'_{q'}$. It is impossible to have both
\begin{equation}\label{eq:34-centralizers}
 h(q_{\langle C(y)\rangle}C(y))=o(f/K^2),\qquad h(C(y))\Le f/K^{.116},
\end{equation}
uniformly in $y$, where $q_H$ denotes the quotient by the soluble radical of $H$.
\end{lemma}
\begin{proof}
Assume both bounds in \eqref{eq:34-centralizers}. By Lemma~\ref{lem:29-1-cost} we have $\log f=k+O(L)=o(K)$ and $\log f\Ge K^{.524}/2$.

\noindent\textup{(1)}\enspace \emph{A large intersection.} Take the long model in \eqref{eq:31-model} on $\Omega_i^{\lfloor X^{9002}\rfloor}$. Write $d_+$ for its dimension and $\gamma_+>0$ for its absolute trace gap. Thus
\[
 d_+\Le X^3,\qquad \log(2+d_+/f)=O(L),\qquad \epsilon_+\Le X^{-1000}.
\]
The images of distinct $x,y\in V'_z$ are separated by at least $\sqrt{2\gamma_+}-\epsilon_+$ in normalized Hilbert--Schmidt norm, by the trace gap on $x^{-1}y$. Packing disjoint balls of a fixed radius about these unit vectors in real dimension $2d_+^2$ gives $f_*\ll d_+^2$. In particular $d_+\to\infty$.

Use this model on the balls $V'_{zs}$ and put
\[
 W_d=\log(2d_+),\qquad u_0=z\lceil K^{20}\rceil.
\]
Then $W_d=O(K)$, $W_d^2=o(f_*)$, $zW_d^6\Le u_0<ze(.4)$ and $\epsilon_+\Le e^{-100W_d}$. If every $1\ne y\in V'_{u_0}$ satisfies $h(C(y)\cap V'_{u_0})\Le f/K^2$, the hypotheses \eqref{eq:test-window} and \eqref{eq:13-error} hold since $f/K^2=o(f_*/W_d)$. This contradicts part~2 of Proposition~\ref{prop:133-detection}.

\noindent\textup{(2)}\enspace \emph{A commuting set.} Choose a violating $y$. In $C(y)\cap V'_{u_0}$ take a largest fiber modulo the radical of $\langle C(y)\rangle$ and left multiply by the inverse of one of its members. This gives a subset $Z$ of a soluble group with
\[
 Z\subseteq V'_{2u_0},\qquad b=h(Z)\Ge3f/(4K^2).
\]
This uses the first bound in \eqref{eq:34-centralizers}. All words of length at most $X^{9000}$ on the symmetrization of $Z$ lie in the long model since $2u_0=X^{o(1)}$. Also $h(L_i)\Le X$. Apply Lemma~\ref{lem:17-1-abelian} to the restriction of the long model, taking $Y=Z$, $H=\langle Z\rangle$ and $W=K^{.51}$. Its conditions follow from
\[
 \log K=o(W),\qquad W=o(\log b),\qquad
 \log(2+d_+/b)=O(L+\log K)=o(W).
\]
The log length is $O(W^{2/3}\log^{1/3}(2+W)+\log(2K))=o(K^{.35})$. Thus some pairwise commuting set $A$ satisfies
\begin{equation}\label{eq:34-commuting}
 A\subseteq V'_{r_A},\qquad r_A=2u_0e(.35),\qquad
 h(A)\gg b/\log^2(2+d_+/b)\gg f/K^4.
\end{equation}
\noindent\textup{(3)}\enspace \emph{The short model.} Put $b_1=ze(.4)$ and $W_0=K^{.110}$. Then
\[
 r_A W_0^6<b_1,\qquad 10b_1<e(.513).
\]
By Lemma~\ref{lem:29-3-injective} the ball $V'_{b_1}$ lifts uniquely in the corresponding ball of $T_i^0$. All multiplicative relations $xy=z'$ among its members hold for these lifts by injectivity on the doubled ball. For the same reason the lifts of $A$ commute pairwise. On the lifted ball use the unitary representation and projection with fixed absolute trace gap from Proposition~\ref{prop:30-8-models}. The projection has rank $1\Le p\Le5f\exp(K^{.109})$ and its additive commutators with these unitaries have Hilbert--Schmidt norm at most $e^{-K^{.513}}\sqrt p$.

Apply Lemma~\ref{lem:18-1-joint} with the lifted commuting set, the identity as the only additional element required to preserve each block, and $\tau=\exp(-K^{.2})$. Indeed $10^6 e^{-K^{.513}}\log(4p)\Le\tau^4$. This gives unitaries on dimension $p$ preserving the identity and inverses and simultaneously diagonal on $A$. Their normalized trace differs from that of the corresponding compression by at most $10\tau$ by Cauchy--Schwarz. They retain a fixed absolute trace gap and their normalized Hilbert--Schmidt multiplication error is at most $30\tau$. Transfer them to $V'_{b_1}$ by the unique lifts. Denote the resulting matrices by $\Pi$.

\noindent\textup{(4)}\enspace \emph{The second estimate.} On the balls $V'_{r_A s}$, the second bound in \eqref{eq:34-centralizers} gives $f/K^{.116}=o(f_*/W_0)$, and $W_0^2=o(f_*)$. The log volumes are asymptotic to $f_*$ throughout $1\Le s\Le W_0^6$, and $30\tau\Le e^{-100W_0}$. Thus part~1 of Proposition~\ref{prop:133-detection} gives a state $\omega$ with $p\norm{\omega}\ll1$ and coefficients of modulus at most $2e^{-W_0}$ on the nonidentity left differences of $A$.

The unit vectors $\Pi(x)\omega^{1/2}$ for $x\in A$ span a space of complex dimension at most $p$, by simultaneous diagonality. For $x\ne y$ the inner product has modulus at most
\[
 2e^{-W_0}+30\tau\sqrt{p\norm{\omega}}\Le3e^{-W_0}.
\]
Indeed apply \eqref{eq:13-density} with $v=\omega^{1/2}$ and $H=I$ to the multiplication error. By Lemma~\ref{lem:9-1-vectors} we obtain
\[
 h(A)\ll(1+p e^{-2W_0})\log(4p)=o(f/K^5).
\]
This uses $\log(4p)=O(K)$ and $\exp(K^{.109}-2K^{.110})=o(K^{-6})$. This contradicts the lower bound in \eqref{eq:34-commuting}.
\end{proof}

\section{Taking differences within a partition}\label{sec:pp-32-1}
We return to a position $(\Gamma,N)$ of Chapter~\ref{ch:volume}. A restriction will use generators formed from left differences within the parts of a partition. We include short conjugates to apply the radical test, and the generators of $N$ to make the new subgroup contain the old kernel.

\begin{definition}\label{def:32-1-tables}
In the range $\log n>20a$ take a trial of Definition~\ref{def:26-7-trial}. Call it a \emph{passing trial} if its standard table is a passing table in Definition~\ref{def:29-1-passing} with $r_N=r$. Work at such a trial, with $Y=Y(r)$ generating $\Gamma$, $Y_N$ the kernel generators, $\Sigma=\alpha_\Gamma Y$ and $f=h(\Sigma)$. Use $E=K^3+Kh e^{-L}$ and set $b_0=\lceil K^9\rceil$. For
\[
 Y_N\subseteq A=A^{-1}\subseteq Y^{L'},\qquad
       \varnothing\ne B'\subseteq A,
\]
partition $B'$ into nonempty parts $\mathcal P$. Define
\[
 \partial\mathcal P=\bigcup_{C\in\mathcal P} C^{-1}C,\qquad
 Z'=(\partial\mathcal P)^{A^{b_0}}\cup Y_N,\qquad
 F_A=\langle A\rangle,\qquad H=\langle Z'\rangle.
\]
The superscript denotes the union of the conjugates. The set $Z'$ is symmetric, contains $1$ and satisfies $Z'\subseteq Y^{(2+2b_0)L'}\subseteq Y^U$. In particular $H\Le F_A$ and $N\Le H$.
\end{definition}

\begin{lemma}\label{lem:32-1-partition}
With these choices,
\begin{equation}\label{eq:34-partition}
 h(q_{F_A}B')\Le\log|\mathcal P|+h(\alpha_H Z')+O(E).
\end{equation}
\end{lemma}
\begin{proof}
Fix $C\in\mathcal P$ and $b\in C$. Partition the elements $c\in C$ by $q_H(b^{-1}c)$, using at most $|q_H Z'|$ values. In one part the difference $z=c_1^{-1}c_2$ belongs to $\operatorname{Rad}H$, lies in $A^2$ and has $z^g\in H$ for all $g\in A^{b_0}$ by construction. By Lemma~\ref{lem:25-6-radical} we have $\beta_{F_A}(z)=1$.

Thus all elements of one part have the same conjugation action on $q_{F_A}(P_{F_A})$. Use Lemma~\ref{lem:25-5-accounted} on $F_A$ with generating set $A$ to bound the number of its radical images in this part by $\exp(O(E))$. Both $A$ and $Z'$ are contained in $V_{X^{26}}$ since $U<X$. Summing over the parts and using Corollary~\ref{cor:25-3-fibers} for $H$ on $Z'$ gives
\[
 h(q_{F_A}B')\Le \log|\mathcal P|+h(q_H Z')+O(E)
                   \Le\log|\mathcal P|+h(\alpha_H Z')+O(E).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:32-1-coset}
Let $J\Le\Gamma$ and $\varnothing\ne C\subseteq J\cap Y^{e(.492)}$. Then
\begin{equation}\label{eq:34-coset}
 h(\alpha_\Gamma C)\Le h(q_J C)+f/K^{.119}.
\end{equation}
\end{lemma}
\begin{proof}
Within each fiber the labels lie in one coset of $\alpha_\Gamma(\operatorname{Rad}J)$, a soluble subgroup of $\alpha_\Gamma\Gamma$. They also belong to $\Sigma^{e(.492)}$. Use \eqref{eq:33-coset} on each coset and sum.
\end{proof}

\begin{lemma}\label{lem:32-1-retention}
Take any nonempty $B'\subseteq Y$ and put $Z'=(B')^{-1}B'\cup Y_N$ and $H=\langle Z'\rangle$. Then
\[
 h(\alpha_H Z')\Ge h(\alpha_\Gamma B')-f/K^{.119}-O(E).
\]
\end{lemma}
\begin{proof}
Fix $b\in B'$. Left translation by $b^{-1}$ preserves the cardinality of the old label set, even if $b\notin H$. Apply \eqref{eq:34-coset} to $b^{-1}B'\subseteq H\cap Y^2$, then Corollary~\ref{cor:25-3-fibers} to $Z'\subseteq Y^2$ with this set itself as generators.
\end{proof}

\section{Conjugates of a high element}\label{sec:pp-32-2}
Suppose a high element has few distinct conjugates in the selected action. A short list of tests then gives a partition with few parts. The differences in each part centralize that element in the action on the perfect subgroup, so a large set of labels would give a high step.

\begin{lemma}\label{lem:32-2-high}
Suppose a passing trial has no high step. Use $\gamma=10^{-36}/4$ as in Definition~\ref{def:25-2-separated}. For a high $x\in Y^{L'}$ and $Y_N\subseteq A=A^{-1}\subseteq Y^{L'}$ let
\[
 m_H=\lceil10^6\gamma^{-2}K\rceil,\qquad
 b_x(A)=h\bigl(\alpha_\Gamma(x^{A^{m_H+1}})\bigr).
\]
Then
\begin{equation}\label{eq:34-high}
 \begin{aligned}
 h(q_{F_A}A)&\Le m_H b_x(A)+fK^{-20}+O(E),\\
 h(\alpha_\Gamma A)&\Le m_H b_x(A)+fK^{-20}+O(E)+f/K^{.119}.
 \end{aligned}
\end{equation}
In particular $b_x(A)=0$ when $\alpha_\Gamma A$ centralizes $\alpha_\Gamma(x)$.
\end{lemma}
\begin{proof}
The number $m_H$ equals $m_*$ in Section~\ref{def:25-6-tests}. Apply Lemma~\ref{lem:25-6-chain} to $\beta_\Gamma$ on $q_\Gamma(P_\Gamma)$. Take its fewer than $m_H$ conjugators $g_j\in A^{m_H}$. Partition $B'=A$ by the tuple
\[
 \bigl(\alpha_\Gamma(x^{y g_j})\bigr)_j
        \qquad(y\in A).
\]
There are at most $\exp(m_H b_x(A))$ parts. For two elements $y_1,y_2$ of a part, the label of $y_1^{-1}y_2$ commutes with the labels of all $x^{g_j}$. Restricting the selected action gives the same commutation in $\beta_\Gamma$. The chain lemma applies because the displacements of $x$ and of the differences are at most $2L'X^{25}$, below $DX^{-7\mathscr R}/20$ by Lemma~\ref{lem:25-1-size}. It gives commutation with $x^g$ for every $g\in F_A$ in this action.

Conjugating back, the entire difference table $Z'$ of Definition~\ref{def:32-1-tables} centralizes $x$ in the action $\beta_\Gamma$, since $Y_N$ is already in its kernel. Each commutator with a generator from $Z'$ has parent displacement below $X^{27}$. By Lemma~\ref{lem:25-5-kernel} it centralizes $P_\Gamma$. The subgroup $C_\Gamma(P_\Gamma)$ is normal, so $[x,H]\subseteq C_\Gamma(P_\Gamma)$ for $H=\langle Z'\rangle$.

Absence of a high step forces $h(\alpha_H Z')<fK^{-20}$. The first inequality follows from \eqref{eq:34-partition}. For the second apply \eqref{eq:34-coset} to $A$ in $F_A$, using $L'<e(.492)$.
\end{proof}

\section{Products of low labels}\label{sec:pp-32-3}
Compression bounds the number of low labels when no low step is available. We can then use the estimate for high elements to show that a product of two low labels remains low as long as the word lengths permit the conjugacy tests. This gives a stronger counting estimate on a shorter ball.

\begin{lemma}\label{lem:32-3-low}
In a passing trial with no step, put $\mathcal D=\{x\in\Sigma^{L'}:\ell(x)\Le\sigma\rho\}$. Then
\begin{enumerate}
\item $h(\mathcal D)=o(f)$.
\item If $x_1,x_2\in\mathcal D\cap\Sigma^{L'-2}$ and $x_1x_2\in\Sigma^{L'}$, then $x_1x_2\in\mathcal D$.
\item $h(\mathcal D\cap\Sigma^{e(.482)})\Le f/K^8$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Compression.} The table contains the identity. We have $f\to\infty$ and $E=o(fK^{-c})$ for every fixed $c$ by Definition~\ref{def:25-3-cost}. Also $U\Le T$, so $h(\Sigma^U)\Le2f$ by \eqref{eq:31-passing}. Apply Lemma~\ref{lem:27-1-low} to $\mathcal D$ and take one lift in $Y^{L'}$ of each member of the resulting set $\mathcal D'$. Call the set of lifts $B'$.

Use $A=Y\cup B'\cup(B')^{-1}$ and the one-part partition of $B'$. Then $F_A=\Gamma$ and $h(q_{F_A} B')=h(\mathcal D')$, since $\alpha_\Gamma$ factors through $q_\Gamma$ and we chose one lift per label. Write $Z'$ for the conjugated difference table including $Y_N$. Since $b_0 L'\Le\mathcal M$, the conjugators have labels in $\Sigma^{\mathcal M}$. Kernel letters have identity label and can be replaced by identity differences. Therefore products of $M$ members of $Z'$ have rank at most $\kappa\rho/8$ by the compression estimate, using $M(2+2b_0)L'<U$ to stay in the domain of the lifts.

With no low step, $h(\alpha_H Z')<fK^{-20}$. By \eqref{eq:34-partition},
\[
 h(\mathcal D)\Le h(\mathcal D')+o(f)
        \Le f K^{-20}+O(E)+o(f)=o(f).
\]
\Needspace{16\baselineskip}
\noindent\textup{(2)}\enspace \emph{Multiplication.} If $x_1x_2$ were high, choose a lift $x$ of this product in $Y^{L'}$. For $y\in\Sigma$ record $(x_1^y,x_2^y)$. Both entries are in $\mathcal D$ by conjugacy invariance and the length bound. Thus the record has log size $o(f)$. In a largest fiber $C$ we have $h(C)\Ge f-o(f)$. Every element of $C^{-1}C$ centralizes $x_1x_2$.

Lift the fiber to $Y$ once per label and take all left differences of the lifts together with $Y_N$ as $A$. This gives $b_x(A)=0$ and $h(\alpha_\Gamma A)\Ge h(C)$. The second inequality of \eqref{eq:34-high} bounds this log size by $o(f)$, a contradiction.

\noindent\textup{(3)}\enspace \emph{The shorter interval.} Form $B'$ by taking one lift in $Y^{e(.482)}$ per label in the assertion. Use the one-part construction of part~1 with this $B'$. In a product of at most $M$ conjugated differences all contributing labels from $B'$ and their inverses are low. Conjugation preserves rank, and each conjugated difference is low by part~2, since the two conjugated letters and their product have length at most $(2+2b_0)e(.482)$ in $\Sigma$. Each additional kernel letter has label one. All intermediate products have length at most
\[
 M(2+2b_0)e(.482)<L'-2.
\]
Iterating part~2 shows the rank is at most $\sigma\rho\Le\kappa\rho/8$ eventually. Thus absence of a low step and \eqref{eq:34-partition} now give the bound $fK^{-20}+O(E)\Le f/K^8$ directly, with no preliminary compression.
\end{proof}
\chapter{A test on one coordinate}\label{ch:coordinate}
We will show that every passing trial admits a step. Suppose no step is available. On a suitable interval of radii the selected labels can then be counted, up to small fibers, by the action on a single orbit. On a shorter interval, every element acting nontrivially on that orbit must be high. The bound on high conjugacy classes will now give both estimates excluded by Lemma~\ref{lem:31-1-obstruction}.

When $\log n\Le20a$ we use the action of $P$ on its single simple factor. In this case the support estimates of Chapter~\ref{sec:support} will give the same two centralizer bounds directly.

\section{Detecting high labels on one orbit}\label{sec:pp-33-1}
We first work in the kernel of the permutation of all maximal support classes. Its generators may be too long for the rank tests. Once we have chosen a coordinate we can instead conjugate by generators of the setwise stabilizer of its class. This keeps the tests in the kernel and costs only $O(K)$ letters per conjugation.

\begin{definition}\label{def:33-1-records}
Take a passing trial as in Definition~\ref{def:32-1-tables}. We call $\alpha_\Gamma$ the old action and its values the old labels. For the representative indices of all retained blocks, including any inactive ones, put
\[
 \begin{gathered}
  \Theta_i=\theta_i\pi:\Gamma^\circ\to L_i,\qquad
  \Theta=(\Theta_i)_i,\qquad \Lambda=\Theta(\Gamma^\circ),\\
  Y^\circ_s=\Gamma^\circ\cap Y^{\lfloor s\rfloor},\qquad
  \mathcal V_s=\Theta(Y^\circ_s),\qquad V'_{i,s}=\Theta_i(Y^\circ_s).
 \end{gathered}
\]
These are increasing balls in the corresponding groups. By Definition~\ref{def:25-8-position}, $Y_N\subseteq Y$. As $N\Le\operatorname{Rad}\Gamma$, each of its elements is in $\Gamma^\circ$ and is killed by both $\alpha_\Gamma$ and $\Theta$. By Lemma~\ref{lem:29-1-classes} we have $V'_{i,s}\subseteq\Omega_i^{\lfloor s\rfloor}$ and also $V'_{i,s}\subseteq\Omega_i$ for $s\Le e(.51)$. For every fixed $c>0$ we have $E=o(fK^{-c})$ by \eqref{eq:31-cost}.
\end{definition}

\begin{lemma}\label{lem:33-1-isolate}
Suppose there is no step. Some active $i$ and integers $z\Ge2$, $w=ze(.46)\Le e(.48)$ satisfy, for some $f_*\asymp f$,
\[
 h(V'_{i,s})\sim f_* \qquad(z\Le s\Le w).
\]
Every nonempty fiber $B'$ of $\Theta_i$ on $Y^\circ_{w/4}$ satisfies
\begin{equation}\label{eq:35-fiber}
 h(\alpha_\Gamma B')\Le f/K^8+O(E).
\end{equation}
\end{lemma}
\begin{proof}
\textup{(1)}\enspace \emph{Choice of radii.} By Lemma~\ref{lem:29-1-classes} there are $O(K)$ classes. Thus the index of $\Gamma^\circ$ in $\Gamma$ has log size $O(K\log(2K))$. Take a representative of each old label in $Y$ and retain a largest fiber of the class permutation. Left division by one member gives elements of $Y^\circ_2$ still distinct in their old labels. By Lemma~\ref{lem:29-3-record} each joint record costs at most $O(K^3)$ in old log size, and one old label costs at most $O(E)$ in joint log size. Thus by the first volume test in \eqref{eq:31-passing},
\[
 f-O(K^3)\Le h(\mathcal V_2)\Le h(\mathcal V_{e(.482)})\Le2f+O(E).
\]
Starting at 2, multiply by $e(.46)$ until the next endpoint would exceed $e(.48)$. The number of intervals tends to infinity, while the product of the ratios of successive log sizes is bounded. We can therefore choose an adjacent pair $z,w$ with $h(\mathcal V_w)\sim f_*=h(\mathcal V_z)$.

\noindent\textup{(2)}\enspace \emph{Centralizers outside the low labels.} Let $\mathcal N$ be the set of joint records of all low elements of $Y^\circ_w$. This set contains the identity and has log size at most $f/K^8+O(E)$ by Lemmas~\ref{lem:32-3-low} and~\ref{lem:29-3-record}. Take $y\in\mathcal V_{w/2}\setminus\mathcal N$ and lift it to $x\in Y^\circ_{w/2}$, necessarily high. Choose one lift $c\in Y^\circ_{2z}$ per member of $C_\Lambda(y)\cap\mathcal V_{2z}$. The conjugates $x^c$ have the same joint record and length at most $w/2+4z<w$. Thus their old labels have log size $O(K^3)$.

Take a largest fiber of these labels. For any two conjugators $c,c'$ in this fiber the old label of $(c')^{-1}c$ centralizes $\alpha_\Gamma(x)$. Take all such differences, of length at most $4z<L'$, and adjoin $Y_N$. On this symmetric table containing $1$, the second inequality of \eqref{eq:34-high} bounds the log size of the old labels by $fK^{-20}+O(E)+f/K^{.119}$, since the conjugacy record is constant. By Lemma~\ref{lem:29-3-record} the joint records of the differences therefore have log size $o(f)$. Left division by one fixed conjugator preserves distinct joint records in the fiber. Consequently
\[
 h(C_\Lambda(y)\cap\mathcal V_{2z})=o(f),
\]
uniformly in $y$.

\noindent\textup{(3)}\enspace \emph{A coordinate.} Use Lemma~\ref{lem:133-projection} at $t=z$, $s=w/2$, $v=w$. We have $s\Ge2t$, $v\Ge s+3t$ and $h(\mathcal N)\Le f_*/4$. It gives a coordinate $i$ whose kernel on $\mathcal V_{w/2}$ is contained in $\mathcal N$. A fiber of $\Theta_i$ on $Y^\circ_{w/4}$ has left differences with joint records in $\mathcal N$, so it has at most $|\mathcal N|$ joint records. By Lemma~\ref{lem:29-3-record} this proves the bound on old labels.

We also have $h(V'_{i,z})\Ge f_*-h(\mathcal N)$, so $h(\Omega_i)\Ge f/2$ and $i$ is active. The upper bound $h(V'_{i,w})\Le h(\mathcal V_w)$ and monotonicity give the uniform volume conclusion.
\end{proof}

\begin{lemma}\label{lem:33-1-detect}
Suppose there is no step. For $i,z,w$ as in Lemma~\ref{lem:33-1-isolate}, put $q=\lfloor w/100\rfloor$. Every $x\in Y^\circ_q$ with $\Theta_i(x)\ne1$ is high.
\end{lemma}
\begin{proof}
Let $H_i$ stabilize the support class $C_i$. By Lemma~\ref{lem:29-1-classes} its index is $O(K)$. Take a symmetric generating set $B_i$ of $H_i$ including $1$ in $Y^{O(K)}$. The right cosets have representatives shorter than the index. Inserting each corresponding representative and its inverse between consecutive letters of a word in $H_i$ gives such generators. Write $\Theta_i^+$ for the action of $H_i$ on all sources of $C_i$. On $\Gamma^\circ$ it restricts on the orbit $O_i$ to $\Theta_i$.

Fix $x$ as in the assertion. Take $m=\lceil10^4\gamma_+^{-2}\log(2d_+)\rceil=O(K)$ with the long model data in \eqref{eq:31-model}. On the candidate set $Y^\circ_{X^2}$ test commutation with $x^{B_i^j}$ for $0\Le j\Le m$ in the action $\Theta_i^+$. The test elements remain in $\Gamma^\circ$ by normality and have length at most $q+O(K^2)<X$. Every commutator used has length at most $2X^2+2X<Q^{.15}$. Thus by Lemma~\ref{lem:29-1-classes} it is trivial in $\Theta_i^+$ exactly when trivial in $\Theta_i$.

By Lemma~\ref{lem:73-short-chain} fewer than $m$ individual tests can cause strict drops in the common centralizer on this candidate set. Indeed in $L_i$ the candidate images lie in $\Omega_i^{\lfloor X^2\rfloor}$, the tests in $\Omega_i^X$, and $10(X+m X^2)<X^4$ is within the long model. Its multiplication error is less than $\gamma_+/100$. The commutation tests on candidates factor through their $\Theta_i$ images.

Apply Lemma~\ref{lem:7-3-orbit-tests} in $\Theta_i^+(H_i)$ to the images of $B_i$, $\{x\}$ and the candidate set, with $L=\lceil2X\rceil$. For $y\in Y^\circ_{2z}$ the conjugates by $B_i^L$ remain in $\Gamma^\circ$ and have length at most $2z+O(KX)<X^2$. The image group has log order at most $X$.

We obtain fewer than $m$ tests $x^{g_l}$, $g_l\in B_i^m$. If $y$ passes them in $\Theta_i^+$ then the normal closure of $\Theta_i^+(y)$ in $\Theta_i^+(H_i)$ centralizes $\Theta_i^+(x)$ by moving the conjugators across the commutator.

The group $\Theta_i^+(H_i)$ contains the direct product of the inner factors on $C_i$, since the socle lifts to $H_i$. This product has trivial centralizer in the action group, as conjugation of inner automorphisms recovers each source and isomorphism. A nontrivial normal subgroup therefore meets the product nontrivially by commutation, and the intersection is normal in the product, so contains a full simple factor. But $\Theta_i^+(x)$ acts nontrivially at every source by Lemma~\ref{lem:29-1-classes}. Hence $\Theta_i^+(y)=1$.

Choose one lift $c\in Y^\circ_z$ per element of $V'_{i,z}$. The records
\[
 \bigl(\Theta_i(x^{c g_l})\bigr)_l,
\]
distinguish the chosen lifts. Indeed equal records for $c,c'$ say that $(c')^{-1}c$ passes every retained test in $\Theta_i$, hence also in $\Theta_i^+$. The preceding implication gives $\Theta_i(c')=\Theta_i(c)$. Here the $g_l$ may lie outside $\Gamma^\circ$, while the full conjugates belong to it.

If $x$ were low, rank invariance would make all these conjugates low. Each has length at most $q+O(K^2)+2z<w$. Their joint records would lie in the exceptional set in the proof of Lemma~\ref{lem:33-1-isolate}. The log number of tuples would be at most $O(K)(f/K^8+O(E))=o(f)$, contradicting $h(V'_{i,z})\Ge f/2$.
\end{proof}

\begin{proposition}\label{prop:33-1-progress}
Every passing trial in the sense of Definition~\ref{def:32-1-tables} admits a step.
\end{proposition}
\begin{proof}
Suppose otherwise along a sequence of passing trials. Use $i,z,w$ from Lemma~\ref{lem:33-1-isolate} and $q$ from Lemma~\ref{lem:33-1-detect}. Put $q'=\lfloor q/K^{12}\rfloor$, so $ze(.4)\Le q'\Le e(.48)$. We show that $V'_s=V'_{i,s}$ satisfies both incompatible centralizer bounds in \eqref{eq:34-centralizers}.

Take $1\ne y\in V'_{q'}$ and put $C=C_{L_i}(y)\cap V'_{q'}$. Lift $y$ to $x\in Y^\circ_{q'}$ and lift each member of $C$ there. To the latter lifts add their inverses, $1$ and $Y_N$ to get $A=A^{-1}\subseteq Y^\circ_{q'}$. Kernel letters vanish under $\Theta_i$, so $\Theta_i(A)=C$.

Here $x$ is high by Lemma~\ref{lem:33-1-detect}. For the integer $m_H=O(K)$ in Lemma~\ref{lem:32-2-high}, every conjugate in $x^{A^{m_H+1}}$ maps to $y$ under $\Theta_i$ and has length at most $(2m_H+3)q'<w/4$. Hence the old labels of these conjugates have log size at most $f/K^8+O(E)$ by \eqref{eq:35-fiber}.

The map $\langle A\rangle\to\langle C\rangle$ takes the soluble radical into the soluble radical since it is onto. Thus the first inequality of \eqref{eq:34-high} gives
\[
 h(q_{\langle C\rangle} C)
 \Le h(q_{\langle A\rangle} A)
 \Le m_H(f/K^8+O(E))+f/K^{20}+O(E)=o(f/K^2).
\]
Also $A\subseteq Y^{L'}$ and each radical fiber has old labels contained in a soluble coset. By \eqref{eq:34-coset} and Lemma~\ref{lem:29-3-record},
\[
 h(C)\Le h(\alpha_\Gamma A)+O(E)
      \Le h(q_{\langle A\rangle} A)+ f/K^{.119}+O(E)
      < f/K^{.116}.
\]
Both bounds are uniform in $y$. All other hypotheses of Lemma~\ref{lem:31-1-obstruction} hold by Definition~\ref{def:33-1-records} and Lemma~\ref{lem:33-1-isolate}. This yields the contradiction.
\end{proof}

\Needspace{38\baselineskip}
\section{The case of small natural dimension}\label{sec:pp-33-2}
Suppose now that the natural dimension is small enough that the conjugations of Chapter~\ref{sec:support} can be performed within the current range of lengths. A centralizer of an element of large support can only have large simple sections of smaller natural dimension. Conversely, an element of small support would give too many short words in one of these centralizers.

\begin{proposition}\label{prop:33-2-small}
An extremal sequence with $k>K^{.524}$ must have $\log n>20a$ eventually.
\end{proposition}
\begin{proof}
Pass to a subsequence with $\log n\Le20a$. Use the original letters $Y=S$ and the identity action on $P$, with $N=1$ and $f=h$. This table passes by Lemma~\ref{lem:29-1-classes}. Indeed $S^r\subseteq V_r=B(r)$, and \eqref{eq:25-growth} gives $\log h(B(r))-k\Le L\log(r)/K$. At $r=T$ this is $O(K^{-.0006})$, and at $r=R^{A_0+2}$ it is $O(K^{.0204})=o(K^{.108})$. There is only one source, giving an active representative of a retained block. Its action is faithful, and we identify it with $P$.

\noindent\textup{(1)}\enspace \emph{Large support.} Put $s=e(.46)$ and $\delta=2^{-32}$. If $p(x)\Ge\delta n$, take any nonempty subset $C$ of $C_P(x)\cap S^{s^5}$ and put $H=\langle C\rangle$. The alphabet $C\cup C^{-1}\cup\{1\}$ lies in the parent ball $V_X$, since $s^5=X^{o(1)}$. Each large socle factor of $H$ modulo its radical has dimension at most $(1-\delta)n$ by Lemma~\ref{lem:121-central-dimension}. By Lemma~\ref{lem:25-1-comparison} any such factor meeting the relative density condition has diameter at most $D_1$. The large diameter alternative of Lemma~\ref{lem:25-3-record} is therefore impossible. This gives
\begin{equation}\label{eq:35-support}
 h(q_H C)=O(E)=o(h/K^2),\qquad
 h(C)\Le h(q_H C)+h/K^{.119}<h/K^{.116}.
\end{equation}
The second bound uses \eqref{eq:33-coset} on each radical fiber, since $s^5<e(.492)$. The error is bounded by Lemma~\ref{lem:29-1-cost}.

\noindent\textup{(2)}\enspace \emph{Amplifying a small support.} Suppose $S^{s^2}$ contains some $1\ne y$ with $p(y)\Le\delta n$. In the notation of Section~\ref{hyp:31-natural} the walk length is $t_0=40(2n^2+1)n^2$. We have $n(1+2t_0)<s$ because $\log n\Le20K^{.20}$. Apply Lemma~\ref{lem:31-amplify} with alphabet $S^{s^2}$ to obtain an $x\in S^{s^3}$ with
\[
 \delta n<p(x)\Le2\delta n.
\]
For $g\in S^{s^3}$ the commutator $[x,g]$ lies in $S^{4s^3}$ and has support at most $2p(x)<2^{-16}n$ by Definition~\ref{def:13-support}. Apply Proposition~\ref{prop:32-count} with the original alphabet $S$ and then use \eqref{eq:25-growth}. The resulting bound is
\[
 \begin{aligned}
    h(\{[x,g]:g\in S^{s^3}\})
       &\Le2+\tfrac34 h(S^{12s^3+6t_0})\\
       &\Le2+\tfrac34 h\exp(O(K^{-.0396}))
        =(\tfrac34+o(1))h.
 \end{aligned}
\]
A largest fiber has log size at least $h/5$ because $S^{s^3}$ contains $S$. Its left differences centralize $x$ and have length at most $2s^3\Le s^5$, contradicting \eqref{eq:35-support}.

\noindent\textup{(3)}\enspace \emph{Applying the two moments.} Every nonidentity element of $S^{s^2}$ has large support. Set $V'_b=S^{\lfloor b\rfloor}$, so $V'_b\subseteq\Omega_1^{\lfloor b\rfloor}$ by Definition~\ref{def:29-1-classes}. For $z=1$ and $q'=s$, $h(V'_b)\sim h$ uniformly for $1\Le b\Le e(.4)$, by the growth bound. Apply \eqref{eq:35-support} with $C=C_P(x)\cap V'_s$ for each $1\ne x\in V'_s$. This contradicts Lemma~\ref{lem:31-1-obstruction}.
\end{proof}
\chapter{The diameter bound}\label{ch:diameter}
Suppose that for arbitrarily large $Z$ some eligible pair satisfies $\log D_J>\Phi(T,h(J))$. Choose a maximizing pair $(P,S)$ as in Chapter~\ref{ch:comparison}. By \eqref{eq:30-start-volume} and Proposition~\ref{prop:33-2-small}, we may assume
\[
 k>K^{.524},\qquad \log n>20a.
\]
We will use the restrictions of Chapter~\ref{ch:coordinate} to pass through the rank levels of Chapter~\ref{ch:rank-levels}. At the last level a short commutator acts with small rank. Returning through the levels gives a nonidentity element of $P$ of smaller support than \eqref{eq:25-support} allows.

\section{Testing the volume before and after a restriction}\label{sec:pp-34-1}
There are two occasions on which we compare volumes. For a rank test we use the current table to obtain a restriction. After a reduction we need a sample for the next level. We then keep the probes fixed and compare the volumes on a larger interval.

\begin{definition}\label{def:34-1-tests}
Use the constants of Definition~\ref{def:29-1-passing}. Put $R_+=R^{A_0+2}$. In a position $(\Gamma,N)$ where the table at radius $r$ generates, set
\[
 f(w)=h(\alpha_\Gamma Y(w)),\qquad f=f(r).
\]
For an ordinary test set $\eta=1$. At a sampling test use $\Gamma=H,\ N=N_H,\ r=s r_H$ as in Definition~\ref{def:27-2-flat}, and set $\eta=3$. Compare
\begin{equation}\label{eq:36-tests}
 f(\eta Tr)\Le2f,\qquad
 f(\eta R_+ r)\Le f\exp(K^{.108}).
\end{equation}
If either comparison fails, multiply the radius by the corresponding factor, choosing one failure if both fail. In a sampling test multiply $s$ alone, keeping $r_H$ unchanged. Use the whole table at the enlarged radius. A failure of type one or two increases $\log f$ by at least $\log2$ or $K^{.108}$ respectively. This convention will be used only when $f>0$ and all radii fit in $[1,X^2]$.
\end{definition}

\begin{lemma}\label{lem:34-1-passing}
Suppose $\log n>20a$, $k>K^{.524}$, $1\Le r=X^{o(1)}$ and $f\Ge h e^{-4L_-}$. If both comparisons hold, the table $Y(\eta r)$ is a passing table, of log label size $f_*$ between $f$ and $2f$.
\end{lemma}
\begin{proof}
All the enlarged radii are $X^{o(1)}$. Quotient representatives have the stated bounds and radical images are injective on the quotient ball by Lemma~\ref{lem:25-8-representatives}. The table at $\eta r$ generates. Monotonicity and the first comparison give the bounds on $f_*$.

Apply \eqref{eq:26-volume} at the two larger radii and use \eqref{eq:36-tests} to get
\[
 \begin{aligned}
 h\bigl((\alpha_\Gamma Y(\eta r))^T\bigr)&\Le f(\eta Tr)\Le2f_*,\\
 h(B_N(\eta R_+r))&\Le f(\eta R_+r)+O(E)
                          \Le f_*\exp(K^{.108})+O(E).
 \end{aligned}
\]
Together with $f_*\Ge f$ this proves \eqref{eq:31-passing} for $r_N=\eta r$.
\end{proof}

\begin{lemma}\label{lem:34-1-restriction}
Use the hypotheses of Lemma~\ref{lem:34-1-passing} and an input at level $j<J_*$ with its history of charges. If both ordinary comparisons pass, one can take a step with subgroup $H$ and generators $Z'$. The position on $H$ at radius $r_H=2Ur$ has log label size at least $f K^{-20}$. Either the restriction carries a charge greater than $\sigma\rho_j$ at the same level, or we have a low step with a reduction and can start sampling.
\end{lemma}
\begin{proof}
Take the measured rank of Definition~\ref{def:26-6-test} based on the current history. It gives a trial by Lemma~\ref{lem:26-6-invariant} and Definition~\ref{def:26-7-trial}. The ordinary table is passing by Lemma~\ref{lem:34-1-passing}. Apply Proposition~\ref{prop:33-1-progress}, then Lemma~\ref{lem:26-7-reduce}. The step has $1\in Y_N\subseteq Z'\subseteq Y^U$ and $h(\alpha_H Z')\Ge f K^{-20}$. Form the new position using the old $N$ as its incoming soluble subgroup. By Lemma~\ref{lem:25-8-representatives} its table generates $H$ and covers $\alpha_H Z'$ at radius $2Ur$.

With a charge, keep the family restricted to the new group, as allowed by Definition~\ref{def:26-1-entry} and Lemma~\ref{lem:25-5-normal}. In the other case keep the low-step generators $Z'$ for the reduction, even after taking the new table. Their images have quotient displacement at most $r_H$.
\end{proof}

\begin{proposition}\label{prop:34-1-change}
After a reduction fix the generators $Z'$ and the probes. At a sampling radius $r=sr_H$ with integer $s\Ge s_0=\lceil Z^{1000(J_*+1)}\rceil$, write $b=f(r)$. Assume the hypotheses of Lemma~\ref{lem:34-1-passing} for this radius. If both sampling comparisons pass, there is an input at level $j+1$ on a subgroup $J\Le H$. The new generating set at radius $20sr_H$ has log label size at least $b/(4\lambda^2)$. The estimate \eqref{eq:28-transfer} holds for the return from $\widehat P_J$ to the family at the start of level $j$, under the hypotheses of Proposition~\ref{prop:27-5-passage}.
\end{proposition}
\begin{proof}
The first comparison gives flatness in \eqref{eq:28-flat}, since $b\Ge he^{-4L_-}>K^{1/2}$. The sampling probes in Lemma~\ref{lem:27-3-tested} use the original generators $Z'$. They remain fixed as $s$ increases. Use Proposition~\ref{prop:27-5-passage} with the whole sampling table $Y_*=Y_H(3sr_H)$, obtaining $\mathcal A\subseteq Y_*$ with distinct $\alpha_H$ labels of log size at least $b/(2\lambda^2)$. It supplies the next family on
\[
 J=\langle Z_{\mathrm{new}}\rangle,\qquad
 Z_{\mathrm{new}}=\mathcal A^{-1}\mathcal A\cup Y_{N_H},
\]
and the claimed reverse estimate.

By Lemma~\ref{lem:34-1-passing}, $Y_*$ passes with log label size $b\Le f_*\Le2b$. Apply Lemma~\ref{lem:32-1-retention} to $\mathcal A$ as a subset of $Y_*$. That lemma uses only the table. In Definition~\ref{def:26-7-trial} we may take the empty rank sum at level $j$. We obtain
\[
 h(\alpha_J Z_{\mathrm{new}})\Ge
  b/(2\lambda^2)-2b/K^{.119}-O(E)\Ge b/(4\lambda^2),
\]
by Definition~\ref{def:25-3-cost}. All new generators, including those of the kernel, lie in $Y_*^2$. Using $N_H$ as incoming subgroup, Lemma~\ref{lem:25-8-representatives} gives generation and label coverage already at radius $12sr_H$. Enlarging to $20sr_H$ preserves both properties. The rank bound holds throughout $J$ and survives the change of generators.
\end{proof}

\section{The iteration through the rank levels}\label{sec:pp-34-2}
It remains to check that we can always perform the tests at the required radii. We bound the log size of the current action from above, by displacement in $P$, and from below, by counting changes to the table. The resulting bounds on the numbers of failed tests apply to every initial segment of the iteration.

\begin{definition}\label{def:34-2-procedure}
Assume $\log n>20a$ and $k>K^{.524}$. Start at $\Gamma=P$, $N=1$ and radius $2$ with the natural module and weight one as in Definition~\ref{def:26-1-entry}. Stop upon reaching level $J_*$. At any earlier level use the following rules.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=4pt]
\item At an ordinary position, make the comparisons \eqref{eq:36-tests} with $\eta=1$. On failure increase the radius there. On success take the restriction in Lemma~\ref{lem:34-1-restriction}, using the current deterministic test. If charged, add the witness to the history, restrict the family and continue at radius $r_H$ in $H$.
\item On a reduction, keep $Z'$, the test and its probes fixed. Go directly to sampling at $s=s_0$ and radius $sr_H$, using $\eta=3$ in \eqref{eq:36-tests}. On failure use the indicated larger $s$ for the same kernel. On success use Proposition~\ref{prop:34-1-change}. Start the next level at radius $20sr_H$ with its new family and empty history.
\end{itemize}
At any stage $f_{\mathrm{cur}}$ denotes the log label size of the standard table at the current radius, so it equals $b$ during sampling. For $i=1,2$ let $g_i$ count the radius increases made in response to comparison $i$, including ordinary and sampling tests. When both comparisons fail, count only the comparison chosen for the update.
\end{definition}

\begin{lemma}\label{lem:34-2-prefix}
After any finite sequence of these operations for which the local estimates have applied,
\begin{equation}\label{eq:36-log-volume}
 k+g_1\log 2+g_2 K^{.108}-O_t(K^{.5001004}\log K)
                       \Le\log f_{\mathrm{cur}}\Le k+25L.
\end{equation}
Including all comparisons and the next possible update, the logarithm of the largest required quotient radius is
\begin{equation}\label{eq:36-radii}
 O_t\bigl(\log Z+K^{.9994}+K^{.9124}\bigr)=o(K/\sqrt\ell).
\end{equation}
\end{lemma}
\begin{proof}
The initial table contains $S$ by Lemma~\ref{lem:25-8-representatives}, so $f_{\mathrm{cur}}\Ge h$ there. At any subsequent position the actual table lies in $V_{X^{25}}$, whence $f_{\mathrm{cur}}\Le H(X^{25})\Le h e^{25L}$ by \eqref{eq:25-growth}.

Each charged restriction has a witness as in Definition~\ref{def:26-4-history}, with measured rank above $\sigma\rho_j$. Enlarging the radius leaves the parent subgroup and both algebras unchanged. Thus \eqref{eq:27-charges} bounds the number of charged restrictions at a level by $O_t(K^{.5001004})$, uniformly for all prefixes. There are at most $J_*$ further restrictions giving reductions, and at most $J_*$ changes of level.

Every restriction loses at most $20\log K$ from the log of the volume parameter by Lemma~\ref{lem:34-1-restriction}. Starting the sample at $s_0$ can only increase that parameter. A successful sample costs at most an additional $\log(4\lambda^2)$ by Proposition~\ref{prop:34-1-change}. Summing these losses and the gains from failed comparisons proves \eqref{eq:36-log-volume}. In particular,
\[
 \log f_{\mathrm{cur}}\Ge k-o(L_-),\qquad
 g_1\log2+g_2K^{.108}\Le26L,
\]
for sufficiently large $Z$, since $.5001004<.50025<.5004$.

The radii increase by at most $3T$ and $3R_+$ on failures, by $2U$ per restriction, and by $s_0$ and $20$ at entry to and exit from sampling. Include one extra factor of every kind for the next operation. Since $J_*$ is fixed, $\log s_0=O_t(\log Z)$ and $\log(2U)=O(K^{.499})$, the logarithm in question is bounded by a constant times
\[
 \log Z+(1+L+K^{.5001004})K^{.499}
                 +(1+L K^{-.108})K^{.52}.
\]
The two sums of exponents are bounded by $.5004+.499=.9994$ and $.5004-.108+.52=.9124$. This proves \eqref{eq:36-radii} by \eqref{eq:25-weight-size}.
\end{proof}

\begin{proposition}\label{prop:34-2-forward}
On the extremal sequence the iteration reaches an input at level $J_*$. There and at the start of each earlier level the generating set is a standard table of radius $X^{o(1)}$, and its log label size is at least $h e^{-4L_-}$. Every change of level comes with the return assertion of Proposition~\ref{prop:34-1-change}.
\end{proposition}
\begin{proof}
The initial bounds follow from \eqref{eq:30-start-volume} and Proposition~\ref{prop:33-2-small}. $P$ acts faithfully by conjugation. Thus $Y(2)$ generates and has log label size at least $h$. The natural family is an input by Definition~\ref{def:26-1-entry}.

For any completed prefix, \eqref{eq:36-log-volume} gives $f_{\mathrm{cur}}\Ge h e^{-o(L_-)}$ and \eqref{eq:36-radii} puts all radii needed for the next step in $[1,X^{o(1)}]$. Enlarging a table preserves generation. On restriction or change the new table generates by Lemma~\ref{lem:25-8-representatives}, using the generators constructed before applying the volume bounds at the new position. Thus the next tests and the indicated operation on success are justified, including the lower bound for the next log label size by the same prefix estimate. In particular the sample and its parent table satisfy the hypotheses of Proposition~\ref{prop:34-1-change} whenever that operation is used.

These estimates apply uniformly to the iteration. Otherwise take the first invalid operation for each member of a subsequence. The bounds of Lemma~\ref{lem:34-2-prefix} on the preceding prefixes put those operations within the asymptotic hypotheses of the local results, a contradiction. For each sufficiently large $Z$ the prefix estimates bound the number of failures of each kind and the number of charges. There is at most one reduction at each of the $J_*$ nonterminal levels. Thus every nonterminal position has a successor and the iteration terminates.
\end{proof}

\section{Returning an element to the natural module}\label{sec:pp-34-3}
At the last level we take a commutator with one of the generators in the final table. Its rank is controlled by the bound on the whole group in \eqref{eq:rank-input}. To return this element to $P$ we use the same displacement $\ell_P$ at every level. This avoids a change of word metric each time the subgroup changes.

\begin{lemma}\label{lem:34-3-last}
At the final input $(\Gamma,Y,\mathscr E)$ of Proposition~\ref{prop:34-2-forward} there is a $\widehat z\in\widehat P_\Gamma$ with
\[
 q_\Gamma(z)\ne1,\qquad
 1+\lambda_{\mathrm{ret}}(\widehat z)\Le D_1 X^{C_0+61},
 \qquad r_{\mathscr E}(\widehat z)\Le\rho_{J_*}.
\]
\end{lemma}
\begin{proof}
Corollary~\ref{cor:25-5-terminal} gives $x\in P_\Gamma$ with $q_\Gamma(x)\ne1$ and $|x|_Y\Le D_1 X^{C_0+60}$. Its image cannot commute with every generator modulo the radical, since $q_\Gamma(P_\Gamma)$ is centerless by Lemma~\ref{lem:25-5-normal}. Take $y\in Y$ with $q_\Gamma([x,y])\ne1$. Lift $x$ to $\widehat P_\Gamma$ and $y$ to $\widehat\Gamma$. Then $\widehat z=[\widehat x,\widehat y]\in\widehat P_\Gamma$ by normality. Each letter of $Y$ has displacement at most $X^{25}$ and thus normalized length at most one by Definition~\ref{def:25-7-length}. This gives the length estimate.

For either side of a space $E$, equivariance in Definition~\ref{def:26-1-family} gives
\[
 \operatorname{rank}(\theta_s(\widehat z)-I)
  =\operatorname{rank}\bigl(\theta_s(\widehat x)-T_y\theta_s(\widehat x)\bigr)
  \Le s_{A_s}(y).
\]
The equality follows by right multiplication by the invertible $T_y\theta_s(\widehat x)$. Use $R_E(\widehat z)=\theta_1(\widehat z)\theta_2(\widehat z)$, subadditivity of rank distance and \eqref{eq:rank-input} at $J_*$.
\end{proof}

\begin{proposition}\label{prop:34-3-impossible}
For every sufficiently large $Z$, every eligible pair $(T,J)$ of Definition~\ref{def:25-1-weight} satisfies $\log D_J\Le\Phi(T,h(J))$.
\end{proposition}
\begin{proof}
Suppose the bound fails for arbitrarily large $Z$, and choose the maximizing pairs of Section~\ref{hyp:25-1-extremal}. Start with Lemma~\ref{lem:34-3-last} and reverse the changes of Proposition~\ref{prop:34-2-forward}. Write $\Gamma_j,\mathscr E_j$ for the group and family at the start of level $j$. At each change the new group is $\Gamma_{j+1}$ and the group after reduction is some $H\Le\Gamma_j$.

Each application of \eqref{eq:28-transfer} multiplies one plus the normalized length by at most $X^{30000}$. Including all $J_*$ uses, the displacement of each projected element is therefore at most
\[
 D_1 X^{F+2C_0+61+30000J_*}\Le DX^{-9\mathscr R},
\]
by \eqref{eq:25-loss} and $\ell_P(x)=X^{F+C_0}\lambda_{\mathrm{ret}}(\widehat x)$. This gives the required bound $DX^{-8\mathscr R}$ inductively before each use.

Given $\widehat x_{j+1}\in\widehat P_{\Gamma_{j+1}}$ with nontrivial radical image, Proposition~\ref{prop:27-5-passage} returns $\widehat x_j\in\widehat P_H$ with $q_H(x_j)\ne1$. By Lemma~\ref{lem:25-5-normal} this puts $\widehat x_j$ in $\widehat P_{\Gamma_j}$ with $q_{\Gamma_j}(x_j)\ne1$. The return estimate is already for $\mathscr E_j$. Thus $r_j=r_{\mathscr E_j}(\widehat x_j)$ satisfies $r_j\ll r_{j+1}+nK^{-10}$, even when there were several charges within level $j$. As $J_*$ is fixed,
\[
 r_0\ll_t \rho_{J_*}+nK^{-10}
    \ll_t nK^{-2.4}=o(n K^{-1.01}).
\]
The first family is the natural module of the cover with weight one. Consequently the nonidentity element $x_0\in P$ has projective support at most $r_0$, by using the scalar $1$ in the minimization. Since $x_0\in V_{DX^{-7\mathscr R}}$, this contradicts \eqref{eq:25-support}.
\end{proof}

\Needspace{26\baselineskip}
\section{The diameter in terms of the group order}\label{sec:pp-34-4}
If $v=L=\sqrt K$, the bounds $Kv\ell$ and $K^2/L$ for the two terms in \eqref{eq:25-weight-size} would exceed $B_0^{3/2}$ by factors asymptotic to $\ell^{5/2}$ and $\ell^{3/2}$, respectively. Decreasing $v$ reduces the dimension term in \eqref{eq:25-weight} but increases the bound on the number of charged restrictions. Increasing $L$ reduces the other term but permits more failed volume tests. For the first test a failure can multiply the radius by $3T$. The choices in \eqref{eq:25-scale} and \eqref{eq:iteration-scales} give
\[
 \frac{K\log K}{v\sigma}=o(L_-),\qquad
 L\log(3T)=o(K/\sqrt\ell).
\]
In Lemma~\ref{lem:34-2-prefix} the first estimate controls the total loss in $\log f_{\mathrm{cur}}$ from charged restrictions. The second bounds the total increase in the logarithm of the radius from failures of the first test. With these choices the powers of $K$ in both bounds for $\Phi$ are strictly below $3/2$.

\phantomsection\label{proof:uniform}
\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Let $X=\lceil\log |G|\rceil$. Adjoin the identity and inverses to $S$ without changing the diameter. Apply Definition~\ref{def:25-1-scales} with $Z=X$, so the internal parameter and its logarithm are
\[
 \begin{gathered}
 B_0=\log X,\qquad \ell=1+\log(1+B_0),\\
 X_{\mathrm{int}}=\lceil\exp(B_0\ell)\rceil,\qquad K=\log X_{\mathrm{int}}.
 \end{gathered}
\]
If $G$ is small at $X_{\mathrm{int}}$, Lemma~\ref{lem:61-small} applied to a single factor gives $\log\Delta(G,S)\ll K$. For alternating groups the polynomial estimate of Proposition~\ref{prop:alternating} also gives this directly.

Otherwise $(G,S)$ is eligible for the bound $Z=X$. For sufficiently large $X$, Proposition~\ref{prop:34-3-impossible} gives $\log D_S\Le\Phi(G,h(S))$. By \eqref{eq:diameter-comparison} and \eqref{eq:25-weight-size},
\[
 \begin{aligned}
 \log\Delta(G,S)&\Le\log(200 X_{\mathrm{int}})+\Phi(G,h(S))\\
                &\ll K+Kv\ell+K^2/L\\
                &= K+K^{1.4999}\ell+K^{1.4996}\\
                &\ll B_0^{3/2}.
 \end{aligned}
\]
Here $K=B_0\ell+o(1)$ and $\ell=O(\log B_0)$ as $X\to\infty$. In the small case $K\ll B_0\ell\ll B_0^{3/2}$ as well. All constants are absolute. Increasing $C$ to include the finitely many smaller orders proves \eqref{eq:target}. Exponentiating and using $(\log X)^{3/2}=(\log X)(\log X)^{1/2}$ gives the first form, and taking logarithms gives the converse.
\end{proof}

  \clearpage
  \appendix
  \addtocontents{toc}{\protect\NextContentsPage}
  \phantomsection
  \addcontentsline{toc}{part}{Appendices and end matter}
\chapter{The exponent and the length estimates}\label{app:exponent}
We collect the numerical comparisons behind Theorem~\ref{thm:uniform}. There are two separate iterations. The first finds many elements in a ball of polynomial radius. The second uses this initial volume to restrict the group and decrease a rank bound. Only the second iteration returns an element to the original group.

\section{The group order and the scale of the models}\label{sec:two-scales}
Write $Z$ for the log order bound and $X$ for the internal parameter in \eqref{eq:25-scale}. Then
\[
 B_0=\log Z,\qquad \ell=1+\log(1+B_0),\qquad
 B_0\ell\Le K=\log X\Le B_0\ell+\exp(-B_0\ell).
\]
This choice allows a fixed power of $Z$ to enter a word length without affecting the estimates at scale $X$. In fact, for any fixed $c>0$,
\[
 \frac{\log Z^c}{K/\sqrt\ell}\Le\frac c{\sqrt\ell}\longrightarrow0.
\]
In particular the multiplier $s_0$ in \eqref{eq:28-flat} adds only $o(K/\sqrt\ell)$ to the logarithm of the quotient radius, even with the factor $1000(J_*+1)$ in its exponent.

There are two terms in the logarithm of the weight in \eqref{eq:25-weight}. For $b=\log|T|\Le Z$ we have $1+\log(1+\log n_T)\Le\ell$ eventually and $1\Le s\Le b$, so $\log(b/s)\Le B_0\Le K$. The respective bounds, apart from absolute factors, are $Kv\ell$ and $K^2/L$. More explicitly,
\[
 \frac{Kv\ell}{B_0^{3/2}}\ll
   \frac{\ell^{2.4999}}{B_0^{.0001}},
 \qquad
 \frac{K^2/L}{B_0^{3/2}}\ll
   \frac{\ell^{1.4996}}{B_0^{.0004}}.
\]
Both tend to zero. The constants defining the weight and the number of rank levels are fixed before $Z$ tends to infinity. For \eqref{eq:target} take $Z=\lceil\log |G|\rceil$, so that $B_0=\log Z$ is the logarithm in that bound. The term $\log(200X)$ contributed by \eqref{eq:diameter-comparison}, with $X$ still the internal parameter, is $O(K)=o(B_0^{3/2})$.

The initial volume estimate in Chapter~\ref{ch:growth} uses the two tests \eqref{eq:29-tests}, with the parameters local to that chapter. Under \eqref{eq:29-failure} each transfer loses at most $3\log K$ in $\log f$, where $f=h(\alpha_H Y)$. There are $O(K^{.525})$ transfers, and each failure gains at least $\log2$ or $K^{.085}$. Before the first possible exit from the permitted radii, the contributions to the logarithm of the $S$-length bound on the current generators, including one more step, are bounded as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
\textbf{Operation} & \textbf{Count} & \textbf{Log multiplier} & \textbf{Total}\\
\midrule
Transfer & $O(K^{.525})$ & $O(K^{.24})$ & $O(K^{.765})$\\
Failure of test 1 & $O(K^{.525}\log K)$ & $O(K^{.474})$ & $O(K^{.999}\log K)$\\
Failure of test 2 & $O(K^{.440}\log K)$ & $O(K^{.53})$ & $O(K^{.970}\log K)$\\
\bottomrule
\end{tabular}
\end{center}
Their sum is $o(K)$. This is why the process in Proposition~\ref{prop:28-9-initial} cannot leave the range where the count of transfers applies. At the extremal pair the conclusion gives $K^{.525}\Le k+CL$ for a fixed $C$. As $.5004<.524<.525$, this yields \eqref{eq:30-start-volume}.

\section{Forward lengths and the support contradiction}\label{sec:reverse-cost}
We now use the parameters of the rank iteration. The number of charged restrictions at a level is bounded in \eqref{eq:27-charges} by a constant times $u/\sigma$. Since $\log n\Le B_0$, the dependence on the exponents is
\[
 \frac{u}{\sigma}
    =\bigl(K^{.20}+K^{-.4999}\log n\bigr)K^{.4t}
    \ll K^{.5001004},\qquad t=10^{-6}.
\]
Multiplication by the fixed number $J_*=\lceil24/t\rceil$ of nonterminal levels and by the loss $20\log K$ per restriction still gives $o(L_-)$, since $.5001004<.50025$. The loss at the change of level is at most $\log(4\lambda^2)$, where $\lambda=\log K$. The upper bound on $\log f_{\mathrm{cur}}$ in \eqref{eq:36-log-volume} now allows at most $26L$ in total gains.

The two failures in \eqref{eq:36-tests} have different costs. For the longer interval we use the larger increase of $\log f_{\mathrm{cur}}$. With the notation of \eqref{eq:iteration-scales} and Definition~\ref{def:34-1-tests} we obtain the following bounds, including one possible additional operation.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
\textbf{Operation} & \textbf{Count} & \textbf{Radius factor} & \textbf{Total log cost}\\
\midrule
Restriction & $O_t(K^{.5001004})$ & $2U$ & $O_t(K^{.9901004})$\\
Failure of test 1 & $O(K^{.5004})$ & $\Le3T$ & $O(K^{.9994})$\\
Failure of test 2 & $O(K^{.5004-.108})$ & $\Le3R_+$ & $O(K^{.9124})$\\
Sampling entry and exit & $O_t(1)$ & $20s_0$ & $O_t(\log Z)$\\
\bottomrule
\end{tabular}
\end{center}
For each fixed $d<1$ we have $K^d=o(K/\sqrt\ell)$. This gives \eqref{eq:36-radii} and in particular keeps the radii below $X^2$.

In reverse order we apply \eqref{eq:28-transfer} exactly once per change of level. The charges within a level cost no extra factors in this return. Lemma~\ref{lem:34-3-last} starts with $1+\lambda_{\mathrm{ret}}\Le D_1X^{C_0+61}$. Each return costs a factor $X^{30000}$, and conversion to displacement costs $X^{F+C_0}$ by Definition~\ref{def:25-7-length}. By \eqref{eq:25-loss} and \eqref{eq:25-extremal} we have
\[
 F+2C_0+61+30000J_*<\mathscr R,\qquad D_1=DX^{-10\mathscr R}.
\]
Consequently the displacement stays below $DX^{-9\mathscr R}$. The rank recurrence has an absolute multiplicative constant and an additive term $O(nK^{-10})$ at each change. Its initial value on the last level is at most
\[
 \rho_{J_*}=nK^{-.1tJ_*}\Le nK^{-2.4}.
\]
After $J_*$ changes the bound is $O_t(nK^{-2.4})$, which is $o(nK^{-1.01})$ as required for the contradiction with \eqref{eq:25-support}.
\space
\chapter{External results used in the proof}\label{app:inputs}
We describe where the classification and the quantitative results on finite groups enter the proof. The two diameter estimates for alternating groups and for general simple groups have different uses. Only the first needs to be polynomial in the degree.

\section{Diameter and permutation degree}\label{sec:diameter-inputs}
Proposition~\ref{prop:alternating} is the bound of Thomas and Eberhard \citep{ThomasEberhard}. In Lemma~\ref{lem:61-small} the alternating degree is $O(X)$, and the minimum faithful permutation degree of $A_j$ is $j$ for $j\Ge5$. In that lemma we apply the proposition first to an alternating factor and then to the alternating composition factors of a transitive group. It applies again to alternating socle factors in Lemma~\ref{lem:25-9-permutation}.

For a general nonabelian simple group $T$ we use the diameter estimate of Eberhard \citep{Eberhard} in Lemma~\ref{lem:6-1-power}. The exponent $1578000/4578000$ in that version is less than $.35$. The weaker exponent $.35$ suffices in two ranges. If $\log|T|\ll(\log X)^2$, then $\log\Delta(T)\ll(\log X)^{.70}$. In Lemma~\ref{lem:28-7-tiny} we instead have $\log|T|\Le K^{1.2}$ and obtain $\log\Delta(T)\ll K^{.42}$. The comparison with the earlier growth estimate \citep{EberhardGrowth} in Chapter~\ref{sec:introduction} is for context.

For direct products we use Dona's diameter estimate in the form given by Eberhard, Maini, Sabatini and Tracey \citep[Theorem~5.5]{EMST}. In Lemma~\ref{lem:63-isolate} we also use the length bound for a nontrivial conjugacy class quoted in their proof. For transitive permutation groups we use their Corollary~1.5. For a nonalternating simple factor $T$ of least faithful permutation degree $\mu(T)$, we use the degree estimate of Landazuri and Seitz as recorded by Nikolov and Pyber \citep[p.~1064]{NikolovPyber}. Combining Lemmas~\ref{lem:13-degree} and~\ref{lem:6-1-power} gives
\[
 \log|T|\ll(\log\mu(T))^2,\qquad
 \log\Delta(T)\ll(\log\mu(T))^{.70}.
\]
This bounds the ratio of $\log\Delta(T)$ to $\log\mu(T)$ in the transitive group estimate.

\section{Classical groups and their sections}\label{sec:classical-inputs}
By the classification \citep{Wilson}, a small simple factor in Definition~\ref{def:61-large} above the order threshold is alternating, of bounded Lie rank or in a finite list. In bounded rank use Pyber and Szab\'o \citep[Theorem~2]{PyberSzabo}. We use the natural covers, orders and matrix realizations of simple groups of Lie type \citep[Chapters 3 and 4]{Wilson}.

The fixed point ratio estimate of Burness \citep[Corollary~2.4]{Burness} gives simultaneous conjugations in Lemma~\ref{lem:13-simultaneous}. In Lemma~\ref{lem:121-projective-degree}, after determining the characteristic, we use Steinberg's tensor product and restriction theorems and L\"ubeck's list of small restricted modules \citep[Theorems 2.2, 2.3 and 5.1]{Luebeck}. This controls the natural dimension of large simple sections in Lemmas~\ref{lem:121-central-dimension} and~\ref{lem:12-1-section}.

For soluble kernels we use Glasby's bound on derived length as quoted in \citep[p.~9]{EMST}. For the layers above such kernels we use the commutator bounds for simple and quasisimple groups and the derived length of outer automorphism groups \citep[Propositions 1.18, 1.19 and 1.21]{NikolovSegal}. The latter bound removes outer actions in Lemma~\ref{lem:63-base}. Kohl's bound on their orders \citep[Theorem~1]{Kohl} controls the cost of recording them, for instance in Lemma~\ref{lem:25-3-record}. The permutation group estimate of Guralnick, Mar\'oti and Pyber \citep[Theorem~5.1]{GuralnickMarotiPyber} enters the count of visible small factors in Lemma~\ref{lem:84-visible-size}.

\clearpage
\phantomsection
\addcontentsline{toc}{part}{Formal verification}
\chapter*{Formal verification}\label{verification}
\markboth{Formal verification}{}

Two formal results concern the estimates in this paper. The first is the polynomial diameter theorem for alternating groups \citep{ThomasEberhard}. Its bound $C_0 n^{18}$ for words in generators and their inverses gives Proposition~\ref{prop:alternating} on increasing the exponent, as in Section~\ref{sec:61}.

The second is a diameter bound for all nonabelian finite simple groups in the accompanying Lean 4.36.0 development. The statement takes the classification of finite simple groups as an explicit argument. This is its only external mathematical hypothesis. The development uses the formalized alternating group bound.

For one constant $C>0$, for every nonabelian finite simple group $G$ and every generating set $S$, the formal diameter bound is
\[
  \Delta(G,S)\Le\exp\big(C(\log X)^2\big),\qquad X=\lceil\log|G|\rceil.
\]
The declaration \texttt{BabaiDiameter.diameter} gives this estimate. The declaration \texttt{BabaiDiameter.words} supplies a word of at most this length for every element of $G$. Adjoining the identity or closing the generating set under inverses leaves the undirected word distance unchanged.

Theorem~\ref{thm:uniform} decreases the exponent on $\log X$ from $2$ to $3/2$. Its proof in this paper uses the classification as a theorem. The stronger estimate \eqref{eq:target} has not been formalized in the accompanying development.
\clearpage
\phantomsection
\addcontentsline{toc}{part}{References}
\begingroup
\small
\urlstyle{rm}
\setlength{\bibsep}{5pt plus 1pt minus 1pt}

\endgroup
% The entries are keyed to the statements and constructions, never to page numbers.
\newcommand{\IndexHeading}[2]{%
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{#1}%
  \chapter*{#1}\label{#2}%
  \markboth{#1}{}}
\newcommand{\IndexBlock}[1]{%
  \multicolumn{3}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Notation}[3]{\(#1\) & #2 & \pageref{#3}\tabularnewline}
\newenvironment{NotationList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.34}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{112pt}>{\raggedright\arraybackslash}p{305pt}r@{}}
    \toprule
    \textbf{Notation}&\textbf{Meaning in this setting}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\EstimateBlock}[1]{%
  \multicolumn{4}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Estimate}[4]{%
  \hyperref[#4]{#1} & #2 & #3 & \pageref{#4}\tabularnewline}
\newenvironment{EstimateList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.3}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{103pt}>{\raggedright\arraybackslash}p{133pt}>{\raggedright\arraybackslash}p{172pt}r@{}}
    \toprule
    \textbf{Estimate}&\textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\SubjectLetter}[1]{%
  \par\addvspace{.65\baselineskip}%
  \noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\SubjectEntry}[2]{%
  \par\noindent\hangindent=1.3em\hangafter=1\relax
  #1\nobreak\hspace{.45em}\dotfill\hspace{.45em}\mbox{#2}\par}
\newcommand{\Topic}[2]{\SubjectEntry{#1}{\pageref{#2}}}
% Adjacent anchors can move onto the same page when a proof is shortened.
\newcommand{\NextSubjectPage}[2]{%
  \ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax\else, \pageref{#2}\fi}
\newcommand{\TopicPair}[3]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}}}
\newcommand{\TopicTriple}[4]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}\NextSubjectPage{#3}{#4}}}
\IndexHeading{Index of notation}{index:notation}
\begin{NotationList}
\IndexBlock{Word length, displacement and local models}
\Notation{x^g,\ [x,y]}{$gxg^{-1}$ and $xyx^{-1}y^{-1}$}{sec:11}
\Notation{|g|_S,\ B_s(G,S)}{Word length and the ball of radius $s$}{def:11-diameter}
\Notation{\Delta(G,S),\ \Delta(G)}{Undirected diameter and its maximum over generating sets}{def:11-diameter}
\Notation{h(A),\ X}{Log size of a nonempty set and a bound on log order}{def:11-scale}
\Notation{V_s,\ C_G(x)}{Increasing balls and the centralizer of $x$}{def:11-balls}
\Notation{\norm{\cdot},\ \norm{\cdot}_2}{Operator and unnormalized Hilbert--Schmidt norms}{def:11-norms}
\Notation{\pi,\ d}{Local unitary model and its dimension}{def:11-model}
\Notation{f_\rho(x),\ T(C)}{Trace against a state and minimum over states of the largest absolute coefficient on $C$ away from $1$}{def:11-coefficient}
\Notation{\ell(g)}{Displacement of a vector under an orthogonal action}{def:12-displacement}
\Notation{D_0(S)}{Reciprocal of the least maximal displacement of a unit vector orthogonal to the constants}{def:12-inverse-gap}
\Notation{p(x)}{Projective support of an element of a classical group}{def:13-support}
\Notation{\mathcal A_0,\ \mathcal A}{Initial alphabet and current alphabet}{def:21-alphabet}
\Notation{\sigma,\ \nu_a}{One step of the walk and the law at a geometric time}{eq:3-geometric}
\IndexBlock{Socles, ranks and coefficients}
\Notation{\chi_E(u,v)}{Phase on a block associated to a central commutator}{def:42-phase}
\Notation{N(a,a'),\ \mathcal X}{Kernel on pairs of letters and set of differences it retains}{eq:6-kernel}
\Notation{C_{\mathrm{soc}}}{Parameter in the diameter bounds for products and transitive groups}{lem:61-small}
\Notation{\mathcal A_i,\ S_i,\ h_i}{Short words acting by inner automorphisms on factor $i$, their image there and its log size}{def:63-coordinates}
\Notation{\mathsf H,\ \mathsf I}{Entropy and mutual information}{def:20-1-information}
\Notation{\mathsf I(U;O\mid Z)}{Conditional mutual information}{def:93-information}
\Notation{\delta(A,B)}{Distance between two subspaces}{def:101-distance}
\Notation{D_g,\ e}{Matrices on a word ball and an upper bound on rank error}{def:102-rank-model}
\Notation{\norm{\cdot}_{\mathrm{av}}}{Normalized Hilbert--Schmidt norm}{eq:13-error}
\Notation{\beta(v)}{Density of $vv^*$ relative to the normalized identity}{eq:13-coeff}
\pagebreak
\IndexBlock{Short products and measurements}
\Notation{\mathbb T,\ \widehat M}{Circle group and characters of an abelian group}{def:17-2-small-characters}
\Notation{\gamma_i}{Lower central series of a finite $p$-group}{def:15-4-series}
\Notation{\widehat H,\ \Theta}{Group of pairs and group generated by the permutations}{def:21-3-graph}
\Notation{W,\ \mathcal L_j,\ Z_*}{Scales for the restriction of a commuting set}{eq:18-scales}
\Notation{\mathscr H}{Matrix space $H\otimes\bar H$ for the measurement}{def:22-11-geometry}
\Notation{R,\ Q,\ E_h,\ F}{Spectral projection, partial trace and complementary projections}{eq:measurement-cuts}
\Notation{B,\ U_{\mathrm{test}}}{Retained commuting set and associated tests}{def:22-20-output}
\Notation{R_b,\ \tau}{Cutoff for the size of a block and precision of the phases}{def:23-1-scales}
\Notation{\mathscr P(M)}{Block diagonal part of a matrix}{lem:23-1-partition}
\IndexBlock{The extremal pair}
\Notation{Z,\ B_0,\ \ell}{Order bound in logarithms, $B_0=\log Z$ and $\ell=1+\log(1+B_0)$}{eq:25-scale}
\Notation{X,\ K,\ \lambda}{Enlarged parameter, its logarithm and $\log K$}{eq:25-scale}
\Notation{v,\ a,\ L_-,\ L}{Powers of $K$ for dimension and volume comparisons}{def:25-1-scales}
\Notation{e(c)}{Rounded exponential $\lceil\exp(K^c)\rceil$}{eq:25-scale}
\Notation{t,\ J_*,\ \kappa,\ \sigma}{Fixed parameter, final level, and two factors in the rank thresholds}{eq:iteration-scales}
\Notation{M,\ L',\ \mathcal M,\ U}{Lengths for products, conjugators and restrictions}{eq:iteration-scales}
\Notation{Q,\ R_0,\ \mathscr R}{Length for inner generators and exponents for displacement}{def:25-1-weight}
\Notation{\Phi(T,s)}{Logarithm of the weight for a simple group with letters of log size $s$}{eq:25-weight}
\Notation{P,\ S,\ B,\ n}{Maximizing group, generators, log order and natural dimension}{eq:25-extremal}
\Notation{h,\ k,\ u}{Log size of $S$, its logarithm and the dimension threshold parameter}{eq:25-extremal}
\Notation{D,\ D_*,\ D_1}{Inverse displacement and two shorter lengths}{eq:25-extremal}
\Notation{\ell_P,\ H(r)}{Displacement in $P$ and log size of its ball of radius $r$}{hyp:25-1-extremal}
\Notation{q_H,\ I(H)}{Quotient by the soluble radical and selected indices}{def:25-1-selected}
\Notation{\alpha_\Gamma,\ \Sigma,\ f}{Selected action, its generator labels and their log size}{def:25-2-action}
\Notation{h_\flat,\ E}{Threshold for log size and error in recording labels}{def:25-3-cost}
\Notation{P_H,\ \widehat P_H}{Perfect subgroups in $H$ and on the natural cover}{def:25-5-perfect}
\Notation{\beta_H}{Action of $H$ on $q_H(P_H)$}{def:25-6-tests}
\pagebreak
\IndexBlock{Quotient balls and rank levels}
\Notation{\lambda_{\mathrm{ret}}}{Length used on the return to the original group}{def:25-7-length}
\Notation{d_N}{Displacement in the quotient by $N$}{def:25-8-quotient}
\Notation{B_N(r),\ Y(r)}{Quotient ball and corresponding table of lifts}{def:25-8-position}
\Notation{R_E,\ \theta_{E,1},\ \theta_{E,2}}{Representation and two commuting actions on a space $E$}{def:26-1-family}
\Notation{s_A(y)}{Maximum matrix rank of $T_yb-b$ over $b\in A$}{def:26-1-family}
\Notation{\rho_j}{Rank bound at level $j$}{eq:rank-input}
\Notation{M_j,\ b_j,\ L_A}{Layer, its weight and the sum of weighted ranks}{eq:27-measured}
\Notation{\ell_i}{Rank test after $i-1$ charged restrictions}{def:26-6-test}
\Notation{s_0,\ \Xi_s,\ b}{Initial sampling multiplier, set of labels and its log size}{def:27-2-flat}
\Notation{r_{\mathscr E}(\widehat x)}{Weighted rank on a family of spaces}{def:27-3-probes}
\IndexBlock{Actions on one orbit}
\Notation{T,\ R}{Lengths $e(.499)$ and $e(.52)$ used in the volume tests}{eq:iteration-scales}
\Notation{\Gamma^\circ,\ C_i}{Kernel of the class permutation and a maximal support class}{def:29-1-classes}
\Notation{O_i,\ L_i,\ \Omega_i}{Orbit of the chosen source, action group and its generators}{def:29-1-classes}
\Notation{E_i,\ \vartheta_i}{Union of the classes in a block and the action there}{def:29-3-blocks}
\Notation{T_i^0,\ \psi_i,\ S_T}{Quotient for the block, map to $L_i$ and lifted alphabet}{def:29-3-cover}
\Notation{F,\ B(z),\ T_j}{Smoothed map, derivative and derivatives along the path}{def:30-1-path}
\Notation{N_i,\ b_i}{Kernel of earlier actions and log size of the new action on short words in that kernel}{def:30-8-prefixes}
\Notation{\Theta_i,\ V'_{i,s}}{Action of the permutation kernel and the balls on one orbit}{def:33-1-records}
\Notation{f_{\mathrm{cur}},\ g_1,\ g_2}{Current log size of labels and counts of radius increases due to each failed comparison}{def:34-2-procedure}
\Notation{X,\ X_{\mathrm{int}}}{Rounded log order in the theorem and internal order parameter}{proof:uniform}
\end{NotationList}
\IndexHeading{Index of estimates}{index:estimates}
\begin{EstimateList}
\EstimateBlock{Diameter, displacement and short lifts}
\Estimate{Alternating groups}{Every generating set, $n\Ge5$}{$\Delta(A_n)\Le n^c$}{prop:alternating}
\Estimate{Uniform diameter}{Every generating set of a nonabelian finite simple group}{$\log\Delta(G,S)\Le C(\log X)^{3/2}$ for $X=\lceil\log|G|\rceil$}{thm:uniform}
\Estimate{Displacement}{Symmetric generators containing $1$}{$\sqrt2 D_0(S)\Le\Delta(G,S)$ and $\Delta(G,S)\Le200X D_0(S)$}{lem:12-comparison}
\Estimate{Local model}{Local volume bound and conditions on normal subgroups}{Operator error at most $Q^{-9}$ and dimension $O(1+h/\log Q)$}{prop:27-local-model}
\Estimate{Small support}{Support at most $2^{-16}a$ on $A\subseteq B_s$}{$\log|A|\Le 2+\tfrac34 H(3s+6t_0)$}{prop:32-count}
\Estimate{Simple section}{Soluble kernel and short lifts in a separated model}{Nontrivial complex representation of degree at most $2d^2$}{prop:46-simple-section}
\Estimate{Small factors}{Total log order or transitive degree at most $X$}{Polynomial diameter for direct products of small factors and for transitive permutation groups}{lem:61-small}
\Estimate{Socle generators}{Quotient by the soluble radical}{Lifts of length at most $Q^{1/10}$ generating the socle modulo the radical}{lem:63-base}
\EstimateBlock{Commutators, ranks and coefficients}
\Estimate{Trace gap}{Separation and a simultaneous conjugation test}{Absolute trace gap $10^{-36}/4$ in dimension at most $3d$}{prop:72-trace-gap}
\Estimate{Centralizer chains}{A model with trace gap on a sufficiently large ball}{At most $256\gamma^{-2}\log d$ strict drops}{lem:73-short-chain}
\Estimate{Commuting set}{Small coefficients on left differences}{Log size at most $O((1+du^2)\log(2d))$}{cor:91-gram}
\Estimate{Rank compression}{Words at rank distance at most $p$ from $I$}{Rank distance at most $r$ for short products of conjugates of differences in a subset}{lem:105-rank-compression}
\Estimate{Centralizer section}{$\Gamma\Le C_P(x)$ and a large socle factor of $\Gamma/\operatorname{Rad}\Gamma$}{Natural dimension at most $n-p(x)$}{lem:121-central-dimension}
\Estimate{Two moments}{Nearly constant log volume, small centralizers and an absolute trace gap}{Small coefficients on nonidentity elements of $V_2$ and a dimension obstruction}{prop:133-detection}
\Estimate{Projection}{Nearly constant log volume and small centralizers off a small exceptional set}{One coordinate with at least three quarters of the initial log size}{lem:133-projection}
\pagebreak
\EstimateBlock{Soluble groups, measurements and flags}
\Estimate{Derived length}{Soluble permutation action with the stated movement and independence bounds}{$\operatorname{dl}G\ll_\kappa W^{2/3}\log^{1/3}(2+W)$}{prop:15-5-depth}
\Estimate{Normal closure}{Specified perfect $P$, soluble normal $A$ and a model on $V_{rQX^{300}}$}{$A\cap V_{rQX^{29}}\subseteq C_T(P)$}{prop:21-7-centralize}
\Estimate{Cover by cosets}{Soluble normal $U$ in a group with a local model}{Covers of $gU\cap Y^{\lfloor X^{1000}\rfloor}$ by cosets of one $D$ with $\operatorname{dl}D=o(W)$}{prop:17-1-cover}
\Estimate{Extraction}{Soluble group, trace gap and a bound on $d/b$}{Commuting set of log size $\gg_\gamma b/\log^2(2+d/b)$}{lem:17-1-abelian}
\Estimate{Diagonalization}{Commuting family and a projection with small commutators}{One basis diagonalizing all corrected matrices for the family}{lem:18-1-joint}
\Estimate{Spectral cuts}{Unitary whose tensor action almost commutes with the measurement}{Commutator bounds for $R,Q,E_h$}{lem:22-13-cuts}
\Estimate{Joint recovery}{A commuting set satisfying the activity bound}{Phase and column data in one basis}{prop:22-20-joint}
\Estimate{Column differences}{Retained blocks of total rank $r$}{Control of differences at log cost at most $h_*+r e^{C_w\mathcal H}$}{prop:23-2-columns}
\Estimate{Soluble subsets}{Two models, trivial radical and the automorphism conditions}{$h(Y)< F/K^{.12}$ when $Y\subseteq V_1$ generates a soluble subgroup}{lem:23-3-ordinary}
\Estimate{Initial scale}{Trivial radical, one model and derived length $o(\log M)$}{The same bound on soluble samples at the initial scale}{prop:23-3-starter}
\Estimate{Lifting on a flag}{Flag length at most $K^{2/3}$ and control at the stated radius}{A word with nontrivial image and rank at most $144^2$ times the sum on the layers}{prop:24-7-whole-flag}
\EstimateBlock{Comparison and restriction}
\Estimate{Section volume}{$D_J\Ge DX^{-c}$ for an eligible section of $P$}{$\log h(V'_r)\Le k-\log(B/b)+L(c+\log r/K)$}{lem:25-1-comparison}
\Estimate{Support in $P$}{$1\ne x\in V_{DX^{-7\mathscr R}}$}{$p(x)\Ge nK^{-1.01}$}{lem:25-2-windows}
\Estimate{Quotient volume}{Table at the smaller radius generates the subgroup}{$h(B_N(r'))\Le h(\alpha_\Gamma Y(r'))+O(E)$}{lem:25-8-volume}
\Estimate{Total rank}{Successive charges larger than $\sigma\rho$}{$O(u/\sigma)$ charges at each rank level}{prop:26-6-sum}
\Estimate{Change of level}{Reduction and a flat interval}{Sample of log size at least $b/(2\lambda^2)$ and rank control on the return}{prop:27-5-passage}
\Estimate{Initial volume}{Nonabelian finite simple group of log order at most $X$}{A ball of polynomial radius covers the group or has $\log h\Ge K^{.525}$}{prop:28-9-initial}
\pagebreak
\EstimateBlock{One orbit and the final iteration}
\Estimate{Orbit model}{Active representative of a support class}{Absolute trace gap $\gamma_+$ with $\log(2+d_+/f)=O(L)$}{lem:29-2-orbit}
\Estimate{Orbit center}{Active block representative}{An orthogonal action with a Gaussian sum bound and soluble coset covers in $L_i$}{prop:29-4-center}
\Estimate{Separation}{Projection from the smoothed orbit}{Separation from unit scalars for nonidentity short words}{prop:30-3-separation}
\Estimate{Commuting families}{Large simple images and one model}{At most $O_\gamma(1)$ mutually commuting tables}{prop:30-4-parallel}
\Estimate{Short action}{Active representative of a retained block}{Trace gap $1/640$ on a projection of rank at most $5f\exp(K^{.109})$}{prop:30-8-models}
\Estimate{Soluble cosets}{Passing table, $D_0$ soluble}{$|\Sigma^{e(.492)}\cap xD_0|<\exp(f/K^{.119})$}{prop:30-9-cosets}
\Estimate{Centralizers}{Nearly constant log volume on an active orbit}{The bounds for $C(y)$ and $q_{\langle C(y)\rangle}C(y)$ cannot both hold uniformly in $y$}{lem:31-1-obstruction}
\Estimate{One coordinate}{A passing trial}{An admissible high or low step}{prop:33-1-progress}
\Estimate{Small dimension}{A violating extremal pair with $k>K^{.524}$}{Exclusion of $\log n\Le20a$}{prop:33-2-small}
\Estimate{Iteration}{Any valid prefix}{The log of the largest quotient radius required, including the next operation, is $o(K/\sqrt{\ell})$}{lem:34-2-prefix}
\Estimate{Return}{Eligible pair $(T,J)$ at large $Z$}{$\log D_J\Le\Phi(T,h(J))$ by the support bound in $P$}{prop:34-3-impossible}
\end{EstimateList}
\IndexHeading{Subject index}{index:subject}
\begin{multicols}{2}
\small\raggedcolumns
\SubjectLetter{A}
\Topic{Abelian normal subgroup}{lem:30-5-abelian}
\TopicPair{Active orbit}{def:29-2-active}{lem:29-2-orbit}
\Topic{Admissible projection}{def:21-projections}
\TopicTriple{Alternating groups}{prop:alternating}{proof:alternating}{sec:diameter-inputs}
\TopicPair{Amplification of support}{lem:31-amplify}{prop:33-2-small}
\TopicPair{Automorphisms, outer}{lem:63-base}{lem:63-records}
\Topic{Averaging of a state}{lem:30-7-average}
\SubjectLetter{B}
\Topic{Babai's conjecture}{sec:bounds}
\Topic{Block, coordinate}{lem:23-1-partition}
\Topic{Block, support classes}{def:29-3-blocks}
\TopicPair{Bounded Lie rank}{sec:earlier}{lem:61-small}
\SubjectLetter{C}
\TopicPair{Cayley diameter}{def:11-diameter}{proof:uniform}
\TopicPair{Central extension}{lem:45-central-cover}{lem:121-projective-degree}
\TopicTriple{Centralizer chains}{lem:73-short-chain}{lem:21-1-quotient-chain}{lem:25-6-chain}
\TopicPair{Centralizer of a difference}{lem:23-1-initial}{prop:23-2-empty}
\Topic{Centralizer, simple section}{lem:121-central-dimension}
\TopicPair{Centralizers on one orbit}{lem:28-8-centralizers}{lem:31-1-obstruction}
\TopicPair{Characters of abelian groups}{def:17-2-small-characters}{lem:17-6-separate-character}
\TopicPair{Charged restriction}{def:26-4-history}{prop:26-6-sum}
\TopicPair{Classification}{app:inputs}{verification}
\TopicPair{Coefficient of a state}{def:11-coefficient}{prop:133-detection}
\TopicPair{Column estimates}{lem:42-column-bound}{prop:23-2-columns}
\TopicPair{Common conjugator}{lem:13-simultaneous}{lem:28-5-common}
\TopicPair{Commutator tree}{lem:30-5-triangular}{lem:30-7-state}
\TopicPair{Commutators, width}{lem:45-central-cover}{sec:classical-inputs}
\TopicPair{Commuting families}{def:30-4-parallel}{prop:30-4-parallel}
\TopicPair{Commuting sample}{prop:83-commuting-sample}{lem:17-1-abelian}
\TopicPair{Compression, unitaries}{lem:1-1-polar}{lem:30-7-state}
\Topic{Conjugacy class, diameter}{lem:63-isolate}
\Topic{Conjugates, contraction}{lem:30-2-contract}
\TopicPair{Coset count}{lem:30-5-intersect}{prop:30-9-cosets}
\Topic{Cover by rows and columns}{lem:26-5-cover}
\Topic{Cyclotomic polynomials}{def:17-3-cyclotomic}
\SubjectLetter{D}
\TopicPair{Density of a state}{eq:13-coeff}{lem:30-7-state}
\TopicTriple{Derived length}{lem:41-derived-words}{prop:15-5-depth}{lem:28-7-count}
\TopicPair{Diagonalization}{lem:42-diagonal-approximation}{lem:18-1-joint}
\Topic{Diameter, maximum}{def:11-diameter}
\TopicPair{Dimension, natural}{lem:12-1-section}{lem:25-1-comparison}
\TopicPair{Direct product}{lem:61-small}{lem:28-7-tiny}
\TopicPair{Displacement ball}{def:12-displacement}{lem:25-8-comparison}
\TopicPair{Displacement constant}{def:12-inverse-gap}{lem:12-comparison}
\SubjectLetter{E}
\Topic{Effective block}{def:30-8-prefixes}
\TopicPair{Entropy, conditional}{def:20-1-information}{def:93-information}
\TopicTriple{Entropy of a state}{def:20-1-information}{lem:20-1-measurement}{prop:30-4-parallel}
\TopicPair{Equivariance}{def:26-1-family}{lem:30-1-derivatives}
\TopicPair{Exponent in the diameter bound}{thm:uniform}{sec:two-scales}
\TopicPair{Extremal pair}{hyp:25-1-extremal}{cor:28-9-volume}
\SubjectLetter{F}
\Topic{Field characteristic}{lem:121-projective-degree}
\Topic{Fixed point ratio}{lem:13-simultaneous}
\TopicPair{Flags, lifting through}{def:24-1-control}{prop:24-7-whole-flag}
\TopicPair{Flags, refining}{lem:26-1-flags}{lem:27-4-refined}
\TopicPair{Flat interval}{def:27-2-flat}{prop:34-1-change}
\Topic{Formal verification}{verification}
\SubjectLetter{G}
\TopicPair{Gaussian kernel}{eq:26-gram}{lem:29-4-measurement}
\Topic{Gaussian smoothing}{def:30-1-path}
\Topic{Geometric stopping time}{def:22-geometric}
\Topic{Gram matrix}{cor:91-gram}
\SubjectLetter{H}
\Topic{Hard source}{def:29-1-classes}
\TopicTriple{High label}{def:26-7-trial}{lem:32-2-high}{lem:33-1-detect}
\TopicPair{Hilbert--Schmidt norm}{def:11-norms}{eq:13-error}
\SubjectLetter{I}
\TopicPair{Ideal filtration}{def:26-2-filtration}{eq:27-measured}
\Topic{Induced representation}{prop:29-4-center}
\Topic{Initial volume}{prop:28-9-initial}
\Topic{Inner automorphism}{def:63-coordinates}
\TopicPair{Iteration through rank levels}{def:34-2-procedure}{prop:34-2-forward}
\SubjectLetter{K}
\TopicPair{Kernel generators}{lem:25-8-representatives}{def:32-1-tables}
\Topic{Kernel of the orbit action}{lem:28-4-kernel}
\SubjectLetter{L}
\Topic{Large simple group}{def:61-large}
\TopicPair{Left differences}{lem:32-1-partition}{lem:32-1-retention}
\Topic{Length on the cover}{def:25-7-length}
\Topic{Linearization along a path}{lem:30-1-linearization}
\Topic{Local model, construction}{prop:27-local-model}
\Topic{Local model, definition}{def:11-model}
\TopicPair{Local model, orbit}{lem:29-2-orbit}{prop:30-8-models}
\TopicTriple{Local model, short and long}{def:22-1-detection-data}{def:23-5-long}{prop:23-2-empty}
\TopicTriple{Low label}{def:26-7-trial}{lem:27-1-low}{lem:32-3-low}
\end{multicols}
\clearpage
\begin{multicols}{2}
\small\raggedcolumns
\SubjectLetter{M}
\Topic{Matching bound for phases}{def:22-8-matching}
\Topic{Matching translates}{lem:30-6-one}
\TopicPair{Measurement, binary}{lem:73-binary-tests}{prop:30-4-parallel}
\TopicPair{Measurement of translates}{def:22-13-measurement}{lem:22-13-shifts}
\TopicPair{Middle quotient}{def:26-7-reduced}{lem:27-2-exact}
\TopicPair{Moments of coefficients}{lem:51-two-moments}{lem:131-posterior}
\TopicPair{Movement of subspaces}{lem:31-walk}{lem:102-improve-movement}
\TopicTriple{Mutual information}{def:20-1-information}{def:93-information}{eq:32-information}
\SubjectLetter{N}
\TopicPair{Nilpotent groups}{def:15-4-series}{lem:24-3-orbit-rank}
\TopicPair{Normal closure}{lem:11-normal-generation}{ch:normal-closures}
\TopicPair{Normal subgroups, commuting}{lem:30-5-number}{lem:30-6-one}
\SubjectLetter{O}
\TopicPair{Orbit action}{def:28-3-orbit}{def:29-1-classes}
\TopicPair{Orbit tests}{lem:7-3-orbit-tests}{lem:29-2-tests}
\SubjectLetter{P}
\Topic{Passing pair}{def:28-1-trial}
\Topic{Passing table}{def:29-1-passing}
\TopicPair{Passing trial}{def:32-1-tables}{prop:33-1-progress}
\TopicPair{Perfect subgroup}{def:25-5-perfect}{lem:25-5-normal}
\TopicPair{Permutation degree}{lem:13-degree}{lem:61-small}
\TopicTriple{Permutation groups, diameter}{lem:61-small}{lem:25-9-permutation}{sec:diameter-inputs}
\Topic{Phase on a block}{def:42-phase}
\TopicPair{Phase recovery}{lem:22-17-recover}{prop:22-20-joint}
\TopicPair{Polar decomposition}{lem:1-1-polar}{def:30-7-density}
\Topic{Position in a quotient}{def:25-8-position}
\TopicPair{Probe, linear}{prop:113-linear-probes}{lem:27-3-tested}
\Topic{Projective representation}{lem:121-projective-degree}
\TopicTriple{Projective support}{def:13-support}{cor:112-long-support}{eq:25-support}
\SubjectLetter{Q}
\Topic{Quasisimple groups}{lem:45-central-cover}
\TopicPair{Quotient displacement}{def:25-8-quotient}{lem:25-8-comparison}
\SubjectLetter{R}
\TopicTriple{Radical, soluble}{def:63-socle}{lem:7-3-radical-test}{lem:30-5-radical}
\TopicPair{Radius bounds}{lem:34-2-prefix}{sec:reverse-cost}
\TopicPair{Rank compression}{lem:105-rank-compression}{lem:27-1-low}
\TopicPair{Rank level}{def:26-1-entry}{prop:34-1-change}
\TopicPair{Rank test}{def:26-6-test}{def:26-7-trial}
\Topic{Regular representation}{def:12-inverse-gap}
\TopicPair{Relative entropy}{eq:8-measurement}{lem:30-1-linearization}
\TopicPair{Relative size}{eq:25-weight}{eq:25-comparison}
\TopicPair{Restriction of a family}{def:26-1-entry}{lem:34-1-restriction}
\TopicPair{Return to the parent group}{eq:28-transfer}{prop:34-3-impossible}
\SubjectLetter{S}
\TopicPair{Sampling tests}{def:34-1-tests}{prop:34-1-change}
\TopicPair{Scalar separation}{prop:27-local-model}{prop:30-3-separation}
\Topic{Schreier generators}{lem:63-schreier}
\TopicPair{Selected factors}{def:25-1-selected}{def:25-2-action}
\Topic{Short representatives}{prop:17-8-short-tail}
\TopicPair{Simple sections}{prop:46-simple-section}{lem:12-1-section}
\Topic{Small natural dimension}{prop:33-2-small}
\TopicPair{Socle}{def:63-socle}{lem:63-base}
\TopicPair{Soluble cosets}{prop:17-1-cover}{prop:30-9-cosets}
\TopicPair{Soluble subsets}{prop:23-3-starter}{lem:23-3-ordinary}
\TopicPair{Spectral cut}{def:24-spectral-cut}{lem:30-1-cut}
\TopicPair{Stabilizer of a class}{def:28-3-orbit}{lem:33-1-detect}
\TopicPair{Standard table}{def:25-8-position}{lem:25-8-representatives}
\TopicPair{Support classes}{lem:25-9-classes}{def:29-1-classes}
\Topic{Support, counting}{prop:32-count}
\SubjectLetter{T}
\Topic{Terminal commutator}{lem:34-3-last}
\TopicTriple{Trace gap}{def:72-gap-definition}{prop:72-trace-gap}{prop:30-7-gap}
\TopicTriple{Transfer in the initial volume argument}{eq:29-transfer}{lem:28-2-chains}{lem:28-8-transfer}
\TopicPair{Trial and step}{def:26-7-trial}{def:26-7-step}
\SubjectLetter{U}
\TopicPair{Uniform diameter bound}{thm:uniform}{proof:uniform}
\SubjectLetter{V}
\TopicPair{Visible small factors}{lem:63-visible}{lem:84-visible-size}
\Topic{Volume of a quotient ball}{lem:25-8-volume}
\TopicTriple{Volume tests}{eq:29-tests}{eq:31-passing}{eq:36-tests}
\SubjectLetter{W}
\TopicPair{Weight of a pair}{def:25-1-weight}{sec:two-scales}
\TopicPair{Weighted rank}{eq:27-measured}{def:27-3-probes}
\Topic{Word length}{def:11-diameter}
\end{multicols}
\end{document}